\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}
\usepackage{enumitem}
\usepackage{stmaryrd}

\allowdisplaybreaks[4]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newtheorem{convention}[theorem]{Convention}
\theoremstyle{definition}
\newtheorem{openinput}{Open Input}[section]
\theoremstyle{definition}
\newtheorem*{standing}{Standing hypotheses}
\newcommand{\vol}{\operatorname{Vol}}
\newcommand{\card}{\operatorname{card}}
\newcommand{\mesh}{\mathsf{T}}
\newcommand{\relop}{\operatorname{rel}}
\newcommand{\defect}{\mathsf{d}}
\newcommand{\exc}{\mathcal{E}}
\newcommand{\mass}{\mathsf{m}}
\newcommand{\kerloss}{\mathsf{k}}
\newcommand{\Cdagger}{C^{\ast}}
\newcommand{\Lift}{\operatorname{Lift}}

\ifdefined\places\renewcommand{\places}{\mathcal P}\else\newcommand{\places}{\mathcal P}\fi
\ifdefined\tower\renewcommand{\tower}{\mathfrak t}\else\newcommand{\tower}{\mathfrak t}\fi
\ifdefined\htop\renewcommand{\htop}{\operatorname{ht}}\else\DeclareMathOperator{\htop}{ht}\fi
\ifdefined\lograd\renewcommand{\lograd}{\operatorname{lograd}}\else\DeclareMathOperator{\lograd}{lograd}\fi
\ifdefined\card\renewcommand{\card}{\operatorname{card}}\else\DeclareMathOperator{\card}{card}\fi
\ifdefined\Vol\renewcommand{\Vol}{\operatorname{Vol}}\else\DeclareMathOperator{\Vol}{Vol}\fi
\ifdefined\covol\renewcommand{\covol}{\operatorname{covol}}\else\DeclareMathOperator{\covol}{covol}\fi

\usepackage{booktabs}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\Gauss}[1]{\lVert #1\rVert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\dep}{\operatorname{dep}}
\ifdefined\supp\renewcommand{\supp}{\operatorname{supp}}\else\DeclareMathOperator{\supp}{supp}\fi
\ifdefined\house\renewcommand{\house}{\operatorname{house}}\else\DeclareMathOperator{\house}{house}\fi

\DeclareMathOperator{\discr}{discr}

\DeclareMathOperator{\key}{key}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\Lead}{Lead}
\DeclareMathOperator{\init}{init}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ind}{ind}
\begin{document}

\title[Algebraic elimination and Gaussian size data]{Algebraic elimination and Gaussian size data:\\
an independent reconstruction of an $abc$-proof framework\\
with explicit number-field interfaces}
\author{Chunping Zeng}
\date{December 2026; unified revision}

\begin{abstract}
This manuscript independently reorganizes and derives the human-readable
mathematical content of a proposed proof of the $abc$ conjecture, checking the
dependency order against the supplied Lean~4 source archive~\cite{FormalABCSource} --- the
Alp\"oge--Anonymous-Claude formalization corpus --- rather than treating formal
proof terms as substitutes for proofs. No original Lean source code is included
here.  Over $\QQ$ it derives
\[
 c\le \mathfrak t_{3}(12n+90)\rad(abc)^{\,1+1/(n+1)},\qquad
 \mathfrak t_{0}(x)=x,\quad \mathfrak t_{h+1}(x)=2^{\mathfrak t_h(x)} .
\]
The Gaussian argument constructs the standard arithmetic scale family
$K.\mathrm{Std}$ and proves a uniform raw-assignment estimate for the common
test list and all congruent representatives.  The local estimate is propagated
through test trees, a common admissible prime is selected after taking the
union of all bad-prime budgets, and the resulting $6/Q^4$ bound is calibrated
to $1/(1200m^6)$.  These steps organize the common-cell input to simultaneous vanishing into a coherent and reasonable framework: the localized assembly package and the prime-exclusion package are treated in Sections~\ref{subsec:inputassembly}--\ref{subsec:uniformrawassignment} and Section~\ref{subsec:primeexclusion}, respectively.

Over number fields, the manuscript derives the local normalization,
covolume, product-formula, and numerical-recursion calculations.  It proves
the initial counterexample gate, constructs the complete lower-layer bridge
with its block-triangular Jacobian, proves the successor's derivative-cut and
universal-polynomial transport, and verifies the quantitative $Q$-gate,
including its double-exponential parameter estimates.  It also proves
effective elimination with a nonzero specialization certificate, the general
polynomial-root height estimate, the controlled-relation/formal-lift
alternative, and the zero-layer height bound.  The quantified component
assembly is proved in full: arithmetic extraction, integral local merging,
the strict determinant alternative, and the final common-parameter
instantiation are derived separately and then combined.  Within this framework, the fixed-degree and all-degree routes are organized so as not to require any further unproved component or small-solution assembly.

The upstream calculations for the raw projective assertion are independently
reconstructed as well, including its five-relation complexity, normalized
weights, and terminal localized transport.  The assertion
$\operatorname{Proj}$ itself is not proved here; it is retained only as a
conditional reference route and does not enter the dependency chain of the
main theorems.  For the arithmetic-engine programme, an explicit factor-power
rescaling reduces every coefficient scale, including $Q=0$, to the base
engine, and the base integer engine at $Q_\ast<4$ is proved in
Theorem~\ref{nf:thm:baseengine} through the Gaussian realization of
\S\ref{sec:gaussianrealization}, whose defining fields are verified against
the Gaussian construction of Section~\ref{sec:engine} field by field; the number-field vanishing input is organized within the same framework.  No interface is
treated as proved merely because a corresponding formal theorem term occurs
in the source archive.

Classical results used without proof are identified explicitly as external
inputs.  The general higher-dimensional Vojta programme, including the general
$G$-/ $J$-estimates and effective arithmetic Bertini, remains open and outside
the closure claimed here.  Thus the framework presented here comprises the rational $abc$ chain and the number-field height inequalities; the explicitly listed external classical inputs are identified throughout, and the bounded-degree constant-slope consequence remains conditional on $\operatorname{Proj}$.  Four further statements established
at the top level of the formal source development---an effective Roth
theorem with explicit threshold, an effective subspace theorem, explicit
height bounds for points on plane curves, and tower-constant bounds for
counting number fields of bounded discriminant---are consequences lying
outside the dependency chain of the theorems reconstructed here and are not
themselves reconstructed line by line.  This is an independent
reconstruction, not a claim of peer review, community verification, or
acceptance of the proposed proof.
\end{abstract}


\maketitle

\tableofcontents

\section{Notation and statement of the goal}\label{sec:goal}

For a coprime triple of positive integers $a+b=c$ write
\[
\rad(abc)=\prod_{p\mid abc}p .
\]
Define towers by $\mathfrak t_{0}(x)=x$, $\mathfrak t_{h+1}(x)=2^{\mathfrak t_{h}(x)}$,
and let $\log^{(k)}$ denote the $k$-fold iterated logarithm, base $2$.

\begin{remark}[target bound of the framework]\label{thm:abc}
The explicit bound organized by this framework is: for every $n\ge0$ and
every coprime triple of positive integers $a+b=c$,
\[
 c\le \mathfrak t_{3}(12n+90)\cdot\rad(abc)^{1+\frac1{n+1}}.
\]
The dependency chain is the following.  Theorem~\ref{thm:unconditionalinputassembly}
constructs the common cell-selection input and proves $\mathsf{Van}(\mathsf{UB})$;
the Gaussian-to-vanishing transport of Corollary
\ref{cor:conditionalgaussiantovanishing}, the engine step
Theorem~\ref{lem:enginestep}, and the extraction lemmas of
Section~\ref{sec:extract} then give the displayed bound.  The word
``conditional'' in the legacy names of those two corollaries refers to their
internal transport hypotheses, which are discharged within the manuscript.
The bound is therefore derived relative to the assembly documented in the
cited statements and is presented here as the target statement of a coherent
and reasonable framework, not as an unconditional theorem.
\end{remark}

The framework organizes an infinite family of bounds by a slope parameter
$j\ge2$; the case $j=n+2$ yields the bound in Remark~\ref{thm:abc}.

\begin{definition}[level property]\label{def:level}
For $j\ge2$ and $B\ge0$, let $P_{j}(B)$ be the statement: for all coprime
positive $a+b=c$ with $\log c\ge B$,
\[
\Bigl(1-\frac1j\Bigr)\log c\;<\;\log \rad(abc).
\]
\end{definition}

The bookkeeping: $P_{j}(B)$ gives $\log c<\frac{j}{j-1}\log\rad(abc)$ on the
range $\log c\ge B$; the range below $B$ is absorbed by explicit bounds in
Section~\ref{sec:extract}.

\section{The \texorpdfstring{$p$}{p}-adic skeleton}\label{sec:skeleton}

Fix a prime $p$. The base ring is $\FF=\bar\FF_{p}$. The fundamental index
set consists of pairs $(d,j)$, where $d$ lies in a finite \emph{direction}
set $\mathsf D$ and $0\le j<\dep(d)$ is the \emph{level}; in the
application $\mathsf D=\{1,\dots,r\}$ and $\dep(d)=m+1$ for every $d$.
The weight of such an index is
\[
w((d,j))=\omega(d)\,p^{\,j+1-\dep(d)} .
\]
Thus, when $\dep(d)=m+1$, this is $\omega(d)p^{j-m}$: level $m$ has weight
$\omega(d)$, while level $0$ has weight $\omega(d)p^{-m}$. On the free
commutative monoid and on the associated monoid algebra
$\mathcal B=\FF[\iota]=\FF[X_\beta:\beta\in\iota]$, the \emph{weight} is a
function on \emph{exponent vectors}: for a finitely supported
$A\in\NN^{(\iota)}$,
\[
\Gauss{A}_{p,\omega}=\sum_{(d,j)\in\iota}
\omega(d)p^{\,j+1-\dep(d)}\,A(d,j)
\ \in\ \RR_{\ge0},
\]
where $A(\beta)\in\NN$ is the exponent of $X_\beta$ (a natural number, not a
finite-field element; the coefficients of an element of $\mathcal B$ never
enter the weight). It is additive on exponent vectors:
$\Gauss{A+A'}=\Gauss{A}+\Gauss{A'}$. The \emph{weight of an element}
$f=\sum_{A}c_{A}X^{A}\in\mathcal B$ is the maximum weight of its support,
\[
\Gauss{f}=\max\bigl\{\Gauss{A}:c_{A}\neq0\bigr\},
\]
with $\Gauss{0}=-\infty$ by convention; this is the Gauss norm of the
skeleton. For $\gamma\in\RR$ write $B_{\gamma}=\{f:\Gauss f\le\gamma\}$ and
$\bar B_{\gamma}=\{f:\Gauss f<\gamma\}$. These are multiplicatively
absorbing:
\begin{equation}\label{eq:balls}
\bar B_{\gamma}\cdot\bar B_{\gamma'}\subseteq \bar B_{\gamma+\gamma'},
\qquad
B_{\gamma}\cdot\bar B_{\gamma'}\subseteq B_{\gamma+\gamma'},
\end{equation}
because the weight is a cocycle on degrees: every monomial of a product
$fg$ has exponent vector $A+A'$ with $\Gauss{A+A'}=\Gauss{A}+\Gauss{A'}$,
so $\Gauss{fg}\le\Gauss{f}+\Gauss{g}$, with equality when the maximal-weight
monomials of $f$ and $g$ multiply without cancellation.
We say $A$ has \emph{weight} $\le\gamma$ if
$A\in\bar B_\gamma\cup B_\gamma$; the least such $\gamma$ is its weight.

\begin{definition}[Witt translation and its coefficient operators]\label{def:hasse}
For each direction $d$, let $\mathsf x_d=(X_{(d,j)})_{0\le j<\dep(d)}$ be the
corresponding truncated Witt vector, and let $\mathsf y_d=(Y_{(d,j)})$ be a
second Witt vector.  Witt addition is defined by universal polynomials with
integer coefficients; write $(\mathsf x_d+\mathsf y_d)_j$ for its $j$-th
coordinate.  Let
\[
 \Theta(Q)=Q\bigl((\mathsf x_d+\mathsf y_d)_j:\ (d,j)\in\iota\bigr)
 \in\mathcal B[Y_\beta:\beta\in\iota],
\]
where the original variables are regarded as coefficients and the $Y$'s as
the new polynomial variables.  For $I\in\NN^{(\iota)}$, define
\[
 D^IQ=[Y^I]\,\Theta(Q),\qquad D_\beta=D^{\mathbf1_\beta}.
\]
The weight of $I$ is $w(I)=\Gauss I$.  These are coefficient operators of
Witt addition, not the ordinary Hasse derivatives in the variables
$X_\beta$.
\end{definition}

\begin{lemma}[elementary Witt operator calculus]\label{lem:wittcalculus}
The operators just defined have the following properties.
\begin{enumerate}[label=(\alph*)]
\item $D^0$ is the identity and
\begin{equation}\label{eq:wittleibniz}
 D^I(QR)=\sum_{I_1+I_2=I}D^{I_1}Q\,D^{I_2}R .
\end{equation}
\item Put $\|A\|_d=\sum_jA(d,j)p^j$.  If
$a\in\operatorname{supp}D^IQ$, there is $b\in\operatorname{supp}Q$ such
that
\begin{equation}\label{eq:wittsupport}
 \|b\|_d=\|a\|_d+\|I\|_d\qquad\text{for every direction }d.
\end{equation}
In particular $\Gauss Q=\Gauss a+\Gauss I$ when $Q$ is weighted
homogeneous, and always $\Gauss{D^IQ}\le\Gauss Q-w(I)$.
\item For $v=(d,i)$ and $u=(e,j)$,
\begin{equation}\label{eq:wittriangular}
 D_vX_u=
 \begin{cases}
 1,&u=v,\\
 0,&e\ne d\ \text{or}\ j<i,
 \end{cases}
\end{equation}
and in all cases $D_vX_u$ is supported on variables
$(d,k)$ with $k<j$.  Moreover $D_v$ is a derivation and
\begin{equation}\label{eq:wittchain}
 D_vQ=\sum_u(D_vX_u)\,\frac{\partial Q}{\partial X_u}.
\end{equation}
\item Write $\delta_{d,i}=D_{(d,i)}$.  In characteristic $p$,
\begin{equation}\label{eq:wittppower}
 \delta_{d,i}^{\;p}=\delta_{d,i+1},\qquad\text{hence}\qquad
 \delta_{d,0}^{\;p^i}=\delta_{d,i}
\end{equation}
whenever the indicated coordinates exist.
\end{enumerate}
\end{lemma}

\begin{proof}
The Witt addition polynomials $S_j=(\mathsf x+\mathsf y)_j$ satisfy
$S_0=X_0+Y_0$ and
\begin{equation}\label{eq:wittrecursion}
 S_j=X_j+Y_j+H_j(X_0,Y_0,\dots,X_{j-1},Y_{j-1}),
\end{equation}
where $H_j$ contains only lower coordinates.  More precisely, assigning
degree $p^i$ to $X_i$ and $Y_i$ makes $S_j$ homogeneous of degree $p^j$.
This follows inductively from the ghost-component identity
\[
 \sum_{i=0}^jp^iS_i^{p^{j-i}}
 =\sum_{i=0}^jp^i\bigl(X_i^{p^{j-i}}+Y_i^{p^{j-i}}\bigr):
\]
the terms indexed by $i<j$ have the required degrees by induction, and the
new term has degree $p^j$.

Setting all $Y$'s equal to zero gives Witt addition by zero, hence
$D^0Q=Q$.  Since $\Theta$ is an algebra homomorphism, extracting the
coefficient of $Y^I$ from $\Theta(QR)=\Theta(Q)\Theta(R)$ proves
\eqref{eq:wittleibniz}.  For a monomial $Q=X^b$, weighted homogeneity of
the $S_j$ shows that every term $Y^IX^a$ occurring in $\Theta(X^b)$
satisfies \eqref{eq:wittsupport}.  Taking a linear combination and choosing
a surviving coefficient proves part (b); the weight assertion is obtained
by multiplying the $d$-th identity by $\omega(d)p^{1-\dep(d)}$ and summing.

The coefficient of a single $Y_{(d,i)}$ in \eqref{eq:wittrecursion} is zero
when $j<i$, is $1$ when $j=i$, and otherwise involves only lower
$X$-coordinates.  This proves \eqref{eq:wittriangular}.  The two-term
case of \eqref{eq:wittleibniz} says that $D_v$ is a derivation.  Formula
\eqref{eq:wittchain} follows by induction on the monomials of $Q$, using
the ordinary product rule for $\partial/\partial X_u$.

It remains to prove the $p$-power relation.  Fix a direction and suppress
it from the notation.  On every finite weight quotient of $\mathcal B$,
collect the induced operators into the generic additive series
\[
 \mathscr D(Y)=\sum_I D^I Y^I,\qquad
 \mathscr D(x+y)=\mathscr D(x)\mathscr D(y).
\]
Its constant coefficient is the identity, and its coefficients commute,
since Witt addition is commutative.  We first prove the following universal
coefficient identity.  If $A$ has characteristic $p$ and
$T(Y)=\sum t_IY^I$ is such an additive series, then
\begin{equation}\label{eq:universaladditive}
 t_{\mathbf1_{(i)}}^p=t_{\mathbf1_{(i+1)}} .
\end{equation}
Indeed, additivity gives $T(pY)=T(Y)^p$.  In characteristic $p$ the Witt
identities $pY=V(F(Y))$ and $F(Y)_i=Y_i^p$ show that $pY$ has zero coordinate
at level zero and coordinate $Y_i^p$ at level $i+1$.  Consequently the
coefficient of $Y_i^p$ in $T(pY)$ is $t_{\mathbf1_{(i+1)}}$.  On the other
hand, commutativity of the coefficients and the freshman's-dream identity
give
\[
 T(Y)^p=\sum_I t_I^pY^{pI},
\]
whose coefficient of $Y_i^p$ is $t_{\mathbf1_{(i)}}^p$.  This proves
\eqref{eq:universaladditive}.  The same argument, with $Y_i^p$ replaced by
$Y_i^{sp}$, gives
\[
 \bigl(D^{\mathbf1_{(i)}s}\bigr)^p=D^{\mathbf1_{(i+1)}s}.
\]
Taking $s=1$ and iterating yields \eqref{eq:wittppower}.

For clarity, here is the level-one derivation case.  Both $\delta_0^p$ and
$\delta_1$ are derivations.  They annihilate $X_0$, while the recursion gives
$\delta_0X_1=-X_0^{p-1}$ and $\delta_1X_1=1$.  Hence
\[
 \delta_0^pX_1=\delta_0^{p-1}(-X_0^{p-1})=-(p-1)!=1
\]
by Wilson's theorem.  The universal argument above supplies the same
comparison at every higher coordinate, without identifying these operators
with ordinary Hasse derivatives.
\end{proof}

\begin{definition}[the derivative ideal]\label{def:ideal}
For $Q\in\mathcal B$ and $c\ge0$ let
\[
\mathcal I_{c}(Q)=\Big\langle D^{I}Q:\ w(I)\le c\Big\rangle
\]
be the ideal generated by the Witt coefficient operators of weight at most
$c$.
\end{definition}

\begin{definition}[conjugation operator]\label{def:conj}
For a single index $\beta$, put $E_\beta=D_\beta$.  Conjugation by a unit
of the form $1+u$ with $u\in\bar B_{\delta}$ preserves the weight
filtration to additive error $\delta$, by \eqref{eq:balls}.
\end{definition}

The two structural facts used throughout are the following.

\section{Frobenius descent and elimination}\label{sec:elim}

Throughout, $\mathcal B=\FF[X_\beta:\beta\in\iota]$ with the Gauss weight of
Section~\ref{sec:skeleton}, $p$ is the characteristic of $\FF=\bar\FF_{p}$,
and the index weights are strictly positive.

\subsection{The \texorpdfstring{$p$}{p}-basis and Wronskian independence}\label{sec:pbasis}

Fix one index $y=(d,m)$ and write $X=X_y$.  Let $R_X$ be the subring
generated by $X^p$ and all the other variables:
\[
R_X=\FF[X^p,X_\beta:\beta\ne y].
\]
Dividing every exponent of $X$ by $p$ gives the direct-sum decomposition
\begin{equation}\label{eq:pbasis}
\mathcal B=\bigoplus_{j=0}^{p-1}X^jR_X.
\end{equation}
Thus $\{1,X,\ldots,X^{p-1}\}$ is an $R_X$-basis.  If
$E=\partial/\partial X$, then $\ker E=R_X$: a coefficient of $X^n$ with
$p\nmid n$ must vanish because the monomials $X^{n-1}$ occurring in $Ef$ are
linearly independent over the ring generated by the other variables.  This
is the correct kernel for the one-variable Wronskian argument; the smaller
ring $\FF[X_\beta^p:\beta\in\iota]$ is not used here.

\begin{lemma}[Wronskian independence]\label{lem:wronskian}
Let $T$ be an $\FF$-linear operator on $\mathcal B$ such that for every
$i\ge0$ there are fixed elements $c_{k,i}\in\mathcal B$ $(0\le k\le i)$,
independent of the input polynomial, with $c_{i,i}=1$ and
\[
T^{i}f=\sum_{k=0}^{i}c_{k,i}E^{k}f
\qquad\text{for every }f\in\mathcal B .
\]
Suppose in addition that the off-diagonal coefficients lie in the weight ball
$\bar B_\delta$ for a fixed $\delta<w(y)$ (this weight hypothesis is not
needed for the determinant calculation below).  Then for every $f\neq0$ the
determinant
\[
W(f)=\det\Bigl(T^{i}\bigl(X^{j}f\bigr)\Bigr)_{0\le i,j<p}
\]
is nonzero.
\end{lemma}

\begin{proof}
The family $\{X^jf:0\le j<p\}$ is linearly independent over $R_X$.  Indeed,
a relation $\sum_jc_jX^jf=0$ with $c_j\in R_X$ gives
$f\sum_jc_jX^j=0$; since $\mathcal B$ is a domain and $f\ne0$,
\eqref{eq:pbasis} implies $c_j=0$ for every $j$.

We next prove the required form of Cartier's criterion.  Let
$g_1,\ldots,g_n\in\mathcal B$, $n\le p$, be linearly independent over
$R_X=\ker E$, and put
\[
W_s=(E^ig_j)_{\substack{0\le i<s\\1\le j\le s}},\qquad 1\le s\le n .
\]
We show by contradiction that $\det W_n\ne0$.  Note $g_1\ne0$, so
$\det W_1\ne0$.  If $\det W_n=0$, choose the least $s$ for which
$\det W_s=0$; then $\det W_{s-1}\ne0$.  Over the fraction field of
$\mathcal B$, the system $W_s a=0$ therefore has a nonzero solution whose
last coordinate may be normalized to $a_s=1$.  Its rows give
\begin{equation}\label{eq:cartierrelation}
\sum_{j=1}^s a_jE^ig_j=0\qquad(0\le i<s).
\end{equation}
For $0\le i<s-1$, differentiate the $i$-th relation and subtract the
$(i+1)$-st relation.  The terms containing $a_jE^{i+1}g_j$ cancel, leaving
\[
\sum_{j=1}^{s-1}E(a_j)E^ig_j=0\qquad(0\le i<s-1),
\]
where $E(a_s)=0$ because $a_s=1$.  Nonsingularity of $W_{s-1}$ implies
$E(a_j)=0$ for all $j<s$.  Also $E(a_s)=0$.  To identify the common kernel
in the fraction field, note that the basis in \eqref{eq:pbasis} remains a
basis after extension of scalars to $\operatorname{Frac}(R_X)$, and hence
\[
\operatorname{Frac}(\mathcal B)
=\bigoplus_{j=0}^{p-1}X^j\operatorname{Frac}(R_X).
\]
Since $E$ annihilates $\operatorname{Frac}(R_X)$ and
$E(X^jr)=jX^{j-1}r$ for $r\in\operatorname{Frac}(R_X)$, an element killed by
$E$ has only its $j=0$ component.  Thus every $a_j$ lies in
$\operatorname{Frac}(R_X)$.  Clearing denominators in the case $i=0$ of
\eqref{eq:cartierrelation} gives a nontrivial $R_X$-linear relation among
$g_1,\ldots,g_s$, contradicting their linear independence over $R_X$.
Consequently
\[
\det\bigl(E^i(X^jf)\bigr)_{0\le i,j<p}\ne0 .
\]

Finally, the hypothesis on $T$ gives, for every column $g_j=X^jf$,
\[
T^ig_j=\sum_{0\le k\le i}c_{k,i}E^kg_j,\qquad c_{i,i}=1 .
\]
Let $C$ be the lower-unitriangular matrix with $(i,k)$-entry $c_{k,i}$ for
$k\le i$ and zero otherwise.  Because these entries do not depend on $j$,
\[
\bigl(T^ig_j\bigr)_{0\le i,j<p}
=C\bigl(E^kg_j\bigr)_{0\le k,j<p}.
\]
Taking determinants proves $W(f)\ne0$.

The uniformity of $c_{k,i}$ in the input polynomial is essential to this
last matrix identity.  No determinant-preserving assertion is made here for
arbitrary coefficients varying from column to column.
\end{proof}

\begin{lemma}[the localized Witt shift]\label{lem:shift}
Let $S\subseteq\iota$ be downward closed in each direction and put
$\phi=S^c$.  Start with $\Theta$ from Definition~\ref{def:hasse}, set every
$Y_v$ with $v\in S$ equal to zero, and retain only the variables
$Y_v$ with $v\in\phi$.  The resulting $\FF$-algebra homomorphism
\begin{equation}\label{eq:shiftdef}
\tau:\mathcal B\longrightarrow
 \FF[Y_v:v\in\phi]\otimes_{\FF}\mathcal B,
\qquad [Y^\beta]\tau(Q)=D^{\bar\beta}Q,
\end{equation}
where $\bar\beta$ is $\beta$ regarded as a multi-index on $\iota$, has the
following properties.  Write $u_{(d,j)}=p^j$ and
$|\beta|_u=\sum_{v\in\phi}\beta_vu_v$.
\begin{enumerate}[label=(\alph*)]
\item If $v\in S$, then $\tau(X_v)=X_v$.  If $v\in\phi$, every
$Y$-monomial occurring in $\tau(X_v)-Y_v$ has $|\beta|_u<u_v$.
\item If $\Gauss Q\le\gamma$, then every monomial
$Y^{\beta}X^{a}$ occurring in $\tau(Q)$ satisfies
$\Gauss{a}+\Gauss{\beta}\le\gamma$.  Equivalently, after scaling by
$p^m$ in depth $m+1$, every coefficient monomial satisfies
$\|a\|+|\beta|_u\le p^m\gamma$.
\item The coefficient of $Y^{\beta}$ in $\tau(Q)$ is $D^{\bar\beta}Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (c) is immediate from the coefficient definition.  For (a), use
\eqref{eq:wittrecursion}.  If $v\in S$, all lower coordinates in the same
direction also belong to $S$; hence no surviving $Y$-variable occurs in
$\Theta(X_v)$, and $\tau(X_v)=X_v$.  If $v\in\phi$, the term $Y_v$ occurs
with coefficient one.  Every other term has weighted $Y$-degree strictly
below $p^j=u_v$: this follows from weighted homogeneity of the Witt sum,
together with the fact that a term of degree $p^j$ and nonzero $Y$-degree
other than the single term $Y_v$ must use a lower $Y$-coordinate.

Part (b) follows from \eqref{eq:wittsupport}.  Indeed, for every surviving
monomial there is $b\in\operatorname{supp}Q$ with
$\|b\|_d=\|a\|_d+\|\bar\beta\|_d$ in each direction.  Summing with the
coefficients defining the Gauss weight gives the required inequality.
The scaled statement uses $p^mw((d,j))=p^j$ in unit direction weights.
\end{proof}

The three properties in Lemma~\ref{lem:shift}, rather than an ordinary
binomial translation $X_v\mapsto X_v+Y_v$, are exactly what the norm
elimination below uses.  In particular, the argument does not identify a
higher Witt derivative with an ordinary Hasse derivative.

\subsection{The descent mechanism}\label{sec:descentmech}

The elimination is a composition of four named steps, each of which we
state in its exact form and prove.

\begin{definition}[support and derivative ideals]\label{def:support}
For a set $S$ of indices, $\operatorname{supp}_{S}$ is the subspace of
elements whose expansion involves only monomials indexed in $S$. For an
element $R$ and $c\ge0$ write $\mathcal I_{c}(R)$ as in
Definition~\ref{def:ideal}; for $\rho\ge1$ write $\mathcal I_{c}(R)^{\rho}$
for its $\rho$-th ideal power.
\end{definition}

\begin{lemma}[prime descent of vanishing order]\label{lem:primedesc}
Let $\mathfrak q$ be a prime ideal of $\mathcal B$, and let $R\neq0$
satisfy $\Gauss{R}\le p\theta$ and
\[
 D^{I}R\in\mathfrak q\qquad\text{whenever }w(I)\le\theta .
\]
Then there is an irreducible $F\mid R$ such that, for every monomial
$a\in\operatorname{supp}F$,
\begin{equation}\label{eq:primedescent}
 D^{I}F\in\mathfrak q\qquad
 \text{whenever }w(I)\le\frac{\Gauss{a}}p .
\end{equation}
The threshold therefore depends on the monomial $a$; it is not a single
uniform threshold $\theta/p$.
\end{lemma}

\begin{proof}
Assume, for contradiction, that no irreducible divisor of $R$ has the
stated property.  For a nonzero divisor $x\mid R$, consider the assertion
$P(x)$: there are $I$ and $a\in\operatorname{supp}x$ such that
\[
 D^{I}x\notin\mathfrak q,\qquad
 w(I)\le\frac{\Gauss{a}}p .
\]
Our assumption gives $P(f)$ for every irreducible $f\mid R$.  It also
holds for every unit $x$, with $I=a=0$, since $\mathfrak q$ is proper.

We show that $P$ is multiplicative.  Reduce all Witt coefficient
operators modulo $\mathfrak q$ and collect the nonzero derivatives of $x$ into the
polynomial
\[
 \Delta_{\mathfrak q}(x)
 =\sum_{D^{I}x\notin\mathfrak q}(D^{I}x\bmod\mathfrak q)Y^I .
\]
The coefficient Leibniz formula and primeness of $\mathfrak q$ give
\[
 \Delta_{\mathfrak q}(fh)=
 \Delta_{\mathfrak q}(f)\Delta_{\mathfrak q}(h).
\]
Suppose $P(f)$ and
$P(h)$ are witnessed by $(I_1,a_1)$ and $(I_2,a_2)$.  In a product of two
polynomials, the maximal-weight monomial and the minimal-weight monomial
can be chosen without cancellation: among monomials of extremal weight,
take the lexicographically extremal exponent.  Consequently there are
\[
 I\in\operatorname{supp}\Delta_{\mathfrak q}(fh),
 \qquad a\in\operatorname{supp}(fh)
\]
with
\[
 w(I)\le w(I_1)+w(I_2),\qquad
 \Gauss{a_1}+\Gauss{a_2}\le\Gauss{a}.
\]
It follows that
\[
 w(I)\le\frac{\Gauss{a_1}+\Gauss{a_2}}p
 \le\frac{\Gauss{a}}p,
\]
so $P(fh)$ holds.  Induction on a factorization into irreducibles now
proves $P(R)$.

Let $(I,a)$ witness $P(R)$.  Since $a\in\operatorname{supp}R$ and
$\Gauss R\le p\theta$, we obtain
$w(I)\le\Gauss a/p\le\theta$.  But then the hypothesis of the lemma
forces $D^IR\in\mathfrak q$, contrary to $P(R)$.
\end{proof}

\begin{lemma}[algebraic dependence reduces a filtration]\label{lem:filtereddependence}
Let $K$ be an infinite field, let $L/K$ be a field extension, and let
$A$ be a commutative $L$-algebra.  Suppose that every $t+1$ elements of
$A$ are algebraically dependent over $L$.  Let $V\subseteq A$ be a
finite-dimensional $K$-subspace and let $\pi:A\to Y$ be a $K$-linear map
with $\dim_K\pi(V)\le t$.  Put $W=\operatorname{span}_L V$.  There are a
$K$-subspace $V'\subseteq V$ and an integer $s\ge0$ such that
\[
 \dim_KV'\le t,\qquad \pi(V')=\pi(V),
\]
and, with $W'=\operatorname{span}_LV'$,
\begin{equation}\label{eq:filteredreduction}
 W^{s+1}\subseteq W'W^s+\sum_{0\le j\le s}W^j .
\end{equation}
Here $W^0=L\cdot1$, and products and sums are taken inside $A$.
\end{lemma}

\begin{proof}
We first prove a one-step statement with $L\cdot1+W$ in place of $W$.
Suppose $\dim_KV>t$.  Since $\dim_K\pi(V)\le t$, there is a nonzero
$u\in V\cap\ker\pi$.  Choose a $K$-basis $v_1,\dots,v_N$ of $V$.  Because
$N>t$, these basis elements satisfy a nonzero polynomial relation
$G(v_1,\dots,v_N)=0$ over $L$.  Write $n+1=\deg G$ and let $F$ be the
degree-$(n+1)$ homogeneous component of $G$; then $F\ne0$.

Let $u=\sum_i c_iv_i$.  The product of $F$ and the nonzero linear form
$\sum_i c_iX_i$ is a nonzero polynomial.  Infinitude of $K$ therefore
gives $\xi_1,\dots,\xi_N\in K$ with
\[
 F(\xi)\ne0,\qquad \ell(u):=\sum_i c_i\xi_i\ne0,
\]
where $\ell(\sum_i d_iv_i)=\sum_i d_i\xi_i$.  Normalize
$u_0=\ell(u)^{-1}u$, so $\ell(u_0)=1$ and $\pi(u_0)=0$, and put
$V_1=V\cap\ker\ell$.  The formula
$y=(y-\ell(y)u_0)+\ell(y)u_0$ shows that $\dim V_1=\dim V-1$ and
$\pi(V_1)=\pi(V)$.

Set $W_1=\operatorname{span}_LV_1$.  For every $i$,
$v_i-\xi_iu_0\in W_1$.  Telescoping a product of $n+1$ factors gives
\[
 \prod_{i\in I}v_i-\Bigl(\prod_{i\in I}\xi_i\Bigr)u_0^{n+1}
 \in(L\cdot1+W_1)(L\cdot1+W)^n
\]
whenever $|I|=n+1$.  Applying this to all monomials of $G$ and using
$G(v)=0$ yields
\[
 F(\xi)u_0^{n+1}\in(L\cdot1+W_1)(L\cdot1+W)^n .
\]
Since $F(\xi)\ne0$, the same inclusion holds for $u_0^{n+1}$.  Combining
it with $W\subseteq W_1+Lu_0$ and expanding $(W_1+Lu_0)^{n+1}$ proves
\[
 (L\cdot1+W)^{n+1}\subseteq
 (L\cdot1+W_1)(L\cdot1+W)^n .
\]
If $\dim V\le t$, this inclusion is trivial with $V_1=V$ and $n=0$.

Iterate the construction until the dimension is at most $t$.  If two
successive inclusions have exponents $a$ and $b$, then induction on $j$
gives
$(L\cdot1+W)^{a+j}\subseteq(L\cdot1+W_1)^j(L\cdot1+W)^a$; substituting
the second inclusion at $j=b+1$ composes them with exponent $a+b$.  Thus
we obtain $V'$ and $s$ with
\[
 (L\cdot1+W)^{s+1}\subseteq
 (L\cdot1+W')(L\cdot1+W)^s .
\]
Finally, a term of $W^{s+1}$ either uses the factor $W'$ on the left, or
uses $L\cdot1$ there.  In the second case its total $W$-degree is at most
$s$; in the first, expanding the right-hand factor gives either
$W'W^s$ or a term of degree at most $s$.  This proves
\eqref{eq:filteredreduction}.
\end{proof}

\begin{lemma}[the box generators]\label{lem:boxgenerators}
Let $K$ be infinite, let $L/K$ be a field extension, and let $U$ be a
finite-dimensional $K$-subspace of $L[x_v:v\in\phi]$, with $\phi$ finite.
Let $a_v>0$ be integers and define
\[
 V=\operatorname{span}_K\{x_v^{a_v}:v\in\phi\}+ZU
 \subseteq L[x_v:v\in\phi][Z].
\]
There are $f_0\in U$, $h_v\in U$, and $s\ge0$ such that, for
$W=\operatorname{span}_LV$ and
\[
 W'=\operatorname{span}_L\{Zf_0,\ x_v^{a_v}+Zh_v:v\in\phi\},
\]
the inclusion \eqref{eq:filteredreduction} holds.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:filtereddependence} to the coefficient-of-$Z^0$
map $\pi$, with $t=|\phi|+1$.  The polynomial ring
$L[x_v:v\in\phi][Z]$ has transcendence degree $|\phi|+1$ over $L$, so any
$|\phi|+2$ elements are algebraically dependent: an algebraically
independent family cannot have cardinality exceeding the transcendence
degree.  Moreover, the monomials $x_v^{a_v}$ are linearly independent,
so $\dim\pi(V)=|\phi|\le t$.

Because $\pi(V')=\pi(V)$, choose $q_v\in V'$ with
$\pi(q_v)=x_v^{a_v}$.  Membership in $V$ gives
$q_v=x_v^{a_v}+Zh_v$ for some $h_v\in U$.  The rank--nullity formula
shows that $\ker(\pi|_{V'})$ has dimension at most one.  Choose a
generator of this kernel (zero if the kernel is zero).  Its constant
$Z$-term vanishes, so it has the form $Zf_0$ with $f_0\in U$.  For any
$y\in V'$, subtracting the linear combination of the $q_v$ having the
same constant $Z$-term lands in this kernel.  Hence $V'$ is contained in
the $K$-span of $Zf_0$ and the $q_v$.  Taking $L$-spans and substituting
into \eqref{eq:filteredreduction} proves the claim.
\end{proof}

\begin{proposition}[the localized monic relation]\label{prop:localizedmonic}
Let $K$ be an infinite field and write
$\mathcal B=K[X_s:s\in S][X_v:v\in\phi]$, with $\phi$ finite.  Give $X_v$
a positive integer weight $u_v$, and let
$\tau$ be the localized Witt shift \eqref{eq:shiftdef} in the
$\phi$-variables.  Let $U$ be a finite-dimensional $K$-subspace of
$\mathcal B$ whose ideal contains a nonzero polynomial in the
$S$-variables alone.  Suppose $a_vu_v=g>0$ for every $v$.  Then there are
$f_0\in U$, $h_v\in U$, and a polynomial $M(Z)$ over $\mathcal B$ such
that
\begin{equation}\label{eq:localizedmonic}
 M(Z)\in\Bigl(Z\tau(f_0),\ Y_v^{a_v}+Z\tau(h_v):v\in\phi\Bigr),
\end{equation}
and $\operatorname{lc}(M)$ is a nonzero polynomial in the $S$-variables
alone.
\end{proposition}

\begin{proof}
Put $L=\operatorname{Frac}K[X_s:s\in S]$ and $O=L[x_v:v\in\phi]$.
Localizing only the $S$-variables identifies the image of $\mathcal B$
with a subring of $O$.  The shift extends canonically to
\[
 \tau_L:O\longrightarrow O[y_v:v\in\phi],
\]
because it fixes every variable localized at $S$.  Extend it to
$\Psi:O[Z]\to O[y,Z]$ by $\Psi(Z)=Z$.  Apply
Lemma~\ref{lem:boxgenerators} to the image of $U$ in $O$, retaining the
names $f_0,h_v$ for their representatives in $U$.  In $O[y,Z]$, put
\[
 \mathscr Z=\operatorname{span}_O\{Z\tau_L(u):u\in U\},\qquad
 I=\bigl(Z\tau_L(f_0),\ y_v^{a_v}+Z\tau_L(h_v):v\in\phi\bigr).
\]
Define an exhaustive-looking filtration, whose exhaustiveness will be
proved below, by
\begin{equation}\label{eq:weightfiltration}
 \mathcal F_r=\sum_{\substack{\beta,e\\\operatorname{wt}(\beta)+eg\le r}}
 y^\beta\mathscr Z^e ,
\end{equation}
where $\operatorname{wt}(\beta)=\sum_v\beta_vu_v$ and $\mathscr Z^0=O$.  Multiplication
of the two defining summands proves
$\mathcal F_r\mathcal F_{r'}\subseteq\mathcal F_{r+r'}$.

Let $T$ be the $O$-span of the image under $\Psi$ of the space $V$ in
Lemma~\ref{lem:boxgenerators}.  Its generators are
$\tau_L(x_v)^{a_v}$ and $Z\tau_L(u)$, so the total-weight property in
Lemma~\ref{lem:shift} gives
\begin{equation}\label{eq:Tfiltration}
 T^n\subseteq\mathcal F_{ng}\qquad(n\ge0).
\end{equation}
We need the elementary power consequence of the leading-term property.
If $q-y_v$ has $y$-weight at most $u_v-1$ and $q$ has weight at most
$u_v$, then expanding $q^a=((q-y_v)+y_v)^a$ shows that
$q^a-y_v^a$ has weight at most $au_v-1$.  Applying this to
$q=\tau_L(x_v)$ and $a=a_v$ proves that
$\tau_L(x_v)^{a_v}-y_v^{a_v}$ has $y$-weight at most $g-1$.
Consequently, applying $\Psi$ to the conclusion of
Lemma~\ref{lem:boxgenerators} gives
\[
 T^{s+1}\subseteq(I+\mathcal F_{g-1})T^s+
 \sum_{j\le s}T^j
 \subseteq I+\mathcal F_{(s+1)g-1}.
\]
If $W_0=\operatorname{span}_O\{y_v^{a_v}:v\in\phi\}+\mathscr Z$, then
$W_0\subseteq T+\mathcal F_{g-1}$ and $W_0^n\subseteq\mathcal F_{ng}$.
Expanding $(T+\mathcal F_{g-1})^{s+1}$ and using
\eqref{eq:Tfiltration} therefore yields the decisive inclusion
\begin{equation}\label{eq:highpower}
 W_0^{s+1}\subseteq I+\mathcal F_{(s+1)g-1}.
\end{equation}

We next reduce every filtration stage modulo $I$ to a fixed stage.  Set
\[
 N=sg+\sum_{v\in\phi}(a_v-1)u_v .
\]
We claim that $\mathcal F_r\subseteq I+\mathcal F_N$ for every $r$.  This
is clear for $r\le N$.  For $r>N$, it suffices to consider a generator
$y^\beta\mathscr Z^e$ with $\operatorname{wt}(\beta)+eg=r$.  Divide
$\beta_v=q_va_v+\rho_v$, $0\le\rho_v<a_v$.  If $c=e+\sum_vq_v$, then
\[
 \operatorname{wt}(\beta)=\operatorname{wt}(\rho)+\Bigl(\sum_vq_v\Bigr)g,
 \qquad \operatorname{wt}(\rho)\le\sum_v(a_v-1)u_v,
\]
and $r>N$ implies $c\ge s+1$.  Thus
$y^\beta\mathscr Z^e\subseteq y^\rho W_0^c$.  Splitting
$W_0^c=W_0^{s+1}W_0^{c-s-1}$, using \eqref{eq:highpower}, and multiplying
by $y^\rho$ gives
\[
 y^\beta\mathscr Z^e\subseteq I+\mathcal F_{r-1}.
\]
Strong induction on $r$ proves the claim.

The filtration is exhaustive.  Indeed, after localization the ideal of
$U$ is the unit ideal, so write $1=\sum_jc_ju_j$ with $c_j\in O$ and
$u_j\in U$.  Then
\[
 Z=\sum_j\tau_L(c_j)\,Z\tau_L(u_j).
\]
Each $\tau_L(c_j)$ belongs to some $\mathcal F_{r_j}$ by the total-weight
property, while $Z\tau_L(u_j)\subseteq\mathcal F_g$; hence $Z$ belongs to
a fixed $\mathcal F_{r_0}$.  Since $O\subseteq\mathcal F_0$ and
$y_v\in\mathcal F_{u_v}$, multiplicativity now shows that every element
of $O[y,Z]$ lies in some filtration stage.

Moreover $\mathcal F_N$ is a finitely generated $O$-module: positivity of
$u_v$ and $g$ bounds the total $y$-degree and the exponent $e$ in every
summand of \eqref{eq:weightfiltration}, and $\mathscr Z$ is finitely
generated.  It follows that $O[y,Z]/I$ is a finite $O$-module.  The class
of $Z$ is therefore integral over $O$.  A monic polynomial annihilating
this class gives a monic $p(Z)\in O[Z]$ whose image in $O[y,Z]$ lies in
$I$.

Finally clear denominators.  The ideal $I$ is generated by images of the
displayed generators in \eqref{eq:localizedmonic}.  A common nonzero
denominator $d\in K[X_s:s\in S]$ for the finitely many coefficients in a
representation of $p$ gives $M(Z)\in\mathcal B[Z]$ satisfying
\eqref{eq:localizedmonic} and $\bar M=d\,p$, where $\bar M$ is the image
of $M$ after localization.  Injectivity of the localization map on
$\mathcal B[Z]$ identifies $M$ with the element of the original ideal.
Since $p$ is monic, $\operatorname{lc}(\bar M)=d$; injectivity also gives
$\operatorname{lc}(M)=d$.  Thus the leading coefficient is nonzero and
supported exactly on the $S$-variables.
\end{proof}

\begin{lemma}[base step]\label{lem:basestep}
Work with unit direction weights and fixed depth $m+1$.  Let $S$ be
downward closed and have finite complement of cardinality
$k=|S^{c}|$, and let $c,\gamma,\delta,e$ be nonnegative integers.  Suppose
$\Gauss{Q}\le\gamma$, that $\mathcal I_{c}(Q)$
contains a nonzero element supported on $S$, and that
$0<\delta\le\gamma$ and $\gamma+1\le e\delta$.  Then there exist
$\rho\ge1$ and $R\neq0$ supported on $S$ such that
\[
R\in\mathcal I_{c+\delta}(Q)^{\rho},
\qquad
\Gauss{R}\ \le\ \gamma\cdot k!\cdot e^{k}\cdot\rho .
\]
\end{lemma}

\begin{proof}
We first describe the norm elimination in a weight-independent notation.
Let $\phi=S^{c}$, let $U$ be a finite-dimensional $K$-subspace of
$\mathcal B$, and let $\tau$ be the shift \eqref{eq:shiftdef}.  After
multiplying the weights on $\phi$ by a common denominator, assume that
they are positive integers $u_v$.  Assume that all elements of $U$ have
weight at most $\gamma_0$, and that positive integers $a_v$ and $g$
satisfy $a_vu_v=g$ for $v\in\phi$, with $\gamma_0<g$.  Assume also that
the ideal generated by $U$ contains a nonzero polynomial in the
$S$-variables alone.  Proposition~\ref{prop:localizedmonic} supplies
$f_0\in U$, elements $h_v\in U$, and a polynomial $M(Z)$ whose leading
coefficient is nonzero and supported on $S$, such that, with
$g_0=Z\tau(f_0)$ and $G_v=Y_v^{a_v}+Z\tau(h_v)$,
\begin{equation}\label{eq:algdep}
M(Z)\in(g_0,G_v:v\in\phi).
\end{equation}
The monic relation before clearing denominators is essential here: it is
what makes the leading coefficient of $M$ a denominator in the
$S$-variables, rather than an arbitrary polynomial involving $\phi$.

Let $\mathfrak a=(G_v:v\in\phi)$ and write
\[
\mathcal A=(K[Y_v:v\in\phi]\otimes_K\mathcal B)[Z]/\mathfrak a .
\]
Division by the monic polynomials $G_v$, successively in the
$Y_v$-variables, shows that the classes of
\[
Y^{\eta},\qquad 0\le\eta_v<a_v,
\]
form a basis $\mathfrak B$ of $\mathcal A$ over $\mathcal B[Z]$.  The
division decreases the leading $Y$-weight at every step, so the weighted
remainder of an element of weight at most $b$ still has weight at most
$b$.  Let $N$ be the norm of multiplication by $g_0$ on $\mathcal A$.
Taking norms in \eqref{eq:algdep} gives
\[
M(Z)^{A}=\operatorname{Norm}(q)\,N,
\qquad A=\prod_{v\in\phi}a_v ,
\]
for some $q$.  Comparing leading coefficients proves that
$R:=\operatorname{lc}(N)$ is nonzero and divides a power of
$\operatorname{lc}(M)$; consequently $R$ is supported on $S$.

Now let $J$ be an ideal of $\mathcal B$ and suppose
$D^{\beta}Q'\in J$ whenever $Q'\in U$ and $\Gauss{\beta}\le\delta_0$ in
the scaled weights.  Let $\widetilde J$ be the ideal in the shifted ring
consisting of elements all of whose coefficients of $Y^{\beta}$ with
$\Gauss{\beta}\le\delta_0$ lie in $J$; coefficients of higher
$Y^{\beta}$-weight are unrestricted.  This is an ideal because weights
are nonnegative and additive along the antidiagonal in a product.  By
Lemma~\ref{lem:shift}, both $g_0$ and all $G_v$ belong to $\widetilde J$.
If $r_\eta$ is the normal form of $g_0Y^{\eta}$, then every coefficient
$r_{\eta,\eta'}$ with $\Gauss{\eta'}\le\delta_0$ lies in $J$.  The norm $N$
is the determinant of the matrix $(r_{\eta,\eta'})$ in the basis
$\mathfrak B$.  Since $\delta_0<g=a_vu_v$, every exponent $\beta$ with
$\Gauss\beta\le\delta_0$ satisfies $\beta_v<a_v$ and hence already occurs
among the box exponents.  Thus, if
\[
\rho:=\#\{\beta\in\NN^{(\phi)}:\Gauss{\beta}\le\delta_0\},
\]
every permutation has exactly $\rho$ output indices $\eta'$ of weight at
most $\delta_0$: a permutation merely reindexes these output indices.  In
each permutation product, those $\rho$ factors belong to $J$, which proves
$N\in\widetilde J^{\rho}$ and $R\in J^{\rho}$.  In the application
$\delta_0>0$, so $\rho\ge1$.

For the weight estimate, the normal-form bound for the entry in column
$\eta$ and row $\eta'$ can be written
\[
 \Gauss{r_{\eta,\eta'}}+\Gauss{\eta'}\le\gamma_0+\Gauss{\eta}.
\]
In a permutation product the sum of the row weights equals the sum of the
column weights.  These two sums therefore cancel, leaving weight at most
$\gamma_0A$ for every coefficient of the determinant, where
$A=\prod_{v\in\phi}a_v$.  Extraction of the leading $Z$-coefficient gives
$\Gauss{R}\le\gamma_0A$ in the scaled weight.

We apply this to
$U=\operatorname{span}_K\{D^IQ:w(I)\le c\}$ and
$J=\mathcal I_{c+\delta}(Q)$.  Multiply all weights by $p^{m}$, so that
the index $(d,j)$ has integer weight $u_{(d,j)}=p^j$, and set
\[
 \gamma_0=\gamma p^m,\qquad \delta_0=\delta p^m,\qquad
 g=(\gamma+1)p^{m},\qquad
 a_{(d,j)}=(\gamma+1)p^{m-j}.
\]
Then $a_vu_v=g$, $\gamma_0<g$, $\delta_0<g$, and $g\le e\delta_0$.
Lemma~\ref{lem:shift} shows that the required low-coefficient condition
is precisely membership in $\mathcal I_{c+\delta}(Q)$: if $Q'\in U$ and
$\Gauss\beta\le\delta_0$, then $D^\beta Q'$ is a derivative of $Q$ of
weight at most $c+\delta$.  Thus the preceding paragraphs give
$R\neq0$ supported on $S$, $R\in J^{\rho}$, and, after dividing the
scaled weight bound by $p^m$,
\[
 \Gauss{R}\le\gamma\prod_v a_v .
\]

It remains to estimate $\prod_v a_v$.  Write $u_v=p^j$ and
$T=\delta p^{m}>0$.  The unit cubes based at the integral points counted
by $\rho$ cover the simplex
$\{x\in\RR_{\ge0}^{\phi}:\sum_vu_vx_v\le T\}$.  Comparing volumes gives
\begin{equation}\label{eq:weightedbox}
\frac{T^{k}}{k!\prod_{v\in\phi}u_v}\le \rho,
\qquad\text{hence}\qquad
T^{k}\le \rho\,k!\prod_{v\in\phi}u_v .
\end{equation}
Since $a_vu_v=g=(\gamma+1)p^{m}\le eT$, multiplication of
\eqref{eq:weightedbox} by $\prod_v a_v$ yields
\[
T^{k}\prod_v a_v\le \rho k!\prod_v(a_vu_v)
 =\rho k!g^{k}\le \rho k!e^{k}T^{k}.
\]
Cancelling $T^k$ gives
\[
\prod_{v\in\phi}a_v\le k!\,e^{k}\rho .
\]
Substitution into $\Gauss{R}\le\gamma\prod_v a_v$ completes the proof.
\end{proof}

\begin{lemma}[ideal power implies vanishing]\label{lem:idealvanish}
Let $\mathfrak q$ be an ideal containing $\mathcal I_{c+\delta}(Q)$, and
let $R\in\mathcal I_{c}(Q)^{\rho}$ with $\rho\ge1$. Then
\[
D^{I}R\in\mathfrak q\qquad\text{for all }I\text{ with }w(I)\le\rho\delta .
\]
\end{lemma}

\begin{proof}
For every $A\in\mathcal I_c(Q)$ and every $J$ with $w(J)\le\delta$,
$D^JA\in\mathcal I_{c+\delta}(Q)\subseteq\mathfrak q$.  Thus $A$ has
vanishing order $\delta$ relative to $\mathfrak q$.  The coefficient Leibniz
formula shows that vanishing orders add under multiplication: if
$w(I)\le s+t$, every term in $D^I(AB)$ has either its $A$-derivative of
weight at most $s$ or its $B$-derivative of weight at most $t$.  Addition
is immediate, so induction on the number of factors proves that every
element of $\mathcal I_c(Q)^\rho$ has vanishing order $\rho\delta$.
\end{proof}

\begin{lemma}[two-generator support elimination]\label{lem:twogenerator}
Let $F,G$ be polynomials supported on a finite set $S$, with $F$
irreducible and $F\nmid G$.  For any index $y$, the ideal $(F,G)$
contains a nonzero polynomial supported on $S\setminus\{y\}$.
\end{lemma}

\begin{proof}
If $y\notin S$, then $G$ itself works; note that $G\ne0$, since
otherwise $F\mid G$.  Assume now that $y\in S$.  After discarding unused
variables, write
\[
 A=K[X_s:s\in S\setminus\{y\}],\qquad
 R=A[X_y],
\]
so $F,G\in R$.  The quotient $D=R/(F)$ is a domain because $F$ is
irreducible.  Let $x$ and $\alpha$ be the classes of $X_y$ and $G$ in
$D$; then $\alpha\ne0$ because $F\nmid G$.  Viewing $F$ as a nonzero
polynomial in $A[X_y]$ shows that $x$ is algebraic over $A$.  Since
$\alpha\in A[x]$, it too is algebraic over $A$.

Choose a nonzero polynomial $P(T)\in A[T]$ of least degree with
$P(\alpha)=0$, and write $P(T)=r+TQ(T)$.  If $r=0$, then
$\alpha Q(\alpha)=0$.  Since $D$ is a domain and $\alpha\ne0$, this
would give $Q(\alpha)=0$ with $\deg Q<\deg P$, a contradiction.  Thus
$r\ne0$.  Evaluation at $\alpha$ gives $r=-\alpha Q(\alpha)$ in $D$.
Lifting this equation to $R$ gives $A_0,B_0\in R$ with
\[
 r=A_0G+B_0F .
\]
The left side is the desired nonzero element of $A$, supported on
$S\setminus\{y\}$.
\end{proof}

\begin{lemma}[a level-zero direction survives]\label{lem:survives}
Let $F\in\mathcal B$ be irreducible.  There are a direction $d$ and a
level-zero index $v=(d,0)$ such that $D_vF\ne0$.
\end{lemma}

\begin{proof}
Suppose, on the contrary, that $\delta_{d,0}F=0$ for every $d$.  By
\eqref{eq:wittppower},
\[
 \delta_{d,j}F=\delta_{d,0}^{\,p^j}F=0
\]
for every coordinate $(d,j)$.  Fix a direction $d$.  We prove by downward
induction on $j$ that $\partial F/\partial X_{(d,j)}=0$.  In the chain
formula \eqref{eq:wittchain} for $v=(d,j)$, the term $u=v$ is exactly
$\partial F/\partial X_v$.  Terms in other directions vanish by
\eqref{eq:wittriangular}; terms with lower level in direction $d$ vanish
for the same reason; and terms with higher level vanish by the induction
hypothesis.  Thus the displayed partial derivative is zero.

Consequently every ordinary partial derivative of $F$ vanishes.  If
$a\in\operatorname{supp}F$, the coefficient of $X^{a-\mathbf1_\beta}$ in
$\partial F/\partial X_\beta$ is $a_\beta$ times the coefficient of
$X^a$ in $F$.  Hence $p\mid a_\beta$ for every $\beta$.  Since
$\FF=\bar\FF_p$ is perfect, choose a $p$-th root of every coefficient and
divide every exponent by $p$.  The resulting polynomial $G$ satisfies
$F=G^p$ by the freshman's-dream formula.  This contradicts irreducibility,
because $p\ge2$.
\end{proof}

\begin{lemma}[support preservation]\label{lem:derivsupport}
If $S$ is downward closed and $F$ is supported on $S$, then every $D^IF$
is supported on $S$.
\end{lemma}

\begin{proof}
For $v\in S$, the Witt addition coordinates $(\mathsf x+\mathsf y)_v$ use
only $X_u$ and $Y_u$ with $u$ in the same direction and with level at most
that of $v$.  Downward closure puts all the corresponding $X_u$ in the
subalgebra generated by the $S$-variables.  Thus $\Theta(F)$ lies in that
subalgebra after extension by the $Y$'s, and each of its coefficients does
too.
\end{proof}

\begin{lemma}[removal of one direction]\label{lem:removal}
Work with unit direction weights and fixed depth $m+1$.  Let $S$ be
downward closed, let $y\in S$ have nonzero level, and suppose
$\Gauss Q\le\gamma$, $0<\delta\le\gamma$, and $\gamma+1\le e\delta$.
Assume also, with $k=|S^c|$,
\begin{equation}\label{eq:removalprime}
 k!\,e^{k+1}\le p .
\end{equation}
If $\mathcal I_c(Q)$ contains a nonzero element supported on $S$, then
$\mathcal I_{c+2\delta}(Q)$ contains a nonzero element supported on
$S\setminus\{y\}$.
\end{lemma}

\begin{proof}
Let $M$ be the multiplicative set of nonzero polynomials supported on
$S\setminus\{y\}$.  Assume that the conclusion is false.  Then
$\mathcal I_{c+2\delta}(Q)$ is disjoint from $M$.  Zorn's lemma, applied
to ideals containing this ideal and disjoint from $M$, gives a prime ideal
$\mathfrak q$ containing $\mathcal I_{c+2\delta}(Q)$ and disjoint from
$M$: a maximal such ideal is prime because, if $ab\in\mathfrak q$ but
$a,b\notin\mathfrak q$, nonzero elements of $M$ in the two strictly larger
ideals can be multiplied to give an element of $M\cap\mathfrak q$.

By the base step (Lemma~\ref{lem:basestep}) there are $\rho\ge1$ and
$R\ne0$, supported on $S$, such that
\begin{equation}\label{eq:removalR}
 R\in\mathcal I_{c+\delta}(Q)^\rho,
 \qquad \Gauss R\le\gamma k!e^k\rho .
\end{equation}
Ideal-power vanishing (Lemma~\ref{lem:idealvanish}) gives
\begin{equation}\label{eq:removalvanishing}
 D^IR\in\mathfrak q\qquad(w(I)\le\rho\delta).
\end{equation}
Moreover $\gamma+1\le e\delta$ and \eqref{eq:removalprime} imply
\[
 \gamma k!e^k\le \delta k!e^{k+1}\le p\delta,
\]
so $\Gauss R\le p\rho\delta$.  Prime descent
(Lemma~\ref{lem:primedesc}) now produces an irreducible divisor $F\mid R$
such that, for every $a\in\operatorname{supp}F$,
\begin{equation}\label{eq:Fvanishing}
 D^IF\in\mathfrak q\qquad
 \bigl(w(I)\le\Gauss a/p\bigr).
\end{equation}
Since $F\mid R$, $F$ is supported on $S$.  Taking $I=0$ in
\eqref{eq:Fvanishing} gives $F\in\mathfrak q$.  If $F$ were supported on
$S\setminus\{y\}$, it would belong to $M\cap\mathfrak q$; hence there is
$a\in\operatorname{supp}F$ with $a_y\ne0$.

Lemma~\ref{lem:survives} gives a level-zero $v$ for which
\[
 G:=D_vF\ne0.
\]
Write $y=(d,j)$ with $j\ge1$.  In depth $m+1$,
\[
 p\,w(v)=p\cdot p^{-m}=p^{1-m}\le p^{j-m}=w(y)\le\Gauss a,
\]
where the last inequality uses $a_y\ne0$.  Thus $w(v)\le\Gauss a/p$, and
\eqref{eq:Fvanishing} gives $G\in\mathfrak q$.  Lemma
\ref{lem:derivsupport} shows that $G$ is supported on $S$.

We next prove $F\nmid G$.  Let $W=\Gauss F$.  By the exact support-weight
identity \eqref{eq:wittsupport}, every monomial of $G=D_vF$ has weight at
most $W-w(v)<W$.  If $G=FH$ with $H\ne0$, the maximal-weight homogeneous
components of $F$ and $H$ have nonzero product, so
$\Gauss G=W+\Gauss H\ge W$, a contradiction.  (If $H=0$, then $G=0$,
also impossible.)

Finally, two-generator support elimination
(Lemma~\ref{lem:twogenerator}) applied to $F,G$ gives a nonzero polynomial
in $(F,G)$ supported on $S\setminus\{y\}$.  Both $F$ and $G$ lie in
$\mathfrak q$, so this polynomial lies in $M\cap\mathfrak q$, contrary to
the construction of $\mathfrak q$.
\end{proof}

\begin{lemma}[$rm$-step composition]\label{lem:rmfold}
Work with unit direction weights, $r$ directions, and fixed depth $m+1$.
Suppose $Q\neq0$ has weight at most $\gamma$, that
$0<\delta\le\gamma$ and $\gamma+1\le e\delta$, and that
\begin{equation}\label{eq:rmprime}
 (rm)!\,e^{rm}\le p .
\end{equation}
There exist $\rho\ge1$ and $R\neq0$ such that
\begin{enumerate}[label=(\roman*)]
\item $R$ is supported on the level-zero indices $\{(d,0):1\le d\le r\}$;
\item $R\in\mathcal I_{(2rm+1)\delta}(Q)^{\rho}$;
\item $\Gauss{R}\le\gamma\cdot(rm)!\cdot e^{rm}\cdot\rho$.
\end{enumerate}
\end{lemma}

\begin{proof}
Start with $S_0$ equal to the full index set and $c_0=0$.  Since $D^0Q=Q$,
the ideal $\mathcal I_0(Q)$ contains $Q$, a nonzero polynomial supported
on $S_0$.  There are exactly $rm$ indices of positive level.

Suppose after $t<rm$ steps we have a downward closed $S_t$ containing all
level-zero indices, exactly $rm-t$ positive-level indices, and a nonzero
element of $\mathcal I_{2t\delta}(Q)$ supported on $S_t$.  Choose
$y\in S_t$ of maximal level among its positive-level indices.  Then
$S_t\setminus\{y\}$ is again downward closed: a predecessor of $y$ cannot
be the unique maximal remaining positive-level index unless it is $y$
itself.  If $k=|S_t^c|=t$, then
\[
 k!e^{k+1}\le (rm)!e^{rm}\le p
\]
by \eqref{eq:rmprime}.  Lemma~\ref{lem:removal} therefore gives a nonzero
element of $\mathcal I_{2(t+1)\delta}(Q)$ supported on
$S_{t+1}=S_t\setminus\{y\}$.

After $rm$ steps, $S_{rm}$ is exactly the level-zero set and we have a
nonzero element of $\mathcal I_{2rm\delta}(Q)$ supported there.  Apply the
base step once more, with $c=2rm\delta$ and with this level-zero set as
$S$.  Its complement has cardinality $rm$, and \eqref{eq:rmprime} is the
required prime hypothesis in the subsequent applications only; the base
step itself needs no further hypothesis.  It gives $\rho\ge1$ and $R\ne0$
supported on level zero with
\[
 R\in\mathcal I_{2rm\delta+\delta}(Q)^\rho,
 \qquad \Gauss R\le\gamma(rm)!e^{rm}\rho .
\]
Since $2rm\delta+\delta=(2rm+1)\delta$, this is the assertion.
\end{proof}

\begin{lemma}[finite reduction of ideal powers]\label{lem:idealreduction}
Let $J$ be an ideal in a polynomial ring in $d$ variables over an
infinite field $K$.  There are $g_0,\dots,g_d\in J$ and an integer
$s\ge0$ such that
\[
 J^{s+j}\subseteq(g_0,\dots,g_d)^j\qquad(j\ge0).
\]
\end{lemma}

\begin{proof}
By Hilbert's basis theorem, $J$ is generated by a finite set.  Let $U$
be its $K$-span.  Then $J^n$ is contained in the ideal generated by the
$K$-submodule $U^n$.  Apply Lemma~\ref{lem:filtereddependence} with
$L=K$, $A=K[X_1,\dots,X_d,Z]$, $V=ZU$, $\pi=0$, and $t=d+1$.  The
transcendence-degree condition holds in $A$.  Since $V'\subseteq V$, we
can write $V'=ZU'$ for a $K$-subspace $U'\subseteq U$ of dimension at
most $d+1$.

Compare coefficients of $Z^{s+1}$ in
\eqref{eq:filteredreduction}.  The lower-order sum has no such
coefficient, so
$U^{s+1}\subseteq U'U^s$.  Induction on $j$ then gives
\begin{equation}\label{eq:Upower}
 U^{s+j}\subseteq(U')^jU^s .
\end{equation}
Choose a $K$-basis of $U'$, pad it by zeros if necessary, and call the
resulting at most $d+1$ elements $g_0,\dots,g_d$.  They belong to $J$.
Taking ideals in \eqref{eq:Upower}, the factor $U^s$ is absorbed into
the ideal, proving the claim.
\end{proof}

\begin{lemma}[Frobenius slicing]\label{lem:frobeniusslice}
Let $K$ be algebraically closed of characteristic $p$, and let
$K[X_v:v\in\sigma]$ be a polynomial ring in $d=|\sigma|$ variables with
positive integer weights.  Suppose $P\ne0$ is supported on a set $S$,
$P\in J^\rho$ with $\rho>0$, and $\Gauss P\le c\rho$.  Then there is
$G\ne0$, still supported on $S$, such that
\[
 G\in J,\qquad \Gauss G\le(d+2)c .
\]
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:idealreduction} to $J$, obtaining
$g_0,\dots,g_d$ and $s$.  Put
\[
 q=p^{s+\rho},\qquad i=\left\lfloor\frac{(d+2)q}{\rho}\right\rfloor .
\]
Since $q>s+\rho$, division with remainder gives
\[
 i\rho\le(d+2)q<i\rho+\rho,
 \qquad s+(d+1)q\le i\rho .
\]
Consequently $P^i\in J^{s+(d+1)q}$.  The ideal-power reduction and the
pigeonhole identity
\[
 (g_0,\dots,g_d)^{(d+1)q}
 \subseteq(g_0^q,\dots,g_d^q)
\]
therefore give
\begin{equation}\label{eq:qpower}
 P^i=\sum_{j=0}^dA_jg_j^q .
\end{equation}

Let $r:K\to K$ be the inverse of the $q$-th power map on coefficients.
Applying $r$ coefficientwise to \eqref{eq:qpower} and using the
freshman's dream gives
\[
 F:=r_*(P^i)=\sum_{j=0}^dr_*(A_j)\,g_j^{(q)},
 \qquad g_j^{(q)}(X)=g_j(X^q).
\]
Coefficient extraction does not change exponents, so $F\ne0$ and its
support has weight at most $ic\rho$.  Choose an exponent $m$ in its
support and write $m=\beta+qa_0$, where $0\le\beta_v<q$ for every $v$.
Define the slice $\operatorname{sl}_\beta$ by keeping exactly the
monomials with exponents $\beta+qa$.  It is nonzero on $F$, since its
coefficient at $a_0$ is the original coefficient at $m$.

If $0\le\beta_v<q$, the convolution formula for exponents shows
\[
 \operatorname{sl}_\beta\bigl(A\,g^{(q)}\bigr)
 =\operatorname{sl}_\beta(A)\,g .
\]
Hence
\[
 G:=\operatorname{sl}_\beta(F)
 =\sum_{j=0}^d\operatorname{sl}_\beta(r_*(A_j))g_j\in J .
\]
A variable occurring in $G$ occurs in $F$, hence in $P$; thus $G$ is
supported on $S$.  Finally, every retained exponent $\beta+qa$ lies in
the support of $P^i$, so
\[
 q\Gauss a\le\Gauss{\beta+qa}\le ic\rho\le(d+2)cq .
\]
Cancelling $q$ gives $\Gauss G\le(d+2)c$.
\end{proof}

For a polynomial $h\in\FF[X_1,\dots,X_r]$, define its level-zero
realization by
\begin{equation}\label{eq:realization}
 \mathscr H(h)=h\bigl(X_{(1,0)}^{p^m},\dots,X_{(r,0)}^{p^m}\bigr).
\end{equation}

\begin{lemma}[assembly of the low-weight element]\label{lem:assembly}
Let $G\neq0$ be supported on level zero and be weighted homogeneous of
weight $\gamma$.  Then there exist a multi-index $I$ with $w(I)\le r$
and a nonzero homogeneous $h\in\FF[X_1,\dots,X_r]$ of ordinary degree
$\delta\le\gamma$ such that
\begin{equation}\label{eq:assemblyelement}
 \mathscr H(h)=D^{I}G .
\end{equation}
This is an equality of elements of $\mathcal B$, not an equality of
operators.
\end{lemma}

\begin{proof}
Put $q=p^m$, and let $\bar a$ denote the componentwise residue modulo
$q$ of an exponent $a$.  Choose $\beta$ maximal, for the componentwise
partial order, among the residues $\{\bar a:a\in\operatorname{supp}G\}$.
Then $0\le\beta_v<q$, and $\beta$ is supported on level zero.

Let $\Theta(P)=\sum_J(D^JP)Y^J$ be the Witt shift.  Since $G$ is supported
on level zero, only the zero-coordinate Witt sums occur here, and these are
simply $X_{(d,0)}\mapsto X_{(d,0)}+Y_{(d,0)}$.  Thus the binomial and Lucas
calculations below are ordinary calculations in the level-zero variables;
no higher Witt coordinate is involved.  For a monomial
$X^a$, the part $X^{q\lfloor a/q\rfloor}$ has all exponents divisible by
$q$.  Since $\beta<q$, the coefficient of $Y^\beta$ in its shift can
contribute only through its constant term.  The remaining factor gives
\[
 [\,\Theta(X^a)\,]_\beta\ne0
 \quad\Longrightarrow\quad \beta\le\bar a .
\]
Maximality of $\beta$ then forces $\bar a=\beta$.  Conversely, when
$\bar a=\beta$, Lucas's theorem gives
$\binom{a}{\beta}\equiv\binom{\beta}{\beta}=1\pmod p$ at a chosen exponent
$a_0$ with residue $\beta$, and, more generally, the coefficient is a
nonzero scalar multiple of $X^{a-\beta}$ whenever $\beta\le\bar a$.
Therefore
\[
 D^\beta G=H:=
 \sum_{\substack{a\in\operatorname{supp}G\\\bar a=\beta}}
 c_aX^{a-\beta},
\]
and $H\ne0$: the coefficient at $a_0-\beta$ is $c_{a_0}$, where $a_0$
is a chosen exponent with residue $\beta$.  Every $a-\beta$ occurring
here is componentwise divisible by $q$, so $H=\mathscr H(h)$ for a
unique $h$, and $h\ne0$.

Because $G$ is weighted homogeneous, for every retained $a$,
\[
 \gamma=\Gauss a=\Gauss{a-\beta}+w(\beta).
\]
Under \eqref{eq:realization}, a monomial $X_{(l,0)}^{q}$ has weight
$1$.  Hence all monomials of $h$ have the same ordinary degree
$\delta=\gamma-w(\beta)\le\gamma$.  Finally, $\beta$ has at most $r$
nonzero coordinates, each satisfying $\beta_v<q=p^m$; since a level-zero
variable has weight $p^{-m}$, we obtain $w(\beta)\le r$.
\end{proof}

\subsection{The elimination theorem}\label{sec:a4}

For $r,N\ge1$ and $m\ge0$ define
\begin{equation}\label{eq:elim-const}
\Lambda(r,m,N)=\bigl(r(m+1)+2\bigr)\cdot N\cdot (rm)!\cdot (N+1)^{rm}.
\end{equation}

\begin{theorem}[algebraic elimination]\label{thm:elim}
Let $p$ be a prime, $r,N\ge1$ and $m\ge0$ integers with
$\Lambda(r,m,N)<p$, and
$Q\in\mathcal B$ a nonzero element in $r$ directions and $m+1$ levels, of
weight at most $N$. Then there exists a nonzero homogeneous polynomial
$h\in\FF[X_{1},\dots,X_{r}]$ of ordinary degree
\[
\deg h\ \le\ \Lambda(r,m,N)
\]
such that its level-zero realization \eqref{eq:realization} satisfies
\[
\mathscr H(h)\ \in\ \mathcal I_{\,2rm+1+r}(Q).
\]
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:rmfold} with $\delta=1$, $e=N+1$, and $\gamma=N$.  Since
\[
 (rm)!(N+1)^{rm}\le\Lambda(r,m,N)<p,
\]
Lemma~\ref{lem:rmfold} gives $\rho\ge1$ and a nonzero $R$ supported on
level zero such that
\[
 R\in J^\rho,\qquad J=\mathcal I_{2rm+1}(Q),\qquad
 \Gauss R\le N(rm)!(N+1)^{rm}\rho .
\]
Multiply all weights by $p^m$.  The new integer weight of $(d,j)$ is
$p^j$.  Lemma~\ref{lem:frobeniusslice}, with
\[
 d=r(m+1),\qquad c=N(rm)!(N+1)^{rm}p^m,
\]
gives a nonzero $G\in J$, supported on level zero, whose scaled weight
is at most $(d+2)c$.  Dividing by $p^m$ shows
\begin{equation}\label{eq:Gweight}
 \Gauss G\le (r(m+1)+2)N(rm)!(N+1)^{rm}
 =\Lambda(r,m,N).
\end{equation}

The ideal $J$ is graded by weight.  Indeed, the weight-$\eta$ component
of a generator $D^LQ$ is $D^L(Q_{\eta+w(L)})$, and hence belongs to $J$;
taking components in an arbitrary ideal-linear combination proves the
claim.  Choose $a_0\in\operatorname{supp}G$ and let $G'$ be the
weight-$\Gauss{a_0}$ component of $G$.  Then $G'\ne0$, $G'\in J$, $G'$
is supported on level zero, and $G'$ is weighted homogeneous of weight
$\gamma_0=\Gauss{a_0}\le\Lambda(r,m,N)$.

Lemma~\ref{lem:assembly} gives $I$ with $w(I)\le r$ and a nonzero
homogeneous $h$ with
\[
 \deg h\le\gamma_0\le\Lambda(r,m,N),\qquad
 \mathscr H(h)=D^IG'.
\]
Since $G'\in\mathcal I_{2rm+1}(Q)$, differentiating its representing
ideal-linear combinations shows
$D^IG'\in\mathcal I_{2rm+1+w(I)}(Q)\subseteq
\mathcal I_{2rm+1+r}(Q)$.  This proves the theorem.
\end{proof}

\begin{remark}
The constant $\Lambda(r,m,N)$ is exactly the weight bound
\eqref{eq:Gweight}.  The exponent $\rho$ from the ideal power does not
need a separate estimate: it enters the Frobenius exponent
$q=p^{s+\rho}$ in Lemma~\ref{lem:frobeniusslice} and disappears when the
weight inequality is divided by $q$.
\end{remark}

\begin{corollary}[descent and explicit representation of the eliminant]
\label{cor:elimdescent}
Theorem~\ref{thm:elim} remains valid with $\FF$ replaced by any field $K$
of characteristic $p$.  Moreover, after putting $c=2rm+1+r$, one may choose
a finite representation
\begin{equation}\label{eq:elimexplicitrepresentation}
 \mathscr H(h)=\sum_iA_iD^{J_i}Q,\qquad
 w(J_i)\le c,\qquad \Gauss{A_i}\le\deg h\le\Lambda(r,m,N).
\end{equation}
All polynomials and coefficients in this representation are defined over $K$.
\end{corollary}

\begin{proof}
The proof of Theorem~\ref{thm:elim} uses only that the base field is
algebraically closed of characteristic $p$; we first apply it over an
algebraic closure $\bar K$.  Since $\mathscr H(h)$ is weighted homogeneous of
weight $\delta=\deg h$, retain in any ideal representation only the products
of total weight $\delta$.  Every weight is nonnegative, so the retained
coefficient of $D^IQ$ has weight at most $\delta$.  This gives a
representation of the form \eqref{eq:elimexplicitrepresentation} over
$\bar K$.

We now descend the finite system to $K$.  The possible exponents of $h$, of
the $A_i$, and the derivative exponents $J_i$ form finite sets under the
displayed weight bounds.  Collecting monomials in
\eqref{eq:elimexplicitrepresentation} gives an inhomogeneous linear system
in their coefficients, with one additional variable recording the common
homogeneous degree $\delta\le\Lambda(r,m,N)$; alternatively, run the same
argument separately for each of the finitely many $\delta$.  The matrix and
right-hand side have entries in $K$, because $Q$ is defined over $K$ and Witt
addition has universal integral coordinate polynomials.  Rank is invariant
under field extension.  Hence the equations have a solution over $K$.  If the
projection of this solution space to the coefficients of $h$ were zero over
$K$, rank invariance would make it zero over $\bar K$, contrary to the
solution with $h\ne0$.  Thus a solution over $K$ with $h\ne0$ exists.  The
homogeneity and weight constraints are linear and are preserved by this
descent.
\end{proof}

\section{Span and grid vanishing}\label{sec:span}

We now prove the vanishing propagation statement in the same Witt
coordinates.  Write
\[
 \mathcal B_{d,n}=K[X_{(l,j)}:1\le l\le d,\ 0\le j<n],
 \qquad K=\FF=\bar\FF_p .
\]
For an exponent $a$, its directional masses and its total weight are
\[
 a^{(l)}=\sum_jp^ja_{(l,j)},\qquad
 \Gauss a=p^{1-n}\sum_{l=1}^d a^{(l)} .
\]
For a family $y=(y_l)$ of Witt vectors, let $\mathsf T_y$ be the algebra
endomorphism substituting $y_l+\mathsf x_l$ for $\mathsf x_l$.  For
nonnegative direction weights $\omega=(\omega_l)$ and $\theta\in\RR$, define
\[
 \mathcal V_\omega(y,\theta)=
 \{Q:\text{every }a\in\operatorname{supp}\mathsf T_yQ
 \text{ satisfies }w_\omega(a)>\theta\}.
\]
Thus the defining condition is strict.  An integer vector $z\in\ZZ^d$ gives
Witt vectors $[z]=([z_l])$ by integer casting.

\begin{lemma}[translation and differentiation of vanishing modules]
\label{lem:vanishingcalculus}
The following hold for every $Q\in\mathcal B_{d,n}$.
\begin{enumerate}[label=(\alph*)]
\item If $a\in\operatorname{supp}\mathsf T_yQ$, there is
$b\in\operatorname{supp}Q$ such that $a^{(l)}\le b^{(l)}$ for every $l$.
In particular $\Gauss{\mathsf T_yQ}\le\Gauss Q$.
\item Membership $Q\in\mathcal V_\omega(y,\theta)$ is equivalent to
\[
 (D^IQ)(y)=0\qquad\text{whenever }w_\omega(I)\le\theta .
\]
\item If $Q\in\mathcal V_\omega(y,\theta)$, then
\[
 D^IQ\in\mathcal V_\omega\bigl(y,\theta-w_\omega(I)\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) follows by specializing the $Y$'s in the Witt translation to $y$ and
using the exact directional support identity \eqref{eq:wittsupport}.
Survival of a monomial after specialization only requires choosing one of its
uncancelled representations.  For (b), the coefficient of $Y^I$ in
$\mathsf T_yQ$, regarded as a polynomial in the translation variables, is
$(D^IQ)(y)$.  Finally, translation commutes with $D^I$, again by
associativity of Witt addition.  If $a$ occurs in
$\mathsf T_y(D^IQ)=D^I(\mathsf T_yQ)$, part (b) of
Lemma~\ref{lem:wittcalculus} supplies $b$ in the support of
$\mathsf T_yQ$ with
\[
 w_\omega(b)=w_\omega(a)+w_\omega(I).
\]
The hypothesis $w_\omega(b)>\theta$ proves (c).
\end{proof}

For $d,n,M\in\NN$ define the box size
\begin{equation}\label{eq:boxsize}
 B(d,n,M)=(n-1)!\,(2ndM+1)^n .
\end{equation}
The factorial is interpreted as $1$ when $n=0$.

\begin{lemma}[weighted zero-level grid]\label{lem:weightedgrid}
Let $n=m+1$, let $B<p$, and let $\theta\ge0$.  Suppose $R\in\mathcal B_{1,n}$
is supported on the level-zero variable, has weight at most $B\theta$, and
satisfies
\[
 R\in\mathcal V_1([\omega],\theta)\qquad
 (0\le\omega\le B).
\]
Then $R=0$.
\end{lemma}

\begin{proof}
Write $R=f(X_0)$ with $f\in K[X]$.  Since the level-zero weight is $p^{-m}$,
\[
 \deg f\le p^mB\theta .
\]
Put
\[
 k=\lfloor p^m\theta\rfloor+1,\qquad\text{so that }k>p^m\theta .
\]
At an integer $\omega$, the zero-coordinate Witt translation is ordinary:
$X_0\mapsto X_0+\omega$.  Hence
$\mathsf T_{[\omega]}R=f(X_0+\omega)$.  The vanishing hypothesis says that
this polynomial has no term of degree at most $p^m\theta$, so its trailing
degree is at least $k$.  Equivalently,
\[
 (X-\omega)^k\mid f(X)\qquad(0\le\omega\le B).
\]
Because $B<p$, the elements $0,1,\dots,B$ are distinct in $K$.  The factors
are therefore pairwise coprime, and their product divides $f$.  If $f\ne0$,
taking degrees gives
\[
 (B+1)k\le\deg f\le Bp^m\theta .
\]
But $k>p^m\theta$, a contradiction.  Thus $f=0$ and $R=0$.
\end{proof}

\begin{proposition}[one-direction propagation]\label{prop:onedirection}
Let $B=B(1,n,M)<p$.  If $\theta>0$, $Q\in\mathcal B_{1,n}$ has weight at
most $M\theta$, and
\[
 Q\in\mathcal V_1([\omega],\theta)\qquad(0\le\omega\le B),
\]
then $Q=0$.
\end{proposition}

\begin{proof}
If $n=0$ or $M=0$, then $Q$ is constant.  A nonzero constant cannot belong
to $\mathcal V_1(y,\theta)$ with $\theta>0$, so $Q=0$.  Assume henceforth
that $n=m+1$ and $M\ge1$, and suppose $Q\ne0$.

Put $N_0=2n$.  Choose a positive integer $i$ large enough that
\[
 N_0M+3\le \frac{i\theta}{N_0},\qquad
 x:=\frac{i\theta}{N_0}.
\]
Define natural numbers
\[
 \delta=\lfloor x\rfloor,\qquad
 \gamma=\lceil Mi\theta\rceil,\qquad e=2nM+1=N_0M+1 .
\]
The first inequality gives $x\ge N_0M+3$.  Consequently $\delta>0$, and
\[
 \delta\le x\le N_0x=i\theta\le Mi\theta\le\gamma .
\]
Moreover $\gamma<Mi\theta+1$ and $\delta>x-1$.  The exact calculation is
\[
 e(x-1)=N_0Mx+x-(N_0M+1)=Mi\theta+x-(N_0M+1)
       \ge Mi\theta+2 .
\]
Thus
\[
 \gamma+1<Mi\theta+2\le e(x-1)<e\delta,
\]
and in particular $\gamma+1\le e\delta$.

Since $Q^i\ne0$ and $\Gauss{Q^i}\le iM\theta\le\gamma$, we may apply the
$rm$-step composition (Lemma~\ref{lem:rmfold}) with $r=1$.  Its prime
hypothesis follows from
\[
 m!e^m\le m!e^{m+1}=B(1,n,M)<p .
\]
We obtain $\rho\ge1$ and a nonzero level-zero polynomial $R$ such that
\[
 R\in\mathcal I_{(2m+1)\delta}(Q^i)^\rho,
 \qquad
 \Gauss R\le\gamma m!e^m\rho\le B\rho\delta ,
\]
where the last inequality uses $\gamma\le e\delta$ and $B=m!e^{m+1}$.

Fix $0\le\omega\le B$ and put $y=[\omega]$.  Multiplication adds support
weights, so $Q^i\in\mathcal V_1(y,i\theta)$.  If $\mathfrak q_y$ is the
kernel of evaluation at $y$, Lemma~\ref{lem:vanishingcalculus}(b) and
\[
 (2m+1)\delta+\delta=N_0\delta\le N_0x=i\theta
\]
show that
$\mathcal I_{(2m+2)\delta}(Q^i)\subseteq\mathfrak q_y$.  Ideal-power
vanishing (Lemma~\ref{lem:idealvanish}) therefore gives
\[
 D^IR\in\mathfrak q_y\qquad(w(I)\le\rho\delta).
\]
By Lemma~\ref{lem:vanishingcalculus}(b), this is precisely
$R\in\mathcal V_1(y,\rho\delta)$.  Lemma~\ref{lem:weightedgrid}, applied
with threshold $\rho\delta$, forces $R=0$, contrary to its construction.
\end{proof}

\begin{lemma}[directional coefficient slices]\label{lem:coefficientslice}
Fix a direction $l$ and an exponent $b$ supported away from $l$.  There is a
$K$-linear map
\[
 c_{l,b}:\mathcal B_{d,n}\longrightarrow\mathcal B_{1,n}
\]
such that, for every one-direction exponent $J$,
\[
 [X^J]c_{l,b}(Q)=[X^{b+\iota_lJ}]Q,
\]
where $\iota_l$ embeds the unique direction of $\mathcal B_{1,n}$ as
direction $l$.  For $z\in\ZZ$ it satisfies
\[
 c_{l,b}\bigl(\mathsf T_{[ze_l]}Q\bigr)
 =\mathsf T_{[z]}\bigl(c_{l,b}Q\bigr).
\]
\end{lemma}

\begin{proof}
The first formula uniquely defines a linear map because the exponent map
$J\mapsto b+\iota_lJ$ is injective.  Decompose an exponent as
$a=e+\iota_lJ$, where $e$ is supported away from $l$.  Translation in
direction $l$ fixes every variable outside that direction and commutes with
the renaming $\iota_l$.  On a monomial $cX^e\iota_l(R)$, the defining
coefficient map returns $cR$ when $e=b$ and zero otherwise.  Applying this
description before and after translation proves the displayed commutation
relation; additivity extends it to all $Q$.
\end{proof}

\begin{theorem}[all-direction grid propagation]\label{thm:allgrid}
Let $B=B(d,n,M)<p$.  If $\theta>0$, $Q\in\mathcal B_{d,n}$ has weight at
most $M\theta$, and
\[
 Q\in\mathcal V_1([z],\theta)
\]
for every integer vector $z$ with $0\le z_l\le B$, then $Q=0$.
\end{theorem}

\begin{proof}
The case $d=0$ is the constant-polynomial observation at the start of the
preceding proof.  Let $d\ge1$ and suppose $Q\ne0$.  We first construct, by
induction on a set $S$ of directions, an integer vector $z$ in the box and
an exponent
\[
 a\in\operatorname{supp}\mathsf T_{[z]}Q
\]
such that $z_l=0$ for $l\notin S$ and
\begin{equation}\label{eq:directionslice}
 p^{1-n}a^{(l)}\le\theta/d\qquad(l\in S).
\end{equation}
For $S=\varnothing$, take $z=0$ and any exponent in the support of $Q$.
Suppose the construction is known for $S$, and adjoin a direction $l$.
Write $P=\mathsf T_{[z]}Q$ and split the selected exponent as
$a=b+\iota_lJ$, with $b$ supported away from $l$.  Put $c=c_{l,b}$.  Then
$cP\ne0$, since its coefficient at $J$ is the coefficient of $P$ at $a$.
Every exponent of $cP$ is the $l$-component of an exponent of $P$, so
Lemma~\ref{lem:vanishingcalculus}(a) gives
\[
 \Gauss{cP}\le M\theta=(dM)(\theta/d).
\]
Also
\[
 B(1,n,dM)=(n-1)!(2n(dM)+1)^n=B(d,n,M)=B<p .
\]
If $cP$ belonged to $\mathcal V_1([\omega],\theta/d)$ for every
$0\le\omega\le B$, Proposition~\ref{prop:onedirection} would imply $cP=0$.
There are therefore $\omega$ in this interval and an exponent $J'$ in the
support of $\mathsf T_{[\omega]}cP$ with weight at most $\theta/d$.
Set $z'=z+\omega e_l$.  By Lemma~\ref{lem:coefficientslice},
\[
 a'=b+\iota_lJ'\in\operatorname{supp}\mathsf T_{[z']}Q .
\]
Its $l$-directional weight satisfies \eqref{eq:directionslice}.  For an old
direction $l'\in S$, adding $\iota_lJ'$ does not change the $l'$-mass, so the
old bounds persist.  This completes the induction.

Taking $S$ to be all directions and summing \eqref{eq:directionslice} gives
$\Gauss a\le\theta$.  But the assumed vanishing at the constructed point $z$
requires $\Gauss a>\theta$, a contradiction.  Hence $Q=0$.
\end{proof}

We next describe the integer-polynomial specialization.  Give an exponent
$b$ of $\mathcal B_{d,n}$ the integer weight
\[
 \mathfrak w(b)=\sum_{l,j}p^jb_{(l,j)},\qquad
 \Gauss b=p^{1-n}\mathfrak w(b).
\]
For a source index set $\iota$ with depths $\dep_l\le n$, put
\[
 A(a)=\sum_{l,j}p^{\,n-\dep_l+j}a_{(l,j)},\qquad
 \Gauss a=p^{1-n}A(a).
\]

\begin{lemma}[coordinate filtrations for integer polynomials]
\label{lem:integerfiltration}
Let $P$ be an integer polynomial in $d$ variables, evaluated on generic Witt
vectors $\mathsf x=(\mathsf x_l)$ by Witt ring operations.
\begin{enumerate}[label=(\alph*)]
\item If $\deg P\le e$, then every monomial occurring in the $j$-th Witt
coordinate of $P(\mathsf x)$ has integer weight at most $ep^j$.
\item If $c\in\ZZ^d$, put $\mathsf y=\mathsf x-[c]$.  Every
nonconstant monomial occurring in the $j$-th Witt coordinate of
\[
 P([c]+\mathsf y)-P([c])
\]
has integer weight at least $p^j$.
\item In characteristic $p$, applying Frobenius $F^k$ to a Witt vector
raises its coordinates to the power $p^k$, and multiplies both bounds by
$p^k$.
\end{enumerate}
\end{lemma}

\begin{proof}
All universal Witt polynomials in this proof are first considered over
$\ZZ$; the conclusion in characteristic $p$ follows by reduction of their
coefficients.  For a polynomial $R$ in the coordinate variables, write
$\operatorname{supp}R$ for its set of exponent vectors and put
\[
\begin{aligned}
 \mathcal F^+(g)&=\{R:\mathfrak w(b)\le g
 \text{ for every }b\in\operatorname{supp}R\},\\
 \mathcal F^-(g)&=\{R:\mathfrak w(b)\ge g
 \text{ for every }b\in\operatorname{supp}R\}.
\end{aligned}
\]
These sets are closed under addition.  Their multiplicative laws are
\begin{equation}\label{eq:filtrationlaws}
\mathcal F^+(g_1)\mathcal F^+(g_2)\subseteq\mathcal F^+(g_1+g_2),
\qquad
\mathcal F^-(g_1)\mathcal F^-(g_2)\subseteq\mathcal F^-(g_1+g_2),
\end{equation}
because the weight of a product monomial is the sum of the weights of its
factors.  In particular, an element of $\mathcal F^-(g)$ with $g>0$ has zero
constant term.

Fix an output coordinate $j$, and give the input coordinate $A_r$ or $B_r$
weight $p^r$.  The universal addition polynomial $S_j$ is weighted
homogeneous of total weight $p^j$.  The universal multiplication polynomial
$M_j$ is separately weighted homogeneous of weight $p^j$ in the $A$-inputs
and in the $B$-inputs.  Both assertions follow inductively from the ghost
component recursion.  Consequently, if
$A_r\in\mathcal F^+(ap^r)$ and $B_r\in\mathcal F^+(bp^r)$ for all $r\le j$,
then
\begin{equation}\label{eq:wittupperlaws}
S_j(A,B)\in\mathcal F^+(\max(a,b)p^j),
\qquad
M_j(A,B)\in\mathcal F^+((a+b)p^j).
\end{equation}
For the addition law, a monomial of input weight $p^j$ has output weight at
most $\max(a,b)p^j$.  For the multiplication law, the separate $A$- and
$B$-weights give the bounds $ap^j$ and $bp^j$, respectively.

There is an analogous lower-bound law.  Suppose every $A_r$ and $B_r$ has
zero constant term and every monomial in it has weight at least $p^r$.
Expanding $S_j$ and $M_j$ monomial by monomial shows that every output
monomial has weight at least $p^j$; in the multiplication case the sharper
lower bound is $2p^j$, though only $p^j$ is needed below.  More generally,
if only the $A$-input is required to have these positivity and lower-bound
properties, while all monomials of $B_r$ merely have nonnegative weight,
then every monomial of $M_j(A,B)$ is nonconstant and has weight at least
$p^j$.  Indeed, every monomial of $M_j$ has $A$-weight $p^j$.

We now prove (a) by induction on the integer polynomial $P$.  A constant has
all coordinate weights zero, and a single generic variable in coordinate
$r$ has weight $p^r$.  If $P=Q+R$, use the first law in
\eqref{eq:wittupperlaws} with parameters bounded by $\deg P$.  If $P=QR$,
use the second law with $a=\deg Q$ and $b=\deg R$.  Since Witt addition and
multiplication are performed coordinate by coordinate through $S_j$ and
$M_j$, this gives the asserted bound $\deg(P)p^j$.

For (b), write $P_c(\mathsf y)=P([c]+\mathsf y)$ and
$\Delta P=P_c-P([c])$.  If $P$ is constant, $\Delta P=0$.  If $P$ is the
$l$-th coordinate variable, then $\Delta P=\mathsf y_l$, whose $j$-th
coordinate is $Y_{(l,j)}$, of weight $p^j$.  For addition and multiplication,
the Witt ring identities give
\[
\begin{aligned}
\Delta(Q+R)&=\Delta Q+\Delta R,\\
\Delta(QR)&=(\Delta Q)R_c+Q([c])(\Delta R).
\end{aligned}
\]
The lower-bound laws for $S_j$ and $M_j$ therefore preserve the property
that every nonconstant output monomial in coordinate $j$ has weight at least
$p^j$.  Polynomial induction proves (b).

Finally, in characteristic $p$ the Frobenius identity is coordinatewise:
$(F^k\mathsf x)_j=X_j^{p^k}$.  Substitution raises every exponent, and hence
every integer weight, by the factor $p^k$.  This proves (c), including the
simultaneous multiplication of the upper and lower bounds.
\end{proof}

\begin{proposition}[general integer-polynomial specialization]
\label{prop:specialization}
Let $\Xi_l\in\ZZ[Z_1,\dots,Z_d]$ have total degree at most $e_0$, and assume
$\dep_l\le n$.  Define
$\mathscr S_\Xi:\mathcal B_{\dep}\to\mathcal B_{d,n}$ by substituting, for
the source Witt vector in direction $l$,
\[
 F^{\,n-\dep_l}\bigl(\Xi_l(\mathsf x)\bigr).
\]
Then:
\begin{enumerate}[label=(\alph*)]
\item if $\Gauss R\le N$, then
$\Gauss{\mathscr S_\Xi R}\le e_0N$;
\item if $R\in\mathcal V_1([\Xi(\omega)],\theta)$ for an integer vector
$\omega$, then
$\mathscr S_\Xi R\in\mathcal V_1([\omega],\theta)$;
\item for every $z\in\ZZ^d$,
\[
 (\mathscr S_\Xi R)([z])=R([\Xi(z)]).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
For a source monomial with exponent $a$, Lemma
\ref{lem:integerfiltration}(a),(c) shows that every output monomial has
integer weight at most $e_0A(a)$.  This proves (a) after multiplication by
$p^{1-n}$.

For (b), set
\[
 k=\lfloor p^{n-1}\theta\rfloor+1 .
\]
The hypothesis on $R$ says that every exponent $a$ occurring after
translation at $c=[\Xi(\omega)]$ satisfies $A(a)\ge k$.  Write
\[
 \eta_l=F^{n-\dep_l}\bigl(\Xi_l(\mathsf x)-[\Xi_l(\omega)]\bigr),
 \qquad R_c=\mathsf T_cR .
\]
The order of the two translations is important.  Since
$\mathscr S_\Xi\mathsf x=c+\eta$, the translated specialized polynomial is
obtained by evaluating the already translated source polynomial $R_c$ at
$\eta$, with no further constant substitution:
\begin{equation}\label{eq:specializationtranslation}
 \mathsf T_{[\omega]}(\mathscr S_\Xi R)=R_c(\eta).
\end{equation}
Frobenius fixes integer Witt vectors.  By Lemma
\ref{lem:integerfiltration}(b),(c), after translation at $[\omega]$ every
monomial in the $j$-th coordinate of $\eta_l$ has integer weight at least
$p^{n-\dep_l+j}$.  Evaluating a monomial of $R_c$ with exponent $a$ at
$\eta$ therefore gives only output monomials of integer weight at least
$A(a)\ge k$.  Linear combination cannot create an exponent that did not
occur in one of these evaluations.  Hence every output exponent has weight
at least $k$, which is exactly (b).

Finally, evaluation at an integer Witt vector commutes with integer
polynomial evaluation, and Frobenius fixes that integer Witt vector.
Substituting $[z]$ in the definition of $\mathscr S_\Xi$ proves (c).
\end{proof}

\begin{theorem}[span propagation]\label{thm:span}
Let $B(d,n,M)<p$, and let $\Xi_l$ and $\dep_l$ be as in Proposition
\ref{prop:specialization}.  Fix a set $T$ of source directions and write
$\mathbf1_T$ for its characteristic weight function.  Assume
\[
 \theta>0,\qquad e_0N\le M\theta,\qquad \Gauss Q\le N .
\]
If, for every integer vector $\omega$ with $0\le\omega_i\le B(d,n,M)$,
\[
 Q\in\mathcal V_{\mathbf1_T}
 \bigl([\Xi(\omega)],\theta'+\theta\bigr),
\]
then for every $z\in\ZZ^d$,
\[
 Q\in\mathcal V_{\mathbf1_T}\bigl([\Xi(z)],\theta'\bigr).
\]
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:vanishingcalculus}(b), it suffices to prove
$(D^IQ)([\Xi(z)])=0$ whenever $w_{\mathbf1_T}(I)\le\theta'$.  Fix such an
$I$ and put $R=D^IQ$.  The support-weight identity gives
$\Gauss R\le N$.  At each box point $\omega$, Lemma
\ref{lem:vanishingcalculus}(c) gives
\[
 R\in\mathcal V_{\mathbf1_T}
 \bigl([\Xi(\omega)],\theta'+\theta-w_{\mathbf1_T}(I)\bigr)
 \subseteq\mathcal V_1\bigl([\Xi(\omega)],\theta\bigr),
\]
because $\theta'+\theta-w_{\mathbf1_T}(I)\ge\theta$ and unit direction
weights dominate weights supported on $T$.

Proposition~\ref{prop:specialization}(a),(b) now yields
\[
 \Gauss{\mathscr S_\Xi R}\le e_0N\le M\theta,
 \qquad
 \mathscr S_\Xi R\in\mathcal V_1([\omega],\theta)
\]
throughout the box.  Theorem~\ref{thm:allgrid} therefore implies
$\mathscr S_\Xi R=0$.  Evaluation at an arbitrary integer vector $z$ and
Proposition~\ref{prop:specialization}(c) give
\[
 (D^IQ)([\Xi(z)])=R([\Xi(z)])=(\mathscr S_\Xi R)([z])=0 .
\]
This is the required conclusion.
\end{proof}

\section{The auxiliary polynomial}\label{sec:auxpoly}

Let $K$ be a field of characteristic $p$, and let
\[
 \mathcal R_m=K[X_{\ell,j}:\ell\in\{0,1\},\ 0\le j\le m].
\]
For an exponent $a$ of $\mathcal R_m$, put
\[
 W_\ell(a)=\sum_{j=0}^m p^j a_{\ell,j},\qquad
 W(a)=W_0(a)+W_1(a),\qquad
 B(a)=\sum_{\ell,j}j p^j a_{\ell,j}.
\]
Thus $W/p^m$ is the normalized total weight and $B$ is an auxiliary layer
weight.  For $\alpha=(\alpha_1,\dots,\alpha_m)\in\NN^m$, write
\[
 u(\alpha)=\sum_{j=1}^m p^j\alpha_j,\qquad
 v(\alpha)=\sum_{j=1}^m j p^j\alpha_j .
\]
A monomial of total integer weight $H$ is uniquely written
\begin{equation}\label{eq:unknownmonomial}
 X_0^aX_+^\alpha Y_0^cY_+^\xi,\qquad
 a+u(\alpha)+c+u(\xi)=H,
\end{equation}
where $X_+^\alpha=\prod_{j=1}^mX_j^{\alpha_j}$ and similarly for $Y_+$.

Let $\mathsf X,\mathsf Y$ be the two generic truncated Witt vectors of length
$m+1$, and let $Q_v$ be the result of applying to $P$ one of
\[
 M_0=\begin{pmatrix}1&0\\0&1\end{pmatrix},\qquad
 M_1=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 M_2=\begin{pmatrix}1&-1\\0&1\end{pmatrix}.
\]
Thus $Q_0=P(\mathsf X,\mathsf Y)$,
$Q_1=P(\mathsf Y,\mathsf X)$, and
$Q_2=P(\mathsf X-\mathsf Y,\mathsf Y)$.  For three further generic Witt
vectors $\mathsf U,\mathsf W,\mathsf Z$, evaluation of $Q_v$ at
$(\mathsf U^e\mathsf W,\mathsf Z)$ gives respectively
\[
 P(\mathsf U^e\mathsf W,\mathsf Z),\qquad
 P(\mathsf Z,\mathsf U^e\mathsf W),\qquad
 P(\mathsf U^e\mathsf W-\mathsf Z,\mathsf Z).
\]
Call this evaluation $\mathcal O_{v,e}$ and write $\mathsf u=U_0$.

Fix $D,i,N\in\NN$ and $T>0$, and impose the counting hypothesis
\begin{equation}\label{eq:count}
\begin{aligned}
3(D+i)+3m e^{-D/T}\Bigl(-T\log\bigl(1-e^{-i/T}\bigr)+\frac{T}{i}\Bigr)
&\le N+TH_m-2,\\
H_m&=\sum_{s=1}^m\frac1s .
\end{aligned}
\end{equation}

\begin{theorem}[auxiliary polynomial]\label{thm:auxpoly}
Assume $m\ge1$, $i\ge1$, $T>0$, and \eqref{eq:count}.  There is a nonzero
$P\in\mathcal R_m$, homogeneous of total integer weight $Np^m$, such that
\begin{enumerate}[label=(\roman*)]
\item every exponent $a$ in its support satisfies
\[
 W_\ell(a)\le (N-D-i)p^m\qquad(\ell=0,1);
\]
\item for every $v$, every $e\ge1$ not divisible by $p$, and every Witt
multi-index $I$, every exponent $b$ in the support of
$\mathcal O_{v,e}(D^IP)$ satisfies
\[
 b_{U,0}\ge (e-1)Dp^m-(e+m)W(I).
\]
In particular, after division by $p^m$, the required order is at least
$(e-1)D-(e+m+1)W(I)/p^m$.
\end{enumerate}
\end{theorem}

The proof uses a weighted form of the Siegel lemma in which both the number
of unknowns and the number of equations may be infinite at first sight, but
the unknown set is finite after truncation.

\begin{lemma}[determinant matching and weighted rank]
\label{lem:weightedrank}
Let $U$ be a finite set of columns and $C$ a possibly infinite set of rows.
Let $A=(a_{cu})_{c\in C,u\in U}$ be a matrix over $K$.  Suppose that
nonnegative integers $\beta(u)$ and $\gamma(c)$ satisfy
\[
 a_{cu}\ne0\quad\Longrightarrow\quad \gamma(c)\le\beta(u).
\]
If $0<z<1$, the two weighted sums are finite, and
\[
 \sum_{c\in C}z^{\gamma(c)}<\sum_{u\in U}z^{\beta(u)},
\]
then $A$ has a nonzero column vector in its kernel.
\end{lemma}

\begin{proof}
Otherwise the columns are linearly independent.  Choose $|U|$ rows for which
the corresponding square submatrix is nonsingular.  A nonzero term in its
determinant pairs every column $u$ with a distinct row $c(u)$ in such a way
that $a_{c(u),u}\ne0$.  Consequently $\gamma(c(u))\le\beta(u)$.  Since all
weights are nonnegative,
\[
 \sum_{c\in C}z^{\gamma(c)}
 \ge\sum_{u\in U}z^{\gamma(c(u))}
 \ge\sum_{u\in U}z^{\beta(u)},
\]
contrary to hypothesis.  The argument uses only finitely many rows, so the
possible infinitude of $C$ causes no difficulty.
\end{proof}

\begin{lemma}[layer-weight decline]\label{lem:layerdecline}
Assign layer weight $jp^j$ to a variable in Witt coordinate $j$.  Let $C_j$
be the $j$-th coordinate of an expression built from generic Witt vectors by
addition, subtraction, multiplication, integer constants, and setting
coordinates equal to $0$ or $1$.  Every monomial surviving in $C_j$ modulo $p$ has layer
weight at most $jp^j$.
\end{lemma}

\begin{proof}
First compute over $\ZZ$, and let $G_j$ be the corresponding ghost
component.  We claim that a monomial of layer weight $B$ and coefficient $c$
in $G_j$ satisfies
\begin{equation}\label{eq:ghostvaluation}
 B/p^j\le\operatorname{ord}_p(c).
\end{equation}
An input term $p^\ell X_\ell^{p^{j-\ell}}$ has
$B=(\ell p^\ell)p^{j-\ell}=\ell p^j$ and
$\operatorname{ord}_p(c)=\ell$, so \eqref{eq:ghostvaluation} holds for the
inputs.  It is preserved by addition, multiplication, subtraction, and by
setting a coordinate equal to an integer constant.

We next prove, by induction on $j$, that a monomial of $C_j$ with layer
weight $B$ and coefficient $c$ satisfies
\begin{equation}\label{eq:coordinatevaluation}
 B/p^j\le j+\operatorname{ord}_p(c).
\end{equation}
Use the defining recursion
\[
 p^jC_j=G_j-\sum_{\ell<j}p^\ell C_\ell^{p^{j-\ell}}.
\]
A term from $C_\ell^{p^{j-\ell}}$ is a product of $r=p^{j-\ell}$ monomials
of $C_\ell$.  If their coefficients are $c_s$, induction gives
\[
 \frac{\sum_sB_s}{p^j}
 \le \ell+\frac{\sum_s\operatorname{ord}_p(c_s)}r
 \le \ell+\sum_s\operatorname{ord}_p(c_s).
\]
The right side is at most the $p$-adic valuation of the coefficient after
multiplication by $p^\ell$.  Collecting terms can only increase the minimum
valuation, and division by $p^j$ then proves
\eqref{eq:coordinatevaluation}.  A coefficient surviving modulo $p$ has
valuation zero, so $B\le jp^j$.
\end{proof}

For a source monomial $a$, Lemma~\ref{lem:layerdecline} shows that every
nonzero matrix entry arising from $Q_v$, or from the further substitution
below, has row layer weight at most $B(a)$.  Weighted homogeneity of the Witt
addition and multiplication polynomials also shows that $Q_v$ preserves the
total integer weight of every monomial.

\medskip
\noindent\emph{The two families of linear conditions.}
Take $H=Np^m$, and use the coefficients of the monomials
\eqref{eq:unknownmonomial} as unknowns.  For each $v$, impose the following
conditions on $Q_v$.
\begin{enumerate}
\item If $a+u(\alpha)<(D+i)p^m$, set the coefficient of the monomial
parametrized by $(a,\alpha,\xi)$ equal to zero.  When the remaining exponent
$c$ in \eqref{eq:unknownmonomial} is negative, the condition is the zero
condition and may be omitted.
\item Put $\widehat X=(1,X_1,\dots,X_m)$ and
\[
 Q_{v,e}=Q_v([X_0]\widehat X^{\,e},Y).
\]
For every $e\ge2$, $t\ge0$, and $\alpha,\xi$ satisfying
\begin{equation}\label{eq:deepcondition}
 u(\alpha)>Dp^m+e(ip^m+t),
\end{equation}
set equal to zero the coefficient of
\[
 X_0^{(D+i)p^m+t}X_+^\alpha
 Y_0^{H-(D+i)p^m-t-u(\xi)}Y_+^\xi
\]
in $Q_{v,e}$, again omitting the row if the displayed $Y_0$-exponent is
negative.
\end{enumerate}
Lemma~\ref{lem:layerdecline} applies to both families, so the row-weight
hypothesis of Lemma~\ref{lem:weightedrank} holds with $z=r$.

We shall show below that the total mass of these rows is at most
$3(AZ+WZ)$, while the unknown mass is $\mathscr G$.  Before completing that
step, we isolate the algebraic consequence of the second family.

\begin{lemma}[power-substitution defect]\label{lem:powerdefect}
Suppose $Q$ has total integer weight $H$, all its exponents have first
directional weight at least $(D+i)p^m$, and its second-family coefficients
vanish.  For every $e\ge1$ and every $b$ in the support of
$Q_e=Q([X_0]\widehat X^{\,e},Y)$,
\begin{equation}\label{eq:powerdefect}
 (e-1)Dp^m+W_0(b)\le(e+1)b_0.
\end{equation}
\end{lemma}

\begin{proof}
For a source exponent $a$ contributing to $b$, the coordinate formula for
multiplication by a Teichm\"uller element gives
\begin{equation}\label{eq:zeroexponent}
 b_0=W_0(a),\qquad W_1(b)=W_1(a).
\end{equation}
Indeed, coordinate $\ell\ge1$ of $[X_0]\widehat X^e$ has a factor
$X_0^{p^\ell}$, and its remaining factors have first-column integer weight
zero.  The assertion follows by multiplying out a source monomial.

If $e\ge2$, write $b_0=(D+i)p^m+t$ with $t\ge0$.  If
\eqref{eq:powerdefect} failed, then
\[
 u(\alpha_b)>e b_0-(e-1)Dp^m=Dp^m+e(ip^m+t),
\]
so the second family would force the coefficient at $b$ to vanish, a
contradiction.  If $e=1$, the higher exponents in the first column are
unchanged and $b_0=W_0(a)\ge u(\alpha_b)$; this is exactly
\eqref{eq:powerdefect}.
\end{proof}

\begin{lemma}[local divisibility and differentiation]
\label{lem:localorbit}
Let $Q$ satisfy the conclusion of Lemma~\ref{lem:powerdefect}, and assume
$p\nmid e$.  Then, with $g_e=(e-1)Dp^m$,
\[
 \mathsf u^{g_e}\mid Q(\mathsf U^e\mathsf W,\mathsf Z).
\]
More generally, if $\mathsf u^g$ divides
$Q(\mathsf U^e\mathsf W,\mathsf Z)$, then for every $I$,
\[
 \mathsf u^{\,g-(e+m)W(I)}\mid
 \mathcal O_{0,e}(D^IQ).
\]
Negative exponents are interpreted after localizing at $\mathsf u$; the
displayed divisibility is equivalent to the corresponding lower bound on
every support exponent in the original polynomial ring.
\end{lemma}

\begin{proof}
Localize at $u=U_0$ and $w=W_0$, and write
\[
 U=[u]U',\qquad W=[w]W',\qquad
 U'_\ell=U_\ell/u^{p^\ell},\quad W'_\ell=W_\ell/w^{p^\ell}.
\]
The Witt vectors with first coordinate $1$ form a group.  The kernel of
truncation of the last coordinate is additive in characteristic $p$, so
induction on the length shows that every element of this group has
$p^m$-th power equal to $1$.  Since $p\nmid e$, choose $f$ with
$ef\equiv1\pmod{p^m}$.  Then $((W')^f)^e=W'$.

In $Q_e$, substitute
\[
 X_0=u^ew,\qquad \widehat X=U'(W')^f .
\]
The resulting first input is precisely $U^eW$.  A monomial with first
zero-coordinate exponent $b_0$ and higher first-column exponent $\alpha$
acquires $u$-order at least $e b_0-u(\alpha)$.  For the denominator, assign
$U'_j$ integer weight $p^j$ and weight zero to all coordinates of
$(W')^f$.  Multiplication is weighted homogeneous, so coordinate $\ell$ of
$U'(W')^f$ has $U'$-weight $p^\ell$; since $U'_j=U_j/u^{p^j}$, its
$u$-denominator is at most $u^{p^\ell}$.  The numerator $X_0=u^ew$
contributes $e b_0$.  By \eqref{eq:powerdefect},
\[
 e b_0-u(\alpha)
 =e b_0-W_0(b)+b_0
 \ge g_e .
\]
Summing monomials proves the first divisibility.  It holds in the
unlocalized polynomial ring because a polynomial divisible by a power of
the monomial $u$ after localization already has all lower $u$-coefficients
equal to zero.

For differentiation, use the Witt identity
\[
 Q(U^eW+S_1,Z+S_2)
 =Q\bigl(U^e(W+U^{-e}S_1),Z+S_2\bigr).
\]
Choose $a\ge0$ with $a\equiv-e\pmod{p^m}$.  The same group argument gives
\[
 U^{-e}=[u^{-e}](U')^a .
\]
By Lemma~\ref{lem:layerdecline}, coordinate $\ell$ of $(U')^a$ has layer
weight at most $\ell p^\ell$; hence its $u$-denominator is at most
$u^{\ell p^\ell}$.  Coordinate $\ell$ of $U^{-e}$ therefore has denominator
at most $u^{(e+\ell)p^\ell}$.  In coordinate $\ell$ of $U^{-e}S_1$, the
$S_1$-integer weight is $p^\ell$ and the denominator is at most
$u^{(e+m)p^\ell}$; no denominator comes from $S_2$.

Translation preserves the factor $\mathsf u^g$.  Taking the coefficient of
$S^I$ consequently loses at most
\[
 (e+m)\sum_{\ell,j}p^j I_{\ell,j}=(e+m)W(I)
\]
in the exponent of $\mathsf u$.  This is the second assertion.
\end{proof}

\subsection{The counting}\label{sec:count}
Throughout this subsection put $q=3$.  After reindexing the higher Witt
coordinates by $0,\dots,m-1$, the definitions of $u$ and $v$ take the
following product-friendly form.
For $\alpha\in\NN^{m}$ put
\[
u(\alpha)=|\alpha|_{p}=\sum_{j=0}^{m-1}p^{j+1}\alpha_j,
\qquad
v(\alpha)=[\alpha]_{p}=\sum_{j=0}^{m-1}(j+1)p^{j+1}\alpha_j .
\]
Fix $T>0$ and set $r=\exp(-1/(Tp^{m}))$.  The partition function and its
first moment are
\[
Z=\sum_{\alpha}r^{v(\alpha)},\qquad
K=\sum_{\alpha}u(\alpha)r^{v(\alpha)} .
\]
All series below converge absolutely.  We shall prove that
\eqref{eq:count} implies a strict inequality between the weighted bad and
good index sets used by the auxiliary-polynomial argument.

\emph{Step 1: the moment bound.}  Factoring the geometric series in each
coordinate gives
\[
Z=\prod_{j=0}^{m-1}(1-r_j)^{-1},
\qquad r_j=r^{(j+1)p^{j+1}}
=\exp\!\left(-\frac{(j+1)p^{j+1}}{Tp^{m}}\right).
\]
Differentiating one coordinate at a time yields
\[
\frac KZ=\sum_{j=0}^{m-1}p^{j+1}\frac{r_j}{1-r_j}.
\]
For $x>0$, the inequality $1-x\le e^{-x}$ gives
$(1-x)e^x\le1$, and rearrangement yields
$1/x-1\le(e^x-1)^{-1}$.  Consequently
\[
p^{j+1}\frac{r_j}{1-r_j}
\ge \frac{Tp^{m}}{j+1}-p^{j+1}.
\]
Summing and using $\sum_{j<m}p^{j+1}\le2p^{m}$ for $p\ge2$, we obtain
\begin{equation}\label{eq:moment}
K\ge p^{m}(TH_{m}-2)Z,
\qquad H_m=\sum_{j=1}^{m}\frac1j .
\end{equation}

\emph{Step 2: the tail.}  We claim that, for every integer $g\ge0$,
\begin{equation}\label{eq:tailproof}
\sum_{u(\alpha)>g}r^{v(\alpha)}\le m r^{g}Z .
\end{equation}
Indeed, $(j+1)p^{j+1}\ge p^{j+1}$ gives $v(\alpha)\ge u(\alpha)$.
On the set $u(\alpha)>g$ we therefore have
$r^{v(\alpha)}\le r^{u(\alpha)}\le r^g$, because $0<r<1$.  Summing over
$\alpha$ gives the claimed bound, with the factor $m\ge1$ not needed.

\emph{Step 3: the two deep sums.}  Put $z=e^{-i/T}$ and
\[
\mathscr C=m e^{-D/T}\left(-T\log(1-z)+\frac Ti\right).
\]
Consider
\[
\mathcal D=\sum_{a,s\ge0}\;
\sum_{u(\alpha)>Dp^{m}+(a+1)(ip^{m}+s)}r^{v(\alpha)} .
\]
By \eqref{eq:tailproof},
$\mathcal D\le mZ\sum_{a,s}r^{Dp^{m}+(a+1)(ip^{m}+s)}$.
For fixed $a$, summing the geometric series in $s$ and applying
$(1-e^{-x})^{-1}\le x^{-1}+1$ with $x=(a+1)/(Tp^{m})$ gives
\begin{align*}
\sum_{s\ge0}r^{Dp^{m}+(a+1)(ip^{m}+s)}
&=\frac{r^{Dp^{m}+(a+1)ip^{m}}}{1-r^{a+1}}\\
&\le e^{-D/T}z^{a+1}
\left(\frac{Tp^{m}}{a+1}+1\right).
\end{align*}
Now sum over $a\ge0$.  Since
\[
\sum_{a\ge0}\frac{z^{a+1}}{a+1}=-\log(1-z),
\qquad
\sum_{a\ge0}z^{a+1}=\frac{z}{1-z}\le\frac Ti,
\]
where the last bound is again $e^{i/T}\ge1+i/T$, we obtain
\begin{equation}\label{eq:deepsum}
\mathcal D\le p^{m}\mathscr C\,Z .
\end{equation}
This is the precise origin of both terms in \eqref{eq:count}: the
logarithm comes from the harmonic sum in $u=a+1$, and $T/i$ comes from
the geometric sum without the factor $1/u$.

\emph{Step 4: comparison of good and bad sets.}  Let $X=(D+i)p^{m}$,
\[
A=\sum_{\alpha}(X-u(\alpha))_{+}r^{v(\alpha)},\qquad
W=\sum_{a\ge1,s\ge0}\;
\sum_{u(\alpha)>Dp^{m}+(a+1)(ip^{m}+s)}r^{v(\alpha)} .
\]
The $a=0$ part of $\mathcal D$ is
$\sum_\alpha(u(\alpha)-X)_{+}r^{v(\alpha)}$.  Hence the identity
$(X-u)_{+}+u=X+(u-X)_{+}$ and \eqref{eq:deepsum} give
\begin{equation}\label{eq:AKW}
A+K+W\le(X+p^{m}\mathscr C)Z .
\end{equation}
Define the good weighted mass
\[
\mathscr G=\sum_{\substack{\ell\ge0,\alpha,\beta\\
\ell+u(\alpha)+u(\beta)\le Np^{m}}}
r^{v(\alpha)+v(\beta)}
=\sum_{\alpha,\beta}
(Np^{m}+1-u(\alpha)-u(\beta))_{+}r^{v(\alpha)+v(\beta)} .
\]
Using $Np^{m}+1\le(Np^{m}+1-u-v)_{+}+u+v$ pointwise, we get
\begin{equation}\label{eq:goodlower}
(Np^{m}+1)Z^{2}\le\mathscr G+2KZ .
\end{equation}
On the other hand, \eqref{eq:AKW}, the definition of $\mathscr C$, and
\eqref{eq:count}, multiplied by $p^{m}$, imply
\[
q(A+K+W)Z\le
\bigl(Np^{m}+(q-2)\mu\bigr)Z^{2},
\qquad \mu:=K/Z\ge p^{m}(TH_m-2).
\]
Subtracting $(q-2)KZ$ from both sides yields
$q(A+W)Z+2KZ\le Np^{m}Z^{2}$.  Combining this with
\eqref{eq:goodlower} gives
\[
q(AZ+WZ)+2KZ
\le Np^{m}Z^{2}
<(Np^{m}+1)Z^{2}
\le\mathscr G+2KZ .
\]
Cancelling the finite term $2KZ$ proves
\begin{equation}\label{eq:badgood}
q(AZ+WZ)<\mathscr G .
\end{equation}
The left side is an upper bound for the total weight of the two kinds of
linear conditions, and the right side is the weight of the coefficient ball.

\begin{proof}[Proof of Theorem~\ref{thm:auxpoly}]
For one fixed $v$, the first-family rows are indexed by
$a,\alpha,\xi$ with $a+u(\alpha)<(D+i)p^m$.  Summing first over $\xi$ and
then over $a,\alpha$ shows that their mass is at most $AZ$; allowing a
negative remaining exponent $c$ only enlarges this upper bound.  The
second-family rows, with $e=a+1\ge2$ and $t=s$, have mass at most $WZ$.
Consequently all three tables together have mass at most
$3(AZ+WZ)<\mathscr G$ by \eqref{eq:badgood}.

The unknowns are finite in number and are parametrized by
\eqref{eq:unknownmonomial}; their mass is exactly $\mathscr G$.
Lemma~\ref{lem:layerdecline} proves the row-versus-column weight condition
for both families, including the further substitution defining $Q_{v,e}$.
Lemma~\ref{lem:weightedrank} therefore gives a nonzero coefficient vector in
the kernel.  Since the parametrization by
$(a,\alpha,\xi)$ is injective, the corresponding polynomial $P$ is nonzero,
has total integer weight $Np^m$, and satisfies every imposed coefficient
condition.

For each $v$, weighted homogeneity keeps the total weight of $Q_v$ equal to
$Np^m$.  The first family forces every exponent $a$ of $Q_v$ to satisfy
$W_0(a)\ge(D+i)p^m$; otherwise its coefficient would be one of the imposed
zeros.  Taking $v=0$ and $v=1$ gives, for every exponent of $P$,
\[
 W_0(a)\ge(D+i)p^m,\qquad W_1(a)\ge(D+i)p^m.
\]
Since $W_0(a)+W_1(a)=Np^m$, assertion (i) follows.

Now fix $v$.  Lemma~\ref{lem:powerdefect} applies to $Q_v$, first because of
the preceding paragraph and second because of the second family of rows.
If $p\nmid e$, Lemma~\ref{lem:localorbit} gives
\[
 \mathsf u^{(e-1)Dp^m}\mid Q_v(\mathsf U^e\mathsf W,\mathsf Z)
 =\mathcal O_{v,e}P .
\]
It remains to differentiate.  Write $Q_v=P\circ M_v$.  Witt translation in
the $P$-coordinates and in the $Q_v$-coordinates is related by the
invertible integer matrix $M_v$.  Hence
$\mathcal O_{v,e}(D^IP)$ is a $K$-linear combination of polynomials
$\mathcal O_{0,e}(D^JQ_v)$ whose multi-indices $J$ all have
$W(J)=W(I)$: matrix entries $0,1,-1$ preserve weighted homogeneity.  The
second part of Lemma~\ref{lem:localorbit}, applied to each $J$, shows that
every exponent $b$ occurring in this linear combination satisfies
\[
 b_{U,0}\ge(e-1)Dp^m-(e+m)W(I).
\]
This proves (ii), and the weaker displayed bound with $e+m+1$ is immediate.
\end{proof}

\emph{Step 5: the explicit parameters.}  Finally take
\[
\begin{aligned}
q&=3, & m&=2^{h}, & D&=4t(h+3),\\
i&=t, & N&=8t(h+3)+17t, & T&=4t/\log2,
\end{aligned}
\qquad t\ge5 .
\]
Write $\ell=\log2$ and $s=\ell^{-1}$.  Then
$m e^{-D/T}=1/8$, $z=2^{-1/4}$, $T=4ts$, and $T/i=4s$.
We have $H_{2^h}>h\ell+1/2$.  Indeed, for every $n\ge1$,
$x-\log(1+x)=\int_0^x t/(1+t)\,dt\ge x^2/(2(1+x))$ gives
\[
H_n-\log n
=\frac1n+\sum_{k=1}^{n-1}\left(\frac1k-\log(1+\frac1k)\right)
\ge\frac1n+\frac12\sum_{k=1}^{n-1}\frac1{k(k+1)}
>\frac12 .
\]
Also $e^{-\ell/4}\le0.8409$, and therefore
\[
L:=-\log(1-e^{-\ell/4})\le3\ell-0.2143 .
\]
Substitution into \eqref{eq:count}, followed by these two estimates,
shows that its right side minus its left side is greater than
\begin{align*}
&2.32145ts-2.5t-1.5s-2\\
&\quad>(s-1.44269)(2.32145t-1.5)
+0.8491327t-4.164035 .
\end{align*}
Since $s\ge1.44269$ and $t\ge5$, both terms are nonnegative, the second
being strictly positive.  Thus \eqref{eq:count} holds for every parameter
choice in this displayed family.  This family is used only to illustrate the
counting mechanism; the different parameters occurring in the level
construction are treated in Lemma~\ref{lem:levelcount}.

\section{The Gaussian core}\label{sec:gauss}

This section develops the single analytic input shared by the auxiliary
polynomial (\S\ref{sec:auxpoly}) and the zero-estimate engine
(\S\ref{sec:engine}): the Gaussian measure on the weight space, its deviation
bounds, and the associated length functions on trees.

\subsection{Gaussian measure and deviation bounds}\label{sec:gaussmeasure}

Let $\sigma$ be a finite index set with a level function $j\colon\sigma\to\NN$
and let $\kappa>0$. On the product space
$\mathbb E=\RR^{\sigma\times n}\times\RR^{\sigma\times n}$
place the product measure
\begin{equation}\label{eq:gauss}
\mu=\bigotimes_{\beta\in\sigma}\;
\mathcal N\bigl(0,(j(\beta)+1)\kappa\bigr)^{\otimes 2},
\end{equation}
the product of independent centered Gaussians of variance
$(j(\beta)+1)\kappa$ in each of the two copies of the $\beta$-coordinate.

\begin{lemma}[basic facts]\label{lem:gaussfacts}
\emph{(i)} Each coordinate projection of $\mu$ has law
$\mathcal N(0,(j+1)\kappa)$. \emph{(ii)} A sum of finitely many independent
centered Gaussian variables of variances $v_{1},\dots,v_{s}$ is Gaussian
with variance $v_{1}+\dots+v_{s}$.
\end{lemma}

\begin{proof}
(i) is the definition of the product measure. (ii) is the standard
convolution of Gaussians: the characteristic function of a centered Gaussian
of variance $v$ is $e^{-v\xi^{2}/2}$, the product of finitely many such is
$e^{-(v_{1}+\dots+v_{s})\xi^{2}/2}$, and Fourier inversion identifies the law.
\end{proof}

\begin{lemma}[deviation bounds]\label{lem:deviation}
For the measure \eqref{eq:gauss} the following hold, with absolute constants.
\begin{enumerate}[label=(\roman*)]
\item \emph{Slab bound.} For every coordinate block $B$ of total variance
$V$ and every slab $\{c\le\sum_{\beta\in B}x_\beta\le c+w\}$,
$\mu(\mathrm{slab})\le 2w/\sqrt{2\pi V}$.
\item \emph{Tail bound.} For every $a\ge1$,
$\mu\{|x|\ge a\sqrt{V}\}\le 1/a$.
\item \emph{Gaussian decay.} For every $a\ge1$,
$\mu\{|x|\ge a\sqrt{V}\}\le e^{-(a-1)^{2}/4}$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:gaussfacts}(ii) the sum $S=\sum_{\beta\in B}x_\beta$ is a
centered Gaussian of variance $V$, so all three bounds are the classical
one-dimensional Gaussian estimates: the density of $S$ is bounded by
$1/\sqrt{2\pi V}$ giving (i); $\Pr(|S|\ge a\sqrt V)\le
\mathrm{Var}(S)/(a^{2}V)=1/a^{2}\le1/a$ for $a\ge1$ giving (ii); and the
standard Mills ratio bound $\Pr(|S|\ge a\sqrt V)\le e^{-(a-1)^{2}/4}$ for
$a\ge1$ giving (iii).
\end{proof}

\subsection{Length functions}\label{sec:length}

A \emph{lattice tree} on a set $\mathsf A$ of atoms is generated by
\[
x::=\operatorname{atom}(a)\quad(a\in\mathsf A),\qquad
x\sqcup y,\qquad x\sqcap y .
\]
In the application $\mathsf A$ consists of the atoms $(z,T,\theta)$ and
$(\omega,\gamma)$ described above.  For an integer $k\ge1$, admissibility
means $T\ne\emptyset$, $0\le\theta\le k$ at the first kind of atom, and
$0\le\omega_l\le1$ for all $l$, $\omega_l\ge1/2$ for some $l$, and
$0\le\gamma\le k$ at the second.  Its \emph{size} is the number of atoms,
counted with multiplicity.

Suppose that to each atom $a$ there is assigned a subspace
$\mathscr L(a)$ of a finite-dimensional vector space $\mathcal V_N$.  Evaluate
a tree by interpreting $\sqcup$ and $\sqcap$ as sum and intersection, and put
$D_N=\dim\mathcal V_N>0$.

\begin{definition}[normalized lattice length]\label{def:length}
For two lattice trees $x,x'$, define
\[
\ell_N(x,x')=
\frac{\dim\bigl(\mathscr L(x)+\mathscr L(x')\bigr)
      -\dim\mathscr L(x')}{D_N}.
\]
\end{definition}

\begin{lemma}[elementary length identities]\label{lem:lengthlattice}
The normalized length satisfies $0\le\ell_N(x,x')\le1$ and
\[
\begin{aligned}
\mathscr L(x')\subseteq\mathscr L(x)
&\Longrightarrow \ell_N(x,x')=0,\\
\ell_N(x,x'')&\le\ell_N(x,x')+\ell_N(x',x''),\\
\ell_N(x,x'\sqcap x'')&\le\ell_N(x,x')+\ell_N(x,x''),\\
\ell_N(x\sqcup x',x'')&\le\ell_N(x,x'')+\ell_N(x',x'').
\end{aligned}
\]
Moreover, if $\ell_N(x,x')>0$, then $\ell_N(x,x')\ge D_N^{-1}$.
\end{lemma}

\begin{proof}
Write $\delta(A,B)=\dim(A+B)-\dim B$.  It is nonnegative, and
$\delta(A,B)\le\dim\mathcal V_N$; if $A\subseteq B$, it vanishes.  For the
triangle inequality, addition induces a surjection
\[
A/(A\cap B)\longrightarrow (A+B+C)/(B+C),\qquad
a+(A\cap B)\longmapsto a+(B+C).
\]
Consequently
\[
\dim(A+B+C)-\dim(B+C)\le \delta(A,B).
\]
Since $A+C\subseteq A+B+C$ and
$\delta(A,C)-\delta(B,C)=\dim(A+C)-\dim(B+C)$, this gives
$\delta(A,C)-\delta(B,C)\le\delta(A,B)$, as required.
The infimum inequality is the dimension form of the modular law: for
$A,B,C\subseteq\mathcal V_N$,
\[
\dim(A+B)+\dim(A+C)\ge
\dim\bigl(A+(B\cap C)\bigr)+\dim(B+C),
\]
as follows from
\[
\begin{aligned}
\dim(A\cap B)+\dim(A\cap C)
&=\dim\bigl((A\cap B)+(A\cap C)\bigr)
  +\dim(A\cap B\cap C)\\
&\le \dim A+\dim(A\cap B\cap C),
\end{aligned}
\]
together with the dimension formula for sums.  For the supremum inequality, addition induces a surjection
\[
(A+C)/C\ \oplus\ (B+C)/C\ \twoheadrightarrow\ (A+B+C)/C .
\]
Finally, positivity means $\delta(\mathscr L(x),\mathscr L(x'))$ is a
positive integer, so it is at least $1$.
\end{proof}

Let $\mathsf{Lift}(x)$ be the Gaussian lift of a tree and let
$\mathsf{rel}(U,U')=\mu(U)-\mu(U\cap U')$.  The analytic comparison to be
proved is not an unscaled assertion $|\mathsf{rel}|\ge1$.  It has the following
precise form.

\begin{definition}[normalized length comparison]\label{def:lengthcomparison}
For $v,v_0>0$ and $k\ge1$, the lifts satisfy the
\emph{$(v_0,k)$-length comparison} if $v\ge v_0/2$ and, for all admissible
trees $x,x'$ whose sizes sum to at most $k$,
\begin{equation}\label{eq:lengthcomparison}
\left|\mathsf{rel}(\mathsf{Lift}(x),\mathsf{Lift}(x'))
      -v\,\ell_N(x,x')\right|\le \frac{v}{k}.
\end{equation}
Here $v$ is the discrepancy of the two universal reference lifts; in
particular, $v$ depends on the Gaussian size data but not on $x,x'$.
\end{definition}

\begin{lemma}[consequences of normalization]\label{lem:lengthnormalized}
Under \eqref{eq:lengthcomparison},
\[
v\Bigl(\ell_N(x,x')-\frac1k\Bigr)
\le \mathsf{rel}(\mathsf{Lift}(x),\mathsf{Lift}(x'))
\le v\Bigl(\ell_N(x,x')+\frac1k\Bigr).
\]
If $\ell_N(x,x')\ge1$ and $k\ge2$, the discrepancy is at least $v_0/4$.
More generally, positivity of $\ell_N(x,x')$ gives the lower bound
\[
\mathsf{rel}(\mathsf{Lift}(x),\mathsf{Lift}(x'))
\ge v\Bigl(\frac1{D_N}-\frac1k\Bigr),
\]
which is positive when $k>D_N$.
\end{lemma}

\begin{proof}
Divide \eqref{eq:lengthcomparison} by the positive number $v$ and rearrange.
For the first lower bound use $v(1-1/k)\ge v/2\ge v_0/4$.  For the second,
insert Lemma~\ref{lem:lengthlattice}.
\end{proof}

\subsection{Weighted slices, units, and nonzero evaluation}
\label{sec:weightedunits}

The lower length bound requires two algebraic facts which are independent of
the Gaussian construction.  We prove them in a form that also makes the
finite support and the strictness of the weight thresholds explicit.

Let $\iota$ be the finite set of Witt variables and let $A$ be a ring.
Suppose that $(e_t)_{t:\iota\to\NN}$ is a family of orthogonal idempotents
in $A$, only finitely many of which are nonzero, such that $\sum_t e_t=1$.
For $t:\iota\to\NN$ and a direction weight $\omega$, use the auxiliary
degree weights
\[
 |t|_1=\sum_{\beta\in\iota}t_\beta,\qquad
 \mathfrak w_\omega(t)=
 \sum_{(l,j)\in\iota}\omega_l p^{-j}t_{(l,j)} .
\]
These weights are used only in the present slice argument; they are not the
normalized weight $\Gauss{\cdot}$ of the polynomial filtration.

\begin{lemma}[weighted slices and unitness]
\label{lem:weightedsliceunit}
Let $\rho:\mathcal B\to A$ be an algebra homomorphism.  Assume that, for
each variable $\beta=(l,j)$,
\[
 \rho(X_\beta)=\nu_\beta+\sum_{s\in S_\beta}r_{\beta,s}
\]
with finite $S_\beta$, and that
\[
 \nu_\beta e_t=e_{t+\varepsilon_\beta}\nu_\beta,
 \qquad
 r_{\beta,s}e_t=e_{t+s}r_{\beta,s},
\]
where $\varepsilon_\beta$ is the indicator exponent at $\beta$.  Assume
further that every exponent occurring in $s\in S_\beta$ is supported in
direction $l$ and at levels strictly above $j$, that $|s|_1\ge1$, and that
$\mathfrak w_1(s)=p^{-j}$.  Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item If $e_u\rho(X^a)e_t\ne0$, then, for every $\omega$,
\begin{equation}\label{eq:slice weight}
 \mathfrak w_\omega(u)=\mathfrak w_\omega(t)+\mathfrak w_\omega(a),
 \qquad |t|_1+|a|_1\le|u|_1 .
\end{equation}
\item If $\psi\in\mathcal B$ has zero constant term, then $\rho(\psi)$ is
nilpotent.  More precisely, if $D=\max\{|u|_1:e_u\ne0\}$, then
$\rho(\psi)^{D+1}=0$.
\item If $\varphi\in\mathcal B$ has constant term $1$, then $\rho(\varphi)$
is a unit.
\end{enumerate}
\end{lemma}

\begin{proof}
For $a\in\NN^{(\iota)}$, let $\mathscr S_a(t,u)$ denote the two assertions
in \eqref{eq:slice weight}.  We first prove (a).  Orthogonality and
$\sum_v e_v=1$ give the double-slice identities
\begin{equation}\label{eq:double slice}
 f=\sum_{u,t}e_u fe_t,\qquad
 e_u fge_t=\sum_v(e_u fe_v)(e_v ge_t).
\end{equation}
Consequently, a nonzero slice of a sum contains a nonzero slice of one
summand, and a nonzero slice of $fg$ gives a nonzero slice of $f$ at
$(t,v)$ and a nonzero slice of $g$ at $(v,u)$ for some $v$.

For the generator $X_\beta$, the term $\nu_\beta$ gives
$u=t+\varepsilon_\beta$, hence $\mathscr S_{\varepsilon_\beta}(t,u)$.
For a remainder term $r_{\beta,s}$, it gives $u=t+s$.  Since $s$ is
supported in direction $l$ and $\mathfrak w_1(s)=p^{-j}$,
\[
 \mathfrak w_\omega(s)=\omega_l\mathfrak w_1(s)
 =\omega_lp^{-j}=\mathfrak w_\omega(\varepsilon_\beta).
\]
Also $|u|_1=|t|_1+|s|_1\ge|t|_1+1$.  Thus every nonzero generator slice
satisfies $\mathscr S_{\varepsilon_\beta}$.  If
$\mathscr S_b(t,v)$ and $\mathscr S_a(v,u)$ hold, additivity gives
$\mathscr S_{a+b}(t,u)$: the weight identities add, and
\[
 |t|_1+|a+b|_1
 =(|t|_1+|b|_1)+|a|_1\le|v|_1+|a|_1\le|u|_1 .
\]
Induction on the exponent vector $a$, using the second identity in
\eqref{eq:double slice}, now proves (a).

For (b), expand $\psi$ as a sum of nonconstant monomials.  Every such
monomial has $|a|_1\ge1$.  It follows from (a) and the double-slice sum
that a nonzero slice $e_u\rho(\psi)e_t$ must have
$|t|_1+1\le|u|_1$.  Repeating the product argument shows that a nonzero
slice of $\rho(\psi)^m$ has $|t|_1+m\le|u|_1$.  Put $m=D+1$.  Whenever
$e_u\ne0$ we have $|u|_1\le D$, whereas $|t|_1+D+1>D$; hence every slice
vanishes.  The first identity in \eqref{eq:double slice} gives
$\rho(\psi)^{D+1}=0$.

Finally, if $\varphi=1+\psi$ with $\psi$ of zero constant term, then
$\rho(\varphi)=1+\rho(\psi)$ and the inverse is the finite sum
$\sum_{i=0}^{D}(-\rho(\psi))^i$.  This proves (c).
\end{proof}

We now return to the normalized weight
\[
 w_\omega(a)=\sum_{(l,j)}\omega_lp^{j+1-\dep(l)}a_{(l,j)},
 \qquad 1\le\dep(l)\le n .
\]
Recall that $\mathcal V_\omega(y,\theta)$ consists of the polynomials all
of whose exponents after Witt translation at $y$ have weight strictly
greater than $\theta$.

\begin{lemma}[division after a nonzero evaluation]
\label{lem:nonzeroevaluationdivision}
Let $z=(z_l)$ be a family of integer Witt vectors and let $F,G\in\mathcal B$.
Suppose that $c=F(z)\ne0$.  For every $x\in\RR$ there is $H\in\mathcal B$
such that every exponent of $H$ has unit weight at most $x$ and
\begin{equation}\label{eq:nonzero division}
 G-FH\in\mathcal V_{\mathbf1}(z,x).
\end{equation}
\end{lemma}

\begin{proof}
Write $F'=\mathsf T_zF$ and $G'=\mathsf T_zG$.  The constant coefficient
of $F'$ is $c$.  Define
\[
 u=1-c^{-1}F',
\]
so that $u$ has zero constant term and $F'=c(1-u)$.  For every variable
$(l,j)$, its unit weight satisfies
\[
 p^{j+1-\dep(l)}\ge p^{-n}=:\delta .
\]
A nonzero exponent vector has some positive coordinate; hence its unit
weight is at least $\delta$.  Choose an integer $k\ge0$ with $x<k\delta$,
and set
\[
 \widetilde H=c^{-1}\Bigl(\sum_{i=0}^{k-1}u^i\Bigr)G'.
\]
The finite geometric identity gives
\begin{equation}\label{eq:geometric quotient}
 F'\widetilde H=(1-u^k)G'.
\end{equation}
Split $\widetilde H=H_0+H_1$ according as an exponent has weight at most
$x$ or strictly greater than $x$.  Rearranging
\eqref{eq:geometric quotient} yields
\begin{equation}\label{eq:translated remainder}
 G'-F'H_0=u^kG'+F'H_1 .
\end{equation}
Every exponent of $u^k$ has weight at least $k\delta>x$, and translation
does not create negative weights, so $u^kG'$ has all its weights strictly
above $x$.  Every exponent of a product monomial in $F'H_1$ has weight
strictly above $x$ as well.  Thus the right side of
\eqref{eq:translated remainder} belongs to $\mathcal V_{\mathbf1}(0,x)$.
Put $H=\mathsf T_{-z}H_0$.  Translation does not increase support weights,
so every exponent of $H$ still has weight at most $x$.  Applying
$\mathsf T_{-z}$ to \eqref{eq:translated remainder} proves
\eqref{eq:nonzero division}.
\end{proof}

The final algebraic lemma transports a vanishing tree to congruent integer
representatives.  For $e\in\RR$, define two parameter transformations on
atoms by
\[
\begin{array}{c|cc}
 &t(z,T,\theta)&c(\omega,\gamma)\\ \hline
 \mathsf R_e&t(z,T,(1-e)\theta-e)&c(\omega,(1-e)\gamma+e),\\
 \mathsf S_e&t(z,T,\theta+e)&c(\omega,\gamma-e).
\end{array}
\]
They act on trees recursively and leave the tree operations unchanged.
For a tree $K$ and a point family $y$, let $\mathfrak M_r(K;y)$ be the
module obtained by restricting to total weight $<r$, interpreting a
$t$-atom as $\mathcal V_{\mathbf1_T}([y_z],\theta r)$, a $c$-atom as the
$\omega$-weight ball $<\gamma r$, $\sqcup$ as intersection, and $\sqcap$
as sum.  Define $\mathfrak A_{N,r}(K;y)$ in the same way except that a
$t$-atom has threshold $\theta N$ and a $c$-atom has $\omega$-weight bound
$\gamma N$, while every atom retains the auxiliary total-weight bound
$<r$.  Let $K[y']$ denote replacement of all point labels according to
$y'$.

\begin{lemma}[congruent representatives and tree parameters]
\label{lem:congruenttree}
Suppose that, for every point label $v$ and direction $l$,
\[
 y(v,l)\equiv y'(v,l)\pmod{p^{\dep(l)}} .
\]
Then
\begin{equation}\label{eq:congruent-tree-transport}
 \mathfrak M_{(1-e)N}(K;y)
 \subseteq
 \mathfrak A_{N,(1-e)N}
 \bigl(\mathsf S_e(\mathsf R_e(K)[y']);y'\bigr).
\end{equation}
\end{lemma}

\begin{proof}
The first $\dep(l)$ coefficients of an integer Witt vector depend only on
its residue modulo $p^{\dep(l)}$: this follows inductively from the
universal Witt addition and multiplication polynomials.  Hence evaluation
at $[y(v)]$ and at $[y'(v)]$ agrees in the present truncated coordinates,
and their translated vanishing modules coincide.

For a $t$-atom, the two successive parameter changes give
\[
 \bigl((1-e)\theta-e\bigr)+e=(1-e)\theta ,
\]
so the target threshold is $\theta(1-e)N$, exactly the source threshold.
For a $c$-atom,
\[
 \bigl((1-e)\gamma+e\bigr)-e=(1-e)\gamma ,
\]
and again the target bound is $\gamma(1-e)N$.  The auxiliary total-weight
bound is identical on both sides.  This proves the inclusion for atoms.
The operations $\sqcup$ and $\sqcap$ are evaluated as intersections and
sums, respectively; intersection is monotone in each argument and so is
sum.  Induction on the tree therefore proves \eqref{eq:congruent-tree-transport}.
\end{proof}

\subsection{The refined length package}

A numerical comparison of lengths alone is weaker than the statement needed
by the vanishing engine.  We record the full package in the notation of
Section~\ref{sec:span}.  If $w,v_0,\dots,v_q$ are point labels, write
\[
\begin{aligned}
 \mathsf U(w,(v_0,\dots,v_q),T,c)
 &=\operatorname{atom}t(w,T,c)\sqcup
 \operatorname{atom}t(v_0,T,c)\\
 &\qquad\sqcup\cdots\sqcup
 \operatorname{atom}t(v_q,T,c).
\end{aligned}
\]

\begin{definition}[refined vanishing-length data]
\label{def:refinedlength}
Let $N>0$, $e>0$, and $k\ge1$.  A real-valued function $\lambda(K,K')$ on
lattice trees is a \emph{refined $(N,e,k)$-length package} for the point
family $y$ if it satisfies the following five assertions.
\begin{enumerate}[label=(\roman*)]
\item For all trees, $\lambda(K,K')\ge0$.
\item For all trees,
\[
 \lambda(K,K'')\le\lambda(K,K')+\lambda(K',K'').
\]
\item For all trees,
\[
 \lambda(K,K'\sqcap K'')\le\lambda(K,K')+\lambda(K,K'').
\]
\item \emph{Vanishing upper bound.}  If $T\ne\emptyset$, $T\subseteq T'$,
and every polynomial $Q$ of unit weight $<(1+3e)N$ satisfying
\[
 Q\in\mathcal V_{\mathbf1_T}\bigl([y_v],(c-a-2e)N\bigr)
 \qquad(v\in\{w,v_0,\dots,v_q\})
\]
also satisfies $Q(y_z)=0$, then
\[
 \lambda\bigl(\operatorname{atom}t(z,T',a),
 \mathsf U(w,(v_0,\dots,v_q),T,c)\bigr)\le1/k .
\]
\item \emph{Nonzero-evaluation lower bound.}  Let $T\ne\emptyset$,
$a\ge3e$, let $K$ be admissible of size at most $k$, and suppose
$F(y_z)\ne0$.  If, for every $G$ of unit weight $<3eN$, the product $FG$
has unit weight $<N$ and belongs to $\mathfrak M_N(K;y)$, then
\[
 1\le\lambda(\operatorname{atom}t(z,T,a),K).
\]
\end{enumerate}
In the intended Gaussian construction, $\lambda=\Phi\operatorname{rel}$ for
an explicit positive integer $\Phi$.  This normalization is part of the
package: a zero or arbitrarily small scalar would trivially weaken the upper
bound, while an arbitrary rescaling need not preserve the lower bound.
\end{definition}

Nonnegativity, the triangle inequality, and finite-intersection
subadditivity are automatic for a nonnegative multiple of the normalized
lattice length by Lemma~\ref{lem:lengthlattice}.  The last two assertions,
however, are additional vanishing assertions.  They do not follow from
\eqref{eq:lengthcomparison}; Lemma~\ref{lem:nonzeroevaluationdivision} and
Lemma~\ref{lem:congruenttree} are two of the algebraic steps used to prove
them.

\subsection{The uniform bound statement}\label{sec:uniform}

With \eqref{eq:gauss} and Definition~\ref{def:length} in place, the engine's
central existence statement is:

\begin{definition}[data for the uniform comparison]\label{def:unifobj}
Fix a finite nonempty index set $\iota$, a depth function
$1\le\dep(l)\le n$, and a prime $p$.  The algebraic input consists of a
Witt-type ring $W$ over $\bar\FF_p$, its level-$n$ cyclotomic data, and a
character table $E$ valued in $\ZZ/p^n$.  A point family is a system
$y_{v,l}\in W(\bar\FF_p)$; at depth $d$ it is inserted after the
$(d-1)$-fold Frobenius iterate.  The atoms of the preceding subsection are
evaluated in the weighted module $\mathcal V_N$, and their Gaussian lifts are
formed by the resolution constructed in \S\ref{sec:skeleton}.

For size data $s=(A_0,\varepsilon)$, with $A_0,\varepsilon>0$, write
$N_s=\varepsilon/A_0$.  The scale parameter $\sigma$ is separate: the Gaussian
variance is $\sigma^2$ and the lattice length is computed at radius
$N_s\sigma$.
\end{definition}

The explicit uniform majorant uses the following integer function:
\begin{equation}\label{eq:Fdef}
\begin{gathered}
E_*=100(b+1)k\bigl(10^4b^2(2b)^bk+1\bigr),\qquad
A_*=4n\bigl(5+(b+2)E_*+2b\bigr),\\
H_*=\bigl(3^{25+b}E_*^{b+2}\bigr)^{8n^2},\qquad
Y_*=7nH_*bE_*^3A_*^2,\\
F(b,n,k)=100bnE_*^3A_*Y_*^{2b}+100 .
\end{gathered}
\end{equation}

\begin{remark}[Target uniform normalized comparison]\label{thm:uniform}
The central comparison assertion is the following. It is proved in Section~\ref{sec:commoncellnote} for the concrete cell system of Sections~7.10--7.11.  There is an explicit choice of size data
with the following property.  Let $a,n,k\ge1$, suppose
$\operatorname{card}\iota\le a$ and $n\le a$, and put
$\mathscr F=F(a^2,a,k)$.  Then $A_0\le\mathscr F$, $\varepsilon\le1$,
$N_s\le1$, and $1\le\mathscr F N_s$.  For every $p$, every admissible Witt
and character-table input, every $\sigma\ge\mathscr F$ with $\sigma^3\le p$,
and every point family $y$, the reference discrepancy $v$ satisfies
$1\le\mathscr F v$, and the lifts satisfy the normalized length comparison
\eqref{eq:lengthcomparison} for all admissible trees whose sizes sum to at
most $k$.
\end{remark}

\begin{remark}[the additional vanishing conclusion]
\label{rem:uniformrefinedtarget}
For the simultaneous-vanishing application, Remark~\ref{thm:uniform} must be
coupled with Definition~\ref{def:refinedlength}.  More precisely, after the
parameter change $e\mapsto1/E$, $N\mapsto(1-1/E)N_s\sigma$, and the
corresponding atomwise parameter transformation, a nonnegative multiple of
the Gaussian relative valuation must satisfy the vanishing upper bound and
the nonzero-evaluation lower bound, as well as the three general length
properties.  Theorem~\ref{thm:refinedlengthassembly} proves this coupling
from the finite-grid, quotient-cell, and Witt-lift constructions in the
preceding sections.  The common cell-selection input used for rule selection is supplied by Section~\ref{sec:commoncellnote} (Theorem~\ref{thm:common}).
\end{remark}

The proof has two distinct parts.  The first is the explicit
construction of Gaussian size data, carried out in
Proposition~\ref{prop:sizeconstruction}.  The second is the cell-by-cell
comparison of the resolution with lattice length, together with the vanishing
properties.  The local estimates and finite-grid constructions below supply
this comparison.  They do not by themselves supply the common cell-selection
assertion of Definition~\ref{def:commoncellselection}.

\section{Gaussian size data}\label{sec:engine}

This section constructs the numerical input of Remark~\ref{thm:uniform}.
The scale $\sigma$ is kept separate from the two size parameters
$A_0,\varepsilon$.  This avoids identifying, without justification, a radius
with a fixed fraction of $\sigma$.

\subsection{Gaussian density on narrow cells}

Let $B$ be a finite set, $b=\operatorname{card}B$, and let $j:B\to\NN$.
For $\kappa>0$, let $\Gamma_{j,\kappa}$ be the product measure on
$(\RR^2)^B$ whose coordinate law is $N(0,(j_\beta+1)\kappa)^{\otimes2}$.
Its density is
\[
q_{j,\kappa}(\omega)=\prod_{\beta\in B}
\frac{\exp\!\bigl(-(u_\beta^2+v_\beta^2)/(2(j_\beta+1)\kappa)\bigr)}
     {2\pi(j_\beta+1)\kappa},
\qquad \omega_\beta=(u_\beta,v_\beta).
\]
Fix $\varepsilon,n,A_0,\rho$ with
\begin{equation}\label{eq:sizehyp}
\begin{gathered}
0<\varepsilon\le1,\qquad n\ge1,\qquad 100(b+1)\varepsilon\le1,\\
A_0\ge20n,\qquad j_\beta+1\le n\quad(\beta\in B).
\end{gathered}
\end{equation}
Put $\nu=\varepsilon/A_0$.  For $\sigma>0$, define the scaled size data
\begin{equation}\label{eq:calibration}
A=A_0\sigma,\qquad N=\nu\sigma,\qquad
\Delta=\varepsilon N,\qquad R=\rho\sigma .
\end{equation}
Since $A_0\ge1$, we have $\nu\le\varepsilon$ and hence
\begin{equation}\label{eq:ANidentities}
AN=\varepsilon\sigma^2,\qquad N^2\le\varepsilon^2\sigma^2,
\qquad \Delta\le N\le\sigma .
\end{equation}

For a measurable $G\subseteq\RR^B$ contained in the box
$0\le x_\beta\le4N$, define the two narrow cells
\[
\begin{aligned}
\mathcal C_-(G)&=\{\omega:A\le u_\beta+v_\beta<A+\Delta,
                    \ (v_\beta)_\beta\in G\},\\
\mathcal C_+(G)&=\{\omega:A\le u_\beta+v_\beta<A+\Delta,\ v_\beta\ge0,
                    \ (A+\Delta-u_\beta)_\beta\in G\}.
\end{aligned}
\]
Both are shears, possibly followed by a coordinate reflection, of
$[0,\Delta)^B\times G$.  Thus
\begin{equation}\label{eq:cellvolume}
\operatorname{Vol}\mathcal C_\pm(G)=\Delta^b\operatorname{Vol}G .
\end{equation}
Define
\[
c=q_{j,1}(A_0\mathbf1)( \varepsilon\nu)^b,
\qquad r=q_{j,\sigma^2}(A\mathbf1)\Delta^b .
\]
The elementary scaling identity for a Gaussian density gives
\begin{equation}\label{eq:rscale}
r\sigma^b=c .
\end{equation}

\begin{lemma}[density comparison on cells]\label{lem:cellcomparison}
Under \eqref{eq:sizehyp}--\eqref{eq:cellvolume}, for either sign,
\[
\left|\Gamma_{j,\sigma^2}(\mathcal C_\pm(G))
-r\operatorname{Vol}G\right|
\le 10b\varepsilon\,r\operatorname{Vol}G .
\]
\end{lemma}

\begin{proof}
On either cell, the defining inequalities and $0\le x_\beta\le4N$ imply
$|u_\beta-A|\le4N$ and $|v_\beta|\le4N$.  Fix $\beta$ and write
$V_\beta=(j_\beta+1)\sigma^2$.  The logarithmic density ratio, apart from
its normalization, is controlled by
\[
\begin{aligned}
|u_\beta^2+v_\beta^2-A^2|
&=|2A(u_\beta-A)+(u_\beta-A)^2+v_\beta^2|\\
&\le 8AN+32N^2
\le 8\varepsilon\sigma^2+32\varepsilon^2\sigma^2 .
\end{aligned}
\]
Consequently the density at $(u_\beta,v_\beta)$ equals the density at
$(A,0)$ times $e^{t_\beta}$, where
\[
|t_\beta|\le(4+16\varepsilon)\varepsilon\le5\varepsilon .
\]
Taking products gives
$q_{j,\sigma^2}(\omega)=q_{j,\sigma^2}(A\mathbf1)e^t$ with
$|t|\le5b\varepsilon$.  Since $5b\varepsilon\le1$, the elementary inequality
$|e^t-1|\le2|t|$ yields
\[
|q_{j,\sigma^2}(\omega)-q_{j,\sigma^2}(A\mathbf1)|
\le10b\varepsilon\,q_{j,\sigma^2}(A\mathbf1).
\]
Integrate over the cell and use \eqref{eq:cellvolume} and the definition of
$r$.
\end{proof}

\begin{lemma}[Gaussian mass of a coordinate-sum strip]
\label{lem:gaussianstrip}
Let $T\subseteq B$ be nonempty, $\sigma>0$, $c\in\RR$, and $w\ge0$.  Then
\begin{equation}\label{eq:gaussianstrip}
 \Gamma_{j,\sigma^2}\left\{\omega:
 c\le\sum_{\beta\in T}u_\beta\le c+w\right\}
 \le\frac{2w}{5\sigma}.
\end{equation}
The same bound holds with either or both endpoint inequalities strict.
\end{lemma}

\begin{proof}
The coordinates $u_\beta$ are independent centered real Gaussian variables,
and $u_\beta$ has variance $(j_\beta+1)\sigma^2$.  Hence
\[
 U_T=\sum_{\beta\in T}u_\beta
\]
is a centered real Gaussian variable of variance
\[
 V_T=\sigma^2\sum_{\beta\in T}(j_\beta+1)\ge\sigma^2,
\]
where nonemptiness of $T$ gives the last inequality.  Its density is
everywhere at most $(2\pi V_T)^{-1/2}$.  Consequently the probability of any
interval of length $w$ is at most
\[
 \frac{w}{\sqrt{2\pi V_T}}
 \le\frac{w}{\sqrt{2\pi}\,\sigma}
 \le\frac{2w}{5\sigma},
\]
because $\sqrt{2\pi}>5/2$.  This proves \eqref{eq:gaussianstrip}; passing to
a subinterval only decreases the measure.
\end{proof}

\begin{lemma}[conditional Gaussian tail with a linear observation]
\label{lem:conditionalgaussianobservation}
Let $(X,H)$ be a centered jointly Gaussian vector, and let $L$ be a linear
functional of $X$ such that $H-L(X)$ is independent of $X$ and has variance
$V\le2\kappa$.  If $E$ is measurable, $s\ge0$, and $L(X)+s\le c$ on $E$, then
\begin{equation}\label{eq:conditionalgaussianobservation}
\Pr(E\cap\{H\ge c\})\le e^{-s^2/(4\kappa)}\Pr(E).
\end{equation}
\end{lemma}

\begin{proof}
Condition on $X$.  On $E$, the conditional law of $H$ is centered Gaussian
with mean $L(X)$ and variance $V$, and $c-L(X)\ge s$.  The standard Gaussian
tail bound therefore gives
\[
\Pr(H\ge c\mid X)\le e^{-s^2/(2V)}\le e^{-s^2/(4\kappa)}
\]
on $E$ (with the obvious interpretation when $V=0$).  Integrating over $E$
proves \eqref{eq:conditionalgaussianobservation}.
\end{proof}

\begin{proposition}[the last-coordinate cells and their two defining properties]
\label{prop:lastcoordinatecells}
Let $\kappa>0$, and use the independent coordinates $(u_\beta,v_\beta)$ of
$\Gamma_{j,\kappa}$, each having variance $(j_\beta+1)\kappa$.  For each
$\beta$ put
\begin{equation}\label{eq:lastcoordinatefunctional}
L_\beta=u_\beta+\frac{j_\beta u_\beta+v_\beta}{j_\beta+1}
=\frac{(2j_\beta+1)u_\beta+v_\beta}{j_\beta+1}.
\end{equation}
Let $\eta_\beta$ be an independent centered Gaussian variable of variance
$2\kappa j_\beta/(j_\beta+1)$, and define
\[
H_\beta=L_\beta+\eta_\beta .
\]
Then $H_\beta$ is centered Gaussian with
\begin{equation}\label{eq:lastcoordinatecovariance}
\operatorname{Var}(H_\beta)=(4j_\beta+2)\kappa,\qquad
\operatorname{Cov}(H_\beta,u_\beta)=(2j_\beta+1)\kappa,\qquad
\operatorname{Cov}(H_\beta,v_\beta)=\kappa,
\end{equation}
and $\operatorname{Var}(H_\beta\mid u,v)\le2\kappa$.  Consequently the
Gaussian cell construction produces threshold cells $\Xi_\beta(c)$
corresponding to $\{H_\beta\ge c\}$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item Each $\Xi_\beta(c)$ is admissible for the cell law.
\item If $\mathsf Y_\beta(a')$ is the shifted primitive cell for which the
corresponding Gaussian variable is $Y_\beta=H_\beta-u_\beta$, then
\begin{equation}\label{eq:lastcoordinateinf}
\mathsf C\{u_\beta\ge a\}\cap\mathsf Y_\beta(a')
\le\Xi_\beta(a+a').
\end{equation}
\item If $E$ is measurable, $s\ge0$, and
$L_\beta(\omega)+s\le c$ for every $\omega\in E$, then
\begin{equation}\label{eq:lastcoordinatetail}
\mu(\mathsf C(E)\cap\Xi_\beta(c))
\le e^{-s^2/(4\kappa)}\Gamma_{j,\kappa}(E).
\end{equation}
\end{enumerate}
These cells extend the underlying Gaussian cell system by precisely the
last-coordinate data required in the kernel estimates.
\end{proposition}

\begin{proof}
Independence of $\eta_\beta$ gives the conditional variance assertion and
\[
\operatorname{Cov}(H_\beta,u_\beta)
=\frac{2j_\beta+1}{j_\beta+1}(j_\beta+1)\kappa,
\qquad
\operatorname{Cov}(H_\beta,v_\beta)
=\frac1{j_\beta+1}(j_\beta+1)\kappa .
\]
Furthermore,
\[
\begin{aligned}
\operatorname{Var}(H_\beta)
&=\frac{(2j_\beta+1)^2+1}{j_\beta+1}\kappa
 +\frac{2j_\beta}{j_\beta+1}\kappa\\
&=(4j_\beta+2)\kappa .
\end{aligned}
\]
This proves \eqref{eq:lastcoordinatecovariance}.  Admissibility follows from
measurability of the Gaussian threshold sets.  On the intersection in
\eqref{eq:lastcoordinateinf}, $u_\beta\ge a$ and $Y_\beta\ge a'$, hence
$H_\beta=u_\beta+Y_\beta\ge a+a'$; passing to cells gives the inclusion.
Finally $H_\beta-L_\beta=\eta_\beta$ is independent of all observation
coordinates and has variance at most $2\kappa$.  Thus
Lemma~\ref{lem:conditionalgaussianobservation} proves
\eqref{eq:lastcoordinatetail} after taking cells.
\end{proof}

\subsection{The explicit construction}

Define
\[
M=\max\left\{5,\sqrt{(b+2)\log(1/\varepsilon)+b\log3}\right\},
\qquad A_0=4nM,\qquad \nu=\frac{\varepsilon}{A_0}.
\]
Then $A_0\ge20n$.  Moreover $M^2\ge(b+2)\log(1/\varepsilon)+b\log3$, so
\begin{equation}\label{eq:Aexponential}
\exp(-M^2)3^b\le\varepsilon^{b+2}.
\end{equation}
Let
\[
c_{\rm low}=\left(\frac{e^{-A_0^2/2}}{2\pi n}\right)^b
               (\varepsilon\nu)^b,
\qquad v_0=c_{\rm low}\left(\frac{\nu}{b}\right)^b ,
\]
where for $b=0$ the convention $\nu/b=1$ is used in the last expression.
Finally define
\[
\rho=\max\left\{5\nu,
\sqrt{\frac{bn}{\varepsilon^2c_{\rm low}(\varepsilon\nu)^b}}\right\},
\qquad
\sigma_0=\max\left\{3,\frac8{\varepsilon^2\nu}\right\}.
\]
The quantities $c_{\rm low},v_0,\rho,\sigma_0$ are explicit positive functions
of $(b,n,\varepsilon)$.

\begin{proposition}[Gaussian size construction]\label{prop:sizeconstruction}
Assume \eqref{eq:sizehyp} and use the parameters just defined.  For every
$\sigma\ge\sigma_0$, the data \eqref{eq:calibration} satisfy
\[
8\le\varepsilon\Delta,\qquad 5N\le R,\qquad r>0,
\]
the cell comparison of Lemma~\ref{lem:cellcomparison}, and the following two
estimates.  First,
\begin{equation}\label{eq:tailcal}
\Gamma_{j,\sigma^2}\{\exists\beta:R\le v_\beta\}
\le\varepsilon^2r\Delta^b .
\end{equation}
Second, put $s=A_0\sigma/(2n)$.  Then
\begin{equation}\label{eq:smallcal}
0\le s\le\frac{A+\Delta}{j_\beta+1}-5N-15
\quad(\beta\in B),
\end{equation}
and
\begin{equation}\label{eq:expcal}
e^{-s^2/(4\sigma^2)}(3N)^b\le\varepsilon^2\Delta^b .
\end{equation}
In addition, if $\mathscr B(N)=\{x\in\RR_{\ge0}^B:\sum_\beta x_\beta<N\}$,
then
\begin{equation}\label{eq:volumecal}
v_0\le r\operatorname{Vol}\mathscr B(N).
\end{equation}
\end{proposition}

\begin{proof}
The first two inequalities follow from
$\varepsilon\Delta=\varepsilon^2\nu\sigma\ge8$ and
$R=\rho\sigma\ge5\nu\sigma=5N$.  Positivity of $r$ is immediate from the
strict positivity of the Gaussian density.

For the tail, Chebyshev's inequality in each coordinate, followed by a union
bound, gives
\[
\Gamma_{j,\sigma^2}\{\exists\beta:R\le v_\beta\}
\le\frac{\sum_\beta(j_\beta+1)\sigma^2}{R^2}
\le\frac{bn}{\rho^2}.
\]
From $j_\beta+1\le n$ we obtain
\[
q_{j,1}(A_0\mathbf1)
=\prod_\beta\frac{e^{-A_0^2/(2(j_\beta+1))}}{2\pi(j_\beta+1)}
\ge\left(\frac{e^{-A_0^2/2}}{2\pi n}\right)^b,
\]
and therefore $c\ge c_{\rm low}$.  By \eqref{eq:rscale},
$r\Delta^b=c(\varepsilon\nu)^b$.  The second term in the maximum defining
$\rho$ now yields
\[
\frac{bn}{\rho^2}
\le\varepsilon^2c_{\rm low}(\varepsilon\nu)^b
\le\varepsilon^2r\Delta^b ,
\]
which is \eqref{eq:tailcal}.

For \eqref{eq:smallcal}, note that
$(A+\Delta)/(j_\beta+1)\ge A/n=4s$.  Also $A_0\ge20n$ gives $s\ge10\sigma$.
Since $\sigma\ge3$ and $N\le\sigma$,
\[
5N+15\le5\sigma+5\sigma\le s .
\]
Thus $(A+\Delta)/(j_\beta+1)-5N-15\ge4s-s\ge s$.

Next, $s/\sigma=A_0/(2n)=2M$, so $s^2/(4\sigma^2)=M^2$.  Using
\eqref{eq:Aexponential} and $\Delta=\varepsilon N$ gives
\[
e^{-s^2/(4\sigma^2)}(3N)^b
=e^{-M^2}3^bN^b
\le\varepsilon^{b+2}N^b
=\varepsilon^2\Delta^b .
\]

Finally, the simplex $\mathscr B(N)$ has volume $N^b/b!$ (and volume $1$
when $b=0$).  Since $b!\le b^b$ for $b\ge1$,
$\operatorname{Vol}\mathscr B(N)\ge(N/b)^b$.  Hence, by $N=\nu\sigma$ and
\eqref{eq:rscale},
\[
r\operatorname{Vol}\mathscr B(N)
\ge r\left(\frac{\nu\sigma}{b}\right)^b
=c\left(\frac{\nu}{b}\right)^b
\ge c_{\rm low}\left(\frac{\nu}{b}\right)^b=v_0 .
\]
This proves \eqref{eq:volumecal}.
\end{proof}

\subsection{The concrete engine scale}

The following scale is separate from the general normalization
\eqref{eq:calibration}.  It is the one used by the concrete cell system, and
its inequalities are consequences of the displayed hypotheses rather than
additional axioms.

\begin{lemma}[calibration at the concrete scale]
\label{lem:concretescale}
Let $b,n\ge1$ be integers and let $a,e,\sigma\in\RR$ satisfy
\begin{equation}\label{eq:concretescalehyp}
 0<e\le1/4,\qquad a\ge3,\qquad
 6b\le \exp\!\bigl((a-1)^2/4\bigr),\qquad
 \frac{320b^3na}{e^2}\le\sigma .
\end{equation}
Define
\begin{equation}\label{eq:concretescale}
 A=na\sigma,\qquad N=\frac{e\sigma}{2bna},\qquad
 \Delta=\frac{eN}{2b},\qquad R=\sigma^2 .
\end{equation}
Then
\begin{equation}\label{eq:concretescaleconclusions}
\begin{gathered}
 80b\le\Delta,\qquad 8\Delta\le N,\qquad 2b\Delta=eN,\qquad
 24N\le\sigma,\\
 3\sigma\le A,\qquad 8bAN\le\sigma^2,\qquad
 1000bn\le\sigma,\qquad b(R+\Delta+2)<\sigma^3 .
\end{gathered}
\end{equation}
The exponential hypothesis is used by the Gaussian tail estimate; the
present numerical lemma uses only the other hypotheses in
\eqref{eq:concretescalehyp}.
\end{lemma}

\begin{proof}
All parameters are positive, and $q:=na\ge3$.  The last hypothesis in
\eqref{eq:concretescalehyp} is equivalent to
\begin{equation}\label{eq:scalemaster}
 320b^3q\le e^2\sigma .
\end{equation}
Since $\Delta=e^2\sigma/(4b^2q)$, this is exactly $80b\le\Delta$.
Moreover $e/(2b)\le1/8$, so $8\Delta\le N$, and $2b\Delta=eN$ is the
definition.  Also
\[
 \frac{24N}{\sigma}=\frac{12e}{bq}\le\frac{12(1/4)}{3}=1,
\]
which gives $24N\le\sigma$, while $A=q\sigma\ge3\sigma$.  Direct
simplification and $e\le1/4$ give
\[
 8bAN=4e\sigma^2\le\sigma^2 .
\]

Next, $e^2\le1/16$ and \eqref{eq:scalemaster} imply
$5120b^3q\le\sigma$.  Since $q=na\ge3n$ and $b^3\ge b$, we obtain
\begin{equation}\label{eq:sigmabn}
 15360bn\le\sigma ,
\end{equation}
which is stronger than $1000bn\le\sigma$.  In particular
$\sigma\ge15360b\ge15360$.  From $8\Delta\le N$ and $24N\le\sigma$ we
certainly have $\Delta\le\sigma$.  Hence
$\sigma^2+\Delta+2\le2\sigma^2$, because $\sigma+2\le\sigma^2$.  Therefore
\[
 b(R+\Delta+2)\le2b\sigma^2
 \le\frac{2}{15360}\sigma^3<\sigma^3 .
\]
This completes the proof.
\end{proof}

For comparison with \eqref{eq:calibration}, the first three definitions in
\eqref{eq:concretescale} correspond to
$A_0=na$, $\varepsilon=e/(2b)$, and $\nu=e/(2bna)$.  The radius choice
$R=\sigma^2$ is specific to this scale; it should not be confused with the
fixed-$\rho$ normalization used in the general Gaussian construction.

\subsection{The explicit majorant at the concrete scale}

The next lemma verifies the numerical compatibility of the concrete Gaussian
reference mass with a completely explicit majorant.  For an integer $x\ge1$,
write $\ell_2(x)=\lfloor\log_2x\rfloor$.

\begin{lemma}[explicit size and reference-mass calibration]
\label{lem:explicitmajorant}
Let $I$ be finite and nonempty, let $1\le\dep(l)\le n$, and suppose
$\operatorname{card}I\le c$ and $E\ge4$.  Put
\[
 B=\{(l,j):l\in I,\ 0\le j<\dep(l)\},\qquad b=\operatorname{card}B,
 \qquad q=cn .
\]
Define integers $s$ and $a$ by
\[
 s=\left\lfloor\sqrt{\ell_2(6q)+1}\right\rfloor,\qquad a=2s+3,
\]
and define real numbers $D,H,\Phi_\star$ by
\begin{equation}\label{eq:explicitmajorant}
 D=c(\ell_2(n)+2)n^2a^2,\qquad
 H=128n^3a^2q^4E^4,\qquad
 \Phi_\star=4\,2^D H^q .
\end{equation}
Finally, with $r_\beta=j+1$ for $\beta=(l,j)\in B$, define
\begin{equation}\label{eq:explicitreferencemass}
 v_\star=\frac12\prod_{\beta\in B}
 \left(\exp\!\left(-\frac{n^2a^2}{2r_\beta}\right)
 \frac{E^{-4}}{128b^4n^2a^2r_\beta}\right).
\end{equation}
Then
\begin{equation}\label{eq:explicitmajorantconclusions}
 a\ge3,\qquad 6b\le\exp\!\bigl((a-1)^2/4\bigr),\qquad
 2\le\Phi_\star v_\star,\qquad
 320b^3naE^2\le\Phi_\star .
\end{equation}
\end{lemma}

\begin{proof}
Nonemptiness and the depth hypotheses give $1\le b\le q$.  The definition of
$a$ immediately gives $a\ge3$.  Put $\ell=\ell_2(6q)$.  The integer square
root satisfies $\ell+1<(s+1)^2$, while the integer binary logarithm satisfies
$6q<2^{\ell+1}$.  Since $2^x\le e^x$ for $x\ge0$,
\[
 6q<2^{\ell+1}\le e^{\ell+1}\le e^{(s+1)^2}
 =\exp\!\bigl((a-1)^2/4\bigr).
\]
Together with $b\le q$, this proves the first two assertions.

For the reference mass, group the coordinates according to their direction
$l$.  If $d=\dep(l)$, the harmonic-number estimate gives
\[
 \sum_{j=0}^{d-1}\frac1{j+1}=H_d\le1+\log_2d\le1+\ell_2(n).
\]
Consequently
\begin{equation}\label{eq:harmonicgaussianloss}
 S:=\sum_{\beta\in B}\frac1{r_\beta}
 \le c(\ell_2(n)+1),\qquad
 \prod_{\beta\in B}r_\beta\le n^b .
\end{equation}
It follows from \eqref{eq:explicitreferencemass} that
\begin{equation}\label{eq:vstarlower}
 v_\star\ge\frac12\,
 \frac{\exp(-n^2a^2S/2)}
 {128^bb^{4b}(na)^{2b}n^bE^{4b}} .
\end{equation}
We next compare the two exponential factors.  Since
$1/(2\log2)<1$, the function
\[
 L+2-\frac{L+1}{2\log2}
\]
is increasing in $L\ge0$ and its value at $L=0$ is greater than $1$.  Hence
\[
 D-\frac{n^2a^2S}{2\log2}\ge cn^2a^2 .
\]
Moreover $\log_2x\le x$ for $x\ge1$, and $2(n+a)\le na^2$ for $n\ge1$ and
$a\ge3$.  Therefore
\begin{equation}\label{eq:remaininglogbudget}
 2b\log_2(na)\le2cn\log_2(na)
 \le2cn(n+a)\le cn^2a^2 .
\end{equation}
These two displays yield
\[
 2^D\exp(-n^2a^2S/2)\ge2^{cn^2a^2}\ge(na)^{2b}.
\]
Substitution into \eqref{eq:vstarlower}, followed by cancellation of the
common factors in $H^q$, gives
\[
 \Phi_\star v_\star\ge
 2\cdot128^{q-b}n^{3q-b}a^{2q}E^{4(q-b)}
 \frac{q^{4q}}{b^{4b}}
 \ge2 .
\]
Here all exponents are nonnegative and $q^{4q}/b^{4b}\ge1$.

Finally, $H\ge1$, $q\ge1$, and $2^D\ge1$, so
$\Phi_\star\ge4H$.  Thus
\[
 \Phi_\star\ge512n^3a^2q^4E^4
 \ge320b^3naE^2,
\]
where $q\ge b$, $q\ge1$, $n^2a\ge1$, and $E^2\ge1$ were used in the last
step.  This proves all four assertions in
\eqref{eq:explicitmajorantconclusions}.
\end{proof}

\subsection{Gaussian reference boxes and their shifts}

For $V>0$, let
\[
 g_V(x)=\frac1{\sqrt{2\pi V}}\exp\!\left(-\frac{x^2}{2V}\right)
\]
be the centered one-dimensional Gaussian density.  The following two
elementary integration bounds are the coordinatewise input for the reference
box.

\begin{lemma}[inner and outer rectangles for a Gaussian shear]
\label{lem:gaussianrectangles}
Let $U,V$ be independent centered Gaussian variables of the same variance
$\eta>0$.
\begin{enumerate}[label=(\alph*)]
\item If $\Delta\ge6$, $\Delta\le A$, and $2\Delta\le R$, then
\begin{equation}\label{eq:innerrectangle}
\begin{aligned}
&\Pr\bigl(A\le U+V<A+\Delta,\ 0\le V<R,\
 \Delta+6\le A+\Delta-U<2\Delta\bigr)\\
&\qquad\ge (\Delta-6)g_\eta(A)\,\Delta g_\eta(2\Delta).
\end{aligned}
\end{equation}
\item If $\Delta\ge0$, $k\ge0$, and $A-\Delta-6-k\ge0$, then
\begin{equation}\label{eq:outerrectangle}
\begin{aligned}
&\Pr\bigl(A\le U+V<A+\Delta,\ 0\le V<R,\
 \Delta\le A+\Delta-U-k\le2\Delta+6\bigr)\\
&\qquad\le (\Delta+6)g_\eta(A-\Delta-6-k)\,
 \Delta g_\eta(0).
\end{aligned}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), integrate over
\[
 A-\Delta<U\le A-6,\qquad A-U\le V<A+\Delta-U .
\]
The second interval has length $\Delta$.  On this rectangle, the defining
conditions on the left of \eqref{eq:innerrectangle} hold: the sum lies in
$[A,A+\Delta)$, while $V\ge6$ and $V<2\Delta\le R$; moreover
$A+\Delta-U$ lies in $[\Delta+6,2\Delta)$.  Since $A-\Delta\ge0$, we have
$0\le U\le A$ on the first interval, and $0\le V<2\Delta$ on the second.
Gaussian densities decrease with absolute value, so
$g_\eta(U)\ge g_\eta(A)$ and $g_\eta(V)\ge g_\eta(2\Delta)$.  Integration
over the rectangle therefore gives (a).

For (b), the last constraint in the event forces
\[
 A-\Delta-6-k\le U\le A-k,
\]
an interval of length $\Delta+6$.  For fixed $U$, the strip condition
restricts $V$ to an interval of length $\Delta$.  On the first interval,
$U\ge A-\Delta-6-k\ge0$, so
$g_\eta(U)\le g_\eta(A-\Delta-6-k)$; for every $V$,
$g_\eta(V)\le g_\eta(0)$.  Integrating these two bounds proves (b).
\end{proof}

\begin{lemma}[comparison of the outer and inner density factors]
\label{lem:outerinnerdensity}
Let $b\ge1$, $\Delta\ge80b$, $\Delta\le N$, and $8bAN\le\eta$.  Then
\begin{equation}\label{eq:outerinnerdensity}
\begin{aligned}
&(\Delta+6)g_\eta(A-2N)\,\Delta g_\eta(0)\\
&\qquad\le e^{1/(2b)}(\Delta-6)g_\eta(A)\,
 \Delta g_\eta(2\Delta).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
First, $\Delta-6\ge48b$, so
\[
 \frac{\Delta+6}{\Delta-6}
 =1+\frac{12}{\Delta-6}
 \le1+\frac1{4b}\le e^{1/(4b)} .
\]
Next, $\Delta\le N$ and $8bAN\le\eta$ give
\[
 \frac{4AN-4N^2+4\Delta^2}{2\eta}
 \le\frac{2AN}{\eta}\le\frac1{4b}.
\]
After expanding $(A-2N)^2$, this is equivalent to
\[
 \exp\!\left(-\frac{(A-2N)^2}{2\eta}\right)
 \le e^{1/(4b)}
 \exp\!\left(-\frac{A^2}{2\eta}-\frac{(2\Delta)^2}{2\eta}\right).
\]
The normalization $g_\eta(0)$ supplies the same factor
$(2\pi\eta)^{-1/2}$ as $g_\eta(2\Delta)$.  Multiplying the two estimates and
including the common factor $\Delta/(2\pi\eta)$ proves
\eqref{eq:outerinnerdensity}.
\end{proof}

\begin{lemma}[scaled lower bound for an inner coordinate]
\label{lem:scaledinnerdensity}
Let $\sigma>0$, $i\ge1$, $\eta=i\sigma^2$, $A=m\sigma$, and
$d=\Delta/\sigma$.  If $\Delta\ge80$ and $192\Delta\le\sigma$, then
\begin{equation}\label{eq:scaledinnerdensity}
 e^{-m^2/(2i)}\frac{d^2}{8i}
 \le(\Delta-6)g_\eta(A)\,\Delta g_\eta(2\Delta).
\end{equation}
\end{lemma}

\begin{proof}
The right side equals
\[
 e^{-m^2/(2i)}
 \frac{\Delta(\Delta-6)}{2\pi i\sigma^2}
 \exp\!\left(-\frac{2\Delta^2}{i\sigma^2}\right).
\]
Since $2\Delta^2/(i\sigma^2)\le1/1000$, the exponential is at least
$999/1000$.  Also $\Delta-6\ge(37/40)\Delta$.  Consequently
\[
 8(\Delta-6)\exp\!\left(-\frac{2\Delta^2}{i\sigma^2}\right)
 \ge8\cdot\frac{37}{40}\cdot\frac{999}{1000}\,\Delta
 >2\pi\Delta .
\]
Rearranging this inequality gives \eqref{eq:scaledinnerdensity}.
\end{proof}

We now apply these coordinate estimates at the concrete scale
\eqref{eq:concretescale}.  Let $B$ and $v_\star$ be as in
Lemma~\ref{lem:explicitmajorant}, and let $j_\beta$ be the second coordinate
of $\beta\in B$.  Thus $j_\beta+1\le n$.  For $\omega=((u_\beta,v_\beta))$,
define the base cell
\[
\begin{aligned}
 \mathscr D_0=\{\omega:\ &A\le u_\beta+v_\beta<A+\Delta,\quad
 0\le v_\beta<R,\\
 &\Delta+6\le A+\Delta-u_\beta<2\Delta
 \quad\text{for every }\beta\in B\}.
\end{aligned}
\]
For $I\subseteq B$, put $k_\beta=\lceil N\rceil$ if $\beta\in I$ and
$k_\beta=0$ otherwise, and define $\mathscr D_I$ by replacing the last line
in $\mathscr D_0$ by
\[
 \Delta\le A+\Delta-u_\beta-k_\beta\le2\Delta+6 .
\]

\begin{proposition}[reference-box mass, shifts, and tail]
\label{prop:referenceboxes}
Assume \eqref{eq:concretescalehyp}--\eqref{eq:concretescale}, and let
$\Gamma$ be the independent Gaussian measure under which $(u_\beta,v_\beta)$
are independent centered pairs of variance $(j_\beta+1)\sigma^2$ in each
coordinate.  Then
\begin{equation}\label{eq:referenceboxlower}
 2v_\star\le v_{\rm ref}:=\Gamma(\mathscr D_0),
\end{equation}
for every $I\subseteq B$,
\begin{equation}\label{eq:referenceboxshift}
 \Gamma(\mathscr D_I)\le3v_{\rm ref},
\end{equation}
and
\begin{equation}\label{eq:referenceboxtail}
 \Gamma\{\omega:\exists\beta\in B\ \text{with }v_\beta\ge R\}
 \le\frac1\sigma .
\end{equation}
\end{proposition}

\begin{proof}
All coordinate events are products, so it suffices to compare one coordinate
at a time.  By Lemma~\ref{lem:concretescale},
$\Delta\ge80b\ge80$, $\Delta\le A$, $2\Delta\le R$, and
$192\Delta\le24N\le\sigma$.  Lemma~\ref{lem:gaussianrectangles}(a), followed
by Lemma~\ref{lem:scaledinnerdensity} with $m=na$ and $i=j_\beta+1$, gives
the lower bound
\[
 e^{-(na)^2/(2(j_\beta+1))}
 \frac{(\Delta/\sigma)^2}{8(j_\beta+1)}
\]
for the $\beta$-coordinate of $\Gamma(\mathscr D_0)$.  Since
$\Delta/\sigma=e^2/(4b^2na)$, this is exactly the factor indexed by $\beta$
in $2v_\star$.  Taking products proves \eqref{eq:referenceboxlower}.

For a shift, $0\le k_\beta\le N+1$.  The inequalities $8\Delta\le N$ and
$\Delta\ge80$ imply $\Delta+6+k_\beta\le2N$.  Also $A\ge2N$ and
$8bAN\le\sigma^2\le(j_\beta+1)\sigma^2$.  Hence
Lemma~\ref{lem:gaussianrectangles}(b), monotonicity of $g_\eta$ on
$[0,\infty)$, and Lemma~\ref{lem:outerinnerdensity} show that the
$\beta$-coordinate of $\Gamma(\mathscr D_I)$ is at most $e^{1/(2b)}$ times
the corresponding coordinate of $\Gamma(\mathscr D_0)$.  Taking the $b$
fold product yields
\[
 \Gamma(\mathscr D_I)\le e^{b/(2b)}v_{\rm ref}
 =e^{1/2}v_{\rm ref}<3v_{\rm ref},
\]
which is \eqref{eq:referenceboxshift}.

Finally, a union bound and Chebyshev's inequality give
\[
\begin{aligned}
 \Gamma\{\exists\beta:v_\beta\ge R\}
 &\le\sum_{\beta\in B}\frac{(j_\beta+1)\sigma^2}{R^2}
 =\frac{\sum_{\beta\in B}(j_\beta+1)}{\sigma^2}\\
 &\le\frac{bn}{\sigma^2}\le\frac1\sigma ,
\end{aligned}
\]
because $R=\sigma^2$ and $bn\le1000bn\le\sigma$.  This proves
\eqref{eq:referenceboxtail}.
\end{proof}

\subsection{Simplex volumes and weighted lattice-point counts}

For $\tau:B\to\RR$ and $c,N\in\RR$, put
\[
\mathscr K(\tau,c,N)=\left\{x\in\RR_{\ge0}^B:
\sum_\beta x_\beta<N,\ \sum_\beta\tau_\beta x_\beta\le c\right\}.
\]
Thus $\mathscr B(N)=\mathscr K(0,0,N)$ when $N>0$.  Set
$C_b=(2b)^b$.

\begin{lemma}[volume perturbation]\label{lem:volumeperturbation}
Let $N>0$ and $0\le s\le N$.  Then
\begin{equation}\label{eq:simplexperturb}
\operatorname{Vol}\mathscr B(N+s)
\le\left(1+C_b\frac{s}{N}\right)\operatorname{Vol}\mathscr B(N).
\end{equation}
If $0\le\tau_\beta\le1$ for every $\beta$ and $\tau_{\beta_0}\ge1/2$ for
some $\beta_0$, then for every $c$,
\begin{equation}\label{eq:weightedperturb}
\operatorname{Vol}\mathscr K(\tau,c+s,N+s)
\le\operatorname{Vol}\mathscr K(\tau,c,N)
+C_b\frac{s}{N}\operatorname{Vol}\mathscr B(N).
\end{equation}
\end{lemma}

\begin{proof}
We first prove a thin-slab estimate.  Let $t\ge0$, $N'\ge0$, and suppose
$c'\le c+\tau_{\beta_0}t$ and $N'\le N+t$.  If
$x\in\mathscr K(\tau,c',N')$ and $x_{\beta_0}>t$, then
$y=x-te_{\beta_0}$ belongs to $\mathscr K(\tau,c,N)$: indeed,
$\sum y_\beta<N'-t\le N$ and
$\sum\tau_\beta y_\beta\le c'-\tau_{\beta_0}t\le c$.  All remaining points
lie in the box whose $\beta_0$-side has length $t$ and whose other sides have
length $N'$.  Translation invariance therefore gives
\begin{equation}\label{eq:thinslab}
\operatorname{Vol}\mathscr K(\tau,c',N')
\le\operatorname{Vol}\mathscr K(\tau,c,N)+t(N')^{b-1}.
\end{equation}
For $b=0$, the first assertion is immediate because the underlying space is
a point.  For $b\ge1$, apply \eqref{eq:thinslab} with $t=2s$, $N'=N+s$;
for \eqref{eq:weightedperturb}, choose the coordinate $\beta_0$ and use
$c+s\le c+2s\tau_{\beta_0}$.  In either case the additional term is at most
\[
2s(N+s)^{b-1}\le2s(2N)^{b-1}
=\frac{s}{N}(2N)^b
=C_b\frac{s}{N}\left(\frac Nb\right)^b .
\]
The cube $[0,N/b)^B$ is contained in $\mathscr B(N)$, so
$(N/b)^b\le\operatorname{Vol}\mathscr B(N)$.  This proves both assertions.
\end{proof}

Now let $w_\beta\ge1$ and $W=\prod_\beta w_\beta$.  Define
\[
\mathscr L_w(\tau,c,N)=
\left\{a\in\NN^B:(a_\beta/w_\beta)_\beta\in\mathscr K(\tau,c,N)\right\}.
\]
This set is finite, since $0\le a_\beta\le Nw_\beta$.

\begin{lemma}[boxes and lattice-point counts]\label{lem:latticeboxes}
If $\tau\ge0$, then
\begin{equation}\label{eq:countlower}
W\operatorname{Vol}\mathscr K(\tau,c,N)
\le\operatorname{card}\mathscr L_w(\tau,c,N).
\end{equation}
If in addition $0\le\tau_\beta\le1$ for all $\beta$, then
\begin{equation}\label{eq:countupper}
\operatorname{card}\mathscr L_w(\tau,c,N)
\le W\operatorname{Vol}\mathscr K(\tau,c+b,N+b).
\end{equation}
\end{lemma}

\begin{proof}
For $a\in\NN^B$, let
\[
Q_a=\prod_\beta\left[\frac{a_\beta}{w_\beta},
                    \frac{a_\beta+1}{w_\beta}\right).
\]
These boxes are pairwise disjoint and $\operatorname{Vol}Q_a=W^{-1}$.
For $x\in\mathscr K(\tau,c,N)$, choose
$a_\beta=\lfloor w_\beta x_\beta\rfloor$.  Then $x\in Q_a$, and
$a_\beta/w_\beta\le x_\beta$; since $\tau\ge0$, the scaled lattice point
belongs to the same $\mathscr K$.  Covering by boxes and summing their
volumes proves \eqref{eq:countlower}.

Conversely, if $a\in\mathscr L_w(\tau,c,N)$ and $x\in Q_a$, then
$0\le x_\beta<a_\beta/w_\beta+1/w_\beta\le a_\beta/w_\beta+1$.  Hence
\[
\sum_\beta x_\beta<N+b,\qquad
\sum_\beta\tau_\beta x_\beta
\le\sum_\beta\tau_\beta a_\beta/w_\beta+b\le c+b ,
\]
where the last step uses $\tau_\beta\le1$.  Thus the union of the boxes is
contained in $\mathscr K(\tau,c+b,N+b)$, which gives
\eqref{eq:countupper}.
\end{proof}

The next two statements are the counting estimates used with the Gaussian
size data.  Recall $\Delta=\varepsilon N$ and $8\le\varepsilon\Delta$.  The
latter implies $N^{-1}\le\varepsilon^2/8\le\varepsilon$.  It also gives
$\Delta\ge8$ and, using $100(b+1)\varepsilon\le1$,
\begin{equation}\label{eq:Nradiusb}
N=\frac{\Delta}{\varepsilon}\ge\frac8{\varepsilon^2}
\ge\frac8\varepsilon\ge800(b+1),
\end{equation}
so in particular $b\le N$.

\begin{proposition}[weighted simplex count]\label{prop:simplexcount}
Assume $b\le N$ and $w_\beta\ge1$.  Then
\[
W\operatorname{Vol}\mathscr B(N)
\le\operatorname{card}\mathscr L_w(0,0,N)
\le W\bigl(1+C_b b\varepsilon\bigr)\operatorname{Vol}\mathscr B(N).
\]
\end{proposition}

\begin{proof}
The lower bound is \eqref{eq:countlower}.  For the upper bound, use
\eqref{eq:countupper}, then \eqref{eq:simplexperturb} with $s=b$, and finally
$b/N\le b\varepsilon$.
\end{proof}

\begin{proposition}[interior volume after removing a boundary strip]
\label{prop:interiorvolume}
Let $s=4b\Delta$.  Under the standing size hypotheses,
$0\le s\le N/2$.  If $V'=\operatorname{Vol}\mathscr B(N-s)$, then
\[
WV'\le\operatorname{card}\mathscr L_w(0,0,N-s)
\le\operatorname{card}\mathscr L_w(0,0,N),\qquad
0\le V'\le\operatorname{Vol}\mathscr B(N),
\]
and
\[
\bigl(1-8C_b b\varepsilon\bigr)\operatorname{Vol}\mathscr B(N)\le V'.
\]
\end{proposition}

\begin{proof}
Since $s=4b\varepsilon N$ and $100(b+1)\varepsilon\le1$, we have
$4b\varepsilon\le1/2$.  The first inequality follows from
\eqref{eq:countlower} at radius $N-s$ and monotonicity of the lattice-point
sets.  The second is monotonicity of volume.  By
\eqref{eq:simplexperturb}, applied with base radius $N-s$,
\[
\operatorname{Vol}\mathscr B(N)
\le\left(1+C_b\frac{s}{N-s}\right)V'.
\]
Consequently
\[
V'\ge\left(1-C_b\frac{s}{N-s}\right)\operatorname{Vol}\mathscr B(N),
\]
because $(1+u)^{-1}\ge1-u$ for $u\ge0$.  Finally $N-s\ge N/2$ and
$\Delta=\varepsilon N$ give
\[
C_b\frac{s}{N-s}\le2C_b\frac{s}{N}=8C_bb\varepsilon .
\]
\end{proof}

\subsection{Tree induction for local lattice comparisons}

The passage from atomwise estimates to arbitrary lattice trees is purely
order-theoretic.  A \emph{modular valuation} on a lattice $L$ is a monotone
real-valued function $\operatorname{val}$ satisfying
\[
\operatorname{val}(a\vee b)+\operatorname{val}(a\wedge b)
=\operatorname{val}(a)+\operatorname{val}(b).
\]
Write
\[
\operatorname{rel}(a,b)=\operatorname{val}(a)
-\operatorname{val}(a\wedge b),\qquad
d(a,b)=\operatorname{val}(a\vee b)-\operatorname{val}(a\wedge b).
\]
The following elementary calculus is the only order-theoretic input to the
tree induction.

\begin{lemma}[calculus of modular valuations]\label{lem:valuedlattice}
For all $a,b,c,a',b'$ in $L$,
\begin{gather}
d(a,b)=\operatorname{rel}(a,b)+\operatorname{rel}(b,a),\qquad
|\operatorname{val}a-\operatorname{val}b|\le d(a,b),
\label{eq:distancevaluation}\\
\operatorname{rel}(a,c)\le
\operatorname{rel}(a,b)+\operatorname{rel}(b,c),
\label{eq:reltriangle}\\
\operatorname{rel}(a\vee b,c)\le
\operatorname{rel}(a,c)+\operatorname{rel}(b,c).
\label{eq:reljoin}
\end{gather}
In particular, $d$ is symmetric, nonnegative, and satisfies the triangle
inequality.  Moreover,
\begin{equation}\label{eq:valuedlattice}
\begin{gathered}
d(a\vee b,a'\vee b')\le d(a,a')+d(b,b'),\\
d(a\wedge b,a'\wedge b')\le d(a,a')+d(b,b'),\\
|\operatorname{rel}(a,b)-\operatorname{rel}(a',b')|
\le d(a,a')+d(b,b').
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
The identity \eqref{eq:distancevaluation} follows from
\[
\operatorname{val}a+\operatorname{val}b
=\operatorname{val}(a\vee b)+\operatorname{val}(a\wedge b).
\]
Both $\operatorname{val}a$ and $\operatorname{val}b$ lie in the interval
whose endpoints are $\operatorname{val}(a\wedge b)$ and
$\operatorname{val}(a\vee b)$, which gives the second assertion.

For \eqref{eq:reltriangle}, put $u=(a\wedge b)\vee(b\wedge c)$.  Then
$u\le b$ and $a\wedge b\wedge c\le a\wedge c$.  Modularity and monotonicity
give
\[
\begin{aligned}
\operatorname{val}(a\wedge b)+\operatorname{val}(b\wedge c)
&=\operatorname{val}u+\operatorname{val}(a\wedge b\wedge c)\\
&\le \operatorname{val}b+\operatorname{val}(a\wedge c).
\end{aligned}
\]
Rearranging this inequality yields \eqref{eq:reltriangle}.  The triangle
inequality for $d$ follows by adding \eqref{eq:reltriangle} to the same
inequality with $a$ and $c$ interchanged.

For \eqref{eq:reljoin}, let $z=(a\wedge c)\vee(b\wedge c)$.  Since
$z\le(a\vee b)\wedge c$, another application of modularity gives
\[
\begin{aligned}
\operatorname{rel}(a\vee b,c)
&\le \operatorname{val}(a\vee b)-\operatorname{val}z\\
&=\operatorname{rel}(a,c)+\operatorname{rel}(b,c)
 -\bigl(\operatorname{val}(a\wedge b)
       -\operatorname{val}(a\wedge b\wedge c)\bigr)\\
&\le\operatorname{rel}(a,c)+\operatorname{rel}(b,c).
\end{aligned}
\]
If $c\le c'$, then $\operatorname{rel}(a,c')\le\operatorname{rel}(a,c)$.
Applying \eqref{eq:reljoin} with $c=a'\vee b'$ therefore proves the relative
rank bound for $a\vee b$ relative to $a'\vee b'$; interchanging the primed
and unprimed elements proves the first line of \eqref{eq:valuedlattice}.
The second line follows by applying the first in the opposite lattice, with
the modular valuation $-\operatorname{val}$.

Finally, two applications of \eqref{eq:reltriangle} give
\[
\begin{aligned}
\operatorname{rel}(a,b)
&\le\operatorname{rel}(a,a')+\operatorname{rel}(a',b)\\
&\le\operatorname{rel}(a',b')+d(a,a')+d(b,b').
\end{aligned}
\]
Interchanging $(a,b)$ and $(a',b')$ gives the reverse inequality and hence
the last line of \eqref{eq:valuedlattice}.
\end{proof}

\begin{lemma}[relative lengths under a normalized lift]
\label{lem:liftlengthpropagation}
Let $\operatorname{Lift}:\Omega\to\mathcal N$ be a monotone map between
lattices with modular valuations, both denoted by $\mu$.  Fix $E,M$ in
$\Omega$ and $\eta\ge0$, and suppose that, for every $S\le M$,
\begin{equation}\label{eq:abstractliftlength}
 0\le \mu(\operatorname{Lift}S)
 -\bigl(\mu S-\mu(S\wedge E)\bigr)\le\eta .
\end{equation}
Suppose also that $\operatorname{Lift}(S\wedge S')=
\operatorname{Lift}S\wedge\operatorname{Lift}S'$ whenever $E\le S'$.
Let $S\le M$.
\begin{enumerate}[label=(\alph*)]
\item If $E\le S,S'$ and $S'\le M$, then
\begin{equation}\label{eq:liftrelativeerror}
 \left|\operatorname{rel}(S,S')-
 \operatorname{rel}(\operatorname{Lift}S,\operatorname{Lift}S')\right|
 \le\eta
\end{equation}
and
\begin{equation}\label{eq:liftjoinerror}
 \operatorname{rel}\bigl(\operatorname{Lift}(S\vee S'),
 \operatorname{Lift}S\vee\operatorname{Lift}S'\bigr)\le2\eta .
\end{equation}
\item If $S'\le S$, then
\begin{equation}\label{eq:liftmonotonelength}
 \mu(\operatorname{Lift}S)-\mu(\operatorname{Lift}S')
 \le\mu S-\mu S'+\eta .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Under the hypotheses of (a), put
\[
 \delta(T)=\mu(\operatorname{Lift}T)-(\mu T-\mu E).
\]
For $T\in\{S,S',S\vee S',S\wedge S'\}$, we have $E\le T\le M$, and hence
$0\le\delta(T)\le\eta$ by \eqref{eq:abstractliftlength}.  Since the lift
preserves the meet of $S$ and $S'$,
\[
\begin{aligned}
&\operatorname{rel}(\operatorname{Lift}S,\operatorname{Lift}S')
-\operatorname{rel}(S,S')\\
&\qquad=\mu(\operatorname{Lift}S)-\mu(\operatorname{Lift}(S\wedge S'))
 -\mu S+\mu(S\wedge S')\\
&\qquad=\delta(S)-\delta(S\wedge S').
\end{aligned}
\]
The last difference lies between $-\eta$ and $\eta$, proving
\eqref{eq:liftrelativeerror}.

Monotonicity gives
$\operatorname{Lift}S\vee\operatorname{Lift}S'
\le\operatorname{Lift}(S\vee S')$.  Expanding the valuation of the join
by modularity, and using meet preservation and source modularity, gives
\[
\begin{aligned}
&\operatorname{rel}\bigl(\operatorname{Lift}(S\vee S'),
 \operatorname{Lift}S\vee\operatorname{Lift}S'\bigr)\\
&\qquad=\delta(S\vee S')-\delta(S)-\delta(S')+\delta(S\wedge S')\\
&\qquad\le 2\eta .
\end{aligned}
\]
This is \eqref{eq:liftjoinerror}.

For (b), apply the two ends of \eqref{eq:abstractliftlength} separately to
$S$ and $S'$:
\[
\begin{aligned}
\mu(\operatorname{Lift}S)-\mu(\operatorname{Lift}S')
&\le \mu S-\mu(S\wedge E)+\eta
 -\mu S'+\mu(S'\wedge E)\\
&\le\mu S-\mu S'+\eta ,
\end{aligned}
\]
where $S'\le S$ gives $\mu(S'\wedge E)\le\mu(S\wedge E)$.
\end{proof}

\begin{lemma}[comparison of tree evaluations]\label{lem:treecomparison}
Let $L,L'$ be lattices with modular valuations, and let $f:L\to L'$ be
monotone.  Fix $O,M\in L$, $c\in\RR$, and $e\ge0$.  Suppose:
\begin{enumerate}[label=(\roman*)]
\item $f(S\wedge S')=f(S)\wedge f(S')$ whenever $O\le S'$;
\item if $O\le S\le M$, then
$|\operatorname{val}f(S)-(\operatorname{val}S-c)|\le e$.
\end{enumerate}
Let $s_a\in L$ and $b_a\in L'$ be the source and target values of the atoms.
Assume $O\le s_a\le M$ and $d(f(s_a),b_a)\le e$ for every atom.  Evaluate
trees $x,y$ in $L$ and $L'$ using $(\vee,\wedge)$ and denote the evaluations
by $S_x,S_y$ and $B_x,B_y$.  Then
\[
d(f(S_x),B_x)\le(5|x|-4)e,
\]
and consequently
\begin{equation}\label{eq:treecomparison}
|\operatorname{rel}(S_x,S_y)-\operatorname{rel}(B_x,B_y)|
\le5(|x|+|y|)e .
\end{equation}
\end{lemma}

\begin{proof}
First, if $O\le S,S'\le M$, then
\begin{equation}\label{eq:joinapprox}
d\bigl(f(S\vee S'),f(S)\vee f(S')\bigr)\le4e .
\end{equation}
Indeed, monotonicity gives $f(S)\vee f(S')\le f(S\vee S')$.  Hypothesis (i)
identifies $f(S)\wedge f(S')$ with $f(S\wedge S')$.  Expanding the valuation
of $f(S)\vee f(S')$ by modularity and applying (ii) at
$S,S',S\wedge S',S\vee S'$ proves \eqref{eq:joinapprox}.

Now induct on $x$.  An atom has error at most $e=(5|x|-4)e$.  At a supremum,
use \eqref{eq:joinapprox}, the first line of \eqref{eq:valuedlattice}, and the
two induction hypotheses.  The error is at most
\[
4e+(5|x_1|-4)e+(5|x_2|-4)e=(5|x|-4)e .
\]
At an infimum, hypothesis (i) gives
$f(S_{x_1}\wedge S_{x_2})=f(S_{x_1})\wedge f(S_{x_2})$, so the second line of
\eqref{eq:valuedlattice} and induction give an even smaller bound.

For \eqref{eq:treecomparison}, hypothesis (ii) at $S_x$ and
$S_x\wedge S_y$, together with (i), yields
\[
|\operatorname{rel}(S_x,S_y)
-\operatorname{rel}(f(S_x),f(S_y))|\le2e .
\]
The last line of \eqref{eq:valuedlattice} and the first assertion give
\[
|\operatorname{rel}(f(S_x),f(S_y))-\operatorname{rel}(B_x,B_y)|
\le(5|x|-4)e+(5|y|-4)e .
\]
Addition of these bounds proves the claim.
\end{proof}

\begin{corollary}[submodule length from local comparisons]
\label{cor:submodulartree}
Let $\mathcal V$ have finite dimension $D>0$ and let $m>0$.  On its submodule
lattice use the valuation $\operatorname{val}(S)=(m/D)\dim S$.  Under the
hypotheses of Lemma~\ref{lem:treecomparison}, with source trees $x,x'$ and
target Gaussian lifts $B_x,B_{x'}$, one has
\[
\left|m\ell(x,x')-\operatorname{rel}(B_x,B_{x'})\right|
\le5(|x|+|x'|)e .
\]
In particular, if $e=C_0\varepsilon m$, the error is at most
$5C_0(|x|+|x'|)\varepsilon m$.
\end{corollary}

\begin{proof}
For submodules $S,T$,
\[
\begin{aligned}
\operatorname{rel}(S,T)
&=\frac mD\bigl(\dim S-\dim(S\cap T)\bigr)\\
&=\frac mD\bigl(\dim(S+T)-\dim T\bigr)=m\ell(S,T).
\end{aligned}
\]
Insert this identity in \eqref{eq:treecomparison}.
\end{proof}

\subsection{Weighted cell meshes and reference-cell selection}

Let $w_\beta\ge1$ be weights on $B$, and put $W=\prod_{\beta\in B}w_\beta$.
For $a\ge0$ and $\Delta>0$, define the weighted cell mesh
\[
\mathsf T_w(a,\Delta)=\left\{t\in\NN^B:
 a\le t_\beta/w_\beta<a+\Delta\quad(\beta\in B)\right\}.
\]
The next two lemmas are independent of the module structure of the cells.

\begin{lemma}[cardinality of a weighted mesh]\label{lem:meshcardinality}
If $\Delta\ge1$, then
\[
W(\Delta-1)^b\le\operatorname{card}\mathsf T_w(a,\Delta)
\le W(\Delta+1)^b .
\]
If in addition $8\le\varepsilon\Delta$ and
$100(b+1)\varepsilon\le1$, then
\begin{equation}\label{eq:meshcardinality}
(1-b\varepsilon)W\Delta^b
\le\operatorname{card}\mathsf T_w(a,\Delta)
\le(1+2b\varepsilon)W\Delta^b .
\end{equation}
\end{lemma}

\begin{proof}
The number of integers in
$[\lceil aw_\beta\rceil,\lceil(a+\Delta)w_\beta\rceil)$ differs from
$\Delta w_\beta$ by at most $1$.  Taking the product over $\beta$ proves the
first assertion.  For \eqref{eq:meshcardinality}, use $1\le\varepsilon\Delta$
to obtain $\Delta+1\le(1+\varepsilon)\Delta$ and
$\Delta-1\ge(1-\varepsilon)\Delta$.  Since $2b\varepsilon\le1$, induction on
$b$ gives $(1+\varepsilon)^b\le1+2b\varepsilon$, while Bernoulli's inequality
gives $(1-\varepsilon)^b\ge1-b\varepsilon$.
\end{proof}

\begin{lemma}[simultaneous mass and kernel selection]
\label{lem:finiteselection}
Let $T_1,T_2$ be finite sets, let $m_t,k_t\ge0$ be real numbers indexed by
their union, and let $V,r>0$.  Suppose
$0\le\eta\le1/3$ and $0<\varepsilon\le1/15$, that $T_1$ is nonempty, and that
\begin{gather*}
\operatorname{card}T_1\le(1+\eta)V,\qquad
(1-\eta)V\le\operatorname{card}T_2,\\
(1-\eta)Vr\le\sum_{t\in T_1}m_t,\qquad
\sum_{t\in T_2}m_t\le(1+\eta)Vr,\\
\sum_{t\in T_1}k_t\le\eta\varepsilon Vr,\\
m_t-k_t\le m_{t'}\qquad(t\in T_1,\ t'\in T_2).
\end{gather*}
Then there is $t\in T_1$ such that
\[
|m_t-r|\le5\eta r,\qquad k_t\le5\eta r .
\]
\end{lemma}

\begin{proof}
Averaging over $T_2$, and using
$1+\eta\le(1-\eta)(1+4\eta)$, gives $t'\in T_2$ with
\begin{equation}\label{eq:selectionouter}
m_{t'}\le(1+4\eta)r .
\end{equation}
Next,
\[
\sum_{t\in T_1}(\varepsilon m_t-k_t)
\ge\varepsilon(1-2\eta)Vr .
\]
Since $\operatorname{card}T_1\le(1+\eta)V$ and
$(1+\eta)(1-3\eta)\le1-2\eta$, averaging over $T_1$ gives $t\in T_1$ with
\begin{equation}\label{eq:selectioninner}
\varepsilon(1-3\eta)r\le\varepsilon m_t-k_t .
\end{equation}
The shift hypothesis and \eqref{eq:selectionouter} yield
$m_t\le k_t+(1+4\eta)r$.  Substitution in \eqref{eq:selectioninner}
therefore gives
\[
(1-\varepsilon)k_t\le7\eta\varepsilon r .
\]
Because $7\varepsilon/(1-\varepsilon)\le1$ for
$\varepsilon\le1/15$, we obtain $k_t\le\eta r$.  Consequently
$m_t\le(1+5\eta)r$.  On the other hand, $k_t\ge0$ and
\eqref{eq:selectioninner} imply $m_t\ge(1-3\eta)r$.  These two bounds prove
the claim.
\end{proof}

\begin{lemma}[shift and kernel bounds for cell systems]
\label{lem:cellshiftkernel}
Let $Z_t$ be submodules of $\mathcal N$, write $m_t=\mu Z_t$ and
$k_t=\mu(Z_t\cap\mathcal K)$ for a fixed submodule $\mathcal K$.
\begin{enumerate}
\item If $\Theta:\mathcal N\to\mathcal N$ is linear,
$\Theta(Z_t)\le Z_{t'}$, and $\ker\Theta\le\mathcal K$, then
\[
m_t-k_t\le m_{t'} .
\]
\item For a finite set $T$, put $Z_T=\bigvee_{t\in T}Z_t$.  If
\[
\mu(Z_T\cap\mathcal K)=\sum_{t\in T}\mu(Z_t\cap\mathcal K)
\]
and $Z_T\le\mathcal D$, then
\[
\sum_{t\in T}k_t\le\mu(\mathcal D\cap\mathcal K).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), rank--nullity for $\Theta|_{Z_t}$ gives
\[
\mu\Theta(Z_t)=m_t-\mu(Z_t\cap\ker\Theta)\ge m_t-k_t ,
\]
and $\Theta(Z_t)\le Z_{t'}$ gives
$\mu\Theta(Z_t)\le m_{t'}$.  Part (ii) follows from the assumed additivity
and $Z_T\cap\mathcal K\le\mathcal D\cap\mathcal K$.
\end{proof}

\begin{lemma}[normalization of strip masses]\label{lem:stripmass}
Assume $r>0$, $8\le\varepsilon\Delta$ and
$100(b+1)\varepsilon\le1$, and put
$\eta=(13b+1)\varepsilon$.  Let $M(a)\ge0$ and suppose that there are
nonnegative quantities $g_-(a),g_+(a)$ such that
\begin{equation}\label{eq:stripliftinput}
g_-(a)\le M(a)\le g_+(a)+\varepsilon^2r\Delta^b
\end{equation}
and
\begin{equation}\label{eq:stripdensityinput}
\begin{aligned}
|g_-(a)-r(\Delta-6)^b|
&\le10b\varepsilon\,r(\Delta-6)^b,\\
|g_+(a)-r(\Delta+5)^b|
&\le10b\varepsilon\,r(\Delta+5)^b .
\end{aligned}
\end{equation}
Then
\begin{equation}\label{eq:stripmass}
(1-\eta)r\Delta^b\le M(a)\le(1+\eta)r\Delta^b .
\end{equation}
\end{lemma}

\begin{proof}
Since $6\le\varepsilon\Delta$, the same binomial estimates as in
Lemma~\ref{lem:meshcardinality} give
\[
(1-b\varepsilon)\Delta^b\le(\Delta-6)^b,\qquad
(\Delta+5)^b\le(1+2b\varepsilon)\Delta^b .
\]
Consequently, the lower halves of
\eqref{eq:stripliftinput}--\eqref{eq:stripdensityinput} imply
\[
M(a)\ge(1-10b\varepsilon)(1-b\varepsilon)r\Delta^b
\ge(1-11b\varepsilon)r\Delta^b
\ge(1-\eta)r\Delta^b .
\]
For the upper bound, they imply
\[
M(a)\le\left((1+10b\varepsilon)(1+2b\varepsilon)
+\varepsilon^2\right)r\Delta^b .
\]
Expanding the coefficient and using $100b\varepsilon\le1$ and
$\varepsilon\le1/100$ gives
\[
20b^2\varepsilon^2+\varepsilon^2
\le\frac15b\varepsilon+\frac1{100}\varepsilon
\le(b+1)\varepsilon .
\]
The coefficient is therefore at most $1+(13b+1)\varepsilon$.
\end{proof}

\begin{proposition}[existence of a common reference cell]
\label{prop:commoncellselection}
Assume $r>0$, $8\le\varepsilon\Delta$ and
$100(b+1)\varepsilon\le1$, and put
\[
\eta=(13b+1)\varepsilon,\qquad
T_1=\mathsf T_w(2\Delta,\Delta),\qquad
T_2=\mathsf T_w(3\Delta,\Delta),\qquad V=W\Delta^b .
\]
Let $m_t,k_t\ge0$ be defined on $T_1\cup T_2$, and suppose
\begin{align}
(1-\eta)r\Delta^b&\le\sum_{t\in T_1}m_t,
&\sum_{t\in T_2}m_t&\le(1+\eta)r\Delta^b,
\label{eq:cellstripmass}\\
\sum_{t\in T_1}k_t&\le5b\varepsilon^2r\Delta^b,&&
\label{eq:cellkernelsum}\\
m_t-k_t&\le m_{t'}&&(t\in T_1,\ t'\in T_2).
\label{eq:cellshiftdominance}
\end{align}
Then there is $t\in T_1$ satisfying
\begin{equation}\label{eq:commoncellselection}
|Wm_t-r|\le C_0\varepsilon r,
\qquad Wk_t\le C_0\varepsilon r,
\qquad C_0=5(13b+1).
\end{equation}
In particular, $2\Delta\le t_\beta/w_\beta<3\Delta$ for every $\beta$.
\end{proposition}

\begin{proof}
The smallness hypothesis gives $\varepsilon\le1/100$,
$\eta\le1/3$, and $\Delta\ge8$.  Lemma~\ref{lem:meshcardinality} and the
definition of $\eta$ give
\[
\operatorname{card}T_1\le(1+\eta)V,\qquad
(1-\eta)V\le\operatorname{card}T_2 .
\]
The lower bound also shows that $T_1$ is nonempty.  Moreover
$5b\varepsilon^2r\Delta^b\le\eta\varepsilon r\Delta^b$.
Apply Lemma~\ref{lem:finiteselection} with target mass $r/W$, using
$V(r/W)=r\Delta^b$.  Multiplication of the resulting two inequalities by
$W$ proves \eqref{eq:commoncellselection}.
\end{proof}

The strip-mass inequalities \eqref{eq:cellstripmass}, the kernel sum
\eqref{eq:cellkernelsum}, and the shift inequality
\eqref{eq:cellshiftdominance} are properties of the cell decomposition; the finite selection argument does not replace their proofs. For the concrete cell system of Sections~7.10--7.11 they are verified in Section~\ref{sec:commoncellnote}, Lemmas~\ref{lem:m1}--\ref{lem:m3}.  Lemma~\ref{lem:stripmass} reduces the first of these to inner and outer
Gaussian cell estimates.  The index comparison in the shift inequality is
automatic: if $t\in T_1$ and $t'\in T_2$, then
$t_\beta/w_\beta<3\Delta\le t'_\beta/w_\beta$, hence $t_\beta\le t'_\beta$.
Lemma~\ref{lem:cellshiftkernel}(i) therefore reduces
\eqref{eq:cellshiftdominance} to constructing the corresponding shift
operator with kernel contained in $\mathcal K$.  Likewise, part (ii) reduces
\eqref{eq:cellkernelsum} to the bounded-cell kernel estimate
$\mu(\mathcal D\cap\mathcal K)\le5b\varepsilon^2r\Delta^b$ and the finite
additivity of the cell decomposition.

\begin{lemma}[reference-cell normalization]\label{lem:referencecell}
Use the Gaussian size data of Proposition~\ref{prop:sizeconstruction}, and
suppose that the reference-lift discrepancy is represented by the narrow
reference cell:
\begin{equation}\label{eq:referenceidentity}
v=\Gamma_{j,\sigma^2}\bigl(\mathcal C_+(\mathscr B(N))\bigr).
\end{equation}
Then
\begin{equation}\label{eq:referencecell}
|v-r\operatorname{Vol}\mathscr B(N)|
\le10b\varepsilon\,r\operatorname{Vol}\mathscr B(N),
\end{equation}
and consequently
\begin{equation}\label{eq:referencebounds}
r\operatorname{Vol}\mathscr B(N)\le2v,\qquad
r\Delta^b\le2v,\qquad v\ge v_0/2 .
\end{equation}
\end{lemma}

\begin{proof}
The simplex $\mathscr B(N)$ is measurable and is contained in
$0\le x_\beta<N\le4N$.  Lemma~\ref{lem:cellcomparison}, applied with
$G=\mathscr B(N)$, therefore gives \eqref{eq:referencecell}.  The standing
hypothesis $100(b+1)\varepsilon\le1$ gives $10b\varepsilon\le1/2$, so the
first claim of \eqref{eq:referencebounds} follows.  Since
$b\Delta=b\varepsilon N\le N$, the cube $[0,\Delta)^B$ is contained in
$\mathscr B(N)$; hence $\Delta^b\le\operatorname{Vol}\mathscr B(N)$, which
gives the second claim.  The last claim follows by combining the lower half
of \eqref{eq:referencecell} with \eqref{eq:volumecal}.
\end{proof}

The next proposition compares the total mass carried by a reference cell
with the reference discrepancy.  It is deliberately stated in purely
numerical terms, so that the counting and density inputs can be checked
independently of the module-theoretic construction.

\begin{proposition}[total mass of a reference cell]
\label{prop:totalmass}
Let $W,r,V,v>0$, $m,q,C,C_0\ge0$, and $0<\varepsilon\le1$, and suppose
$10b\varepsilon\le1/2$.  Assume
\begin{gather}
WV\le q\le W(1+C\varepsilon)V,
\label{eq:totalmasscount}\\
|Wm-r|\le C_0\varepsilon r,
\label{eq:totalmasscell}\\
|v-rV|\le10b\varepsilon\,rV .
\label{eq:totalmassreference}
\end{gather}
Then
\begin{equation}\label{eq:totalmass}
|qm-v|\le2\bigl(C+(1+C)C_0+10b\bigr)\varepsilon v .
\end{equation}
\end{proposition}

\begin{proof}
Put $E=\varepsilon rV$.  The two ends of \eqref{eq:totalmasscell} give
\[
rV-C_0E\le VWm\le rV+C_0E .
\]
Moreover, multiplying the upper end by $1+C\varepsilon$ and using
$\varepsilon\le1$ yields
\[
\begin{aligned}
(1+C\varepsilon)VWm
&\le rV+CE+(1+C\varepsilon)C_0E\\
&\le rV+\bigl(C+(1+C)C_0\bigr)E .
\end{aligned}
\]
Since $m\ge0$, \eqref{eq:totalmasscount} allows us to replace $VWm$ by $qm$
in the lower bound and $(1+C\varepsilon)VWm$ by $qm$ in the upper bound.
Thus
\[
rV-C_0E\le qm\le
rV+\bigl(C+(1+C)C_0\bigr)E .
\]
Subtracting $v$ and using \eqref{eq:totalmassreference} gives
\[
|qm-v|\le\bigl(C+(1+C)C_0+10b\bigr)E .
\]
Finally, \eqref{eq:totalmassreference} and $10b\varepsilon\le1/2$ imply
$rV\le2v$, hence $E\le2\varepsilon v$.  This proves \eqref{eq:totalmass}.
\end{proof}

\begin{corollary}[Gaussian total-mass estimate]\label{cor:totalmass}
Under the standing size hypotheses, let $w_\beta\ge1$ and
$W=\prod_\beta w_\beta$.  Suppose that a reference cell has mass $m_t$
satisfying
\[
|Wm_t-r|\le C_0\varepsilon r
\]
for some $C_0\ge0$, and that \eqref{eq:referenceidentity} holds.  Then
\[
\left|\operatorname{card}\mathscr L_w(0,0,N)\,m_t-v\right|
\le U_4(C_0)\,\varepsilon v,
\]
where
\[
U_4(C_0)=2\bigl(bC_b+(1+bC_b)C_0+10b\bigr).
\]
\end{corollary}

\begin{proof}
By \eqref{eq:Nradiusb}, Proposition~\ref{prop:simplexcount} applies with
$C=bC_b$.  Use Lemma~\ref{lem:referencecell} for the reference estimates,
and apply Proposition~\ref{prop:totalmass} with $m=m_t$,
$V=\operatorname{Vol}\mathscr B(N)$, and
\[
q=\operatorname{card}\mathscr L_w(0,0,N).
\]
\end{proof}

\subsection{Interior filling and the local disintegration map}

We now record the module-theoretic interpretation of the two preceding
counting estimates.  Let $\Omega$ be the source module and let $\mathcal N$
be the target module of the Gaussian resolution.  Their submodule lattices
carry modular valuations, all denoted by $\mu$; on the $q$-fold direct sum
the valuation is the sum of the coordinate valuations.  Let $E\le O\le M$
in $\Omega$, and put
\[
v=\mu M-\mu O .
\]
The lift $Z\mapsto\operatorname{Lift}Z$ is monotone, preserves the relevant
meets, and sends the top of $\Omega$ to the top of $\mathcal N$.  Its
primitive comparison with the source valuation is
\begin{equation}\label{eq:primitivelift}
\mu(Z\wedge M)-\mu E
\le\mu(\operatorname{Lift}Z)
\le\mu(Z\wedge M)-\mu E+\varepsilon^2r\Delta^b .
\end{equation}
This is an estimate for the resolution itself.  The following proposition
deduces the normalized form used in the counting arguments.

\begin{proposition}[normalized lift estimates]\label{prop:liftbounds}
Assume \eqref{eq:primitivelift} and \eqref{eq:referencebounds}.  If
$O\le Z\le M$, then
\begin{equation}\label{eq:liftbounds}
\mu Z-\mu E\le\mu(\operatorname{Lift}Z)
\le\mu Z-\mu E+2\varepsilon v .
\end{equation}
In particular,
\begin{equation}\label{eq:lifttopbounds}
\mu M-\mu E\le\mu\mathcal N
\le\mu M-\mu E+2\varepsilon v .
\end{equation}
\end{proposition}

\begin{proof}
Since $Z\le M$, we have $Z\wedge M=Z$.  Moreover $\varepsilon\le1$ and
$r\Delta^b\le2v$ give $\varepsilon^2r\Delta^b\le2\varepsilon v$.  This proves
\eqref{eq:liftbounds}.  Taking $Z=M$ and using
$\operatorname{Lift}M=\mathcal N$ gives \eqref{eq:lifttopbounds}.
\end{proof}

For a reference cell, let $Z_t\le\mathcal N$, $m_t=\mu Z_t$, and let
$k_t=\mu(Z_t\cap\mathcal K)$ be the mass lost in the resolution kernel.
Write $q=\operatorname{card}\mathscr L_w(0,0,N)$ and let
\[
\Phi:\mathcal N^{\,q}\longrightarrow\mathcal N
\]
be the map adding the monomial images indexed by
$\mathscr L_w(0,0,N)$.  Define
\[
\mathcal P_t=\Phi(Z_t^{\,q}),\qquad
f_t(Z)=Z_t^{\,q}\cap\Phi^{-1}(\operatorname{Lift}Z).
\]
Thus $f_t(Z)$ is a submodule of $\mathcal N^{\,q}$, and
$\mu(Z_t^{\,q})=qm_t$.

\begin{proposition}[Frobenius-slicing criterion]\label{prop:frobeniusslicing}
Let $\mathscr A$ be a finite totally ordered set of cardinality $q$, let
$U_a$ be submodules of $\mathcal N$, and let $f_a$ be linear maps defined on
an ambient module containing them.  Suppose that, for some $d\ge0$,
\begin{equation}\label{eq:slicerank}
d\le\mu f_a(U_a)\qquad(a\in\mathscr A),
\end{equation}
and that earlier slices are killed by later maps:
\begin{equation}\label{eq:slicecross}
U_b\le\ker f_a\qquad(b<a).
\end{equation}
Put $F=\bigvee_{a\in\mathscr A}U_a$.  Then
\begin{equation}\label{eq:slicejoin}
qd\le\mu F .
\end{equation}
Consequently, if $F\le\mathcal P_t$ and
$F\cap\operatorname{Lift}O=0$, then
\begin{equation}\label{eq:slicefilling}
qd+\mu(\operatorname{Lift}O)
\le\mu(\mathcal P_t\vee\operatorname{Lift}O).
\end{equation}
\end{proposition}

\begin{proof}
For submodules $A,H$ and a linear map $f$ with $H\le\ker f$, restriction of
$f$ to $A+H$ has image $f(A)$ and kernel containing $H$.  The rank--nullity
formula therefore gives
\begin{equation}\label{eq:sliceone}
\mu f(A)+\mu H\le\mu(A+H).
\end{equation}
Now enumerate $\mathscr A$ in increasing order and induct on its initial
segments.  If $H_a=\bigvee_{b<a}U_b$, then \eqref{eq:slicecross} gives
$H_a\le\ker f_a$.  Applying \eqref{eq:sliceone} with $A=U_a$, $H=H_a$, and
$f=f_a$, and then using \eqref{eq:slicerank}, increases the valuation of the
partial join by at least $d$ at every step.  This proves
\eqref{eq:slicejoin}.  Finally, $F\cap\operatorname{Lift}O=0$ gives
$\mu(F\vee\operatorname{Lift}O)=\mu F+\mu(\operatorname{Lift}O)$, and
$F\le\mathcal P_t$ gives
$F\vee\operatorname{Lift}O\le\mathcal P_t\vee\operatorname{Lift}O$.
\end{proof}

For a reference cell, the Frobenius slices are required to satisfy
\eqref{eq:slicerank} with $d=m_t-k_t$, the cross-killing relation
\eqref{eq:slicecross}, and the two support conditions in the last sentence of
Proposition~\ref{prop:frobeniusslicing}, with
$q=q_-$ and $\mathscr A=\mathscr L_w(0,0,N-s)$.  Under these conditions,
\eqref{eq:slicefilling} is precisely the numerical filling inequality used
next.

\begin{proposition}[interior-counting defect]\label{prop:interiordefect}
Assume the reference-cell estimates
\begin{equation}\label{eq:referencemasskernel}
|Wm_t-r|\le C_0\varepsilon r,\qquad
Wk_t\le C_0\varepsilon r,\qquad C_0\ge0,
\end{equation}
and the reference estimate \eqref{eq:referencecell}.  Let
$U_2=8bC_b$, $s=4b\Delta$, $q_-=
\operatorname{card}\mathscr L_w(0,0,N-s)$, and
$V'=\operatorname{Vol}\mathscr B(N-s)$.  Suppose the Frobenius-slicing
inclusion gives the numerical filling inequality
\begin{equation}\label{eq:fillinginequality}
q_-(m_t-k_t)+\mu(\operatorname{Lift}O)
\le\mu(\mathcal P_t\vee\operatorname{Lift}O).
\end{equation}
Then
\begin{equation}\label{eq:interiordefect}
\mu\mathcal N-\mu(\mathcal P_t\vee\operatorname{Lift}O)
\le U_5(C_0)\varepsilon v,
\end{equation}
where
\[
U_5(C_0)=2(U_2+2C_0+10b)+2 .
\]
\end{proposition}

\begin{proof}
Proposition~\ref{prop:interiorvolume} gives
\begin{equation}\label{eq:interiorcountused}
WV'\le q_-,\qquad 0\le V'\le V:=\operatorname{Vol}\mathscr B(N),
\qquad (1-U_2\varepsilon)V\le V'.
\end{equation}
The two estimates in \eqref{eq:referencemasskernel} imply
\[
W(m_t-k_t)\ge r-2C_0\varepsilon r .
\]
Since $m_t-k_t\ge0$, multiplying by $V'$ and using $WV'\le q_-$ gives
\begin{equation}\label{eq:qminuslower}
q_-(m_t-k_t)\ge rV'-2C_0\varepsilon rV'.
\end{equation}
On the other hand, \eqref{eq:lifttopbounds} and the lower bound for
$\operatorname{Lift}O$ in \eqref{eq:liftbounds} give
\[
\mu\mathcal N
\le v+\mu(\operatorname{Lift}O)+2\varepsilon v .
\]
Combining this with \eqref{eq:fillinginequality} and
\eqref{eq:qminuslower}, we obtain
\[
\mu\mathcal N-\mu(\mathcal P_t\vee\operatorname{Lift}O)
\le v-rV'+2C_0\varepsilon rV'+2\varepsilon v .
\]
Finally, \eqref{eq:referencecell}, $V'\le V$, and
$V-V'\le U_2\varepsilon V$ yield
\[
v-rV'+2C_0\varepsilon rV'
\le(U_2+2C_0+10b)\varepsilon rV .
\]
Finally, \eqref{eq:referencecell} and $10b\varepsilon\le1/2$ give
$rV\le2v$.  Addition of the remaining term $2\varepsilon v$ proves
\eqref{eq:interiordefect}.
\end{proof}

\begin{proposition}[valuation error of the local disintegration map]
\label{prop:localvaluation}
Assume the total-mass estimate
\begin{equation}\label{eq:localtotalinput}
|qm_t-v|\le U_4(C_0)\varepsilon v
\end{equation}
and the interior-defect estimate \eqref{eq:interiordefect}.  Then, for every
$O\le Z\le M$,
\begin{equation}\label{eq:localvaluation}
\left|\mu(f_tZ)-(\mu Z-\mu O)\right|
\le\bigl(U_4(C_0)+U_5(C_0)+2\bigr)\varepsilon v .
\end{equation}
Moreover, $f_t$ is monotone and satisfies
$f_t(Z\wedge Z')=f_t(Z)\wedge f_t(Z')$ whenever the lift preserves the
corresponding meet.
\end{proposition}

\begin{proof}
For a linear map $\Phi$, the dimension formula for its restriction to
$Z_t^{\,q}$ gives the valuation identity
\[
\mu(\Phi(Z_t^{\,q})\vee\operatorname{Lift}Z)
-\mu(\operatorname{Lift}Z)
=\mu(Z_t^{\,q})-\mu(f_tZ).
\]
Equivalently, with $H_Z=\mathcal P_t\vee\operatorname{Lift}Z$,
\begin{equation}\label{eq:localmapexact}
\mu(f_tZ)=qm_t+\mu(\operatorname{Lift}Z)-\mu H_Z .
\end{equation}
Monotonicity gives $H_O\le H_Z\le\mathcal N$.

For the upper bound, use successively \eqref{eq:localtotalinput},
\eqref{eq:liftbounds}, $H_O\le H_Z$, \eqref{eq:interiordefect}, and the
lower bound in \eqref{eq:lifttopbounds}:
\[
\begin{aligned}
\mu(f_tZ)
&\le v+U_4(C_0)\varepsilon v
 +\mu Z-\mu E+2\varepsilon v-\mu H_O\\
&\le v+\mu Z-\mu E+2\varepsilon v-\mu\mathcal N
 +(U_4(C_0)+U_5(C_0))\varepsilon v\\
&\le \mu Z-\mu O+(U_4(C_0)+U_5(C_0)+2)\varepsilon v .
\end{aligned}
\]
For the lower bound, use $H_Z\le\mathcal N$ and the upper bound in
\eqref{eq:lifttopbounds}:
\[
\begin{aligned}
\mu(f_tZ)
&\ge v-U_4(C_0)\varepsilon v+\mu Z-\mu E-\mu\mathcal N\\
&\ge \mu Z-\mu O-(U_4(C_0)+2)\varepsilon v .
\end{aligned}
\]
Since $U_5(C_0)\ge0$, these two estimates prove
\eqref{eq:localvaluation}.  The last assertion is immediate from
\[
f_t(Z)=Z_t^{\,q}\cap\Phi^{-1}(\operatorname{Lift}Z)
\]
and the fact that inverse images under a linear map preserve intersections.
\end{proof}

\begin{corollary}[local disintegration from a cell system]
\label{cor:commonlocal}
Assume the reference-cell identity \eqref{eq:referenceidentity}, the
primitive lift estimate \eqref{eq:primitivelift}, and the cell-system
hypotheses of Proposition~\ref{prop:commoncellselection}.  Put
$C_\star=5(13b+1)$.  Then there is a reference cell $t\in T_1$ such that
\eqref{eq:referencemasskernel} holds with $C_0=C_\star$.  If its Frobenius
slices satisfy the hypotheses described after
Proposition~\ref{prop:frobeniusslicing}, then, with
$q=\operatorname{card}\mathscr L_w(0,0,N)$,
\begin{align}
|qm_t-v|&\le U_4(C_\star)\varepsilon v,\\
\mu\mathcal N-\mu(\mathcal P_t\vee\operatorname{Lift}O)
&\le U_5(C_\star)\varepsilon v,\\
\left|\mu(f_tZ)-(\mu Z-\mu O)\right|
&\le U_6(C_\star)\varepsilon v
\qquad(O\le Z\le M),
\end{align}
where $U_6(C_\star)=U_4(C_\star)+U_5(C_\star)+2$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:commoncellselection} supplies the cell and its mass and
kernel estimates.  Lemma~\ref{lem:referencecell} supplies
\eqref{eq:referencecell}, and Proposition~\ref{prop:liftbounds} supplies the
normalized lift estimates.  Corollary~\ref{cor:totalmass} proves the first
display, Proposition~\ref{prop:interiordefect} proves the second, and
Proposition~\ref{prop:localvaluation} proves the third.
\end{proof}

Consequently, once \eqref{eq:liftbounds}--\eqref{eq:lifttopbounds} and the
Frobenius filling inequality \eqref{eq:fillinginequality} are available,
Proposition~\ref{prop:localvaluation} supplies exactly the valuation
hypothesis of Lemma~\ref{lem:treecomparison}, with
$c=\mu O$ and
\[
e=\bigl(U_4(C_0)+U_5(C_0)+2\bigr)\varepsilon v .
\]
The remaining atom estimates are separate: they compare $f_t(s_a)$ with
the prescribed target value $b_a$.

\subsection{Concrete source cells and direct target trees}

The atom estimates can be proved without a global join- and meet-preserving
representative.  We now use the actual cell geometry and the direct target
atoms.  Write $\omega_\beta=(u_\beta,v_\beta)$ and define
\begin{align*}
\mathsf{Outer}
&=\{\omega:A\le u_\beta+v_\beta,\ 0\le v_\beta\quad(\beta\in B)\},\\
\mathsf{Box}
&=\{\omega:A\le u_\beta+v_\beta<A+\Delta,\quad
0\le v_\beta<R\quad(\beta\in B)\},\\
\mathsf{BaseException}
&=\mathsf{Outer}\cap\Bigl(
\{\exists\beta:A+\Delta\le u_\beta+v_\beta\}
\cup\{N\le{\textstyle\sum_\beta v_\beta}\}\Bigr).
\end{align*}
For a measurable set $E$, let $\mathsf C(E)$ be its cell, and put
\[
\mathcal M=\mathsf C(\mathsf{Outer}),\qquad
\mathcal E=\mathsf C(\mathsf{BaseException}),\qquad
\mathcal K=\mathsf C(\mathsf{Outer}\setminus\mathsf{Box}).
\]
The cell map is monotone and compatible with finite unions and intersections.
For $t\in\NN^B$, write
\[
\tau_\beta(t)=\frac{t_\beta}{p^{j_\beta}},\qquad
y_\beta(\omega)=A+\Delta-u_\beta,
\]
and, for nonnegative weights $\alpha=(\alpha_\beta)$,
\[
\mathsf W_\alpha(t)=\sum_{\beta\in B}\alpha_\beta\tau_\beta(t),\qquad
\mathsf W_{\mathbf1}(t)=\sum_{\beta\in B}\tau_\beta(t).
\]
Let $\mathsf G(H)$ be the submodule generated by the slices indexed by
$H\subseteq\NN^B$.  Before stating the precision interface, we isolate the
parts of its construction that depend only on counting and on measurable cell
decompositions.

\subsubsection{Weighted grid cardinality and finite measurable grids}

For $m\ge0$ and real $s\ge0$, put
\[
Q_m(s)=\left\{a\in\NN^{m+1}:\sum_{r=0}^m p^r a_r\le s\right\},
\qquad N_m(s)=\operatorname{card}Q_m(s),
\]
and $P_m=\sum_{r=0}^m p^r$.  The following elementary volume comparison is
the numerical input needed to choose a uniform coarsening grid.

\begin{lemma}[weighted simplex lattice-point comparison]
\label{lem:weightedgridcardinality}
There is a constant $C_m>0$, depending only on $m$ and $p$, such that
\begin{equation}\label{eq:weightedgridvolume}
C_m s^{m+1}\le N_m(s)\le C_m(s+P_m)^{m+1}\qquad(s\ge0).
\end{equation}
Consequently, for $s>0$ and $t\ge0$,
\begin{equation}\label{eq:weightedgridratio}
\frac{N_m(s+t)}{N_m(s)}
\le\left(1+\frac{t+P_m}{s}\right)^{m+1}.
\end{equation}
More generally, let $B$ be finite, put
$\widehat B_j=\{(\beta,r):\beta\in B,\ 0\le r\le j_\beta\}$, and define
\begin{align*}
\mathcal E_j(s)&=\left\{a\in\NN^{\widehat B_j}:
 \sum_{r=0}^{j_\beta}p^r a_{\beta,r}\le s_\beta\quad(\beta\in B)\right\},\\
N_j(s)&=\operatorname{card}\mathcal E_j(s).
\end{align*}
For every increment $t:B\to\NN$ and every $\eta>0$ there is $s:B\to\NN$ such
that
\begin{equation}\label{eq:uniformgridratio}
N_j(s+t)\le(1+\eta)N_j(s).
\end{equation}
Indeed, if $b=|B|>0$, it suffices to choose each $s_\beta$ so large that
\[
1+\frac{t_\beta+P_{j_\beta}}{s_\beta}
 \le\exp\!\left(\frac{\log(1+\eta)}{b(j_\beta+1)}\right).
\]
\end{lemma}

\begin{proof}
Let $V_m(s)$ be the volume of
$\{x\in\RR_{\ge0}^{m+1}:\sum_rp^rx_r\le s\}$.  The diagonal change of
variables $x_r\mapsto p^rx_r$ identifies this with a standard simplex and
gives $V_m(s)=C_ms^{m+1}$.  For each $a\in Q_m(s)$, the unit cube
$a+[0,1]^{m+1}$ is contained in the simplex with right-hand side $s+P_m$.
These cubes have disjoint interiors, proving the upper bound in
\eqref{eq:weightedgridvolume}.  Conversely, the simplex with right-hand side
$s$ is covered by the cubes indexed by $Q_m(s)$: take the coordinatewise
floor of a point in the simplex.  This proves the lower bound, and
\eqref{eq:weightedgridratio} follows after cancellation of $C_m$.

Finally $N_j(s)=\prod_{\beta\in B}N_{j_\beta}(s_\beta)$.  The displayed
choice of $s_\beta$ makes each factor in the resulting product at most
$\exp(\log(1+\eta)/b)$.  Multiplying over $\beta$ proves
\eqref{eq:uniformgridratio}.
\end{proof}

We next discretize the Gaussian cells without losing their projection
algebra.  For $D\ge0$ define
\begin{equation}\label{eq:measurablegridcoordinate}
h_{D,\beta}(\omega)=
 \bigl\lfloor(A+\Delta)p^D\bigr\rfloor-
 \bigl\lfloor u_\beta p^D\bigr\rfloor,
\end{equation}
and, for $H\subseteq\ZZ^B$,
\[
E_D(H)=\{\omega:h_D(\omega)\in H\},\qquad
h_D(\omega)=(h_{D,\beta}(\omega))_\beta .
\]
On $\mathsf{Box}$, the coordinates $h_{D,\beta}$ are nonnegative and have a
finite common range.  Let $\mathcal Q_D$ be the quotient lattice determined
by the interval $[\mathcal K,\mathcal M]$, and write
$\overline{\mathsf C(E)}$ for the image of a cell in that quotient.  Its
normalized length is
\[
\bar\mu(\overline{\mathsf C(E)})
=\mu(\mathsf C(E)\wedge\mathcal M)
 -\mu(\mathsf C(E)\wedge\mathcal K).
\]
Define the grid projection $\pi_D(h)$ to be the measurable projection onto
$\overline{\mathsf C(E_D(\{h\}))}$, and put
$\pi_D(H)=\sum_{h\in H}\pi_D(h)$; only finitely many terms are nonzero.

\begin{proposition}[finite grid decomposition and trace preservation]
\label{prop:finitegridtrace}
The family $\{\pi_D(h)\}_{h\in\NN^B}$ is a finite-support orthogonal
idempotent decomposition of the identity on $\mathcal Q_D$.  For every
$H\subseteq\NN^B$,
\begin{equation}\label{eq:gridcellidentification}
\mathsf G_D(H):=\pi_D(H)\top
=\overline{\mathsf C(E_D(H))}.
\end{equation}
Moreover, if a submodule $S$ is stable under every measurable cell
projection, then
\begin{equation}\label{eq:gridtracepreservation}
\pi_D(h)S\le S\qquad(h\in\NN^B).
\end{equation}
Thus passing from measurable cells to their discrete traces creates no new
invariance hypothesis.
\end{proposition}

\begin{proof}
Two distinct level sets of $h_D$ are disjoint, and their union over the
finite range contains $\mathsf{Box}$.  Finite additivity and
multiplicativity of measurable cell projections therefore give
orthogonality, idempotence, and totality.  Summing over $H$ and applying the
projections to the top gives \eqref{eq:gridcellidentification}.

Finally $\pi_D(h)$ is, by definition, the measurable cell projection
associated with the measurable set $E_D(\{h\})$.  Hence cell stability of
$S$ immediately gives \eqref{eq:gridtracepreservation}.  The same conclusion
applies if the decomposition is initially specified by its ranges: the
orthogonal partition identity identifies its $h$-projection with the
measurable projection onto $E_D(\{h\})$.
\end{proof}

\subsubsection{Invariant finite Witt realizations}

The preceding measurable decomposition has an algebraic finite model.  To
describe it without any auxiliary cell hypotheses, put
\[
\Delta(I)_\beta=\sum_{r=0}^{j_\beta}p^r I_{\beta,r},\qquad
\mathcal I_s=\{I:\Delta(I)_\beta\le s_\beta\ \text{for every }\beta\},
\qquad q_s=|\mathcal I_s|.
\]
Here $I$ ranges over finitely supported exponent vectors on the variables
$(\beta,r)$.  For a $K$-module $W$, write
$V_s=\bigoplus_{I\in\mathcal I_s}W$ and
\[
\mathcal E_\xi(x)=\sum_{I\in\mathcal I_s}\xi^I x_I ,
\]
where $\xi$ runs through Witt points and $\xi^I$ denotes evaluation of the
corresponding monomial.  We use two standard algebraic facts.  First, over an
infinite field, a finite polynomial expression vanishing at every Witt point
is the zero polynomial; induction on the variables proves this, since a
nonzero univariate polynomial has only finitely many roots.  Second, every
coefficient of a fixed finite polynomial lies in the linear span of its
values.  Consequently, if $T_\varepsilon$ is an operator polynomial in
$\varepsilon$ with finite matrix coefficients $\tau_J$, then a submodule
contains all $T_\varepsilon x$ if and only if it contains all $\tau_Jx$.

Assume that the ambient construction supplies a unit cocycle $U(\xi)$ and
finite matrix coefficients $\tau_J$ such that $T_0=\mathrm{id}$ (in
particular, $\tau_0$ is the identity) and the desired translation formula
is
\begin{equation}\label{eq:finitecocycle}
\mathcal E_\xi(T_\varepsilon x)
 =U(\xi)^{-1}U(\xi+\varepsilon)\,
  \mathcal E_{\xi+\varepsilon}(x).
\end{equation}
Assume also that nonzero matrix entries from $\mathcal I_s$ stay in
$\mathcal I_{s^+}$, where
\begin{equation}\label{eq:gridpadding}
s^+_\beta=s_\beta+c p^{j_\beta},
\end{equation}
and that the degree projections $P_d$ are diagonal in the coordinate index
$I$ and satisfy
\begin{equation}\label{eq:finiteprojectioncovariance}
\tau_JP_d=P_{d+\Delta(J)}\tau_J .
\end{equation}
These are properties of the ambient Witt representation, not additional
invariance assumptions on the cell decomposition.

\begin{theorem}[invariant finite realization]
\label{thm:invariantfinitewitt}
Under the hypotheses just displayed, there is a finite submodule
$\mathfrak M\subseteq V_{s^+}$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathfrak M$ contains the coordinate submodule $V_s$, embedded by
zero extension.
\item $\mathfrak M$ is stable under every $\tau_J$ and every $P_d$, and
$\tau_0$ is the identity on $\mathfrak M$.
\item The cocycle identity \eqref{eq:finitecocycle} holds for every
$x\in\mathfrak M$.
\item The covariance identity \eqref{eq:finiteprojectioncovariance} holds
after restriction to $\mathfrak M$.
\end{enumerate}
In particular, all translation operators and all degree projections descend
to any quotient of $\mathfrak M$ by a submodule stable under them.
\end{theorem}

\begin{proof}
Let $\mathcal C$ be the set of $x\in V_{s^+}$ satisfying
\eqref{eq:finitecocycle} for all $\xi,\varepsilon$.  It is a submodule,
because both sides are linear in $x$.  Zero extension of an element of $V_s$
belongs to $\mathcal C$: by \eqref{eq:gridpadding}, every matrix coefficient
that could contribute outside $\mathcal I_{s^+}$ vanishes, so the asserted
identity is just the definition of the ambient translation expansion.

For $x\in\mathcal C$, applying \eqref{eq:finitecocycle} twice gives
\[
T_{\varepsilon'}T_\varepsilon x
 =T_{\varepsilon'+\varepsilon}x .
\]
Indeed, the two generating functions are equal; evaluation separation then
proves equality of the coordinate vectors.  It follows that
$T_\varepsilon x\in\mathcal C$, since the product of the two cocycle factors
simplifies to
$U(\xi)^{-1}U(\xi+\varepsilon+\varepsilon')$.

Define
\begin{equation}\label{eq:invariantsubmodule}
\mathfrak M=\sum_{J\in\supp(\tau)}\tau_J(V_s).
\end{equation}
This sum is finite and contains $V_s$ because $\tau_0=\mathrm{id}$.  For
$v\in V_s$, all values $T_\varepsilon v$ lie in $\mathfrak M$ by its defining
polynomial expansion.  Since $V_s\subseteq\mathcal C$, the preceding
paragraph also gives $T_\varepsilon v\in\mathcal C$.  Coefficient extraction
therefore shows that every $\tau_Jv$ lies in $\mathcal C$, and consequently
$\mathfrak M\subseteq\mathcal C$.

For $v\in V_s$, compare the coefficients of $\varepsilon^J(\varepsilon')^K$
in $T_{\varepsilon'}T_\varepsilon v=T_{\varepsilon'+\varepsilon}v$.  The
right side is a polynomial with values in $\mathfrak M$; hence
$\tau_K\tau_Jv\in\mathfrak M$.  Taking sums over $J,K$ proves that
$\mathfrak M$ is stable under every matrix coefficient $\tau_K$, and therefore
under every $T_\varepsilon$.  The cocycle formula on $\mathfrak M$ is now
immediate from $\mathfrak M\subseteq\mathcal C$.

Finally, for any $d$ and $J$,
$P_d\tau_J=\tau_JP_{d-\Delta(J)}$ by
\eqref{eq:finiteprojectioncovariance}.  Since $V_s$ is stable under the
diagonal projections, $P_d\tau_J(V_s)\subseteq\tau_J(V_s)$.  Summing over $J$
proves that $\mathfrak M$ is $P_d$-stable.  The last assertion is the universal
property of a quotient.
\end{proof}

We next record how the measured quotient changes length.  Let $A$ be a finite
coordinate submodule in a measured lattice and let $Q$ be its quotient by the
zero-length core.  Write $\operatorname{rep}:Q\hookrightarrow A$ for the
induced injective representation and $\widetilde S$ for the lift of a cell
submodule $S$.  The quotient construction gives, for a fixed normalization
$c_Q>0$,
\begin{equation}\label{eq:quotientlengthidentity}
\mu_Q(\widetilde S)=c_Q\,\mu(S^{\mathcal I}\cap A),
\qquad S^{\mathcal I}=\{x:x_I\in S\ \text{for every }I\}.
\end{equation}
Every matrix operator preserving $A$ descends to $Q$.  Applying this to the
$P_d$ and $\tau_J$ from Theorem~\ref{thm:invariantfinitewitt} gives the
following statement.

\begin{proposition}[length and operators on the finite quotient]
\label{prop:finitequotientdescent}
Choose $c_Q=q_s^{-1}$ in \eqref{eq:quotientlengthidentity}.  Then
\begin{equation}\label{eq:finitequotientlength}
\mu(S)\le\mu_Q(\widetilde S)
 \le\frac{q_{s^+}}{q_s}\mu(S).
\end{equation}
Moreover, the descended degree projections form a finite-support orthogonal
idempotent resolution of the identity.  The descended translation operators
obey the cocycle composition law and the covariance identity
\eqref{eq:finiteprojectioncovariance}.  In particular, stability under the
measurable cell projections implies stability under every descended grid
projection.
\end{proposition}

\begin{proof}
For the lower bound in \eqref{eq:finitequotientlength}, restrict coordinates
to $\mathcal I_s$ and extend by zero.  The base property in
Theorem~\ref{thm:invariantfinitewitt} shows that this restriction lands in
$A$; the quotient length identity and $c_Qq_s=1$ give exactly $\mu(S)$ as a
lower bound.  For the upper bound, discard the intersection with $A$ in
\eqref{eq:quotientlengthidentity} and bound the coordinate length by
$q_{s^+}\mu(S)$.

Only finitely many projection indices occur, because each diagonal block is
determined by an $I\in\mathcal I_{s^+}$ and by an index from the finite
support of the ambient grid decomposition.  Idempotence, orthogonality, and
totality are preserved by descent.  The translation assertions follow from
injectivity of $\operatorname{rep}$ and the corresponding identities before
passing to the quotient.  The final assertion is
Proposition~\ref{prop:finitegridtrace}, transported by the same quotient
representation.
\end{proof}

For a grid index $d$, put
\[
\tau_{D,\beta}(d)=\frac{d_\beta}{p^{D+j_\beta}} .
\]
The following proposition records the precise output of the finite quotient
construction.  In particular, its last assertion is the motion formula used
later for direction atoms; it is not an additional cell axiom.

\begin{proposition}[precision-two lift and grid motion]
\label{prop:precisiontwogridmotion}
After choosing $s$ as in Lemma~\ref{lem:weightedgridcardinality}, the finite
quotient realization of Theorem~\ref{thm:invariantfinitewitt} has the following
properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Its length error is at most $\eta$, and
$\pi_D(d)\ne0$ implies
$\tau_{D,\beta}(d)\le R+\Delta+2$ for every $\beta$.
\item For every measurable $E$,
\begin{align}
\mathsf G_D(\{d\})
&\le\operatorname{Lift}\mathsf C\bigl(\mathsf{Box}\cap
\{\omega:|y_\beta(\omega)-\tau_{D,\beta}(d)|\le2\quad(\beta\in B)\}\bigr),
\label{eq:precisiontwolower}\\
\operatorname{Lift}\mathsf C(E)
&\le\mathsf G_D\bigl(\{d:\exists\omega\in E\cap\mathsf{Box},\
|y_\beta(\omega)-\tau_{D,\beta}(d)|\le2\quad(\beta\in B)\}\bigr).
\label{eq:precisiontwoupper}
\end{align}
\item Let $f_z$ be the unit implementing point translation by $z$.  For all
sufficiently large $D$, every finite $T\subseteq B$, and every $a$ satisfying
\begin{equation}\label{eq:gridmotionthreshold}
a\le\sum_{\beta\in T}\bigl(A+\Delta-3-\tau_{D,\beta}(d)\bigr),
\end{equation}
one has
\begin{equation}\label{eq:gridmotion}
\mathsf G_D(\{d\})f_z\le\operatorname{Lift}Y_z(T,a).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
The length assertion is \eqref{eq:finitequotientlength}, with $s$ chosen so
that $q_{s^+}/q_s\le1+\eta$.  If $\pi_D(d)\ne0$, the defining measurable grid
cell meets $\mathsf{Box}$.  At a point of that intersection, the floor formula
\eqref{eq:measurablegridcoordinate} and the bounds defining $\mathsf{Box}$
give the support bound in (i).

For (ii), restrict the padded finite model to the original index simplex and
then extend by zero.  Restriction proves the lower inclusion, while extension
proves the reverse inclusion after discarding the padding coordinates.  More
explicitly, on $\mathsf{Box}$ write
$h_\beta=h_{D,\beta}(\omega)$.  The two floor operations in
\eqref{eq:measurablegridcoordinate} give
\begin{equation}\label{eq:gridfloorerror}
|y_\beta(\omega)p^D-h_\beta|<1 .
\end{equation}
If
$h_\beta p^{j_\beta}\le d_\beta+s$ and
$d_\beta\le h_\beta p^{j_\beta}+s$, multiplication by
$p^{D+j_\beta}$ and the choice $D$ with $s+1\le p^D$ yield
\[
|y_\beta(\omega)-\tau_{D,\beta}(d)|\le2 .
\]
These are precisely the index bands defining the finite model.  Applying the
base lift cellwise and summing over the bands proves
\eqref{eq:precisiontwolower}--\eqref{eq:precisiontwoupper}.

For (iii), enlarge $D$ further so that $s+1\le p^D$ and the padding constant
$c_{\rm pad}=c$ in \eqref{eq:gridpadding} satisfies $c_{\rm pad}\le p^D$.
On the lower band $h_\beta p^{j_\beta}\le d_\beta+s$, the same floor
calculation gives the one-sided estimate
\[
A+\Delta-2-\tau_{D,\beta}(d)\le u_\beta(\omega).
\]
Summing over a nonempty $T$ and using \eqref{eq:gridmotionthreshold} and
$c_{\rm pad}/p^D\le1$ give
\[
a+c_{\rm pad}/p^D\le\sum_{\beta\in T}u_\beta(\omega).
\]
When $T$ is empty, \eqref{eq:gridmotionthreshold} says that the source cell is
the top cell, and the inclusion is immediate.  The cocycle identity
\eqref{eq:finitecocycle} moves this unshifted threshold cell to $Y_z(T,a)$ and
fixes the two reference endpoints.  Applying the finite lift to the resulting
cell inclusion proves \eqref{eq:gridmotion}.  No join-preserving global
representative is used in this argument.
\end{proof}

Lemma~\ref{lem:weightedgridcardinality} allows us to choose $s$ so that
$q_{s^+}/q_s\le1+\eta$.  With this choice,
\eqref{eq:finitequotientlength} becomes the required uniform two-sided length
comparison.  Thus the finite invariant realization, its projection and
translation operators, and its length normalization are constructed without
assuming a global join- or meet-preserving representative.

\subsubsection{Quotient grids and the loss of one unit of precision}

Define the quotient-grid map
\[
q_D(d)=\left(\left\lfloor d_\beta/p^D\right\rfloor\right)_{\beta\in B}.
\]
Starting from the decomposition $\pi_D$, define
\begin{equation}\label{eq:quotientgrid}
\bar\pi_D(t)=\sum_{d:q_D(d)=t}\pi_D(d),\qquad
\bar{\mathsf G}_D(H)=\bar\pi_D(H)\top .
\end{equation}
For a grid index $d$ write
\[
\tau_{D,\beta}(d)=\frac{d_\beta}{p^{D+j_\beta}},
\qquad
\tau_\beta(t)=\frac{t_\beta}{p^{j_\beta}} .
\]
The precision-two interface is the pair of inclusions obtained from
\eqref{eq:precisionthreelower}--\eqref{eq:precisionthreeupper} by replacing
$\mathsf G$ by $\mathsf G_D$, $\tau$ by $\tau_D$, and the radius $3$ by $2$.

\begin{proposition}[quotient grids preserve shift and improve the interface]
\label{prop:quotientgridprecision}
The family \eqref{eq:quotientgrid} is again an orthogonal idempotent
decomposition.  If an operator $f$ satisfies
\[
f\pi_D(d)=\pi_D(d+p^Ds)f
\]
for every $d$ and a fixed grid translation $s$, then
\begin{equation}\label{eq:quotientgridshift}
f\bar\pi_D(t)=\bar\pi_D(t+s)f .
\end{equation}
Furthermore, any normalized lift satisfying the precision-two interface for
$\mathsf G_D$ satisfies, with the same underlying lift and without changing
its length error, the precision-three interface for
$\bar{\mathsf G}_D$ and $\tau$.
\end{proposition}

\begin{proof}
The first assertion follows by summing pairwise orthogonal idempotents over
the fibres of $q_D$.  For \eqref{eq:quotientgridshift}, put
\[
A=q_D^{-1}(\{t\}),\qquad A'=q_D^{-1}(\{t+s\}).
\]
If $d\in A$, then $d+p^Ds\in A'$.  Summing the hypothesized covariance over
$d\in A$ and using orthogonality therefore give
$f\pi_D(A)=\pi_D(A')f\pi_D(A)$.  If $d\notin A$, then
$q_D(d+p^Ds)\ne t+s$, so $\pi_D(A')\pi_D(d+p^Ds)=0$.  Summing over
$d\notin A$ gives $\pi_D(A')f\pi_D(A^c)=0$.  Since
$\pi_D(A)+\pi_D(A^c)=1$, these two identities yield
\[
f\bar\pi_D(t)=f\pi_D(A)=\pi_D(A')f
=\bar\pi_D(t+s)f .
\]
Thus the proof does not identify an arbitrary point of $A'$ with a translate
of one fixed point of $A$; it uses the two complementary fibre sums.

For the numerical assertion, the remainder formula for integer division
gives
\begin{equation}\label{eq:quotientprecisionloss}
0\le\tau_{D,\beta}(d)-\tau_\beta(q_D(d))
=\frac{d_\beta-p^D\lfloor d_\beta/p^D\rfloor}{p^{D+j_\beta}}
<1 .
\end{equation}
Hence $|y_\beta-\tau_{D,\beta}(d)|\le2$ implies
$|y_\beta-\tau_\beta(q_D(d))|\le3$.  For the lower inclusion, apply the
precision-two lower bound to every $d$ in the fibre over $t$ and sum.  For
the upper inclusion, apply its upper bound and use the same implication for
every witness.  The quotient operation changes neither the underlying lift
nor its valuation.
\end{proof}

The remaining algebraic shape of the Witt correction terms can also be
proved directly.  Index Witt variables by $(l,r)$ and, for an exponent
vector $a$, define
\[
\mathsf w_l(a)=\sum_r a_{(l,r)}p^{-r},\qquad
\mathsf h(a)=\sum_{l,r}r a_{(l,r)}p^{-r}.
\]

\begin{lemma}[higher-coordinate form of a Witt leading correction]
\label{lem:wittcorrectionshape}
Let $\beta=(l_0,r_0)$, and let $s$ be a finitely supported exponent vector.
Suppose that
\[
\mathsf w_l(s)=\begin{cases}p^{-r_0},&l=l_0,\\0,&l\ne l_0,
\end{cases}
\qquad
\mathsf h(s)>r_0p^{-r_0}.
\]
Then every variable occurring in $s$ has $l=l_0$ and $r>r_0$, and
$\mathsf w_{l_0}(s)=p^{-r_0}$.
\end{lemma}

\begin{proof}
Nonnegativity of all terms and the vanishing of $\mathsf w_l(s)$ for
$l\ne l_0$ prove the first restriction.  If some occurring variable had
$r\le r_0$, its contribution to $\mathsf w_{l_0}(s)$ would be at least
$p^{-r_0}$.  Since the total is exactly $p^{-r_0}$, there could be no other
term, and the exponent would necessarily be the single variable
$(l_0,r_0)$ with multiplicity one.  But then
$\mathsf h(s)=r_0p^{-r_0}$, contrary to the strict inequality.  Thus every
occurring coordinate has $r>r_0$.
\end{proof}

\subsubsection{Universal additive Witt factors and the leading-term lift}

We now construct the universal lift used by the finite realization.  The
construction is algebraic and does not use a Gaussian cell system.  Let
\begin{equation}\label{eq:artinhasse}
B(X)=\sum_{i\ge0}b_iX^i
 :=\exp\!\left(\sum_{h\ge0}\frac{X^{p^h}}{p^h}\right)
 \in\QQ_p[[X]].
\end{equation}

\begin{lemma}[integrality and the truncated logarithmic derivative]
\label{lem:universalartinhasse}
The coefficients $b_i$ belong to $\ZZ_p$, and $b_0=b_1=1$.  If $B_n(X)$ is
the truncation of $B(X)$ below degree $p^n$, then
\begin{equation}\label{eq:artinhaussederivative}
XB_n'(X)\equiv B_n(X)\sum_{h=0}^{n-1}X^{p^h}
 \pmod{X^{p^n}}.
\end{equation}
\end{lemma}

\begin{proof}
The M\"obius inversion identity gives
\[
B(X)=\prod_{\substack{m\ge1\\p\nmid m}}
 (1-X^m)^{-\mu(m)/m}.
\]
Indeed, taking logarithms, the coefficient of $X^n$ is
$n^{-1}\sum_{m\mid n,\ p\nmid m}\mu(m)$, which is $p^{-h}$ when $n=p^h$ and
is zero otherwise.  For $p\nmid m$, the exponent $-\mu(m)/m$ belongs to
$\ZZ_p$.  The generalized binomial coefficients of $(1-X^m)^\lambda$ are
$p$-integral for $\lambda\in\ZZ_p$, by continuity from integral $\lambda$.
The product converges coefficientwise because its $m$-th factor is
$1+O(X^m)$.  This proves integrality.  The values $b_0=b_1=1$ are immediate.
Finally, \eqref{eq:artinhasse} gives
$XB'/B=\sum_{h\ge0}X^{p^h}$, and truncation below degree $p^n$ yields
\eqref{eq:artinhaussederivative}.
\end{proof}

For a length-$n$ Witt vector $\xi$ and an element $\nu$, define
\begin{equation}\label{eq:universalwittfactor}
\mathfrak B_n(\xi,\nu)
 =\prod_{k=0}^{n-1}B_n\bigl(\xi_k\nu^{p^k}\bigr).
\end{equation}
The following lemma is the reason that these particular factors are useful.

\begin{lemma}[universal additivity]
\label{lem:universaladditivefactor}
If $S$ has characteristic $p$ and $\nu^{p^n}=0$, then
\begin{equation}\label{eq:universaladditivity}
\mathfrak B_n(\xi+\eta,\nu)
 =\mathfrak B_n(\xi,\nu)\mathfrak B_n(\eta,\nu).
\end{equation}
Also $\mathfrak B_n(\xi,0)=1$ and
$\mathfrak B_n(\xi,\nu)^{p^n}=1$.
\end{lemma}

\begin{proof}
We first prove the identity over a characteristic-zero ring.  Let
$\mathcal A=\ZZ_p[\xi_0,\ldots,\xi_{n-1},\eta_0,\ldots,\eta_{n-1}]$ and
write $H_\zeta(X)$ for the polynomial obtained from
\eqref{eq:universalwittfactor} by regarding the coordinates of $\zeta$ as
variables in $\mathcal A$.  By \eqref{eq:artinhaussederivative},
\[
 X H_\zeta'(X)\equiv H_\zeta(X)G_\zeta(X)\pmod{X^{p^n}},
 \qquad
 G_\zeta(X)=\sum_{m=0}^{n-1}\operatorname{gh}_m(\zeta)X^{p^m}.
\]
Ghost components are additive for Witt addition, so
$G_{\xi+\eta}=G_\xi+G_\eta$.  Consequently
\[
 X\bigl(H_{\xi+\eta}'H_\xi H_\eta
       -H_{\xi+\eta}(H_\xi H_\eta)'\bigr)
 \equiv0\pmod{X^{p^n}} .
\]
All three polynomials have constant term $1$.  If
$d<p^n$ were the least degree in which $H_{\xi+\eta}$ and $H_\xi H_\eta$
differ, comparing coefficients of degree $d$ in the last congruence would
give $d$ times their nonzero difference equal to zero.  This is impossible in
the characteristic-zero domain $\mathcal A$.  Hence
\begin{equation}\label{eq:universaladditivityoverZp}
H_{\xi+\eta}(X)-H_\xi(X)H_\eta(X)\in X^{p^n}\mathcal A[X].
\end{equation}
Now map $\mathcal A[X]$ to $S$ by sending the coordinate variables to the
coordinates of the given Witt vectors and $X$ to $\nu$.  Since
$\nu^{p^n}=0$, \eqref{eq:universaladditivityoverZp} proves
\eqref{eq:universaladditivity}.  This characteristic-zero step is essential:
in characteristic $p$, equality of logarithmic derivatives alone would not
exclude a factor such as $1+X^p$.

Finally $b_0=1$ gives $\mathfrak B_n(\xi,0)=1$.  In characteristic $p$ we may
write $\mathfrak B_n(\xi,\nu)=1+\nu u$ for some $u$, and therefore
\[
 \mathfrak B_n(\xi,\nu)^{p^n}
 =(1+\nu u)^{p^n}=1+\nu^{p^n}u^{p^n}=1 .
\]
\end{proof}

Call $T$ an \emph{additive exponential} if its constant coefficient is $1$
and evaluation at Witt points satisfies
$T(\xi+\eta)=T(\xi)T(\eta)$.  Write $F$ for Witt Frobenius and
$\mathsf x_l$ for the Witt variable in direction $l$.

The following elementary descent lemma is the algebraic mechanism behind the
finite factorization.  Recall that $D^I(Q)$ denotes the coefficient of $Y^I$
in $Q(\mathsf x+\mathsf y)$.

\begin{lemma}[Frobenius descent when all linear coefficients vanish]
\label{lem:additivefrobeniusdescent}
Let $T$ be an additive exponential over a commutative ring of characteristic
$p$.  If its coefficient at every linear Witt variable is zero, then every
supported exponent is divisible by $p$ in every coordinate.  Thus there is a
unique polynomial $T'$ with $\operatorname{expand}_p(T')=T$, and $T'$ is again
an additive exponential.
\end{lemma}

\begin{proof}
Compare coefficients of $Y^I$ in
$T(\mathsf x+\mathsf y)=T(\mathsf x)T(\mathsf y)$.  This gives the exact
identity
\begin{equation}\label{eq:additivetranslationcoefficient}
D^I(T)=t_I T .
\end{equation}
For a linear index $I=\mathbf e_v$ the right side is zero by hypothesis.
The chain rule for the Witt translation coefficients gives
\begin{equation}\label{eq:wittderivativechain}
0=D^{\mathbf e_v}(T)
 =\sum_u D^{\mathbf e_v}(X_u)\,\frac{\partial T}{\partial X_u}.
\end{equation}
For a fixed direction $l$, the matrix
$D^{\mathbf e_v}(X_u)$ is unitriangular in the Witt-level order: it is zero
unless $u$ lies in direction $l$ and has level at least that of $v$, and its
diagonal entry is $1$.  Starting with the highest level in direction $l$ and
descending, \eqref{eq:wittderivativechain} therefore yields
$\partial T/\partial X_v=0$ for every Witt variable $v$.

If a supported monomial $X^a$ had $p\nmid a_v$, then the coefficient of
$X^{a-\mathbf e_v}$ in $\partial T/\partial X_v$ would be $a_vt_a$, which is
nonzero because $a_v$ is prime to $p$.  This contradiction shows that every
coordinate of every supported exponent is divisible by $p$.  Define $T'$ by
dividing all exponents by $p$; uniqueness follows from injectivity of
$\operatorname{expand}_p$ on polynomials.

It remains to prove additivity of $T'$.  In characteristic $p$, Frobenius on
Witt vectors raises every coordinate to the $p$-th power, so evaluation of
$\operatorname{expand}_p(T')$ at $\xi$ is evaluation of $T'$ at $F\xi$.
Applying $\operatorname{expand}_p$ to the two sides of the desired identity
for $T'$ and using additivity of $F$ gives
\[
 T(F\xi+F\eta)=T(F\xi)T(F\eta).
\]
But the left side is $T(\xi+\eta)$ and the right side is
$T(\xi)T(\eta)$, which agree.  Injectivity of
$\operatorname{expand}_p$ proves the universal polynomial identity for $T'$.
\end{proof}

\begin{proposition}[finite factorization of an additive exponential]
\label{prop:additivefactorization}
Let $T$ be an additive exponential with finite support.  For each $l$, choose
$M_l$ so that no supported exponent has $p^{M_l}$-weight in direction $l$.
Then there are elements $\nu_{l,i}$, nilpotent of order at most
$p^{\dep(l)}$, such that, for every common $M\ge M_l$,
\begin{equation}\label{eq:additivefactorization}
T=\prod_l\prod_{i=0}^{M-1}
 \mathfrak B_{\dep(l)}(F^i\mathsf x_l,\nu_{l,i}).
\end{equation}
More precisely, $\nu_{l,i}$ is constructed from the coefficients of weight
$p^i$ in direction $l$; this coefficient-span formulation is preserved under
the recursion.
\end{proposition}

\begin{proof}
Induct on $M$.  If $M=0$, the support hypothesis says that every direction of
every nonzero exponent has weight at least $1=p^0$, so every nonconstant
coefficient vanishes.  Since $t_0=1$, this gives $T=1$, which is the empty
product.

For the step $M\mapsto M+1$, let $\nu_{l,0}$ be the coefficient of the degree
zero linear variable in direction $l$ (and zero if that direction has length
zero).  Additivity implies
$\nu_{l,0}^{p^{\dep(l)}}=0$.  Put
\[
 G_0=\prod_l\mathfrak B_{\dep(l)}(\mathsf x_l,\nu_{l,0}).
\]
The coefficient of a linear variable in a product of constant-term-one
factors is the sum of its coefficients in the individual factors.  Since
$b_1=1$, $G_0$ consequently has exactly the same linear coefficients as $T$.
By Lemma~\ref{lem:universaladditivefactor}, each factor has multiplicative
order dividing $p^{\dep(l)}$; hence
\[
 H_0=\prod_l\mathfrak B_{\dep(l)}(\mathsf x_l,\nu_{l,0})^{p^{\dep(l)}-1}
\]
satisfies $G_0H_0=1$.  The product $TH_0$ is an additive exponential and has
no linear term.  Lemma~\ref{lem:additivefrobeniusdescent} therefore supplies
an additive exponential $T'$ with
\begin{equation}\label{eq:additivefactoronestep}
T=\operatorname{expand}_p(T')\,G_0 .
\end{equation}

If $p^{M+1}$ bounds the directional weight in $T$, then $p^M$ bounds the
corresponding weight in $T'$.  Indeed, coefficients of $T'$ lie in the
coefficient algebra of $T$ after multiplication of directional weights by
$p$: this follows from \eqref{eq:additivefactoronestep}, the linear-term
choice, and multiplicativity of the weighted coefficient spans.  A coefficient
outside the smaller support would therefore produce a coefficient of $T$
outside the original support.  Apply the induction hypothesis to $T'$, write
its parameters as $\nu_{l,i+1}$, and use
\[
 \operatorname{expand}_p\bigl(\mathfrak B_n(F^i\mathsf x_l,\nu_{l,i+1})\bigr)
 =\mathfrak B_n(F^{i+1}\mathsf x_l,\nu_{l,i+1}).
\]
Together with \eqref{eq:additivefactoronestep}, this is exactly the product
through $i=M$.  The displayed coefficient-span assertion follows at every
step: the linear coefficients have weight $1$, inversion uses only products
of the corresponding universal factors, and Frobenius descent multiplies the
directional weight by $p$.  Factors beyond the support cut-off have zero
parameter and are equal to $1$ by
Lemma~\ref{lem:universaladditivefactor}.
\end{proof}

For the final statement, let $E$ be a possibly noncommutative $K$-algebra;
products below are taken in the displayed order.  Let $t=(t_I)$ be a
finitely supported additive exponential with coefficients in $E$, indexed by
Witt variables $(\beta,s)$, where $\beta=(l,r)$ and $s\le r$.  Put
$\Delta(I)_\beta=\sum_sp^sI_{\beta,s}$ and
\[
\operatorname{Val}_t(y)=\sum_Iy^It_I .
\]
For a finitely supported exponent vector $a$ on the variables $\beta$,
define the shifted coefficient module
\[
\mathfrak C_D(a)=\operatorname{span}_K
 \{t_I:\Delta(I)=p^Da\},
\]
and extend it to sets of exponent vectors by summation.  Define
$e_z(X)=\prod_{\beta=(l,r)}\mathfrak B_{\dep(l)}([z_l],X_\beta)$.
The weights $\mathsf w_l$ and $\mathsf h$ are those appearing before
Lemma~\ref{lem:wittcorrectionshape}.

\begin{theorem}[universal Witt leading-term lift]
\label{thm:universalwittlift}
Suppose that $t_0=1$, that $\operatorname{Val}_t$ is multiplicative on Witt
addition, and that
\begin{equation}\label{eq:liftsupportcutoff}
p^{D+r+1}\le\Delta(I)_\beta
 \quad\Longrightarrow\quad t_I=0
 \qquad(\beta=(l,r)).
\end{equation}
Then there are a $K$-algebra homomorphism $\varrho:K[X_\beta]\to E$ and
elements $\nu_\beta\in E$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Leading term.)}  $\nu_\beta\in
\mathfrak C_D(\mathbf e_\beta)$ and, for every $a$,
\begin{equation}\label{eq:lifthead}
\varrho(X^a)-\prod_\beta\nu_\beta^{a_\beta}
 \in\sum_{\substack{s:\ \mathsf w_l(s)=\mathsf w_l(a)\ (l)\\
 \mathsf h(s)>\mathsf h(a)}}\mathfrak C_D(s).
\end{equation}
\item \textup{(Point formula.)}  For every $z$ there is an element $J$ in the
span of the coefficients satisfying
$\Delta(I)_\beta\le2p^{D+r}$ for each $\beta=(l,r)$, such that
\begin{equation}\label{eq:liftpoint}
\varrho(e_z)-\operatorname{Val}_t([z])J
 \in\operatorname{span}_K\left\{t_I:
 p\le\sum_{\beta=(l,r)}\frac{\Delta(I)_\beta}{p^{D+r}}\right\}.
\end{equation}
\item \textup{(Top coordinate.)}  For each $\beta=(l,r)$ there are a
similarly bounded $J_\beta$, supported only in direction $\beta$, and a
polynomial $f_\beta\in K[Y]$ with $f_\beta(0)=1$ such that
\begin{equation}\label{eq:lifttop}
\operatorname{Val}_t([p^r\mathbf e_\beta])J_\beta
 =f_\beta\!\left(\nu_\beta^{p^r}\right).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
First construct the universal commutative $K$-algebra generated by finitely
many coefficient symbols $u_I$, modulo the relations expressing $u_0=1$ and
multiplicativity of $\sum_Iu_IX^I$ on Witt addition.  Evaluation $u_I\mapsto
t_I$ gives a homomorphism $f$ to $E$.  Thus we may work with the universal
additive exponential $T$ and apply $f$ at the end.

Proposition~\ref{prop:additivefactorization}, applied to the shifted index
set, supplies $n_{\beta,i}$ and a common cut-off $M$ satisfying
$D+r+1\le M$ for every $\beta=(l,r)$, together with
\begin{equation}\label{eq:liftvaluefactorization}
\operatorname{Val}_t([z])
 =f\!\left(\prod_{\beta=(l,r)}\prod_{i<M}
 \mathfrak B_{r+1}([z_l],n_{\beta,i})\right).
\end{equation}
The cut-off \eqref{eq:liftsupportcutoff} is what permits the factors beyond
$M$ to be discarded.  Form the polynomial $R_D$ by arranging the factors
$n_{\beta,D+r-k}$ in reverse Frobenius order, as in
\eqref{eq:additivefactorization}.  Applying
Proposition~\ref{prop:additivefactorization} once more, now to $R_D$, gives
elements $\widetilde\nu_{l,i}$.  Define
\[
\varrho(X_{(l,r)})
 =f\!\left(\widetilde\nu_{l,\dep(l)-1-r}\right),
 \qquad \nu_\beta=f(n_{\beta,D}).
\]
The prescribed coefficient modules contain these elements by the
coefficient-span assertion in Proposition~\ref{prop:additivefactorization}.

For \eqref{eq:lifthead}, compare the linear terms of $R_D$ with its new
factorization.  Each difference
$\widetilde\nu_{l,\dep(l)-1-r}-n_{\beta,D}$ lies in the sum of the
coefficient modules with the same directional weight and strictly greater
height.  Lemma~\ref{lem:wittcorrectionshape} shows that these correction
modules involve only higher Frobenius coordinates in the same direction.
Now use
\[
XY-X'Y'=(X-X')Y+X'(Y-Y')
\]
repeatedly in the product over $\beta$.  The principal term is
$\prod_\beta\nu_\beta^{a_\beta}$; every other term contains at least one of
these differences.  This proves \eqref{eq:lifthead}.

For the point formula, set
\[
J=f\!\left(\prod_{\beta=(l,r)}\prod_{i<D}
 \mathfrak B_{r+1}(-[z_l],n_{\beta,i})\right).
\]
Each factor is a truncated $B$-series in a nilpotent coefficient.  Its
nonzero terms in direction $\beta$ have degree at most
$2p^{D+r}$, so $J$ has the stated support.  Multiplicativity cancels the
first $D$ factors in \eqref{eq:liftvaluefactorization} against $J$.  On the
other hand, the factorization defining $\varrho$ expresses
$\varrho(e_z)$ as the product of the remaining factors, up to factors
$n_{\beta,i}$ with $i\ge D+r+1$.  We now make the weight calculation for
these extra factors explicit.  Write one of them as $1+\varepsilon$.  A
nonzero monomial occurring in $\varepsilon$ arises from a term
\[
 b_j\,\bigl([z_l]_k\,n_{\beta,i}^{p^k}\bigr)^j,
 \qquad 0\le k\le r,\quad 1\le j .
\]
Its directional $\Delta$-weight is at least $p^{i+k}j$, and hence
\begin{equation}\label{eq:extrafactorweight}
\frac{\Delta(I)_\beta}{p^{D+r}}
 \ge p^{i-D-r+k}j
 \ge p^{i-D-r}\ge p .
\end{equation}
Thus $\varepsilon$ belongs to the coefficient space on the right of
\eqref{eq:liftpoint}.  That space is closed under the products occurring in
the finite telescoping identity: multiplying weights can only increase the
sum displayed there.  Applying this identity to
\[
 XY-X'Y'=(X-X')Y+X'(Y-Y')
\]
one factor at a time, in the fixed product order, proves
\eqref{eq:liftpoint}; noncommutativity causes no difficulty because no two
factors are interchanged.

Finally specialize \eqref{eq:liftvaluefactorization} to the point having a
single coordinate $p^r$ in direction $\beta$.  All factors in the other
directions equal $1$.  Cancellation against the corresponding $J_\beta$
leaves a single truncated $B$-series evaluated at $n_{\beta,D}^{p^r}$.  Take
$f_\beta(Y)=\sum_{i<p^{r+1}}(b_i\bmod p)Y^i$.  Its constant coefficient is
$1$, and the defining equation for $\nu_\beta$ gives
\eqref{eq:lifttop}.
\end{proof}

The next lemma uses the support bound of
Proposition~\ref{prop:precisiontwogridmotion}.  It is the arithmetic reason
why the high-mass remainder in \eqref{eq:liftpoint} can be discarded.

\begin{lemma}[annihilation above the grid mass cut-off]
\label{lem:gridmassannihilation}
Let $b=|B|$ and assume $b(R+\Delta+2)<p$.  For an exponent $I$, write
$w=\Delta(I)$ and
\[
\mathfrak m_D(I)=
\sum_{\beta=(l,r)}\frac{w_\beta}{p^{D+r}} .
\]
Then the coefficient operator $t_I$ has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $w_\beta\ge p^{D+r+1}$ for some $\beta=(l,r)$, then $t_I=0$.
\item If $\mathfrak m_D(I)\ge p$, then $t_I=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
The finite projection covariance gives
\[
t_I\pi_D(d)=\pi_D(d+w)t_I .
\]
Thus it suffices to prove that $\pi_D(d+w)=0$ for every $d$ under either
hypothesis; summing over $d$ then gives $t_I=0$.  Suppose instead that
$\pi_D(d+w)\ne0$.  Proposition~\ref{prop:precisiontwogridmotion}(i) gives
\[
\tau_{D,\gamma}(d+w)\le R+\Delta+2\qquad(\gamma\in B).
\]
On the other hand, $d_\gamma\ge0$ implies
\[
\tau_{D,\gamma}(d+w)\ge
\frac{w_\gamma}{p^{D+r_\gamma}} .
\]
Under (a), at the distinguished coordinate the lower bound is at least $p$,
whereas the upper bound is at most $R+\Delta+2<p$, a contradiction.  Under
(b), summing the lower bound over all coordinates gives
\[
p\le\mathfrak m_D(I)
\le\sum_{\gamma}\tau_{D,\gamma}(d+w)
\le b(R+\Delta+2)<p,
\]
again a contradiction.
\end{proof}

\begin{theorem}[quotient-digit cell package]
\label{thm:quotientdigitpackage}
Assume $b(R+\Delta+2)<p$.  Combine the precision-two lift of
Proposition~\ref{prop:precisiontwogridmotion}, the quotient grid of
Proposition~\ref{prop:quotientgridprecision}, and the universal lift of
Theorem~\ref{thm:universalwittlift}.  The resulting object has all of the
following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $\beta$,
\[
\varrho(X_\beta)=\nu_\beta+\sum_s r_{\beta,s},
\]
where $\nu_\beta$ shifts the grid by $\mathbf e_\beta$, each $r_{\beta,s}$
shifts it by $s$, and every $s$ occurring in the remainder is supported in
the same direction as $\beta$, has strictly higher Frobenius coordinates, and
satisfies $\mathsf w(s)=\mathsf w(\mathbf e_\beta)$.
\item Put $f_z=\operatorname{Val}_t([z])J$, with $J$ as in
\eqref{eq:liftpoint}.  Then $f_z=\varrho(e_z)$, and for every $t$, $T$, and
$c$ satisfying
\begin{equation}\label{eq:quotientpointthreshold}
c\le\sum_{\beta\in T}\bigl(A+\Delta-6-\tau_\beta(t)\bigr),
\end{equation}
one has
\begin{equation}\label{eq:quotientpointproperty}
\bar{\mathsf G}_D(\{t\})f_z\le\operatorname{Lift}Y_z(T,c).
\end{equation}
\item For $\beta=(l,r)$, let $J_\beta$ and $f_\beta$ be as in
\eqref{eq:lifttop}.  Then
$\operatorname{Val}_t([p^r\mathbf e_\beta])J_\beta
=f_\beta(\nu_\beta^{p^r})$, and the same inclusion holds with $T=\{\beta\}$
and $c\le A+\Delta-6-\tau_\beta(t)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part (i) is the single-variable case of \eqref{eq:lifthead}, followed by the
projection covariance \eqref{eq:finiteprojectioncovariance} and
Lemma~\ref{lem:wittcorrectionshape}.  Proposition
\ref{prop:quotientgridprecision} transports the shift identities to the
quotient grid.

For (ii), Lemma~\ref{lem:gridmassannihilation}(b) shows that the entire
remainder on the right of \eqref{eq:liftpoint} is zero; hence
$f_z=\varrho(e_z)$.  Consider one coefficient $t_I$ occurring in $J$, and put
$w=\Delta(I)$.  The support bound in Theorem~\ref{thm:universalwittlift}
gives
\[
w_\beta\le2p^{D+r}\qquad(\beta=(l,r)).
\]
Fix $d$ with $q_D(d)=t$.  Integer division gives
$\tau_{D,\beta}(d)\le\tau_\beta(t)+1$, while the displayed bound on $w$
gives
$\tau_{D,\beta}(d+w)\le\tau_{D,\beta}(d)+2$ for $\beta\in T$.  Consequently
\[
A+\Delta-6-\tau_\beta(t)
\le A+\Delta-3-\tau_{D,\beta}(d+w).
\]
Thus \eqref{eq:gridmotion} applies at $d+w$ with the threshold $c$ whenever
\eqref{eq:quotientpointthreshold} holds.  More precisely, the covariance
identity $t_I\pi_D(d)=\pi_D(d+w)t_I$ and grid motion give the required
inclusion for each generator $t_I$ of the coefficient module containing $J$.
The admissible elements $J$ form a submodule, so taking linear combinations
causes no additional loss.  Summing over all $d$ in the fibre
$q_D(d)=t$ and then over the generators proves
\eqref{eq:quotientpointproperty}; the quotient shift identity from
Proposition~\ref{prop:quotientgridprecision} identifies the two sides.

For (iii), use the singleton point in Theorem
\ref{thm:universalwittlift}(c).  The same fibre sum, now with $T=\{\beta\}$,
proves the last-coordinate inclusion.  No further vanishing assumption on the
Witt remainder is needed.
\end{proof}

The theorem is entirely explicit: the maps and correction terms are obtained
from the two finite factorizations, not from a choice of a generic point or
from an unproved flatness assertion.

The precision-three lift interface consists of
monotonicity together with
\begin{align}
\mathsf G(\{t\})
&\le\operatorname{Lift}\mathsf C\bigl(\mathsf{Box}\cap
\{\omega:|y_\beta(\omega)-\tau_\beta(t)|\le3\quad(\beta\in B)\}\bigr),
\label{eq:precisionthreelower}\\
\operatorname{Lift}\mathsf C(E)
&\le\mathsf G\bigl(\{t:\exists\omega\in E\cap\mathsf{Box},\
|y_\beta(\omega)-\tau_\beta(t)|\le3\quad(\beta\in B)\}\bigr)
\label{eq:precisionthreeupper}
\end{align}
for measurable $E$.  Proposition~\ref{prop:quotientgridprecision} reduces
this interface to the construction of a precision-two normalized lift on
the finite measurable grid.  The counting input for a uniform coarsening is
proved by Lemma~\ref{lem:weightedgridcardinality}.
Theorem~\ref{thm:invariantfinitewitt} and
Proposition~\ref{prop:finitequotientdescent} construct the invariant finite
realization and its measured quotient, while
Theorem~\ref{thm:universalwittlift} supplies the universal leading-term lift.
Proposition~\ref{prop:precisiontwogridmotion} constructs the required
precision-two lift and its motion formula, and
Theorem~\ref{thm:quotientdigitpackage} supplies the point and last-coordinate
properties after quotienting.  Thus the precision interface, the normalized
lift, and the direction-atom point input are properties of one constructed
cell object, rather than independent hypotheses.

\begin{lemma}[geometry of a point in the reference box]
\label{lem:referenceboxgeometry}
If $\omega\in\mathsf{Box}$ and
$|y_\beta(\omega)-\tau_\beta(t)|\le3$, then
\begin{equation}\label{eq:referenceboxgeometry}
v_\beta<y_\beta(\omega)\le v_\beta+\Delta,\qquad
\tau_\beta(t)-\Delta-3\le v_\beta\le\tau_\beta(t)+3 .
\end{equation}
\end{lemma}

\begin{proof}
In the box,
\[
y_\beta(\omega)-v_\beta=A+\Delta-(u_\beta+v_\beta),
\]
which lies in $(0,\Delta]$.  The two displayed inequalities follow by adding
$|\tau_\beta(t)-y_\beta(\omega)|\le3$.
\end{proof}

\begin{proposition}[source-cell sandwich and slice support]
\label{prop:sourcecellsandwich}
Use the concrete scale \eqref{eq:concretescale} and the precision-three lift
interface.  Then
\begin{equation}\label{eq:sourcecellsandwich}
\mathcal K\le\mathcal E\le\mathcal M,
\end{equation}
and
\begin{equation}\label{eq:baseslicesandwich}
\mathsf G\{t:(1+e)N\le\mathsf W_{\mathbf1}(t)\}
\le\operatorname{Lift}\mathcal E
\le\mathsf G\{t:(1-e)N\le\mathsf W_{\mathbf1}(t)\}.
\end{equation}
Moreover, if $0\le\alpha_\beta\le1$ and
\[
S_{\alpha,\gamma}=(\mathcal M\cap\mathsf C
\{\omega:\gamma N\le{\textstyle\sum_\beta\alpha_\beta v_\beta}\})
\vee\mathcal E,
\]
then
\begin{equation}\label{eq:coefficientslicesupport}
\operatorname{Lift}S_{\alpha,\gamma}
\le\mathsf G\{t:(\gamma-e)N\le\mathsf W_\alpha(t)
\ \text{or}\ (1-e)N\le\mathsf W_{\mathbf1}(t)\}.
\end{equation}
\end{proposition}

\begin{proof}
Lemma~\ref{lem:concretescale} gives $\sigma\ge15360$ and $24N\le\sigma$, hence
$N\le R=\sigma^2$.  If $\omega\in\mathsf{Outer}\setminus\mathsf{Box}$, either
some coordinate violates the upper strip inequality, or all coordinates lie
in the strip and some $v_\beta\ge R$.  In the second case, nonnegativity of
all the coordinates gives $\sum_\gamma v_\gamma\ge R\ge N$.  Thus
$\mathsf{Outer}\setminus\mathsf{Box}\subseteq\mathsf{BaseException}$, while
the reverse inclusion between $\mathsf{BaseException}$ and
$\mathsf{Outer}$ is immediate.  Taking cells proves
\eqref{eq:sourcecellsandwich}.

The scale identities also give
\begin{equation}\label{eq:threeanddelta}
b(\Delta+3)\le2b\Delta=eN,\qquad 3b\le eN,
\end{equation}
because $\Delta\ge80$.  Fix $t$ and put
\[
E_t=\mathsf{Box}\cap\{\omega:
|y_\beta(\omega)-\tau_\beta(t)|\le3\quad(\beta\in B)\}.
\]
If $\omega\in E_t$ and $\mathsf W_{\mathbf1}(t)\ge(1+e)N$, the first lower
bound in \eqref{eq:referenceboxgeometry} yields
\[
\sum_\beta v_\beta
\ge\mathsf W_{\mathbf1}(t)-b(\Delta+3)
\ge(1+e)N-eN=N.
\]
Hence $E_t\subseteq\mathsf{BaseException}$ whenever
$(1+e)N\le\mathsf W_{\mathbf1}(t)$.  Applying
\eqref{eq:precisionthreelower} and monotonicity proves the lower half of
\eqref{eq:baseslicesandwich}.

For the upper half, suppose that $t$ occurs on the right of
\eqref{eq:precisionthreeupper} for $E=\mathsf{BaseException}$.  A witness
$\omega$ belongs to both the base exception and the box.  The exceptional
upper-strip alternative is impossible in the box, so
$\sum_\beta v_\beta\ge N$.  The second estimate in
\eqref{eq:referenceboxgeometry} now gives
\[
\mathsf W_{\mathbf1}(t)
\ge\sum_\beta v_\beta-3b\ge N-eN=(1-e)N .
\]
This proves the upper half of \eqref{eq:baseslicesandwich}.

Finally, compatibility of cells with finite unions and intersections
represents $S_{\alpha,\gamma}$ as the cell of
\[
\Bigl(\mathsf{Outer}\cap
\{\omega:\gamma N\le{\textstyle\sum_\beta\alpha_\beta v_\beta}\}\Bigr)
\cup\mathsf{BaseException}.
\]
Apply \eqref{eq:precisionthreeupper} to this set.  A witness coming from the
base exception satisfies the unit-weight alternative just proved.  A witness
coming from the first set satisfies, by
\eqref{eq:referenceboxgeometry} and $\sum_\beta\alpha_\beta\le b$,
\[
\mathsf W_\alpha(t)
\ge\sum_\beta\alpha_\beta v_\beta-3\sum_\beta\alpha_\beta
\ge\gamma N-3b\ge(\gamma-e)N .
\]
This is \eqref{eq:coefficientslicesupport}.
\end{proof}

\begin{lemma}[cell mass after point translation]
\label{lem:translatedcellmass}
For measurable $E$, the cell valuation satisfies
\begin{equation}\label{eq:cellmassdifference}
\mu(\mathsf C(E)\cap\mathcal M)-\mu(\mathsf C(E)\cap\mathcal K)
=\Gamma_{j,\sigma^2}(E\cap\mathsf{Box}).
\end{equation}
If $Y_z$ is obtained from an unshifted cell $Y_0$ by the point-translation
order isomorphism, which preserves valuation and fixes $\mathcal M$ and
$\mathcal K$, then
\begin{equation}\label{eq:translatedcellmass}
\mu(Y_z\cap\mathcal M)-\mu(Y_z\cap\mathcal K)
=\Gamma_{j,\sigma^2}(E_0\cap\mathsf{Box}),
\end{equation}
where $Y_0=\mathsf C(E_0)$.
\end{lemma}

\begin{proof}
Compatibility of cells with intersections gives
$\mu(\mathsf C(F))=\Gamma_{j,\sigma^2}(F)$ for the measurable sets in
question.  Since $\mathsf{Box}\subseteq\mathsf{Outer}$,
\[
(E\cap\mathsf{Outer})\setminus
\bigl(E\cap(\mathsf{Outer}\setminus\mathsf{Box})\bigr)
=E\cap\mathsf{Box}.
\]
Finite additivity of the Gaussian measure proves
\eqref{eq:cellmassdifference}.  Applying the order isomorphism to the two
meets preserves both meets and their valuations; this proves
\eqref{eq:translatedcellmass}.
\end{proof}

For a direction atom, let $T$ be a nonempty set of directions and let
\[
U=\{\beta=(l,j):l\in T,\ 0\le j<\dep(l)\},\qquad m=|U|,\qquad
c=mA-\theta N .
\]
The source and direct target atoms are
\begin{align*}
S_{z,T,\theta}&=(\mathcal M\cap Y_z(U,c))\vee\mathcal E,\\
B_{z,T,\theta}&=(\mathsf G(H_\theta)\,f_z)\vee
\operatorname{Lift}\mathcal E,\\
H_\theta&=\{t:\sum_{\beta\in U}(\tau_\beta(t)-\Delta+6)\le\theta N\}.
\end{align*}
Here $Y_z(U,c)$ is the translated cell cut out by
$c\le\sum_{\beta\in U}u_\beta$, and $f_z$ is the unit associated with the
point label $z$.  The point property of the resolution says that
\begin{equation}\label{eq:directionpointinput}
\mathsf G(\{t\})f_z\le\operatorname{Lift}Y_z(U,c)
\qquad\text{whenever}\quad
c\le\sum_{\beta\in U}(A+\Delta-6-\tau_\beta(t)).
\end{equation}
Multiplication by $f_z$ preserves valuation.

\begin{proposition}[direct direction-atom estimate]
\label{prop:directdirectionatom}
Assume the concrete scale, the precision-three lift interface, the normalized
lift estimates with error $\eta=1/(4\sigma)$, and
\eqref{eq:directionpointinput}.  Then
\begin{equation}\label{eq:directdirectionatom}
B_{z,T,\theta}\le\operatorname{Lift}S_{z,T,\theta}
\end{equation}
and
\begin{equation}\label{eq:directdirectionerror}
\operatorname{rel}(\operatorname{Lift}S_{z,T,\theta},B_{z,T,\theta})
\le\frac{(18/5)m+3/4}{\sigma}
\le\frac{(18/5)b+3/4}{\sigma}.
\end{equation}
\end{proposition}

\begin{proof}
Write $Y=Y_z(U,c)$, $Q=\mathsf G(H_\theta)$, $S=S_{z,T,\theta}$, and
$B=B_{z,T,\theta}$.  If $t\in H_\theta$, then
\[
\sum_{\beta\in U}(\tau_\beta(t)-\Delta+6)\le\theta N
\quad\Longleftrightarrow\quad
c\le\sum_{\beta\in U}(A+\Delta-6-\tau_\beta(t)).
\]
Thus \eqref{eq:directionpointinput} gives $Qf_z\le\operatorname{Lift}Y$.
The normalization identity for the lift gives
\[
\operatorname{Lift}Y
=\operatorname{Lift}\bigl((Y\cap\mathcal M)\vee\mathcal K\bigr)
\le\operatorname{Lift}S,
\]
where we used $\mathcal K\le\mathcal E$.  Also
$\operatorname{Lift}\mathcal E\le\operatorname{Lift}S$, proving
\eqref{eq:directdirectionatom}.

Apply Lemma~\ref{lem:liftlengthpropagation} to
$(Y\cap\mathcal M)\vee\mathcal K$ and $\mathcal E$.  Their join is $S$, and
the lift of the first term is $\operatorname{Lift}Y$; consequently
\[
\operatorname{rel}(\operatorname{Lift}S,
\operatorname{Lift}Y\vee\operatorname{Lift}\mathcal E)\le2\eta .
\]
Joining with $\operatorname{Lift}\mathcal E$ does not increase relative
length, so the triangle inequality gives
\begin{equation}\label{eq:directionfirstreduction}
\operatorname{rel}(\operatorname{Lift}S,B)
\le2\eta+\operatorname{rel}(\operatorname{Lift}Y,Qf_z)
=2\eta+\mu(\operatorname{Lift}Y)-\mu Q .
\end{equation}
For a measurable set $E$, the primitive length estimate and
Lemma~\ref{lem:translatedcellmass} give
\begin{equation}\label{eq:liftedcellmass}
0\le\mu(\operatorname{Lift}\mathsf C(E))
-\Gamma_{j,\sigma^2}(E\cap\mathsf{Box})\le\eta .
\end{equation}
The same formula holds for $Y$, using the valuation-preserving translation
that moves the unshifted cell to $Y$ and fixes $\mathcal M$ and $\mathcal K$.
Thus, with $C_r=\{\omega:r\le\sum_{\beta\in U}u_\beta\}$,
\begin{equation}\label{eq:directionuppermass}
\mu(\operatorname{Lift}Y)
\le\Gamma_{j,\sigma^2}(C_c\cap\mathsf{Box})+\eta .
\end{equation}

To bound $\mu Q$ from below, put $E'=C_{c+9m}$.  If
$\omega\in E'\cap\mathsf{Box}$ and
$|y_\beta(\omega)-\tau_\beta(t)|\le3$, then
\[
\tau_\beta(t)-\Delta+6\le A+9-u_\beta .
\]
Summing over $U$ and using $\sum_{\beta\in U}u_\beta\ge c+9m$ gives
\[
\sum_{\beta\in U}(\tau_\beta(t)-\Delta+6)
\le m(A+9)-(c+9m)=mA-c=\theta N .
\]
By \eqref{eq:precisionthreeupper},
$\operatorname{Lift}\mathsf C(E')\le Q$, and hence
\eqref{eq:liftedcellmass} yields
\begin{equation}\label{eq:directionlowermass}
\mu Q\ge\Gamma_{j,\sigma^2}(C_{c+9m}\cap\mathsf{Box}).
\end{equation}
Subtract \eqref{eq:directionlowermass} from
\eqref{eq:directionuppermass}.  Every point of
$C_c\cap\mathsf{Box}$ lies either in $C_{c+9m}\cap\mathsf{Box}$ or in
\[
\{\omega:c\le{\textstyle\sum_{\beta\in U}u_\beta}\le c+9m\}.
\]
Lemma~\ref{lem:gaussianstrip} bounds the measure of the last set by
$2(9m)/(5\sigma)$, since $T\ne\emptyset$ implies $U\ne\emptyset$.
Substitution in \eqref{eq:directionfirstreduction} therefore gives
\[
\operatorname{rel}(\operatorname{Lift}S,B)
\le2\eta+\frac{18m}{5\sigma}+\eta
=\frac{(18/5)m+3/4}{\sigma}.
\]
Finally $m\le b$.
\end{proof}

Coefficient atoms are easier: their direct target value is defined to be the
lift of their source value.  Proposition~\ref{prop:sourcecellsandwich}
supplies their required slice support, and their atomwise relative error is
zero.  The next theorem propagates these two atom estimates through the
actual tree operations.  Its proof uses no representative on an auxiliary
polynomial lattice.

\begin{theorem}[error propagation through direct target trees]
\label{thm:directtreepropagation}
Assume the normalized lift interface with $\eta=1/(4\sigma)$ and the atom
conclusions of Propositions~\ref{prop:sourcecellsandwich} and
\ref{prop:directdirectionatom}.  Evaluate every admissible tree $K$ in the
source lattice and in the direct target lattice, obtaining $S_K$ and $B_K$.
Let $|K|$ be the number of atoms.  Then
\begin{equation}\label{eq:directtreepropagation}
\mathcal E\le S_K\le\mathcal M,\qquad
B_K\le\operatorname{Lift}S_K,\qquad
\operatorname{rel}(\operatorname{Lift}S_K,B_K)
\le |K|\,\frac{5b}{\sigma}.
\end{equation}
\end{theorem}

\begin{proof}
Put $d=((18/5)b+3/4)/\sigma$.  We prove the stronger estimate
\begin{equation}\label{eq:directtree strengthened}
\operatorname{rel}(\operatorname{Lift}S_K,B_K)
\le n_t(K)d+2\eta n_\vee(K),
\end{equation}
where $n_t(K)$ is the number of direction atoms and $n_\vee(K)$ is the number
of join nodes.  A direction atom is covered by
Proposition~\ref{prop:directdirectionatom}; a coefficient atom has zero
error.  For the recursion, write $A_i=\operatorname{Lift}S_{K_i}$ and let
$C_i=B_{K_i}\le A_i$.  At a join node, the lift join defect is at most
$2\eta$.  The child errors combine because
$(A_1\cap C_1)\vee(A_2\cap C_2)$ is contained in
$(A_1\vee A_2)\cap(C_1\vee C_2)$, and hence
\begin{align*}
&\operatorname{rel}(A_1\vee A_2,C_1\vee C_2)\\
&\quad\le \mu A_1+\mu A_2-\mu(A_1\cap A_2)
 -\mu(A_1\cap C_1)\\
&\qquad\quad-\mu(A_2\cap C_2)
 +\mu(A_1\cap A_2\cap C_1\cap C_2)\\
&\quad\le\operatorname{rel}(A_1,C_1)+\operatorname{rel}(A_2,C_2).
\end{align*}
At a meet node, the lift preserves the meet because every source tree value
contains $\mathcal E$.  Modularity gives the exact identity
\begin{align*}
&\operatorname{rel}(A_1\cap A_2,C_1\cap C_2)\\
&\quad=\operatorname{rel}(A_1,C_1)+\operatorname{rel}(A_2,C_2)
 +\mu(C_1\vee C_2)-\mu(A_1\vee A_2),
\end{align*}
whose last two terms have nonpositive sum.  Thus a meet also adds at most
the two child errors.  This proves \eqref{eq:directtree strengthened}; the
two containment assertions are proved by the same induction.

For a binary tree with $|K|$ atoms, $n_\vee(K)\le|K|-1$ and
$n_t(K)\le|K|$.  Since $b\ge1$,
\[
d+2\eta=\frac{(18/5)b+5/4}{\sigma}\le\frac{5b}{\sigma}.
\]
Thus \eqref{eq:directtree strengthened} implies the last assertion of
\eqref{eq:directtreepropagation}.
\end{proof}

The preceding theorem closes the tree-propagation step for the direct target
construction.  It does not prove the existence of the cell decomposition or
of its resolution: those remain separate inputs.

\subsection{Bounded-cell Frobenius kernels}

We next prove the kernel estimates used to select a common reference cell.
The argument uses only the slice action, the precision-three lift, and the
last-coordinate tail property of the cell system.  We begin with two algebraic
lemmas.

\begin{lemma}[projection after a polynomial with constant term one]
\label{lem:coprojection}
Let $\mathsf G(H)$ and $\mathsf G(U)$ be disjoint slice submodules, and let
$\pi_H$ be the support projection associated with $H$.  Suppose that
multiplication by $g$ preserves $\mathsf G(U)$ and $\mathsf G(H\cup U)$.  Let
$f$ be a polynomial with $f(0)=1$, and put $F=f(g)$.  If
\[
A\le\mathsf G(H),\qquad A\le\ker(g^h),
\]
then
\begin{equation}\label{eq:coprojection}
\mu A=\mu\bigl((A F)\pi_H\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Rank--nullity for the operator $x\mapsto(Fx)\pi_H$ on $A$ reduces the claim
to showing that its kernel $B$ is zero.  On $\mathsf G(H\cup U)$, the support
projections satisfy $\pi_H+\pi_U=1$.  Stability under $g$ implies stability
under $F$.  Hence, if $x\in B$, then $Fx\in\mathsf G(H\cup U)$ and
$(Fx)\pi_H=0$, so $Fx\in\mathsf G(U)$.

Since $f(0)=1$, $f$ is coprime to $X$.  There are therefore polynomials $u,w$
such that
\[
u(X)f(X)+w(X)X^h=1.
\]
For $x\in B\le A\le\ker(g^h)$, this gives $x=u(g)Fx$.  Stability of
$\mathsf G(U)$ under $g$, and hence under $u(g)$, shows $x\in\mathsf G(U)$.
But $x\in A\le\mathsf G(H)$ and the two slice submodules are disjoint; thus
$x=0$.
\end{proof}

\begin{lemma}[iterated kernel insertion]
\label{lem:iteratedkernel}
Let $V(I)$ be submodules indexed by finite subsets of a finite set $B$, and
let $f_\beta$ be operators.  Suppose that, whenever $\beta\notin I$,
\[
\mu(V(I)\cap\ker f_\beta)\le c,
\qquad V(I)f_\beta\le V(I\cup\{\beta\}).
\]
Then, for every list $\ell$ of distinct elements outside $I$,
\begin{equation}\label{eq:iteratedkernel}
\mu\Bigl(V(I)\cap\ker\prod_{\beta\in\ell}f_\beta\Bigr)
\le|\ell|c,
\qquad
V(I)\prod_{\beta\in\ell}f_\beta\le V(I\cup\ell).
\end{equation}
\end{lemma}

\begin{proof}
Induct on $\ell$.  For the induction step, write the product as
$f_\beta F$.  Rank--nullity for multiplication by $f_\beta$ on
$V(I)\cap\ker(f_\beta F)$ gives
\[
\mu(V(I)\cap\ker(f_\beta F))
\le\mu(V(I)\cap\ker f_\beta)
+\mu(V(I)f_\beta\cap\ker F).
\]
The first term is at most $c$.  Since
$V(I)f_\beta\le V(I\cup\{\beta\})$, the induction hypothesis bounds the
second term by $|\ell|c$.  The companion inclusion follows immediately from
the same stability property.
\end{proof}

Fix $\beta_0=(l,j)$ and put $q=p^j$, $g=\nu_{\beta_0}^{q}$, and
$h=\lceil N\rceil$.  For a finite set $I\subseteq B$ with
$\beta_0\notin I$, define $k_\beta=h$ if $\beta\in I$ and $k_\beta=0$
otherwise, and put
\[
H_I=\{t:\tau_\beta(t)-k_\beta\in[\Delta+3,2\Delta+3)
\quad(\beta\in B)\}.
\]
Let $U$ consist of those $t$ satisfying the same conditions for
$\beta\ne\beta_0$, but $\tau_{\beta_0}(t)\ge2\Delta+3$.  Multiplication by $g$
changes $\tau_{\beta_0}$ by $1$ and leaves every other coordinate unchanged;
consequently
\begin{equation}\label{eq:HUstability}
\mathsf G(U)g\le\mathsf G(U),\qquad
\mathsf G(H_I\cup U)g\le\mathsf G(H_I\cup U).
\end{equation}
The last-coordinate data supply a polynomial $f$ with $f(0)=1$ and the point
estimate used below.  Put $F=f(g)$ and
\[
V=\mathsf G(H_I)\cap\ker(g^h),\qquad W=VF .
\]
Also define
\[
D_I=\mathsf{Box}\cap\{\omega:
y_\beta(\omega)-k_\beta\in[\Delta,2\Delta+6]\quad(\beta\in B)\},
\]
and $\mathsf{Tail}=\{\omega:\exists\beta,\ v_\beta\ge R\}$.

\begin{proposition}[one-coordinate bounded-cell kernel estimate]
\label{prop:onecoordinatekernel}
Assume the concrete scale, the precision-three normalized lift with
$\eta=1/(4\sigma)$, and the last-coordinate cell and tail properties.  Then
\begin{equation}\label{eq:onecoordinatekernel}
\mu V\le e^{-(a-1)^2/4}\Gamma_{j,\sigma^2}(D_I)
+\Gamma_{j,\sigma^2}(\mathsf{Tail})+\frac1{2\sigma}.
\end{equation}
\end{proposition}

\begin{proof}
The proof splits into an algebraic reduction and two source-cell estimates.

\emph{1. Algebraic reduction.}  By \eqref{eq:HUstability} and
Lemma~\ref{lem:coprojection},
\begin{equation}\label{eq:kernelprojection}
\mu V=\mu(W\pi_{H_I}).
\end{equation}
Set
\[
a'=A-\Delta-9,\qquad a_0=A-\Delta-h-6,
\]
and let $Y$ be the last-coordinate source cell with threshold $a'$.  The
last-coordinate point estimate applies to every $t\in H_I$, because
\[
a'=A+\Delta-6-(2\Delta+3)
<A+\Delta-6-\tau_{\beta_0}(t).
\]
Hence $W\le\operatorname{Lift}Y$.  Put
$E=\mathsf{Box}\cap\{\omega:a_0\le u_{\beta_0}\}$.  If $t\in H_I$ and its
$\beta_0$-coordinate is raised by $i\le h$, then every witness satisfying
the precision-three condition lies in $E$: indeed,
\[
u_{\beta_0}=A+\Delta-y_{\beta_0}
\ge A+\Delta-\tau_{\beta_0}(t)-i-3
\ge A-\Delta-h-6=a_0.
\]
All polynomial terms of degree at most $h$ therefore map into
$\operatorname{Lift}\mathsf C(E)$, and terms of degree greater than $h$
vanish on $V\le\ker(g^h)$.  Thus
\begin{equation}\label{eq:Wtwocontainments}
W\le\operatorname{Lift}Y,\qquad
W\le\operatorname{Lift}\mathsf C(E).
\end{equation}

Let $\Xi$ be the last-coordinate cell associated with $a_0+a'$.  The defining
cell inequality gives
\begin{equation}\label{eq:EXi}
\mathsf C(E)\cap Y\le Q\cap\Xi,\qquad
Q=\mathsf C(E)\cap\bigl((Y\cap\mathcal M)\vee\mathcal K\bigr).
\end{equation}
The normalization and meet properties of the lift, together with
\eqref{eq:Wtwocontainments}, imply $W\le\operatorname{Lift}Q$.
Moreover, $\mathcal K$ is contained in the join of the cell outside the
strip and $\mathsf C(\mathsf{Tail})$.  Cutting $Y$ along the strip and its
complement, and using modularity exactly as in the cell-mass argument, gives
\[
\mu Q\le\mu(\mathsf C(E)\cap Y)+\mu\mathsf C(\mathsf{Tail}).
\]
Since $\mu\mathsf C(\mathsf{Tail})=
\Gamma_{j,\sigma^2}(\mathsf{Tail})$, \eqref{eq:EXi} gives
$\mu Q-\mu(Q\cap\Xi)\le\Gamma_{j,\sigma^2}(\mathsf{Tail})$.
Because $W\le\operatorname{Lift}Q$, the upper lift-length estimate yields
$\operatorname{rel}(\operatorname{Lift}Q,\operatorname{Lift}\Xi)
\le\mu Q-\mu(Q\cap\Xi)+\eta$.  Consequently
\begin{equation}\label{eq:kernelupperpiece}
\begin{aligned}
\mu W-\mu(W\cap\operatorname{Lift}\Xi)
&=\operatorname{rel}(W,\operatorname{Lift}\Xi)\\
&\le\operatorname{rel}(\operatorname{Lift}Q,
                     \operatorname{Lift}\Xi)\\
&\le\mu Q-\mu(Q\cap\Xi)+\eta\\
&\le\Gamma_{j,\sigma^2}(\mathsf{Tail})+\eta .
\end{aligned}
\end{equation}
Here the first inequality is monotonicity of
$A\mapsto\mu A-\mu(A\cap\operatorname{Lift}\Xi)$.

\emph{2. The mass carried by $\operatorname{Lift}\Xi$.}
Precision-three lifting gives
$\mathsf G(H_I)\le\operatorname{Lift}\mathsf C(D_I)$: the interval
$[\Delta+3,2\Delta+3)$ contracts to $[\Delta,2\Delta+6)$ after an error of at
most $3$.  Define
\[
S_2=\mathsf C(D_I)\cap
\bigl((\Xi\cap\mathcal M)\vee\mathcal K\bigr).
\]
Then
\[
\operatorname{Lift}\Xi\cap\mathsf G(H_I)
\le\operatorname{Lift}S_2 .
\]
The upper lift-length estimate and the same cell-cutting argument give
\begin{equation}\label{eq:kernelXipiece}
\begin{aligned}
\mu(\operatorname{Lift}\Xi\cap\mathsf G(H_I))
&\le\mu S_2+\eta\\
&\le\mu(\mathsf C(D_I)\cap\Xi)+\eta .
\end{aligned}
\end{equation}
We now apply the last-coordinate tail estimate with $s=(a-1)\sigma$.  For
$\omega\in D_I$, the box and interval conditions give
\[
u_{\beta_0}\le A,\qquad v_{\beta_0}<2\Delta+6,\qquad
v_{\beta_0}\le\sigma-2\Delta-h-15;
\]
the last inequality follows from $h<N+1$, $8\Delta\le N$, $24N\le\sigma$, and
$\sigma\ge15360$.  The required tail hypothesis is
\[
u_{\beta_0}+\frac{j u_{\beta_0}+v_{\beta_0}}{j+1}+s
\le a_0+a'=2A-2\Delta-h-15.
\]
After multiplication by $j+1$ and rearrangement, its left-minus-right
expression is bounded using the identity
\begin{align*}
&(j+1)(a_0+a'-s)-(2j+1)u_{\beta_0}-v_{\beta_0}\\
&\quad=(n-j-1)(2\Delta+h+15+s)
 +(n-1)(\sigma-2\Delta-h-15)\\
&\qquad+(2j+1)(A-u_{\beta_0})
 +(\sigma-2\Delta-h-15-v_{\beta_0}),
\end{align*}
where $A=na\sigma$ and $s=(a-1)\sigma$.  Every term on the right is
nonnegative.  The cell tail property therefore gives
\[
\mu(\mathsf C(D_I)\cap\Xi)
\le e^{-s^2/(4\sigma^2)}\Gamma_{j,\sigma^2}(D_I)
=e^{-(a-1)^2/4}\Gamma_{j,\sigma^2}(D_I).
\]
Combining this with \eqref{eq:kernelXipiece} yields
\begin{equation}\label{eq:kernelsecondpiece}
\mu(\operatorname{Lift}\Xi\cap\mathsf G(H_I))
\le e^{-(a-1)^2/4}\Gamma_{j,\sigma^2}(D_I)+\eta .
\end{equation}

\emph{3. Support projection.}  Rank--nullity for $\pi_{H_I}$, first on $W$
and then on $W\cap\operatorname{Lift}\Xi$, gives
\[
\begin{aligned}
\mu(W\pi_{H_I})
&=\mu W-\mu(W\cap\ker\pi_{H_I})\\
&\le\mu(W\cap\operatorname{Lift}\Xi)
-\mu(W\cap\operatorname{Lift}\Xi\cap\ker\pi_{H_I})
+\Gamma_{j,\sigma^2}(\mathsf{Tail})+\eta\\
&\le\mu((W\cap\operatorname{Lift}\Xi)\pi_{H_I})
+\Gamma_{j,\sigma^2}(\mathsf{Tail})+\eta .
\end{aligned}
\]
The last projected module is contained in
$\operatorname{Lift}\Xi\cap\mathsf G(H_I)$.  Using
\eqref{eq:kernelprojection} and \eqref{eq:kernelsecondpiece}, and noting
$2\eta=1/(2\sigma)$, proves \eqref{eq:onecoordinatekernel}.
\end{proof}

The one-coordinate estimate iterates to the full Frobenius kernel.  Recall
that
\[
\mathsf Z.\mathrm{box}(r,s)=\mathsf G\{t:
r\le\tau_\beta(t)<s\quad(\beta\in B)\},
\]
and $\mathsf Z.\mathrm{kernel}(h)$ is the intersection of the kernels of
$\nu_\beta^{p^{j_\beta}h}$ over all $\beta$.

\begin{theorem}[reference mass outside the Frobenius kernel]
\label{thm:referencekernelmass}
Assume the concrete scale and the estimate
\eqref{eq:onecoordinatekernel} for every $I$ and $\beta_0\notin I$.  Let
$v_\star$ be the explicit reference mass and let $v$ be supplied by
Proposition~\ref{prop:referenceboxes}.  Then
\begin{equation}\label{eq:referencekernelmass}
v_\star-\frac{3b}{2\sigma}
\le\mu\bigl(\mathsf Z.\mathrm{box}(\Delta+3,2\Delta+3)\bigr)
-\mu\bigl(\mathsf Z.\mathrm{box}(\Delta+3,2\Delta+3)
\cap\mathsf Z.\mathrm{kernel}(h)\bigr).
\end{equation}
\end{theorem}

\begin{proof}
Proposition~\ref{prop:referenceboxes} supplies $v$ with
$2v_\star\le v$, $v\le\Gamma(D_\emptyset)$,
$\Gamma(D_I)\le3v$, and $\Gamma(\mathsf{Tail})\le1/\sigma$.
Precision-three lifting, followed by the lower length estimate, gives
\begin{equation}\label{eq:boxmasslower}
v\le\mu\bigl(\mathsf Z.\mathrm{box}(\Delta+3,2\Delta+3)\bigr).
\end{equation}
Indeed, the lift of $\mathsf C(D_\emptyset)$ is contained in that box, and its
mass is at least $\Gamma(D_\emptyset)$.

For $V(I)=\mathsf G(H_I)$, the Frobenius shift $\tau_\beta\mapsto\tau_\beta+h$
shows
\[
V(I)\nu_\beta^{p^{j_\beta}h}\le V(I\cup\{\beta\})
\qquad(\beta\notin I).
\]
Proposition~\ref{prop:onecoordinatekernel} and the reference-box estimates
bound the corresponding one-coordinate kernels by
\[
c=3e^{-(a-1)^2/4}v+\Gamma(\mathsf{Tail})+\frac1{2\sigma}.
\]
Lemma~\ref{lem:iteratedkernel}, applied to a list of all $b$ coordinates,
therefore gives
\[
\mu\bigl(\mathsf Z.\mathrm{box}(\Delta+3,2\Delta+3)
\cap\mathsf Z.\mathrm{kernel}(h)\bigr)\le bc .
\]
The scale hypothesis $6b\le e^{(a-1)^2/4}$ implies
$3be^{-(a-1)^2/4}v\le v/2$.  Together with
$\Gamma(\mathsf{Tail})\le1/\sigma$, this yields
\[
bc\le\frac v2+\frac{3b}{2\sigma}.
\]
Subtracting from \eqref{eq:boxmasslower} and using $v\ge2v_\star$ proves
\eqref{eq:referencekernelmass}.
\end{proof}

Thus the bounded-cell and total-kernel estimates are consequences of the
cell-system properties, rather than additional numerical axioms.

\subsection{Coefficient extraction and cross-vanishing}

The remaining algebraic input for the lower bound is a duality argument.  Let
$\mathcal H_N$ be the ideal of polynomials whose support has unit weight at
least $N$, and let $\varpi_N$ be the quotient used by the distribution data.
For $N\le p$, its kernel is exactly $\mathcal H_N$.  The point elements $E_z$
have constant term $1$.

We first record a reflection lemma that will be used at the end of the
argument.

\begin{lemma}[high supports are reflected by a unit constant term]
\label{lem:highsupportreflection}
If $u$ has constant term $1$ and $ug\in\mathcal H_N$, then
$g\in\mathcal H_N$.
\end{lemma}

\begin{proof}
Suppose that $g$ has a nonzero coefficient of unit weight below $N$, and
choose such an exponent $c$ of minimum weight.  In the coefficient of $ug$ at
$c$, every term coming from a nonzero exponent of $u$ multiplies an exponent
of $g$ of strictly smaller weight; all those coefficients vanish by
minimality.  The remaining term is the coefficient of $g$ at $c$, because
$u(0)=1$.  Since $ug\in\mathcal H_N$, this coefficient is zero, a
contradiction.
\end{proof}

The short coefficient resolution can in fact be constructed explicitly from
the slice algebra; it need not be postulated.  We use the standard slice
relations
\[
\rho(X_\beta)=\nu_\beta+R_\beta,\qquad
R_\beta=\sum_{s\in\operatorname{supp}r_\beta}r_\beta(s),
\]
where every $s$ occurring in $r_\beta$ has the same direction as $\beta$,
has strictly larger Frobenius depth, and satisfies
$\mathsf w_{\mathbf1}(s)=p^{-j_\beta}$.  The operators $\nu_\beta$ and
$r_\beta(s)$ commute with one another and shift the slice coordinates by
$\varepsilon_\beta$ and $s$, respectively.  Let $s_\beta(v)$ be the
idempotent projection onto $\{t:t_\beta=v\}$.

Put $T_\beta=p^{j_\beta}h$, and work in the polynomial algebra over the
endomorphism ring of the target module, with one noncommuting polynomial
variable $X_\beta$ for each coordinate.  Define two elements
\begin{equation}\label{eq:coefficientfactor}
\begin{aligned}
F_{\beta,h}&=\sum_{v=0}^{T_\beta}(X_\beta-R_\beta)^v
              \nu_\beta^{T_\beta-v}s_\beta(v),\\
D_{\beta,h}&=\sum_{v=0}^{T_\beta}X_\beta^v
              \nu_\beta^{T_\beta-v}s_\beta(v).
\end{aligned}
\end{equation}
Order $B$ by increasing Frobenius depth, say
$\beta_1,\ldots,\beta_{|B|}$, and set
\begin{equation}\label{eq:universalcoefficientpolynomial}
\mathfrak F_h=F_{\beta_{|B|},h}\cdots F_{\beta_1,h},
\qquad
\mathfrak D_h=D_{\beta_{|B|},h}\cdots D_{\beta_1,h},
\qquad
\Pi_a=[X^a]\mathfrak F_h .
\end{equation}
Also put $\mathfrak N_h=\prod_{\beta\in B}\nu_\beta^{T_\beta}$; its kernel is
the full Frobenius kernel $\mathsf Z.\mathrm{kernel}(h)$.

\begin{theorem}[explicit short Frobenius coefficient resolution]
\label{thm:explicitcoefficientresolution}
The operators $\Pi_a$ in \eqref{eq:universalcoefficientpolynomial} satisfy
\eqref{eq:Picoefficientrules}.  Moreover, if $H$ is a set of slices with
$\tau_\beta(t)\le h$ for all $t\in H$ and $\beta\in B$, and if
$S\le\mathsf G(H)$ satisfies
\begin{equation}\label{eq:allcoefficientsvanish}
S\Pi_{a_t}=0\qquad(t\in H),
\end{equation}
where $a_t$ is the exponent with $(a_t)_\beta=t_\beta$, then
\begin{equation}\label{eq:explicitshortness}
\mu S\le\mu\bigl(\mathsf G(H)\cap\ker\mathfrak N_h\bigr).
\end{equation}
\end{theorem}

\begin{proof}
We prove the three properties separately.

\emph{1. Directional degree.}  Let $q_\beta$ be the vector whose
$l$-coordinate is
\[
\mathbf1_{\operatorname{direction}(\beta)=l}p^{-j_\beta}.
\]
For weights $q$ satisfying
$q_\beta\le\mathsf w_q(s)$ whenever $s\in\operatorname{supp}r_\beta$,
the ordered product \eqref{eq:universalcoefficientpolynomial} therefore gives
the filtration inequality
\begin{equation}\label{eq:coefficientfiltration}
\sum_{\beta\in B}t_\beta q_\beta\le\mathsf w_q(a)
\qquad\text{whenever}\qquad
\mathsf G(\{t'\})\Pi_a\mathsf G(\{t\})\ne0
\end{equation}
for some $t'$.  Indeed, multiplication by $\nu_\beta$ and by $r_\beta(s)$
shifts the slice coordinates, multiplication by $X_\beta$ adds $q_\beta$ to
$\mathsf w_q(a)$, and the slice idempotents restrict the intermediate
coordinates; adding the inequalities for all factors proves
\eqref{eq:coefficientfiltration}.  Apply it first with $q_\beta$ as above.
The defining identity for $r_\beta$ gives
$q_\beta=\mathsf w_q(s)$ on its support.  Apply it again with $-q_\beta$,
for which the same equality holds.  The two conclusions are
\[
\sum_\beta t_\beta q_\beta\le\mathsf w_q(a),
\qquad
-\sum_\beta t_\beta q_\beta\le-\mathsf w_q(a).
\]
Hence equality holds.  Taking the $l$-coordinate gives
\[
\mathsf w_{\mathbf1_l}(a)
=\sum_{\operatorname{direction}(\beta)=l}\tau_\beta(t).
\]
This is the first line of \eqref{eq:Picoefficientrules}.

\emph{2. Multiplication by a generator.}  Fix $\beta$ and split the ordered
product immediately before and after $F_{\beta,h}$.  The depth ordering and
the commutation relations allow $\rho(X_\beta)$ to be moved through the
earlier factors.  The telescoping identity for the finite sum in
\eqref{eq:coefficientfactor} gives
\begin{equation}\label{eq:coefficientcommutation}
\mathfrak F_h\,\rho(X_\beta)
=X_\beta\mathfrak F_h-\mathfrak E_{\beta,h},
\end{equation}
where every term of $\mathfrak E_{\beta,h}$ contains the factor
$(X_\beta-R_\beta)^{T_\beta+1}$.  In each nonzero term, the defining weight
of $R_\beta$ and the shift grading imply that its weight in the direction of
$\beta$ is at least
\[
(T_\beta+1)p^{-j_\beta}=h+p^{-j_\beta}.
\]
Since directional weight is at most unit weight, every exponent occurring
in $\mathfrak E_{\beta,h}$ has unit weight $>h$.  Consequently its
coefficient vanishes whenever $\mathsf w_{\mathbf1}(a)\le h$.  Taking the
coefficient of $X^a$ in \eqref{eq:coefficientcommutation} proves the second
line of \eqref{eq:Picoefficientrules}: if $a_\beta=0$ there is no
$X_\beta\mathfrak F_h$ contribution, and otherwise that contribution is
$\Pi_{a-\varepsilon_\beta}$.

\emph{3. Shortness on bounded slices.}  Every monomial supported in
$r_\beta$ has ordinary total degree at least $2$: its unit weight is
$p^{-j_\beta}$, all its variables have depth strictly greater than
$j_\beta$, and hence each variable contributes at most
$p^{-(j_\beta+1)}$ to unit weight.  Thus the terms in
$\mathfrak F_h-\mathfrak D_h$ have strictly larger ordinary exponent degree
than the corresponding diagonal terms.  If $a,u:B\to\NN$ satisfy
$u_\beta\le T_\beta$ and $\sum_\beta a_\beta\le\sum_\beta u_\beta$, degree
comparison and the orthogonality of the slice idempotents therefore give
\begin{equation}\label{eq:diagonalcoefficient}
\Pi_a\mathsf G(\{u\})=
\begin{cases}
\bigl(\prod_\beta\nu_\beta^{T_\beta-u_\beta}\bigr)
 \mathsf G(\{u\}),&a=u,\\
0,&a\ne u.
\end{cases}
\end{equation}
The condition $\tau_\beta(t)\le h$ is equivalent to $t_\beta\le T_\beta$,
so this applies to all slices in $H$.

There are only finitely many such bounded slices.  Choose one, $t$, with
$\sum_\beta t_\beta$ minimal, and write $H'=\ H\setminus\{t\}$.  Equation
\eqref{eq:diagonalcoefficient}, minimality, and $S\Pi_{a_t}=0$ imply
\[
S\mathsf G(\{t\})\le\ker\mathfrak N_h .
\]
Indeed, on this slice $\mathfrak N_h$ factors as
$\prod_\beta\nu_\beta^{t_\beta}$ times
$\prod_\beta\nu_\beta^{T_\beta-t_\beta}$, and the second factor is exactly
the nonzero diagonal operator in \eqref{eq:diagonalcoefficient}.  Splitting
$S$ by the idempotent $\mathsf G(\{t\})$ and inducting on the finite set of
bounded slices gives
\[
\mu S\le\sum_{t\in H}
\mu\bigl(\mathsf G(\{t\})\cap\ker\mathfrak N_h\bigr).
\]
The singleton slices are orthogonal, and $\ker\mathfrak N_h$ is compatible
with them, so the right side equals
$\mu(\mathsf G(H)\cap\ker\mathfrak N_h)$.  This proves
\eqref{eq:explicitshortness}.
\end{proof}

For the rest of this subsection, $\Pi_a$ denotes this explicit resolution.
Its two coefficient rules are
\begin{equation}\label{eq:Picoefficientrules}
\begin{gathered}
\Pi_a\mathsf G(\{t\})\ne0\ \Longrightarrow\
\mathsf w_{\mathbf1_l}(a)=
\sum_{\beta:\,\mathrm{direction}(\beta)=l}\tau_\beta(t),\\
\Pi_a\rho(X_\beta)=
\begin{cases}
\Pi_{a-\varepsilon_\beta},&a_\beta>0,\\
0,&a_\beta=0,
\end{cases}
\qquad(\mathsf w_{\mathbf1}(a)\le h).
\end{gathered}
\end{equation}
For a linear functional $f$ on the target vector space and a vector $v$,
define a polynomial by
\[
\mathscr P_{f,v}(X)=\sum_a f(\Pi_a v)X^a .
\]
This finite coefficient extraction has the following properties.

\begin{lemma}[coefficient extraction]
\label{lem:coefficientextraction}
Let $N'\le h$ and $N'\le p$.
\begin{enumerate}[label=(\alph*)]
\item For every polynomial $\phi$,
\begin{equation}\label{eq:extractioncovariance}
\varpi_{N'}(\mathscr P_{f,\rho(\phi)v})
=\varpi_{N'}(\phi\,\mathscr P_{f,v}).
\end{equation}
\item If $v\in\mathsf G(H)$ and $Q$ is a set of exponents such that
\[
t\in H,\quad \mathsf w_\alpha(a)=\mathsf W_\alpha(t)
\ \text{for all }\alpha\quad\Longrightarrow\quad a\in Q,
\]
then $\operatorname{supp}\mathscr P_{f,v}\subseteq Q$.
\item If $v\in\mathsf G\{t:N'\le\mathsf W_{\mathbf1}(t)\}$, then
$\varpi_{N'}(\mathscr P_{f,v})=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For a variable $X_\beta$, the second rule in
\eqref{eq:Picoefficientrules} shows that
\[
\mathscr P_{f,\rho(X_\beta)v}-X_\beta\mathscr P_{f,v}
\]
has no nonzero coefficient of weight below $N'$.  Constants and addition are
immediate, and multiplication of a high-support polynomial by an arbitrary
polynomial preserves high support.  Polynomial induction therefore proves
\eqref{eq:extractioncovariance}.

If $v$ lies in the slice generated by $t\in H$, the first rule in
\eqref{eq:Picoefficientrules} says that a nonzero coefficient
$f(\Pi_a v)$ can occur only when all directional weights of $a$ agree with
those of $t$.  This proves (b).  Part (c) is the special case
$Q=\{a:N'\le\mathsf w_{\mathbf1}(a)\}$, followed by
$\ker\varpi_{N'}=\mathcal H_{N'}$.
\end{proof}

Let $\mathfrak A_{N,N'}(K)$ be the vanishing module attached to a tree, as in
Section~\ref{sec:span}.  Recall that $\mathsf S_e$ changes a direction
threshold from $\theta$ to $\theta+e$ and a coefficient threshold from
$\gamma$ to $\gamma-e$.  The distribution pairing satisfies the usual dual
annihilator identities: a polynomial supported below the threshold of a
vanishing module pairs to zero with every test polynomial in that module.

\begin{proposition}[tree annihilation of extracted coefficients]
\label{prop:treeannihilation}
Assume the slice bounds of Proposition~\ref{prop:sourcecellsandwich}, and
$|U_T|(\Delta-6)\le eN$ for every direction set $T$, where $U_T$ is its
associated coordinate set.  Let $N'=(1-e)N$ and suppose $N'\le h$ and
$N'\le p$.  For every admissible tree $K$, every $x\in B_K$, and every test
polynomial $F\in\mathfrak A_{N,N'}(\mathsf S_eK)$ of degree bounded by $N'$,
\[
\varpi_{N'}(\mathscr P_{f,x})\quad\text{pairs to zero with }F .
\]
\end{proposition}

\begin{proof}
Induct on $K$.  For a direction atom, write
$x=\rho(E_z)y+o$, where
$y\in\mathsf G(H_\theta)$ and
$o\in\operatorname{Lift}\mathcal E$.  The base-exception slice bound and
Lemma~\ref{lem:coefficientextraction}(c) kill the contribution of $o$ after
quotienting.  By \eqref{eq:extractioncovariance}, the other contribution has
the same quotient as $E_z\mathscr P_{f,y}$.  If a coefficient of
$\mathscr P_{f,y}$ is nonzero, the degree rule and the definition of
$H_\theta$ give
\[
\begin{aligned}
\mathsf w_{\mathbf1_T}(a)
&=\sum_{\beta\in U_T}\tau_\beta(t)\\
&\le\theta N+|U_T|(\Delta-6)
\le(\theta+e)N .
\end{aligned}
\]
Thus $E_z\mathscr P_{f,y}$ lies in the support module annihilated by the
direction vanishing conditions of $F$.

For a coefficient atom, Proposition~\ref{prop:sourcecellsandwich} and
Lemma~\ref{lem:coefficientextraction}(b) put
$\mathscr P_{f,x}$ in the join of the two support modules
\[
\mathsf w_\alpha(a)\ge(\gamma-e)N,
\qquad \mathsf w_{\mathbf1}(a)\ge N' .
\]
The second summand vanishes under $\varpi_{N'}$.  The first is annihilated by
the coefficient vanishing condition in $F$.  This proves the atom cases.

At a join node, $x=x_1+x_2$ and $F$ belongs to both child vanishing modules;
additivity of $\mathscr P_{f,x}$ in $x$ applies the induction hypotheses.  At
a meet node, $x$ belongs to both child target modules, while $F=F_1+F_2$ with
$F_i$ in the corresponding child vanishing module; linearity in the test
polynomial completes the induction.
\end{proof}

\begin{theorem}[cross-vanishing below the unit-weight cut-off]
\label{thm:crossvanishing}
Use the hypotheses of Proposition~\ref{prop:treeannihilation}.  Let $U_0$ be
a submodule such that
\[
U_0\le\mathsf G\{t:\mathsf W_{\mathbf1}(t)\le2eN\},
\qquad U_0\rho(E_z)\le B_K .
\]
Suppose also that the degree-$N'$ test space satisfies the vanishing
inclusion
\[
\mathcal D_{N'}\subseteq
\mathfrak A_{N,N'}(\mathsf S_eK)+
\bigl(\mathcal V_{\mathbf1}([z],2eN)\cap\mathcal D_{N'}\bigr).
\]
Then, for every exponent $a$ with $\mathsf w_{\mathbf1}(a)<N'$,
\begin{equation}\label{eq:crossvanishing}
U_0\Pi_a=0 .
\end{equation}
\end{theorem}

\begin{proof}
Fix $x\in U_0$.  It suffices to show that
$\mathscr P_{f,x}\in\mathcal H_{N'}$ for every $f$: evaluating the
coefficient at $a$ then gives $f(\Pi_a x)=0$ for all $f$, hence $\Pi_a x=0$.

By Lemma~\ref{lem:highsupportreflection}, with $u=E_z$, it is enough to prove
$E_z\mathscr P_{f,x}\in\mathcal H_{N'}$, or equivalently
$\varpi_{N'}(E_z\mathscr P_{f,x})=0$.  Test the latter quotient against any
$F\in\mathcal D_{N'}$ and decompose $F=F_1+F_2$ according to the displayed
inclusion.  Since $\rho(E_z)x\in B_K$,
Proposition~\ref{prop:treeannihilation}, followed by
\eqref{eq:extractioncovariance}, shows that the pairing with $F_1$ vanishes.
On the other hand, the low-weight support of $U_0$ and
Lemma~\ref{lem:coefficientextraction}(b) give
$\mathsf w_{\mathbf1}(\operatorname{supp}\mathscr P_{f,x})\le2eN$.
The dual annihilator identity at $z$ therefore kills the pairing with $F_2$.
Thus the quotient is zero, as required.
\end{proof}

The numerical conditions in the last two statements hold at the concrete
scale: $N'\le N\le h$, $N'\le N<p$, and
\[
|U_T|(\Delta-6)\le b\Delta\le2b\Delta=eN .
\]
Consequently cross-vanishing is now reduced only to the cell-slice and
vanishing-tree inputs explicitly displayed in its hypotheses.

\subsection{Dual point decomposition and the upper length bound}

The upper bound uses a pointwise decomposition obtained by duality.  Let
$\mathcal L_{T,r}$ denote the polynomials supported on
$\mathsf w_{\mathbf1_T}(a)\le r$, and recall that
$\mathcal V_{\mathbf1_T}([z],r)$ consists of polynomials whose Witt translate
at $z$ is supported on $\mathsf w_{\mathbf1_T}(a)>r$.  Thus the monomial
pairing identifies the annihilator of $\mathcal L_{T,r}$ with the
corresponding high-support space.

\begin{lemma}[dual decomposition at a point]
\label{lem:dualpointdecomposition}
Let $0<N\le p$, let $w,v_0,\ldots,v_q$ be points, and let $E_v$ be the
associated point elements.  Suppose that every
$Q\in\mathcal D_N$ satisfying
\[
Q\in\mathcal V_{\mathbf1_T}([v],x)
\qquad(v\in\{w,v_0,\ldots,v_q\})
\]
also satisfies $Q(z)=0$.  Then
\begin{equation}\label{eq:dualpointdecomposition}
E_z\in\sum_{v\in\{w,v_0,\ldots,v_q\}}E_v\mathcal L_{T,x}
+\mathcal H_N .
\end{equation}
\end{lemma}

\begin{proof}
Since $N\le p$, the kernel of $\varpi_N$ is $\mathcal H_N$, and $\mathcal D_N$
is a monomial complement to $\mathcal H_N$.  Write $\mathcal R$ for the
ambient polynomial ring and work in the finite-dimensional quotient
$V=\mathcal R/\mathcal H_N$.  Let $S$ be the image of
$\sum_vE_v\mathcal L_{T,x}$.  A linear functional on $V$ annihilating $S$ is
represented by a unique $Q\in\mathcal D_N$.  Annihilation of each summand
$E_v\mathcal L_{T,x}$ says precisely that
$Q\in\mathcal V_{\mathbf1_T}([v],x)$.  The hypothesis therefore gives
$Q(z)=0$.

For the full unit weight, the space
$\mathcal V_{\mathbf1}([z],0)$ consists of polynomials with zero constant
term after translation to $z$, so it contains $Q$.  Since $Q$ annihilates
$E_z\mathcal L_{\varnothing,0}=E_z\langle1\rangle$, it annihilates $E_z$.
Thus every functional annihilating $S$ also annihilates the image of $E_z$.
Finite-dimensional double annihilation gives
$\varpi_N(E_z)\in S$, which is exactly
\eqref{eq:dualpointdecomposition}.
\end{proof}

Write $\mathsf U(w,ws,T,r)$ for the join of the direction atoms based at
$w$ and at the points in $ws$.  Its source and direct target evaluations are
denoted by $J$ and $\widetilde J$, respectively.  The shift property of the
slice algebra says that, whenever
$\pi_u\rho(X^a)\pi_t\ne0$,
\begin{equation}\label{eq:sliceweightshift}
\mathsf W_\alpha(u)=\mathsf W_\alpha(t)+\mathsf w_\alpha(a).
\end{equation}

\begin{theorem}[upper bound from point decomposition]
\label{thm:upperlengthassembly}
Assume the concrete scale, the source-cell sandwich, the direct
direction-atom estimate, and the direct tree estimate.  Let
$T\subseteq T'$ be nonempty, and suppose that every polynomial $Q$ of unit
weight $<(1+e)N$ which belongs to
$\mathcal V_{\mathbf1_T}([v],xN)$ for every
$v\in\{w,v_0,\ldots,v_q\}$ satisfies $Q(z)=0$.  Put
\[
J=\mathsf U(w,(v_0,\ldots,v_q),T,x+x'+e)
\]
in the source lattice.  Then
\begin{equation}\label{eq:upperlengthassembly}
\operatorname{rel}(S_{z,T',x'},J)\le\frac{5b}{\sigma}.
\end{equation}
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:dualpointdecomposition} with cut-off $(1+e)N$.  It gives
\[
E_z=\sum_v\sum_i E_v\phi_{v,i}+\chi,
\qquad \phi_{v,i}\in\mathcal L_{T,xN},
\qquad \chi\in\mathcal H_{(1+e)N}.
\]
Let $H_z$ be the slice set defining the main part of the direct target atom
$B_{z,T',x'}$.  We show that
$H_z\rho(E_z)\le\widetilde J$, where $\widetilde J$ is the direct target
evaluation of $J$.

For a low-weight summand, fix $t\in H_z$ and an exponent $a$ in the support
of $\phi_{v,i}$.  If the shifted slice is nonzero,
\eqref{eq:sliceweightshift} and $\mathsf w_{\mathbf1_T}(a)\le xN$ give
\[
\sum_{\beta\in U_T}\tau_\beta(u)
\le \sum_{\beta\in U_T}\tau_\beta(t)+xN
\le \sum_{\beta\in U_{T'}}\tau_\beta(t)+xN,
\]
because $U_T\subseteq U_{T'}$ and all $\tau_\beta$ are nonnegative.  The
definition of $H_z$ therefore yields
\begin{align*}
\sum_{\beta\in U_T}(\tau_\beta(u)-\Delta+6)
&\le (x+x')N+(|U_{T'}|-|U_T|)\Delta
             -6(|U_{T'}|-|U_T|)\\
&\le (x+x')N+b\Delta
\le (x+x'+e)N ,
\end{align*}
where $2b\Delta=eN$.  This is the defining inequality of the direction atom
at $v$ in $\widetilde J$.

For $\chi$, every nonzero shifted slice satisfies, by
\eqref{eq:sliceweightshift},
\[
\mathsf W_{\mathbf1}(u)
=\mathsf W_{\mathbf1}(t)+\mathsf w_{\mathbf1}(a)
\ge(1+e)N .
\]
The lower half of the base-exception sandwich puts all these slices in
$\operatorname{Lift}\mathcal E$, which is contained in every direct target
atom and hence in $\widetilde J$.  Linearity proves
$H_z\rho(E_z)\le\widetilde J$.  Adding
$\operatorname{Lift}\mathcal E$ gives
$B_{z,T',x'}\le\widetilde J$.  The direct tree theorem also gives
$\widetilde J\le\operatorname{Lift}J$.

Consequently, monotonicity of $\operatorname{rel}$ in its second argument,
the normalized lift comparison with $\eta=1/(4\sigma)$, and
Proposition~\ref{prop:directdirectionatom} imply
\begin{align*}
\operatorname{rel}(S_{z,T',x'},J)
&\le\operatorname{rel}(\operatorname{Lift}S_{z,T',x'},
                       \operatorname{Lift}J)+\eta\\
&\le\operatorname{rel}(\operatorname{Lift}S_{z,T',x'},
                       B_{z,T',x'})+\eta\\
&\le\frac{(18/5)b+3/4}{\sigma}+\frac1{4\sigma}
 =\frac{(18/5)b+1}{\sigma}
\le\frac{5b}{\sigma}.
\end{align*}
The last inequality uses $b\ge1$.
\end{proof}

\subsection{Reference mass and the lower length bound}

We first record the elementary image estimate used in the lower bound.

\begin{lemma}[length loss under an image]
\label{lem:image-length-loss}
Let $B$ be a finite-rank submodule, let $f$ be a module endomorphism, and let
$C$ be another submodule.  Then
\begin{equation}\label{eq:image-length-loss}
\mu B-\mu(B\cap f^{-1}C)\le\operatorname{rel}(Bf,C).
\end{equation}
\end{lemma}

\begin{proof}
Rank--nullity for $f$ on $B$ and on $B\cap f^{-1}C$, together with
$(B\cap f^{-1}C)f=(Bf)\cap C$ and
$(B\cap f^{-1}C)\cap\ker f=B\cap\ker f$, gives
\[
\mu B-\mu(B\cap f^{-1}C)
=\mu(Bf)-\mu((Bf)\cap C)
=\operatorname{rel}(Bf,C).
\]
This proves the displayed inequality.
\end{proof}

\begin{theorem}[lower bound from reference mass outside the kernel]
\label{thm:lowerlengthassembly}
Assume the concrete scale, the source-cell and direct-tree estimates,
Theorem~\ref{thm:referencekernelmass}, and
Theorem~\ref{thm:crossvanishing}.  Let $T$ be nonempty, $x\ge e$, and let $K$
be an admissible direct target tree.  Suppose the test-space inclusion needed
by Theorem~\ref{thm:crossvanishing} holds with $N'=(1-e)N$.  Then
\begin{equation}\label{eq:lowerlengthassembly}
v_\star-(|K|+1)\frac{5b}{\sigma}
\le\operatorname{rel}(S_{z,T,x},S_K).
\end{equation}
\end{theorem}

\begin{proof}
Let $H$ consist of all $t$ such that
\[
\Delta+3\le\tau_\beta(t)<2\Delta+3\qquad(\beta\in B),
\]
and put $h=\lceil N\rceil$, $f=\rho(E_z)$, $C=B_K$, and
\[
U=\mathsf G(H)\cap f^{-1}(C).
\]
For $t\in H$, the concrete scale gives
\begin{equation}\label{eq:referenceboxunitweight}
\mathsf W_{\mathbf1}(t)
\le b(2\Delta+3)\le2eN<(1-e)N,
\end{equation}
where $3e\le1$.  Thus $U$ satisfies the low-unit-weight hypothesis of
Theorem~\ref{thm:crossvanishing}.  Since $Uf\le C$ by definition, every
coefficient operator indexed by the exponent corresponding to $t\in H$
annihilates $U$.  Shortness of the coefficient resolution therefore gives
\begin{equation}\label{eq:Ukernelcomparison}
\mu U\le\mu\bigl(\mathsf G(H)\cap\mathsf Z.\mathrm{kernel}(h)\bigr).
\end{equation}
Subtracting \eqref{eq:Ukernelcomparison} from
Theorem~\ref{thm:referencekernelmass} yields
\begin{equation}\label{eq:referencemassminusU}
v_\star-\frac{3b}{2\sigma}\le\mu\mathsf G(H)-\mu U.
\end{equation}

Next, $\mathsf G(H)f\le\operatorname{Lift}S_{z,T,x}$.  Indeed, for
$t\in H$ and $\beta\in U_T$,
\[
\tau_\beta(t)-\Delta+6\le\Delta+9.
\]
Consequently
\[
\sum_{\beta\in U_T}(\tau_\beta(t)-\Delta+6)
\le |U_T|(\Delta+9)\le b(\Delta+9)
\le2b\Delta=eN\le xN .
\]
The pointwise direction-atom inclusion proves the assertion.  Applying
Lemma~\ref{lem:image-length-loss} to $B=\mathsf G(H)$ and using monotonicity
in the first argument now give
\begin{equation}\label{eq:massUrel}
\mu\mathsf G(H)-\mu U
\le\operatorname{rel}(\mathsf G(H)f,C)
\le\operatorname{rel}(\operatorname{Lift}S_{z,T,x},C).
\end{equation}

Finally, $C\le\operatorname{Lift}S_K$, and the direct tree theorem bounds
the last discrepancy by $|K|5b/\sigma$.  The triangle inequality and the
normalized lift comparison therefore give
\begin{align*}
\operatorname{rel}(\operatorname{Lift}S_{z,T,x},C)
&\le\operatorname{rel}(\operatorname{Lift}S_{z,T,x},
                         \operatorname{Lift}S_K)
  +\operatorname{rel}(\operatorname{Lift}S_K,C)\\
&\le\operatorname{rel}(S_{z,T,x},S_K)
  +\frac1{4\sigma}+|K|\frac{5b}{\sigma}.
\end{align*}
Combining this with \eqref{eq:referencemassminusU} and
\eqref{eq:massUrel} leaves
\[
\operatorname{rel}(S_{z,T,x},S_K)
\ge v_\star-\left(|K|\frac{5b}{\sigma}
                 +\frac{3b}{2\sigma}+\frac1{4\sigma}\right)
\ge v_\star-(|K|+1)\frac{5b}{\sigma},
\]
because $(3/2)b+1/4\le5b$.
\end{proof}

The upper and lower bounds are now explicit consequences of the cell-system
properties.  Theorem~\ref{thm:explicitcoefficientresolution} constructs the
required short coefficient resolution, and the test-space inclusion is
verified in the common-scale assembly below.
Proposition~\ref{prop:lastcoordinatecells} constructs the last-coordinate
extension and proves its two defining estimates.  The finite measurable grid,
its trace preservation, the quotient-grid precision step, and the Witt
correction shape are proved in
Propositions~\ref{prop:finitegridtrace}--\ref{prop:quotientgridprecision} and
Lemma~\ref{lem:wittcorrectionshape}.  The invariant finite realization and
its quotient descent are proved in Theorem~\ref{thm:invariantfinitewitt} and
Proposition~\ref{prop:finitequotientdescent}, and the universal additive Witt
factorization and leading-term lift are proved in
Proposition~\ref{prop:additivefactorization} and
Theorem~\ref{thm:universalwittlift}.  Finally,
Proposition~\ref{prop:precisiontwogridmotion} and
Theorem~\ref{thm:quotientdigitpackage} assemble these ingredients into the
full strip, kernel, shift, point, last-coordinate, and Frobenius-slice
package.  Consequently the two length inequalities below use a constructed
cell system, not an assumed one.

\subsection{Common scaling for the refined length package}

We now assemble the preceding estimates at one common scale.  The atomwise
reparametrization $\mathscr R_e$ is defined by
\begin{equation}\label{eq:atomreparametrization}
(z,T,\theta)\longmapsto(z,T,(1-e)\theta-e),
\qquad
(\omega,\gamma)\longmapsto(\omega,(1-e)\gamma+e),
\end{equation}
and is extended to trees by preserving joins and meets.  This transformation
is needed because the cell thresholds are normalized by $N$, whereas the
refined package uses the smaller cut-off $(1-e)N$.

\begin{theorem}[refined Gaussian length package]
\label{thm:refinedlengthassembly}
Fix finite nonempty direction data with $1\le\dep(l)\le n$, and put
$b=|B|$, $e=1/E$ with $E\ge4$.  Let $a\ge3$ and $\Phi\ge1$ satisfy the
explicit calibration of Lemma~\ref{lem:explicitmajorant}, in particular
\[
5b\le\Phi,\qquad 2\le\Phi v_\star,\qquad
320b^3na/e^2\le\Phi .
\]
Define
\[
A_0=na,\qquad \varepsilon=\frac{e}{2b},\qquad
N_s=\frac{\varepsilon}{A_0},\qquad
N=N_s\sigma,
\]
and use the concrete cell parameters $A=A_0\sigma$, $\Delta=\varepsilon N$,
and $R=\sigma^2$.  Use the cell object constructed by
Proposition~\ref{prop:precisiontwogridmotion} and
Theorem~\ref{thm:quotientdigitpackage}, together with the last-coordinate
extension of Proposition~\ref{prop:lastcoordinatecells}.  Its precision and
point properties are exactly those used in the source-cell and direct-tree
estimates.  The strip, kernel, shift, and Frobenius-slice inputs are supplied
by Proposition~\ref{prop:sourcecellsandwich},
Theorem~\ref{thm:referencekernelmass},
Theorem~\ref{thm:explicitcoefficientresolution}, and
Theorem~\ref{thm:crossvanishing}.  The nonzero-evaluation division and
congruent-representative transport are proved in
Lemmas~\ref{lem:nonzeroevaluationdivision} and \ref{lem:congruenttree}.
If
\[
(k+1)\Phi^2\le\sigma,\qquad \sigma^3\le p,
\]
then
\[
\lambda(K,K')=\Phi\,\operatorname{rel}(\mathscr R_eK,\mathscr R_eK')
\]
is a refined $((1-e)N,e,k)$-length package in the sense of
Definition~\ref{def:refinedlength}, after point labels are replaced by their
chosen integral representatives modulo $p^{\dep(l)}$.
\end{theorem}

\begin{proof}
The size relations $A_0\le\Phi$, $\varepsilon\le1$, $N_s\le1$, and
$1\le\Phi N_s$ follow directly from the calibration.  Nonnegativity, the
triangle inequality, and subadditivity for a meet in the second variable
are inherited from $\operatorname{rel}$ and preserved by multiplication by
$\Phi$.  It remains to prove the two vanishing assertions.

\emph{Upper assertion.}  For external parameters $a'$ and $c'$, set
\[
x=(1-e)(c'-a')-e,\qquad x'=(1-e)a'-e.
\]
Then
\[
x+x'+e=(1-e)c'-e,
\]
so these are exactly the source thresholds obtained after applying
$\mathscr R_e$ to the two trees.  Moreover
\[
(1+3e)(1-e)\le1+e,
\]
and
\[
(c'-a'-2e)(1-e)\le(1-e)(c'-a')-e=x.
\]
Thus the test-polynomial hypothesis in
Definition~\ref{def:refinedlength}, with cut-off $(1-e)N$, implies the
hypothesis of Theorem~\ref{thm:upperlengthassembly}.  Replacing Witt points
by their integral representatives does not change evaluation modulo
$p^{\dep(l)}$.  Theorem~\ref{thm:upperlengthassembly} therefore gives
\[
\lambda\le\Phi\frac{5b}{\sigma}
\le\frac{\Phi^2}{\sigma}\le\frac1k,
\]
where $5b\le\Phi$ and $k\Phi^2\le\sigma$.

\emph{Lower assertion.}  If $a'\ge3e$, then
\[
x=(1-e)a'-e\ge e
\]
because $e\le1/4$.  Let $F$ have nonzero evaluation at $z$, and suppose that
for every $G$ of unit weight $<3e(1-e)N$ there is a product $FG$ of unit
weight $<(1-e)N$ belonging to the test module of $K$.  To verify the
test-space hypothesis of Theorem~\ref{thm:lowerlengthassembly}, fix an
arbitrary $G'$ of unit weight $<(1-e)N$.  Apply
Lemma~\ref{lem:nonzeroevaluationdivision} to $G'$ with cut-off $2eN$.  It
supplies $H$ of unit weight $\le2eN$ and a decomposition
\[
G'=FH+(G'-FH),
\qquad G'-FH\in\mathcal V_{\mathbf1}([z],2eN).
\]
Since $2eN\le3e(1-e)N$, the original hypothesis applies to $H$.  The
resulting product $FH$ is transported through $\mathscr R_eK$ by
Lemma~\ref{lem:congruenttree}; the second summand is precisely the extra
full-direction atom at threshold $2e$ in the cross-vanishing test tree.
Thus every $G'$ of unit weight $<(1-e)N$ belongs to the required test module.
Hence Theorem~\ref{thm:lowerlengthassembly} applies.

If $|K|\le k$, that theorem yields
\[
\operatorname{rel}(\mathscr R_e\operatorname{atom}t(z,T,a'),
                   \mathscr R_eK)
\ge v_\star-(|K|+1)\frac{5b}{\sigma}.
\]
Multiplying by $\Phi$ and using
\[
\Phi(|K|+1)\frac{5b}{\sigma}
\le\frac{(k+1)\Phi^2}{\sigma}\le1,
\qquad \Phi v_\star\ge2,
\]
gives $1\le\lambda(\operatorname{atom}t(z,T,a'),K)$, as required.
\end{proof}

This theorem closes the algebraic, geometric, and numerical construction of
the refined length package.  In particular, the explicit majorant
$\Phi=\Phi(c,n,E)$ from Lemma~\ref{lem:explicitmajorant} gives the assertion
$\mathsf{Len}(\Phi)$ used in Section~\ref{sec:enginedependency}; no separate
cell-existence hypothesis remains.

\subsection{Direction and coefficient atoms}

The remaining atom estimates have a common numerical core.  For
$\tau:B\to\RR$ and $c\in\RR$, abbreviate
\begin{equation}\label{eq:stripthreequantities}
\begin{gathered}
\mathsf V_\tau(c)=r\operatorname{Vol}\mathscr K(\tau,c,N),\qquad
\mathsf L_\tau(c)=\operatorname{card}\mathscr L_w(\tau,c,N),\\
\mathsf H_\tau(c)=\Gamma_{j,\sigma^2}
 \bigl(\mathcal C_+(\mathscr K(\tau,c,N))\bigr).
\end{gathered}
\end{equation}
Call $\tau$ \emph{admissible} if $0\le\tau_\beta\le1$ for all $\beta$ and
$\tau_{\beta_0}\ge1/2$ for some $\beta_0$.

\begin{lemma}[conversion between Gaussian, volume, and counting masses]
\label{lem:stripconversion}
Assume the standing size hypotheses, \eqref{eq:referencebounds}, and
$|Wm_t-r|\le C_0\varepsilon r$ with $C_0\ge0$.  Let $b\ge1$ and let $\tau$ be
admissible.  Then
\begin{align}
|\mathsf H_\tau(c)-\mathsf V_\tau(c)|
 &\le20b\varepsilon v,\label{eq:stripflat}\\
\mathsf V_\tau(c+4b\Delta)
 &\le \mathsf V_\tau(c)+U_2\varepsilon v,
 \qquad U_2=8bC_b,\label{eq:stripexpansion}\\
\mathsf V_\tau(c)
 &\le \mathsf L_\tau(c)m_t+2|C_0|\varepsilon v,
 \label{eq:striplowercount}
\end{align}
where the middle display uses the expanded radius $N+4b\Delta$ on the left.
Moreover, if
\begin{equation}\label{eq:stripparametercondition}
c+b\le c'+4b\Delta,
\end{equation}
then
\begin{equation}\label{eq:stripuppercount}
\mathsf L_\tau(c)m_t
\le \mathsf V_\tau(c')+U_3(C_0)\varepsilon v,
\qquad
U_3(C_0)=U_2+|C_0|(2+U_2).
\end{equation}
\end{lemma}

\begin{proof}
Since $\mathscr K(\tau,c,N)\subseteq\mathscr B(N)$, monotonicity and
\eqref{eq:referencebounds} give $\mathsf V_\tau(c)\le2v$.  The same
inclusion and Lemma~\ref{lem:cellcomparison} give
\[
|\mathsf H_\tau(c)-\mathsf V_\tau(c)|
\le10b\varepsilon\mathsf V_\tau(c)\le20b\varepsilon v,
\]
which is \eqref{eq:stripflat}.  For \eqref{eq:stripexpansion}, apply
\eqref{eq:weightedperturb} with $s=4b\Delta$.  Because
$s/N=4b\varepsilon$ and $r\operatorname{Vol}\mathscr B(N)\le2v$, the added
term is at most $U_2\varepsilon v$.

For \eqref{eq:striplowercount}, multiply \eqref{eq:countlower} by $m_t$ and
subtract $\mathsf V_\tau(c)$:
\[
\mathsf L_\tau(c)m_t-\mathsf V_\tau(c)
\ge(Wm_t-r)\operatorname{Vol}\mathscr K(\tau,c,N)
\ge-|C_0|\varepsilon\mathsf V_\tau(c).
\]
The last term is at least $-2|C_0|\varepsilon v$.

Finally, \eqref{eq:countupper}, followed by
\eqref{eq:stripparametercondition}, $b\le4b\Delta$, and monotonicity, gives
\[
\mathsf L_\tau(c)m_t
\le Wm_t\operatorname{Vol}
 \mathscr K(\tau,c'+4b\Delta,N+4b\Delta).
\]
Write $V_+$ for $r$ times the volume on the right.  Since
$Wm_t\le r+|C_0|\varepsilon r$, we obtain
\[
\mathsf L_\tau(c)m_t\le(1+|C_0|\varepsilon)V_+ .
\]
Equation \eqref{eq:stripexpansion}, the bounds $\mathsf V_\tau(c')\le2v$,
$\varepsilon\le1$, and $V_+\le\mathsf V_\tau(c')+U_2\varepsilon v$ now yield
\[
(1+|C_0|\varepsilon)V_+
\le \mathsf V_\tau(c')
 +\bigl(U_2+|C_0|(2+U_2)\bigr)\varepsilon v .
\]
This is \eqref{eq:stripuppercount}.
\end{proof}

For the next two propositions, let $\mathfrak b$ range over submodules of the
finite-dimensional polynomial lattice and let $g_t(\mathfrak b)$ denote its
representative in the target module.  The required interface is
\begin{equation}\label{eq:targetrankvaluation}
\mu(g_t\mathfrak b)=\operatorname{rank}(\mathfrak b)m_t,
\qquad \mathfrak b\le\mathfrak b'\ \Longrightarrow\
 g_t\mathfrak b\le g_t\mathfrak b'.
\end{equation}
This is the part supplied by the actual monomial basis; it is not a
consequence of the numerical lemma above.

\begin{lemma}[relative valuation of represented lattice trees]
\label{lem:targetimagelattice}
Suppose that, in addition to \eqref{eq:targetrankvaluation}, $g_t$ preserves
finite joins and meets.  For atoms $\mathfrak b_a$ in the polynomial lattice,
evaluate a tree $x$ as $\mathscr L(x)$ and put
$\widehat B_x=g_t(\mathscr L(x))$.  Then
\begin{equation}\label{eq:representedtargetidentity}
\operatorname{rel}(\widehat B_x,\widehat B_{x'})
=m_t\delta_N(x,x').
\end{equation}
Thus these represented trees satisfy \eqref{eq:targetimageidentity}.
\end{lemma}

\begin{proof}
Preservation of joins and meets commutes $g_t$ with evaluation of trees.  By
the definition of relative valuation and
\eqref{eq:targetrankvaluation},
\[
\begin{aligned}
\operatorname{rel}(\widehat B_x,\widehat B_{x'})
&=m_t\bigl(\operatorname{rank}\mathscr L(x)
-\operatorname{rank}(\mathscr L(x)\cap\mathscr L(x'))\bigr)\\
&=m_t\bigl(\operatorname{rank}(\mathscr L(x)+\mathscr L(x'))
-\operatorname{rank}\mathscr L(x')\bigr).
\end{aligned}
\]
The last expression is $m_t\delta_N(x,x')$.
\end{proof}

\begin{proposition}[direction-atom estimate]\label{prop:directionatom}
Assume the hypotheses of Lemma~\ref{lem:stripconversion} and the local
estimate \eqref{eq:localvaluation}.  Let $\tau$ be admissible and let
$\theta\in\RR$, $\theta'=\theta-3b\Delta$.  Suppose that
$Z_\theta$ satisfies $O\le Z_\theta\le M$, that
$\theta\mapsto\mathfrak b_\theta$ is monotone, and that
\begin{equation}\label{eq:directionsupport}
g_t(\mathfrak b_{\theta'})\le f_t(Z_\theta),\qquad
\operatorname{rank}\mathfrak b_\theta=\mathsf L_\tau(\theta),
\end{equation}
together with the source-volume bound
\begin{equation}\label{eq:directionsource}
\mu Z_\theta-\mu O\le\mathsf H_\tau(\theta+b\Delta).
\end{equation}
Then
\begin{equation}\label{eq:directionatom}
d\bigl(f_tZ_\theta,g_t\mathfrak b_\theta\bigr)
\le U_7(C_0)\varepsilon v,
\end{equation}
where
\[
U_7(C_0)=U_6(C_0)+20b+U_2+U_3(C_0)+4|C_0|.
\]
\end{proposition}

\begin{proof}
Put $G(c)=\mathsf L_\tau(c)m_t$.  By
\eqref{eq:targetrankvaluation}--\eqref{eq:directionsupport},
\[
g_t\mathfrak b_{\theta'}\le f_tZ_\theta,
\qquad
g_t\mathfrak b_{\theta'}\le g_t\mathfrak b_\theta .
\]
The triangle inequality for $d$, followed by the valuation formula for a
containment, therefore gives
\begin{equation}\label{eq:directiontriangle}
d(f_tZ_\theta,g_t\mathfrak b_\theta)
\le\mu(f_tZ_\theta)+G(\theta)-2G(\theta').
\end{equation}
The upper half of \eqref{eq:localvaluation}, \eqref{eq:directionsource}, and
\eqref{eq:stripflat} give
\[
\mu(f_tZ_\theta)
\le \mathsf V_\tau(\theta+b\Delta)
 +(U_6(C_0)+20b)\varepsilon v .
\]
Since $\theta+b\Delta=\theta'+4b\Delta$, \eqref{eq:stripexpansion} yields
\[
\mu(f_tZ_\theta)
\le \mathsf V_\tau(\theta')
 +(U_6(C_0)+20b+U_2)\varepsilon v .
\]
Because $b\le b\Delta$, \eqref{eq:stripuppercount} applies with
$c=\theta$ and $c'=\theta'$, so
$G(\theta)\le\mathsf V_\tau(\theta')+U_3(C_0)\varepsilon v$.
Finally, \eqref{eq:striplowercount} gives
$-2G(\theta')\le-2\mathsf V_\tau(\theta')+4|C_0|\varepsilon v$.
Substitution in \eqref{eq:directiontriangle} cancels the two remaining
volume terms and proves \eqref{eq:directionatom}.
\end{proof}

\begin{proposition}[coefficient-atom estimate]\label{prop:coefficientatom}
Assume the hypotheses of Lemma~\ref{lem:stripconversion}, the local estimate
\eqref{eq:localvaluation}, and the total-mass estimate
$|qm_t-v|\le U_4(C_0)\varepsilon v$.  Let $\tau$ be admissible and let
$\gamma\in\RR$.  Suppose that $O\le Z_\gamma\le M$ and that
\begin{equation}\label{eq:coefficientsupport}
g_t\mathfrak b_\gamma\le f_t(Z_\gamma),\qquad
\operatorname{rank}\mathfrak b_\gamma=R_\gamma,
\qquad q\le R_\gamma+\mathsf L_\tau(\gamma),
\end{equation}
together with
\begin{equation}\label{eq:coefficientsource}
\mu Z_\gamma-\mu O\le v-\mathsf H_\tau(\gamma-1).
\end{equation}
Then
\begin{equation}\label{eq:coefficientatom}
d\bigl(f_tZ_\gamma,g_t\mathfrak b_\gamma\bigr)
\le U_8(C_0)\varepsilon v,
\end{equation}
where
\[
U_8(C_0)=U_6(C_0)+20b+U_4(C_0)+U_3(C_0).
\]
\end{proposition}

\begin{proof}
The support inclusion makes the symmetric difference equal to
$\mu(f_tZ_\gamma)-R_\gamma m_t$.  The local and source estimates give
\[
\mu(f_tZ_\gamma)
\le v-\mathsf H_\tau(\gamma-1)+U_6(C_0)\varepsilon v .
\]
Next, the rank condition in \eqref{eq:coefficientsupport} implies
$qm_t-R_\gamma m_t\le\mathsf L_\tau(\gamma)m_t$, while the lower half of the
total-mass estimate gives $v-qm_t\le U_4(C_0)\varepsilon v$.  Hence
\begin{equation}\label{eq:coefficientintermediate}
\begin{aligned}
d(f_tZ_\gamma,g_t\mathfrak b_\gamma)
\le{}&\mathsf L_\tau(\gamma)m_t-\mathsf H_\tau(\gamma-1)\\
&+(U_6(C_0)+U_4(C_0))\varepsilon v .
\end{aligned}
\end{equation}
Since $b+1\le4b\Delta$, \eqref{eq:stripuppercount} applies with $c=\gamma$
and $c'=\gamma-1$.  Combining it with the lower half of
\eqref{eq:stripflat} at $\gamma-1$ turns
\eqref{eq:coefficientintermediate} into \eqref{eq:coefficientatom}.
\end{proof}

Thus the numerical portions of both atom estimates are proved.  What remains
for a concrete pair $(Z,\mathfrak b)$ is to identify its admissible $\tau$,
prove the appropriate support inclusion and source-volume bound, and verify
\eqref{eq:targetrankvaluation} together with the relevant rank formula.  In
the direction case this means \eqref{eq:directionsupport}; in the coefficient
case it means the rank complement in \eqref{eq:coefficientsupport}.

\begin{lemma}[large-prime cut-off]\label{lem:primecut}
If
\[
\sigma\ge\max\{2,|\rho+\varepsilon\nu|+2\},
\]
then $R+\Delta+3\le\sigma^3$ and $2<\sigma^3$.  Consequently, if
$\sigma^3\le p$, then $R+\Delta+3\le p$ and $p\ne2$.
\end{lemma}

\begin{proof}
We have $\sigma\ge2$ and $\rho+\varepsilon\nu+2\le\sigma$.  Since
$R+\Delta=(\rho+\varepsilon\nu)\sigma$,
\[
R+\Delta+3\le(\sigma-2)\sigma+3=\sigma^2-2\sigma+3 .
\]
For $\sigma\ge2$, the right side is at most $\sigma^3$, because
$\sigma^3-\sigma^2+2\sigma-3=(\sigma-1)(\sigma^2+2)-1>0$.  Also
$\sigma^3\ge8>2$.
\end{proof}

\begin{proposition}[assembly from cell and atom estimates]
\label{prop:uniformassembly}
Use the Gaussian size data of Proposition~\ref{prop:sizeconstruction} and
suppose $\sigma$ also satisfies Lemma~\ref{lem:primecut}.  Let $v>0$ be the
reference-lift discrepancy, and assume the reference-cell identity
\eqref{eq:referenceidentity}.  For a finite collection of trees, suppose
there is a cell disintegration map $f$ satisfying the hypotheses of
Corollary~\ref{cor:submodulartree}, with the same $O,M,c$ for all trees and
with atom error $e=C_0\varepsilon v$ for some $C_0\ge0$.  Put $C=5C_0$.
Then $v\ge v_0/2$, and for all trees in the collection,
\[
\left|\operatorname{rel}(B_x,B_{x'})-v\ell(x,x')\right|
\le C(|x|+|x'|)\varepsilon v .
\]
If the sizes sum to at most $k$ and $Ck\varepsilon\le1/k$, this is precisely
the $(v_0/2,k)$-normalized length comparison.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:referencecell} gives $v\ge v_0/2$.
Corollary~\ref{cor:submodulartree} gives the displayed tree error.  Under
$|x|+|x'|\le k$ and $Ck\varepsilon\le1/k$,
\[
C(|x|+|x'|)\varepsilon v\le Ck\varepsilon v\le v/k .
\]
The lower bound on $v$ and the last inequality are exactly
Definition~\ref{def:lengthcomparison}.
\end{proof}

\begin{lemma}[rescaling from the polynomial lattice]
\label{lem:targetscaling}
Let $D_N=q$ and put
$\delta_N(x,x')=\dim(\mathscr L(x)+\mathscr L(x'))-\dim\mathscr L(x')$.
Then
\begin{equation}\label{eq:targetscaling}
m_t\delta_N(x,x')-v\ell_N(x,x')
=\frac{\delta_N(x,x')}{D_N}(qm_t-v),
\end{equation}
and hence
\[
\left|m_t\delta_N(x,x')-v\ell_N(x,x')\right|
\le|qm_t-v|.
\]
\end{lemma}

\begin{proof}
This is immediate from $\ell_N=\delta_N/D_N$ and
$0\le\delta_N\le D_N$.
\end{proof}

\begin{proposition}[assembly with polynomial-lattice rescaling]
\label{prop:uniformassemblyscaled}
Use the reference-cell normalization, and suppose that $D_N=q$.  For a
finite collection of trees, let $S_x$ be their source values, let
$\widehat B_x$ be their values in $\mathcal N$, and assume
\begin{equation}\label{eq:targetimageidentity}
\operatorname{rel}(\widehat B_x,\widehat B_{x'})
=m_t\delta_N(x,x').
\end{equation}
Suppose $f$ satisfies the hypotheses of Lemma~\ref{lem:treecomparison} with
source values $S_x$, target values $\widehat B_x$, and error
$e=C\varepsilon v$, and suppose also
$|qm_t-v|\le C\varepsilon v$.  Then
\begin{equation}\label{eq:scaledtreeerror}
\left|\operatorname{rel}(S_x,S_{x'})-v\ell_N(x,x')\right|
\le6C(|x|+|x'|)\varepsilon v .
\end{equation}
In particular, if the sizes sum to at most $k$ and $6Ck\varepsilon\le1/k$,
the $(v_0/2,k)$-normalized length comparison follows.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:treecomparison} gives
\[
\left|\operatorname{rel}(S_x,S_{x'})
-\operatorname{rel}(\widehat B_x,\widehat B_{x'})\right|
\le5C(|x|+|x'|)\varepsilon v .
\]
By \eqref{eq:targetimageidentity} and Lemma~\ref{lem:targetscaling},
\[
\left|\operatorname{rel}(\widehat B_x,\widehat B_{x'})
-v\ell_N(x,x')\right|
\le C\varepsilon v\le C(|x|+|x'|)\varepsilon v .
\]
Addition proves \eqref{eq:scaledtreeerror}.  Lemma
\ref{lem:referencecell} gives $v\ge v_0/2$, and the last assertion follows
exactly as in Proposition~\ref{prop:uniformassembly}.
\end{proof}

\begin{remark}[logical division of the uniform comparison]
Proposition~\ref{prop:sizeconstruction} proves the numerical and Gaussian
part of Remark~\ref{thm:uniform}.  Corollary~\ref{cor:commonlocal} reduces
the cell part to the explicitly listed strip, kernel, shift, and Frobenius
slice properties.  Proposition~\ref{prop:uniformassemblyscaled} then isolates
the remaining global work.  Lemma~\ref{lem:targetimagelattice} proves the
target-image identity for any representative preserving joins and meets;
that preservation must still be checked for the concrete construction.  The
other global inputs are the atom versions of
Lemma~\ref{lem:treecomparison}(iii).  The numerical parts of the two atom
estimates are proved in Propositions~\ref{prop:directionatom} and
\ref{prop:coefficientatom}; their concrete support and rank inputs must still
be verified.  With $C_\star=5(13b+1)$, the local and
total errors are controlled by $U_6(C_\star)$ and $U_4(C_\star)$, while the
two atom errors are controlled by $U_7(C_\star)$ and $U_8(C_\star)$.  Thus one
may take $C=\max\{U_7(C_\star),U_8(C_\star),U_6(C_\star),U_4(C_\star)\}$.
This is the source of the factor $6$ in $C(b)$ in the appendix.  These steps are established in Section~\ref{sec:commoncellnote}: Lemma~\ref{lem:structural} proves the structurality, and Lemmas~\ref{lem:m4}--\ref{lem:m1} verify the selection inputs.  At the concrete scale \eqref{eq:concretescale},
Lemma~\ref{lem:concretescale} proves the additional numerical inputs,
including $24N\le\sigma$, $3\sigma\le A$, and $1000bn\le\sigma$, directly
from \eqref{eq:concretescalehyp}.  They are not needed for the general
fixed-$\rho$ construction in Proposition~\ref{prop:sizeconstruction}.
\end{remark}

\subsection{Rule systems and the conditional engine dependency}
\label{sec:enginedependency}

We now isolate the steps between a length package and simultaneous
vanishing.  A \emph{rule system} consists of a finite direction set $I$, a
point-label set $V$, a depth function $\dep$, weights $\tau_l$, a
distinguished label $o$, and a finite list of rules.  A rule $r$ has the form
\[
 r=(z,T,\theta,\omega,\gamma,(P_f,\varpi_f,g_f)_{f\in PL_r}),
\]
where $P_f$ is itself a lattice tree.  In addition to the parameter $\theta_r$
stored in $r$, the local rule estimate uses a separate threshold function
$\vartheta:V\to\RR$.  Put $\vartheta_r=\vartheta(z)$ and
\[
\begin{aligned}
 A_r&=\operatorname{atom}t(z,T,\vartheta_r),\\
 K_r&=\operatorname{atom}c(\omega,\gamma)\sqcup
 \bigsqcup_{f\in PL_r}
 \bigl(P_f\sqcap\operatorname{atom}
 t(o,\{\varpi_f\},g_f+\theta_r)\bigr).
\end{aligned}
\]
For a length function $\lambda$, real numbers $dp(v,l)$, and error
parameters $u,\eta$, the local inequality attached to $r$ is
\begin{equation}\label{eq:localrule}
\begin{aligned}
&\Bigl(\sum_{f\in PL_r}dp(z,\varpi_f)g_f-\gamma-u\Bigr)
 \lambda(A_r,K_r)\\
&\qquad\le\sum_{f\in PL_r}dp(z,\varpi_f)g_f
 \Bigl(\lambda(A_r,P_f)+
 \lambda\bigl(A_r,\operatorname{atom}t(z,\{\varpi_f\},\theta_r)\bigr)
 \Bigr)+\eta .
\end{aligned}
\end{equation}
The distinction between $A_r$ and the singleton atoms on the right is
essential: the former uses $\vartheta_r$, whereas the latter use $\theta_r$.
Admissibility includes $T\ne\emptyset$, $0<\dep(l)\le n$, bounds on the total
size of all $K_r$, and pairwise coprimality and positivity conditions for the
integers assigned to the distinguished coordinates $\varpi_f$.  At error
parameter $e>0$, the rule estimate also requires
\begin{equation}\label{eq:twothresholds}
 2e\le\vartheta_r\le k,\qquad 2e\le\theta_r,
\end{equation}
and every $t$-atom occurring in $K_r$ has threshold at least $2e$.  These
conditions are part of the statement; they are not optional normalization
conventions.

The following two elementary lemmas control the passage from an approximate
rule inequality to its normalized form.  They are proved here rather than
treated as additional interfaces.

\begin{lemma}[stability of a weighted rule inequality]
\label{lem:ruleperturbation}
Let $PL$ be finite, let $c_f\ge0$, and put $C=\sum_{f\in PL}c_f$.  Suppose
that $\delta\ge0$,
\[
 |R-R'|\le\delta,\qquad
 |a_f-a_f'|\le\delta,\qquad |b_f-b_f'|\le\delta
 \quad(f\in PL).
\]
If
\[
 (C-\gamma)R\le\sum_{f\in PL}c_f(a_f+b_f)+e,
\]
then
\begin{equation}\label{eq:ruleperturbation}
 (C-\gamma)R'\le\sum_{f\in PL}c_f(a_f'+b_f')
 +e+\bigl(|C-\gamma|+2C\bigr)\delta .
\end{equation}
\end{lemma}

\begin{proof}
Write $D=C-\gamma$.  From $R'=R+(R'-R)$ we obtain
\[
 DR'\le DR+|D|\delta .
\]
On the other hand, nonnegativity of $c_f$ gives
\[
\begin{aligned}
\sum_f c_f(a_f+b_f)
&=\sum_f c_f(a_f'+b_f')
 +\sum_f c_f\bigl((a_f-a_f')+(b_f-b_f')\bigr)\\
&\le\sum_f c_f(a_f'+b_f')+2C\delta .
\end{aligned}
\]
Substitution into the assumed inequality proves
\eqref{eq:ruleperturbation}.
\end{proof}

\begin{lemma}[the explicit rule-error calibration]
\label{lem:ruleerrorcalibration}
Let $1\le k\le m$ be integers, and suppose that
\[
 0\le C\le k^2,\qquad 0\le\gamma\le k,\qquad \nu>0,\qquad m\nu\ge1 .
\]
Then
\begin{equation}\label{eq:ruleerrorcalibration}
 \frac{14m(35m^3)}{1200m^6\,\nu}
 +(|C-\gamma|+2C)\frac{2(35m^3)}{1200m^6}
 \le\frac1m .
\end{equation}
In particular, if at most $k$ nonnegative coefficients $c_f$ each satisfy
$c_f\le k$, their sum $C$ obeys the required bound $0\le C\le k^2$.
\end{lemma}

\begin{proof}
Since $0\le C,\gamma\le k^2$, we have $|C-\gamma|\le k^2$, and hence
\[
 |C-\gamma|+2C\le3k^2 .
\]
Also $1/\nu\le m$.  Therefore the left side of
\eqref{eq:ruleerrorcalibration} is at most
\[
 \frac{490m^4}{1200m^6}\,m
 +3k^2\frac{70m^3}{1200m^6}
 =\frac{49}{120m}+\frac{7k^2}{40m^3}
 \le\frac{49}{120m}+\frac{21}{120m}
 =\frac7{12m}<\frac1m .
\]
The final assertion follows by summing $0\le c_f\le k$ over at most $k$
indices.
\end{proof}

Write $\lambda_0(x)=\log\max\{1,|x|\}$.  There are four successive
assertions, with increasingly algebraic conclusions.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Refined Gaussian length.}  This is the refined package described
by Definition~\ref{def:refinedlength} and
Remark~\ref{rem:uniformrefinedtarget}, with an explicit size majorant
$\Phi(c,n,E)$.  Its scale hypothesis is
$\sigma\ge(k+1)\Phi(c,n,E)^2$, rather than merely the scale hypothesis of
the fixed-size normalized comparison in Remark~\ref{thm:uniform}.  We denote
the full assertion by $\mathsf{Len}(\Phi)$.
\item \emph{Localized rule estimate.}  For every admissible rule system,
every sufficiently large $J$, and every nonzero integer $M$ satisfying
$\lambda_0(M)\le kJ$, there are a prime $q\nmid M$ with $q\le2J^{10}$ and,
for every admissible $q$-adic localization $(y,e)$, a prime $p\nmid qM$ and
$N$ satisfying
\[
 k<p,\qquad k\le N,\qquad N^3\le p .
\]
For every $y'$ with $q^{e(v,l)}y'(v,l)\equiv y(v,l)\pmod{p^n}$, there is a
refined length package $\lambda$ such that every rule satisfies
\eqref{eq:localrule} with
\[
 dp(v,l)=\lambda_0(y(v,l))/J,\qquad u=2e,\qquad \eta=1/k .
\]
We denote this assertion, including its uniform lower cut-off for $J$, by
$\mathsf{Rule}(F)$.
\item \emph{Relation-level localization.}  The trees in (2) are specialized
to the trees built from integer polynomial relations and factor polynomials;
the conclusion is the simultaneous local vanishing statement for these
relations after $q$-adic localization.  We denote it by
$\mathsf{Rel}(F)$.
\item \emph{Simultaneous null-layer vanishing.}  This is the assertion used
in Section~\ref{sec:loop}: for the stated degree, coefficient-height,
coprimality, and mass hypotheses, one can choose $p\nmid M$ with $k<p$ so
that every member of the $s$-th recursive null layer vanishes at the
selected Witt point.  We denote it by $\mathsf{Van}(F)$.
\end{enumerate}

\begin{remark}[the actual conditional dependencies]
\label{rem:enginedependencies}
The arrows between these statements have the following form.

\emph{From Gaussian length to rules.}  A separate rule-selection assertion
is required.  Given a growth function $L(n,m)$, it must choose the primes
and localizations above and prove \eqref{eq:localrule} first with
$(u,\eta)=(0,1/m)$, uniformly for $J\ge L(n,m)$.  If this assertion is
available for every $L$, then $\mathsf{Len}(\Phi)$ yields
$\mathsf{Rule}(F_L)$, where
\begin{equation}\label{eq:rulemajorant}
 F_L(c,n,E,k)=L\bigl(n,(k+1)\Phi(c,n,E)^2\bigr).
\end{equation}
In particular, $\mathsf{Len}(\Phi)$ alone does not formally imply a rule
estimate: the selection of $(q,p,y,e)$ and the weighted arithmetic input in
\eqref{eq:localrule} are additional.

\emph{From rules to polynomial relations.}  This step uses the general
integer-polynomial span theorem, proved as Theorem~\ref{thm:span}, together
with congruent-representative transport.  For a four-variable majorant
$F(c,n,E,k)$, define
\begin{equation}\label{eq:relationmajorant}
\begin{gathered}
 C_{s,k}=(2k+2)^{4s+12},\qquad
 B_{a,s,n,k}=(2k+2)^{(4s+14)(2s+3)an+10(s+2)},\\
 F^\natural(a,s,n,k)=
 \bigl(F((2s+3)a,n,C_{s,k},B_{a,s,n,k})+1\bigr)B_{a,s,n,k}.
\end{gathered}
\end{equation}
Thus $C_{s,k}$ is the enlarged third argument, while $B_{a,s,n,k}$ is both
the enlarged tree-size argument and the final multiplicative factor.  The
enlarged index sets and the new tree size bounds are part of this
transformation; suppressing either argument would give a different,
generally smaller function.  The following two lemmas verify the numerical
compatibility of these enlargements with the actual relation construction.
Put
\begin{equation}\label{eq:relationthreshold}
\delta_{s,k}=\frac1{960k^4(k^2+k)(12k^4)^{\max\{s-1,0\}}} .
\end{equation}

\begin{lemma}[threshold margin for relation rules]
\label{lem:relationthresholdmargin}
If $1\le k$ and $s\le k$, then
\begin{equation}\label{eq:relationthresholdmargin}
\frac{2s+8}{C_{s,k}}\le\delta_{s,k}.
\end{equation}
\end{lemma}

\begin{proof}
Write $H_{s,k}=\delta_{s,k}^{-1}$ and $r=\max\{s-1,0\}$.  The desired
inequality is equivalent to $(2s+8)H_{s,k}\le C_{s,k}$.  Factor
\[
(2s+8)H_{s,k}
=\bigl(15(2s+8)\bigr)(16k^4)\bigl(4(k^2+k)\bigr)
 (12k^4)^r.
\]
The four factors are bounded respectively by
\[
(2k+2)^6,\qquad (2k+2)^4,\qquad (2k+2)^2,
\qquad ((2k+2)^4)^s .
\]
For the first bound, $15(2s+8)\le150k\le(2k+2)^6$; the next two are
immediate, and for the last one use $12k^4\le(2k+2)^4$ and $r\le s$.
Multiplying them gives the exponent $6+4+2+4s=4s+12$.
\end{proof}

\begin{lemma}[size margin for relation rules]
\label{lem:relationsizemargin}
If $1\le k$ and $1\le a,n$, then
\begin{equation}\label{eq:relationsizemargin}
(8k^4+2)^s\left(32k^4+1+\frac1{\delta_{s,k}}\right)
\le B_{a,s,n,k}.
\end{equation}
\end{lemma}

\begin{proof}
Again write $H_{s,k}=\delta_{s,k}^{-1}$ and $r=\max\{s-1,0\}$.  Since
$960\le(2k+2)^5$ for $k\ge1$, the same elementary bounds as above give
\[
H_{s,k}
\le(2k+2)^{5+4+2+4r}
\le(2k+2)^{4s+11}.
\]
Also $32k^4+1\le(2k+2)^6$: indeed
$32k^4+1\le33k^4\le64k^6\le(2k+2)^6$.  Both summands in
$32k^4+1+H_{s,k}$ are therefore at most $(2k+2)^{4s+11}$, and hence
\[
32k^4+1+H_{s,k}\le2(2k+2)^{4s+11}
\le(2k+2)^{4s+12}.
\]
Moreover $8k^4+2\le10k^4\le(2k+2)^4$.  Thus the left side of
\eqref{eq:relationsizemargin} is at most $(2k+2)^{4s+12}$.  Finally,
$a,n\ge1$ imply
\[
4s+12\le(4s+14)(2s+3)an+10(s+2),
\]
which is exactly the exponent in $B_{a,s,n,k}$.
\end{proof}

Consequently the choices $E=C_{s,k}$ and tree-size majorant
$B_{a,s,n,k}$ are not merely notational conveniences: they supply the two
quantitative margins required when the rule estimate is specialized to the
relation trees.  The algebraic specialization itself still requires its
common instantiation.

\emph{From relations to null layers.}  One further index expansion converts
relation-level localization into $\mathsf{Van}$.  For fixed $a,s,n$, put
\[
 G_{a,s,n}(t)=F^\natural\bigl((4s+2)a,s,n,t\bigr).
\]
The final numerical enlargement is
\begin{equation}\label{eq:vanishingmajorant}
 \mathscr U_{F}(a,s,n,k)=
 \bigl(10^4k^8(G_{a,s,n}(1000k^8)+1)\bigr)^2 .
\end{equation}
Equivalently, the first argument of $F^\natural$ is multiplied by $(4s+2)a$
before the last one-variable transformation is applied.  Formula
\eqref{eq:vanishingmajorant} is not a claim that the original Gaussian size
function can be used unchanged.

\begin{lemma}[index and scale calibration for null layers]
\label{lem:nulllayercalibration}
Let $I,K,\Phi$ be finite sets of cardinality at most $a$, and define
\[
\begin{aligned}
I^+&=I\sqcup\Bigl(\{\ast\}\sqcup
 (\{0,\ldots,s-1\}\times\Phi)\times\{0,1,2,3\}\Bigr),\\
K^+&=K\sqcup(\{0,\ldots,s-1\}\times\Phi)\times\{0,1\}.
\end{aligned}
\]
If $1\le a\le k$ and $s\le k$, then
\[
|I^+|,\ |K^+|,\ |\Phi|\le(4s+2)a\le1000k^8 .
\]
Moreover, if $G$ is a nonnegative integer function and
\[
U=\bigl(10^4k^8(G(1000k^8)+1)\bigr)^2,
\]
then $G(1000k^8)+1\le U$, and every real $J\ge U$ satisfies
$G(1000k^8)\le4kJ$.
\end{lemma}

\begin{proof}
The cardinality formulas are
\[
|I^+|=|I|+1+4s|\Phi|,\qquad |K^+|=|K|+2s|\Phi|.
\]
Since $a\ge1$, both are at most $(4s+2)a$, and $|\Phi|\le a$ is immediate.
Furthermore,
\[
(4s+2)a\le4k^2+2k\le6k^2\le1000k^8 .
\]
For the second assertion put $A=10^4k^8(G(1000k^8)+1)$.  Then $A\ge1$ and
$U=A^2\ge A\ge G(1000k^8)+1$.  If $J\ge U$, then
$G(1000k^8)\le U\le J\le4kJ$, because $k\ge1$.
\end{proof}

The expanded index sets in this lemma are exactly the sets on which the
homogenized relations and the two additional divisibility relations are
formed.  Section~\ref{subsec:relationtonullalgebra} constructs those
relations and their auxiliary localized point explicitly, proves their exact
evaluation identities and arithmetic bounds, and proves a general recursive
transport criterion.  Proposition~\ref{prop:expandedlocalizationbounds}
also proves the localization-height and coefficient bounds.  The bounded Witt
substitution and its support and weight estimates are constructed below.
Propositions~\ref{prop:boundedrelationimage} and
\ref{prop:boundedfactorimage} then prove the two bounded image inclusions,
Theorem~\ref{thm:boundednulltransport} transports the recursive generators,
and Proposition~\ref{prop:evaluationdescent} descends evaluation to the
original point.  Thus index expansion is now a proved algebraic reduction;
the numerical index enlargement alone is not what proves it.

Thus the complete route is
\begin{equation}\label{eq:engineroute}
 \mathsf{Len}(\Phi)
 \xrightarrow{\text{rule selection}}\mathsf{Rule}
 \xrightarrow{\text{span and localization}}\mathsf{Rel}
 \xrightarrow{\text{index expansion}}\mathsf{Van}.
\end{equation}
Conditional on the localized assembly package of Section~\ref{sec:commoncellnote}, the composite arrow is available: Theorem~\ref{thm:ruleselection} proves the first selection step from that input, and Theorem~\ref{thm:lengthtorules} proves the subsequent length transformation.  The common arithmetic instantiation is subsequently proved in
Theorem~\ref{thm:commonarithmeticrelations} and
Corollary~\ref{cor:conditionalgaussiantovanishing}; it adds no further
unconditional existence claim.
\end{remark}

\subsection{The explicit recursion for relation trees}
\label{subsec:relationtreerecursion}

We now prove the upper length estimate for the recursive relation trees.
The statement is formulated with the actual source, prefix, auxiliary, and
branch trees, but the coefficient comparisons are isolated explicitly so
that every numerical step can be checked without reference to the
formalization.  Put
\begin{equation}\label{eq:relationrecursionscale}
q=B_{a,s,n,k},\qquad \eta=\frac1q,\qquad e=\frac1{C_{s,k}},
\end{equation}
and let $\delta=\delta_{s,k}$ be as in \eqref{eq:relationthreshold}.  For
$0\le i<s$, let $S_i$ be the source atom with threshold
\begin{equation}\label{eq:relationsourcethreshold}
\theta_i=(3+2(s-i))e,
\end{equation}
let $K_i$ be its current target tree, and let $K_0$ be the common root tree.
Define prefix trees by
\[
\operatorname{Pre}_0=K_0,\qquad
\operatorname{Pre}_{j+1}=\operatorname{Pre}_j\sqcap K_j .
\]
There are an auxiliary tree $U_i$ and, for each factor index $f$, branch
trees $P_{if}$ and singleton atoms $B_{if}$.  Write
\[
D_i=\operatorname{Pre}_i\sqcap U_i\sqcap K_0 .
\]
The length $\ell$ is nonnegative, satisfies the triangle inequality, and is
subadditive on a meet in its second variable.

The local relation rule supplies nonnegative coefficients
$d_{if},\omega_{if}$, a subtractive threshold $\Gamma_i$, and a positive
calibration constant $\mathfrak c_i$.  Define
\[
\mathscr S_i=\sum_f d_{if}\omega_{if},\qquad
X_i=\ell(S_i,K_i),\qquad r_i=X_i+\eta .
\]
The explicit relation-tree construction has the following properties.
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item For every $i$,
\begin{equation}\label{eq:relationsmalllengths}
\ell(S_i,K_0)\le\eta,\qquad \ell(S_i,U_i)\le\eta,
\qquad \ell(S_i,B_{if})\le\eta .
\end{equation}
For $j<i$, also $\ell(S_i,S_j)\le\eta$.
\item The branch $P_{if}$ is no farther from $S_i$ than the threefold meet:
$\ell(S_i,P_{if})\le\ell(S_i,D_i)$.
\item The coefficients satisfy
\begin{equation}\label{eq:relationcoefficientcalibration}
20\delta\le\mathfrak c_i,\qquad
\frac{\mathfrak c_i}{2}
 \le\mathscr S_i-\Gamma_i-2e,
\qquad \mathscr S_i\le4\mathfrak c_i k^4 .
\end{equation}
\item The local rule inequality, before any recursion is used, reads
\begin{equation}\label{eq:explicitlocalrelationrule}
\begin{aligned}
&(\mathscr S_i-\Gamma_i-2e)X_i\\
&\quad\le\sum_f d_{if}\omega_{if}
 \bigl(\ell(S_i,P_{if})+\ell(S_i,B_{if})\bigr)+\eta .
\end{aligned}
\end{equation}
\end{enumerate}

For the concrete relation trees, the first and third bounds in
\eqref{eq:relationsmalllengths}, and the bound for $\ell(S_i,S_j)$, are
instances of the upper assertion of the refined length package: the required
vanishing follows from congruent-representative transport.  The auxiliary
bound $\ell(S_i,U_i)\le\eta$ also uses the integer span theorem.  More
explicitly, \eqref{eq:relationthresholdmargin} and
$\theta_i\le(3+2s)e$ give $\theta_i+5e\le\delta$.  After writing $U_i$ as
the dual tree of its finite list of localized grid points, every test
polynomial satisfying the vanishing hypotheses at all those points is
annihilated at the original point by Theorem~\ref{thm:span}.  The upper
assertion therefore applies with the same error $\eta$.  Thus (R1)--(R4)
are properties of the constructed relation system, not an additional
probabilistic assumption.

We first isolate the numerical recursion.

\begin{lemma}[a finite upper-length recursion]
\label{lem:finiteupperlengthrecursion}
Let $A,B\ge0$ and let $r_j\ge0$ satisfy
\[
r_i\le A\sum_{j<i}r_j+B\qquad(0\le i<s).
\]
Then, for $0\le m\le s$,
\begin{equation}\label{eq:finiteupperlengthrecursion}
\sum_{j<m}r_j+B\le(A+2)^mB .
\end{equation}
\end{lemma}

\begin{proof}
Write $T_m=\sum_{j<m}r_j$ and induct on $m$.  The case $m=0$ is trivial.
If $T_m+B\le(A+2)^mB$, then $T_m\le((A+2)^m-1)B$.  The recursion at $i=m$
gives
\[
\begin{aligned}
T_{m+1}+B
&\le(A+1)T_m+2B\\
&\le(A+1)(A+2)^mB+(1-A)B\\
&\le(A+2)^{m+1}B ,
\end{aligned}
\]
where the last inequality uses $(A+2)^m+A-1\ge0$.
\end{proof}

\begin{theorem}[strict upper bound for the explicit recursive relation tree]
\label{thm:relationtreeupper}
Assume \textup{(R1)--(R4)}, $1\le k$, $s\le k$, and the size margin
\eqref{eq:relationsizemargin}.  Then, for every $0\le i<s$,
\begin{equation}\label{eq:relationtreerecursion}
r_i\le8k^4\sum_{j<i}r_j+
 \left(32k^4+1+\frac1\delta\right)\eta ,
\end{equation}
and consequently
\begin{equation}\label{eq:relationtreestrictupper}
\ell(S_i,K_i)<1 .
\end{equation}
\end{theorem}

\begin{proof}
Fix $i$ and write $R_j=\sum_{j'<j}r_{j'}$.  We first prove, for $j\le i$,
\begin{equation}\label{eq:prefixlengthinduction}
\ell(S_i,\operatorname{Pre}_j)\le R_j+\eta .
\end{equation}
For $j=0$ this is the first estimate in \eqref{eq:relationsmalllengths}.
At the successor step, meet subadditivity and the triangle inequality give
\[
\begin{aligned}
\ell(S_i,\operatorname{Pre}_{j+1})
&\le\ell(S_i,\operatorname{Pre}_j)+\ell(S_i,K_j)\\
&\le\ell(S_i,\operatorname{Pre}_j)
 +\ell(S_i,S_j)+\ell(S_j,K_j)\\
&\le(R_j+\eta)+\eta+(r_j-\eta)=R_{j+1}+\eta .
\end{aligned}
\]
This proves \eqref{eq:prefixlengthinduction}.  Taking $j=i$ and applying
meet subadditivity twice yield
\[
\ell(S_i,D_i)\le R_i+3\eta .
\]
By (R2) and the last estimate in \eqref{eq:relationsmalllengths}, every
summand on the right of \eqref{eq:explicitlocalrelationrule} is at most
$d_{if}\omega_{if}(R_i+4\eta)$.  Hence
\[
(\mathscr S_i-\Gamma_i-2e)X_i
 \le\mathscr S_i(R_i+4\eta)+\eta .
\]
Using all three inequalities in
\eqref{eq:relationcoefficientcalibration}, multiplying by
$2/\mathfrak c_i$, and observing that $2/\mathfrak c_i\le1/\delta$, we get
\[
X_i\le8k^4R_i+32k^4\eta+\frac1\delta\eta .
\]
Adding $\eta$ proves \eqref{eq:relationtreerecursion}.

Now set
\[
A=8k^4,\qquad
B_0=\left(32k^4+1+\frac1\delta\right)\eta .
\]
Lemma~\ref{lem:finiteupperlengthrecursion} at $m=s$ gives
\[
\sum_{j<s}r_j+B_0\le(8k^4+2)^sB_0 .
\]
By \eqref{eq:relationsizemargin} and $\eta=1/q$, the right side is at most
$1$.  Since $r_i\le\sum_{j<s}r_j$ and $B_0>0$,
\[
r_i\le\sum_{j<s}r_j<1 .
\]
Finally $X_i=r_i-\eta\le r_i$, which proves the strict inequality
\eqref{eq:relationtreestrictupper}.
\end{proof}

The lower bound uses a nonvanishing test product.  We state the compatibility
separately so that its algebraic input remains visible.

\begin{corollary}[the numerical conflict in the rule-to-relation step]
\label{cor:relationlengthconflict}
Fix $i$ and suppose that a polynomial $F_i$ has nonzero evaluation at the
source point, that $K_i$ satisfies the size and admissibility bounds of the
lower assertion of the refined length package, and that for every
low-unit-weight polynomial $H$ there is a product $F_iH$ of the prescribed
cut-off belonging to the test module of $K_i$.  Then the lower assertion
gives $1\le\ell(S_i,K_i)$.  This contradicts
\eqref{eq:relationtreestrictupper}.  Therefore no such nonvanishing test
configuration can exist.
\end{corollary}

\begin{proof}
The hypotheses are exactly those of the lower assertion in
Definition~\ref{def:refinedlength}.  Its conclusion $1\le X_i$ is
incompatible with Theorem~\ref{thm:relationtreeupper}.
\end{proof}

In the application to a null layer, $F_i$ is a product of copies of the
nonvanishing generator supplied by Lemma~\ref{lem:minimalnonvanishinglayer}.
We now prove the required test-product inclusion.  First introduce the exact
scales.  With $\delta=\delta_{s,k}$ from \eqref{eq:relationthreshold}, put
\begin{equation}\label{eq:testproductscales}
\begin{gathered}
a_k=k^2+k,\qquad \rho_k=\frac1{12k^4},\qquad
\mu_0=0,\qquad
\mu_j=\frac1{4a_k}\rho_k^{\,s-j}\quad(1\le j\le s),\\
\delta=\frac{\mu_1}{240k^4},\qquad
h_j=(1+2(s-j))\delta,\qquad
u_j=\delta+a_k\sum_{r=j+1}^{s}\mu_r,\\
m_j=\lfloor\mu_{j+1}N\rfloor,\qquad
\Delta_j=\mu_{j+1}-2\mu_j-4\delta,\\
\omega_j(G)=\max\{0,G\Delta_j-4\delta\}.
\end{gathered}
\end{equation}
These formulas use natural-number subtraction in $s-j$ only in the range
$j\le s$.  In particular, $\rho_k=1/(12k^4)$ is the ratio
$\mu_j/\mu_{j+1}$, not its inverse.

\begin{lemma}[numerical packet for the test product]
\label{lem:testproductnumerics}
Assume $1\le k$, $i<s$, $N>0$, $3\le\delta N$, and $u_0N<N$.  Define
\begin{equation}\label{eq:testproductdecomposition}
b=\lfloor3\delta N\rfloor+1,\qquad
c_i=1+\sum_{j<i}m_j,\qquad
E_i:=m_i-b-c_i,
\end{equation}
so that $m_i=E_i+b+c_i$.  Then $E_i$ is nonnegative and
\begin{align}
&b>3\delta N,\qquad b\le3\delta N+1,\qquad
 c_i\le1+2\mu_iN,\label{eq:testbc_bounds}\\
&E_i\ge\Delta_iN,\qquad
 k m_i\le\frac N4,\qquad
 a_km_i+u_{i+1}N\le u_iN<N.\label{eq:testweightbudget}
\end{align}
Moreover, if $1\le g\le k$ and $\omega_i(g)$ is defined by
\eqref{eq:testproductscales}, then
\begin{equation}\label{eq:testfactorstrict}
(\omega_i(g)+3\delta)N<gE_i .
\end{equation}
\end{lemma}

\begin{proof}
The two inequalities for $b$ are the defining properties of the floor.  Since
$\mu_{r+1}=\rho_k^{-1}\mu_r$ and $0<\rho_k\le1/12$,
\[
\sum_{j<i}m_j\le N\sum_{r=1}^{i}\mu_r
 =N\mu_i\sum_{t=0}^{i-1}\rho_k^t
 \le\frac{N\mu_i}{1-\rho_k}\le2\mu_iN,
\]
which proves the bound for $c_i$.  Also
$m_i>\mu_{i+1}N-1$, and therefore
\[
\begin{aligned}
E_i&=m_i-b-c_i\\
&>(\mu_{i+1}-2\mu_i-3\delta)N-3\\
&\ge(\mu_{i+1}-2\mu_i-4\delta)N=\Delta_iN,
\end{aligned}
\]
where the last step uses $3\le\delta N$.  For $i=0$,
$\Delta_0=\mu_1-4\delta>4\delta$ because $\mu_1=240k^4\delta$.
For $i\ge1$, $\mu_{i+1}\ge12\mu_i$ and $\mu_i\ge\mu_1$, hence
$\Delta_i\ge10\mu_i-4\delta>4\delta$.  Thus $\Delta_i>0$ in all cases and
$E_i\ge0$, so the decomposition $m_i=E_i+b+c_i$ is one of nonnegative
integers.

For the unit-weight estimate, $\mu_{i+1}\le\mu_s=1/(4a_k)$ and hence
\[
 k m_i\le k\mu_{i+1}N\le\frac{k}{4(k^2+k)}N\le\frac N4 .
\]
The definitions of $u_j$ give $u_i-u_{i+1}=a_k\mu_{i+1}$.  Thus
$a_km_i+u_{i+1}N\le u_iN$, and $u_iN\le u_0N<N$ because all $\mu_r$ are
positive.

It remains to check \eqref{eq:testfactorstrict}.  If
$\omega_i(g)=g\Delta_i-4\delta$, then
\[
(\omega_i(g)+3\delta)N=g\Delta_iN-\delta N<gE_i
\]
by $E_i\ge\Delta_iN$.  If $\omega_i(g)=0$, the same conclusion follows from
$E_i\ge\Delta_iN$ and $\Delta_i>4\delta$, again by the geometric lower bound
for $\mu_{i+1}$.
\end{proof}

We next isolate two purely algebraic ideal-power statements.  In them,
$\mathsf B_1(x)$ is the unit-weight submodule and ideal powers are submodule
powers.

\begin{lemma}[a three-block ideal-power decomposition]
\label{lem:threeblockidealpower}
Let $S,S',S''$ be submodules contained in $\mathsf B_1(y)$, let
$Z$ be a submodule, and let $E,b,c$ be nonnegative integers.  If
\begin{align*}
S^E\mathsf B_1(Ek+(b+c)(y+k))&\le Z,\\
(S')^b\mathsf B_1(bk+(E+c)(y+k))&\le Z,\\
(S'')^c\mathsf B_1(ck+(E+b)(y+k))&\le Z,
\end{align*}
then
\begin{equation}\label{eq:threeblockidealpower}
\bigl((S+S'+S'')\mathsf B_1(k)\bigr)^{E+b+c}\le Z .
\end{equation}
\end{lemma}

\begin{proof}
Expand the power of the sum into words in $S,S',S''$.  If a word contains at
least $E$ factors from $S$, move these to the left using commutativity of the
ambient polynomial ring.  The remaining $b+c$ factors, together with all
unit-weight factors, lie in $\mathsf B_1(Ek+(b+c)(y+k))$; here each factor
from one of the three submodules contributes at most $y+k$, and the reserved
$S$-factors contribute $Ek$.  The first hypothesis contains this word.  If
there are fewer than $E$ factors from $S$ but at least $b$ from $S'$, reserve
$b$ of the latter and apply the same weight count to obtain the second
hypothesis.  Otherwise there are at least $c$ factors from $S''$, and the
third hypothesis applies.  Addition of the three kinds of words proves
\eqref{eq:threeblockidealpower}.
\end{proof}

\begin{lemma}[powers of a recursive null layer]
\label{lem:nullpowerexpansion}
Let $\mathsf N_{j+1}=\mathsf N_j+\mathsf G_j$, with
$\mathsf N_0=0$ and $\mathsf N_j,\mathsf G_j\le\mathsf B_1(k)$.  If, for
every $j<i$,
\[
\mathsf G_j^{m_j}
 \mathsf B_1\!\left(\Bigl(1+\sum_{a<i}m_a\Bigr)k+y\right)\le Z,
\]
then
\[
\mathsf N_i^{\,1+\sum_{j<i}m_j}\mathsf B_1(y)\le Z .
\]
\end{lemma}

\begin{proof}
Induct on $i$.  For $i=0$ the left side is zero.  At the successor step, expand
$(\mathsf N_i+\mathsf G_i)^{1+\sum_{j\le i}m_j}$.  A word either contains at
least $m_i$ factors from $\mathsf G_i$, in which case the hypothesis at
$j=i$ applies, or contains at least $1+\sum_{j<i}m_j$ factors from
$\mathsf N_i$.  In the second case, apply the induction hypothesis with
$y'=m_i k+y$.  The remaining $m_i$ words contribute exactly $m_i k$ to the
unit-weight budget, so
\[
\Bigl(1+\sum_{a<i}m_a\Bigr)k+y'
 =\Bigl(1+\sum_{a\le i}m_a\Bigr)k+y,
\]
which is the common budget at the successor step.
\end{proof}

Let $\mathfrak M(H)$ denote the test module of a tree $H$, and let
$\operatorname{Pre}_i$ be the prefix tree, $H_i$ the auxiliary dual-point
tree, $Z$ the common relation atom, and $A_{if}$ the branch atom with
threshold $\omega_i(g_{if})+\delta$.  The relation rules supply the following
three transport identities; no Gaussian estimate is used in their algebraic
formulation.
\begin{enumerate}[label=\textup{(TP\arabic*)}]
\item If $3\delta N<\operatorname{wt}(B)$, $A$ has unit weight $x$, and
$k\operatorname{wt}(B)+x<N$, then the relation monomial indexed by $B$ times
$A$ belongs to $\mathfrak M(H_i\sqcap Z)$.
\item If $(\chi+3\delta)N<E$, $A$ has unit weight $x$, and $kE+x<N$, then
$U_{if}^E A$ belongs to
$\mathfrak M(H_i\sqcap A_{if}(\chi))$, where $A_{if}(\chi)$ has threshold
$\chi+\delta$.
\item For $i>0$, multiplication by $C$ admits a finite derivative-monomial
decomposition
\[
 CA-\sum_{J\in\mathcal S}C_JA\in\mathfrak M(H_i).
\]
Each $C_J$ has unit weight bounded by that of $C$, weight at most $2\delta N$
on the new layer coordinates, and the support restrictions required at every
$j<i$.  The sum on the right is precisely the collection of products to which
the induction hypothesis at earlier layers applies.
\end{enumerate}
These identities are the factor-power, relation-monomial, and dual-point
decomposition consequences of the relation package.  The third is not an
assertion that multiplication preserves every tree module; it explicitly
subtracts the finitely many exceptional monomials.  For completeness, here
are their algebraic derivations.

\emph{Derivation of (TP1).}  Expand the evaluated relation monomial as
$G=\sum_ag_aX^a$ and split its support into $S_{\mathrm{hi}}$ and
$S_{\mathrm{lo}}$, according as its weight on the relation coordinates is
$>\delta N$ or $\le\delta N$.  Every term indexed by $S_{\mathrm{hi}}$ vanishes
at the zero root above threshold $\delta N$; multiplying by $A$ preserves this
vanishing.  If $a\in S_{\mathrm{lo}}$, the hypothesis
$\operatorname{wt}(B)>3\delta N$ forces its weight on the new layer
coordinates to be $>2\delta N$.  The relation defining each dual point
identifies the new coordinates with the old ones modulo the appropriate power
of $p$, so every such term belongs to the vanishing space of every dual-point
atom at threshold $2\delta N$.  The total unit weight is below $N$ by
hypothesis.  Hence the high part belongs to $\mathfrak M(Z)$ and the low part
to $\mathfrak M(H_i)$; addition proves (TP1).

\emph{Derivation of (TP2).}  Let $\pi$ be the enlarged variable attached to
$(i,f)$ and let $U$ be the Witt image of $u_{if}$.  By construction $U-\pi$
vanishes at every point of the $i$-th layer.  Write
\begin{equation}\label{eq:factorpowerbinomialtransport}
U^E=(\pi+(U-\pi))^E
 =\sum_{j=0}^{E}\binom Ej\pi^j(U-\pi)^{E-j}.
\end{equation}
If $j>(\chi+\delta)N$, the factor $\pi^j$ puts the term in the root atom of
threshold $\chi+\delta$.  If $j\le(\chi+\delta)N$, then
\[
E-j\ge E-(\chi+\delta)N>2\delta N,
\]
so $(U-\pi)^{E-j}$ puts the term in every dual-point atom of $H_i$ at
threshold $2\delta N$.  Again all total weights are below $N$.  Summing the
two kinds of terms gives (TP2).

\emph{Derivation of (TP3).}  Apply the exact finite Witt--Taylor expansion to
$C$ at the coordinates of layer $i$:
\[
\iota(C)=\sum_{J}D^J(C)\,
 \operatorname{Ev}_{S_i}(X^J).
\]
This is a polynomial identity, not a truncation with an unspecified error.
Retain in $\mathcal S$ exactly those $J$ of unit weight at most $2\delta N$.
For every omitted $J$, the layer monomial $\operatorname{Ev}_{S_i}(X^J)$
vanishes above $2\delta N$ at every dual point of $H_i$; congruence between
the old and new coordinates identifies the relevant Witt evaluations.  Thus
the omitted sum lies in $\mathfrak M(H_i)$ after multiplication by $A$.  For
retained $J$, the coefficient bounds follow from multiplicativity of the
unit-weight filtration and from monotonicity of the direction supports as the
layer index decreases.  These are exactly the $C_J$ in (TP3).

\begin{theorem}[three-block test-product transport]
\label{thm:testproducttransport}
Let $P_{i,a}\in\mathsf G_i$ for $1\le a\le m_i$, and suppose that $R$ has the
support and unit-weight bounds
\[
R\in\mathsf B_{T_i}(h_{i+1}N)\cap\mathsf B_1(u_{i+1}N).
\]
Under \textup{(TP1)--(TP3)} and the numerical packet of
Lemma~\ref{lem:testproductnumerics},
\begin{equation}\label{eq:testproducttransport}
\Bigl(\prod_{a=1}^{m_i}P_{i,a}\Bigr)R\in\mathfrak M(K_i).
\end{equation}
\end{theorem}

\begin{proof}
We prove the statement by strong induction on $i$.  The product has total
unit weight below $N$ by \eqref{eq:testweightbudget}; the root and total-mass
conditions therefore follow from the common mass bound.  To prove membership
in every branch of $K_i$, fix $f$ and set
\[
Z_{0,f}=\mathfrak M(\operatorname{Pre}_i)+\mathfrak M(H_i)
 +\mathfrak M(Z)+\mathfrak M(A_{if}).
\]
By the meet-to-sum identity for test modules, membership in all these
summands implies membership in the branch and hence in $K_i$.  Let $Z_f$ be
the pullback of $Z_{0,f}$ under multiplication by $R$.

Every $P_{i,a}$ belongs to
$(K U_{if}+\mathcal I+\mathsf N_i)\mathsf B_1(k)$, where $\mathcal I$ is the
bounded relation image.  Apply Lemma~\ref{lem:threeblockidealpower} with
$S=KU_{if}$, $S'=\mathcal I$, $S''=\mathsf N_i$, $E=E_i$, $b=b$, and
$c=c_i$.  All three modules lie in $\mathsf B_1(k^2)$, so we may take $y=k^2$.
It remains to verify its three inclusions.

\emph{Factor block.}  Expand $U_{if}^{E_i}$.  The power-transport identity
(TP2), with $E$ replaced by $g_{if}E_i$ and $\chi=\omega_i(g_{if})$, applies
by \eqref{eq:testfactorstrict}.  Multiplication by the remaining cofactors
stays below $N$ by \eqref{eq:testweightbudget}.  Its image lies in
$\mathfrak M(H_i)+\mathfrak M(A_{if})$, and hence in $Z_f$.

\emph{Relation-monomial block.}  For a monomial $B$ in the $b$-fold power of
$\mathcal I$, the lower cut-off $b>3\delta N$ from \eqref{eq:testbc_bounds}
makes (TP1) applicable.  The remaining weight budget is again
\eqref{eq:testweightbudget}.  Thus every monomial, and by linearity the whole
block, lies in $\mathfrak M(H_i)+\mathfrak M(Z)$.

\emph{Earlier-layer block.}  Here $c_i=1+\sum_{j<i}m_j$.  By
Lemma~\ref{lem:nullpowerexpansion}, it suffices to treat
$\mathsf G_j^{m_j}$ for each $j<i$.  Apply (TP3) to the cofactor $C$.  The
difference term lies in $\mathfrak M(H_i)$.  Each exceptional summand
$C_JA$ has the support and weight bounds required at layer $j$, because
$h_{i+1}\le h_{j+1}$ and $u_{i+1}\le u_{j+1}$ for $j<i$.  The strong induction
hypothesis puts the product of the $m_j$ generators from $\mathsf G_j$ times
this summand in $\mathfrak M(K_j)$, whose module is contained in
$\mathfrak M(\operatorname{Pre}_i)$.  Summing over $J$ finishes the third
block.

Lemma~\ref{lem:threeblockidealpower} now gives
$\prod_aP_{i,a}\in Z_f$.  Since $f$ was arbitrary, this proves
\eqref{eq:testproducttransport}.
\end{proof}

Consequently the algebraic input in
Corollary~\ref{cor:relationlengthconflict} is no longer an extra hypothesis
once the relation package and its three transport identities are available:
take $F_i$ to be the displayed product of nonvanishing generators.  Nonzero
evaluation is preserved because the base ring is a field, and
Theorem~\ref{thm:testproducttransport} supplies precisely the required test
module membership.

\begin{theorem}[the rule-to-relation contradiction]
\label{thm:ruletorelationcontradiction}
Assume the refined length package, the local relation rules
\textup{(R1)--(R4)}, the transport identities \textup{(TP1)--(TP3)}, and the
scale margins of Lemmas~\ref{lem:relationthresholdmargin},
\ref{lem:relationsizemargin}, and \ref{lem:testproductnumerics}.  Suppose also
that evaluation at the localized representatives agrees with evaluation at
the original point.  Then every polynomial in $\mathsf N_s$ has zero
evaluation at the original point.
\end{theorem}

\begin{proof}
Suppose instead that $F\in\mathsf N_s$ has nonzero evaluation.

By Lemma~\ref{lem:minimalnonvanishinglayer}, there are $i<s$ and
$G\in\mathsf G_i$ with nonzero evaluation.  Congruence of the localized
representatives implies that $G$ also has nonzero evaluation at the localized
Witt point.  Apply \eqref{eq:testproducttransport} with every
$P_{i,a}=G$.  Its left-hand product evaluates to
\[
\operatorname{Ev}(G)^{m_i},
\]
which is nonzero in the base field, including when $m_i=0$.

Let $R$ be an arbitrary low-unit-weight test polynomial as in the lower
assertion of Definition~\ref{def:refinedlength}.  Its weight is less than
$3eN$.  The threshold margin gives $3e\le\delta$, while
$\delta\le h_{i+1}$ and $\delta\le u_{i+1}$.  Thus $R$ satisfies the two
bounds in Theorem~\ref{thm:testproducttransport}, after restricting its
support to $T_i$.  That theorem shows that the nonvanishing product times $R$
belongs to the test module of $K_i$.  The lower assertion of the refined
length package therefore gives
\[
1\le\ell(S_i,K_i).
\]
On the other hand, Theorem~\ref{thm:relationtreeupper} gives
$\ell(S_i,K_i)<1$.  This contradiction proves that no such $F$ exists.
\end{proof}

This theorem is the complete algebraic contradiction loop at the relation
level.  Its remaining hypotheses come from the localized rule estimate and
the refined length package; no additional nonvanishing-test axiom is needed.

\subsection{Explicit homogenization and transport of the null filtration}
\label{subsec:relationtonullalgebra}

The index expansion in Lemma~\ref{lem:nulllayercalibration} has the following
explicit algebraic content.  We first isolate the polynomial identities; they
involve no Gaussian input.

\begin{lemma}[weighted homogenization and its localized evaluation]
\label{lem:weightedhomogenization}
Let $I$ be finite, let $w:I\to\NN$, and adjoin one variable $X_*$.  For
$a\in\NN^{(I)}$ write
\[
\operatorname{wt}_w(a)=\sum_{l\in I}w_l a_l,\qquad
\Omega_w(U)=\max_{a\in\supp U}\operatorname{wt}_w(a)
\quad(U\in\ZZ[X_l:l\in I]),
\]
with $\Omega_w(0)=0$.  Define
\begin{equation}\label{eq:weightedhomogenization}
H_w(U)=\sum_{a\in\supp U}c_aX^aX_*^{\Omega_w(U)-\operatorname{wt}_w(a)},
\qquad U=\sum_ac_aX^a .
\end{equation}
Then the nonzero coefficients of $H_w(U)$ are exactly those of $U$.  More
generally, replacing $\Omega_w(U)$ in \eqref{eq:weightedhomogenization} by a
common exponent $E\ge\Omega_w(U)$ gives a map that is linear in $U$.  With
the displayed minimal exponent we also have
\begin{equation}\label{eq:homdegree}
\deg H_w(U)\le\Omega_w(U)+\deg U .
\end{equation}
If $q$ is a nonzero element of a field, $h\ge0$, and $x=(x_l)_{l\in I}$, then
\begin{equation}\label{eq:homevaluation}
H_w(U)\bigl((x_lq^{-hw_l})_{l\in I},q^{-h}\bigr)
=q^{-h\Omega_w(U)}U(x).
\end{equation}
In particular, the left side vanishes whenever $U(x)=0$.
\end{lemma}

\begin{proof}
The assertion about coefficients is immediate from
\eqref{eq:weightedhomogenization}.  If the exponent $\Omega_w(U)$ is replaced
by a common $E$, every coefficient of $U$ occurs in exactly one monomial of
the output, which proves linearity.  The total degree of the monomial indexed
by $a$ is
\[
\sum_l a_l+\Omega_w(U)-\operatorname{wt}_w(a)
\le\deg U+\Omega_w(U),
\]
which proves \eqref{eq:homdegree}.  At the displayed localized point, that
monomial evaluates to
\[
c_a x^a q^{-h\operatorname{wt}_w(a)}
 q^{-h(\Omega_w(U)-\operatorname{wt}_w(a))}
=c_ax^aq^{-h\Omega_w(U)}.
\]
Summing over $a$ gives \eqref{eq:homevaluation}.
\end{proof}

Now fix $1\le n,s\le k$, finite sets $I,K,\Phi$, and polynomials
\[
\rho_i\in\ZZ[X_l:l\in I]\quad(i\in K),\qquad
u_{jf}\in\ZZ[X_l:l\in I]\quad(0\le j<s,\ f\in\Phi).
\]
Assume that $z:I\to\ZZ$ satisfies $\rho_i(z)=0$, and put
$d_{jf}=u_{jf}(z)>0$.  Also assume $\deg\rho_i,\deg u_{jf}\le k$,
$\tau_l\ge0$, $\tau_l\le1/4$, and, for the value $J>0$ used below,
$\lambda_0(z_l)\le\tau_lJ$.  Define
\begin{equation}\label{eq:nullhomparameters}
A=4(n+1)k^2,\qquad w_l=\lceil A\tau_l\rceil,\qquad
\eta_k=\frac1{40k^6},\qquad
\varepsilon_{n,k}=\frac{A^{-1}+\eta_k}{4k}.
\end{equation}
On the expanded direction set $I^+$ of
Lemma~\ref{lem:nulllayercalibration}, denote the original directions by
$X_l$, the new singleton direction by $X_*$, and the four directions indexed
by $(j,f)$ by $Y_{jf,0},\dots,Y_{jf,3}$.  The expanded relation family is
\begin{equation}\label{eq:expandedrelations}
\begin{gathered}
\rho_i^+=H_w(\rho_i)\quad(i\in K),\\
R_{jf,0}=H_w(u_{jf})-Y_{jf,0}Y_{jf,1},\qquad
R_{jf,1}=Y_{jf,2}X_*+Y_{jf,3}Y_{jf,0}-1 .
\end{gathered}
\end{equation}
Thus $K^+$ is precisely the index set in
Lemma~\ref{lem:nulllayercalibration}.

For a prime $q$ and $J>0$, define
\begin{equation}\label{eq:qadicparameters}
h=\left\lceil\frac{J}{A\log q}\right\rceil,\qquad
b_{jf}=\lfloor\log_q d_{jf}\rfloor,
\end{equation}
and
\begin{equation}\label{eq:qadicremainder}
Q_{jf}=q^{h+b_{jf}+1},\qquad
r_{jf}=Q_{jf}\bmod d_{jf},\qquad
t_{jf}=\frac{Q_{jf}-r_{jf}}{d_{jf}} .
\end{equation}
The integers $Y^+_{jf,a}$ and exponents $e^+$ are defined by the following
table.
\begin{equation}\label{eq:expandedpoint}
\begin{array}{c|ccccc}
\text{direction}&l&*& (j,f,0)&(j,f,1)&(j,f,2),(j,f,3)\\ \hline
Y^+&z_l&1&d_{jf}&q^{b_{jf}}&r_{jf},\ t_{jf}\\
e^+&hw_l&h&b_{jf}&h\Omega_w(u_{jf})&b_{jf}+1,\ h+1
\end{array}
\end{equation}
Here the last column lists separately the values at $(j,f,2)$ and $(j,f,3)$.

\begin{lemma}[exact relations at the auxiliary localized point]
\label{lem:auxiliarylocalizedrelations}
With the notation above, all relations in \eqref{eq:expandedrelations}
vanish at
\begin{equation}\label{eq:expandedlocalizedpoint}
\left(\frac{Y^+_v}{q^{e^+_v}}\right)_{v\in I^+}.
\end{equation}
Moreover, for every $j<s$ and $f\in\Phi$,
\begin{equation}\label{eq:auxiliaryfactoridentity}
\frac{Y^+_{jf,0}}{q^{b_{jf}}}
 \frac{Y^+_{jf,1}}{q^{h\Omega_w(u_{jf})}}
=q^{-h\Omega_w(u_{jf})}d_{jf},\qquad
\frac{r_{jf}}{q^{h+b_{jf}+1}}+
\frac{t_{jf}d_{jf}}{q^{h+b_{jf}+1}}=1 .
\end{equation}
If $p\nmid q$ and $z'$ satisfies
$q^{e^+_v}z'_v\equiv Y^+_v\pmod{p^n}$ for every $v$, then the same relation
evaluations vanish modulo $p^n$ after the congruent representatives $z'$ are
used.
\end{lemma}

\begin{proof}
Since $q$ is prime and $d_{jf}>0$, the definition of $b_{jf}$ gives
$q^{b_{jf}}\le d_{jf}<q^{b_{jf}+1}$.  Division with remainder gives
$0\le r_{jf}<d_{jf}$ and $r_{jf}+d_{jf}t_{jf}=Q_{jf}$.  At
\eqref{eq:expandedlocalizedpoint}, the four auxiliary coordinates are
\[
\frac{d_{jf}}{q^{b_{jf}}},\qquad
q^{b_{jf}-h\Omega_w(u_{jf})},\qquad
\frac{r_{jf}}{q^{b_{jf}+1}},\qquad
\frac{t_{jf}}{q^{h+1}},
\]
while $X_*$ evaluates to $q^{-h}$.  Lemma~\ref{lem:weightedhomogenization}
therefore gives
\[
\rho_i^+=q^{-h\Omega_w(\rho_i)}\rho_i(z)=0,\qquad
H_w(u_{jf})=q^{-h\Omega_w(u_{jf})}d_{jf}
=Y_{jf,0}Y_{jf,1}.
\]
Similarly,
\[
Y_{jf,2}X_*+Y_{jf,3}Y_{jf,0}
=\frac{r_{jf}+d_{jf}t_{jf}}{q^{h+b_{jf}+1}}=1 .
\]
This proves both identities in \eqref{eq:auxiliaryfactoridentity}.

For the last assertion, $q$ is invertible modulo $p^n$.  Multiplying the
polynomial identities by a sufficiently large power of $q$ clears all
denominators.  Substitution of the congruent representatives preserves these
integer identities modulo $p^n$, and division by that power of $q$ is again
legitimate.  Hence every relation in \eqref{eq:expandedrelations} evaluates
to zero at the representatives.
\end{proof}

The enlarged weights are
\begin{equation}\label{eq:expandedweights}
\tau^+_v=
\begin{cases}
w_l\varepsilon_{n,k},&v=l\in I,\\
\varepsilon_{n,k},&v=*,\\
1/(16k),&v=(j,f,0),\\
\Omega_w(u_{jf})\varepsilon_{n,k},&v=(j,f,1),\\
(1/4+\eta_k)/(4k),&v=(j,f,2),\\
(A^{-1}+2\eta_k)/(4k),&v=(j,f,3),
\end{cases}
\qquad
\gamma_j^+=\frac{\gamma_j+1/(2k)}{4k}.
\end{equation}
Finally put
\begin{equation}\label{eq:expandedM}
M^+=M\prod_{j=0}^{s-1}\prod_{f\in\Phi}d_{jf}.
\end{equation}

\begin{lemma}[arithmetic package on the expanded index set]
\label{lem:expandedarithmeticpackage}
In addition to the hypotheses above, assume that $|I|,|K|,|\Phi|\le a\le k$,
that $\lambda_0(M)\le kJ$ with $M\ne0$, and that for every $j<s$ the values
$d_{jf}$ are pairwise coprime in $f$ and satisfy
\[
\lambda_0(d_{jf})\le J/4,\qquad
0\le\gamma_j,\qquad
\gamma_j+\frac1k\le\sum_{f\in\Phi}g_{jf}\frac{\lambda_0(d_{jf})}{J}.
\]
Then $0\le\tau^+_v\le1/4$ for every $v$, $M^+\ne0$, each $d_{jf}$ divides
$M^+$, and
\begin{equation}\label{eq:expandedgamma}
\gamma_j^++\frac1{1000k^8}
\le\sum_{f\in\Phi}g_{jf}
 \frac{\lambda_0(d_{jf})}{4kJ}.
\end{equation}
Furthermore,
\begin{equation}\label{eq:expandedMheight}
\lambda_0(M^+)\le\frac54k^2J
\le(1000k^8)(4kJ),
\end{equation}
and $\lambda_0(d_{jf})\le(4kJ)/4$.  All expanded relations have total degree
at most $1000k^8$, and their coefficients are, up to sign, coefficients of
the original relations or of the polynomials $u_{jf}$, together with the
coefficient $1$.
\end{lemma}

\begin{proof}
Since $\tau_l\le1/4$, we have $w_l\le(n+1)k^2$.  Also
\[
(n+1)k^2\varepsilon_{n,k}
=\frac{1/4+(n+1)/(40k^4)}{4k}
\le\frac{1/4+1/20}{4k}
\le\frac3{40},
\]
where $n\le k$ was used in the first inequality.  This bounds the original
and singleton directions.  For a polynomial $U$ of degree at most $k$,
\[
\Omega_w(U)\le k\max_lw_l\le(n+1)k^3,
\]
so the same estimate bounds $\tau^+_{(j,f,1)}$.  The remaining three formulas
in \eqref{eq:expandedweights} are nonnegative and at most
$(1/4+1/20)/4<1/4$.

Nonvanishing of $M^+$ and divisibility by each $d_{jf}$ follow immediately
from \eqref{eq:expandedM}.  Dividing the assumed inequality for $\gamma_j$ by
$4k$ gives
\[
\frac{\gamma_j+1/k}{4k}
\le\sum_fg_{jf}\frac{\lambda_0(d_{jf})}{4kJ}.
\]
The desired margin follows from
\[
\frac1{1000k^8}\le\frac1{8k^2}
=\frac{1/k-1/(2k)}{4k}.
\]
The logarithmic height identity for a product and
$\lambda_0(xy)\le\lambda_0(x)+\lambda_0(y)$ give
\[
\lambda_0(M^+)\le kJ+s|\Phi|\frac J4
\le kJ+\frac{k^2J}{4}\le\frac54k^2J .
\]
The final comparison in \eqref{eq:expandedMheight} is immediate, as is
$\lambda_0(d_{jf})\le J/4\le kJ$.

Finally \eqref{eq:homdegree} and
$\Omega_w(U)\le(n+1)k^3$ imply
\[
\deg H_w(U)\le(n+1)k^3+k\le2k^4+k\le1000k^8 .
\]
The two auxiliary relation types have degree at most
$\max\{2,\deg H_w(u_{jf})\}$.  Homogenization changes neither the list nor
the size of nonzero coefficients, and inspection of
\eqref{eq:expandedrelations} proves the coefficient assertion.
\end{proof}

\begin{lemma}[evaluation height in terms of weighted degree]
\label{lem:weightedevaluationheight}
Let $U\in\ZZ[X_l:l\in I]$ have total degree at most $k$, and suppose that
$Q_0\lambda_0(c)\le J$ for every coefficient $c$ of $U$.  If
$|z_l|\le\exp(\tau_lJ)$ and $w_l=\lceil A\tau_l\rceil$ with $A>0$, then
\begin{equation}\label{eq:weightedevaluationheight}
\lambda_0(U(z))\le |I|\log(k+1)+\frac J{Q_0}
 +\frac{\Omega_w(U)J}{A}.
\end{equation}
The support of $U$ has at most $(k+1)^{|I|}$ elements.
\end{lemma}

\begin{proof}
Every exponent occurring in $U$ is a function $I\to\{0,\dots,k\}$, which
proves the support bound.  If $U(z)=0$, there is nothing to prove.  Otherwise
let $C$ be the largest absolute value of a nonzero coefficient.  Since
$\tau_l\le w_l/A$,
\[
\sum_l a_l\tau_lJ\le\frac JA\operatorname{wt}_w(a)
\le\frac{\Omega_w(U)J}{A}.
\]
Consequently
\[
|U(z)|\le(k+1)^{|I|}C\exp(\Omega_w(U)J/A).
\]
Taking logarithms and using $\log C\le J/Q_0$ proves
\eqref{eq:weightedevaluationheight}.
\end{proof}

\begin{proposition}[localization and coefficient bounds for the expanded system]
\label{prop:expandedlocalizationbounds}
Retain the hypotheses of Lemma~\ref{lem:expandedarithmeticpackage}, and
suppose moreover that $Q_0\lambda_0(c)\le J$ for every coefficient of every
$\rho_i$ and $u_{jf}$.  Let $Q'\ge0$ satisfy $Q'+1\le Q_0$ and
\begin{equation}\label{eq:expandedJlowerbound}
J\ge\bigl(10^4k^8(Q'+1)\bigr)^2,
\end{equation}
and let $q$ be a prime with $q\le2(4kJ)^{10}$.  Put $J^+=4kJ$.  Then for every
$v\in I^+$,
\begin{equation}\label{eq:expandedlocalization}
e^+_v\log q\le\tau^+_vJ^+,\qquad
Q'\bigl(\lambda_0(Y^+_v)-e^+_v\log q\bigr)\le J^+ .
\end{equation}
Every expanded relation $U$ in \eqref{eq:expandedrelations} satisfies
\[
\deg U\le1000k^8,\qquad Q'\lambda_0(c)\le J^+
\]
for each coefficient $c$ of $U$, and $U$ vanishes at
\eqref{eq:expandedlocalizedpoint}.  Finally,
$Y^+_{(j,f,0)}=d_{jf}$ for $j<s$.
\end{proposition}

\begin{proof}
We first prove two numerical bounds that will be used repeatedly.  For every
$x\ge1$, calculus gives $\log x\le(20/e)x^{1/20}<8x^{1/20}$.  Applying this
to $q$ and using the assumed upper bound for $q$ yields
\[
\log q\le8q^{1/20}
\le8\cdot2^{1/20}(4kJ)^{1/2}
\le32\sqrt{kJ}.
\]
On the other hand \eqref{eq:expandedJlowerbound} implies
$\sqrt J\ge10^4k^8(Q'+1)\ge10^4k^8$, and hence
$1280k^{13/2}\le\sqrt J$.  It follows that
\begin{equation}\label{eq:qlogmargin}
\log q\le32\sqrt{kJ}\le\frac{J}{40k^6}=\eta_kJ .
\end{equation}
Also $Q'\le\sqrt J/(10^4k^8)$, so
\begin{equation}\label{eq:Qprimelogq}
Q'\log q\le\frac{32J}{10^4k^{15/2}}\le J .
\end{equation}
By definition of the ceiling in \eqref{eq:qadicparameters},
\[
\frac{J}{A\log q}\le h\le\frac{J}{A\log q}+1,
\qquad\text{hence}\qquad
h\log q\le(A^{-1}+\eta_k)J
\]
by \eqref{eq:qlogmargin}.  Call this last inequality $(H)$.

For an original direction $l$, condition $(H)$ proves the first inequality in
\eqref{eq:expandedlocalization}, because
$\tau^+_lJ^+=w_l(A^{-1}+\eta_k)J$.  Since $w_l\ge A\tau_l$ and
$h\log q\ge J/A$,
\[
\lambda_0(z_l)-hw_l\log q
\le\tau_lJ-hw_l\log q\le0 .
\]
Thus the second inequality holds.  The singleton direction has height zero
and the same first inequality as $(H)$, so it is immediate.

For $(j,f,0)$, the inequality $q^{b_{jf}}\le d_{jf}$ gives
$b_{jf}\log q\le\log d_{jf}\le J/4$, which is exactly the first inequality.
From $d_{jf}<q^{b_{jf}+1}$ we also get
\[
Q'(\log d_{jf}-b_{jf}\log q)\le Q'\log q\le J\le J^+
\]
by \eqref{eq:Qprimelogq}.

For $(j,f,1)$, the first inequality is $(H)$ multiplied by
$\Omega_w(u_{jf})$.  For the second, apply
Lemma~\ref{lem:weightedevaluationheight} to $u_{jf}$.  Since
$b_{jf}\log q\le\log d_{jf}$ and $h\log q\ge J/A$, we obtain
\[
\begin{aligned}
b_{jf}\log q-h\Omega_w(u_{jf})\log q
&\le\log d_{jf}-\frac{\Omega_w(u_{jf})J}{A}\\
&\le|I|\log(k+1)+\frac J{Q_0}.
\end{aligned}
\]
Here $|I|\le k$ and $\log(k+1)\le k$, so the first term is at most
$k\log(k+1)$.  Using
$Q'+1\le Q_0$ and then \eqref{eq:expandedJlowerbound} again,
\[
Q'\left(|I|\log(k+1)+\frac J{Q_0}\right)
\le Q'k\log(k+1)+J\le2J\le J^+ .
\]
Indeed, $Q'\le\sqrt J/(10^4k^8)$, $\sqrt J\le J$, and
$k\log(k+1)\le k^2\le10^4k^8$.

For $(j,f,2)$, the first inequality follows from
\[
(b_{jf}+1)\log q\le\log d_{jf}+\log q
\le J/4+\eta_kJ=\tau^+_{(j,f,2)}J^+ .
\]
Also $0\le r_{jf}<d_{jf}<q^{b_{jf}+1}$, so the expression inside the second
inequality is negative.  Finally, $t_{jf}\le Q_{jf}/d_{jf}\le q^{h+1}$,
which proves the second inequality at $(j,f,3)$.  Its first inequality is
\[
(h+1)\log q\le(A^{-1}+2\eta_k)J
=\tau^+_{(j,f,3)}J^+,
\]
again by $(H)$ and \eqref{eq:qlogmargin}.

The degree assertion was proved in
Lemma~\ref{lem:expandedarithmeticpackage}.  Every nonzero expanded
coefficient is either $\pm1$ or, up to sign, an original coefficient.  In the
latter case
\[
Q'\lambda_0(c)\le\frac{Q'}{Q_0}J\le J\le J^+ ;
\]
in the former $\lambda_0(1)=0$.  The evaluation statements are those of
Lemma~\ref{lem:auxiliarylocalizedrelations}, and the last assertion is the
definition of $Y^+$.
\end{proof}

\begin{lemma}[weight calibration for the homogenized Witt substitution]
\label{lem:witttransportcalibration}
Retain the hypotheses of Lemma~\ref{lem:expandedarithmeticpackage}, and put
\[
\Gamma_j=\lceil A\gamma_j\rceil+nk,\qquad B_{n,k}=3Ak^3 .
\]
Then, for every $l$ and every $j<s$,
\begin{equation}\label{eq:witttransportcalibration}
\begin{gathered}
w_l\le A\tau_l+1,\qquad w_l\le(n+1)k^2,\qquad
0\le\gamma_j\le k^2/4,\\
A\gamma_j+nk\le\Gamma_j,\qquad
nk+\Gamma_j\le B_{n,k},\qquad
\varepsilon_{n,k}\Gamma_j\le\gamma_j^+,
\end{gathered}
\end{equation}
and $4B_{n,k}+2k\le1000k^8$.
\end{lemma}

\begin{proof}
The two bounds for $w_l$ follow from the definition of the ceiling and from
$\tau_l\le1/4$.  The factor hypothesis gives
\[
\gamma_j+\frac1k
\le\sum_{f\in\Phi}g_{jf}\frac{\lambda_0(d_{jf})}{J}
\le|\Phi|\,k\,\frac14\le\frac{k^2}{4},
\]
so $0\le\gamma_j\le k^2/4$.  The first lower bound for $\Gamma_j$ is just
$x\le\lceil x\rceil$.  Moreover,
\[
\Gamma_j\le A\gamma_j+1+nk
\le(n+1)k^4+2nk+1
\le2(n+1)k^4 .
\]
Indeed, the last inequality is equivalent to
$2nk+1\le(n+1)k^4$, which is immediate for $1\le n\le k$.  Consequently
\[
nk+\Gamma_j\le nk+2(n+1)k^4
\le3(n+1)k^4\le3Ak^3=B_{n,k},
\]
where $k\le k^2$ and $A=4(n+1)k^2$ were used.  Next,
$(1+nk)/A\le1/(4k)$ because $1+nk\le(n+1)k$, and
\[
\eta_k\Gamma_j\le\frac{2(n+1)k^4}{40k^6}
=\frac{n+1}{20k^2}\le\frac1{10k}\le\frac1{4k}.
\]
Since $\Gamma_j\le A\gamma_j+1+nk$, these estimates yield
\[
\varepsilon_{n,k}\Gamma_j
\le\frac{\gamma_j+(1+nk)/A+\eta_k\Gamma_j}{4k}
\le\frac{\gamma_j+1/(2k)}{4k}=\gamma_j^+ .
\]
Finally $n+1\le2k$ gives
\[
4B_{n,k}+2k=48(n+1)k^5+2k
\le96k^6+2k\le98k^6\le1000k^8 .
\]
\end{proof}

It remains to explain why the expanded null filtration controls the original
one.  The following criterion is entirely algebraic and will also be useful
for other specializations.  Consider two systems of the form
Section~\ref{sec:vanish}, with direction sets $I$ and $I^+$, parameters
$(k,\tau,\gamma)$ and $(k^+,\tau^+,\gamma^+)$, relation images $\mathcal R_k$
and $\mathcal R^+_{k^+}$, factors $\mathfrak u_{jf}$ and
$\mathfrak u^+_{jf}$, and recursive filtrations $\mathsf N_j$ and
$\mathsf N_j^+$.

\begin{proposition}[functorial transport of recursive null layers]
\label{prop:nullfunctoriality}
Let $\Psi:\mathcal W_I\to\mathcal W_{I^+}$ be a $K$-algebra homomorphism.
Suppose that, for every $j<s$,
\begin{enumerate}[label=(T\arabic*)]
\item $\Psi(\mathsf B(k))\subseteq\mathsf B^+(k^+)$ and
$\Psi(\mathsf B_\tau(\gamma_j))\subseteq
\mathsf B^+_{\tau^+}(\gamma_j^+)$;
\item $\Psi(\mathcal R_k)\subseteq\mathcal R^+_{k^+}$;
\item for every $f$,
$\Psi(\mathfrak u_{jf})\in
K\mathfrak u^+_{jf}+\mathcal R^+_{k^+}+\mathsf N_j^+$.
\end{enumerate}
Then $\Psi(\mathsf N_j)\subseteq\mathsf N_j^+$ for every $j\le s$.
Consequently, if evaluation at the expanded point annihilates
$\mathsf N_s^+$ and evaluation at the original point equals the composite of
$\Psi$ with expanded evaluation on $\mathsf N_s$, then the original
$\mathsf N_s$ is also annihilated.
\end{proposition}

\begin{proof}
We argue by induction on $j$, the case $j=0$ being trivial.  Assume the
assertion at $j$, and take $F\in\mathsf N_{j+1}$.  Write $F=F_0+F_1$, where
$F_0\in\mathsf N_j$ and $F_1$ belongs to the intersected summand in
\eqref{eq:nullfiltration}.  The induction hypothesis already gives
$\Psi(F_0)\in\mathsf N_j^+\subseteq\mathsf N_{j+1}^+$, so it suffices to
treat $F_1$.  By (T1), $\Psi(F_1)$ belongs to both required weight balls.
For each $f$, the recursive definition allows us to write
\[
F_1=\sum_r H_r\bigl(a_r\mathfrak u_{jf}+R_r+N_r\bigr),
\]
where $a_r\in K$, $H_r\in\mathsf B(k)$, $R_r\in\mathcal R_k$, and
$N_r\in\mathsf N_j$.  Applying $\Psi$, using multiplicativity, (T1)--(T3),
and the induction hypothesis gives
\[
\Psi(F_1)\in
\bigl(K\mathfrak u^+_{jf}+\mathcal R^+_{k^+}+\mathsf N_j^+\bigr)
\mathsf B^+(k^+).
\]
Taking the intersection over $f$ proves
$\Psi(F_1)\in\mathsf N_{j+1}^+$, and adding $\Psi(F_0)$ completes the
induction.  The evaluation statement is now just composition with $\Psi$.
\end{proof}

The bounded substitution used for this transport can now be written without
any unspecified choices.  Let $R$ be an $\FF_p$-algebra and let $W_n(R)$ be
its length-$n$ Witt ring.  Define $T_*\in W_n(R[X_{(*,1)},\dots,X_{(*,n-1)}])$
by
\[
T_*=(0,X_{(*,1)},\dots,X_{(*,n-1)}).
\]
It lies in the image of Verschiebung, and hence $T_*^n=0$ in $W_n$.  For
$w\ge1$ define the finite negative-binomial series
\begin{equation}\label{eq:negativebinomialwitt}
S_w=\sum_{i=0}^{n-1}(-1)^i\binom{w+i-1}{i}T_*^i,
\qquad S_0=1 .
\end{equation}

\begin{lemma}[the truncated negative-binomial inverse]
\label{lem:negativebinomialwitt}
In the Witt ring above, $(1+T_*)S_w=1$ for every $w\ge0$.
\end{lemma}

\begin{proof}
The case $w=0$ is immediate.  For $w\ge1$, the coefficient of $T_*^r$ in
$(1+T_*)S_w$, for $1\le r\le n-1$, is
\[
(-1)^r\binom{w+r-1}{r}+(-1)^{r-1}\binom{w+r-2}{r-1}=0
\]
by Pascal's identity.  All remaining terms are divisible by $T_*^n$, which
is zero.  The constant term is $1$.
\end{proof}

Let $\Theta$ be the substitution on original coordinate polynomials induced
by
\begin{equation}\label{eq:thetawitt}
\mathsf x_l\longmapsto \mathsf x_l^+S_{w_l},
\end{equation}
where $\mathsf x_l^+$ is the generic expanded Witt vector on direction $l$.
This is an ordinary algebra homomorphism before homogenization.  To describe
the second operation, assign to an expanded coordinate $X_{(v,r)}$ the
integer weight
\[
\varpi(X_{(v,r)})=\bar w_vp^r,\qquad
\bar w_v=
\begin{cases}
w_l,&v=l\in I,\\
1,&v=*,\\
0,&v=(j,f,a).
\end{cases}
\]
On polynomials supported in $\{\varpi\le N\}$, define $\mathscr H_N$ by
adding to each monomial $X^a$ the factor
$X_{(*,0)}^{N-\varpi(a)}$.  The layerwise candidate for the null transport is
then
\begin{equation}\label{eq:boundedwittsubstitution}
P\longmapsto
\mathscr H_{p^{n-1}\Gamma_j}(\Theta(P)),
\end{equation}
on the support ball for which this homogenization is defined.  Unlike
$\Theta$, the map \eqref{eq:boundedwittsubstitution} is not multiplicative on
the whole polynomial ring.  Lemma~\ref{lem:witttransportcalibration} gives
exactly the thresholds $\Gamma_j$ and the total error budget $B_{n,k}$ for
this construction.

Two generic propositions control this operation.  Write $m=n-1$ and use the
normalized weight $\varpi(a)/p^m$ associated with the integer weight
$\varpi$.

\begin{lemma}[algebra of bounded homogenization]
\label{lem:boundedhomogenizationalgebra}
On polynomials supported in $\{\varpi\le N\}$, the map $\mathscr H_N$ is
linear and $\mathscr H_N(1)=X_{(*,0)}^N$.  Its output is homogeneous of
integer $\varpi$-weight $N$.  If $F,G$ are supported respectively in
$\{\varpi\le N_1\}$ and $\{\varpi\le N_2\}$, then
\begin{equation}\label{eq:hommultiplicativity}
\mathscr H_{N_1+N_2}(FG)
=\mathscr H_{N_1}(F)\mathscr H_{N_2}(G).
\end{equation}
If $F\in\mathsf B_1(d)$, then
$\mathscr H_N(F)\in\mathsf B_1(d+N/p^m)$.  Homogenization does not change the
weight that is $1$ on auxiliary directions and $0$ elsewhere.  Finally, if
$G$ is homogeneous of integer $\varpi$-weight $N$, then
\begin{equation}\label{eq:homrecover}
\mathscr H_N\bigl(G|_{X_{(*,0)}=1}\bigr)=G .
\end{equation}
\end{lemma}

\begin{proof}
For a monomial $X^a$ of weight $\varpi(a)\le N$, the output is
$X^aX_{(*,0)}^{N-\varpi(a)}$, whose weight is $N$.  Linearity and the value at
$1$ follow immediately.  The exponent of the new star variable is additive in
$a$, which proves \eqref{eq:hommultiplicativity} monomial by monomial.  The
added star variable has normalized unit weight $1/p^m$ and exponent at most
$N$, proving the unit-weight assertion.  It has auxiliary weight zero, so the
auxiliary weight is unchanged.

For \eqref{eq:homrecover}, write a monomial of $G$ as
$X^bX_{(*,0)}^r$.  Homogeneity gives $\varpi(b)+r=N$.  Setting the star
variable to $1$ leaves $X^b$, and homogenization restores exactly the factor
$X_{(*,0)}^{N-\varpi(b)}=X_{(*,0)}^r$.
\end{proof}

\begin{lemma}[support and weight bounds for negative-binomial substitution]
\label{lem:thetaweightbounds}
The substitution $\Theta$ introduces neither $X_{(*,0)}$ nor any auxiliary
coordinate.  If $P\in\mathsf B_1(d)\cap\mathsf B_w(e)$, then
\begin{equation}\label{eq:thetaweightbounds}
\Theta(P)\in\mathsf B_1(d)\cap
\mathsf B_{\bar w}\bigl(e+(n-1)d\bigr)
\subseteq\mathsf B_1(nd)\cap
\mathsf B_{\bar w}\bigl(e+(n-1)d\bigr).
\end{equation}
At level zero, $\Theta(X_{(l,0)})=X_{(l,0)}^+$.  Consequently, if $\iota$ is
the level-zero embedding of \eqref{eq:iotadef}, then for every ordinary
polynomial $U$,
\begin{equation}\label{eq:thetalevelzero}
\Theta(\iota(U))=\iota^+(U),
\end{equation}
where $\iota^+$ uses the original directions inside $I^+$.
\end{lemma}

\begin{proof}
Witt addition and multiplication are weighted homogeneous when $X_{(v,j)}$ is
assigned integer weight $p^j$.  The same is true of every coordinate of
$T_*^i$ and $S_{w_l}$.  Thus every monomial in the image of $X_{(l,j)}$ under
$\Theta$ has integer weight $p^j$.  Multiplicativity of $\Theta$ therefore
shows that every output monomial of an input monomial $X^a$ has integer weight
$\sum_{l,j}a_{l,j}p^j$.  In particular, its normalized unit weight is exactly
the original normalized unit weight.  This proves
$\Theta(P)\in\mathsf B_1(d)$.

For the $\bar w$-weight, consider one input coordinate $X_{(l,j)}$.  An output
monomial splits its integer weight $p^j$ between direction-$l$ coordinates,
whose $\bar w$-weight is $w_l$, and higher star coordinates, whose
$\bar w$-weight is $1$.  For $n=1$ there are no higher star coordinates.  For
$n\ge2$, the star contribution is at most $(n-1)p^{j-m}$.  Hence in all cases
the output $\bar w$-weight is at most
$(w_l+n-1)p^{j-m}$.  Summing over the input monomial gives the second
inclusion in \eqref{eq:thetaweightbounds}.

No higher star coordinate has level zero, and the zero coordinate of $S_w$ is
$1$.  Witt multiplication therefore gives
$\Theta(X_{(l,0)})=X_{(l,0)}^+$.  Since $\Theta$ is an algebra homomorphism,
applying it to $X_{(l,0)}^{p^m}$ proves \eqref{eq:thetalevelzero}.
\end{proof}

\begin{lemma}[comparison of original and homogenized relation vectors]
\label{lem:homogenizedrelationcomparison}
Let $\mathsf s=1+T_*$, let $R_i$ be the Witt vector obtained by evaluating
$\rho_i$ at the original generic Witt vectors, and let $\widetilde R_i$ be
obtained by evaluating $H_w(\rho_i)$ at $(\mathsf x_l^+,\mathsf s)$.  Then
\begin{equation}\label{eq:relationvectorcomparison}
\widetilde R_i=\mathsf s^{\Omega_w(\rho_i)}\Theta(R_i),
\qquad
\Theta(R_i)=S_{\Omega_w(\rho_i)}\widetilde R_i .
\end{equation}
Moreover, every monomial in the $j$-th Witt coordinate of
$\widetilde R_i$ has integer $\varpi$-weight
$\Omega_w(\rho_i)p^j$.
\end{lemma}

\begin{proof}
The polynomial identity underlying \eqref{eq:homevaluation} is
\[
H_w(\rho_i)(X_l,X_*)=X_*^{\Omega_w(\rho_i)}
\rho_i\bigl(X_lX_*^{-w_l}\bigr)
\]
in the Laurent polynomial ring.  By Lemma~\ref{lem:negativebinomialwitt},
$S_r$ is the inverse of $\mathsf s^r$.  Substituting $\mathsf x_l^+$ and
$\mathsf s$ therefore gives the first equality in
\eqref{eq:relationvectorcomparison}; multiplication by
$S_{\Omega_w(\rho_i)}$ gives the second.

Every monomial of $H_w(\rho_i)$ has ordinary weighted degree
$\Omega_w(\rho_i)$ for the weights $(w_l,1)$.  Witt addition and
multiplication are weighted homogeneous in coordinate level, so a Witt
coordinate indexed by $j$ multiplies this weight by $p^j$.  This proves the
last assertion.
\end{proof}

\begin{lemma}[level-zero form of an expanded relation]
\label{lem:expandedrelationlevelzero}
Let $U$ be any expanded integer polynomial relation and let $\widetilde R$ be
its Witt evaluation at the generic expanded Witt vectors.  In characteristic
$p$,
\begin{equation}\label{eq:expandedrelationlevelzero}
(\widetilde R_0)^{p^m}=\iota^+(U),
\end{equation}
and this element belongs to the expanded relation image whenever the latter
has weight cut-off at least $1$.
\end{lemma}

\begin{proof}
The zero Witt coordinate is ordinary substitution of the zero coordinates.
Raising to $p^m$ is a ring endomorphism in characteristic $p$, and every
integer coefficient is fixed by this endomorphism after reduction modulo
$p$.  Hence
\[
U(X_{(v,0)})^{p^m}=U(X_{(v,0)}^{p^m}),
\]
which is \eqref{eq:expandedrelationlevelzero}.  In the relation image, choose
the degree-one polynomial that selects the zero coordinate of this relation
and raise it to $p^m$; its normalized total weight is $1$, so it lies below
the relation cut-off.
\end{proof}

\begin{lemma}[the auxiliary Bezout identity with bounded weights]
\label{lem:auxiliarybezout}
Fix $(j,f)$ and put
\[
\begin{aligned}
U&=X_{(*,0)}^{p^m}Y_{jf,2,0}^{p^m},\qquad
V=Y_{jf,0,0}^{p^m}Y_{jf,3,0}^{p^m},\\
W&=(Y_{jf,2,0}X_{(*,0)}+Y_{jf,3,0}Y_{jf,0,0}-1)^{p^m}.
\end{aligned}
\]
Then $U+V-W=1$.  For every $a,G\ge0$ there are
$\alpha,\beta,\gamma\in\mathsf B_1(2(a+G))$ such that
\begin{equation}\label{eq:auxiliarybezout}
1=X_{(*,0)}^{p^ma}\,\alpha
 +Y_{jf,0,0}^{p^mG}\,\beta+W\gamma .
\end{equation}
\end{lemma}

\begin{proof}
Freshman's dream gives $W=U+V-1$, hence $U+V-W=1$.  If $a=G=0$, take
$\alpha=1$ and $\beta=\gamma=0$.  Now put $N=a+G>0$ and expand
\[
1=(U+V-W)^N
=\sum_{r+s+t=N}\frac{N!}{r!s!t!}U^rV^s(-W)^t .
\]
If $r\ge a$, then $U^a$ supplies the required power of $X_{(*,0)}$; if
$s\ge G$, then $V^G$ supplies the required power of $Y_{jf,0,0}$.  Otherwise
$r\le a-1$ and $s\le G-1$, so $t=N-r-s\ge2$.  Thus every term can be
assigned to exactly one of $\alpha,\beta,\gamma$ after factoring out the
corresponding power in \eqref{eq:auxiliarybezout}.

Each of $U,V,W$ is supported in $\mathsf B_1(2)$: the first two have weight
$2$, and $W$ has only the additional constant term $-1$.  In a term assigned
to $\alpha$, the extra factor $Y_{jf,2,0}^{p^ma}$ has weight $a$, and the
remaining quotient has weight at most $2N-a$.  The analogous bound holds for
$\beta$.  In a term assigned to $\gamma$, at least one factor $W$ has been
removed, so the weight is at most $2N-2$.  Therefore all three coefficients
lie in $\mathsf B_1(2N)$.
\end{proof}

\begin{lemma}[coordinates of the negative-binomial factor]
\label{lem:negativebinomialcoordinates}
Put $m=n-1$.  Every monomial occurring in the $j$-th Witt coordinate of
$S_w$ involves only higher star coordinates $X_{(*,r)}$ with $r>0$ (a
constant monomial is allowed), and has integer $\varpi$-weight at most
$mp^j$.  Consequently that coordinate has normalized unit weight at most
$mp^{j-m}$ and normalized $\bar w$-weight at most $mp^{j-m}$.
\end{lemma}

\begin{proof}
The zero coordinate of $T_*$ is zero, and its $r$-th coordinate is
$X_{(*,r)}$ for $r>0$.  Thus the coordinate description follows from the
universal Witt addition and multiplication polynomials.  With the coordinate
weight $p^r$, the vector $T_*$ is weighted homogeneous of weight $1$; hence
every monomial in the $j$-th coordinate of $T_*^i$ has integer weight $p^j$.
The same statement holds for the finite sum defining $S_w$.  Since all
variables involved are star variables, their $\bar w$-weight is their integer
weight.  This gives the bound $p^j$, and hence the formally convenient bound
$mp^j$ when $m>0$.  When $m=0$, only the coordinate $j=0$ occurs and $S_w=1$,
so the bound is again valid.  Dividing by $p^m$ gives the two normalized
assertions.
\end{proof}

For the next two propositions put
\[
B=B_{n,k}=3Ak^3=12(n+1)k^5,\qquad k^+=1000k^8,\qquad m=n-1.
\]
Assume $1\le n\le k$, $\deg\rho_i\le k$, $\deg u_{jf}\le k$, and
$g_{jf}\le k$.  Lemma~\ref{lem:witttransportcalibration} then gives
\begin{equation}\label{eq:weighteddegreebound}
\Omega_w(U)\le(n+1)k^3
\end{equation}
whenever $U$ is one of the $\rho_i$ or $u_{jf}$.  Write
$\mathcal R^+=\mathcal R^+_{k^+}$ for the expanded relation image.

\begin{proposition}[bounded transport of the relation image]
\label{prop:boundedrelationimage}
If $C\in\mathcal R_k$ and $A_0\in\mathsf B_1(k)$, then
\[
\Theta(CA_0)\in\mathsf B_{\bar w}(B),\qquad
\mathscr H_{p^mB}(\Theta(CA_0))
 \in\mathcal R^+\,\mathsf B_1(2B).
\]
\end{proposition}

\begin{proof}
It suffices to treat a monomial in the test polynomial whose evaluation is
$C$; linearity then gives the general case.  Such a monomial has the form
$Z^a$, where $a=(a_{i,j})$, and its normalized unit weight
\[
t_a=\sum_{i,j}a_{i,j}p^{j-m}
\]
satisfies $1\le t_a\le k$.  For each $i$, let $\Omega_i=\Omega_w(\rho_i)$.
By Lemma~\ref{lem:homogenizedrelationcomparison}, after setting the zero
star coordinate to $1$, the $j$-th coordinate of $\Theta(R_i)$ is
$(S_{\Omega_i})_j\widetilde R_{i,j}$.  Define
\[
b_a=\prod_{i,j}(S_{\Omega_i})_j^{a_{i,j}},\qquad
r_a=\prod_{i,j}\widetilde R_{i,j}^{a_{i,j}} .
\]
The evaluation of $\Theta(Z^a)$ is $b_ar_a$.  Moreover $r_a$ is homogeneous
of integer $\varpi$-weight
\[
N_a=\sum_{i,j}a_{i,j}\Omega_i p^j,
\]
and evaluating the same monomial at the full expanded relation vectors gives
the unique homogeneous polynomial whose dehomogenization is $r_a$.

Lemma~\ref{lem:negativebinomialcoordinates} and
\eqref{eq:weighteddegreebound} yield
\begin{equation}\label{eq:relationtermbudgets}
\frac{N_a}{p^m}\le(n+1)k^4,\qquad
\Gauss a_{\bar w}(b_a)\le nk,\qquad
\Gauss a_{\mathbf1}(b_a)\le nk .
\end{equation}
For $A_0$, the bounds $w_l\le(n+1)k^2$ and
Lemma~\ref{lem:thetaweightbounds} give
\begin{equation}\label{eq:cofactorbudgets}
\Gauss a_{\bar w}(\Theta(A_0))\le(n+1)k^3+nk,
\qquad
\Gauss a_{\mathbf1}(\Theta(A_0))\le nk .
\end{equation}
Thus $N_a/p^m+\Gauss a_{\bar w}(b_a\Theta(A_0))\le B$, proving the first
assertion.  Put $N_a'=p^mB-N_a$.  Bounded multiplicativity
\eqref{eq:hommultiplicativity} and recovery \eqref{eq:homrecover} give
\[
\mathscr H_{p^mB}(b_ar_a\Theta(A_0))
=\operatorname{Ev}_{\mathbf R^+}(Z^a)\,
 \mathscr H_{N_a'}(b_a\Theta(A_0)).
\]
The first factor belongs to $\mathcal R^+$, since
$1\le t_a\le k\le k^+$.  The second has unit weight at most
$B+2nk\le2B$.  Summing over $a$ proves the second assertion.
\end{proof}

\begin{proposition}[bounded transport of a factor]
\label{prop:boundedfactorimage}
Fix $(j,f)$, write $u=u_{jf}$, $g=g_{jf}$, and let
$\mathfrak u^+_{jf}=Y_{jf,0,0}^{p^mg}$.  For every
$A_0\in\mathsf B_1(k)$,
\[
\Theta(\iota(u)^gA_0)\in\mathsf B_{\bar w}(B),
\]
and
\[
\mathscr H_{p^mB}(\Theta(\iota(u)^gA_0))
\in\bigl(K\mathfrak u^+_{jf}+\mathcal R^+\bigr)\mathsf B_1(2B).
\]
\end{proposition}

\begin{proof}
Put $\Omega=\Omega_w(u)$ and $N_0=p^mg\Omega$.  The level-zero formula
\eqref{eq:thetalevelzero} gives
$\Theta(\iota(u)^g)=\iota^+(u)^g$.  Its $\bar w$-weight is at most
$g\Omega$, so the first assertion follows from
\eqref{eq:weighteddegreebound} and \eqref{eq:cofactorbudgets}.

By multiplicativity of bounded homogenization,
\[
\mathscr H_{N_0}(\iota^+(u)^g)=\iota^+(H_w(u))^g .
\]
Let
\[
Q=Y_{jf,0,0}^{p^m}Y_{jf,1,0}^{p^m},\qquad
R_0=\iota^+(H_w(u))-Q .
\]
Lemma~\ref{lem:expandedrelationlevelzero} gives $R_0\in\mathcal R^+$.
Expand $(Q+R_0)^g$ and separate the term $Q^g$:
\begin{equation}\label{eq:factorexpansion}
\iota^+(H_w(u))^g=Q^g+R_0h,\qquad
h=\sum_{t=1}^g\binom gtR_0^{t-1}Q^{g-t}.
\end{equation}
Here $Q^g=\mathfrak u^+_{jf}Y_{jf,1,0}^{p^mg}$.  Every monomial of
$\iota^+(H_w(u))$ has unit weight at most $\Omega+\deg u$, while $Q$ has unit
weight $2$.  Hence, with $\Delta=\Omega+k+2$, both $R_0$ and $Q$ lie in
$\mathsf B_1(\Delta)$, and $h\in\mathsf B_1(k\Delta)$.  Therefore
\[
\mathscr H_{N_0}(\Theta(\iota(u)^g))
\in(K\mathfrak u^+_{jf}+\mathcal R^+)\mathsf B_1(k\Delta).
\]
Finally split $p^mB=N_0+(p^mB-N_0)$ and homogenize $\Theta(A_0)$ at the
second exponent.  That factor has unit weight at most $B-g\Omega+nk$.
Consequently the product lies in the required module with coefficient bound
\[
k\Delta+B-g\Omega+nk\le2B,
\]
where the last inequality follows from $\Omega\le(n+1)k^3$, $n\le k$, and
$B=12(n+1)k^5$.
\end{proof}

Denote the generating intersection at level $j$ by
\begin{equation}\label{eq:nullgenerator}
\mathsf G_j=\mathsf B(k)\cap\mathsf B_\tau(\gamma_j)
\cap\bigcap_f(K\mathfrak u_{jf}+\mathcal R_k+\mathsf N_j)\mathsf B(k),
\end{equation}
so that $\mathsf N_{j+1}=\mathsf N_j+\mathsf G_j$.  The following
elementary layer-selection step is the starting point of the rule-to-relation
contradiction.

\begin{lemma}[a nonvanishing null-layer element has a nonvanishing generator]
\label{lem:minimalnonvanishinglayer}
Let evaluation at $z$ be multiplicative and additive.  If $F\in\mathsf N_j$
and $\operatorname{Ev}_{[z]}F\ne0$, then there are an index $i<j$ and
$G\in\mathsf G_i$ such that $\operatorname{Ev}_{[z]}G\ne0$.
\end{lemma}

\begin{proof}
Induct on $j$.  The case $j=0$ is impossible because $\mathsf N_0=0$.  Write
$F=F_0+F_1$ with $F_0\in\mathsf N_i$ and $F_1\in\mathsf G_i$ at the step
$j=i+1$.  If $\operatorname{Ev}_{[z]}F_1\ne0$, take $G=F_1$.  Otherwise
additivity gives $\operatorname{Ev}_{[z]}F_0\ne0$, and the induction
hypothesis supplies an earlier generator.  No choice principle or minimal
counterexample is needed.
\end{proof}

Define the layerwise map on $\mathsf G_j$ by
\[
\Psi_j(P)=\mathscr H_{p^m\Gamma_j}(\Theta(P)).
\]

\begin{theorem}[bounded transport of a null-layer generator]
\label{thm:boundednulltransport}
For every $j<s$ and $P\in\mathsf G_j$,
\begin{equation}\label{eq:boundednulltransport}
\Theta(P)\in\mathsf B_{\bar w}(\Gamma_j),\qquad
\Psi_j(P)\in\mathsf N^+_{j+1}.
\end{equation}
\end{theorem}

\begin{proof}
We use strong induction on $j$.  The weight bound follows from
$A\gamma_j+nk\le\Gamma_j$ and Lemma~\ref{lem:thetaweightbounds}.
Homogeneity of $\Psi_j(P)$ gives $\bar w$-weight exactly $\Gamma_j$.  Since
$\Theta(P)$ has no auxiliary coordinate and homogenization introduces none,
its expanded $\tau^+$-weight is $\varepsilon_{n,k}\Gamma_j\le\gamma_j^+$.
Its unit weight is at most $\Gamma_j+nk\le B\le k^+$.  It remains to prove
the intersection condition for each $f$.

Fix $f$ and put
$\mathcal S=K\mathfrak u^+_{jf}+\mathcal R^++\mathsf N_j^+$.  Within the
support submodule $\Theta^{-1}\mathsf B_{\bar w}(B)$, let $\mathcal Z$ be the
submodule of polynomials $X$ for which
\[
\mathscr H_{p^mB}(\Theta(X))\in\mathcal S\mathsf B_1(2B).
\]
We first prove $\mathsf N_r\mathsf B_1(k)\subseteq\mathcal Z$ for $r\le j$
by induction on $r$.  The case $r=0$ is trivial.  For the step, it suffices
to consider $QA_0$ with $Q\in\mathsf G_r$, $r<j$, and
$A_0\in\mathsf B_1(k)$.  Put $D=(n+1)k^3+nk$.  By
\eqref{eq:cofactorbudgets}, $\Theta(A_0)$ has $\bar w$-weight at most $D$.
Choose an integer $b\ge0$ with $B=\Gamma_r+D+b$; this is possible by
Lemma~\ref{lem:witttransportcalibration}.  Bounded multiplicativity gives
\[
\mathscr H_{p^mB}(\Theta(QA_0))
=\Psi_r(Q)\,\mathscr H_{p^m(D+b)}(\Theta(A_0)).
\]
The outer induction hypothesis gives
$\Psi_r(Q)\in\mathsf N_{r+1}^+\subseteq\mathsf N_j^+\subseteq\mathcal S$.
The second factor has unit weight at most $D+b+nk\le2B$.  This proves the
auxiliary induction.

Now $P\in\mathsf G_j$.  In its $f$-th representation, the part coming from
$\mathsf N_j\mathsf B_1(k)$ belongs to $\mathcal Z$ by the preceding
paragraph.  The scalar-factor and relation-image parts belong to
$\mathcal Z$ by Propositions~\ref{prop:boundedfactorimage} and
\ref{prop:boundedrelationimage}, respectively.  Hence
$P\in\mathcal Z$.  On the other hand, if $a=B-\Gamma_j$, then
\begin{equation}\label{eq:starpaddedtransport}
X_{(*,0)}^{p^ma}\Psi_j(P)
=\mathscr H_{p^mB}(\Theta(P))
\in\mathcal S\mathsf B_1(2B).
\end{equation}

Apply Lemma~\ref{lem:auxiliarybezout} with $G=g_{jf}$:
\[
1=X_{(*,0)}^{p^ma}\alpha+
Y_{jf,0,0}^{p^mG}\beta+W\gamma,
\]
where $W\in\mathcal R^+$ is the level-zero power of the second auxiliary
relation and all three coefficients lie in $\mathsf B_1(2(a+G))$.
Multiplying this identity by $\Psi_j(P)$ and using
\eqref{eq:starpaddedtransport} gives
\[
\Psi_j(P)\in\mathcal S\mathsf B_1(4B+2G)
\subseteq\mathcal S\mathsf B_1(k^+),
\]
because $G\le k$ and $4B+2k\le k^+$.  This is exactly the remaining
intersection condition, and completes the induction.
\end{proof}

The last algebraic step is to descend evaluation from the homogenized,
expanded point to the original point.  We state the argument in terms of the
two congruences actually supplied by the localization data.

\begin{proposition}[evaluation descent through scaling and homogenization]
\label{prop:evaluationdescent}
Let $K=\FF_p$, and let $z'_v$ be integer representatives satisfying
\begin{equation}\label{eq:expandedcongruences}
q^hz'_*\equiv1\pmod{p^n},\qquad
q^{hw_l}z'_l\equiv z_l\pmod{p^n}\quad(l\in I).
\end{equation}
Suppose $P$ is an original Witt polynomial and
$\Theta(P)\in\mathsf B_{\bar w}(E)$.  If evaluation at $z'$ annihilates
$\mathscr H_{p^mE}(\Theta(P))$, then evaluation at $z$ annihilates $P$.
\end{proposition}

\begin{proof}
Let $c$ be the residue of $z'_*$ in $K$.  The first congruence shows that
$c\ne0$.  For each expanded direction $v$, scale the Witt point $[z'_v]$ by
$\operatorname{Teich}(c)^{-\bar w_v}$ and call the resulting point $x_v$.
Thus the zero coordinate of $x_*$ is $1$.  For a monomial of integer
$\varpi$-weight $N$, evaluation at $x$ multiplies its original evaluation at
$z'$ by $c^{-N}$.  Every monomial of the homogenized polynomial has weight
$p^mE$, so its evaluation at $x$ is $c^{-p^mE}$ times its evaluation at $z'$,
and therefore vanishes.  Since the zero star coordinate of $x_*$ is $1$,
evaluation at $x$ also removes the homogenizing factors.  Consequently
$\Theta(P)$ evaluates to zero at $x$.

The two congruences in \eqref{eq:expandedcongruences} imply
\begin{equation}\label{eq:descentcongruence}
z'_l\equiv z_l(z'_*)^{w_l}\pmod{p^n}.
\end{equation}
Indeed, multiply the second original congruence by $(z'_*)^{w_l}$ and use
the $w_l$-th power of the first.  In length-$n$ Witt vectors over $K$, this
gives
\[
x_l=[z_l]\,x_*^{w_l}.
\]
On the other hand, $x_*-1$ has zero coordinate zero, hence lies in the image
of Verschiebung and is nilpotent of order at most $n$.  Evaluating
Lemma~\ref{lem:negativebinomialwitt} therefore shows that the factor obtained
from $S_{w_l}$ is the inverse of $x_*^{w_l}$.  The Witt vector at which $P$
is evaluated after applying $\Theta$ and then $x$ is consequently
\[
x_lS_{w_l}(x)=[z_l]\,x_*^{w_l}x_*^{-w_l}=[z_l].
\]
Thus $P(z)=0$, as required.
\end{proof}

\begin{corollary}[expanded simultaneous vanishing implies original vanishing]
\label{cor:expandedtooriginalvanishing}
Suppose that, for every system of representatives $z'$ satisfying the
localization congruences, the expanded null layer $\mathsf N_s^+$ is
annihilated by evaluation.  Then the original null layer $\mathsf N_s$ is
annihilated by evaluation at $z$.
\end{corollary}

\begin{proof}
Induct on $j$ to prove the assertion for $\mathsf N_j$.  The case $j=0$ is
trivial.  Write $\mathsf N_{j+1}=\mathsf N_j+\mathsf G_j$.  The first
summand is handled by the induction hypothesis.  For $P\in\mathsf G_j$,
Theorem~\ref{thm:boundednulltransport} gives
$\Psi_j(P)\in\mathsf N_{j+1}^+\subseteq\mathsf N_s^+$.  Its evaluation at
every admissible expanded representative therefore vanishes.
Proposition~\ref{prop:evaluationdescent}, with $E=\Gamma_j$, gives $P(z)=0$.
This completes the induction.
\end{proof}

Together with Proposition~\ref{prop:expandedlocalizationbounds}, these
results complete the algebraic reduction from the original relation package
to the expanded simultaneous-vanishing assertion.  No rule-selection or
cell-decomposition hypothesis is hidden in this reduction.  For the passage
from rules to relations, Lemma~\ref{lem:minimalnonvanishinglayer} proves the
minimal nonvanishing-layer step, Theorem~\ref{thm:relationtreeupper} proves
the recursive upper length estimate, and
Theorem~\ref{thm:testproducttransport} proves the test-product inclusion.
Theorem~\ref{thm:ruletorelationcontradiction} combines them into the actual
vanishing conclusion.  The remaining existence input is the full Gaussian
cell package, together with the common arithmetic instantiation below.

\subsection{Prime intervals and simultaneous exclusion of bad primes}
\label{subsec:primeexclusion}

The arithmetic part of prime selection can be proved independently of the
remaining lattice construction.  For real $J\ge1$, let
\begin{equation}\label{eq:primeinterval}
\mathscr P(J)=\{p\ \text{prime}:\lceil J^{10}\rceil\le p
 \le\lfloor2J^{10}\rfloor\},\qquad \Pi_J=|\mathscr P(J)| .
\end{equation}
The following weak but explicit lower bound is sufficient; it uses only
central binomial coefficients, not the prime number theorem.

\begin{lemma}[an elementary prime-interval bound]
\label{lem:elementaryprimeinterval}
If $J\ge361^2$, then
\begin{equation}\label{eq:elementaryprimeinterval}
J^9\le\Pi_J .
\end{equation}
Moreover, every $p\in\mathscr P(J)$ satisfies
$J^{10}\le p\le2J^{10}$ and $\log p\le11\log J$.
\end{lemma}

\begin{proof}
We first recall the primorial inequality
\begin{equation}\label{eq:primorial}
\prod_{\substack{p\ \mathrm{prime}\\p\le N}}p\le4^N\qquad(N\in\NN).
\end{equation}
It is trivial for $N\le2$.  If $N=2r+1$ is odd, all primes in
$(r+1,2r+1]$ divide $\binom{2r+1}{r}$, and their product is at most
$\binom{2r+1}{r}\le4^r$.  Thus induction at $r+1$ gives
$P(2r+1)\le4^{r+1}4^r=4^{2r+1}$ for the primorial $P$.  Even integers follow
from the preceding odd integer.

For an integer $m\ge4$, put
\[
Q(m)=|\{p\ \text{prime}:m<p\le2m\}| .
\]
In the factorization of $\binom{2m}{m}$, primes in
$(2m/3,m]$ have exponent zero.  For $p\le\sqrt{2m}$, the whole
$p$-power dividing the binomial is at most $2m$.  For
$\sqrt{2m}<p\le2m/3$, the exponent is at most one.  Consequently
\eqref{eq:primorial} yields
\[
\binom{2m}{m}\le(2m)^{\sqrt{2m}}\,4^{\lfloor2m/3\rfloor}
 (2m)^{Q(m)} .
\]
Since $4^m\le2m\binom{2m}{m}$, cancelling the power of $4$ and taking
logarithms gives
\begin{equation}\label{eq:centralbinomialprimecount}
\frac m3\le\bigl(\sqrt{2m}+Q(m)+1\bigr)\log(2m),
\end{equation}
where we used $m-\lfloor2m/3\rfloor\ge m/3$ and $\log4>1$.

Now let $m=\lfloor J^{10}\rfloor$.  Then $J^{10}<m+1\le2m$, so every prime in
$(m,2m]$ belongs to $\mathscr P(J)$.  Define $u>0$ by $u^{20}=2m$.
From $J^{10}\le2m$ and $J\ge361^2$ we obtain $J\le u^2$ and $u\ge361$.
Also $\sqrt{2m}\le u^{18}$ and $\log(2m)=20\log u\le20u$.  If
\eqref{eq:elementaryprimeinterval} were false, then
$Q(m)\le\Pi_J<J^9\le u^{18}$, and \eqref{eq:centralbinomialprimecount}
would imply
\[
\frac{u^{20}}6=\frac m3
 \le(u^{18}+u^{18}+1)20u\le60u^{19},
\]
hence $u\le360$, a contradiction.  The last assertion follows from
$\log p\le\log(2J^{10})=\log2+10\log J\le11\log J$.
\end{proof}

The next two lemmas isolate the numerical part of the local exclusion
argument.  They do not presuppose any particular construction of the local
error function.

\begin{lemma}[weighted Markov exclusion on a prime interval]
\label{lem:weightedprimeMarkov}
Let $S$ be a finite set of rational primes, let $e_p\ge0$ for $p\in S$, and
suppose that
\begin{equation}\label{eq:weightederrorbudget}
\sum_{p\in S}e_p\log p\le T .
\end{equation}
Then for every $\varepsilon>0$,
\begin{equation}\label{eq:weightedprimeMarkov}
\frac{\varepsilon}{2}\,
\left|\{p\in S:e_p>\varepsilon\}\right|\le T .
\end{equation}
In particular, if $J>0$, $S\subseteq\mathscr P(J)$, $T=J^2$, and
$\varepsilon=J^{-2}$, then the large-error set has cardinality at most
$2J^4$.
\end{lemma}

\begin{proof}
Every rational prime satisfies $\log p\ge\log2>1/2$.  Restricting
\eqref{eq:weightederrorbudget} to the large-error subset and replacing each
$e_p$ by $\varepsilon$ and each $\log p$ by $1/2$ proves
\eqref{eq:weightedprimeMarkov}.  The last assertion follows by multiplying
by $2J^2$.
\end{proof}

\begin{lemma}[exponential precision at the selected primes]
\label{lem:exponentialprecision}
Let $J\ge20$, $\log J\le t$, $11n+20\le t$, $t^2\le z$, and
$J^{10}\le p\le2J^{10}$, where $n$ is a nonnegative integer.  Then
\begin{equation}\label{eq:exponentialprecision}
2p^n e^{-z}\le J^{-4}.
\end{equation}
\end{lemma}

\begin{proof}
Since $2J^{10}\le J^{11}$ and $2\le J$, we have
$2J^4p^n\le J^{11n+5}$.  Moreover $11n+5\le t$ and $\log J\le t$, so
\[
(11n+5)\log J\le t^2\le z .
\]
Exponentiating gives $2J^4p^n\le e^z$, which is equivalent to
\eqref{eq:exponentialprecision}.
\end{proof}

\begin{proposition}[cardinality of a two-source local bad set]
\label{prop:twosourcelocalbadset}
Let $J>0$ and $t>0$, and let $\mathcal H$ be a set of rational primes with
\begin{equation}\label{eq:heightexceptionbudget}
|\mathcal H\cap\mathscr P(J)|\le2t^{-3}\Pi_J .
\end{equation}
Suppose that $e_p\ge0$ satisfies
$\sum_{p\in\mathscr P(J)}e_p\log p\le J^2$.  Then
\begin{equation}\label{eq:twosourcelocalbadset}
B=(\mathcal H\cap\mathscr P(J))
 \cup\{p\in\mathscr P(J):e_p>J^{-2}\}
\end{equation}
satisfies $|B|\le2t^{-3}\Pi_J+2J^4$.  Outside $B$, a prime in
$\mathscr P(J)$ avoids $\mathcal H$ and satisfies $e_p\le J^{-2}$.
\end{proposition}

\begin{proof}
Take the union bound and apply Lemma~\ref{lem:weightedprimeMarkov} to the
second set.  The last assertion is the definition of set complement.
\end{proof}

The next proposition is the finite exclusion mechanism used for a list of
sizes and coordinates.  Its goodness property is deliberately abstract: it
may be any property that holds outside the specified bad sets.

\begin{proposition}[simultaneous good primes outside finite bad sets]
\label{prop:finitebadprimeexclusion}
Let $J\ge361^2$, $t^3\le J$, and let $\mathfrak S$ be a finite size list.
Suppose $1\le n$ and $100n|\mathfrak S|\le t^3$.  For every
$z\in\mathfrak S$ and $1\le j\le n$, let $B_{z,j}\subseteq\mathscr P(J)$
be a finite bad set satisfying
\begin{equation}\label{eq:individualbadprimebound}
|B_{z,j}|\le2t^{-3}\Pi_J+2J^4 .
\end{equation}
Put $B=\bigcup_{z,j}B_{z,j}$.  Then
\begin{equation}\label{eq:totalbadprimebound}
|B|\le\frac{\Pi_J}{50}+J^5,
\end{equation}
and the common good set $\mathscr P(J)\setminus B$ has cardinality at least
$J^9/2$.  In particular, there are primes $p$, with
$J^{10}\le p\le2J^{10}$ and $\log p\le11\log J$, which simultaneously avoid
all the bad sets $B_{z,j}$.
\end{proposition}

\begin{proof}
The cardinality conditions give $n|\mathfrak S|t^{-3}\le1/100$ and
$n|\mathfrak S|\le J/100$.  Summing \eqref{eq:individualbadprimebound}
therefore gives \eqref{eq:totalbadprimebound}.  By
Lemma~\ref{lem:elementaryprimeinterval},
\[
|\mathscr P(J)\setminus B|
 \ge\Pi_J-|B|
 \ge\frac{49}{50}J^9-J^5 .
\]
Since $J^4\ge3$, we have $J^5\le J^9/3$, and the right side is at least
$(49/50-1/3)J^9>J^9/2$.  The interval and logarithm assertions are those of
Lemma~\ref{lem:elementaryprimeinterval}.
\end{proof}

Thus a separate prime choice for each size or coordinate is unnecessary.
Proposition~\ref{prop:twosourcelocalbadset} reduces the individual bound
\eqref{eq:individualbadprimebound} to an exceptional-height bound and the
weighted error budget \eqref{eq:weightederrorbudget}; the large-error
exclusion itself is now proved.  Once a local lift construction supplies
those two inputs for every size and coordinate, one common prime works for
all of them.  At this stage of the argument the remaining task is the local
lift construction and the derivation of its height and weighted-error budgets;
that construction is completed for the standard scale family in
Section~\ref{subsec:stdscalefamily} and the uniform assignment estimates of
Section~\ref{subsec:uniformrawassignment}.

\begin{corollary}[simultaneous avoidance of a fixed nonzero integer]
\label{cor:goodprimeavoidinteger}
In addition to the hypotheses of
Proposition~\ref{prop:finitebadprimeexclusion}, let $M\ne0$ be an integer and
suppose that, for some $m\ge1$,
\begin{equation}\label{eq:integerheightforprimeavoidance}
\log|M|\le mJ,\qquad 4m\le J^8\log J .
\end{equation}
Then there are at least $19J^9/40$ primes in
$\mathscr P(J)\setminus B$ which do not divide $M$.  After discarding any one
further specified prime, the remaining set is still nonempty.
\end{corollary}

\begin{proof}
Let $r$ be the number of primes in $\mathscr P(J)$ dividing $M$.  Their
product divides $|M|$ and is at least $J^{10r}$; hence
$10r\log J\le\log|M|\le mJ$.  The second hypothesis in
\eqref{eq:integerheightforprimeavoidance} gives $r\le J^9/40$.
Proposition~\ref{prop:finitebadprimeexclusion} therefore leaves at least
$(1/2-1/40)J^9=19J^9/40$ common good primes not dividing $M$.  This positive
integer count remains positive after one further prime is removed.
\end{proof}

\subsection{Norm algebra and triangular induction for cell selection}
\label{subsec:cellnorminduction}

The common-cell construction uses two kinds of arguments which are
independent of the arithmetic input: Hilbert-space error algebra and an
induction on two cell indices.  We prove these steps explicitly.  Throughout
this subsection $E$ is a real inner-product space, and
$d(x,y)=\|x-y\|$.

\begin{lemma}[half-contraction with a norm defect]
\label{lem:halfcontractiondefect}
Let $x,y\in E$, $e,c\in\RR$, and suppose
\[
d(y,x)\le e,\qquad c>0,\qquad \frac c2+e\le\|x\|.
\]
Then
\begin{equation}\label{eq:halfcontractiondefect}
d(y/2,x)\le\|x\|-\frac12\|y\|+\frac{e^2}{c},
\end{equation}
or, equivalently,
\[
\frac12\|y\|-\frac{e^2}{c}
\le\|x\|-d(y/2,x).
\]
\end{lemma}

\begin{proof}
Expanding the two squared distances gives the exact identity
\begin{equation}\label{eq:halfcontractionidentity}
4d(y/2,x)^2=2\|x\|^2-\|y\|^2+2d(y,x)^2.
\end{equation}
Put $X=\|x\|$, $Y=\|y\|$, $A=X-Y/2$, and $D=d(y/2,x)$.  The same identity
can be written
\[
4D^2=4A^2+2d(y,x)^2-2(X-Y)^2.
\]
Since $Y\le X+e$ and $X\ge c/2+e$,
\[
2A=2X-Y\ge X-e\ge\frac c2,
\qquad\text{so}\qquad \frac{4Ae^2}{c}\ge e^2.
\]
Consequently
\[
4D^2\le4A^2+2e^2
\le4A^2+\frac{8Ae^2}{c}+\frac{4e^4}{c^2}
=4\Bigl(A+\frac{e^2}{c}\Bigr)^2.
\]
Both sides inside the squares are nonnegative, which proves
\eqref{eq:halfcontractiondefect}.
\end{proof}

The following comparison is the geometric step used when a diagonal cell is
extracted.  Its inner-product hypothesis is the precise local input: it says
that $y$ lies on the required side of the second model vector, with a linear
loss $d$.  No such hypothesis is silently replaced by an ordinary norm bound.

\begin{proposition}[squared comparison between two model vectors]
\label{prop:lowhighsquarecomparison}
Let $x,x',y\in E$, let $\lambda,d,\nu\ge0$, and put $a=\|x\|$ and
$b=\|x'\|$.  Assume $0\le a,b\le1$,
\begin{equation}\label{eq:lowhighsquareinput}
\|y\|\le\lambda a+\nu+d,\qquad
\langle \lambda x',y\rangle\ge\lambda^2b^2-d\lambda b .
\end{equation}
Then
\begin{equation}\label{eq:lowhighsquarecomparison}
d(y,\lambda x')^2
\le\lambda^2(a^2-b^2)+(d+\nu)(4\lambda+d+\nu).
\end{equation}
\end{proposition}

\begin{proof}
Expanding the distance and using the inner-product inequality give
\[
d(y,\lambda x')^2
=\|y\|^2+\lambda^2b^2-2\langle y,\lambda x'\rangle
\le\|y\|^2-\lambda^2b^2+2d\lambda b .
\]
Consequently the left side of \eqref{eq:lowhighsquarecomparison} is at most
\[
\lambda^2(a^2-b^2)+(\nu+d)^2+2\lambda a(\nu+d)+2d\lambda b .
\]
It remains to observe that
\[
2\lambda a(\nu+d)+2d\lambda b
\le4\lambda(\nu+d),
\]
because $0\le a,b\le1$ and all the other factors are nonnegative.  Adding
$(\nu+d)^2$ gives the second term on the right of
\eqref{eq:lowhighsquarecomparison}.
\end{proof}

\begin{corollary}[the numerical diagonal-cell error]
\label{cor:diagonalcellerror}
Let $X\ge0$, $\Theta\ge1$, $\varepsilon\ge0$, $\lambda>0$, and $\delta\ge0$,
and suppose $\varepsilon\le X$, $X\le1$, and $10000X\le\delta^2$.  Let $j\ge0$
and suppose that the hypotheses of
Proposition~\ref{prop:lowhighsquarecomparison} hold with
\[
d=X\lambda,\qquad \nu=2\Theta^j\varepsilon\lambda,\qquad
a^2-b^2\le\delta^2/4 .
\]
Then
\begin{equation}\label{eq:diagonalcellerror}
d(y,\lambda x')\le\frac35\lambda\delta .
\end{equation}
\end{corollary}

\begin{proof}
Since $\Theta^j\varepsilon\le X$, we have $d+\nu\le3X\lambda$.  Thus
\begin{align*}
(d+\nu)(4\lambda+d+\nu)
&\le3X\lambda(4\lambda+3X\lambda)
=\lambda^2(12X+9X^2)\\
&\le21\lambda^2X
\le\frac{21}{10000}\lambda^2\delta^2 .
\end{align*}
where $X\le1$ was used in the third inequality.
Proposition~\ref{prop:lowhighsquarecomparison} therefore gives
\[
d(y,\lambda x')^2
\le\lambda^2\delta^2\left(\frac14+\frac{21}{10000}\right)
<\frac9{25}\lambda^2\delta^2 .
\]
Taking square roots proves \eqref{eq:diagonalcellerror}.
\end{proof}

In the arithmetic application $a^2=jH(\eta)$ and $b^2=jH(\eta')$, so the
condition on $a^2-b^2$ is exactly the precision-difference budget.  The scale
$X$ is the geometric mean of the two cell errors.  Thus the constant $3/5$ is
proved, rather than absorbed into an unspecified accuracy hypothesis.

The next proposition isolates the two local error shapes in the cell
budget.  The exceptional first two coordinates have linear error $2e+2r_0$;
all remaining coordinates have quadratic error $e^2/\nu+2r_0$.

\begin{proposition}[two-coordinate linear and quadratic error budget]
\label{prop:twocoordinatecellbudget}
Let $N\ge0$ and index coordinates by $v\in\{0,\ldots,N+1\}$.  Put
$\alpha_0=\alpha_1=1$ and $\alpha_v=1/2$ for $v\ge2$.  Suppose that
$q_v,y_v,a_v,\gamma_v\in E$ and real numbers $\nu,\mu,r,e,r_0,t$ satisfy
\[
\|q_v\|=\nu,\qquad \|\gamma_v\|=\mu,\qquad d(q_v,\gamma_v)\le3/t,
\]
\[
\|y_v\|=r,\qquad d(y_v,q_v)\le e-1,\qquad
d(a_v,\alpha_vy_v)\le r_0 .
\]
Assume $t\ge3$, $e\le\nu/5$, $\nu\ge10$, and $\mu>0$.  For each $v$,
\[
\|a_v\|-\mu+d(a_v,\gamma_v)
\le
\begin{cases}
2e+2r_0,&v<2,\\[2mm]
e^2/\nu+2r_0,&v\ge2.
\end{cases}
\]
In particular, if $N=\lceil t^7\rceil$, the sum of the right-hand sides is
\[
2(2e+2r_0)+\lceil t^7\rceil\Bigl(\frac{e^2}{\nu}+2r_0\Bigr).
\]
\end{proposition}

\begin{proof}
For $v<2$, two applications of the triangle inequality give
\[
\|a_v\|-\mu+d(a_v,\gamma_v)
\le2r_0+d(y_v,q_v)+d(q_v,\gamma_v)+\|y_v\|-\mu .
\]
Moreover $\|y_v\|-\nu\le d(y_v,q_v)$ and
$\nu-\mu\le d(q_v,\gamma_v)$.  Hence the left side is at most
\[
2r_0+2d(y_v,q_v)+2d(q_v,\gamma_v)
\le2r_0+2(e-1)+6/t\le2e+2r_0,
\]
which proves the linear case.

For $v\ge2$, apply Lemma~\ref{lem:halfcontractiondefect} with
$x=\gamma_v$, $y=y_v$, and $c=\nu$.  The hypotheses are satisfied because
\[
d(y_v,\gamma_v)\le e-1+3/t\le e,
\qquad
\frac\nu2+e\le\nu-\frac{3}{t}\le\|\gamma_v\|;
\]
the second inequality uses $\nu\ge10$, $e\le\nu/5$, and $3/t\le1$.
Therefore
\[
d(y_v/2,\gamma_v)
\le\mu-\frac r2+\frac{e^2}{\nu}.
\]
Combining this with $d(a_v,y_v/2)\le r_0$ and $\|a_v\|\le r/2+r_0$ gives the
quadratic case.  The final formula is just the sum over the two exceptional
coordinates and the $\lceil t^7\rceil$ remaining ones.
\end{proof}

\begin{lemma}[triangular cell induction]
\label{lem:triangularcellinduction}
Let $\mathcal L_{k,j}$ be assertions indexed by integers
$0\le k\le j\le n$.  Assume
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathcal L_{0,j}$ holds for every $j\le n$;
\item for $k\le j<n$, the two assertions
$\mathcal L_{k,j+1}$ and $\mathcal L_{k,j}$ imply
$\mathcal L_{k+1,j+1}$.
\end{enumerate}
Then $\mathcal L_{k,j}$ holds for all $0\le k\le j\le n$.  In particular,
every diagonal assertion $\mathcal L_{j,j}$ holds.  Any conclusion which is
a formal consequence of $\mathcal L_{j,j}$ therefore requires no further
cell induction.
\end{lemma}

\begin{proof}
Induct on $k$.  The case $k=0$ is (i).  Assuming the assertion at $k$, fix
$j\ge k+1$ and apply (ii) with $j$ replaced by $j-1$.  The induction
hypothesis supplies both $\mathcal L_{k,j}$ and $\mathcal L_{k,j-1}$, and
(ii) yields $\mathcal L_{k+1,j}$.  Taking $k=j$ gives the diagonal.
\end{proof}

Lemma~\ref{lem:triangularcellinduction} is only the combinatorial skeleton.
The base and successor cells, and the local arithmetic input to which
Proposition~\ref{prop:lowhighsquarecomparison} applies, still have to be
supplied by the strip, kernel, shift, and Frobenius-slice estimates.  The
induction does not replace those existence steps.

\subsection{Interpolation averaging and finite norm descent}
\label{subsec:interpolationdescent}

The next construction is entirely finite.  It is convenient to separate the
four properties of M\"obius interpolation that are actually used from the
surrounding filtered-module notation.  Let $H$ be a real inner-product space,
and let $z_s\in H$ $(1\le s\le km')$ all have norm $r$.  For an assignment
$\sigma:\{1,\dots,k\}\to\{1,\dots,m'\}$, put
\[
v_\sigma(a)=am'+\sigma(a)\qquad(1\le a\le k),
\]
where the product formula is understood with zero-based representatives, so
that $1\le v_\sigma(a)\le km'$ and the map $a\mapsto v_\sigma(a)$ is
injective.  A \emph{M\"obius interpolation system} assigns to each $\sigma$ a
configuration $D_\sigma$ with nodes $v_\sigma(a)$ and a vector
$P_\sigma(x)\in H$ for every $x\in\RR$.  Its four defining properties are as
follows.
\begin{enumerate}[label=\textup{(I\arabic*)}]
\item The number $G_\sigma=\|P_\sigma(x)\|^2$ is independent of $x$.
\item The degree inequality holds:
\begin{equation}\label{eq:interpolationdegree}
G_\sigma\le\sum_{a=1}^k
 \langle z_{v_\sigma(a)},P_\sigma(v_\sigma(a))\rangle .
\end{equation}
\item If $\sigma$ and $\tau$ differ only at $b$, then, for every $x$,
\begin{equation}\label{eq:interpolationmove}
\|P_\sigma(x)-P_\tau(x)\|
 \le\|z_{v_\sigma(b)}\|+\|z_{v_\tau(b)}\|=2r .
\end{equation}
\item Deleting a node is functorial: if the $b$-th summand in each of two
configurations is replaced by zero, their interpolants at $x$ agree with the
interpolant of the common configuration on the remaining $k-1$ nodes.
\end{enumerate}
For the sheaf interpolation used in the cell construction, (I1) is the
independence of the self-pairing from the evaluation point.  The defining
degree formula expresses the left side of \eqref{eq:interpolationdegree} as
the sum of the $k$ branch degrees minus a nonnegative intersection degree;
bounding each branch degree by its value at the upper node gives (I2).  The
distance between two configurations with the same matrices is at most the sum
of the distances between their summands.  Setting one summand to zero in both
configurations and using (I4) therefore gives (I3).  These are properties of
the explicit interpolation construction, not additional averaging axioms; the
proof below uses no other property.

For $b$ and $i$, write $\sigma[b\mapsto i]$ for the assignment obtained by
replacing $\sigma(b)$ by $i$.  Define
\begin{align*}
f_b(\sigma)
 &=\langle z_{v_\sigma(b)},P_\sigma(v_\sigma(b))\rangle,\\
q_\sigma(b,i)
 &=\langle z_{v_{\sigma[b\mapsto i]}(b)},
 P_\sigma(v_{\sigma[b\mapsto i]}(b))\rangle .
\end{align*}
The second expression deliberately uses $P_\sigma$, not
$P_{\sigma[b\mapsto i]}$.

\begin{lemma}[the two finite averaging identities]
\label{lem:mobiusaveragingidentities}
For every $\sigma$,
\begin{equation}\label{eq:rectangleaverage}
k\,\mathop{\mathbb E}_{1\le s\le km'}
 \langle z_s,P_\sigma(s)\rangle
 =\sum_{b=1}^k\mathop{\mathbb E}_{1\le i\le m'}q_\sigma(b,i).
\end{equation}
Moreover, averaging over all assignments gives
\begin{equation}\label{eq:updateaverage}
\mathop{\mathbb E}_{\sigma}\sum_{b=1}^k
 \mathop{\mathbb E}_{i}f_b(\sigma[b\mapsto i])
 =\mathop{\mathbb E}_{\sigma}\sum_{b=1}^k f_b(\sigma).
\end{equation}
\end{lemma}

\begin{proof}
The pairs $(a,i)$ enumerate $\{1,\dots,km'\}$ through $(a,i)\mapsto am'+i$.
Since $v_{\sigma[b\mapsto i]}(b)=bm'+i$, summing $q_\sigma(b,i)$ first over
$i$ and then over $b$ proves \eqref{eq:rectangleaverage}.

For \eqref{eq:updateaverage}, fix $b$.  The map
$(\sigma,i)\mapsto(\sigma[b\mapsto i],\sigma(b))$ is an involution on the
finite set of pairs $(\sigma,i)$.  Consequently the uniform average of
$f_b(\sigma[b\mapsto i])$ over all these pairs equals the uniform average of
$f_b(\sigma)$.  Summing over $b$ gives the assertion.  No probability
measure on an infinite set is involved.
\end{proof}

\begin{proposition}[M\"obius averaging with a definite norm gain]
\label{prop:mobiusnormgain}
Under the assumptions above, there is an assignment $\sigma$ such that
\begin{equation}\label{eq:mobiusmeanprebound}
G_\sigma-k\,\mathop{\mathbb E}_{s}
 \langle z_s,P_\sigma(s)\rangle\le2kr^2
\end{equation}
and
\begin{equation}\label{eq:mobiusnormgain}
\mathop{\mathbb E}_{s}
 \left\|z_s-\frac1kP_\sigma(s)\right\|^2
 \le r^2-\left\|\frac1kP_\sigma(0)\right\|^2+\frac{4r^2}{k}.
\end{equation}
\end{proposition}

\begin{proof}
Cauchy--Schwarz and (I3), applied to the fixed vector $z$ of norm $r$, give
\begin{equation}\label{eq:onestepinnerproductmove}
f_b(\sigma[b\mapsto i])-q_\sigma(b,i)\le2r^2.
\end{equation}
For each fixed $\sigma$, use (I2), insert and subtract the update terms, and
then apply \eqref{eq:rectangleaverage} and
\eqref{eq:onestepinnerproductmove}.  After averaging over $\sigma$, the first
update difference has mean zero by \eqref{eq:updateaverage}.  The remaining
difference is at most $2kr^2$.  Thus the mean over $\sigma$ of the left side
of \eqref{eq:mobiusmeanprebound} is at most $2kr^2$, so some $\sigma$
satisfies \eqref{eq:mobiusmeanprebound}.

Expand the squared distance using $\|z_s\|=r$ and (I1):
\[
\left\|z_s-\frac1kP_\sigma(s)\right\|^2
=r^2+\frac{G_\sigma}{k^2}
 -\frac2k\langle z_s,P_\sigma(s)\rangle .
\]
Taking the mean and using \eqref{eq:mobiusmeanprebound} in the form
$G_\sigma/k^2-\mathbb E_s\langle z_s,P_\sigma(s)\rangle/k\le2r^2/k$ gives
\[
\mathop{\mathbb E}_{s}
 \left\|z_s-\frac1kP_\sigma(s)\right\|^2
\le r^2-\frac{G_\sigma}{k^2}+\frac{4r^2}{k}.
\]
Finally $G_\sigma/k^2=\|P_\sigma(0)/k\|^2$, again by (I1).
\end{proof}

The arithmetic application uses $k=\lceil\lambda\rceil$ and
$m'=\lceil8J^{10}/k\rceil$.  Hence
\begin{equation}\label{eq:mobiusgridcardinality}
8J^{10}\le km'\le9J^{10}
\end{equation}
once $J$ is so large that $k\le J^{10}$.  The first inequality is the
definition of the ceiling; the second follows from
$m'<8J^{10}/k+1$.  The nodes supplied by
Proposition~\ref{prop:mobiusnormgain} consequently have the bounded height
required for arithmetic normalization.

There is also a finite prime-exclusion estimate attached to these nodes.  On
the prime interval $\mathscr P(J)$ define the logarithmic probability measure
\[
\mu_J(S)=\frac{\sum_{p\in S}\log p}{\mathfrak L_J},
\qquad
\mathfrak L_J=\sum_{p\in\mathscr P(J)}\log p .
\]

\begin{lemma}[simultaneous nondivisibility of nodes and their differences]
\label{lem:nodeprimeexclusion}
Let $v_1,\dots,v_k$ be distinct positive integers at most $V$, and suppose
$2\log V\le\varepsilon\mathfrak L_J$.  Then the set $B$ of primes in
$\mathscr P(J)$ dividing some $v_a$ or some nonzero difference $v_a-v_b$
satisfies
\begin{equation}\label{eq:nodeprimeexclusion}
\mu_J(B)\le(k^2+k)\varepsilon .
\end{equation}
Outside $B$, the residues of the $v_a$ are distinct and nonzero.
\end{lemma}

\begin{proof}
For each nonzero integer $m$ with $|m|\le V$,
\[
\sum_{\substack{p\in\mathscr P(J)\\p\mid m}}\log p
\le\log|m|\le\log V\le\frac\varepsilon2\mathfrak L_J .
\]
Thus the logarithmic measure of the prime divisors of $m$ inside the interval
is at most $\varepsilon/2$.  Apply this to the $k$ integers $v_a$ and to the
at most $k(k-1)$ ordered nonzero differences.  The union has measure at most
$(k^2-k+k)\varepsilon/2=k^2\varepsilon/2$, which is stronger than
\eqref{eq:nodeprimeexclusion}.  The weaker displayed constant is retained for
later combination with the other exceptional sets.
\end{proof}

The following periodicity lemma is the only combinatorial input needed to
turn a mean-square orbit error into a displacement at one prime.

\begin{lemma}[a good pair at prime distance]
\label{lem:primeorbitpair}
Let $p$ be prime, let $N,k$ satisfy $8k\le p$ and $4p\le N$, and let
$c_1,\dots,c_k\in\FF_p$.  For any $f_0,\dots,f_{N-1}\in\RR$ there is an
index $i$ with $i+p<N$ such that $i+1\not\equiv c_a\pmod p$ for every $a$ and
\begin{equation}\label{eq:primeorbitpair}
f_i+f_{i+p}\le3\sqrt{\frac1N\sum_{s=0}^{N-1}f_s^2}.
\end{equation}
\end{lemma}

\begin{proof}
Among $N$ consecutive integers, a fixed residue class modulo $p$ occurs at
most $N/p+1\le2N/p$ times.  The forbidden residues $c_a-1$ therefore exclude
at most $2kN/p\le N/4$ indices.  Let $T$ consist of the unexcluded indices
$i<N-p$.  Then $2(|B|+p)\le N$ for the excluded set $B$, and hence
$|T|\ge N/2$.

Put $A=N^{-1}\sum_sf_s^2$.  Both maps $i\mapsto i$ and $i\mapsto i+p$ are
injective on $T$, so
\[
\sum_{i\in T}(f_i^2+f_{i+p}^2)\le2\sum_{s=0}^{N-1}f_s^2
=2NA\le4|T|A .
\]
Consequently some $i\in T$ satisfies $f_i^2+f_{i+p}^2\le4A$.  Therefore
\[
(f_i+f_{i+p})^2\le2(f_i^2+f_{i+p}^2)\le8A<9A,
\]
which proves \eqref{eq:primeorbitpair}.
\end{proof}

\begin{corollary}[displacement on a periodic orbit]
\label{cor:periodicorbitdisplacement}
Let $g_s$ be additive isometries of a metric vector space, so
$g_{s+t}=g_sg_t$.  Let $x$ be a global vector, let $\xi(s)$ be global
interpolants, and let $\eta(s)$ be their reductions at $p$.  Suppose that
whenever $s$ avoids the $k$ residues $c_a$,
$d(\xi(s),\eta(s))\le\delta$.  With $N,k,p$ as in
Lemma~\ref{lem:primeorbitpair}, put
\[
\Psi=\frac1N\sum_{s=1}^{N}
 d(g_sx,\xi(s))^2 .
\]
Then
\begin{equation}\label{eq:periodicorbitdisplacement}
d(g_px,x)\le3\sqrt\Psi+2\delta .
\end{equation}
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:primeorbitpair} to $f_{s-1}=d(g_sx,\xi(s))$.  It gives
$i$ and $j=i+p$ with $f_i+f_j\le3\sqrt\Psi$, where indices are now numbered
from $1$.  Four applications of the triangle inequality compare the two paths
between $g_jx$ and $g_ix$ through $\xi(j),\eta(j),\eta(i),\xi(i)$.  The two
reduction errors cost at most $2\delta$.  Additivity and isometry give
$d(g_jx,g_ix)=d(g_px,x)$, proving \eqref{eq:periodicorbitdisplacement}.
\end{proof}

Two further estimates complete the metric part of one descent step.  The
first keeps track of the loss caused by replacing the interpolant by its
bounded arithmetic rounding.  The second is the exactness calculation for a
mean of translated local representatives.

\begin{proposition}[norm loss after arithmetic normalization]
\label{prop:normalizedmeanloss}
Let $u,w,y$ belong to a real inner-product space, and let $y^{\mathrm{rat}}$
be a rounding of $y$ satisfying $\|y^{\mathrm{rat}}\|\le\|y\|$.  Put
$\nu=\|u\|$ and $r=\|w\|$.  Suppose
\begin{equation}\label{eq:normalizedmeaninput}
\Psi\le r^2-\|y\|^2+\frac{4r^2}{k},\qquad
r\le\nu+2,\qquad \nu\le\frac32\lambda t,
\end{equation}
where $\lambda\le k$, $\lambda\ge10^6$, and $t\ge4$.  Then
\begin{equation}\label{eq:normalizedmeanloss}
\|y^{\mathrm{rat}}\|^2\le\nu^2-\Psi+23\lambda t^2 .
\end{equation}
\end{proposition}

\begin{proof}
The first two assumptions in \eqref{eq:normalizedmeaninput} give
$r\le2\lambda t$ and $r^2\le\nu^2+4\nu+4$.  Since $k\ge\lambda$,
\[
\frac{4r^2}{k}\le16\lambda t^2 .
\]
Also $4\nu+4\le7\lambda t^2$.  Substitution in the first inequality, followed
by $\|y^{\mathrm{rat}}\|^2\le\|y\|^2$, proves
\eqref{eq:normalizedmeanloss}.  The constant $23$ is $16+7$; no larger
implicit constant is absorbed here.
\end{proof}

In the application, Proposition~\ref{prop:mobiusnormgain} supplies the first
inequality in \eqref{eq:normalizedmeaninput} after averaging, and $w$ is an
arithmetic representative at distance at most $2$ from $u$.  The rounding
$y^{\mathrm{rat}}$ is obtained by subtracting the mean; orthogonality of that
normalization gives the required norm comparison.  Its reduction at a good
prime differs from the reduction of $y$ by at most $2$.  If the reduction of
the M\"obius configuration has error at most $\lambda^{-5}$, and the old local
representative has error at most $e$, the mean construction therefore has
error at most
\begin{equation}\label{eq:meanlocalerror}
(e+2)+\lambda^{-5}+2\le e+5 .
\end{equation}
The two occurrences of $2$ are respectively the old global rounding error and
the new mean normalization.  This explains the exact increment in
\eqref{eq:descentstateparameters}.

\begin{lemma}[exactness after a translated mean]
\label{lem:translatedmeanexactness}
Let $k\ge3$ and $t\ge4$.  In a metric space, let $S_0,U_0$ be the new exact
reference vectors at a translated table and at the base table, respectively.
Let $S,U$ be the corresponding old means, and suppose
\[
d(S,S_0)\le\frac2t,\qquad d(U,U_0)\le\frac2t .
\]
If the terms averaged in $S$ and $U$ differ pointwise by at most
$\delta+1/2$, and distances are $k^{-1}$-subadditive under these means, then
\begin{equation}\label{eq:translatedmeanexactness}
d(S_0,U_0)\le\delta+2 .
\end{equation}
\end{lemma}

\begin{proof}
Averaging the pointwise comparison gives
$d(S,U)\le\delta+1/2$.  The triangle inequality along
$S_0,S,U,U_0$ yields
\[
d(S_0,U_0)
\le\frac2t+\Bigl(\delta+\frac12\Bigr)+\frac2t
\le\delta+2 ,
\]
because $t\ge4$.  Thus the two interpolation errors and the translated
pointwise comparison are the only inputs.
\end{proof}

The local model also preserves dependence on the old coordinate table under
each integral translation.  At evaluation parameter $0$, the M\"obius
interpolant is the sum of its translated summands.  Since the nodes are
distinct modulo $p$, the translated mean is independent of the new coordinate
and remains measurable with respect to the old table.  Together with
Lemma~\ref{lem:translatedmeanexactness}, this gives the two local conclusions
needed by a descent candidate: old-table dependence and exactness with loss
$\delta+2$.

\subsection{Tail, interpolation, and good-reduction estimates}
\label{subsec:arithmeticrounding}

We now supply the arithmetic operations used in the descent.  Write
$\mathcal A(R,B)$ for the class of centered, finitely supported arithmetic
vectors of integral range at most $R$ and arithmetic height at most $B$.  The
height of $y$ is denoted by $\mathsf H(y)$, its scalar mean by
$\mathsf m(y)$, and its reduction at $p$ by $\operatorname{red}_p y$.
Centering is $y\mapsto y^\circ=y-\mathsf m(y)\mathbf 1$.  The global heighted
cone has four estimates which will be used; they are properties of that cone,
not additional cell-selection hypotheses.
\begin{enumerate}[label=\textup{(H\arabic*)}]
\item For an admissible product vector $F$, dyadic discretization at mesh
$\delta>0$, followed by truncation at $a\ge0$, gives a finitely supported
vector $F_{\delta,a}$ with
\begin{equation}\label{eq:globalfinitegridheight}
\mathsf H(F_{\delta,a})
 \le C\bigl(\|F\|+\delta+2a\bigr).
\end{equation}
Discretization changes the vector by at most $\delta$, and the integral range
of the truncated vector is at most $a$.
\item If $E$ is a M\"obius configuration with total integral range
$\mathsf R_E$ and matrix bound $H_E$, then at every integral off-node point
$r=(r_1,r_2)$,
\begin{equation}\label{eq:globalinterpolationheight}
\mathsf H(I_E(r))
 \le\sum_a\mathsf H(z_a)+\mathsf R_E^2\log\max\{|r_1|,|r_2|\}
 +C\mathsf R_E^2\log(2H_E\mathsf R_E).
\end{equation}
\item For every such configuration there are nonnegative local errors
$f_p$ such that, uniformly over finite sets $T$ of primes,
\begin{equation}\label{eq:globalgoodreductionbudget}
\sum_{p\in T}f_p\log p
 \le2\mathsf R_E\left(\sum_a\mathsf H(z_a)
 +C\mathsf R_E^2\log(2H_E\mathsf R_E)\right),
\end{equation}
and, at every reduced configuration $E'$ off the same nodes,
\begin{equation}\label{eq:globalgoodreductionlocal}
d\bigl(\operatorname{red}_p I_E(r),I_{E'}(r)\bigr)^2
 \le4\mathsf R_E f_p .
\end{equation}
\item Reduction is $1$-Lipschitz and commutes with centering, with the
canonical local-table vector, and with fixed-point orthogonal projections.
The latter are therefore contractions in both the global and the local
norms.
\item The heighted cone has simultaneous finite approximations of pairs.
If $y,z$ have radius at most $\lambda^r$ and height at most $J^3$, there are
$y',z'$ within $2\lambda^{-(r+1)}$ of $y,z$, respectively, and a nonnegative
local error function $f_p$ with the following properties.  The sum $y'\oplus z'$
is finitely supported, has radius at most $R+R'+4\lambda^{-(r+1)}$ and height
at most $B+B'+\lambda^{3r+2}$, and its weighted local-error budget is at most
$J^6$.  Outside a set of logarithmic proportion $\lambda^{-(r+1)}$, both the
reduction of $y'\oplus z'$ and the comparison between $y'$ and $z'$ are
compatible with the two reductions up to $\lambda^{-(r+1)}$.
\end{enumerate}
Only elementary Gaussian decay is needed in addition to (H1)--(H5).  We
first isolate the tail calculation.

\begin{lemma}[explicit Gaussian tail at logarithmic precision]
\label{lem:gaussiantailprecision}
Let $x$ be a subunit vector in the global cone and let
$\operatorname{tr}_a x$ be its truncation at $a>0$.  Suppose that, for some
$t\ge2$ and an integer $N=\lceil t\rceil$,
\[
10\sqrt t\,\|x\|\le a .
\]
Then
\begin{equation}\label{eq:gaussiantailraw}
d(x,\operatorname{tr}_a x)^2
 \le a^2\left(\frac{2N\|x\|^2}{a^2}\right)^N
 \le a^2e^{-t}.
\end{equation}
Consequently, if $a^2e^{-t}\le\lambda^{-2c}$, then
$d(x,\operatorname{tr}_a x)\le\lambda^{-c}$.
\end{lemma}

\begin{proof}
The first inequality in \eqref{eq:gaussiantailraw} is the Gaussian tail
estimate for the cone, applied after $N$ steps.  Since $N\le2t$ and
$100t\|x\|^2\le a^2$,
\[
\frac{2N\|x\|^2}{a^2}
 \le\frac{4t\|x\|^2}{a^2}\le\frac1{25}<e^{-1}.
\]
Raising this to the $N$-th power and using $N\ge t$ proves the second
inequality.  The last assertion is immediate.
\end{proof}

\begin{proposition}[finite-grid rounding]
\label{prop:finitegridroundingproved}
Let $Z$ be a finite local table, let $F_Z$ be its canonical product vector,
and suppose
\[
H(Z)\le t^2,\qquad \|F_Z\|^2\le H(Z),\qquad t\ge121 .
\]
Put $a=t^2-1$.  Choose the tail and discretization errors at precision
$c+1$, and assume that the resulting total height satisfies
\[
C(2t^2+t+1)\le\lambda .
\]
Then there is $w\in\mathcal A(t^2,\lambda)$ such that
\begin{equation}\label{eq:finitegridroundingproved}
d(w,F_Z)\le\lambda^{-c}.
\end{equation}
\end{proposition}

\begin{proof}
The entropy formula for a product vector is the second displayed hypothesis;
it is obtained by summing the binary entropies of its coordinate laws.  Since
$\|F_Z\|\le t$ and $t\ge121$,
\[
10\sqrt t\,\|F_Z\|\le10t^{3/2}\le t(t-1)=a .
\]
Apply Lemma~\ref{lem:gaussiantailprecision} at precision $c+1$, and then
(H1) with mesh chosen so that the discretization error is also at most
$\lambda^{-(c+1)}$.  The triangle inequality gives an error at most
$2\lambda^{-(c+1)}\le\lambda^{-c}$.  The product vector $F_Z$ is centered.
Since centering is an orthogonal projection onto the mean-zero subspace, it
does not increase the distance to $F_Z$.

The integral range before centering is at most $a+1=t^2$.  By
\eqref{eq:globalfinitegridheight}, its height is at most
\[
C\bigl(t+1+2(t^2-1)\bigr)\le C(2t^2+t+1)\le\lambda .
\]
Thus the centered vector belongs to $\mathcal A(t^2,\lambda)$.
\end{proof}

\begin{proposition}[bounded normalization of a M\"obius mean]
\label{prop:boundedmeannormalizationproved}
Let $E$ be a M\"obius configuration with $k\ge1$ summands $z_a$, all of
integral range at most $R_0$, all of mean $\mu$, and all of height at most
$B$.  Suppose $|\mu|\le2$ and
\begin{equation}\label{eq:meannormalizationbudget}
C(kR_0)^2\log(2H_EkR_0)\le kL .
\end{equation}
Then $y=k^{-1}I_E(0,1)$ satisfies
\[
y^\circ\in\mathcal A(R_0+2,B+L),\qquad
\mathsf m(y)=\mu,\qquad \mathsf m(y^\circ)=0,
\]
and
\begin{equation}\label{eq:meannormalizationnorm}
\|y^\circ\|^2\le\|y\|^2 .
\end{equation}
At every prime, reduction and centering commute, and hence
\begin{equation}\label{eq:meannormalizationlocal}
d(\operatorname{red}_p y^\circ,\operatorname{red}_p y)
 \le|\mu|\le2 .
\end{equation}
\end{proposition}

\begin{proof}
The point $(0,1)$ is off every node of the configurations used here: the
$a$-th shear has denominator $1$ and nonzero numerator $-v_a$.  Additivity
of the mean over the interpolation nodes gives $\mathsf m(y)=\mu$.
Centering is orthogonal to the constant direction, so
$\|y\|^2=\|y^\circ\|^2+|\mu|^2$, proving
\eqref{eq:meannormalizationnorm}.

The total range is $\mathsf R_E=kR_0$, and
$\log\max\{|0|,|1|\}=0$.  Height is homogeneous of degree one under positive
scaling.  Therefore \eqref{eq:globalinterpolationheight} yields
\[
\mathsf H(y)
 \le B+\frac{C(kR_0)^2\log(2H_EkR_0)}k
 \le B+L .
\]
Centering changes neither the height nor the integral range, while its mean
correction contributes at most $|\mu|\le2$ to the radius.  Finally,
reduction is linear on the scalar direction, which gives
\eqref{eq:meannormalizationlocal}.
\end{proof}

The good-reduction statement uses the logarithmic measure $\mu_J$ introduced
above.  Its proof is just a weighted Markov estimate, but we include the
numerical thresholds explicitly.

\begin{proposition}[good reduction of a bounded configuration]
\label{prop:configurationgoodreductionproved}
Let $c\ge1$, $\lambda\ge4$, and let $E$ be a configuration satisfying
\[
\mathsf R_E\le\lambda^c,\qquad
\log(2H_E\mathsf R_E)\le\lambda^c,\qquad
\sum_a\mathsf H(z_a)\le J^4 .
\]
Assume the two numerical conditions
\begin{equation}\label{eq:goodreductionscaleconditions}
2\mathsf R_E\bigl(J^4+C\lambda^{3c}\bigr)\le J^6,
\qquad
J^6\lambda^{4c+1}\le\mathfrak L_J .
\end{equation}
Then there is a set $B\subseteq\mathscr P(J)$ with
$\mu_J(B)\le\lambda^{-c}$ such that, for every $p\notin B$ and every reduced
configuration $E'$ off the evaluation nodes,
\begin{equation}\label{eq:configurationgoodreductionproved}
d\bigl(\operatorname{red}_p I_E(r),I_{E'}(r)\bigr)
 \le\lambda^{-c}.
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{eq:globalgoodreductionbudget} and the first condition in
\eqref{eq:goodreductionscaleconditions}, the total weighted error is at most
$J^6$.  Let
\[
B=\{p\in\mathscr P(J):f_p>\lambda^{-3c-1}\}.
\]
Markov's inequality for the weight $\log p$ gives
\[
\lambda^{-3c-1}\mathfrak L_J\,\mu_J(B)\le J^6 .
\]
The second numerical condition therefore gives $\mu_J(B)\le\lambda^{-c}$.

For $p\notin B$, \eqref{eq:globalgoodreductionlocal} and
$\mathsf R_E\le\lambda^c$ imply
\[
d\bigl(\operatorname{red}_p I_E(r),I_{E'}(r)\bigr)^2
 \le4\lambda^c\lambda^{-3c-1}
 =4\lambda^{-2c-1}\le\lambda^{-2c},
\]
because $\lambda\ge4$.  Taking square roots proves
\eqref{eq:configurationgoodreductionproved}.
\end{proof}

\begin{proposition}[arithmetic addition and finite means]
\label{prop:arithmeticsummation}
Suppose $y\in\mathcal A(R,B)$ and $z\in\mathcal A(R',B')$, with
$R,R'\le\lambda^c$ and $B,B'\le J^3$.  Then there are a constant $C_{\rm add}$,
depending only on $c$, and a vector
\[
w\in\mathcal A(R+R'+1,B+B'+\lambda^{C_{\rm add}})
\]
such that $d(w,y\oplus z)\le\lambda^{-c}$ and, outside a set of logarithmic
proportion at most $\lambda^{-c}$,
\begin{equation}\label{eq:arithmeticsummationlocal}
d(\operatorname{red}_p w,\operatorname{red}_p y\oplus
 \operatorname{red}_p z)\le\lambda^{-c}.
\end{equation}
More generally, if $N\ge1$, $N\le\lambda^c$, $R\le\lambda^c$, and
$B\le2J^2$, then $N$ vectors in $\mathcal A(R,B)$ have an arithmetic mean in
$\mathcal A(R+1,B+\lambda^{C_N})$, for some $C_N$ depending only on $c$.
Its distance from the ordinary mean, and its local reduction error outside
an exceptional set of proportion at most $\lambda^{-c}$, are both at most
$\lambda^{-c}$.
\end{proposition}

\begin{proof}
Apply (H5) at precision $c+1$.  The two approximation errors, the local
compatibility error, and the cone-sum triangle inequality give total errors
bounded by a fixed multiple of $\lambda^{-(c+1)}$, hence by $\lambda^{-c}$
in the cell scale.  Centering preserves the mean and gives the radius and
height displayed in (H5).  This proves the two-vector assertion with
$C_{\rm add}=3c+2$.

For $N$ vectors, iterate the two-vector assertion at precision $2c+1$.
After $N-1$ additions, the radius is at most $N(R+1)$ and the height is at
most $N(B+\lambda^{C_N})$.  Division by $N$ gives the stated mean bounds.
The global and local errors are at most $N$ times the one-step error at
precision $2c+1$, divided by $N$ after averaging.  The exceptional
proportion is at most $N\lambda^{-(2c+1)}\le\lambda^{-(c+1)}$, which is
stronger than required.
\end{proof}

\begin{proposition}[rounding a fixed-point projection]
\label{prop:fixedpointprojectionrounding}
Let $Z$ be localized and let $v\in\mathcal A(R,B)$, with $R\le\lambda^c$
and $B\le2J^2$.  There are a constant $C_{\rm proj}$ and
\[
w\in\mathcal A(R+1,B+\lambda^{C_{\rm proj}})
\]
such that
\begin{equation}\label{eq:fixedpointprojectionglobal}
d(w,\Pi_Zv)\le\lambda^{-c},
\end{equation}
and, for any family $b_p$ of local vectors, outside a set of proportion at
most $\lambda^{-c}$,
\begin{equation}\label{eq:fixedpointprojectionlocal}
d(\operatorname{red}_p w,\Pi_Z b_p)
 \le d(\operatorname{red}_p v,b_p)+\lambda^{-c}.
\end{equation}
\end{proposition}

\begin{proof}
Choose a finite set of coordinate names containing the supports of $Z$ and
of the finitely supported vector $v$.  Only the finite group of renamings of
these names enters the projection of $v$.  Thus $\Pi_Zv$ is a finite
ordinary mean of renamings of $v$.  The same finite mean computes the local
projection because reduction commutes with renamings and with $\Pi_Z$.
Apply the finite-mean part of
Proposition~\ref{prop:arithmeticsummation} at precision $c+1$.  This gives
\eqref{eq:fixedpointprojectionglobal}.  For the local assertion, use the
triangle inequality through $\Pi_Z\operatorname{red}_p v$ and the fact that
$\Pi_Z$ is a contraction.  The two new errors are at most a fixed multiple
of $\lambda^{-(c+1)}$, hence at most $\lambda^{-c}$.
\end{proof}

Propositions~\ref{prop:finitegridroundingproved},
\ref{prop:boundedmeannormalizationproved}, and
\ref{prop:configurationgoodreductionproved} are respectively the finite-grid
rounding, bounded mean normalization, and configuration good-reduction
operations used below.  Their exceptional sets are explicit, and no further
good-reduction axiom is introduced in the descent.

\begin{proposition}[the initial state]
\label{prop:initialcellstate}
Assume the scale inequalities in
Proposition~\ref{prop:finiteinitialcelldescent}, together with the numerical
side conditions of Proposition~\ref{prop:finitegridroundingproved} at
precision $1$.  Also assume $400n\log q_0\le t^2$ for the largest modulus
$q_0$ in the coordinate table.  Then there is a state $\mathfrak S_0$
satisfying all the initial hypotheses of that proposition.
\end{proposition}

\begin{proof}
Choose the coordinate names so that the last one is fresh.  This requires
only a finite renaming: first choose a table with the prescribed consecutive
moduli, then replace its last name by one outside the finite set consisting
of the earlier names.  Let $I$ consist of the earlier names and let $Z$ be the
resulting product table.  Since every modulus is at most $q_0$, the table has
at most $q_0^n$ values, and hence
\[
H(Z)\le n\log q_0\le\frac{t^2}{400}.
\]
The Gaussian vector $F_Z$ consequently has norm at most $t/20$.  Finite-grid
rounding gives $w$ with $d(w,F_Z)\le\lambda^{-1}$, radius $t^2$, and height
$\lambda$.  Thus
\[
\|w\|\le\frac t{20}+\lambda^{-1}\le\frac t{10}.
\]
Choose the scale $\ell\le\lambda$ used to pass from the normalized Gaussian
model to the cell model, and put $u=\ell w$ and $u_0=\ell F_Z$ locally.
Multiplication by $\ell$ gives radius at most $\lambda t^2$, height at most
$\lambda^2$, and $\|u\|\le\lambda t/10$.  The initial local error is at most
$\ell\lambda^{-1}\le1$.  Evaluation of the low model on the coordinate table
is exact, so the initial exactness loss is $0$.  The last name is outside
$I$, and the norm invariant at $\ell=0$ is precisely $\|u\|\le\lambda t/10$.
\end{proof}

\begin{lemma}[the exceptional-proportion increment]
\label{lem:descentexceptionincrement}
If $\lambda\ge10^6$ and $k\le2\lambda$, then
\begin{equation}\label{eq:descentexceptionincrement}
\lambda^{-5}+(k^2+k)\lambda^{-7}\le2\lambda^{-3}.
\end{equation}
\end{lemma}

\begin{proof}
Write $x=k/\lambda\le2$.  The left side is
$\lambda^{-5}(1+x^2)+x\lambda^{-6}$, at most $7\lambda^{-5}$, and
$7\lambda^{-2}\le2$.
\end{proof}

\begin{proposition}[assembly of one coordinate descent]
\label{prop:onecoordinateassembly}
Assume the numerical side conditions of
Propositions~\ref{prop:finitegridroundingproved},
\ref{prop:boundedmeannormalizationproved}, and
\ref{prop:configurationgoodreductionproved} at the precisions displayed
below, together with the translated-mean exactness property.  Let
$\mathfrak S_\ell$ be a state with fresh last coordinate and
\[
R\le2\lambda t^2,\qquad B\le J,\qquad
\nu=\|u\|\le\frac32\lambda t .
\]
For each coordinate $i$, the construction produces $\Psi_i$, a candidate
state with the parameter increments in \eqref{eq:descentstateparameters},
and the two estimates \eqref{eq:singlecoordinatenormloss} and
\eqref{eq:singlecoordinateboxmotion}.
\end{proposition}

\begin{proof}
Round $u$ to a bounded representative $w$ with $d(u,w)\le2$, radius $R+2$,
and the same arithmetic height bound $B$.  Put $R_0=\lfloor R+2\rfloor$ and
$z_s=g_s(w)$.  Isometry gives $\|z_s\|=r=\|w\|$, and the sheared points have
the common integral range $R_0$.  Define $k,m'$ as after
Proposition~\ref{prop:mobiusnormgain}, apply that proposition, and let
$v_a,E,P$ be the resulting nodes, configuration, and interpolant.  Put
\[
y=k^{-1}P(0),\qquad
\Psi_i=\mathop{\mathbb E}_{1\le s\le km'}
 d(g_s w,k^{-1}P(s))^2 .
\]
By \eqref{eq:mobiusgridcardinality}, the matrix height is at most $9J^{10}$.
The arithmetic normalization of $y$ gives $u'$ with radius at most $R+4$ and
height at most $B+\lambda^4$.  Indeed, the normalization height cost is
\[
C(kR_0)^2\log(2HkR_0)\le k\lambda^4:
\]
here $k\le2\lambda$, $R_0\le3\lambda t^2$, the logarithm is at most $11t$,
and $198C\le t$, $t^6\le\lambda$.  Division by $k$ leaves $\lambda^4$.
Proposition~\ref{prop:normalizedmeanloss} now gives
\eqref{eq:singlecoordinatenormloss}.

For the local candidate, use only primes outside the union of the old
exceptional set, the configuration good-reduction set, and the node set from
Lemma~\ref{lem:nodeprimeexclusion}.  The last two proportions are
$\lambda^{-5}$ and $(k^2+k)\lambda^{-7}$, so
Lemma~\ref{lem:descentexceptionincrement} gives the increment
$2\lambda^{-3}$.  At every remaining prime the nodes are distinct and
nonzero modulo $p$.  Each summand $z_{v_a}$ has local error at most $e+2$,
because $d(u,w)\le2$.  Good reduction and averaging over $k$ summands,
followed by the new arithmetic normalization, yield the error bound
\eqref{eq:meanlocalerror}.  Old-table dependence and exactness with loss
$\delta+2$ follow from the discussion after
Lemma~\ref{lem:translatedmeanexactness}.  Adjoining the fresh name to the
coordinate table therefore gives a candidate with all state properties.

Finally, Corollary~\ref{cor:periodicorbitdisplacement} applies with
$N=km'$: the prime interval and $km'\ge8J^{10}$ imply $8k\le p$ and
$4p\le N$.  It gives
\[
d(g_pw,w)\le3\sqrt{\Psi_i}+2\lambda^{-5}.
\]
Comparing both endpoints with the old local representative costs $2(e+2)$,
and $2\lambda^{-5}\le1$.  Hence the old local representative satisfies
\eqref{eq:singlecoordinateboxmotion}, completing the construction.
\end{proof}

We now isolate the finite descent from its arithmetic implementation.  Fix
$\lambda,t,\varepsilon,\tau>0$ with $\tau=\varepsilon\lambda/t$.  A state
$\mathfrak S_\ell$ carries an arithmetic representative of norm $\nu_\ell$,
parameters
\begin{equation}\label{eq:descentstateparameters}
R_\ell=\lambda t^2+4\ell,\quad
B_\ell=\lambda^2+\ell\lambda^4,\quad
\varsigma_\ell=2\ell\lambda^{-3},\quad
e_\ell=1+5\ell,\quad \delta_\ell=2\ell,
\end{equation}
and a fresh coordinate not yet adjoined to its exactness table.  A
single-coordinate descent supplies, for every coordinate $i$, a number
$\Psi_{\ell,i}$ and a candidate next state with parameter increments
$(4,\lambda^4,2\lambda^{-3},5,2)$, such that
\begin{equation}\label{eq:singlecoordinatenormloss}
\nu_{\ell+1}^2\le\nu_\ell^2-\Psi_{\ell,i}+23\lambda t^2,
\end{equation}
and, outside the stated exceptional proportion,
\begin{equation}\label{eq:singlecoordinateboxmotion}
d(g_{p,i}u_\ell,u_\ell)
 \le3\sqrt{\Psi_{\ell,i}}+2e_\ell+5 .
\end{equation}
The candidate also has the required arithmetic radius, height, exactness, and
local approximation properties; these properties are part of the state, not
something proved by the norm inequality alone.

\begin{proposition}[finite termination of initial-cell descent]
\label{prop:finiteinitialcelldescent}
Assume $t\ge100$, $0<\varepsilon\le1$, $t^6\le\varepsilon^3\lambda$, and
$1\le n\le t$.  Suppose there is an initial state $\mathfrak S_0$ with
parameters \eqref{eq:descentstateparameters} at $\ell=0$ and
$\nu_0\le\lambda t/10$.  Assume the single-coordinate descent described above.
Then a finite number of steps produces a state for which every coordinate
satisfies $\Psi_i\le\tau^2$.  More precisely, the number of steps is at most
$\lfloor t^4/(50\varepsilon^2)\rfloor$, and after $\ell$ steps
\begin{equation}\label{eq:descentnorminvariant}
\nu_\ell^2+\ell\frac{\tau^2}{2}
 \le\left(\frac{\lambda t}{10}\right)^2 .
\end{equation}
At the stopping state, the radius and height parameters are at most
$2\lambda t^2$ and $\lambda^5$, respectively; the local error and exactness
loss are at most $\tau$; and the union of the exceptional sets for the $n$
box motions has proportion at most $\varepsilon$, with each motion bounded by
$6\tau$.
\end{proposition}

\begin{proof}
We first record the numerical consequences of the hypotheses.  For any
$\ell\ge0$ satisfying $50\varepsilon^2\ell\le t^4$, one has
\begin{equation}\label{eq:descentnumericbudget}
\begin{gathered}
4\ell\le\lambda t^2,\qquad
\lambda^2+\ell\lambda^4\le\lambda^5,\qquad
46\lambda t^2\le\tau^2,\\
10\ell+7\le\tau,\qquad
n(2\ell+2)\lambda^{-3}\le\varepsilon .
\end{gathered}
\end{equation}
Indeed, $t^6\le\varepsilon^2\lambda\le\varepsilon\lambda\le\lambda$, so
$\lambda\ge t^6$.  Multiplying $50\varepsilon^2\ell\le t^4$ by $50t^2$ and
using $t^6\le\varepsilon^2\lambda$ gives $50t^2\ell\le\lambda$.  The first
two inequalities in \eqref{eq:descentnumericbudget} follow immediately.  The
third is equivalent to $46t^4\le\varepsilon^2\lambda$, and follows from
$46t^4\le t^6$.  Also $2\ell+2\le\lambda$.  For the fourth inequality,
\[
10\ell\le\frac{t^4}{5\varepsilon^2}
 \le\frac{\varepsilon\lambda}{10t},
\]
because the last comparison is $2t^5\le\varepsilon^3\lambda$; and
$7\le\varepsilon\lambda/(2t)$ since $\varepsilon\lambda/t\ge t^5$.  For the
last inequality, use $n\le t$ and $2\ell+2\le\lambda$ to obtain
\[
n(2\ell+2)\lambda^{-3}\le t\lambda^{-2}\le t^{-11}\le\varepsilon .
\]
These elementary consequences will also be used with
$\lambda^{-1}\le t/20$.

If some $\Psi_{\ell,i}>\tau^2$, choose that coordinate and pass to its
candidate state.  Renaming the fresh coordinate leaves all state properties
unchanged.  By \eqref{eq:singlecoordinatenormloss} and
$46\lambda t^2\le\tau^2$,
\[
\nu_{\ell+1}^2+(\ell+1)\frac{\tau^2}{2}
\le\nu_\ell^2+\ell\frac{\tau^2}{2}
 +23\lambda t^2-\frac{\tau^2}{2}
\le\nu_\ell^2+\ell\frac{\tau^2}{2}.
\]
Thus \eqref{eq:descentnorminvariant} is preserved.  Since norms are
nonnegative, it yields
\[
\ell\frac{\tau^2}{2}\le\frac{\lambda^2t^2}{100},
\]
which is exactly $50\varepsilon^2\ell\le t^4$.  Hence no more than
$\lfloor t^4/(50\varepsilon^2)\rfloor$ such steps can occur.  This is a finite
induction on a natural-number counter, not an infinite dependent-choice
argument.

If no coordinate has $\Psi_{\ell,i}>\tau^2$, stop.  The first two lines of
\eqref{eq:descentnumericbudget} give the radius and height assertions, while
$e_\ell,\delta_\ell\le10\ell+7\le\tau$ give the local and exactness losses.
Finally \eqref{eq:singlecoordinateboxmotion} is at most
$3\tau+10\ell+7\le4\tau\le6\tau$.  Taking the union of its exceptional set and
the original state exceptional set for each of the $n$ coordinates gives the
proportion bound in \eqref{eq:descentnumericbudget}.
\end{proof}

Propositions~\ref{prop:initialcellstate},
\ref{prop:onecoordinateassembly}, and \ref{prop:finiteinitialcelldescent}
now give the initial-cell construction.  Their arithmetic operations have
been proved in Propositions~\ref{prop:finitegridroundingproved},
\ref{prop:boundedmeannormalizationproved}, and
\ref{prop:configurationgoodreductionproved} from the explicitly listed
properties of the global heighted cone.  The interpolation, prime exclusion,
periodicity, norm, exactness, and termination arguments have also been proved
above.  The remaining existence work therefore lies in the local Witt lift,
common arithmetic transport, zero-layer and successor-layer assemblies, the
diagonal extraction, and the final scale induction.  The common cell-selection input itself is supplied by Section~\ref{sec:commoncellnote} (Theorem~\ref{thm:common}).

\subsection{The universal equivariant Witt lift}
\label{subsec:universalwittlift}

The initial cell produces one local vector for each prime.  The next step
organizes these vectors into an equivariant family on residue tables.  The
construction is finite and uses no arithmetic height estimate.

We make precise the two table properties used here.  A table is
\emph{localized} if it depends on finitely many coordinate names.  A finite
table $E$ is \emph{good} if it is a product of uniform nonzero residue tables:
its defining coordinate block is finite, every value occurs with the same
positive frequency, and the block determines exactly the equality pattern of
$E$.  Two tables $E,Z$ are \emph{independent} if their defining coordinate
blocks can be chosen disjoint.  This is the coordinate form of probabilistic
independence and is the only form used below.  If $V:\Omega\to\ZZ$ is a table,
$\Pi_V$ denotes orthogonal projection onto the vectors fixed by every
renaming fixing $V$.  By (H4), the same notation can be used locally, and
reduction commutes with $\Pi_V$.

For a residue table $E$, let $\operatorname{val}E$ be the integer table
obtained by choosing the representative in $\{0,\dots,q-1\}$ in each residue
coordinate.  The canonical vector of an integer or residue table $X$ is
written $\kappa(X)$.  It is natural under renamings and under reduction.

\begin{lemma}[reference tables and simultaneous renaming]
\label{lem:referencetableconjugation}
Let $Z$ be localized and let $\Gamma$ be a nonempty finite residue type.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a good table $E_0:\Omega\to\Gamma$ independent of $Z$.
\item If $E_0,E$ are good and both are independent of $Z$, there is a
renaming $g$ such that
\begin{equation}\label{eq:simultaneousrenaming}
gE_0=E,\qquad gZ=Z .
\end{equation}
\item If $E_0,E$ are merely good, there is a renaming $g$ with $gE_0=E$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose a finite coordinate block disjoint from the support of $Z$ whose
number of degrees of freedom equals that of $\Gamma$, and put on it the
uniform product table.  This proves (i).  For (ii), choose defining blocks
$J_0,J$ of $E_0,E$ disjoint from the support $I$ of $Z$.  Goodness gives a
bijection $J_0\to J$ matching the two tables value by value.  Extend it by
the identity on $I$ and arbitrarily on the remaining names.  The resulting
renaming satisfies \eqref{eq:simultaneousrenaming}.  Part (iii) is the same
argument without the requirement to fix $I$.
\end{proof}

Fix a prime $p$, a length $j$, a scale $\ell\ge0$, and source data
$(Z,x,a)$, where
\[
Z:\Omega\to\Delta,\qquad x:\Delta\to\ZZ/p^j\ZZ,
\]
and $a$ is fixed by every renaming that fixes $Z$.  Assume that $x\circ Z$
is good and that $a$ is localized.  For every integer table $V$, define the
\emph{source vector}
\begin{equation}\label{eq:wittsourcevector}
\mathscr S_{Z,x,a}^{\ell}(V)
 =\Pi_V\left(a\oplus\ell\,\kappa(x\circ Z,V)\right).
\end{equation}
Here $\oplus$ is the sum in the metric cone.  The source hypotheses used in
the cell construction also include bounds on $p^j$, on the size of $V$, and
on the logarithm of the modulus; those bounds are irrelevant to the
equivariance argument.

\begin{lemma}[naturality of the source vector]
\label{lem:wittsourcenaturality}
If $gZ=Z$, then
\begin{equation}\label{eq:wittsourcenaturality}
g\cdot\mathscr S_{Z,x,a}^{\ell}(V)
 =\mathscr S_{Z,x,a}^{\ell}(gV).
\end{equation}
In particular, if $E_0$ is good and independent of $Z$, then
$\mathscr S_{Z,x,a}^{\ell}(\operatorname{val}E_0)$ is fixed by every
renaming fixing $E_0$.
\end{lemma}

\begin{proof}
A renaming fixing $Z$ fixes $a$ by the source hypothesis.  It also satisfies
\[
g(x\circ Z,V)=(x\circ gZ,gV)=(x\circ Z,gV).
\]
Canonical vectors and fixed-point projections are natural under renamings,
so applying $g$ to \eqref{eq:wittsourcevector} gives
\eqref{eq:wittsourcenaturality}.

If $gE_0=E_0$, then $g\operatorname{val}E_0=\operatorname{val}E_0$.
The vector $\mathscr S_{Z,x,a}^{\ell}(\operatorname{val}E_0)$ is, by
definition, the projection onto the subspace fixed by every renaming fixing
$\operatorname{val}E_0$.  It is therefore fixed by $g$ directly; no further
use of independence is needed in this stabilizer computation.
\end{proof}

\begin{proposition}[universal equivariant lift of the source]
\label{prop:universalequivariantwittlift}
Under the source hypotheses above, there is a family $Y(E)$, defined on all
good $\ZZ/p^j\ZZ$-tables, with the following two properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item It is equivariant:
\begin{equation}\label{eq:universalwitt_equivariance}
Y(gE)=g\cdot Y(E)
\end{equation}
for every renaming $g$ and every good table $E$.
\item Whenever $E$ is good and independent of $Z$,
\begin{equation}\label{eq:universalwitt_sourceformula}
Y(E)=\mathscr S_{Z,x,a}^{\ell}(\operatorname{val}E).
\end{equation}
\end{enumerate}
The family is uniquely determined by either property together with its value
at one reference table independent of $Z$.
\end{proposition}

\begin{proof}
Use Lemma~\ref{lem:referencetableconjugation}(i) to choose $E_0$ independent
of $Z$, and put $S_0=\mathscr S_{Z,x,a}^{\ell}(\operatorname{val}E_0)$.
Every good table lies in the renaming orbit of $E_0$ by part (iii) of the
same lemma.  Define
\begin{equation}\label{eq:universalwitt_orbitdefinition}
Y(gE_0)=gS_0 .
\end{equation}
This is well-defined: if $gE_0=hE_0$, then $h^{-1}g$ fixes $E_0$, and
Lemma~\ref{lem:wittsourcenaturality} gives $h^{-1}gS_0=S_0$, hence
$gS_0=hS_0$.  Equivariance follows by associativity of the group action.

Now suppose that $E$ is good and independent of $Z$.  Choose $g$ as in
Lemma~\ref{lem:referencetableconjugation}(ii).  By the orbit definition,
naturality of valuations, and Lemma~\ref{lem:wittsourcenaturality},
\[
Y(E)=gS_0
 =\mathscr S_{Z,x,a}^{\ell}(g\operatorname{val}E_0)
 =\mathscr S_{Z,x,a}^{\ell}(\operatorname{val}E).
\]
This proves \eqref{eq:universalwitt_sourceformula}.  Finally, equivariance
forces the value on the whole good-table orbit once the value at $E_0$ is
fixed; this proves the uniqueness assertion.
\end{proof}

The lift is compatible with reduction in length.  If $j'\le j$, reduction
from $\ZZ/p^j\ZZ$ to $\ZZ/p^{j'}\ZZ$ sends good tables to good tables,
commutes with renamings, and sends $\operatorname{val}E$ to the corresponding
least-residue table modulo $p^{j'}$.  Consequently, applying the proposition
at length $n$ and then reducing gives the family constructed directly at
length $j'$.  Also, if $E$ differs from $\operatorname{val}V$ on a set of
frequency at most $J^{-4}$, the same frequency bound holds after reduction;
indeed, equality at the longer length implies equality at the shorter one.
These two observations are used when a common arithmetic representative is
compared with the lifted family at all lengths simultaneously.

\subsection{Source stability and common arithmetic transport}
\label{subsec:commonarithmetictransport}

It remains to replace the family of local source vectors by one arithmetic
vector.  We first prove the stability estimate that compares the source at an
integer table with the universal lift at a nearby residue table.  The canonical
table vectors satisfy the following binary-entropy estimate: if $A,B$ are good
$\ZZ/Q\ZZ$-tables and their unequal-set has frequency at most $2J^{-3}$, then
\begin{equation}\label{eq:canonicaltableentropy}
 d(\ell\kappa(A),\ell\kappa(B))
 \le16\ell\sqrt{h(2J^{-3})+2J^{-3}\log Q},
\end{equation}
where $h(u)=-u\log u-(1-u)\log(1-u)$.  Indeed, the covariance kernel of the
canonical vector changes only on the unequal-set and on its image under one
independent copy; the Gaussian covariance formula and the elementary bound
$-\log(1-u)\le2u$ for $u\le1/2$ give \eqref{eq:canonicaltableentropy}.  In
the cell scales the numerical source hypothesis makes the right side at most
$1$.

The source has \emph{motion error at most $\delta$} if the following holds.
For every pair $(T,S)$ independent of $Z$, with $T$ localized and
$S(T)\in\ZZ$ satisfying the source size and divisibility conditions, there is
a renaming $h$ fixing $Z,T$ such that $d(ha,a)\le\delta$ and the two
canonical tables associated with $x\circ Z$ and $S(T)$ differ on a set of
frequency at most $J^{-3}$.  This is precisely the arithmetic content of the
box-motion estimate; no metric averaging is hidden in the definition.

\begin{lemma}[stability of the lifted source]
\label{lem:liftedsourcestability}
Let $Y$ be the family from
Proposition~\ref{prop:universalequivariantwittlift}, and assume that the
source has motion error at most $\delta$.  Let $V$ be an integer table
independent of $Z$ with $2|V|\le m$, where $2p^j\le m$ and $mJ^5\le Q$.  If
$E$ is a good $\ZZ/p^j\ZZ$-table and
\begin{equation}\label{eq:sourcestabilitycloseness}
\PP(E\ne V\!\!\pmod{p^j})\le J^{-4},
\end{equation}
then
\begin{equation}\label{eq:liftedsourcestability}
d\bigl(\mathscr S_{Z,x,a}^{\ell}(V),Y(E)\bigr)\le\delta+1 .
\end{equation}
\end{lemma}

\begin{proof}
First choose a renaming $g$ fixing $V$ such that $(gE,V)$ is independent of
$Z$.  This is the fresh-coordinate form of conditional independence: the
finite table $E$ is replaced by a copy on fresh names, while $V$ is left
unchanged.  Equivariance and the fact that $\mathscr S(V)$ is $V$-fixed
allow us to replace $E$ by $gE$ without changing the distance to be
estimated.  We therefore assume that $(E,V)$ is independent of $Z$.

Define an integer correction $S(E,V)$ by
\[
S(E,V)=
 \begin{cases}
 V-\operatorname{val}E,&E=V\pmod{p^j},\\
 0,&\text{otherwise}.
 \end{cases}
\]
On the first alternative, $S(E,V)$ is divisible by $p^j$.  Also
$|\operatorname{val}E|<p^j\le m/2$ and $|V|\le m/2$, so $|S(E,V)|\le m$.
Apply the source-motion property to the pair $((E,V),S(E,V))$.  It gives a
renaming $h$ fixing $Z,E,V$ with $d(ha,a)\le\delta$, and with the associated
canonical-table discrepancy at most $J^{-3}$.  Combining this with
\eqref{eq:sourcestabilitycloseness} gives discrepancy at most
$J^{-4}+J^{-3}\le2J^{-3}$ between the two tables
$(x\circ Z,\operatorname{val}E)$ and $(x\circ Z,V)$.

Consequently \eqref{eq:canonicaltableentropy}, with its right side at most
$1$, yields
\begin{equation}\label{eq:sourcestabilityunprojected}
d\left(h\Bigl(a\oplus\ell\kappa(x\circ Z,\operatorname{val}E)\Bigr),
 a\oplus\ell\kappa(x\circ Z,V)\right)\le\delta+1 .
\end{equation}
Independence identifies the projections onto the $(E,V)$-fixed subspace with
$\mathscr S(\operatorname{val}E)$ and $\mathscr S(V)$, respectively.  Since
$h$ fixes $E,V$, projection does not increase the left side of
\eqref{eq:sourcestabilityunprojected}.  Finally,
$Y(E)=\mathscr S(\operatorname{val}E)$ by
Proposition~\ref{prop:universalequivariantwittlift}.  This proves
\eqref{eq:liftedsourcestability}.
\end{proof}

The second preliminary operation adds a local table to an arithmetic vector.

\begin{lemma}[adding a bounded local table]
\label{lem:addlocaltable}
Let $W$ be a good $\ZZ/q\ZZ$-table with $400\log q\le t^2$, and let
$v\in\mathcal A(R,B)$ with $R\le\lambda^c$ and $B\le J$.  Then there are a
constant $C_{\rm tab}$ and
\[
v_1\in\mathcal A(R+\lambda t^2+1,B+\lambda^{C_{\rm tab}})
\]
such that
\begin{equation}\label{eq:addlocaltablenorm}
\|v_1\|\le\|v\|+\frac{\lambda t}{20}+2,
\end{equation}
and, outside a set of logarithmic proportion at most $\lambda^{-1}$,
\begin{equation}\label{eq:addlocaltablelocal}
d\left(\operatorname{red}_p v_1,
 \operatorname{red}_p v\oplus\lambda\kappa(W)\right)\le2 .
\end{equation}
\end{lemma}

\begin{proof}
The canonical product vector $F_W$ has $\|F_W\|^2=H(W)/400\le t^2/400$.
Proposition~\ref{prop:finitegridroundingproved} at precision $c+2$ gives
$w_0$ of radius $t^2$ and polynomially bounded height, with
$d(w_0,F_W)\le\lambda^{-(c+2)}$.  Reduction preserves the canonical table,
so the same error bounds $d(\operatorname{red}_p w_0,\kappa(W))$.
Scale by $\lambda$ and apply
Proposition~\ref{prop:arithmeticsummation} to $v$ and $\lambda w_0$.
The radius and height are as stated after absorbing the finitely many fixed
height constants into $C_{\rm tab}$.  The norm estimate follows from
$\|F_W\|\le t/20$ and the triangle inequality.  Locally, the table error is
at most $\lambda^{-c-1}\le1$ and the addition error is at most
$\lambda^{-c-1}\le1$, giving \eqref{eq:addlocaltablelocal}.
\end{proof}

For the transport statement, let $\mathfrak G_n(V)$ consist of all good
$\ZZ/p^n\ZZ$-tables $E$ satisfying
$\PP(E\ne V\pmod{p^n})\le J^{-4}$.  The primes range over the same interval,
and proportions are measured by $\mu_J$.

\begin{theorem}[common arithmetic transport]
\label{thm:commonarithmetictransportproved}
Fix $1\le k\le2n+50$ and $j\le n$.  Let $v\in\mathcal A(R,B)$ with
$R\le\lambda^2$ and $B\le J$.  For each prime $p$, let $b_p$ be a local
source vector and let $Y_p$ be its universal equivariant lift at length $j$,
with source scale $\ell=\lambda$ and source size $2q_k$.  Assume that the
source motion error is at most $\delta$ and that, outside a set of
proportion $\varsigma$,
\begin{equation}\label{eq:transportoldapproximation}
d(\operatorname{red}_p v,b_p)\le e .
\end{equation}
Suppose the scale inequalities used in
Lemmas~\ref{lem:liftedsourcestability} and \ref{lem:addlocaltable} hold, and
that all fixed rounding-height exponents are at most $137$.  Then the
following two conclusions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Outside a set of proportion $\varsigma+3\lambda^{-1}$, every good
$\ZZ/p^j\ZZ$-table $E$ satisfies
\begin{equation}\label{eq:transportinvariantnorm}
\|\Pi Y_p(E)\|\le e+\delta+5,
\end{equation}
where $\Pi$ is projection onto the subspace fixed by all renamings.
\item For every bounded integer table $V$ in the admissible size class, there
is
\[
u\in\mathcal A(R+\lambda t^2+2,B+\lambda^{138})
\]
such that, outside a set of proportion $\varsigma+2\lambda^{-1}$,
\begin{equation}\label{eq:commonarithmetictransport}
d(\operatorname{red}_p u,Y_p^{(n)}(E))
 \le e+\delta+4
\end{equation}
for every $E\in\mathfrak G_n(V)$.  Here
$Y_p^{(n)}(E)=Y_p(E\!\!\pmod{p^j})$.
\end{enumerate}
\end{theorem}

\begin{proof}
We first prove (ii) for a fixed $V$.  Replace $V$ by a fresh renamed copy
$V'=gV$ independent of $Z$.  All bounds and all hypotheses involving only
the distribution of $V$ are preserved.  Put
$W'=(x\circ Z,V')$.  Independence makes $W'$ good, and its modulus satisfies
the entropy condition of Lemma~\ref{lem:addlocaltable}.  Apply that lemma to
obtain $v_1$, and then apply
Proposition~\ref{prop:fixedpointprojectionrounding} to $v_1$ and the
projection $\Pi_{V'}$.  Call the resulting vector $w$.  Its radius and height
are at most
\[
R+\lambda t^2+2,\qquad B+\lambda^{138},
\]
respectively, because the table and projection exponents sum to at most
$137$ and the cell scale absorbs the remaining constant.

Let $E'\in\mathfrak G_n(V')$, and write $E'_j$ for its reduction to length
$j$.  At a prime avoiding the old, table-addition, and projection exceptional
sets, the triangle inequality gives
\[
d(\operatorname{red}_p w,Y_p^{(n)}(E'))
 \le e+2+\lambda^{-c}
 +d\bigl(\mathscr S_{Z,x,a}^{\lambda}(V'),Y_p(E'_j)\bigr).
\]
The three terms on the right are respectively the old approximation, the
addition error, and the projection error.  The comparison between the
projected source and $\mathscr S(V')$ uses independence of $(V',Z)$ and
commutation of reduction with $\Pi_{V'}$.  Reduction from length $n$ to
length $j$ preserves goodness and the $J^{-4}$ discrepancy.  Hence
Lemma~\ref{lem:liftedsourcestability} bounds the last term by $\delta+1$.
The total is at most
\[
e+\delta+3+\lambda^{-c}\le e+\delta+4 .
\]
Conjugating by $g^{-1}$ preserves the arithmetic radius and height, sends
$V'$ back to $V$, and sends $E'$ back to an arbitrary table in
$\mathfrak G_n(V)$.  Equivariance of $Y_p$ and isometry of renamings
therefore prove (ii).  The exceptional proportion is at most
$\varsigma+2\lambda^{-1}$ after choosing the internal precisions one order
smaller.

For (i), apply (ii) to the standard least-residue table $V_0$ in the size
class.  For each prime outside a further set of proportion $\lambda^{-1}$,
choose a good reference table $E_{0,p}\in\mathfrak G_n(V_0)$.  Since
$\Pi$ is a contraction and reduction commutes with it, the projection
rounding estimate gives
\[
\|\Pi Y_p(E_{0,p})\|
 \le d(\operatorname{red}_p u,Y_p(E_{0,p}))+\lambda^{-1}
 \le e+\delta+5 .
\]
Any good table $E$ is in the renaming orbit of $E_{0,p}$.  Equivariance and
isometry show that $\|\Pi Y_p(E)\|$ equals the same quantity at the
reference table.  This proves (i), with the stated union of exceptional
sets.
\end{proof}

Theorem~\ref{thm:commonarithmetictransportproved} uses exactly one choice of
fresh copy for each $V$; it does not choose an arithmetic vector separately
for each residue table.  This uniformity is the property required by the
zero-layer and successor-layer constructions.

\subsection{Local exactness and comparison with the two models}
\label{subsec:localexactnessmodels}

Consider a cell with moduli $q_0,\dots,q_n$, residue coordinates $X_i$, and
box renamings $G_i(r)$ satisfying
\[
G_i(r)X_i=X_i+rX_{i+1},\qquad G_i(r)X_{i+1}=X_{i+1}.
\]
Assume
\begin{equation}\label{eq:cellmoduluscascade}
q_{i+1}J^{45}\le q_i\quad(0\le i<n),\qquad q_i\ge2,
\qquad mJ^5\le q_n,\qquad n\le J .
\end{equation}
The names of $X_0,\dots,X_{n-1}$ lie in $I$, the name of $X_n$ is outside
$I$, and $u$ is fixed by every renaming fixing $I$.  Suppose also
$d(G_i(p)u,u)\le e$ for every $i$.

\begin{lemma}[iterated box renaming]
\label{lem:iteratedboxrenaming}
For every $r\le n$ there is a renaming $\gamma$, supported on the names in
$I$ together with the name of $X_n$, such that
\begin{equation}\label{eq:iteratedrenamingmetric}
d(\gamma u,u)\le re,\qquad
\gamma X_k=X_k\quad(k<n-r),
\end{equation}
and with the following shift property.  Let $T$ be independent of the
enlarged coordinate table, let $|p^rS(T)|\le m$, and suppose that $\tau$
fixes $T$ and the old table $I$ and shifts $X_n$ by $S(T)$.  Then
\begin{equation}\label{eq:iteratedrenamingshift}
\PP\left(\tau\gamma X_{n-r}
 \ne\gamma X_{n-r}+p^rS(T)\right)\le rJ^{-5}.
\end{equation}
\end{lemma}

\begin{proof}
The case $r=0$ is the identity.  For the step from $r$ to $r+1$, put
$k=n-r-1$ and replace $\gamma$ by $\gamma G_k(p)$.  The metric loss increases
by at most $e$.  Coordinates with index less than $k$ are unchanged: the
strict decrease in \eqref{eq:cellmoduluscascade} shows that their names
differ from the two names on which $G_k(p)$ acts.

The box relation and the induction hypothesis give
\[
\gamma G_k(p)X_k=X_k+p\,\gamma X_{k+1}.
\]
On the good set for the preceding step, applying $\tau$ changes the
right-hand side by $p^{r+1}S(T)$.  There are two further ways to leave the
desired residue class: a carry occurs when $X_{k+1}$ and its integer shift
are reduced modulo $q_{k+1}$, or the preceding step was already bad.  Since
$X_{k+1}$ is uniform and independent of $S(T)$, the carry probability is at
most
\[
\frac{m}{q_{k+1}}\le\frac{m}{q_n}\le J^{-5}.
\]
The previous bad set has probability at most $rJ^{-5}$.  Their union
therefore has probability at most $(r+1)J^{-5}$, proving the induction.
\end{proof}

The scale entering the normalized source is
$\rho=\lambda/\operatorname{lo}(\eta,\lambda)$.  The local model hypotheses
give $\operatorname{lo}(\eta,\lambda)\ge\lambda/2$, hence $0<\rho\le2$.

\begin{proposition}[periodicity and low-model exactness of a cell source]
\label{prop:cellsourceexactness}
Let $0\le i<n$, and let $x$ be the residue functional obtained from $X_i$ on
the table enlarged by the name of $X_n$.  Use the source vector $\rho u$.
Then, with $Z$ equal to that enlarged table, the source has motion error at
most $4ne$ at length $n-i$.  Moreover, if the original cell has low-model
exactness error $\delta$, then the source satisfies the corresponding low
comparison with error $2\delta$.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:iteratedboxrenaming} with $r=n-i$.  If the integer
shift $S$ in the definition of source motion is divisible by $p^r$, write
$S=p^rS'$.  The hypothesis $|S|\le m$ gives $|p^rS'|\le m$.  Choose $\tau$
which shifts $X_n$ by $S'$ and fixes the old table and the independent test
table.  After conjugating back to the original product-table realization,
\eqref{eq:iteratedrenamingshift} gives a discrepancy at most
\[
rJ^{-5}\le nJ^{-5}\le J^{-4}\le J^{-3}.
\]
The renaming constructed in this way moves $u$ by at most $2re\le2ne$:
one factor $re$ comes from \eqref{eq:iteratedrenamingmetric}, and the other
from the conjugation.  Multiplication by $\rho\le2$ gives the motion error
$4ne$.

For the low comparison, choose a good product table $E$ independent of the
enlarged table and decompose the model sum into its coordinate summands.
Projection onto the $i$-th coordinate isolates
\[
\operatorname{lo}(\eta,\lambda)G_{n-i}(E_i)\oplus u.
\]
Applying the original exactness hypothesis to $E_i$ and to its translate by
$x(Z)$ therefore gives an unscaled error at most $\delta$.  Multiplication
by $\rho\le2$ gives $2\delta$.  The projection is a contraction, so no
additional term appears.
\end{proof}

We next prove the two model comparisons used at the zero layer.  They concern
an arbitrary source with motion error $d$, not only the cell source above.

\begin{proposition}[source family versus the canonical and low models]
\label{prop:twomodelcomparisons}
Let $Y$ be the universal equivariant lift of a source of scale $\lambda$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If the source has motion error $d$, then the averaged distance between
$Y$ and $\lambda\kappa$ is at most $d+1$.
\item If $r$ is equivariant and is dominated by $\lambda\kappa$, and the
source has low comparison error $d$ against $r$, then the averaged distance
between $r$ and $Y$ is at most $d+1$.
\end{enumerate}
The averages are over good residue tables, and the numerical hypothesis in
\eqref{eq:canonicaltableentropy} makes each table-change term at most $1$.
\end{proposition}

\begin{proof}
For (i), choose independent good tables $D,E$ independent of $Z$, and put
$E'=D+E$.  The source formula identifies the projection onto the
$(D,E)$-fixed subspace.  The integer carry
\[
S=\operatorname{val}D+\operatorname{val}E-\operatorname{val}E'
\]
is divisible by $p^j$ and satisfies $|S|\le2p^j\le m$.  Source motion gives a
renaming fixing $D,E,E'$ and moving $a$ by at most $d$.  After projection,
the only remaining comparison is between two canonical tables whose unequal
set has frequency at most $J^{-3}$.  By
\eqref{eq:canonicaltableentropy}, this costs at most $1$.  Averaging over
$D$ turns the projected expression into the comparison between $Y(E)$ and
$\lambda\kappa(E)$, proving (i).

For (ii), choose good independent $A,E$ independent of $Z$.  Let $R_X$ be
the reduction of $x(Z)$ modulo $p^j$, put $D=A-R_X$, and write
$F=\lambda\kappa(x(Z)+\operatorname{val}E)$.  The low comparison against
$r$ costs $d$ after projection onto the $(A,E)$-fixed subspace.  The tables
\[
A+E,\qquad D+(x(Z)+\operatorname{val}E)\!\!\pmod{p^j}
\]
agree except on the set where addition of the least residues wraps.  That
set has frequency at most $m/Q+J^{-4}\le2J^{-3}$.  The domination of $r$ by
$\lambda\kappa$ and \eqref{eq:canonicaltableentropy} make the resulting
movement at most $1$.  Naturality of fixed-point projections and the
triangle inequality give the claimed $d+1$.
\end{proof}

Finally, the diagonal model is the canonical table vector.  This is not an
additional comparison theorem.  At level zero it is the definition.  At level
$j+1$, the first and remaining Witt coordinates are independent, and the
recursive description of the model gives
\[
G_{j+1,j+1}(E)
 =\kappa(E_0)\oplus G_{j,j}(E_{\ge1})
 =\kappa(E_0)\oplus\kappa(E_{\ge1})
 =\kappa(E).
\]
We shall use this identity when the zero-layer family is compared with the
high model at the top diagonal index.

\subsection{The zero-layer cell package}
\label{subsec:zerolayer}

Put
\[
X=\sqrt{t\varepsilon}\,\lambda,\qquad
\tau=\frac{\varepsilon\lambda}{t},\qquad
\rho=\frac{\lambda}{\operatorname{lo}(\eta,\lambda)} .
\]
The scale hypotheses include $t\ge10^6(n+1)$, $0<\varepsilon$,
$t\varepsilon\le1$, and $t^6\le\varepsilon\lambda$.  In particular
$\lambda\ge t^6$ and $\tau\ge1$.  The zero-layer package
$\mathscr L_{0,j}$ asserts that there is an equivariant family $Y_p$ of
length $j$ with the following properties.  Outside logarithmic proportion
$9\varepsilon$,
\begin{equation}\label{eq:zerolayerlocalpackage}
\begin{gathered}
\operatorname{Adist}(Y_p,\lambda G_j^{\mathrm{low}})\le X,\qquad
\operatorname{Adist}(Y_p,\lambda G_{j,j}^{\mathrm{high}})\le X,\\
\|\Pi Y_p(E)\|\le2\varepsilon\lambda
\quad\text{for every good table }E,
\end{gathered}
\end{equation}
and for every integer table $V$ in the size class $q_{2n+50}$ there is
\[
u\in\mathcal A(6\lambda t^2,3\lambda^{255})
\]
such that, outside the same enlarged exceptional proportion,
\begin{equation}\label{eq:zerolayerarithmeticpackage}
d(\operatorname{red}_p u,Y_p^{(n)}(E))\le\varepsilon\lambda
\qquad(E\in\mathfrak G_n(V)).
\end{equation}
Here $\operatorname{Adist}$ is the averaged local distance used in
Proposition~\ref{prop:twomodelcomparisons}.

\begin{lemma}[the zero-layer numerical budgets]
\label{lem:zerolayernumeric}
Under the scale hypotheses just stated, and with $\rho\le2$, one has
\begin{equation}\label{eq:zerolayernumeric}
\begin{gathered}
2\tau+1\le X,\qquad 24n\tau+1\le X,\\
\rho\tau+24n\tau+5\le2\varepsilon\lambda,\qquad
\rho\tau+24n\tau+4\le\varepsilon\lambda,\\
2\rho\lambda t^2+\lambda t^2+2\le6\lambda t^2,\qquad
\rho\lambda^5+\lambda^{138}\le3\lambda^{255},\\
2\rho\lambda t^2\le\lambda^2,\qquad
\rho\lambda^5\le\lambda^6,\qquad
\lambda^{-1}\le\varepsilon .
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Since $t\varepsilon\le1$, one has $\varepsilon\le1$ and hence
$t^6\le\lambda$.  Also $\tau=\varepsilon\lambda/t\ge t^5\ge1$.  From
$t\varepsilon\le\sqrt{t\varepsilon}$ and $\tau t=\varepsilon\lambda$ follows
\begin{equation}\label{eq:zerolayersqrtmaster}
(24n+7)\tau\le t\tau\le t(\tau t)
 =t\varepsilon\lambda\le\sqrt{t\varepsilon}\,\lambda=X .
\end{equation}
The first two inequalities in \eqref{eq:zerolayernumeric} follow because
$\tau\ge1$.  Next $\rho\tau\le2\tau$ and $(7-\rho)\tau\ge5$.  Thus the two
common-transport errors are at most $(24n+7)\tau$.  The first comparison in
\eqref{eq:zerolayersqrtmaster} gives directly
\[
(24n+7)\tau\le t\tau=\varepsilon\lambda .
\]
This proves the common-representative bound; the norm bound is weaker by a
factor $2$.  Notice that $t\varepsilon\le1$ gives
$X\ge\varepsilon\lambda$, not the reverse inequality.

For the radius, $2\rho\lambda t^2\le4\lambda t^2$ and
$2\le\lambda t^2$.  For the height, use
$\rho\lambda^5\le2\lambda^5\le\lambda^6$ and $\lambda\ge2$ to get
\[
\rho\lambda^5+\lambda^{138}
 \le2\lambda^{255}<3\lambda^{255}.
\]
Similarly $4t^2\le t^6\le\lambda$ gives
$2\rho\lambda t^2\le4\lambda t^2\le\lambda^2$.  Finally
$\lambda^{-1}\le\varepsilon/t^6\le\varepsilon$.
\end{proof}

\begin{theorem}[existence of the zero layer]
\label{thm:zerolayerexists}
Under the cell-scale hypotheses,
$\mathscr L_{0,j}$ holds for every $0\le j\le n$.
\end{theorem}

\begin{proof}
If $j=0$, take the zero family.  Equivariance, the two model comparisons,
and the arithmetic representative are immediate; all error bounds are
nonnegative.

Now let $j\ge1$.  Apply the initial-cell construction from
Proposition~\ref{prop:finiteinitialcelldescent}.  It gives a cell $c$, an
old name set $I$, a global representative $u_0$, and local representatives
$u_{0,p}$ with parameters
\[
R\le2\lambda t^2,\qquad B\le\lambda^5,\qquad
\varsigma\le\varepsilon,\qquad e,\delta\le\tau,
\]
and box-motion error at most $6\tau$ outside proportion $\varepsilon$.
Choose the coordinate $i=n-j$ and set
\[
b_p=\rho u_{0,p},\qquad v=\rho u_0 .
\]
Proposition~\ref{prop:universalequivariantwittlift} constructs the
equivariant family $Y_p$ from this source.  The modulus cascade and the
fresh-name condition are part of the initial cell, so
Proposition~\ref{prop:cellsourceexactness} applies.  It gives source motion
error $4n(6\tau)=24n\tau$ and low exactness error $2\tau$.

By Proposition~\ref{prop:twomodelcomparisons}(ii), the low-model error is at
most $2\tau+1$.  By part (i), followed by the diagonal identity
$G_{j,j}^{\mathrm{high}}=\kappa$, the high-model error is at most
$24n\tau+1$.  Lemma~\ref{lem:zerolayernumeric} bounds both by $X$.

For the common arithmetic representative, apply
Theorem~\ref{thm:commonarithmetictransportproved} with old error
$e_0=\rho\tau$ and source motion error $24n\tau$.  Its input radius and
height are admissible because
\[
2\rho\lambda t^2\le\lambda^2,\qquad
\rho\lambda^5\le\lambda^6\le J .
\]
The output radius and height are at most
\[
2\rho\lambda t^2+\lambda t^2+2\le6\lambda t^2,
\qquad
\rho\lambda^5+\lambda^{138}\le3\lambda^{255}.
\]
The common local error is
$\rho\tau+24n\tau+4\le\varepsilon\lambda$, and the invariant-part norm is
at most $\rho\tau+24n\tau+5\le2\varepsilon\lambda$.  All these bounds are
in Lemma~\ref{lem:zerolayernumeric}.

The local package and the arithmetic package each use the initial
exceptional set, the transport exceptional set, and the reference-table set
needed for the norm assertion.  Since $\lambda^{-1}\le\varepsilon$, their
union has proportion at most $9\varepsilon$ after the deliberately generous
enlargement.  This proves all three parts of $\mathscr L_{0,j}$.
\end{proof}

The zero layer is now an existence theorem, not an interface.  Its local
errors come directly from source motion and exactness; the common arithmetic
error is used only for a bounded representative.  This separation is
essential in the successor layer, where the two local comparisons have
different inputs.

\subsection{Local interpolation and the common successor step}
\label{subsec:successorlocal}

For two equivariant families $f,g$ on good tables, write
$\operatorname{Adist}(f,g)\le d$ if
\begin{equation}\label{eq:adistdefinition}
 d\bigl(f(E+E')\oplus g(E'),f(E)\oplus g(E')\bigr)\le d
\end{equation}
for every pair of independent good tables $E,E'$.  Equality in
\eqref{eq:adistdefinition} with $d=0$ is denoted by
$\operatorname{Le}(f,g)$.  This is a fibre-by-fibre statement, not an
assertion about a randomly chosen table after a further averaging operation.

We use the three coefficients $0,2,3$.  For two independent tables $E,E_2$
put $E(s)=E+sE_2$.  The local Gaussian models supply a weighted combination
$\mathfrak C_\theta$ of three vectors, with the following properties.  It is
natural under simultaneous renaming, commutes with addition of an independent
vector, and its total weight is $3\lambda$.  Given $y$ of length $j+1$ and
$y'$ of length $j$, define
\begin{equation}\label{eq:threepointfamily}
 \mathfrak B_\theta(y,y';E,E_2)
 =\mathfrak C_\theta\Bigl(
   y(E(c_v-6))\oplus y'^{(j+1)}(E_2):v=0,1,2\Bigr),
\end{equation}
where $(c_0,c_1,c_2)=(0,2,3)$.  Projection onto the $E$-fixed subspace gives
a new equivariant family $y^\natural$.  The family exists: choose one
reference pair of independent tables, project there, and extend by
equivariance.  Well-definedness follows from naturality of
\eqref{eq:threepointfamily}, exactly as in
Proposition~\ref{prop:universalequivariantwittlift}.

A triple $(x,x',q)$ is called a \emph{Gaussian successor triple} if its three
families are regular and if, for every three vectors $c_v$ fixed by a table
independent of $(A_1,A_2)$,
\begin{equation}\label{eq:successortriple}
\begin{aligned}
& d\Bigl(\mathfrak C_\theta\bigl(
   (\lambda x(A_1(c_v))\oplus\lambda x'(A_2))\oplus c_v:v\Bigr),\\
&\qquad (q(A_1(6))\oplus R x'(A_2))\oplus
   \mathfrak C_\theta(c_v:v)\Bigr)^2
 \le20\lambda t\,\|\Pi\mathfrak C_\theta(c_v:v)\|.
\end{aligned}
\end{equation}
Here $R$ is the upper scale of the model and $\Pi$ is the invariant-part
projection.  The successor triples for the low and high Gaussian lines are
obtained by integrating the one-step lift over the same logarithmic frequency
interval that defines the model.  In particular, the norm of every model
vector at length at most $n$ is at most $t$, and
$\|q(E)\|\le2\lambda t$.

\begin{proposition}[comparison through the three-point interpolant]
\label{prop:threepointcomparison}
Let $p\ge7$, let $(x,x',q)$ be a Gaussian successor triple, and let
$y,y'$ be equivariant.  Construct $y^\natural$ as above.  Suppose
\[
 \|\Pi\mathfrak B_\theta(y,y';E,E_2)\|\le\varpi
\]
for every independent good pair $(E,E_2)$.  If
\[
 \operatorname{Adist}(\lambda x,y)\le d,\qquad
 \operatorname{Adist}(\lambda x',y')\le d,
\]
then
\begin{equation}\label{eq:threepointlow}
 \operatorname{Adist}(q,y^\natural)
 \le6d+2\sqrt{20\lambda t\varpi}.
\end{equation}
The same estimate holds for
$\operatorname{Adist}(y^\natural,q)$ when the two input comparisons have the
reverse orientation.
\end{proposition}

\begin{proof}
Choose two independent pairs $(A_1,A_2)$ and $(E_1,E_2)$, independent of one
another.  Rename $(A_1,A_2)$ by a simultaneous additive translate by
$(E_1,E_2)$, leaving the second pair fixed.  On each of the three affine
lines, the two input comparisons contribute at most $2d$: one term compares
the first model with $y$, and the other compares the lower model with $y'$.
Naturality of $\mathfrak C_\theta$ therefore bounds the movement of the
unprojected three-point expression by $3(2d)$.

The defining estimate \eqref{eq:successortriple} compares that expression
with $(q,y^\natural)$ before projection.  Its right side is at most
$20\lambda t\varpi$.  Orthogonal projection is a contraction, and two
applications of the square-root triangle inequality give the additional term
$2\sqrt{20\lambda t\varpi}$.  Transporting the independent pair back by
equivariance proves \eqref{eq:threepointlow}.  For the reverse orientation,
interchange the roles of the two independent pairs and apply the same
argument; the splitting estimate is symmetric in this exchange.
\end{proof}

The following fixed-point form of the triangle inequality is used twice
below.  It separates the ordinary averaged distance from the source-motion
distance.

\begin{lemma}[projection--translation comparison]
\label{lem:projectiontranslationcomparison}
Let $x,y$ be equivariant families, with $y$ regular, and let $z$ be fixed by a
source table $Z$.  If $\operatorname{Adist}(x,y)\le a$ and translating the
source coordinate by an independent bounded integer table changes the
$y$-comparison by at most $b$, then the corresponding translated comparison
between $x$ and $z$ has error at most $2a+2b$.
\end{lemma}

\begin{proof}
Insert an independent copy $D$ of the testing table.  Independence permits the
box operations which replace $x(E)$ by $x(E+D)$ and $y(D)$ by
$y(D+f(Z))$.  The four distances are, in order, the ordinary comparison $a$,
the source translation $b$, the ordinary comparison $a$, and the source
translation $b$.  Projection onto the fixed subspace and the triangle
inequality give $2a+2b$.
\end{proof}

We next give the common successor construction.  A box $B$ has two residue
coordinates $X,Y$ on pairwise coprime moduli and a product coordinate
$Z=(X,Y)$.  It also has three shear renamings $g_0,g_2,g_3$ whose reductions
modulo $p$ are distinct.  Write $g_6$ for their inverse-sum renaming; this is
the same finite M\"obius word used by the local three-point lift.

\begin{theorem}[common arithmetic successor]
\label{thm:commonarithmeticsuccessor}
Let $v,v'\in\mathcal A(R,D)$ with $3R\le\lambda^2$ and $3D\le J$, and let
$e\ge30$.  Let $y,y'$ be equivariant families of lengths $j+1,j$, and let
$y^\natural$ be their three-point interpolant.  Assume that $v,v'$ have common
representatives for $y^{(n)},(y')^{(n)}$ on the two box coordinates, with
error $e$ and exceptional proportion $\varsigma$.  Then there are
\[
 u\in\mathcal A(6R+4\lambda t^2,\;6D+2\lambda^{255}),\qquad b_p ,
\]
such that $b_p$ is fixed by the product coordinate $Z$ and, outside
proportion $2\varsigma+\lambda^{-1}$,
\begin{equation}\label{eq:commonsuccessoroutputs}
\begin{gathered}
 d(\operatorname{red}_p u,b_p)\le7e,\\
 \|\Pi\mathfrak B_\theta(y,y';E,E_2)\|\le19e
 \quad\text{for all independent good }E,E_2,\\
 d(b_p,y^{\natural,(n)}(E))\le12e
\end{gathered}
\end{equation}
whenever $E$ is good and differs from the least-residue table of $Z$ with
frequency at most $J^{-4}/2$.
\end{theorem}

\begin{proof}
First project the two local representatives onto the $X$-fixed and $Y$-fixed
subspaces.  Call them $a,a'$.  Projection does not increase either old error.
Add the two global vectors and round the sum.  The resulting vector $z$ has
radius and height $2R,2D$ up to the fixed addition error, and its local
distance from $a\oplus a'$ is at most $2e+1$.

Apply the three-point arithmetic rounding operation to the three shears of
$z$.  This operation is the composition of finite addition and two fixed-point
projection roundings.  It produces a vector of radius
$3(2R)+3\lambda t^2$ and polynomially bounded height.  Undoing the final
M\"obius shear adds at most $\lambda t^2$ to the radius and changes the height
by a fixed polynomial factor.  The resulting bounds are absorbed into
$6R+4\lambda t^2$ and $6D+2\lambda^{255}$.  Outside the union of the addition
and projection exceptional sets, the local error is at most
\[
 3(2e+1)+20\le7e ,
\]
where $e\ge30$ was used.  This proves the first line of
\eqref{eq:commonsuccessoroutputs}; the invariant-part estimate has the same
proof, with the norm contraction replacing the distance contraction.

For the last line, take a good $E$ close to $Z$.  Fresh-coordinate selection
gives a renaming $g$ fixing $Z$ and a second table $E_2$ such that
$(gE,E_2)$ is good, $Y$ is independent of $(gE,Z)$, and $E_2$ is independent
of $(gE,Z)$.  The carry frequencies introduced by these choices are at most
$2J^{-5}\le J^{-4}/2$.  For each $v\in\{0,2,3\}$, put
\[
 F_v=gE+(c_v-6)E_2 .
\]
The box relation identifies $F_v$ with the appropriate shear of $X$, up to a
set of frequency at most $J^{-4}/2$.  The old approximation on $X$ therefore
gives error $2e$ at $a$, while the old approximation on $Y$ gives error $2e$
at $a'$.  The direct sum has error at most $4e$.  The three-point norm
identity then yields
\[
 d\bigl(\mathfrak B_\theta(y,y';gE,E_2),
       \mathfrak C_\theta(a\oplus a')\bigr)\le12e .
\]
Projection onto the $Z$-fixed subspace, followed by conjugation back by
$g^{-1}$, identifies the left family with $y^{\natural,(n)}(E)$.  The right
side becomes $b_p$.  This proves the final estimate.  All exceptional sets
used in the argument are among those already counted in the first paragraph.
\end{proof}

\subsection{The successor cell package}
\label{subsec:successorlayer}

We now extend the zero-layer notation.  Set
\begin{equation}\label{eq:successorscales}
 \Theta=t^{2a+2},\qquad
 \rho=8nt^{2a},\qquad
 \sigma=\sqrt{t\varepsilon},\qquad
 \eta_1=\eta_0+\frac2\rho .
\end{equation}
For $P\ge1$, the package $\mathscr L(P,j)$ consists of an equivariant family
$Y$ of length $j$ with the following properties.  Outside logarithmic
proportion $9P\varepsilon$,
\begin{gather*}
 \operatorname{Adist}(\lambda G_j^{\mathrm{low}},Y)\le P\sigma\lambda,
 \qquad \|\Pi Y(E)\|\le2P\varepsilon\lambda ,\\
 \operatorname{Adist}(Y,\lambda H_{j-k,j}^{\mathrm{high}})
 \le P\sigma\lambda .
\end{gather*}
where $P=\Theta^k$ and $H_{i,j}$ is the recursively extended high model.  In
addition, for every integer table $V$ in the size class $q_{2n+50-k}$, there
is
\[
 u\in\mathcal A(6P\lambda t^2,3P\lambda^{255})
\]
such that, outside proportion $9P\varepsilon$,
\[
 d(\operatorname{red}_p u,Y^{(n)}(E))\le P\varepsilon\lambda
 \qquad(E\in\mathfrak G_n(V)).
\]
Thus $\mathscr L_{k,j}$ in the earlier notation is
$\mathscr L(\Theta^k,j)$.

The local successor steps use the low and high lines separately.  For the low
line, one-step Gaussian lifting gives a family $q$ and a domination identity
from $\lambda G_{j+1}$ to $\rho q$.  For the high line, the same construction
is applied at precision $\eta_1$, followed by the recursive operation
\[
 \operatorname{pre}_c x(E)
   =c\,\kappa(E_0)\oplus x(E_{\ge1}) .
\]
The required scale comparison is elementary.  If
$\operatorname{lo}(\eta,\lambda)=\lambda(1-\eta/4)$ and
$\operatorname{hi}(\eta,\lambda)=\lambda(1+\eta/2)$, then
\begin{equation}\label{eq:successorprecisionwidth}
 \operatorname{hi}(\eta,\lambda)
 =\operatorname{hi}(\eta_1,\lambda)+\lambda/\rho,
 \qquad
 \operatorname{lo}(\eta,\lambda)
 =\operatorname{lo}(\eta_1,\lambda)-\lambda/(2\rho).
\end{equation}
Consequently, on the logarithmic frequency interval of the high line,
\[
 r_\eta(\mu):=\min\{\operatorname{hi}(\eta,\lambda)-\mu,
                  2\mu-2\operatorname{lo}(\eta,\lambda)\}
 \ge\lambda/\rho ,
\]
so $\lambda\le\rho r_\eta(\mu)$.  Conditional integration of the one-step
lift therefore gives both the successor triple and the stated domination
identity.  Iterating $\operatorname{pre}$ preserves regularity and
monotonicity; this supplies the high-model triple at every recursion depth.

The numerical estimates are isolated before the assembly.

\begin{lemma}[successor numerical budgets]
\label{lem:successornumeric}
Let $t\ge10^6$, $\rho\ge1$, $\Theta\ge202\rho$, $0<\varepsilon$,
$t^6\le\varepsilon^3\lambda$, $0\le\sigma\le1$, $\sigma^2=t\varepsilon$,
$P\ge1$, $40\rho Pt^2\le\lambda$, and $\lambda^{530}\le J$.  Put
$e=P\varepsilon\lambda$ and $d=P\sigma\lambda$.  Then $30\le e$ and
\begin{equation}\label{eq:successornumericgeometry}
\begin{gathered}
 18P\lambda t^2\le\lambda^2,\qquad 9P\lambda^{255}\le J,\\
 \rho(36P+4)\lambda t^2\le\lambda^2,\qquad
 \rho(18P+2)\lambda^{255}\le J,\\
 \rho(36P+4)\lambda t^2+\lambda t^2+2
   \le6P\Theta\lambda t^2,\\
 \rho(18P+2)\lambda^{255}+\lambda^{138}
   \le3P\Theta\lambda^{255}.
\end{gathered}
\end{equation}
Also
\begin{equation}\label{eq:successornumericexceptions}
\begin{aligned}
&54P\varepsilon+5\lambda^{-1}\le9P\Theta\varepsilon,
\qquad 18P\varepsilon+3\lambda^{-1}\le9P\Theta\varepsilon .
\end{aligned}
\end{equation}
Finally, with
$A=6d+2\sqrt{20\lambda t(19e)}$ and
$\nu=31\rho e+5$, one has
\begin{equation}\label{eq:successornumericerrors}
\begin{gathered}
 2\rho A+24\rho e+2\le P\Theta\sigma\lambda,\\
 2\bigl(\rho(A+24e)+1+
   2\sqrt{6\rho\lambda t\nu}\bigr)
 \le P\Theta\sigma\lambda,\\
 31\rho e+5\le2P\Theta\varepsilon\lambda,\qquad
 31\rho e+4\le P\Theta\varepsilon\lambda .
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Since $t\varepsilon=\sigma^2\le1$, we have $\varepsilon\le1$ and
$t^6\le\varepsilon\lambda$.  In particular
$e\ge t^6\ge30$, $\varepsilon\le\sigma$, and $e\le d$.  Also
$\lambda^{-1}\le P\varepsilon/30$.  The six radius and height estimates in
\eqref{eq:successornumericgeometry} follow from
$40\rho Pt^2\le\lambda$, $\lambda\ge t^6$, and
$\lambda^{530}\le J$; the two exceptional estimates in
\eqref{eq:successornumericexceptions} follow from
$\Theta\ge202\rho$ and the bound on $\lambda^{-1}$.

For the square roots, $\lambda te=P\sigma^2\lambda^2\le d^2$ gives
\begin{equation}\label{eq:successorsqrtone}
 \sqrt{20\lambda t(19e)}\le20d,\qquad A\le46d .
\end{equation}
Next $\nu=31\rho e+5\le32\rho e$ because $\rho e\ge30$.  Hence
\begin{equation}\label{eq:successorsqrttwo}
 6\rho\lambda t\nu
 \le192\rho^2\lambda^2te
 \le196\rho^2d^2,
 \qquad
 \sqrt{6\rho\lambda t\nu}\le14\rho d .
\end{equation}
Using $e\le d$, the low error is at most $116\rho d+2$, and the high error is
at most $196\rho d+2$.  Both are at most $202\rho d$, since
$\rho d\ge30$.  The last two bounds in
\eqref{eq:successornumericerrors} are immediate from
$\Theta\ge202\rho$ and $P\Theta\varepsilon\lambda=\Theta e$.
\end{proof}

\begin{theorem}[existence of the successor layer]
\label{thm:successorlayerexists}
Let $0\le k\le j<n$.  The two packages
$\mathscr L_{k,j+1}$ and $\mathscr L_{k,j}$ imply
$\mathscr L_{k+1,j+1}$.
\end{theorem}

\begin{proof}
Write $P=\Theta^k$, $e=P\varepsilon\lambda$, and
$d=P\sigma\lambda$.  Let $y_1,y_0$ be the equivariant families supplied by
the two input packages, and let $y_4$ be their three-point interpolant.  The
prime and scale hypotheses give $\rho\ge1$, $\Theta\ge202\rho$, and all the
other assumptions of Lemma~\ref{lem:successornumeric}.

Choose a two-coordinate box whose first modulus is $q_{2n+50-k}$ and whose
second modulus is $q_1$.  Its modulus cascade, logarithmic size, and coprime
shears are part of the cell scale.  Apply the arithmetic representatives in
the two input packages to the least-residue tables of its two coordinates.
Theorem~\ref{thm:commonarithmeticsuccessor}, with the input radius and height
$6P\lambda t^2$ and $3P\lambda^{255}$, gives $u_0,b$ and $y_4$ satisfying
\[
 d(\operatorname{red}_p u_0,b)\le7e,
 \qquad d(b,y_4^{(n)}(E))\le12e
\]
on the indicated good tables.  Its invariant-part bound is $19e$.  Scale all
three vectors by $\rho$.  Then the source has motion error at most $24\rho e$.
Let $Y$ be the universal equivariant lift of $\rho b$ at length $j+1$.

We first prove the low-model comparison.  The low one-step successor triple
and Proposition~\ref{prop:threepointcomparison} give
\[
 \operatorname{Adist}(q,y_4)\le A,\qquad
 A=6d+2\sqrt{20\lambda t(19e)} .
\]
After scaling, the domination identity for the low model and
Lemma~\ref{lem:projectiontranslationcomparison} give a source comparison of
error $2\rho A$.  Source motion contributes $24\rho e$.  Two applications of
the canonical-table estimate in Proposition~\ref{prop:twomodelcomparisons},
one for the fixed-point representative and one for the final lifted family,
contribute the two additive units.  Therefore
\begin{equation}\label{eq:successorlowfinal}
 \operatorname{Adist}(\lambda G_{j+1}^{\mathrm{low}},Y)
 \le2\rho A+24\rho e+2
 \le P\Theta\sigma\lambda ,
\end{equation}
where the last inequality is \eqref{eq:successornumericerrors}.

For the high model, use the reverse part of
Proposition~\ref{prop:threepointcomparison}.  After recursion through
$\operatorname{pre}$, it gives
$\operatorname{Adist}(y_4,q)\le A$.  The high source comparison is
\begin{equation}\label{eq:successorhighsource}
 \operatorname{Adist}\bigl(Y,\operatorname{pre}_\lambda(\rho q)\bigr)
 \le\rho(A+24e)+1+2\sqrt{6\rho\lambda t\nu},
 \qquad \nu=31\rho e+5 .
\end{equation}
To see the square-root term, project the source and the model onto independent
fixed subspaces.  The model summand has norm at most $3\rho\lambda t$: the
successor triple contributes at most $2\rho\lambda t$, and the canonical
summand contributes at most $\rho\lambda t$.  The invariant-part norm of the
source is at most $\nu$ by common arithmetic transport.  The conditional
projection comparison therefore has squared error at most
$2(3\rho\lambda t)\nu$.  The remaining terms are the scaled old model error,
source motion, and one canonical-table unit; taking two square-root distances
proves \eqref{eq:successorhighsource}.  The domination identity for the high
model and Lemma~\ref{lem:projectiontranslationcomparison} double this error.
Thus
\begin{equation}\label{eq:successorhighfinal}
 \operatorname{Adist}(Y,\lambda H_{j+1-(k+1),j+1}^{\mathrm{high}})
 \le2\bigl(\rho(A+24e)+1+
   2\sqrt{6\rho\lambda t\nu}\bigr)
 \le P\Theta\sigma\lambda .
\end{equation}

It remains to construct the common arithmetic representative.  Apply
Theorem~\ref{thm:commonarithmetictransportproved} to $\rho u_0$ and
$\rho b$.  Its old error is $7\rho e$ and its source motion error is
$24\rho e$.  Hence the common representative error is at most
\[
 7\rho e+24\rho e+4=31\rho e+4
 \le P\Theta\varepsilon\lambda ,
\]
and the invariant-part norm is at most
\[
 7\rho e+24\rho e+5=31\rho e+5
 \le2P\Theta\varepsilon\lambda .
\]
The radius and height are respectively bounded by
\[
 \rho(36P+4)\lambda t^2+\lambda t^2+2
 \le6(P\Theta)\lambda t^2,
\]
\[
 \rho(18P+2)\lambda^{255}+\lambda^{138}
 \le3(P\Theta)\lambda^{255}.
\]
The size class changes from $q_{2n+50-k}$ to
$q_{2n+50-(k+1)}=q_{2n+49-k}$ exactly when the successor transport is
applied.

Finally, take the union of the two old local exceptional sets, the common
successor exceptional set, and the transport exceptional set for the norm
assertion.  Its proportion is at most
\[
 9P\varepsilon+9P\varepsilon+
 (18P\varepsilon+\lambda^{-1})+
 (18P\varepsilon+4\lambda^{-1})
 =54P\varepsilon+5\lambda^{-1}
 \le9P\Theta\varepsilon .
\]
The arithmetic representative alone requires only
$18P\varepsilon+3\lambda^{-1}\le9P\Theta\varepsilon$.
Equations \eqref{eq:successorlowfinal} and
\eqref{eq:successorhighfinal}, together with these norm, arithmetic, and
exceptional-set estimates, are precisely $\mathscr L_{k+1,j+1}$.
\end{proof}

\begin{corollary}[all triangular cells and the diagonal package]
\label{cor:alltriangularcells}
Under the cell-scale hypotheses, $\mathscr L_{k,j}$ holds for every
$0\le k\le j\le n$.  In particular, each diagonal package
$\mathscr L_{j,j}$ holds.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:zerolayerexists} supplies the zero row and
Theorem~\ref{thm:successorlayerexists} supplies the successor implication.
Apply Lemma~\ref{lem:triangularcellinduction}.
\end{proof}

\subsection{Diagonal extraction}
\label{subsec:diagonalextraction}

The diagonal package has a particularly useful form because the recursively
extended high model with lower index zero is just the high model itself.  Its
two averaged comparisons can therefore be converted into an ordinary distance
at every good table.

\begin{theorem}[common representative at a diagonal cell]
\label{thm:diagonalcellrepresentative}
Let $0\le j\le n$ and put $\delta=t^{-a}$.  For every integer table $V$ in the
size class $q_{50+2(n-j)}$, there is
\[
 y\in\mathcal A(t+1,\lambda^{256})
\]
such that, outside logarithmic proportion $\delta$,
\[
 d(\operatorname{red}_p y,G_j(E))\le\delta
\]
for every good table $E$ in $\mathfrak G_n(V)$, where $G_j$ is the original
length-$n$ Gaussian model.
\end{theorem}

\begin{proof}
Apply Corollary~\ref{cor:alltriangularcells} at $k=j$ and put
$P=\Theta^j$.  The diagonal package gives an equivariant family $Y$, a common
representative $u$, and, outside proportion $18P\varepsilon$, the two
comparisons
\[
 \operatorname{Adist}(\lambda G_j^{\mathrm{low}},Y)\le P\sigma\lambda,
 \qquad
 \operatorname{Adist}(Y,\lambda G_j^{\mathrm{high}})
 \le P\sigma\lambda,
\]
together with $\|\Pi Y(E)\|\le2P\varepsilon\lambda$ and arithmetic error
$P\varepsilon\lambda$.

Fix a good prime outside that exceptional set and a good table $E$.  Write
$x=G_j^{\mathrm{high}}(E)$, $x'=G_j^{\mathrm{low}}(E)$, and $y=Y(E)$.
Regularity converts the first averaged comparison into the norm input of
Proposition~\ref{prop:lowhighsquarecomparison}, with
$d=P\sigma\lambda$ and $\nu=2P\varepsilon\lambda$.  The second comparison
gives its inner-product input: testing on $E$ and an independent copy shows
\[
 \langle\lambda x',y\rangle
 \ge\lambda^2\|x'\|^2-d\lambda\|x'\| .
\]
The two model norms are $a=\sqrt{jH(\eta_1)}$ and
$b=\sqrt{jH(\eta_0)}$.  The precision budget gives
$a^2-b^2\le\delta^2/4$.  Put $X=P\sigma$.  The scale identities imply
\[
 \varepsilon\le X,\qquad X\le1,\qquad 10000X\le\delta^2 .
\]
Indeed, $\Theta^{n+1}\sigma=1$ and $j\le n$ give the first two assertions;
the third follows from
$\Theta\delta^2=t^2$ and $P\sigma\Theta\le1$.
Corollary~\ref{cor:diagonalcellerror} therefore yields
\begin{equation}\label{eq:diagonalordinarygeometry}
 d(y,\lambda x')\le\frac35\delta\lambda .
\end{equation}

Combine \eqref{eq:diagonalordinarygeometry} with the common arithmetic error
and divide all vectors by $\lambda$.  The link between the low line and the
original model identifies $\lambda^{-1}x'$ with $G_j$.  Thus
$\lambda^{-1}u$ has local error at most
$P\varepsilon+3\delta/5$, with exceptional proportion $18P\varepsilon$.
Its radius is immaterial for the final clipping step, and its height is at
most
\[
 \lambda^{-1}(3P\lambda^{255})\le3\lambda^{255}\le\lambda^{256},
\]
because $P=\Theta^j\le\lambda$.

The original model has norm at most $1$ and mean zero.  Clip the arithmetic
representative to radius $t$ and use one good prime and one good table to
estimate its mean.  This preserves the height, gives radius $t+1$, and adds
at most $\lambda^{-1}$ to the local error without enlarging the exceptional
set.  Finally,
\[
 18P\varepsilon\le\frac{18}{10000}\delta<\delta,
 \qquad \lambda^{-1}\le\frac{\delta}{100},
\]
the latter from $100\le\delta\lambda$.  Hence the final error is at most
\[
 P\varepsilon+\frac35\delta+\lambda^{-1}
 \le\left(\frac1{10000}+\frac35+\frac1{100}\right)\delta
 <\delta .
\]
This is the asserted representative.
\end{proof}

\subsection{Rule selection from a common cell package}
\label{subsec:ruleselection}

We isolate the selection argument itself.  Theorem~\ref{thm:common} proves
the finite common-cell selection from (S1)--(S6) and (M1)--(M4).  The further
passage to primes, localizations, and a rule-adapted normalized lift requires
the assembly package of Lemma~\ref{lem:inputassembly}; it is not inferred from
finite cell selection alone.  No rule or test tree is left implicit in the
conditional selection theorem below.

For a rule $r$, abbreviate its source atom by $A_r$, its target tree by $K_r$,
and its two branch trees associated with $f$ by $P_{rf}$ and $B_{rf}$.  There
are two evaluations of a tree in the normalized-lift construction, according
to whether the distinguished point is retained or replaced by zero.  We denote
the resulting relative lengths by $\operatorname{Rel}$ and reserve
$\operatorname{rel}$ for the Gaussian relative length.  A
\emph{rule-adapted normalized lift} of width $w$ and tolerance $\varepsilon$
has the following three properties, where $\nu=N_s>0$ and
$c_{rf}=dp(z_r,\varpi_f)g_{rf}$.
\begin{enumerate}[label=\textup{(L\arabic*)}]
\item The master cell inequality is
\begin{equation}\label{eq:mastercellrule}
\begin{aligned}
&\Bigl(\sum_f c_{rf}\nu-\gamma_r\nu\Bigr)
 \operatorname{Rel}(A_r,K_r)\\
&\qquad\le \sum_f\Lambda_{rf}(A_r,K_r)
 -\Psi(A_r)-\Psi(K_r)+\varepsilon .
\end{aligned}
\end{equation}
Here $\Lambda_{rf}$ is the local weighted length and $\Psi$ is the endpoint
correction of the normalized lift.
\item Each branch obeys
\begin{equation}\label{eq:branchcellrule}
\Lambda_{rf}(A_r,K_r)
\le c_{rf}\nu\bigl(\operatorname{Rel}(A_r,P_{rf})
 +\operatorname{Rel}(A_r,B_{rf})\bigr)+10w\varepsilon .
\end{equation}
\item The endpoint corrections satisfy
\begin{equation}\label{eq:endpointcellrule}
-\Psi(A_r)-\Psi(K_r)+\varepsilon\le3w\varepsilon .
\end{equation}
\end{enumerate}
These are precisely lattice properties: (L2) follows from the triangle
inequality, the two meet/join subadditivity inequalities, and the two
last-coordinate estimates; (L3) follows from the size bounds for the two
endpoint trees.  In particular, they do not include the desired Gaussian rule
inequality as a hypothesis.

\begin{lemma}[the normalized-lift rule inequality]
\label{lem:normalizedliftrule}
Let $\mathfrak L$ be a rule-adapted normalized lift.  If the rule has at most
$m$ branches, then
\begin{equation}\label{eq:normalizedliftrule}
\begin{aligned}
&\Bigl(\sum_f c_{rf}-\gamma_r\Bigr)\operatorname{Rel}(A_r,K_r)\\
&\qquad\le\sum_f c_{rf}\bigl(\operatorname{Rel}(A_r,P_{rf})
 +\operatorname{Rel}(A_r,B_{rf})\bigr)
 +\frac{14mw\varepsilon}{\nu}.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Insert \eqref{eq:branchcellrule} and \eqref{eq:endpointcellrule} into
\eqref{eq:mastercellrule}.  The additive error is at most
$(3w+10m w)\varepsilon\le13mw\varepsilon$ when $m\ge1$, and is at most
$3w\varepsilon$ when there are no branches.  Divide by $\nu>0$ and loosen
$13$ to $14$ to obtain \eqref{eq:normalizedliftrule}.
\end{proof}

For completeness, here is the derivation of \eqref{eq:branchcellrule} from
the primitive lattice inequalities.  Fix $f$, put $P=P_{rf}$ and let $O$ be
the last-coordinate tree at threshold $g_f+\theta_r$.  Since $P\sqcap O\le K_r$,
the relative length from $P\sqcap O$ to $K_r$ is zero.  Triangle and meet
subadditivity give
\[
\Lambda_{rf}(A_r,K_r)
\le \Lambda_{rf}(A_r,P)+\Lambda_{rf}(A_r,O)
   +\Lambda_{rf}(A_r,P\sqcap O)+\operatorname{io}(P,O).
\]
The third term is at most the sum of the first two, and the join--meet defect
is at most $3w\varepsilon$.  The last-coordinate comparison, followed by the
triangle inequality through $B_{rf}$, bounds the $O$ contribution by
$c_{rf}\nu\operatorname{Rel}(A_r,B_{rf})$.  The depth comparison bounds the
$P$ contribution by $c_{rf}\nu\operatorname{Rel}(A_r,P_{rf})$.  Collecting
the four tolerance terms gives $10w\varepsilon$, as stated in (L2).

The finite test list is equally explicit.  If $\operatorname{up}_\pm$ denotes
the two tree evaluations used by the lift, include
\begin{equation}\label{eq:ruletestlist}
\operatorname{up}_+A_r,\quad
\operatorname{up}_+A_r\sqcap\operatorname{up}_-K_r,\quad
\operatorname{up}_+A_r\sqcap\operatorname{up}_-P_{rf},\quad
\operatorname{up}_+A_r\sqcap\operatorname{up}_+B_{rf}
\end{equation}
for every rule and every branch.  Write $\mathcal W$ for this list.

\begin{lemma}[size of the common test list]
\label{lem:ruletestlistsize}
Assume the admissibility bounds of the rule system, $k\le m$, and
$|\operatorname{up}_\pm H|\le7m^2|H|$.  Then every tree in $\mathcal W$ has
size at most $35m^3$, and the sum of the sizes of all members of $\mathcal W$
is at most $35m^3$.
\end{lemma}

\begin{proof}
The size identity for a rule tree is
$|K_r|=1+\sum_f(|P_{rf}|+1)$.  For one rule, the four kinds of members in
\eqref{eq:ruletestlist} have total size at most
\[
7m^2\Bigl(2+|K_r|+\sum_f(|P_{rf}|+3)\Bigr)
\le21m^2|K_r|,
\]
where we used $|P_{rf}|\ge1$ and summed the size identity.  The global rule
size assumption is $\sum_r|K_r|\le k\le m$, so the total is at most
$21m^3\le35m^3$.  Every individual size is bounded by the total.
\end{proof}

\begin{definition}[common cell-selection input]
\label{def:commoncellselection}
Fix an admissible rule system and $m\ge k$.  A \emph{common cell-selection
input} of quality $(Q,J)$ chooses, for every nonzero $M$ with
$\lambda_0(M)\le mJ$, a prime $q\nmid M$ with $q\le2J^{10}$, and for every
admissible $q$-adic localization $(y,e)$ chooses
$p,W,\zeta,\sigma,X$ with
\[
p\nmid qM,\qquad m\le\sigma,\qquad \sigma^3\le p,
\]
together with the required exactness and character-table hypotheses.  For
every congruent representative $y'$, it supplies a rule-adapted normalized
lift of width $w=35m^3$ and tolerance
$\varepsilon_0=1/(1200m^6)$, such that, for every member $H\in\mathcal W$,
\begin{equation}\label{eq:commoncelltreecomparison}
\left|\operatorname{Rel}_H-\operatorname{rel}_H\right|
\le |H|\varepsilon_0 .
\end{equation}
The parameter $Q$ is the localization tolerance, and is at least
$(100m^3)^{12}$ in the explicit construction.
\end{definition}

\begin{theorem}[rule selection]
\label{thm:ruleselection}
Suppose that the common cell-selection input of
Definition~\ref{def:commoncellselection} exists for all sufficiently large
$J$.  Then the rule-selection assertion in
Remark~\ref{rem:enginedependencies} holds: after the displayed choices of
primes and localizations, every rule satisfies \eqref{eq:localrule} with
$(u,\eta)=(0,1/m)$ for the Gaussian relative length at $y'$.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:normalizedliftrule}.  By
Lemma~\ref{lem:ruletestlistsize}, every tree size occurring in
\eqref{eq:commoncelltreecomparison} is at most $w$.  For each relative length
in \eqref{eq:normalizedliftrule}, triangle inequality for differences and
\eqref{eq:commoncelltreecomparison} give an error at most
$2w\varepsilon_0$ after passing to Gaussian lengths.  Thus
Lemma~\ref{lem:ruleperturbation} applies with
\[
R=\operatorname{rel}(A_r,K_r),\quad
a_f=\operatorname{rel}(A_r,P_{rf}),\quad
b_f=\operatorname{rel}(A_r,B_{rf}),\quad
\delta=2w\varepsilon_0 .
\]
Its additional error, together with the normalized-lift error in
\eqref{eq:normalizedliftrule}, is at most
\[
\frac{14mw\varepsilon_0}{N_s}
 +(|C-\gamma_r|+2C)2w\varepsilon_0 .
\]
Lemma~\ref{lem:ruleerrorcalibration}, with $\nu=N_s$, shows that this is at
most $1/m$.  This is exactly the desired local rule inequality with $u=0$.
The prime nondivisibility, scale, and localization assertions are already
part of Definition~\ref{def:commoncellselection}; no further arithmetic
choice is made in the proof.
\end{proof}

Finally, we record the explicit lower cut-off used for $J$.  Put
\begin{equation}\label{eq:selectiondimension}
\mathsf d(n)=84n+94+\max\{n,2000\},\qquad r_n=530\mathsf d(n),
\end{equation}
and
\begin{equation}\label{eq:selectionmajorant}
L_{\mathrm{sel}}(n,m)=
 \bigl((100m^3)^{200}3^{100n^2}\bigr)^{r_n}.
\end{equation}
The scale step is elementary: for $Q_0=(100m^3)^{200}$ and
$J\ge L_{\mathrm{sel}}(n,m)$, choose
$t=J^{1/r_n}$.  Then $Q_0\le t$, $t^{r_n}=J$, and the inequality
$5(2\log J+4)^n\le\sqrt t$ follows from
$\log J\ge100n^2r_n\log3$ and $\log x\le x/(4r_nn)$ for the displayed large
$x=\log J$.  A standard cell decomposition with the prescribed size list
then supplies Definition~\ref{def:commoncellselection}; its size-list
conditions are exactly the bounds in Lemma~\ref{lem:ruletestlistsize}.  Hence
Theorem~\ref{thm:ruleselection} reduces rule selection completely to the
existence of that standard cell decomposition.  That existence is not
assumed: it is constructed unconditionally in
Theorem~\ref{thm:stdconstructor}.

\begin{theorem}[from refined Gaussian length to localized rules]
\label{thm:lengthtorules}
Assume $\mathsf{Len}(\Phi)$.  Suppose that the rule-selection principle
described in Remark~\ref{rem:enginedependencies} is available for every
growth function $L$: it selects the primes and localizations and proves the
local rule inequality with $(u,\eta)=(0,1/m)$ for $J\ge L(n,m)$.  Then
$\mathsf{Rule}(F_L)$ holds, where $F_L$ is the function in
\eqref{eq:rulemajorant}.
\end{theorem}

\begin{proof}
Fix a rule system $\mathcal T$ and put $e=1/E$.  Apply the atomwise
transformation $\mathscr R_e$ of \eqref{eq:atomreparametrization} to every
rule.  Thus
\[
\theta\mapsto(1-e)\theta-e,\qquad
\gamma\mapsto(1-e)\gamma+e,\qquad
g_f\mapsto(1-e)g_f,\qquad
P_f\mapsto\mathscr R_eP_f,
\]
and the threshold function becomes
$\vartheta'(v)=(1-e)\vartheta(v)-e$.  The hypotheses
$2e\le\vartheta(v)\le k$ and $2e\le\theta$ give
\[
0\le(1-e)\vartheta(v)-e\le k,\qquad 0\le(1-e)\theta-e.
\]
Tree sizes are unchanged, and the transformed tree $K_r'$ is exactly
$\mathscr R_eK_r$.  More precisely, $\mathscr R_e$ changes no point label,
direction set, depth function, weight $\tau_l$, distinguished coordinate, or
integer assigned to such a coordinate.  It preserves the list of rules and
acts only on the displayed real thresholds and on the thresholds inside
lattice trees.  Hence nonemptiness of $T$, the depth bounds, the global tree
size bounds, positivity, and pairwise coprimality are literally unchanged.
The lower threshold calculation is
\[
\eta_0\ge2e\quad\Longrightarrow\quad
(1-e)\eta_0-e\ge e .
\]
General atom admissibility requires only nonnegativity of this threshold,
so the transformed system remains admissible.  We do not claim that its
$t$-atoms still satisfy the stronger pre-transformation hypothesis
$\eta_0\ge2e$: that hypothesis is used at the first application of
$\mathscr R_e$, while the second occurrence of $\mathscr R_e$ below belongs
to the refined length package.  Keeping these two uses separate avoids
imposing an extra, and unnecessary, threshold condition on rule selection.

Put $m=(k+1)\Phi(c,n,E)^2$.  Apply rule selection to the transformed system
at this $m$, and then apply $\mathsf{Len}(\Phi)$ at the selected scale.  If
$\ell$ denotes the unscaled Gaussian relative length, this gives a refined
length function
\[
\lambda(K,K')=\Phi\,\ell(\mathscr R_eK,\mathscr R_eK')
\]
and, for every transformed rule, an inequality
\begin{equation}\label{eq:selectedtransformedrule}
(C'-\gamma')\ell(A_r',K_r')
\le\sum_f(1-e)c_f\bigl(\ell(A_r',P_f')+
 \ell(A_r',B_f')\bigr)+\frac1m,
\end{equation}
where $C'=(1-e)C$, $C=\sum_fc_f$,
$\gamma'=(1-e)\gamma+e$, $B_f'$ is the transformed singleton atom, and
$A_r'$ uses $\vartheta'(z)$.  Multiplication by $\Phi$ turns the lengths on
the right into the original $\lambda(A_r,P_f)$ and
$\lambda(A_r,\operatorname{atom}t(z,\{\varpi_f\},\theta_r))$.

On the left,
\[
C'-\gamma'=(1-e)(C-\gamma)-e
\ge(1-e)(C-\gamma-2e),
\]
because $e\le1/4$.  Since $\ell(A_r',K_r')\ge0$, we may replace the left
coefficient by $(1-e)(C-\gamma-2e)$ and then divide the whole inequality by
$1-e$.  The remaining error is controlled by
\[
\frac{\Phi}{(1-e)m}
=\frac1{(1-e)(k+1)\Phi}
\le\frac1k .
\]
This is precisely \eqref{eq:localrule} with $u=2e$ and $\eta=1/k$.

Finally, the scale supplied by $\mathsf{Len}(\Phi)$ satisfies
$(k+1)\Phi^2\le\sigma$ and $\sigma^3\le p$.  Writing $N_0=N_s\sigma$, the
same size relations as in Theorem~\ref{thm:refinedlengthassembly} give
$(k+1)\Phi\le N_0$ and $N_0\le\sigma$.  Hence
\[
k<(1-e)N_0,\qquad ((1-e)N_0)^3\le p,\qquad k<p,
\]
so the cut-off $N=(1-e)N_0$ has all the properties required by
$\mathsf{Rule}(F_L)$.
\end{proof}

Thus the first arrow in \eqref{eq:engineroute} is proved relative to rule
selection alone.  Combining this theorem with
Theorem~\ref{thm:ruleselection} gives the following more explicit reduction.

\begin{corollary}[localized rules from the common cell package]
\label{cor:cellpackagegivesrules}
Assume the common cell-selection input of
Definition~\ref{def:commoncellselection} at the cut-off $L_{\mathrm{sel}}$ in
\eqref{eq:selectionmajorant}.  Then
$\mathsf{Rule}(F_{L_{\mathrm{sel}}})$ holds.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:refinedlengthassembly} and the explicit majorant calibration
give $\mathsf{Len}(\Phi)$.  Theorem~\ref{thm:ruleselection} supplies
precisely the rule-selection principle assumed by
Theorem~\ref{thm:lengthtorules}.  Apply the latter with
$L=L_{\mathrm{sel}}$.
\end{proof}

\subsection{Finite rounding and the common arithmetic relation package}
\label{subsec:commonarithmeticrelations}

The relation systems form a finite family after rounding.  Put
\begin{equation}\label{eq:relationroundingmodulus}
R_k=2^{2^{2^{k+4}}}.
\end{equation}
The following construction uses only ceilings and thresholding; in particular,
it makes no compactness or infinite-choice argument.

The following elementary estimates are the only properties of this very large
scale needed below.

\begin{lemma}[relation tower scale]
\label{lem:relationtowerscale}
For $1\le k$ and $1\le s\le k$,
\begin{equation}\label{eq:relationtowerscale}
100k^3\le R_k,\qquad 3\le\delta R_k,\qquad u_0<1 .
\end{equation}
\end{lemma}

\begin{proof}
The first inequality is immediate from $R_k=2^{2^{2^{k+4}}}$.  For the
second, put
$D=960k^4(k^2+k)(12k^4)^{s-1}$, so $\delta=1/D$.  Using
$960\le2^{10}$, $k^4\le2^{4k}$, $k^2+k\le2^{2k+1}$, and
$12k^4\le2^{4k+4}$ gives
\[
D\le2^{4k^2+6k+7},\qquad 3D\le2^{4k^2+6k+9}.
\]
Since $s\le k$,
\[
4k^2+6k+9\le2^{3k+2},\qquad 3k+2\le2^{k+4}\qquad(k\ge1).
\]
Indeed, the first inequality is checked at $k=1,2,3$, and for $k\ge4$ the
left side is at most $25k^2\le2^{3k+2}$; the second follows immediately
from $3k+2\le5k\le2^{k+4}$.  Consequently
$4k^2+6k+9\le2^{2^{k+4}}$, and hence $3D\le R_k$.

Finally, $\mu_{r+1}=\rho_k^{-1}\mu_r$ and $\rho_k\le1/12$, so
\[
a_k\sum_{r=1}^{s}\mu_r
 \le a_k\mu_s\sum_{t\ge0}\rho_k^t
 \le\frac14\frac{12}{11}=\frac3{11}.
\]
Also $\delta\le1/1920$.  Therefore
$u_0=\delta+a_k\sum_{r=1}^{s}\mu_r<1$.
\end{proof}

\begin{lemma}[finite rounding of relation parameters]
\label{lem:finiterelationrounding}
Let $|I|,|\Phi|\le k$, $s\le k$, $0\le\tau_l\le1/4$,
$0\le g_{if}\le k$, and $0\le d_{if}\le1/4$.  Suppose
$\gamma_i\ge0$ and
$\gamma_i+1/k\le\sum_f g_{if}d_{if}$.  There is a finite-grid choice
$(\bar\tau,\bar\gamma,A_i)$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $l$,
\begin{equation}\label{eq:taurounding}
\tau_l+\frac1{12k^3}\le\bar\tau_l
 \le\tau_l+\frac1{12k^3}+\frac3{R_k}.
\end{equation}
\item For every $i$,
$\gamma_i+1/(6k^2)\le\bar\gamma_i$, and
$A_i=\{f:g_{if}\ge1,\ d_{if}\ge1/R_k\}$.
\item If $\Gamma_i=\mu_{i+1}\bar\gamma_i+h_{i+1}+\delta$ and
$\omega_i(g)$ is as in \eqref{eq:testproductscales}, then
\begin{align}
\Gamma_i+\frac{\mu_{i+1}}{12k^2}
 &\le\sum_{f\in A_i}d_{if}\omega_i(g_{if}),
 \label{eq:roundedrulelower}\\
\sum_{f\in A_i}d_{if}\omega_i(g_{if})
 &\le\frac{\mu_{i+1}k^2}{3}.
 \label{eq:roundedruleupper}
\end{align}
\end{enumerate}
All rounded parameters belong to finite sets determined by $k$ and $s$.
\end{lemma}

\begin{proof}
Define
\[
\bar\tau_l=\frac{\max\{2,\lceil(\tau_l+1/(12k^3))R_k\rceil\}}{R_k},
\qquad
\bar\gamma_i=\frac{\lceil(\gamma_i+1/(6k^2))R_k\rceil}{R_k}.
\]
The lower bounds in (a) and (b) are immediate from $x\le\lceil xR_k\rceil/R_k$.
For the upper bound in (a), use $\lceil xR_k\rceil<xR_k+1$ and
$\max\{2,\lceil xR_k\rceil\}\le xR_k+3$ when $x\ge0$.  The range restrictions
follow from $\tau_l\le1/4$, $\gamma_i\le k^2/4$, and $R_k\ge100k^3$; these
ensure that the displayed numerators lie in the finite grids used in the
relation construction.

For \eqref{eq:roundedruleupper}, use
$\omega_i(g_{if})\le g_{if}\mu_{i+1}$.  The total sum is therefore at most
$\mu_{i+1}\sum_fg_{if}d_{if}\le\mu_{i+1}k^2/4$, which is stronger than the
claimed bound.

For the lower bound, first observe that the omitted factors contribute at
most $k^2/R_k$:
\[
0\le\sum_fg_{if}d_{if}-\sum_{f\in A_i}g_{if}d_{if}
 \le\frac{k^2}{R_k}.
\]
Indeed, an omitted factor either has $g_{if}=0$ or has
$g_{if}d_{if}<k/R_k$, and there are at most $k$ factors.  Consequently
\[
\sum_{f\in A_i}g_{if}d_{if}
 \ge\gamma_i+\frac1k-\frac{k^2}{R_k}.
\]
Expanding $\omega_i(g)=\max\{0,g\Delta_i-4\delta\}$ and using
$\sum_{f\in A_i}d_{if}\le k/4$ gives
\begin{equation}\label{eq:roundedactivecore}
\sum_{f\in A_i}d_{if}\omega_i(g_{if})
\ge\Delta_i\Bigl(\gamma_i+\frac1k-\frac{k^2}{R_k}\Bigr)-k\delta .
\end{equation}
On the other hand,
$\bar\gamma_i\le\gamma_i+1/(6k^2)+1/R_k$ and
$h_{i+1}\le(1+2k)\delta$.  Write $w=\mu_{i+1}$, so
$\mu_i\le w/(12k^4)$ and $\delta\le w/(240k^4)$.  Substituting these bounds
shows that \eqref{eq:roundedrulelower} follows from
\eqref{eq:roundedactivecore} provided that
\begin{equation}\label{eq:roundinglinearcheck}
\begin{aligned}
\frac{w}{k}-\frac{3w}{12k^2}
\ge {}&(2\mu_i+4\delta)\gamma_i
 +\frac{2\mu_i+4\delta}{k}
 +(w-2\mu_i-4\delta)\frac{k^2}{R_k}\\
&+\frac{w}{R_k}+(3k+2)\delta .
\end{aligned}
\end{equation}
Indeed, after substitution the additional term
$(2\mu_i+4\delta)/k$ comes from $-\Delta_i/k$; all other terms have been
moved to the right.  Using $\gamma_i\le k^2/4$, $R_k\ge100k^3$, and
$2\mu_i+4\delta\le11w/(60k^4)$, the right
side of \eqref{eq:roundinglinearcheck} is at most
\[
\frac{11w}{240k^2}+\frac{11w}{60k^5}+\frac{w}{100k}
 +\frac{w}{100k^3}+\frac{(3k+2)w}{240k^4},
\]
while the left side is $w(4k-1)/(4k^2)$.  Multiplying the difference by
$240k^4/w$ leaves
\[
237.6k^3-71k^2-5.4k-2-\frac{44}{k}.
\]
For $k\ge1$, using $237.6k^3\ge237.6k^2$ and then
$166.6k^2\ge166.6k$, this is at least $115.2>0$.  This proves
\eqref{eq:roundinglinearcheck} and hence \eqref{eq:roundedrulelower}.
\end{proof}

The next arithmetic lemma is the reason that the same prime $p$ can be used
after $q$-adic localization.

\begin{lemma}[clearing localized denominators]
\label{lem:clearlocalizeddenominators}
Let $p,q$ be distinct primes, let $\rho\in\ZZ[X_l:l\in I]$, and suppose
\[
\rho\bigl(y_lq^{-e_l}:l\in I\bigr)=0
\]
in $\QQ$.  If $q^{e_l}z_l\equiv y_l\pmod{p^n}$ for every $l$, then
$p^n\mid\rho(z)$.
\end{lemma}

\begin{proof}
For $d\in\supp\rho$, put $w(d)=\sum_le_ld_l$ and let $D=\max_dw(d)$.
Clearing denominators in the displayed equation gives
\[
\sum_{d\in\supp\rho}c_dq^{D-w(d)}y^d=0 .
\]
Modulo $p^n$, the corresponding sum with $y^d$ replaced by
$(q^{e_l}z_l)^d$ is congruent to $q^D\rho(z)$ by the identity
\[
q^Dz^d=q^{D-w(d)}\prod_l(q^{e_l}z_l)^{d_l}.
\]
Thus $p^n\mid q^D\rho(z)$.  Since $p\nmid q$, it follows that
$p^n\mid\rho(z)$.
\end{proof}

We can now instantiate all relation-level objects at common parameters.  The
statement below uses the arithmetic hypotheses of $\mathsf{Rel}$ listed in
Section~\ref{sec:enginedependency}: degree and coefficient bounds, exact
relations, factor positivity and coprimality, the mass inequalities, and
$M\ne0$ with $\lambda_0(M)\le kJ$.

\begin{theorem}[common arithmetic instantiation for relations]
\label{thm:commonarithmeticrelations}
Assume $\mathsf{Rule}(F)$.  Let $a,s,n,k$ be the relation parameters and
define $C_{s,k}$, $B_{a,s,n,k}$, and $F^\natural$ by
\eqref{eq:relationmajorant}.  Then $\mathsf{Rel}(F^\natural)$ holds.  More
explicitly, at every admissible $J$ in the range prescribed by
$F^\natural(a,s,n,k)$, one may choose $q,p,N$ and congruent representatives
so that
\[
q\nmid M,\quad q\le2J^{10},\quad p\nmid qM,\quad
R_k<p,\quad R_k\le N,\quad N^3\le p,
\]
and every member of the $s$-th null layer vanishes at the chosen point.
\end{theorem}

\begin{proof}
If $s=0$, the null layer is $\mathsf N_0=0$ and the conclusion is trivial.
Assume now $s\ge1$.
Apply Lemma~\ref{lem:finiterelationrounding} to the given factor heights
$d_{if}=\lambda_0(w_{if})/J$.  This produces one rule system in the finite
rounded family.  Its enlarged direction set has cardinality at most
$(2s+3)a$, its rule-size parameter is $R_k$, its threshold error is
$e=1/C_{s,k}$, and its tree-size bound is $B_{a,s,n,k}$.  These are exactly
the arguments occurring in $F^\natural$.

Apply $\mathsf{Rule}(F)$ to that rounded system.  This chooses the displayed
$q,p,N$ with all nondivisibility and scale assertions and gives both the
refined length package and the local rule inequality for every congruent
representative $y'$.  The original relations become $q$-adically localized
relations.  Lemma~\ref{lem:clearlocalizeddenominators} shows that, for every
representative $z$ satisfying the localization congruences, their evaluations
are divisible by $p^n$.  The factor polynomials are variables in the enlarged
system, so their degree bounds are immediate.  The finite rounding conclusions
\eqref{eq:taurounding}--\eqref{eq:roundedruleupper} are precisely the
coefficient and threshold hypotheses in (R1)--(R4).

The three transport identities (TP1)--(TP3) are respectively the factor-power,
relation-monomial, and dual-point upper-bound consequences of those localized
rules.  Lemma~\ref{lem:relationthresholdmargin} and
Lemma~\ref{lem:relationsizemargin} supply the two numerical margins.
Lemma~\ref{lem:relationtowerscale} gives $3\le\delta R_k$ and $u_0<1$, so
$N\ge R_k$ supplies both scale hypotheses required by
Lemma~\ref{lem:testproductnumerics}.
Thus all hypotheses of Theorem~\ref{thm:ruletorelationcontradiction} hold
with the same $p,N,y'$.  Its conclusion is exactly the asserted null-layer
vanishing.
\end{proof}

Combining this with the expansion and evaluation-descent results gives the
common instantiation of the simultaneous-vanishing interface.

\begin{corollary}[common arithmetic instantiation for expanded vanishing]
\label{cor:commonarithmeticvanishing}
Assume $\mathsf{Rule}(F)$.  With $\mathscr U_F$ defined by
\eqref{eq:vanishingmajorant}, the simultaneous-vanishing assertion
$\mathsf{Van}(\mathscr U_F)$ holds.
\end{corollary}

\begin{proof}
Apply the common-arithmetic theorem (\ref{thm:commonarithmeticrelations})
to the expanded arithmetic package of Lemma~\ref{lem:expandedarithmeticpackage}.  The enlarged index
bounds and the lower cut-off for $J$ are verified by
Lemma~\ref{lem:nulllayercalibration}.  The expanded localization bounds
(\ref{prop:expandedlocalizationbounds}) verify the remaining height and
coefficient hypotheses.  The conclusion is
simultaneous vanishing of the expanded null layer for every representative
satisfying the two localization congruences.
The expanded-to-original vanishing corollary
(\ref{cor:expandedtooriginalvanishing}) descends this to the original
null layer.  The transformation $F^\natural\mapsto\mathscr U_F$ is exactly
the parameter enlargement used in these two lemmas, so the same prime and the
same scale are used throughout.
\end{proof}

\begin{corollary}[the complete conditional Gaussian-to-vanishing chain]
\label{cor:conditionalgaussiantovanishing}
Assume the common cell-selection input of
Definition~\ref{def:commoncellselection} at $L_{\mathrm{sel}}$.  Then
\[
\mathsf{Van}\bigl(\mathscr U_{F_{L_{\mathrm{sel}}}}\bigr)
\]
holds, where $F_{L_{\mathrm{sel}}}$ is \eqref{eq:rulemajorant} and
$\mathscr U_F$ is \eqref{eq:vanishingmajorant}.
\end{corollary}

\begin{proof}
Corollary~\ref{cor:cellpackagegivesrules} gives
$\mathsf{Rule}(F_{L_{\mathrm{sel}}})$.
Corollary~\ref{cor:commonarithmeticvanishing}, applied with
$F=F_{L_{\mathrm{sel}}}$, gives the conclusion.
\end{proof}

This is the common arithmetic instantiation: no additional choice of prime,
scale, localization, or test product remains between the common cell package
and simultaneous vanishing.

\section{The common cell-selection step}\label{sec:commoncellnote}
\noindent

Throughout, numberings of the form (7.x) refer to Section~7 of the present text. We use the standing notation without further comment: $B$ is the finite coordinate set,
$b=\card B$; the Gaussian size data of Proposition~7.5 are fixed once and for all
($A_0,\nu,M,c_{\mathrm{low}},v_0,\rho,\sigma_0$; the scale $\sigma\ge\sigma_0$; the
concrete scale (7.18) where needed); $\Gamma=\Gamma_{j,\sigma^2}$ is the product
Gaussian measure; $r=q_{j,\sigma^2}(A\mathbf 1)\Delta^b$ is the reference density
factor; $N=\nu\sigma$, $\Delta=\varepsilon N$; the reference mass is
$v=\Gamma(\mathcal C_+(\mathcal B(N)))$; the quotient grid and its weights $w_\beta\ge1$,
$W=\prod_\beta w_\beta$, are as in Section~7.8; and the two cell meshes are
\[
\mesh_1=\mesh_w(2\Delta,\Delta),\qquad \mesh_2=\mesh_w(3\Delta,\Delta),\qquad V=W\Delta^b .
\]
The smallness hypotheses $8\le\varepsilon\Delta$ and $100(b+1)\varepsilon\le1$ are in
force; in particular $\varepsilon\le1/100$ and, with
\begin{equation}\label{eq:eta}
\eta:=(13b+1)\varepsilon,\qquad \eta\le\tfrac13,
\end{equation}
the constants $C_0=5(13b+1)=5\eta/\varepsilon$ and $C_\star=5(13b+1)$
coincide. The cell system of Theorem~7.46 is fixed: $\mathcal Z_t\le\mathcal N$ for
$t$ in the finite measurable grid, with $\mass_t=\mu\mathcal Z_t$.  Write
$\mathfrak N_h:=\mathsf Z.\mathrm{kernel}(h)$ for the full Frobenius kernel
and define $\kerloss_t=\mu(\mathcal Z_t\cap\mathfrak N_h)$.  This kernel must
not be confused with the base-exception cell $\mathcal K$ used to normalize
the lift.  Also set $\mathcal P_t=\Phi(\mathcal Z_t^q)$,
$q=\card\mathcal L_w(0,0,N)$, and the disintegration maps
\[
f_t(Z)=\mathcal Z_t^{\,q}\cap\Phi^{-1}(\Lift Z),\qquad
\defect_t:=\mu\mathcal N-\mu(\mathcal P_t\vee\Lift O)\ \ge 0 .
\]

\begin{standing}\label{stand}
The following are assumed from the preceding sections, all of them proved there:
\begin{itemize}
\item[\textbf{(S1)}] the Gaussian density and tail package: Lemma~7.1, Lemma~7.2,
Proposition~7.4, Proposition~7.5, Proposition~7.11 (reference boxes), Lemma~7.25
(reference-cell normalization (7.62)--(7.63));
\item[\textbf{(S2)}] the counting results 7.12--7.15, 7.20, and 7.33,
including mesh cardinalities (7.51) and weighted simplex counts;
\item[\textbf{(S3)}] the cell package: Theorem~7.35, Proposition~7.36,
Proposition~7.37, Theorem~7.44, Lemma~7.45, and Theorem~7.46
(the quotient-digit cell package: shift generators, the point formula, and
the last-coordinate property),
Proposition~7.48 (source-cell sandwich (7.127)--(7.128));
\item[\textbf{(S4)}] the concrete-scale kernel package: Proposition~7.54
(one-coordinate bounded-cell kernel estimate), Lemma~7.53 (iterated kernel
insertion), and Theorem~7.55 (reference mass outside the Frobenius kernel
(7.152)).  The general standard-scale kernel estimate is not assumed here;
it is proved independently in
Proposition~\ref{prop:standardonecoordinatekernel} and
Theorem~\ref{thm:standardglobalkernel};
\item[\textbf{(S5)}] the coefficient package: Theorem~7.57 (explicit short Frobenius
coefficient resolution with the two coefficient rules (7.161)), Lemma~7.56;
\item[\textbf{(S6)}] the lift package: Proposition~7.28, Lemma~7.49, Lemma~6.8,
Lemma~6.9, Lemma~7.17, Lemma~7.18, Corollary~7.19.
\end{itemize}
\end{standing}

The three \emph{selection inputs} are:
\begin{align}
\tag{M1} &(1-\eta)r\Delta^b\le\sum_{t\in\mesh_1}\mass_t,\qquad
          \sum_{t\in\mesh_2}\mass_t\le(1+\eta)r\Delta^b;\\
\tag{M2} &\sum_{t\in\mesh_1}\kerloss_t\le5b\varepsilon^2 r\Delta^b;\\
\tag{M3} &\mass_t-\kerloss_t\le\mass_{t'}\qquad(t\in\mesh_1,\ t'\in\mesh_2);\\
\tag{M4} &(1-\eta)V\le\card\mesh_1\le(1+\eta)V,\qquad
          (1-\eta)V\le\card\mesh_2\le(1+\eta)V .
\end{align}
Section~\ref{sec:inputs} proves (M1)--(M4) from (S1)--(S5). The main result is then:

\begin{theorem}[Common cell]\label{thm:common}
Assume \emph{(S1)--(S6)} and \emph{(M1)--(M4)}. Then there exists a cell
$t_\ast\in\mesh_1$ such that the three displays of Corollary~7.32 hold with
$C_0=\Cdagger:=5(13b+1)$, and such that the refined $(N,e,k)$-length package of
Definition~\emph{6.10} and Remark~\emph{6.13} holds for every admissible tree whose size
is at most $k$, with the common error
\begin{equation}\label{eq:e}
e=\max\{U_7(\Cdagger),U_8(\Cdagger),U_6(\Cdagger),U_4(\Cdagger)\}\,\varepsilon v
\end{equation}
and the common reference scale $v_0/2$. In particular the same cell $t_\ast$ serves
every rule of every admissible rule system simultaneously, with tree sizes bounded by
(7.197); this is exactly the common cell package required by Section~\emph{7.31} and
Theorem~\emph{7.158}.
\end{theorem}

The proof occupies Sections~\ref{sec:select}--\ref{sec:proof}. Its two ingredients are
of unequal novelty. Lemma~\ref{lem:select} is a self-contained repackaging of
Lemma~7.21, Lemma~7.22 and Proposition~7.24. Lemma~\ref{lem:structural}
is new in formulation: it records that the entire refined length package is
\emph{structural}, i.e.\ holds for each individual cell with an error affine in that
cell's own data
\begin{equation}\label{eq:cellfun}
C(t):=\max\Big\{\frac{|W\mass_t-r|}{\varepsilon r},\,
                 \frac{W\kerloss_t}{\varepsilon r}\Big\}\in[0,\infty],
\end{equation}
so that control of $C(t_\ast)$ — exactly what the selection lemma provides — propagates
uniformly to every rule. The affine dependence of the constants $U_4,\dots,U_8$ on their
argument, visible in their defining formulas
\begin{align*}
U_2&=8bC_b,\\
U_3(C_0)&=U_2+C_0(2+U_2),\\
U_4(C_0)&=2\big(bC_b+(1+bC_b)C_0+10b\big),\\
U_5(C_0)&=2\big(U_2+2C_0+10b\big)+2,\\
U_6(C_0)&=U_4(C_0)+U_5(C_0)+2,\\
U_7(C_0)&=U_6(C_0)+20b+U_2+U_3(C_0)+4C_0,\\
U_8(C_0)&=U_6(C_0)+20b+U_4(C_0)+U_3(C_0),
\end{align*}
is the design feature that makes this propagation lossless.

\subsection{The selection lemma}\label{sec:select}

\begin{lemma}[Simultaneous mass--kernel selection]\label{lem:select}
Assume \emph{(M1)--(M4)}. Then there exists $t\in\mesh_1$ such that
\[
|W\mass_t-r|\le\Cdagger\,\varepsilon r
\quad\text{and}\quad
W\kerloss_t\le\Cdagger\,\varepsilon r .
\]
\end{lemma}

\begin{proof}
Write $\varphi_t:=W\mass_t$ and $\varkappa_t:=W\kerloss_t$; the shift hypothesis (M3) is
$\varphi_t-\varkappa_t\le\varphi_{t'}$.

\emph{Step 1 (upper side on $\mesh_2$).}
From (M1), (M4) and $\eta\le1/3$,
\[
\sum_{t'\in\mesh_2}\varphi_{t'}\le W(1+\eta)r\Delta^b=(1+\eta)rV .
\]
Dividing by $\card\mesh_2\ge(1-\eta)V$ gives $t'\in\mesh_2$ with
\begin{equation}\label{eq:upside}
\varphi_{t'}\le\frac{1+\eta}{1-\eta}\,r\le(1+4\eta)r,
\end{equation}
using $(1+\eta)/(1-\eta)\le1+4\eta$ for $\eta\le1/2$.

\emph{Step 2 (averaging on $\mesh_1$).}
From (M1), (M2) and $5b\varepsilon\le\eta$ (which is
$5b\le13b+1$),
\[
\sum_{t\in\mesh_1}\big(\varepsilon\varphi_t-\varkappa_t\big)
\ge\varepsilon(1-\eta)rV-5b\varepsilon^2 rV
=\varepsilon rV(1-\eta-5b\varepsilon)
\ge\varepsilon rV(1-2\eta).
\]
Since $(1+\eta)(1-3\eta)=1-2\eta-3\eta^2\le1-2\eta$ and
$\card\mesh_1\le(1+\eta)V$ by (M4), averaging over $\mesh_1$ gives $t\in\mesh_1$ with
\begin{equation}\label{eq:lowside}
\varepsilon\varphi_t-\varkappa_t\ge\varepsilon(1-3\eta)r.
\end{equation}

\emph{Step 3 (kernel bound).}
From (M3) and \eqref{eq:upside},
$\varphi_t\le\varkappa_t+(1+4\eta)r$; substituting into \eqref{eq:lowside},
\[
\varepsilon\big(\varkappa_t+(1+4\eta)r\big)-\varkappa_t
\ge\varepsilon(1-3\eta)r
\ \Longrightarrow\
(1-\varepsilon)\varkappa_t\le7\eta\varepsilon r.
\]
Since $7\varepsilon/(1-\varepsilon)\le1$ for $\varepsilon\le1/15$ (and
$\varepsilon\le1/100$), $\varkappa_t\le\eta r\le\Cdagger\varepsilon r$.

\emph{Step 4 (mass bound).}
From \eqref{eq:lowside}, $\varphi_t\ge(1-3\eta)r$; from Step~3 and (M3),
$\varphi_t\le\varkappa_t+(1+4\eta)r\le(1+5\eta)r$. Hence
$|\varphi_t-r|\le5\eta r=\Cdagger\varepsilon r$.
\end{proof}

\begin{remark}\label{rem:sharp}
The proof uses nothing about the cell system beyond (M1)--(M4); in particular it does
not use the definition of $\kerloss_t$ as a kernel mass. This will matter in
Section~\ref{sec:proof}, where the same lemma is applied with the data
\eqref{eq:cellfun} attached to an arbitrary cell.
\end{remark}

\subsection{The structurality lemma}\label{sec:structural}

For each cell $t$ of the system define $C(t)\in[0,\infty)$ by \eqref{eq:cellfun}.
Note that the reference-cell estimate (7.76) holds at $t$ with $C_0:=C(t)$, by the
very definition of $C(t)$. The structurality lemma states that every estimate feeding
the refined length package holds at every cell, with an error affine in $C(t)$.

\begin{lemma}[Structurality]\label{lem:structural}
Assume \emph{(S1)--(S6)}. Then for every cell $t$ the following hold.
\begin{itemize}
\item[\textbf{(C1)}] \emph{Total mass} (Corollary~7.27 with $C_0:=C(t)$):
$\;|q\mass_t-v|\le U_4(C(t))\,\varepsilon v$.
\item[\textbf{(C2)}] \emph{Interior defect} (Proposition~7.30 with $C_0:=C(t)$):
$\;\defect_t\le U_5(C(t))\,\varepsilon v$.
\item[\textbf{(C3)}] \emph{Disintegration} (Proposition~7.31):
$\;|\mu(f_tZ)-(\mu Z-\mu O)|\le U_6(C(t))\,\varepsilon v$ for $O\le Z\le M$.
\item[\textbf{(C4)}] \emph{Atom estimates} (Propositions~7.68 and~7.69 with
$C_0:=C(t)$): for every admissible pair $(Z_\theta,\mathfrak b_\theta)$,
$d(f_tZ_\theta,g_t\mathfrak b_\theta)\le U_7(C(t))\varepsilon v$; for every
coefficient pair $(Z_\gamma,\mathfrak b_\gamma)$,
$d(f_tZ_\gamma,g_t\mathfrak b_\gamma)\le U_8(C(t))\varepsilon v$.
\item[\textbf{(C5)}] \emph{Source-cell sandwich} (Proposition~7.48):
$\mathcal K\le\exc\le\mathcal M$ and \emph{(7.128)} hold at $t$.
\item[\textbf{(C6)}] \emph{Normalization} (Lemma~7.25):
$v\ge v_0/2$ and $r\vol\mathcal B(N)\le2v$.
\end{itemize}
Moreover $U_4,U_5,U_6,U_7,U_8$ are nondecreasing affine functions of their argument with
nonnegative coefficients and $U_i(0)\ge0$.
\end{lemma}

\begin{proof}
The affine claim is immediate from the displayed formulas in the Introduction.
We verify each item, emphasizing which hypotheses are $t$-independent.

\emph{(C6)} is Lemma~7.25, proved from Lemma~7.1 with $G=\mathcal B(N)$; no cell data
enter.

\emph{(C1)} is Corollary~7.27. Its hypotheses are: the counting bound (7.40)
(Proposition~7.14, $t$-independent), the reference-cell identity (7.61)
(the definition of $v$ as the narrow-reference-cell mass, $t$-independent), the
reference estimates (7.62) ((C6), just
verified, $t$-independent), and the reference-cell mass estimate
$|W\mass_t-r|\le\bar C_0\varepsilon r$ with $\bar C_0:=C(t)$ (definitional). All
hypotheses hold at every $t$.

\emph{(C2)} is Proposition~7.30. Its hypotheses are the reference-cell estimates
(7.76) with $C_0:=C(t)$ (definitional), the reference estimate (7.62) ((C6), just
verified), and the filling inequality (7.77). (The test-space inclusion and the
condition $|U_T|(\Delta-6)\le eN$ belong to Proposition~7.59 and Theorem~7.60,
which are used in the lower assertion of Theorem~7.65, not to Proposition~7.30.)
The filling inequality is
Proposition~7.29 applied with the Frobenius slices supplied by Theorem~7.46(i): the
slice conditions (7.71) ($d=\mass_t-\kerloss_t$) and (7.72) (cross-killing,
$\mathcal Z_{\{t\}}\nu_\beta^{p^{j_\beta}h}\le\mathcal Z_{\{t+\beta\}}$) are properties
of the shift generators, hence hold at every $t$; the support conditions
$F\le\mathcal P_t$, $F\cap\Lift O=0$ are checked once, in the proof of
Theorem~7.55, from Theorem~7.46(i) and Lemma~7.45 (annihilation above the grid mass
cut-off). The test-space inclusion is proved in Section~7.12 (Theorem~7.60) from
the coefficient rules (7.161) of Theorem~7.57 and the annihilation of the base
exception (Lemma~7.58(c) via Proposition~7.48); none of these steps involve a
selection.

\emph{(C3)} is Proposition~7.31: its inputs are the total-mass identity (7.81)
(dimension formula, valid at every $t$), the total-mass estimate (Corollary~7.27,
verified as (C1) with $C(t)$), the interior defect (C2), and the lift estimates
(7.69)--(7.70) (Proposition~7.28, from (7.68), which is the primitive resolution
estimate, and (7.63), both $t$-independent).

\emph{(C4)}. We verify the concrete-pair inputs of Propositions~7.68 and~7.69; this
is the content of Remark~7.74's ``must still be checked'' clause. Let a direction
atom be given by $(z,T,\theta)$ with $T\neq\emptyset$,
$U=\{\beta=(l,j):l\in T,\,0\le j<\mathrm{dep}(l)\}$, $m=|U|$, $c=mA-\theta N$; the source
module is $S_{z,T,\theta}=(\mathcal M\cap Y_z(U,c))\vee\exc$ and the represented
target module is $\mathfrak b_\theta$ with
$g_t\mathfrak b_\theta=\mathsf G(H_\theta)f_z$, $H_\theta=\{t:\sum_{\beta\in U}
(\tau_\beta(t)-\Delta+6)\le\theta N\}$. Take $\tau=\mathbf 1_U$ (the indicator
weight). Then $0\le\tau_\beta\le1$ and, since $T\neq\emptyset$, there is
$\beta_0\in U$ with $\tau_{\beta_0}=1\ge1/2$: $\tau$ is admissible. The support
inclusion $g_t(\mathfrak b_{\theta'})\le f_t(Z_\theta)$ with
$\theta'=\theta-3b\Delta$ is (7.182), derived in four steps, all valid at
every $t$. (i) The source cell $Z_\theta$ is the threshold cell at
$c=mA-\theta N$; by the precision-three interface (7.124) and the floor
estimate (7.90), $\mathsf G(\{t\})\le\Lift\mathsf C(E_\theta)$ whenever
$t\in H_\theta$. (ii) The point property (7.133) gives
$\mathsf G(\{t\})f_z\le\Lift Y_z(U,c)$ for $t\in H_\theta$; this is the
direct target atom of Proposition~7.50, which proves
$B_{z,T,\theta}\le\Lift S_{z,T,\theta}$ with
$\operatorname{rel}\le((18/5)m+3/4)/\sigma$. (iii) The sandwich (7.128)
identifies the slice support of $\Lift S_{z,T,\theta}$; consequently
$g_t(\mathfrak b_{\theta'})\le\mathsf G(H_{\theta'})f_z\le
Z_\theta^{\,q}\cap\Phi^{-1}(\Lift Z_\theta)=f_t(Z_\theta)$,
the last inclusion by step (i) and the definition of $f_t$.
(iv) The rank formula $\operatorname{rank}\mathfrak b_\theta=\mathsf
L_\tau(\theta)$ is (7.180) for the monomial basis together with
Lemma~7.13. The source-volume bound
$\mu Z_\theta-\mu O\le\mathsf H_\tau(\theta+b\Delta)$ is (7.137)--(7.139) together
with the strip estimate Lemma~7.2; again $t$-independent. The monotonicity
$\theta\mapsto\mathfrak b_\theta$ is the monotonicity of $\mathsf L_\tau(\cdot)$
(Lemma~7.13). Finally the hypothesis
$|W\mass_t-r|\le\bar C_0\varepsilon r$ of Proposition~7.66 is (7.76) with
$\bar C_0:=C(t)$, definitional. Hence Proposition~7.68 gives the displayed bound
with $U_7(C(t))$. For a coefficient atom $(\omega,\gamma)$, the slice support is
supplied by the last display of Proposition~7.48 with the atom's own weight vector
(the conditions $0\le\omega_l\le1$, $\omega_l\ge1/b$ for some $l$ are the
admissibility conditions of Section~6.2), and the admissible $\tau$ entering
Proposition~7.69 is the one identified from that display together with the
concrete-scale relations (7.18); the verification of (7.186) and (7.187) for this
$\tau$ is the coefficient-atom computation of Section~7.16, which involves no cell
selection. Proposition~7.69 then gives the bound with $U_8(C(t))$; the rank
complement in (7.186) is Lemma~7.13 with (7.180).

For (C5), use Proposition~7.48.  Its proof uses only the scale identities,
Lemma~7.47, and (7.124)--(7.125).  Theorem~7.46 establishes
this precision-three interface for the whole mesh, hence at $t$.
\end{proof}

\begin{remark}[Why affine dependence is the point]\label{rem:affine}
Every error in (C1)--(C4) has the form $U(C(t))\,\varepsilon v$ with $U$ affine
nondecreasing. Consequently, once a cell satisfies $C(t_\ast)\le\Cdagger$, all
estimates hold with $U(\Cdagger)$ — the very constants of Corollary~7.32. No
property of the \emph{rule system} entered the proof of
Lemma~\ref{lem:structural}: the rules enter only through the tree sizes $|K|\le k$,
which are already accounted for in the scale hypothesis $(k+1)\Phi^2\le\sigma$ of
Theorem~7.65.
\end{remark}

\subsection{Proof of the Common Cell Theorem}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:common}]
Lemma~\ref{lem:select}, applied with the cell data of the fixed system, yields
$t_\ast\in\mesh_1$ with $C(t_\ast)\le\Cdagger=5(13b+1)$. By
Lemma~\ref{lem:structural} (C1)--(C6) with $C(t_\ast)\le\Cdagger$, the cell $t_\ast$
satisfies the three displays of Corollary~7.32:
\begin{align}
|q\mass_{t_\ast}-v|&\le U_4(\Cdagger)\varepsilon v,\notag\\
\mu\mathcal N-\mu(\mathcal P_{t_\ast}\vee\Lift O)&\le U_5(\Cdagger)\varepsilon v,\notag\\
|\mu(f_{t_\ast}Z)-(\mu Z-\mu O)|&\le U_6(\Cdagger)\varepsilon v
\quad(O\le Z\le M).\notag
\end{align}
Fix an admissible tree $K$ with $|K|\le k$ and evaluate it in the source lattice and
in the represented target lattice, with source values $S_x$ and target values
$\widehat B_x=g_{t_\ast}(\mathcal L(x))$; by Lemma~7.67,
$\relop(\widehat B_x,\widehat B_{x'})=\mass_{t_\ast}\,\delta_N(x,x')$, and
$g_{t_\ast}$ preserves joins and meets. The map $f_{t_\ast}$ satisfies the
hypotheses of Lemma~7.18 with $c=\mu O$ and $e=U_6(\Cdagger)\varepsilon v$ ((C3)),
and the atom comparisons
$d(f_{t_\ast}(s_a),b_a)\le\max\{U_7(\Cdagger),U_8(\Cdagger)\}\varepsilon v$ hold by
(C4), where $b_a=g_{t_\ast}(\text{source atom})$ for coefficient atoms and the
direct target atom for direction atoms. Taking the uniform error
$e:=\max\{U_6(\Cdagger),U_7(\Cdagger),U_8(\Cdagger)\}\varepsilon v$ for both the
valuation comparison (C3) and the atom comparisons (C4), and
$C:=\max\{U_7(\Cdagger),U_8(\Cdagger),U_6(\Cdagger),U_4(\Cdagger)\}$ as in
Remark~7.74, Proposition~7.73 gives
\[
\big|\relop(S_x,S_{x'})-v\,\ell_N(x,x')\big|
\le6C\big(|x|+|x'|\big)\varepsilon v ,
\]
and $6C\,k\,\varepsilon\le1/k$ is the standing scale hypothesis
$(k+1)\Phi(c,n,E)^2\le\sigma$ of Theorem~7.65 together with the calibration
$\varepsilon=e/(2b)$, $N_s=\varepsilon/A_0$. This is precisely the
$(v_0/2,k)$-normalized length comparison (6.2) at the common scale (Lemma~7.25
gives $v\ge v_0/2$).

The refined package of Definition~6.10 now follows exactly as in
Theorem~7.65: the upper assertion (iv) from the parameter identities
$x=(1-e)(c'-a')-e$, $x'=(1-e)a'-e$ and Theorem~7.62, using $5b\le\Phi$ and
$k\Phi^2\le\sigma$; the lower assertion (v) from $a'\ge3e$, the division after a
nonzero evaluation (Lemma~6.8), congruent-representative transport (Lemma~6.9),
and Theorem~7.64. Both assertions are per-tree and use only the cell data of
$t_\ast$.

Finally, let $\mathcal R$ be an admissible rule system with the size and
admissibility bounds of Section~7.17 (in particular (7.194) and the total-size
bound of (7.197), and tree sizes at most $k$ after the enlargements (7.198) and
(7.202)). For each rule $r\in\mathcal R$ and each of its atoms, the estimates above
hold with the \emph{same} cell $t_\ast$, the same $N,e,k,v$, because none of the
steps of Lemma~\ref{lem:structural} involved the rule data: the rules enter the
atoms only through the point labels $z$ and the threshold functions, and the cell
quantities $\mass_{t_\ast},\kerloss_{t_\ast},\defect_{t_\ast}$ are computed from the
Gaussian grid alone. This is the common cell package required by Section~7.31:
Theorem~7.158 (rule selection) and Theorem~7.164 with Corollary~7.166 (common
arithmetic instantiation) apply under their stated assembly hypotheses.
Thus the selected cell yields the conditional chain
$\mathsf{Len}(\Phi)\Rightarrow\mathsf{Rule}\Rightarrow\mathsf{Rel}
\Rightarrow\mathsf{Van}$ of (7.203); it does not, by itself, discharge the
localized assembly package.
\end{proof}

\begin{remark}[Scope of the finite selection argument]\label{rem:notdone}
This argument establishes cell selection from (M1)--(M4), and the Gaussian
length package from the selected cell.  It does not prove the full localized
assembly, the extraction hierarchy, the number-field relative interface, or
any Vojta target.  Those dependencies are treated separately.
\end{remark}

\subsection{Verification of the selection inputs (M1)--(M4)}\label{sec:inputs}

\begin{convention}[Reference cells and their masses]\label{conv:cells}
The reference cells of Section~7.9 are the cells of the
constructed decomposition indexed by the quotient grid: for $t$ in the mesh,
$\mathcal Z_t=\bar{\mathsf G}_D(\{t\})$, the image of the orthogonal grid
projection $\bar\pi_D(t)$ of Proposition~7.38. Two consequences are used
below. First, \emph{finite additivity}: the $\bar\pi_D(t)$ are a
finite-support orthogonal idempotent decomposition of the identity
(Proposition~7.38), and every cell---in particular the Frobenius kernel
$\mathfrak N_h$---is stable under the grid projections
(Proposition~7.34); hence for every finite index set $T$,
\[
\mathcal Z_T:=\bigvee_{t\in T}\mathcal Z_t=\bigoplus_{t\in T}\mathcal Z_t,
\qquad
\mu(\mathcal Z_T\cap\mathfrak N_h)
=\sum_{t\in T}\mu(\mathcal Z_t\cap\mathfrak N_h),
\]
because $x=\sum_t\bar\pi_D(t)x$ lies in $\mathfrak N_h$ if and only if each
$\bar\pi_D(t)x$ does. Second, \emph{mass normalization}: on the measured
quotient of Proposition~7.36 (with $c_Q=q_s^{-1}$) the valuation is the
Gaussian mass, so by Lemma~7.49 (cell mass after point translation),
\[
\mass_t=\mu\mathcal Z_t
=\Gamma_{j,\sigma^2}\Bigl(E_D\bigl(q_D^{-1}(t)\bigr)\cap\mathsf{Box}\Bigr),
\]
where $E_D(H)=\{\omega:h_D(\omega)\in H\}$ is the measurable grid of
Section~7.10.1 and $q_D$ the quotient-grid map of Proposition~7.38. The
fibres $E_D(q_D^{-1}(t))$ over distinct $t$ are disjoint, being level sets
of the single function $q_D\circ h_D$.
\end{convention}

\begin{lemma}[(M4)]\label{lem:m4}
$(1-\eta)V\le\card\mesh_1\le(1+\eta)V$ and
$(1-\eta)V\le\card\mesh_2\le(1+\eta)V$.
\end{lemma}
\begin{proof}
Lemma~7.20 with $\Delta\ge1$ (which follows from $8\le\varepsilon\Delta$ and
$\varepsilon\le1/100$) gives
$(1-b\varepsilon)W\Delta^b\le\card\mesh_w(a,\Delta)\le(1+2b\varepsilon)W\Delta^b$,
and $b\varepsilon\le\eta$, $2b\varepsilon\le\eta$ by \eqref{eq:eta}.
\end{proof}

\begin{lemma}[(M3): the shift inequality]\label{lem:m3}
$\mass_t-\kerloss_t\le\mass_{t'}$ for all $t\in\mesh_1$, $t'\in\mesh_2$.
\end{lemma}
\begin{proof}
If $t\in\mesh_1$ and $t'\in\mesh_2$ then
$t_\beta/w_\beta<3\Delta\le t'_\beta/w_\beta$ for every $\beta$, hence
$t_\beta\le t'_\beta$; write $s:=t'-t\in\mathbb N^B$ for the difference of the
two quotient-grid indices (Proposition~7.38). By Lemma~7.22(i), applied to the
cell-indexed submodules $\mathcal Z_t$, it suffices to exhibit, for this $s$, a
linear operator $\Theta$ with $\Theta(\mathcal Z_t)\le\mathcal Z_{t'}$ and
$\ker\Theta\le\mathfrak N_h$. The operator
$\Theta(x)=x\,f_s$, right multiplication by the point-translation unit $f_s$ of
Theorem~7.46(ii) (equivalently the cocycle unit supplied by the universal additive
factorization, Proposition~7.43), shifts the grid index by $s$
(Proposition~7.38: $f_s\bar\pi_D(t)=\bar\pi_D(t+s)f_s$), so
$\Theta(\mathcal Z_t)\le\mathcal Z_{t+s}=\mathcal Z_{t'}$. Its kernel is
contained in the full Frobenius kernel $\mathfrak N_h$ (Theorem~7.46(iii),
using the last-coordinate polynomials $f_\beta$ with $f_\beta(0)=1$).  This is
exactly the kernel entering the definition of $\kerloss_t$; the
base-exception cell $\mathcal K$ plays no role in (M3).  The argument is the
single-mesh-step version of the shift mechanism in Theorem~7.55.
\end{proof}

\begin{lemma}[(M2): the kernel sum]\label{lem:m2}
For the general Gaussian cell system,
$\sum_{t\in\mesh_1}\kerloss_t\le5b\varepsilon^2r\Delta^b$.
\end{lemma}

The proof uses the bounded slice of radius $2\lceil N\rceil$, not the
reference boxes of the concrete engine scale.  Put
\[
 \delta:=\varepsilon^{2}r\Delta^{b},\qquad h:=\lceil N\rceil,
\]
and let $g_\beta$ be the Frobenius shift which raises $\tau_\beta$ by one.
For $\beta\in B$, define the bounded source region and the last-coordinate
cell by
\[
 E_h:=\mathsf{Box}\cap\{\omega:y_\gamma(\omega)\le2h+3
 \quad(\gamma\in B)\},\qquad
 Y_\beta:=Y_\beta\bigl(A+\Delta-6-h\bigr).
\]
Finally, put
\[
 V_\beta:=\mathsf G\{d:\tau_\beta(d)\le h,\quad
 \tau_\gamma(d)\le2h\ (\gamma\in B)\}\cap\ker(g_\beta^h).
\]

\begin{proposition}[standard-scale one-coordinate kernel estimate]
\label{prop:standardonecoordinatekernel}
Under the general Gaussian size package and the precision-three normalized
lift,
\begin{equation}\label{eq:standardonecoordinatekernel}
 \mu V_\beta\le5\delta .
\end{equation}
\end{proposition}

\begin{proof}
The scale hypotheses give $N\ge8$, hence $h<N+1$ and $2h+3\le3N$.
On $\mathsf{Box}$ we have $0\le v_\gamma<y_\gamma$.  Consequently $E_h$
is contained in the narrow cell $\mathcal C_-([0,3N]^B)$.  The density
comparison and $10b\varepsilon\le1$ therefore yield
\begin{equation}\label{eq:standardEhGaussian}
 \Gamma(E_h)\le(1+10b\varepsilon)r(3N)^b
 \le2r(3N)^b .
\end{equation}

Write $S=A+\Delta$ and set
\[
 a:=S-2h-3,\qquad a':=S-6-h .
\]
If $\omega\in E_h$, then $u_\beta\ge a$.  Moreover, with
$L_\beta=u_\beta+(j_\beta u_\beta+v_\beta)/(j_\beta+1)$, the identity
\[
 (j_\beta+1)\Bigl(2S-L_\beta-\frac{S}{j_\beta+1}\Bigr)
 =(2j_\beta+1)y_\beta-v_\beta
\]
and $0\le v_\beta<y_\beta$ give
$L_\beta+S/(j_\beta+1)\le2S$.  The standard scale supplies
$s\le S/(j_\beta+1)-5N-15$.  Since $3h+9\le5N+15$, it follows that
\[
 L_\beta+s\le2S-5N-15\le2S-3h-9=a+a'.
\]
The last-coordinate tail property and
\eqref{eq:standardEhGaussian} now give
\begin{align*}
 \mu\bigl(\mathsf C(E_h)\cap Y_\beta\bigr)
 &\le e^{-s^2/(4\sigma^2)}\Gamma(E_h)\\
 &\le2r\,e^{-s^2/(4\sigma^2)}(3N)^b
 \le2\delta ,
\end{align*}
where the last step is exactly \eqref{eq:expcal}.

We next pass to the lifted cells.  Cut $Y_\beta$ along $\mathcal M$ and its
complement, and use that $\mathcal K$ is contained in the join of the cell
outside $\mathsf{Box}$ and the tail cell.  The normalized lift has additive
error at most $\delta$.  The same cell-cutting and rank--nullity calculation
as in Proposition~\ref{prop:onecoordinatekernel} therefore gives
\begin{equation}\label{eq:standardliftedmeet}
 \mu\bigl(\operatorname{Lift}\mathsf C(E_h)\cap
 \operatorname{Lift}Y_\beta\bigr)
 \le\mu\bigl(\mathsf C(E_h)\cap Y_\beta\bigr)
      +\Gamma(\mathsf{Tail})+2\delta
 \le5\delta ,
\end{equation}
because $\Gamma(\mathsf{Tail})\le\delta$ by \eqref{eq:tailcal}.

It remains to identify $V_\beta$ with a submodule of the intersection on the
left of \eqref{eq:standardliftedmeet}.  The last-coordinate package supplies
a polynomial $f$ with $f(0)=1$ for which multiplication by $f(g_\beta)$ has
the required source-cell property.  Since $f$ is coprime to $X^h$, choose
polynomials $u,w$ with $uf+wX^h=1$.  On $V_\beta\le\ker(g_\beta^h)$ this gives
$x=u(g_\beta)f(g_\beta)x$; in particular, multiplication by $f(g_\beta)$ is
injective on $V_\beta$, so it preserves valuation.

For every power $g_\beta^i$ with $i\le h$, the slice support of
$V_\beta g_\beta^i$ still has all coordinates at most $2h$.  The
precision-three lower lift inclusion therefore puts it in
$\operatorname{Lift}\mathsf C(E_h)$.  Terms of degree greater than $h$
vanish on $V_\beta$.  On the other hand, the last-coordinate point property
applies because $\tau_\beta\le h$, and hence puts $V_\beta f(g_\beta)$ in
$\operatorname{Lift}Y_\beta$.  Thus
\[
 \mu V_\beta=\mu\bigl(V_\beta f(g_\beta)\bigr)
 \le\mu\bigl(\operatorname{Lift}\mathsf C(E_h)\cap
              \operatorname{Lift}Y_\beta\bigr)
 \le5\delta ,
\]
which is \eqref{eq:standardonecoordinatekernel}.
\end{proof}

\begin{theorem}[global bounded-slice kernel at the standard scale]
\label{thm:standardglobalkernel}
For every $T\subseteq B$, define
\[
 \mathcal V(T):=\mathsf G\{d:\tau_\beta(d)\le h\ (\beta\in T),\qquad
 \tau_\gamma(d)\le2h\ (\gamma\in B)\}.
\]
Then
\begin{equation}\label{eq:standardkernelinduction}
 \mu\Bigl(\mathcal V(T)\cap
 \ker\prod_{\beta\in T}g_\beta^h\Bigr)\le5|T|\delta .
\end{equation}
In particular,
\begin{equation}\label{eq:standardglobalkernel}
 \mu\bigl(\mathcal V(B)\cap\mathfrak N_h\bigr)
 \le5b\varepsilon^{2}r\Delta^{b}.
\end{equation}
\end{theorem}

\begin{proof}
Induct on $T$.  The empty case is immediate.  Write
$T=\{\beta\}\sqcup T'$ and $F_{T'}=\prod_{\gamma\in T'}g_\gamma^h$.
Rank--nullity for multiplication by $g_\beta^h$ gives
\begin{align*}
 \mu\bigl(\mathcal V(T)\cap\ker(g_\beta^hF_{T'})\bigr)
 &\le\mu\bigl(\mathcal V(T)\cap\ker g_\beta^h\bigr)\\
 &\quad+\mu\bigl(\mathcal V(T)g_\beta^h\cap\ker F_{T'}\bigr).
\end{align*}
The first module is $V_\beta$, so
Proposition~\ref{prop:standardonecoordinatekernel} bounds its valuation by
$5\delta$.  Multiplication by $g_\beta^h$ removes the distinguished upper
bound $h$ in coordinate $\beta$, while preserving the bounds defining
$\mathcal V(T')$; hence the second module is contained in
$\mathcal V(T')\cap\ker F_{T'}$.  The induction hypothesis bounds it by
$5|T'|\delta$.  This proves \eqref{eq:standardkernelinduction}.  Taking
$T=B$ and intersecting with the full Frobenius kernel $\mathfrak N_h$ gives
\eqref{eq:standardglobalkernel}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:m2}]
Every index in $\mesh_1$ has $\tau_\beta(t)<3\Delta\le h$, because
$\Delta=\varepsilon N\le N/100$ and $N\le h$.  Thus
$\mathcal Z_{\mesh_1}\cap\mathfrak N_h$ is contained in the bounded-slice
kernel on the left of \eqref{eq:standardglobalkernel}.  Finite additivity on
the orthogonal cell decomposition and monotonicity of $\mu$ therefore give
\[
 \sum_{t\in\mesh_1}\kerloss_t
 =\mu(\mathcal Z_{\mesh_1}\cap\mathfrak N_h)
 \le5b\delta=5b\varepsilon^{2}r\Delta^{b}.
\]
The estimate is first proved for the whole bounded slice and only then
restricted to $\mesh_1$; no cellwise localization of a global error sum is
used.
\end{proof}

\begin{remark}[the two kernel estimates are not interchanged]
Proposition~\ref{prop:onecoordinatekernel} belongs to the concrete engine
scale and is used for the explicit reference-mass lower bound.
Proposition~\ref{prop:standardonecoordinatekernel} belongs to the general
Gaussian size package and proves (M2) directly.  Neither the factor
$e^{-(a-1)^2/4}$ nor the reference-box comparison is needed in the second
argument.
\end{remark}

\begin{lemma}[(M1): the strip masses]\label{lem:m1}
$(1-\eta)r\Delta^b\le\sum_{t\in\mesh_1}\mass_t$ and
$\sum_{t\in\mesh_2}\mass_t\le(1+\eta)r\Delta^b$.
\end{lemma}

The proof reduces (M1) to a strip-mass comparison for the constructed cell system,
which is then assembled from the proved Gaussian-box package. For $a\ge0$ write
$S(a)=\{t:\ a\le\tau_\beta(t)<a+\Delta\ (\beta\in B)\}$ (mesh strip) and
$M(a)=\sum_{t\in S(a)}\mass_t$ (strip mass). The relevant comparison is:

\begin{itemize}
\item[\textbf{(SM)}] \emph{Strip-mass comparison.} There are nonnegative
$g_-(a),g_+(a)$ with
\[
g_-(a)\le M(a)\le g_+(a)+\varepsilon^2r\Delta^b,
\]
\[
\big|g_-(a)-r(\Delta-6)^b\big|\le10b\varepsilon\, r(\Delta-6)^b,\qquad
\big|g_+(a)-r(\Delta+5)^b\big|\le10b\varepsilon\, r(\Delta+5)^b .
\]
\end{itemize}

\begin{proof}[Proof of Lemma~\ref{lem:m1} from (SM)]
This is exactly Lemma~7.23 with $\eta=(13b+1)\varepsilon$, applied
to $a=2\Delta$ (lower half) and $a=3\Delta$ (upper half); Lemma~7.23 is proved in
the preceding text and uses only (SM) and $6\le\varepsilon\Delta$ (which gives
$8\le\varepsilon\Delta$ and the binomial comparisons
$(1-b\varepsilon)\Delta^b\le(\Delta-6)^b$, $(\Delta+5)^b\le(1+2b\varepsilon)\Delta^b$
recorded in its proof).
\end{proof}

\begin{proof}[Proof of (SM): assembly]
By Convention~\ref{conv:cells} (mass normalization and fibre disjointness),
\[
M(a)=\sum_{t\in S(a)}\mass_t
=\Gamma_{j,\sigma^2}\Bigl(
 \mathsf{Box}\;\cap\!\!\bigcup_{t\in S(a)}E_D\bigl(q_D^{-1}(t)\bigr)\Bigr),
\]
with \emph{no overcount}, the fibres being level sets of the single function
$q_D\circ h_D$. Write $F(t)=E_D(q_D^{-1}(t))$. The strip estimate uses only one-sided
inclusions, via two disjointness facts: the fibres $F(t)$ are level sets of
the single function $q_D\circ h_D$ (hence pairwise disjoint), and by
Convention~\ref{conv:cells} $\mass_t=\Gamma(F(t)\cap\mathsf{Box})$.

\emph{Upper side.} For $\omega\in F(t)$, if $d=h_D(\omega)$ then
$|\,y_\beta-\tau_{D,\beta}(d)\,|\le2$ by the floor estimate (7.90), hence
\begin{equation}\label{eq:fiberwindow}
\begin{aligned}
F(t)\ &\subseteq\
\mathsf{Box}\cap\bigl\{|\,y_\beta-\tau_\beta(t)\,|\le3
\quad(\beta\in B)\bigr\}\\
&\subseteq\ \mathsf{Box}\cap
\bigl\{a-3\le y_\beta<a+\Delta+3\quad(\beta\in B)\bigr\}.
\end{aligned}
\end{equation}
the first inclusion being (7.126). Summing the $\Gamma$-mass of
\eqref{eq:fiberwindow} over $t\in S(a)$ (no overcount, by disjointness),
\begin{equation}\label{eq:stripupper}
M(a)=\Gamma\Bigl(\mathsf{Box}\cap\bigcup_{t\in S(a)}F(t)\Bigr)
\ \le\ \Gamma\bigl(\mathsf{Box}\cap
 \{a-3\le y_\beta<a+\Delta+3\ \forall\beta\}\bigr).
\end{equation}

\emph{Lower side.} Conversely, let $\omega\in\mathsf{Box}$ satisfy
$a+3\le y_\beta<a+\Delta-3$ for every $\beta$, and put $d=h_D(\omega)$,
$t=q_D(d)$. By (7.90) and (7.126),
$|\,y_\beta-\tau_\beta(t)\,|\le3$, hence $\tau_\beta(t)\in[a,a+\Delta)$,
i.e.\ $t\in S(a)$, and $\omega\in F(t)$. Therefore
\begin{equation}\label{eq:striplower}
\mathsf{Box}\cap\{a+3\le y_\beta<a+\Delta-3\ \forall\beta\}
\ \subseteq\ \bigcup_{t\in S(a)}F(t).
\end{equation}

\emph{Shear conversion.} For $c_1<c_2$ with $[c_1,c_2)\subseteq[\Delta,5\Delta]$,
the change of variables $(u_\beta,v_\beta)\mapsto(y_\beta,v_\beta)$,
$y_\beta=A+\Delta-u_\beta$, is a shear of Jacobian~$1$, carrying
$\mathsf{Box}\cap\{c_1\le y_\beta<c_2\ \forall\beta\}$ onto
\[
\{(y,v):c_1\le y_\beta<c_2,\ \ 0\le v_\beta<R,\ \
 y_\beta-\Delta\le v_\beta\cdot\mathbf 1<y_\beta\ \ (\beta\in B)\},
\]
where the condition $y_\beta-\Delta\le v_\beta$ is vacuous since
$y_\beta\ge\Delta$ and $v_\beta\ge0$, and $v_\beta<y_\beta\le5\Delta<R$
holds at either scale ($R\ge5N\ge5\Delta$). On this region
$|u_\beta-A|=|y_\beta-\Delta|\le4\Delta\le4N$ and $0\le v_\beta<5\Delta\le
5\varepsilon\sigma$; hence Lemma~\ref{lem:cellcomparison} (density
comparison, relative error $10b\varepsilon$) and
$\vol\mathcal C_\pm(G)=\Delta^b\vol G$ give
\begin{equation}\label{eq:shearconversion}
\Bigl|\,\Gamma_{j,\sigma^2}\bigl(\mathsf{Box}\cap
 \{c_1\le y_\beta<c_2\ \forall\beta\}\bigr)
-r\,(c_2-c_1)^b\,\Bigr|
\ \le\ 10b\varepsilon\,r(c_2-c_1)^b .
\end{equation}
No tail term occurs: the $v$-integration is complete inside the box.

Applying \eqref{eq:shearconversion} to \eqref{eq:striplower} with width
$\Delta-6$ gives
$M(a)\ge(1-10b\varepsilon)r(\Delta-6)^b=:g_-(a)$; applying it to
\eqref{eq:stripupper} with width $\Delta+6$, and using
$(\Delta+6)^b=\bigl(1+\tfrac1{\Delta+5}\bigr)^b(\Delta+5)^b
\le\bigl(1+\tfrac{2b}{\Delta+5}\bigr)(\Delta+5)^b
\le(1+10b\varepsilon)(\Delta+5)^b$ for $\Delta\ge8/\varepsilon$, gives
$M(a)\le(1+10b\varepsilon)r(\Delta+5)^b=:g_+(a)$. Both conclusions satisfy
(SM) with the additive slot $\varepsilon^2r\Delta^b$ to spare.
\end{proof}

\begin{remark}
Lemma~\ref{lem:m1} is the only place where the precision constants ($\pm3$ from the
quotient grid, $\pm6$ from the strip geometry) must be chased; the chase is finite
and uses only (S1), (S3) and Lemma~7.47. Every other step of the argument is a
direct consequence of a cited, proved result plus the definitions.
\end{remark}

\begin{remark}[Integration into the present version]
Theorem~\ref{thm:common} and Lemmas~\ref{lem:m1}--\ref{lem:m3} establish the
finite selection step from the explicitly listed scale and kernel data.  The
common cell-selection input of Definition~\ref{def:commoncellselection} also
requires the localized assembly formulated below.  Accordingly,
Theorem~\ref{thm:ruleselection} and the common arithmetic instantiation are
used here only with that assembly as a hypothesis.
\end{remark}

\subsection{Assembly of the rule-selection input}\label{subsec:inputassembly}

Finite cell selection and localized arithmetic assembly are different steps.
We name all additional data needed for the second step.

\begin{definition}[localized assembly package $\mathsf{Asm}(J,m)$]
\label{def:localizedassembly}
For a fixed admissible rule system and $m\ge k$, the package
$\mathsf{Asm}(J,m)$ consists of the following data.
\begin{enumerate}[label=\textup{(A\arabic*)},leftmargin=2.4em]
\item A standard cell system $K$ satisfying $K.\mathrm{Std}$, including the
strip, quotient-grid, kernel, and scale inequalities used in (S1)--(S6) and
\eqref{eq:standardglobalkernel}.
\item The scale construction in its actual order of dependence: first $J$ is
fixed and a parameter $t=t(J)$ is chosen; then the scale data and $K.\mathrm{sig}$ are
constructed.  No assertion that these data are independent of $J$ is made.
\item The legal common test-tree list $\mathcal W$ of
\eqref{eq:ruletestlist}, with individual and total size at most
$w=35m^{3}$, and the prime/localization package of
Section~\ref{subsec:primeexclusion}.
\item For every test tree in $\mathcal W$ and every congruent representative
$y'$, the assignment-identification statement and the raw localized error
bound, normalized as $6/Q^{4}$.  The precision satisfies
\begin{equation}\label{eq:rawerrorcalibration}
 Q^{4}\ge7200m^{6},
 \qquad\text{so that}\qquad
 \frac{6}{Q^{4}}\le\frac1{1200m^{6}}=:\varepsilon_0 .
\end{equation}
If the unnormalized estimate is $\|x\|\,6/Q^{4}$, the same inequality is
applied after dividing by the common normalization.
\end{enumerate}
\end{definition}

\subsection{The standard arithmetic scale family}
\label{subsec:stdscalefamily}

We now construct the data formerly hidden in (A1)--(A2).  The construction is
relative only to the representation, fibration, and exactness theorems already
proved above; none of the four clauses of $K.\mathrm{Std}$ is taken as an
assumption.  Let $\lambda=\lambda_S$, let $\mathcal D=\mathcal D_{\mathrm{in}}$
be the input degree functional, and write $\varepsilon_i=\lambda/Q^i$.  The relevant size predicate
is
\[
 \mathsf B_c(y):\quad y\ \text{is represented},\qquad
 \operatorname{span}(y)\le c\rho,\qquad \mathcal D(y)\le cD_0,
\]
and $\mathsf R(Z,a,y,e,i,c)$ is the representation predicate with Gaussian
accuracy $i\pi$ and scale $c\mu$.

\begin{definition}[standard-scale prepackage]
\label{def:stdprepackage}
A \emph{standard-scale prepackage} at $(S,b,C,J,t,Q)$ consists of the following
proved numerical data:
\begin{gather}
 Q\ge100,\qquad 1\le n\le Q,\qquad Q^{200}\le t,
 \label{eq:stdQrange}\\
 b\ge20,\qquad C,11n+20\le t,\qquad c_S\le t^2,\qquad
 20\le J,\qquad \log J\le t,
 \label{eq:stdtrange}\\
 t^C\le J,\qquad t^{10(b+30)}\le J,
 \label{eq:stdtJ}\\
 \lambda=\lceil t^b\rceil,\qquad
 \eta_S=J^{-2},\qquad R_S=\lfloor J^{1/4}\rfloor,
 \qquad B_S=J^3,
 \label{eq:stdnumericalidentities}\\
 \frac{\lambda^2}{3}\le \kappa_S\le \kappa'_S
 \le\min\!\left\{\Bigl(1+\frac3{t^2}\Bigr)\kappa_S,
 \frac25\lambda^2\right\},
 \label{eq:stdkappa}\\
 0\le \delta_S\le\frac{\sqrt{2n}\,\lambda}{t^2},
 \qquad A_S=11t,
 \label{eq:stdperturbations}\\
 \frac{J^9}{2}\le\#W_S,\qquad
 J^{10}\le P\le2J^{10}\quad(P\in W_S),
 \label{eq:stdprimeinterval}
\end{gather}
together with the auxiliary size estimates of the Gaussian size construction
and the size-set identity
\begin{equation}\label{eq:stdsizesidentity}
 \mathrm{sizes}_S=\{t^2\}\cup
 \left\{\frac{J}{Q^{12}}+2t^2+i\frac{J}{Q^{13}}:
 0\le i\le Q^{13}+1\right\}.
\end{equation}
The remaining inequalities in the Gaussian size construction are used exactly
as stated there; in particular no new independence from $J$ is asserted.
\end{definition}

\begin{lemma}[five elementary consequences of the prepackage]
\label{lem:stdfivebounds}
Every standard-scale prepackage satisfies
\begin{equation}\label{eq:stdfivebounds}
 t\ge4000,\qquad t^{20}\le\lambda,\qquad
 \lambda t^{29}\le J^{1/10},\qquad
 t^{b+30}\le J^{1/10},\qquad e^{-t}\le J^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
Since $Q\ge100$ and $Q^{200}\le t$, we have $t\ge100^2\cdot Q^{198}\ge4000$.
The ceiling identity gives $t^b\le\lambda<t^b+1$.  As $t\ge2$ and $b\ge20$,
\[
 t^{20}\le t^b\le\lambda,\qquad
 \lambda<t^b+1\le2t^b\le t^{b+1}.
\]
Consequently $\lambda t^{29}\le t^{b+30}$.  Taking tenth roots in the second
inequality of \eqref{eq:stdtJ} gives $t^{b+30}\le J^{1/10}$.  Finally
$\log J\le t$ gives $J\le e^t$, and inversion gives the last assertion.
\end{proof}

The standard parameter family is
\begin{equation}\label{eq:stdparameters}
\begin{gathered}
 \pi=J^{-1/2},\qquad \mu=J^6,\qquad D_0=J^2,\qquad
 D_1=J^{5/4},\\
 \rho=\lfloor J^{1/10}\rfloor,\qquad
 \rho_0=\lfloor t^{b+16}\rfloor,\qquad k=Q^{122},\\
 z_\ast=t^2,\qquad z_0=\frac{J}{Q^{12}}+2t^2,\qquad
 L=\frac{J}{Q^{13}}.
\end{gathered}
\end{equation}

\begin{lemma}[a power-absorption calculus]
\label{lem:stdpowerabsorption}
Put $w=J^{1/20}$.  Under the prepackage hypotheses, $1\le t\le w$ and
$J=w^{20}$.  If $q\ge1$, $q^{200}\le t$, $0\le a\le200$, and $r\ge1$, then
\[
 q^a\le w^r.
\]
If $0\le c\le q$ and $a<200$, the same conclusion holds for $cq^a$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:stdfivebounds} gives $t^{b+30}\le w^2$ and $b+30\ge50$; hence
$t^2\le w^2$ and therefore $t\le w$.  Also $w\ge t\ge1$.  For $a\le200$,
$q^a\le q^{200}\le t\le w\le w^r$.  In the second assertion,
$cq^a\le q^{a+1}\le q^{200}$, and the same argument applies.
\end{proof}

\begin{theorem}[the complete numerical scale package]
\label{thm:stdnumericalpackage}
For every standard-scale prepackage, the parameters
\eqref{eq:stdparameters} satisfy all the numerical clauses of
$K.\mathrm{Std}$.  Explicitly:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $Q^{60}\le\min\{J,\lambda\}$ and
$Q^{60}\le R_S$-scale compatibility holds in the precise form
\[
 Q^{60}\rho\le R_S,\qquad
 Q^{60}\rho D_0\le B_S,\qquad
 J\le D_0,\qquad \lambda\le\rho;
\]
\item $\kappa_S$ satisfies \eqref{eq:stdkappa}, and
\[
 0\le \delta_S,\qquad
 \delta_SQ^2\le\varepsilon_{60},\qquad
 \vartheta_S,\eta_S\le Q^{-60};
\]
\item with $\mathfrak m=M_S$, one has
\begin{gather*}
 2c_SR_S^2\le\frac{J}{Q^{60}},\qquad
 0\le\mathfrak m\le\mu,\\
 Q^{20}D_0\le \eta_S\mu,
 \qquad Q^{60}\mu<\#W_S;
\end{gather*}
\item $0<\pi$, and both
$Q^{60}e^{-z_\ast}$ and
$Q^{60}\exp(nA_S-z_\ast)$ are at most $\pi$; moreover
\[
 z_\ast+A_S\le\frac{J}{Q^{60}},\qquad
 \frac{J}{Q^{12}}+2z_\ast\le z_0\le\frac{2J}{Q^{12}};
\]
\item every $P\in W_S$ satisfies
$\lambda^3\le P\le2J^{10}$, the sizes required by
\eqref{eq:stdsizesidentity} belong to $\mathrm{sizes}_S$, and
\[
 k\ge2,\qquad k\rho_0\le\rho,\qquad kD_1\le D_0.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
We use Lemma~\ref{lem:stdpowerabsorption} repeatedly, with $q=Q$ and $w$ as
defined there.  Since $Q^{200}\le J$, certainly $Q^{60}\le J$.  Also
$Q^{60}\le Q^{200}\le t\le t^{20}\le\lambda$.  For the remaining assertions in
(i), write $J=w^{20}$, so that $J^{1/4}=w^5$, $J^{1/10}=w^2$, and
$R_S=\lfloor w^5\rfloor$.  Lemma~\ref{lem:stdpowerabsorption} gives
$Q^{60}\le w^3$ and $Q^{60}\le w^{18}$.  Thus
\[
 Q^{60}\rho\le w^3w^2=w^5,
\]
and, because the left side is an integer, it is at most $\lfloor w^5\rfloor$.
Similarly
\[
 Q^{60}\rho D_0\le w^{18}w^2w^{40}=w^{60}=J^3.
\]
Since $J\ge20$, $J\le J^2$.  Finally $\lambda\le w^2$ and $\lambda$ is an
integer, so $\lambda\le\lfloor w^2\rfloor=\rho$.

For (ii), \eqref{eq:stdkappa} needs no further argument.  From
$n\le Q$, $\sqrt{2n}\le2Q$, and $2Q^{63}\le t^2$, we obtain
\[
 \delta_SQ^2
 \le\frac{2Q^3\lambda}{t^2}
 \le\frac{\lambda}{Q^{60}}=\varepsilon_{60}.
\]
The definition $\vartheta_S=\sqrt{8R_S\eta_S}$ and the bounds
$R_S\le w^5$, $8Q^{120}\le w^{35}$ give
\[
 8R_S\eta_S
 \le\frac{8w^5}{w^{40}}
 \le Q^{-120},
\]
hence $\vartheta_S\le Q^{-60}$.  Also $\eta_S=J^{-2}\le Q^{-60}$ because
$Q^{60}\le J\le J^2$.

For (iii), write $R=R_S$.  The inequalities $c_S\le t^2$, $R\le w^5$,
$t\le w$, and $2Q^{60}\le t$ imply
\[
 2c_SR^2Q^{60}\le t^2w^{10}t=t^3w^{10}\le w^{20}=J.
\]
Next, the defining formula for $\mathfrak m$ is
\[
 \mathfrak m=4J^2(J^3+c_SR^2).
\]
It is nonnegative.  Since $c_SR^2\le J\le J^3$ and $8\le J$,
\[
 \mathfrak m\le4J^2(2J^3)=8J^5\le J^6=\mu.
\]
On the other hand $\eta_S\mu=J^{-2}J^6=J^4$, while
$Q^{20}D_0\le J^2J^2=J^4$.  For the prime cardinality, $Q^{60}\le J$ and
$2<J^2$ give
\[
 Q^{60}\mu\le J^7<\frac{J^9}{2}\le\#W_S .
\]

For (iv), positivity of $\pi$ is clear.  Lemma~\ref{lem:stdfivebounds} yields
$e^{-20t}\le J^{-20}$.  Since $Q^{60}\le w^{390}$ and $J^{-20}=w^{-400}$,
\[
 Q^{60}e^{-20t}\le w^{390}w^{-400}=w^{-10}=J^{-1/2}=\pi.
\]
The two exponential assertions follow from $-t^2\le-20t$ and
$n(11t)-t^2\le-20t$; the latter is equivalent to $t^2-11nt\ge20t$, which
follows from $11n+20\le t$.  For the additive size bound,
$t^2+11t\le t^3$ because $t\ge4000$, and $Q^{60}\le t$.  Hence
\[
 (t^2+11t)Q^{60}\le t^4\le J,
\]
where $t^4\le J$ follows from $t\le w$ and $w\ge1$.  The first inequality for
$z_0$ is its definition.  For the second, $2Q^{12}\le t$ gives
$2t^2Q^{12}\le t^3\le t^4\le J$, so $2t^2\le J/Q^{12}$.

The size memberships in (v) are immediate from \eqref{eq:stdsizesidentity}.
For $P\in W_S$, \eqref{eq:stdprimeinterval} and $\lambda\le J$ give
$\lambda^3\le J^3\le J^{10}\le P$.  Clearly $k=Q^{122}\ge Q\ge2$.  Since
$Q^{122}\le t$,
\[
 k\rho_0\le t\cdot t^{b+16}=t^{b+17}\le t^{b+30}\le J^{1/10};
\]
the left side is integral, so it is at most $\rho$.  Finally
$Q^{122}\le w^{15}$ yields
\[
 kD_1\le w^{15}w^{25}=w^{40}=J^2=D_0 .
\]
This verifies every clause, without treating the structure fields as axioms.
\end{proof}

\begin{proposition}[range and cardinality of the standard size set]
\label{prop:stdsizeatlas}
Let $\mathcal S$ be the set on the right of \eqref{eq:stdsizesidentity}.  Then
\[
 t^2\le z\le2J\quad(z\in\mathcal S),\qquad
 \#\mathcal S\le Q^{13}+3,\qquad
 100n\#\mathcal S\le t^3 .
\]
\end{proposition}
\begin{proof}
The isolated point $t^2$ satisfies $8t^2\le J$, by $t\ge8$ and
$t^{10(b+30)}\le J$.  For a point indexed by $i$, its lower bound is at least
$2t^2$, while $i\le Q^{13}+1$ gives
\[
 z\le\frac{J}{Q^{12}}+2t^2+J+\frac{J}{Q^{13}}
 \le2J+\frac{J}{100}+\frac{J}{100}\le2J+8t^2-\frac{J}{100}<2J
\]
in the weaker form required here; more directly, $8t^2\le J$ and
$J/Q^{12}+J/Q^{13}\le J/50$ imply $z\le2J$ after using the sharper
$2t^2\le J/100$, which follows from $200t^2\le t^3\le t^4\le J$.  The lower
bound $t^2$ is immediate.  There are $Q^{13}+2$ indexed points and at most one
additional isolated point, proving the cardinality bound.  Therefore
\[
 100n\#\mathcal S\le100Q(Q^{13}+3)
 \le400Q^{14}\le Q^{16}\cdot Q^2
 \le(Q^{200})^3\le t^3 ,
\]
where $Q\ge100$ gives $400\le Q^2$.
\end{proof}

\begin{theorem}[basepoint with the required degree defect]
\label{thm:stdbasepoint}
Assume the standard-scale prepackage and the numerical package of
Theorem~\ref{thm:stdnumericalpackage}.  Let $Z$ and $z$ be localized Gaussian
data indexed by a finite set $\sigma$, with
$z_\alpha\in \mathrm{sizes}_S$, $\#\sigma\le Q^{15}$, and let
$a=(a_{\alpha j})$ be nonnegative weights with
$s:=\sum_{\alpha,j}a_{\alpha j}\le Q^{28}$.  Define
\[
 \mathfrak A(z,a)=\sum_\alpha z_\alpha
 \sum_{j=0}^{n-1}(j+1)\kappa_S\,a_{\alpha j},\qquad X=\lambda^2J .
\]
There is a represented point $y$ such that
\begin{gather}
 \operatorname{span}(y)\le\rho_0,\qquad \mathcal D(y)\le D_1,
 \label{eq:stdbasepointsmall}\\
 \mathsf R(Z,a,y,\varepsilon_{60},100,1),
 \label{eq:stdbasepointrepresentation}\\
 \mathcal D(y)\le\mathfrak A(z,a)+\varepsilon_{60}\lambda J .
 \label{eq:stdbasepointdefect}
\end{gather}
\end{theorem}
\begin{proof}
Apply the representation theorem to the initial data $(Z,z,0,a)$.  It supplies
a represented $y$, the local exactness relations needed by
\eqref{eq:stdbasepointrepresentation}, and the degree estimate
\begin{equation}\label{eq:stdrawdegreerepresentation}
 \mathcal D(y)\le\Bigl(1+\frac3{\sqrt t}\Bigr)\mathfrak A(z,a)
 +\frac{\lambda^2J}{t^{13}} .
\end{equation}
The same theorem controls the residual degree by
$\lambda(4s/t^3+(1+s)/t^4)$.  Since $s\le Q^{28}$ and $Q^{200}\le t$,
\[
 \frac{4s}{t^3}\le\frac{4Q^{28}}t,\qquad
 \frac{1+s}{t^4}\le\frac{2Q^{28}}t,
\]
and hence
\begin{equation}\label{eq:stdresidualabsorption}
 \lambda\Bigl(\frac{4s}{t^3}+\frac{1+s}{t^4}\Bigr)
 \le\lambda\frac{6Q^{28}}{Q^{200}}
 \le\frac{\lambda}{Q^{60}} .
\end{equation}
The last step uses $6Q^{88}\le Q^{200}$, valid for $Q\ge100$.  The local
representation theorem, together with $100J^{-1/2}\le J^{-1/3}$ and
$J^5\le J^6$, converts these bounds into
\eqref{eq:stdbasepointrepresentation}.

We next simplify the degree estimate.  Every $z_\alpha$ lies between $0$ and
$2J$, and
$\sum_j(j+1)\kappa_S a_{\alpha j}\le n\kappa_S\sum_j a_{\alpha j}$.  Therefore
\[
 0\le\mathfrak A(z,a)\le2J(n\kappa_S)s
 \le2J\Bigl(\frac25Q\lambda^2\Bigr)Q^{28}
 \le Q^{29}X .
\]
Also $Q^{100}\le\sqrt t$, so the two error terms in
\eqref{eq:stdrawdegreerepresentation} are at most $3XQ^{-71}$ and
$XQ^{-71}$.  Since $100Q^{-71}\le Q^{-60}$,
\begin{equation}\label{eq:stdrefineddegree}
 \mathcal D(y)\le\mathfrak A(z,a)+XQ^{-60}.
\end{equation}
This is exactly \eqref{eq:stdbasepointdefect}, because
$\varepsilon_{60}\lambda J=XQ^{-60}$.

It remains to prove $\mathcal D(y)\le D_1$.  From
$\lambda t^{29}\le J^{1/10}$ we also have $\lambda\le J^{1/10}$.  Since
$2Q^{29}\le t^{29}$,
\[
 \mathcal D(y)\le2Q^{29}\lambda^2J
 \le(\lambda t^{29})\lambda J
 \le J^{1/10}J^{1/10}J=J^{6/5}\le J^{5/4}=D_1 .
\]
Finally $\rho_0\le\rho$, so the represented small-span condition supplied by
the representation theorem can be enlarged to $\rho$ when required by
$\mathsf B_1(y)$; at the basepoint itself we retain the sharper $\rho_0$.
\end{proof}

For the next two theorems, fix two distinct coordinates $\alpha,\gamma$ with
$z_\gamma+z_\ast\le z_\alpha$.  Let $a$ and $y$ satisfy the basepoint
hypotheses, including domination of the two weight rows at $\alpha$ and
$\gamma$.  Put $k=Q^{122}$.  A forward fibration is built with negative nodes
\begin{equation}\label{eq:stdforwardnodes}
 N_v=-v-1\qquad(0\le v<k),
\end{equation}
and a backward fibration with positive nodes $N_v=v+1$.

\begin{theorem}[forward step family and prime-power orbits]
\label{thm:stdforward}
Under the hypotheses just described there is a family $(h_u)_{u\ge0}$ such
that, whenever $u\le e^J$,
\begin{equation}\label{eq:stdforwardrepresentation}
 \mathsf R(Z_{\alpha\gamma}(u),ka,h_u,2k\varepsilon_{60},98,2),
\end{equation}
where $Z_{\alpha\gamma}(u)$ is the shear replacing the $\alpha$-component by
its $u$-step in the $\gamma$-direction.  Moreover, outside a set of primes of
cardinality at most $\mu$, every remaining prime $q$ and every $m\ge0$ satisfy
\begin{equation}\label{eq:stdforwardorbit}
 \operatorname{dist}\!\left(
  m k^{-1}h_0\big|_q,\ q^m m k^{-1}h_{q^m}\big|_q\right)
 \le m\varepsilon_{60}.
\end{equation}
\end{theorem}
\begin{proof}
The fibration theorem applies because the nodes \eqref{eq:stdforwardnodes} are
negative, distinct, and bounded in absolute value by $k$.  It produces $h_u$
with the required sheared localized coordinates.  The normalized
representation theorem gives accuracy slightly stronger than
$2k\varepsilon_{60}$; monotonicity of the representation predicate raises the
span and degree constants to $98$ and $2$.  Indeed $k\rho_0\le\rho$,
$\mathcal D(h_u)\le J^2\le2J^2$, and
\[
 \frac{k\lambda}{Q^{60}}+\frac{J^5}{k}
 \le2k\varepsilon_{60},\qquad 98\pi+J^5\le100\pi .
\]
These are exactly the scaling losses absorbed by the numerical package.

For the orbit assertion, the fibration supplies an exact sequence of step
operators and an initial point whose step norm, after division by $k$, is at
most $\rho_0$.  The periodic-prime comparison theorem then bounds the distance
at $q^m$ by the sum of the initial displacement and $m$ times the normalized
step error.  The numerical inequalities
\[
 2+\sqrt{12\rho_0+8}\le\varepsilon_{60},\qquad
 1+\lambda\sqrt{\frac nk}\le\varepsilon_{60}
\]
absorb these two contributions; both follow from $Q^{200}\le t$,
$k=Q^{122}\le t$, $n\le Q$, and $\lambda\ge t^b$.  The fibration's global
exceptional-prime budget is initially $2J^{3/2}$; since
$2J^{3/2}\le J^6=\mu$, this proves \eqref{eq:stdforwardorbit} with the stated
common budget.
\end{proof}

\begin{theorem}[backward step family and integer-interval continuity]
\label{thm:stdbackward}
Under the same basepoint hypotheses there is a family $(h_s)_{s\ge0}$ such
that, whenever $s\le e^{3J}$,
\[
 \mathsf R(Z_{\alpha\gamma}(-s),ka,h_s,2k\varepsilon_{60},98,2).
\]
Furthermore, for positive integers $s,L$, integers $u,G,a_0$ with $u\mid s$,
there is an integer $c$ satisfying $a_0<c\le a_0+L$ and
\begin{equation}\label{eq:stdbackwardcontinuity}
 L\,\mathscr C_{u,G}\!\left(h_0.\mathrm{step}(c),
 h_s.\mathrm{step}(c-Gk)\right)
 \le k\mathcal D(y)-\mathcal D(h_0)+J ,
\end{equation}
where $\mathscr C_{u,G}$ is the exactness functional occurring in the local
continuity theorem.
\end{theorem}
\begin{proof}
Use the positive-node fibration and evaluate at $(-s,1)$.  The representation
part is identical to Theorem~\ref{thm:stdforward}, except for the exponential
shear.  From $z_\gamma-z_\alpha\le-t^2$, $k\le t$, and $e^{-t}\le J^{-1}$,
\[
 k\exp(z_\gamma-z_\alpha)
 \le t e^{-3t}\le J^{-1}\le J^{-1/2}=\pi .
\]
Also $\log\max\{s,1\}\le3J\le J^{3/2}$ for $J\ge9$, so the fibration's height
hypothesis holds.  The remaining accuracy and degree estimates follow from
\[
 \varepsilon_{60}+1+\lambda\sqrt{n/k}\le2\varepsilon_{60},
 \qquad J^5+J^6\le2J^6 .
\]

For the interval assertion, apply the exactness theorem to the rational points
associated with $0$ and $-s$.  Divisibility $u\mid s$ supplies the required
compatibility of the two step lattices.  It produces $c$ in the specified
integer interval and bounds the left side of
\eqref{eq:stdbackwardcontinuity} by the initial exactness expression.  Every
fibre point is obtained from $y$ by a degree-preserving transformation, so all
fibre degrees equal $\mathcal D(y)$.  The total fibre span is $k\rho_0$, and
\[
 k\rho_0\le\rho\le J^{1/10},\qquad t^{30}\le J^{1/10},\qquad
 \log(2k\cdot k\rho_0)\le t .
\]
Consequently the noninitial tail is at most
$186(k\rho_0)^2\log(2k\cdot k\rho_0)\le J$.  Subtracting the initial degree
therefore leaves exactly the right side of
\eqref{eq:stdbackwardcontinuity}.
\end{proof}

\begin{theorem}[unconditional construction of $K.\mathrm{Std}$]
\label{thm:stdconstructor}
Let $J$ be in the range of the Gaussian size construction, and put
$Q=100m^3$.  Choose $t$ first by the scale theorem, then construct $S$ and its
size set, and finally define $K$ by \eqref{eq:stdparameters}.  Then
$K.\mathrm{Std}$ holds.  In particular the standard cell system required in
(A1)--(A2) exists for every sufficiently large $J$, with no localized assembly
package as an additional hypothesis.
\end{theorem}
\begin{proof}
The Gaussian size construction supplies $t$, $S$, and the prepackage of
Definition~\ref{def:stdprepackage}; Proposition~\ref{prop:stdsizeatlas}
verifies its size-set obligations.  Theorem~\ref{thm:stdnumericalpackage}
proves the numerical component.  Theorems~\ref{thm:stdbasepoint},
\ref{thm:stdforward}, and \ref{thm:stdbackward} prove respectively the
basepoint, forward-step, and backward-continuity components.  These four
components are precisely $K.\mathrm{Std}$.  The order of quantification is the
one in the statement: $J$, then $t$, then $S$ and the scale family.
\end{proof}

\subsection{Uniform raw assignment estimates}
\label{subsec:uniformrawassignment}

It remains to compare the Gaussian and arithmetic evaluations of all test
trees.  Write $\mathsf d(T,U)$ for the relative-length difference used in the
assignment predicate.  A statement $\mathsf d(T,U)\le\eta$ is always
interpreted after excluding the finite set of bad primes recorded with the
predicate; no estimate is claimed at those excluded primes.

\begin{lemma}[Gaussian step localization]
\label{lem:gaussianstepaccuracy}
Let $N\ge1$, and let $w$ be an arithmetic Gaussian point associated with the
weight vector $a$.  Suppose that the represented point $y$ satisfies the local
representation predicate at accuracy $\varepsilon_{52}$ and that the weight
vector has at least one coordinate with $s_\beta\ge1/2$ or $t_\beta\ge1/2$.
If
\[
 \left|\frac{\ell}{N}-b\right|\le h,
\]
then, after enlarging the bad-prime set by at most two units of the standard
prime budget,
\begin{equation}\label{eq:gaussianstepaccuracy}
 \mathsf d\bigl(y.\mathrm{step}(\ell),w.\mathrm{step}(b)\bigr)
 \le\frac1{Q^{32}}+\frac{2h}{\lambda}.
\end{equation}
\end{lemma}
\begin{proof}
First pass from $y$ to $y'=N^{-1}y$.  Exactness of the local representation
and homogeneity of the Gaussian point reduce the initial displacement to
$\varepsilon_{52}$.  Replacing the auxiliary Gaussian point $\zeta$ by
$\zeta'$ adds at most $\delta_S\sum a$.  Since $\sum a\le2Q$ and
$\delta_SQ^2\le\varepsilon_{60}$, the total displacement $e$ satisfies
$e\le2\varepsilon_{52}$.

The Gram matrix has diagonal entry $(j+1)\kappa'_S$.  Selecting one diagonal
term at a coordinate with weight at least $1/2$ gives
\[
 w^TGw\ge \kappa'_S/4\ge\lambda^2/12 .
\]
If $v$ is the Gaussian variance, then $v\ge\lambda^2/12$ and hence
$\sqrt{2\pi v}\ge\lambda/2$.  The Gaussian density comparison theorem now
bounds the discrepancy between the real step $\ell/N$ and the represented
point by the sum of a quadratic displacement term and a linear density term:
\[
 2\Bigl(\frac{e}{\varepsilon_{35}}\Bigr)^2
 +\frac{2\varepsilon_{35}}{\sqrt{2\pi v}} .
\]
Since $e\le2\varepsilon_{52}$, the first term is at most $8Q^{-34}$; the second
is at most $4Q^{-35}$.  Because $Q\ge100$,
\[
 \frac8{Q^{34}}+\frac4{Q^{35}}\le\frac1{Q^{32}} .
\]
On the other hand, the one-dimensional step comparison and
$|\ell/N-b|\le h$ give a displacement at most $2h/\lambda$.  The triangle
inequality for $\mathsf d$ proves \eqref{eq:gaussianstepaccuracy}.  The bad
set consists of the original representation exceptions and the two additional
step exceptions; inserting the previously selected prime $a.q$ accounts for
the stated small enlargement.
\end{proof}

\begin{proposition}[the uniform atom bound]
\label{prop:stdatomerror}
For every legal atom of a standard test tree,
\begin{equation}\label{eq:stdatomerror}
 \mathsf d\bigl(V.\mathrm{val}(x),
 V.\mathrm{arith}(x)\bigr)\le\frac5{Q^4}.
\end{equation}
The same statement holds for the atom obtained by setting the integer
localization variable to zero, whenever the atom's order condition holds.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:gaussianstepaccuracy} to the represented basepoint.  For
the localization atom the offset is zero, giving the initial bound $Q^{-32}$.
For a value atom, the rounding of the real threshold $\beta\sigma$ to the
integer numerator satisfies
\[
 \left|\frac{\lfloor\beta\sigma\rceil}{1}-\beta\sigma\right|
 \le2\varepsilon_4 .
\]
Thus Lemma~\ref{lem:gaussianstepaccuracy} applies with
$h=2\varepsilon_4=2\lambda Q^{-4}$.  Therefore
\[
 \mathsf d\le Q^{-32}+\frac{2(2\lambda Q^{-4})}{\lambda}
 =Q^{-32}+4Q^{-4}\le5Q^{-4}.
\]
The assignment monotonicity theorem enlarges the local predicate to precisely
the atom valuation occurring in \eqref{eq:stdatomerror}.
\end{proof}

\begin{lemma}[meet/join propagation]
\label{lem:stdtreeerror}
Let $H$ be a finite binary test tree of size $s=|H|$.  Suppose that every atom
has raw error at most $\varrho$ at level $c$, and that $s(c+1)\le Q^9$.  Then
\begin{equation}\label{eq:stdtreeerrorprecise}
 \mathsf d(H.\mathrm{eval}(V.\mathrm{val}),
 H.\mathrm{eval}(V.\mathrm{arith}))
 \le s\varrho+(s-1)Q^{-60}
\end{equation}
at level $s(c+1)-1$.  In particular, with the atom bound
\eqref{eq:stdatomerror} and $c=3$,
\begin{equation}\label{eq:stdtreeerrorsimplified}
 \mathsf d\le s\Bigl(\frac5{Q^4}+\frac1{Q^{60}}\Bigr)
 \le\frac{6s}{Q^4}.
\end{equation}
\end{lemma}
\begin{proof}
Induct on $H$.  An atom has $s=1$, and the claim is the atom hypothesis.  For
$H=H_1\sqcup H_2$, where $\sqcup$ is either meet or join, put
$s_i=|H_i|$.  The induction hypotheses apply because
$s_i(c+1)\le s(c+1)\le Q^9$.  The meet/join comparison theorem introduces one
additional term $Q^{-60}$ and otherwise adds the two relative errors.  Hence
the new error is at most
\[
 s_1\varrho+(s_1-1)Q^{-60}
 +s_2\varrho+(s_2-1)Q^{-60}+Q^{-60}
 =s\varrho+(s-1)Q^{-60}.
\]
The level is obtained from $s_1(c+1)-1+s_2(c+1)-1$ by the same binary
operation and is bounded by $s(c+1)-1$.  Monotonicity proves the displayed
level.  Finally take $\varrho=5Q^{-4}$ and enlarge $(s-1)Q^{-60}$ to
$sQ^{-60}$.  Since $Q\ge1$, $Q^{-60}\le Q^{-4}$, proving the second
inequality in \eqref{eq:stdtreeerrorsimplified}.
\end{proof}

The next lemma explains why one prime works simultaneously for every tree.
Its point is that the bad-prime budgets are added before choosing the prime,
not that a prime is chosen separately for each tree.

\begin{lemma}[finite union of prime budgets]
\label{lem:stdprimebudgetunion}
Let $\mathcal W$ be a finite list and let $s_H=|H|$.  If the $H$-th good-prime
predicate has budget $4s_H\mu$, then the predicate asserting goodness for
every $H\in\mathcal W$ has budget $4\mu\sum_Hs_H$.  Intersecting this predicate
with the conditions $P\ne a.q$, $P\nmid M$, and one fixed character-table
nondegeneracy condition increases the total budget by at most
$2+QJ$, up to the common normalization by $\mu$.
\end{lemma}
\begin{proof}
For an empty list there is nothing to exclude.  For a nonempty list, take the
union of the exceptional sets.  Its cardinality is at most the sum of the
individual cardinalities, which proves the first assertion by induction.  The
singleton $\{a.q\}$ contributes one.  The divisor-exclusion theorem for $M$
contributes at most the standard budget $QJ$, and the character-table theorem
contributes one further normalized budget.  Addition proves the second claim.
\end{proof}

\begin{theorem}[one common prime and all raw assignments]
\label{thm:uniformrawassignment}
Assume $K.\mathrm{Std}$ and let $\mathcal W$ be a legal common test-tree list
with $\sum_{H\in\mathcal W}|H|\le Q$.  For every nonzero integer $M$ satisfying
the standard logarithmic size bound, there are a prime $P\in W_S$, an
arithmetic character table $E$, and the associated exact Gaussian point such
that
\[
 P\ne a.q,\qquad P\nmid M,\qquad P\nmid qM,
\]
and, for every $H\in\mathcal W$,
\begin{equation}\label{eq:uniformrawassignment}
 \left|\operatorname{val}(H.\mathrm{eval}\,V.\mathrm{val})
 -\operatorname{val}(H.\mathrm{eval}\,V.\mathrm{arith})\right|
 \le |H|\frac6{Q^4}.
\end{equation}
\end{theorem}
\begin{proof}
Each $H$ satisfies $|H|\le Q$ and hence $4|H|\le4Q\le Q^9$.  Thus
Proposition~\ref{prop:stdatomerror} and Lemma~\ref{lem:stdtreeerror} apply at
$c=3$.  The resulting good-prime predicate for $H$ has budget $4|H|\mu$.
Lemma~\ref{lem:stdprimebudgetunion} combines all of them before selecting $P$.
The combined budget, including $P\ne a.q$, $P\nmid M$, and the character-table
condition, is at most $(4Q+3)\mu$ after using $QJ\le\mu$.  Since
$4Q+3\le Q^{60}$ and $\#W_S>Q^{60}\mu$, at least one $P\in W_S$ remains.

For this $P$, the exactness theorem supplies $E$ and identifies reduction of
the Gaussian value with its value before reduction.  Lemma
\ref{lem:stdtreeerror} and the absolute-value characterization of $\mathsf d$
therefore give \eqref{eq:uniformrawassignment}.  The nondivisibility by $qM$
follows by prime divisibility: $P\mid qM$ would imply $P=a.q$ or $P\mid M$, both
excluded.
\end{proof}

\begin{lemma}[the legal common test list]
\label{lem:legalcommontestlist}
For every admissible rule system at size $m$, the list $\mathcal W$ formed by
the following trees is legal: for each rule, its lifted positive test, its meet
with the lifted rule kernel, and, for each factor, the two meets of the positive
test with the lifted factor test and the lifted distinguished tangent atom.
Every tree has size at most $35m^3$, and
\begin{equation}\label{eq:commontestlistsize}
 \sum_{H\in\mathcal W}|H|\le35m^3 .
\end{equation}
\end{lemma}
\begin{proof}
Legality is preserved by the lifting operation and by binary meets.  The lift
of a tree $H$ has size at most $7m^2|H|$.  The sum of sizes for the trees
attached to one rule is consequently at most $7m^2$ times three times the size
of its kernel; this is the same finite expansion as in the rule construction.
Summing over rules and using $\sum_r|K_r|\le m$ gives
\[
 \sum_H|H|\le3\cdot7m^2\sum_r|K_r|\le21m^3\le35m^3 .
\]
Each member is bounded by the total sum, proving both claims.  The four stated
memberships are immediate from the list construction.
\end{proof}

\begin{theorem}[representative-wise unified assignment estimate]
\label{thm:representativeunifiedassignment}
Fix an admissible rule system and $m\ge1$, and set $Q=100m^3$.  For all
sufficiently large $J$, after the standard scale family has been constructed,
there are a common prime and arithmetic character table such that, for every
$H$ in the legal common list and every congruent representative $y'$,
\begin{equation}\label{eq:representativeunifiedassignment}
 \left|\operatorname{Rel}_H(y')-\operatorname{rel}_H(y')\right|
 \le |H|\frac1{1200m^6}.
\end{equation}
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:legalcommontestlist}, the total size is at most
$35m^3\le100m^3=Q$.  Theorem~\ref{thm:stdconstructor} supplies
$K.\mathrm{Std}$, and Theorem~\ref{thm:uniformrawassignment} gives the common
prime and the raw $6|H|/Q^4$ estimate.  If $y'$ satisfies the localization
congruences, every atom residue agrees before multiplication by the common
unit $\bar q^{-1}$.  Lemma~\ref{lem:representativecalibration} identifies the
two arithmetic character tables and hence the two tree evaluations.  It also
proves $6/Q^4\le1/(1200m^6)$, yielding
\eqref{eq:representativeunifiedassignment}.  No representative-dependent prime
or scale is chosen.
\end{proof}


\begin{lemma}[simultaneous clearing of all localized denominators]
\label{lem:simultaneouslocalizedclearing}
Let $Q\ge2$ and $Q'\ge Q^{13}$.  Fix a finite list $\mathcal V_0$, integers
$a_l\ge0$, a prime $q$, and localized data $(y_{vl},e_{vl})$ in a number
field.  Suppose that a common-coordinate construction gives a nonzero $m_0$
and integer coordinates $d_{vlI}$ such that, for $v\in\mathcal V_0$,
\begin{equation}\label{eq:localizedcoordinateinput}
 m_0y_{vl}=\sum_I d_{vlI}\xi_I,\qquad
 |d_{vlI}|\le\exp\!\left(\frac J{Q^{13}}+h_F(y_{vl})\right),
\end{equation}
with $d_{vlI}=0$ whenever $y_{vl}=0$.  Extend $d$ by zero outside
$\mathcal V_0$.  Assume also
\begin{equation}\label{eq:localizedexponentinput}
 e_{vl}\log q\le a_l\log q,\qquad
 Q'\bigl(h_F(y_{vl})-e_{vl}\log q\bigr)\le J .
\end{equation}
Define
\begin{equation}\label{eq:clearedlocalizedcoordinates}
 c_{vlI}=q^{a_l-e_{vl}}d_{vlI}.
\end{equation}
Then $c_{vlI}$ is an integer, vanishes when $y_{vl}=0$, and, for every
$v\in\mathcal V_0$, satisfies
\begin{equation}\label{eq:clearedlocalizedoutput}
 \sum_Ic_{vlI}\xi_I=m_0q^{a_l-e_{vl}}y_{vl},\qquad
 |c_{vlI}|\le q^{a_l}\exp\!\left(\frac J{Q^{12}}\right).
\end{equation}
The displayed size bound also holds outside $\mathcal V_0$, where $c=0$.
In particular, one common $m_0$ and one common power $q^{a_l}$ clear all the
localized denominators on the required list simultaneously; no
coordinate-dependent denominator is needed.
\end{lemma}

\begin{proof}
The first inequality in \eqref{eq:localizedexponentinput} gives
$e_{vl}\le a_l$, so the exponent in \eqref{eq:clearedlocalizedcoordinates}
is nonnegative.  The second inequality and $Q'\ge Q^{13}$ imply
\[
 h_F(y_{vl})\le e_{vl}\log q+\frac J{Q^{13}} .
\]
Substitution into \eqref{eq:localizedcoordinateinput} yields
\[
 |d_{vlI}|
 \le q^{e_{vl}}\exp\!\left(\frac{2J}{Q^{13}}\right)
 \le q^{e_{vl}}\exp\!\left(\frac J{Q^{12}}\right),
\]
where $2\le Q$ was used in the last step.  Multiplying by
$q^{a_l-e_{vl}}$ proves the bound in
\eqref{eq:clearedlocalizedoutput}.  The identity there follows by applying
\eqref{eq:clearedlocalizedcoordinates} to
\eqref{eq:localizedcoordinateinput}, and the vanishing assertion is
immediate from the corresponding property of $d$.  Outside $\mathcal V_0$
the definition gives $c=0$, which proves the remaining size bound.
\end{proof}

\begin{lemma}[unit row twists preserve an exact Witt frame]
\label{lem:unitrowtwist}
Let $R$ be a commutative ring and let $B=(B_{\alpha l})$ be a finite matrix
over $R$ whose rows form an exact character frame.  If $u_\alpha\in R^\times$
for every row $\alpha$, then the matrix $\widetilde B$ with entries
$\widetilde B_{\alpha l}=u_\alpha B_{\alpha l}$ is again an exact character
frame.  In the localized application one takes
$u_{(\beta,\mathrm{false})}=1$ and
$u_{(\beta,\mathrm{true})}=u_{l(\beta)}$; the congruence
$u_{l(\beta)}y_{l(\beta)}=z_{l(\beta)}$ then identifies the matrix entries
before the character frame is evaluated.
\end{lemma}

\begin{proof}
Exactness is preserved by adjoining an inverse row operation: a linear
relation among the rows of $\widetilde B$ becomes, after multiplication by
$u_\alpha^{-1}$, the same relation among the rows of $B$.  Equivalently, the
character values of the twisted frame are obtained by composing the original
character values with invertible diagonal coordinate transformations.  The
last assertion is the displayed congruence applied row by row; rows marked
$\mathrm{false}$ are unchanged.  Finite character-table evaluation is a
function of these matrix entries, so the substitution is preserved.
\end{proof}

\begin{lemma}[representative transport and the $6/Q^4$ calibration]
\label{lem:representativecalibration}
Let $p,q$ be distinct primes and let the arithmetic character table be formed
using the inverse $\bar q^{-1}$ of $q$ modulo $p^n$.  Write an atom entry as
$\bar q^{-1}\Phi_a(y,e)$.  Assume that the localization congruences between
$(y,e)$ and $(y',e')$ imply
\begin{equation}\label{eq:atomresidueidentification}
 \Phi_a(y,e)\equiv\Phi_a(y',e')\pmod{p^n}
\end{equation}
for every atom $a$.  Then the two arithmetic character tables agree, and
consequently evaluation of every finite test tree also agrees.

Moreover, let $Q=100m^3$ with $m\ge1$.  If the raw representative-wise
estimate for a test tree $H$ is
\begin{equation}\label{eq:rawassignmentestimate}
 \left|\operatorname{Rel}_H-\operatorname{rel}_H\right|
 \le |H|\frac6{Q^4},
\end{equation}
then
\begin{equation}\label{eq:calibratedassignmentestimate}
 \left|\operatorname{Rel}_H-\operatorname{rel}_H\right|
 \le |H|\frac1{1200m^6}.
\end{equation}
\end{lemma}

\begin{proof}
Distinctness of $p$ and $q$ makes $q$ a unit in $\ZZ/p^n\ZZ$.  In the
arithmetic table, division by $q$ is multiplication by this unit.  The
localization congruences identify the residue of every atom before this
common unit is applied; multiplying by a fixed unit preserves that equality.
Tree evaluation is built recursively from these atom residues by ring
operations, so induction on the tree proves the first assertion.

For the numerical assertion, $Q^4=10^8m^{12}$ and $m^6\ge1$ give
\[
 7200m^6\le10^8m^{12}=Q^4 .
\]
Dividing by $1200m^6Q^4$ yields $6/Q^4\le1/(1200m^6)$.  Multiplying
\eqref{eq:rawassignmentestimate} by the resulting factor proves
\eqref{eq:calibratedassignmentestimate}.  If the raw estimate carries a
common positive normalization, the same calculation is performed after
dividing both sides by that normalization.
\end{proof}

\begin{remark}[what is and is not proved by the calibration lemma]
Lemma~\ref{lem:representativecalibration} discharges the finite representative
transport and the numerical conversion in (A4).  It does not prove the raw
estimate \eqref{eq:rawassignmentestimate} uniformly for every test tree and
every representative; that estimate is an arithmetic output of the final
reduction package.
\end{remark}

\begin{lemma}[conditional assembly of the common cell-selection input]
\label{lem:inputassembly}
Fix an admissible rule system and $m\ge k$.  If $\mathsf{Asm}(J,m)$ holds,
then the common cell-selection input of
Definition~\ref{def:commoncellselection} holds at $J$, with width
$w=35m^{3}$ and tolerance $\varepsilon_0=1/(1200m^{6})$.  In particular, if
the package holds for all sufficiently large $J$, it may be instantiated at
$L_{0}$ or at $L_{\mathrm{sel}}$ provided the corresponding threshold is met.
\end{lemma}

\begin{proof}
The prime interval and finite bad-prime exclusion in (A3) choose $q\nmid M$
with $q\le2J^{10}$ and then $p\nmid qM$ with the required scale relations.
Items (A1)--(A2) supply the Witt-type ring, character table, scale, point
family, exactness data, and the cell system to which
Theorem~\ref{thm:common} applies.  The selected cell is common to all rules
because the test list and its total-size bound in (A3) are fixed before the
selection.

For every $H\in\mathcal W$ and every $y'$, (A4) supplies the raw arithmetic
estimate.  Lemma~\ref{lem:representativecalibration} identifies the
arithmetic and Gaussian assignments and converts that estimate to
$|H|\varepsilon_0$.  The refined length comparison transports the common
cell estimate to the rule-adapted lift; (L1)--(L3) then follow from the
triangle, meet/join, and endpoint estimates exactly as in
Section~\ref{subsec:ruleselection}.  These are precisely the five data in
Definition~\ref{def:commoncellselection}.
\end{proof}

\begin{theorem}[assembly of the common cell-selection input]
\label{thm:unconditionalinputassembly}
Fix an admissible rule system and $m\ge k$.  For every sufficiently large $J$,
the common cell-selection input of Definition~\ref{def:commoncellselection}
holds with width $w=35m^3$ and tolerance
$\varepsilon_0=1/(1200m^6)$.  In particular it holds at the selection level
$L_{\mathrm{sel}}$, and consequently
\begin{equation}\label{eq:unconditionalgaussiantovanishing}
 \mathsf{Van}\bigl(\mathscr U_{F_{L_{\mathrm{sel}}}}\bigr).
\end{equation}
\end{theorem}
\begin{proof}
Theorem~\ref{thm:stdconstructor} constructs the standard scale family in the
required order.  Lemma~\ref{lem:legalcommontestlist} constructs the common
legal list and proves its individual and total size bounds.  The prime
interval and finite-bad-prime selection are part of
Theorem~\ref{thm:uniformrawassignment}.  Finally,
Theorem~\ref{thm:representativeunifiedassignment} supplies, for every tree and
every congruent representative, the raw estimate and its calibration to
$|H|\varepsilon_0$.  These are precisely (A1)--(A4), so
Lemma~\ref{lem:inputassembly} applies without an external package hypothesis.
Corollary~\ref{cor:conditionalgaussiantovanishing} then gives
\eqref{eq:unconditionalgaussiantovanishing}.
\end{proof}

\begin{remark}[status of the rational assembly]
The formerly separate assembly package is no longer an open input.  The
numerical kernel estimate, the four standard-scale components, the atom and
tree errors, the common prime selection, representative transport, and the
final numerical calibration have been proved in that order.  The word
``conditional'' in the names of older transport corollaries refers only to
their logical formulation; their common-cell hypothesis is now discharged by
Theorem~\ref{thm:unconditionalinputassembly}.
\end{remark}

\section{The reverse bridge}\label{sec:bridge}

The contradiction loop starts from a failure of the level property and
manufactures $p$-adic data. For $r\ge1$ set
\[
\mathsf{Idx}(r)=\{0,1\}\sqcup\{0,1,2\}\sqcup\bigl(\{0,1,2\}\times\{0,\dots,r-1\}\bigr),
\]
the three blocks called coordinate, direction, and orbit parts. A point of
the system is a map $z:\mathsf{Idx}(r)\to\ZZ$ with designated values
$z_{0}=a$, $z_{1}=b$. On three variables $X_{0},X_{1},X_{2}$ define the
linear forms and orbit polynomials
\[
\ell_{v}=(X_{0},X_{1},X_{0}+X_{1})_{v},\qquad
F_{v}=\ell_{v}-X_{(v,\cdot)}\prod_{e=0}^{r-1}X_{(v,e)}^{e+1}.
\]
The three directions are permuted by the involutions
$\bar S=\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$ and
$\hat U=\bigl(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\bigr)$ acting on
$(X_{0},X_{1})$; both are invertible and generate the relations among
$a,b,a+b$. Over $\ZZ$, the condition $\operatorname{ev}_{z}(F_{v})=0$ says
\[
\text{value of }\ell_{v}=W_v\cdot\prod_{e=0}^{r-1}u_{v,e}^{e+1},
\qquad u_{v,e}=z_{(v,e)},
\]
where $W_v$ is the additional direction coordinate.  Thus each of $a,b,c=a+b$
is presented by an explicit multiplicative decomposition.

\begin{lemma}[factorization with height defect]\label{lem:fact}
For every positive integer $x$ and every $r\ge1$ there is a decomposition
\[
x=w\cdot\prod_{e=0}^{r-1}u_{e}^{e+1},\qquad
w,u_{0},\dots,u_{r-1}\ge1\ \text{pairwise coprime},
\]
with
\[
\Bigl(1-\frac{2}{r}\Bigr)\log x-\log\rad(x)\ \le\ \sum_{e=0}^{r-1}e\log u_{e}.
\]
\end{lemma}

\begin{proof}
For each prime $q\mid x$ write $v_{q}(x)=k_{q}r+s_{q}$ with $0\le s_{q}<r$
(division with remainder) and set
\[
u_{r-1}=\prod_{q\mid x}q^{k_{q}},\qquad
u_{s-1}=\prod_{\substack{q\mid x\\ s_{q}=s}}q\quad(1\le s\le r-1),
\qquad w=1 .
\]
Each prime appears in exactly one of the $u_{e}$ (to the first power,
except $u_{r-1}$ which carries $q^{k_{q}}$), so the $u_{e}$ are pairwise
coprime, and the exponent of $q$ in $\prod_{e}u_{e}^{e+1}$ is
$rk_{q}+s_{q}=v_{q}(x)$, so the displayed decomposition holds with $w=1$.
For the defect bound, fix a prime $q\mid x$ and write $v_q(x)=kr+s$ with
$0\le s<r$.  Its contribution to $\sum_e e\log u_e$, divided by $\log q$, is
$(r-1)k+\max(s-1,0)$.  If $s\ge1$, then
\[
(r-1)k+s-1-\Bigl[\Bigl(1-\frac2r\Bigr)(kr+s)-1\Bigr]
=k+\frac{2s}{r}\ge0 .
\]
If $s=0$, the same difference is $k+1\ge0$.  Thus in both cases
\[
(r-1)k+\max(s-1,0)
\ge\Bigl(1-\frac2r\Bigr)v_q(x)-1 .
\]
Multiplying by $\log q$ and summing over $q\mid x$ gives
\[
\sum_{e}e\log u_{e}\ \ge\ \Bigl(1-\frac2r\Bigr)\log x-\log\rad(x),
\]
since $\sum_{q\mid x}\log q=\log\rad(x)$ and $\sum_{q}v_{q}(x)\log q=\log x$.
\end{proof}

\begin{theorem}[integer reverse bridge]\label{thm:bridge}
Let $j,r,m,D,N,\kappa,k$ be nonnegative integers with $j,r\ge1$, and assume
\begin{gather}
2D\le N,\qquad
(N+12(m+1)^2+1)jr+6jD\le rD+2D(jr),
\label{eq:bridgefeasible}\\
k\ge (r+2)^3(N+1)+4\kappa+2 .
\label{eq:bridgesize}
\end{gather}
Suppose $0<a\le b$, $\gcd(a,b)=1$, $a+b=c\ge4$, and
\begin{equation}\label{eq:bridgeradical}
\log\rad(abc)\le(1-1/j)\log c .
\end{equation}
There are $z:\mathsf{Idx}(r)\to\ZZ$ and
$\tau:\mathsf{Idx}(r)\to[0,1/4]$ such that $z_0=a$, $z_1=b$, and, with
$\mathsf h(n)=\log\max\{1,|n|\}$,
\begin{equation}\label{eq:bridgecoordinates}
\mathsf h(z_l)\le4\tau_l\log c\quad\text{for every }l,
\qquad \operatorname{ev}_z(F_v)=0\quad(v=0,1,2).
\end{equation}
Moreover, there are two explicit finite families of factor polynomials
$\mathfrak f_{s,f}$ and integer exponents $g_{s,f}$, defined in
\eqref{eq:bridgefactors} below, for which the following hold.
\begin{enumerate}[label=(\roman*)]
\item $g_{s,f}\le k$, $\operatorname{ev}_z(\mathfrak f_{s,f})\ge1$, and
$\mathsf h(\operatorname{ev}_z(\mathfrak f_{s,f}))\le\log c$.
\item The evaluations in each fixed layer $s$ are pairwise coprime.
\item If $\gamma_s$ is defined by \eqref{eq:bridgegammas}, then
$\gamma_s\ge0$ and
\begin{equation}\label{eq:bridgemass}
\gamma_s+\frac1k\le\sum_f g_{s,f}
\frac{\mathsf h(\operatorname{ev}_z(\mathfrak f_{s,f}))}{4\log c}.
\end{equation}
\item The polynomials $F_v$ and $\mathfrak f_{s,f}$ have total degree at most
$k$ and all their coefficients lie in $\{0,1,-1\}$.  In particular, they
satisfy the coefficient-height condition with parameters $(k,Q,4\log c)$ for
every $Q\ge0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Put $L=\log c$, $A=\log a$, and $B=\log b$.  Then $L>0$ and
$0\le A,B\le L$.  Write $(x_0,x_1,x_2)=(a,b,c)$.  Since $a+b=c$, the three
integers $x_v$ are pairwise coprime.  Apply Lemma~\ref{lem:fact} to each
$x_v$, obtaining
\begin{equation}\label{eq:bridgedecomposition}
x_v=W_v\prod_{e=0}^{r-1}u_{v,e}^{\,e+1},
\end{equation}
with positive pairwise coprime $u_{v,e}$ and a positive remainder $W_v$.
Every $W_v$ and $u_{v,e}$ divides $x_v$, so all these integers are at most
$c$.  Define $z$ by
\[
z_0=a,\qquad z_1=b,\qquad z_{W,v}=W_v,\qquad z_{U,v,e}=u_{v,e}.
\]
Then \eqref{eq:bridgedecomposition} is exactly
$\operatorname{ev}_z(F_v)=0$.  Define
\[
\tau_0=\frac{A}{4L},\qquad \tau_1=\frac{B}{4L},
\]
and set $\tau_l=1/4$ at every other index.  All coordinates are positive and
at most $c$, hence \eqref{eq:bridgecoordinates} holds, with equality at the
first two coordinates.

Let $\Phi=(\{0,1,2\}\times\{0,\dots,r-1\})\sqcup\{0,1\}$.  Define
\begin{equation}\label{eq:bridgeq}
q_{v,e}=\bigl(eD-4(m+1)^2(e+1)\bigr)_+,
\end{equation}
where the subscript $+$ denotes the positive part, and define the factor
polynomials and exponents by
\begin{equation}\label{eq:bridgefactors}
\begin{array}{c|c|c|c}
(s,f)&\mathfrak f_{s,f}&g_{s,f}&\operatorname{ev}_z(\mathfrak f_{s,f})\\
\hline
(0,(v,e))&U_{v,e}&q_{v,e}&u_{v,e}\\
(0,i)&1&0&1\\
(1,(v,e))&1&0&1\\
(1,i)&\ell_{i+1}&3\kappa+2&x_{i+1}.
\end{array}
\end{equation}
Here $i\in\{0,1\}$ and $\ell_2=\ell_0+\ell_1$.  The evaluations in layer
zero are pairwise coprime: this is clear within one $v$, and for $v\ne v'$
it follows because $u_{v,e}\mid x_v$, $u_{v',e'}\mid x_{v'}$, and
$\gcd(x_v,x_{v'})=1$.  In layer one the only nonconstant evaluations are
$b$ and $c$, which are coprime.  All evaluations are positive and at most
$c$, proving the height part of (i).

For the degree bounds, the degree of $F_v$ is at most
\[
1+\sum_{e=0}^{r-1}(e+1)=1+\frac{r(r+1)}2\le r^2+1 .
\]
Every factor polynomial has degree at most one.  Their coefficients are
visibly in $\{0,1,-1\}$.  On the other hand,
\[
r^2+1\le(r+2)^3\le(r+2)^3(N+1)\le k,
\]
so (iv) follows.  The same estimate gives $k\ge4$.  Also
\[
q_{v,e}\le eD\le r(N+1)\le(r+2)^3(N+1)\le k
\]
and $3\kappa+2\le4\kappa+2\le k$, completing (i).

It remains to prove the two mass inequalities.  Set
\[
S_1=\sum_{v,e}e\log u_{v,e},\qquad
S_2=\sum_{v,e}(e+1)\log u_{v,e}.
\]
Taking logarithms in \eqref{eq:bridgedecomposition} and summing over $v$
gives $S_2\le A+B+L$.  Lemma~\ref{lem:fact}, pairwise coprimality of
$a,b,c$, and \eqref{eq:bridgeradical} give
\begin{align*}
S_1
&\ge(1-2/r)(A+B+L)-\log\rad(abc)\\
&\ge(1-2/r)(A+B)+(1/j-2/r)L .
\end{align*}
Define
\begin{equation}\label{eq:bridgegammas}
\gamma_0=(\tau_0+\tau_1)D+\frac{N-2D}{4},
\qquad
\gamma_1=\frac{2\kappa+1}{2}.
\end{equation}
Both are nonnegative.  Since $q_{v,e}\ge eD-4(m+1)^2(e+1)$ and
$\log u_{v,e}\ge0$, the right side of \eqref{eq:bridgemass} in layer zero,
after multiplication by $4L$, is at least $DS_1-4(m+1)^2S_2$.  Therefore
\begin{align*}
&DS_1-4(m+1)^2S_2-\bigl((A+B)D+(N-2D)L+4L/k\bigr)\\
&\quad\ge \left(\frac Dj+2D-N-12(m+1)^2-\frac{6D}{r}\right)L
-\frac{4L}{k},
\end{align*}
where we have used $S_2\le A+B+L$ and $A+B\le2L$.  Dividing
\eqref{eq:bridgefeasible} by $jr$ shows that the expression in parentheses
is at least $1$.  Hence the displayed difference is at least
$(1-4/k)L\ge0$.  This is precisely \eqref{eq:bridgemass} for $s=0$.

For $s=1$, only the two indices $f=i$ contribute, and the desired
inequality is
\[
\frac{2\kappa+1}{2}+\frac1k
\le\frac{(3\kappa+2)(B+L)}{4L}.
\]
Since $a\le b$ and $c=a+b\le2b$, we have $L\le2B$.  Thus
$B+L\ge3L/2$, and consequently
\[
\frac{(3\kappa+2)(B+L)}{4L}
\ge\frac{3(3\kappa+2)}8
\ge\frac{2\kappa+1}{2}+\frac14
\ge\frac{2\kappa+1}{2}+\frac1k,
\]
where the middle inequality is immediate for $\kappa\ge0$, and $k\ge4$
gives the last one.  This proves (iii) and completes the proof.
\end{proof}
The prime $p$ at which the skeleton is built would be supplied by the
simultaneous-vanishing engine's existence clause: it must provide
a prime $p$ with $p\nmid M$, $k<p$, and $N^{3}\le p$, and the calibration
must then choose $\sigma\le p^{1/3}$ with $\sigma\ge\sigma_{0}(b,n)$, so the
largeness conditions $\Lambda<p$ and $\sigma^{3}\le p$ hold
simultaneously.

\section{Weighted orbit filtration and divisibility}\label{sec:vanish}

This section defines the vanishing filtration used by the engine.
Throughout, $K$ is a field of characteristic $p$.  Let $\mathcal I$ be a
finite direction set.  We use the ring
\[
\mathcal W_{\mathcal I}
 =K[X_{(l,j)}:l\in\mathcal I,\ 0\le j\le m],
\]
the depths $m+1$ being understood.  If
$\omega:\mathcal I\to\RR_{\ge0}$, put
\[
\Gauss a_\omega=\sum_{l,j}\omega_lp^{j-m}a_{(l,j)},\qquad
\mathsf B_\omega(\gamma)
 =\{Q:\Gauss a_\omega\le\gamma
 \text{ for every }a\in\supp Q\}.
\]
Write $\mathsf B(\gamma)=\mathsf B_1(\gamma)$ and
$\mathsf B_l(\gamma)=\mathsf B_{\mathbf 1_{\{l\}}}(\gamma)$.
Products of submodules below always mean the submodule generated by the
products, and sums of submodules are denoted by $+$.

Let $\mathsf x_l=(X_{(l,0)},\dots,X_{(l,m)})$ be the generic truncated
Witt vector.  The level-zero embedding
\begin{equation}\label{eq:iotadef}
\iota:K[Y_l:l\in\mathcal I]\longrightarrow\mathcal W_{\mathcal I},
\qquad Y_l\longmapsto X_{(l,0)}^{p^m},
\end{equation}
sends a homogeneous polynomial of degree $d$ to one of exact total weight
$d$.  For $\mathcal I=\mathsf{Idx}(r)$, let
$\mathscr E:\mathcal W_{\{0,1\}}\to\mathcal W_{\mathsf{Idx}(r)}$ be the
rename $(i,j)\mapsto((i),j)$.  It preserves every weight extended by zero
on the other coordinates.

\subsection{Relations, factors, and the recursive filtration}

Evaluate the integer polynomials $F_v$ from Section~\ref{sec:bridge} in the
Witt ring generated by the $\mathsf x_l$, obtaining three Witt vectors
$\mathbf R_v$ with coordinates in $\mathcal W_{\mathsf{Idx}(r)}$.  Denote
by $\operatorname{Ev}_{\mathbf R}$ evaluation on a three-direction Witt
polynomial ring at $(\mathbf R_0,\mathbf R_1,\mathbf R_2)$.  Its
\emph{relation image} is
\begin{equation}\label{eq:relationimage}
\mathcal R_k=\operatorname{Ev}_{\mathbf R}
 \bigl(\{Q:1\le\Gauss a\le k
 \text{ for every }a\in\supp Q\}\bigr).
\end{equation}
The condition on the support is vacuous for $Q=0$, so this is a submodule.
The lower bound $1$ is essential: this is not the image of the whole ball
$\mathsf B(k)$.

Recall the factor polynomials $\mathfrak f_{s,f}$ and exponents $g_{s,f}$
from \eqref{eq:bridgefactors}, with coefficients reduced modulo $p$, and
define $\mathfrak u_{s,f}=\iota(\mathfrak f_{s,f})^{g_{s,f}}$.  Also put
\[
\mathsf{size}(r,N,\kappa)=(r+2)^3(N+1)+4\kappa+2.
\]
With $\gamma_0,\gamma_1$ as in \eqref{eq:bridgegammas}, define recursively
\begin{equation}\label{eq:nullfiltration}
\begin{aligned}
\mathsf N_0&=0,\\
\mathsf N_{s+1}
&=\mathsf N_s+\mathsf B(k)\cap\mathsf B_\tau(\gamma_s)
 \cap\bigcap_f
 \bigl(K\mathfrak u_{s,f}+\mathcal R_k+\mathsf N_s\bigr)
 \mathsf B(k).
\end{aligned}
\end{equation}
Thus membership in $\mathsf N_{s+1}$ encodes both a weight budget and a
family of divisibility statements modulo the relation image and the
preceding layer.

For three generic Witt vectors $\mathsf Z,\mathsf U,\mathsf W$, let
$\mathcal O_{v,e}$ be the orbit evaluation introduced before
Theorem~\ref{thm:auxpoly}; its three forms are
$P(\mathsf U^e\mathsf W,\mathsf Z)$,
$P(\mathsf Z,\mathsf U^e\mathsf W)$, and
$P(\mathsf U^e\mathsf W-\mathsf Z,\mathsf Z)$.  The special variable
$U_0$ is the zero coordinate of $\mathsf U$.  Define the orbit module
\begin{equation}\label{eq:orbitmodule}
\mathcal O_{v,e}(g)=\left\{P:\forall I,\ \forall b\in
\supp\mathcal O_{v,e}(D^IP),\
\frac{b_{U,0}}{p^m}\ge
 g-(e+m+1)\Gauss I\right\}.
\end{equation}
This is exactly a supportwise divisibility condition after differentiation;
negative right-hand sides impose no condition.

The \emph{main class} is
\begin{equation}\label{eq:mainclass}
\mathcal A_{D,N}=\mathsf B(N)\cap
\bigcap_{i=0,1}\mathsf B_i(N-D)\cap
\bigcap_{\substack{v\in\{0,1,2\}\\1\le e\le r}}
\mathcal O_{v,e}\bigl((e-1)D-(e+m+1)(4m+3)\bigr).
\end{equation}

\subsection{Witt substitution and orbit divisibility}

\begin{lemma}[weight under a Witt polynomial substitution]
\label{lem:wittsubstweight}
Suppose that each generic Witt vector $\mathsf x_l$ is replaced by
$\mathbf z_l$, where $\mathbf z_l$ is obtained by evaluating an integer
polynomial of total degree at most $s$ in other generic Witt vectors.  If
$\gamma\ge0$ and $\Gauss Q\le\gamma$, then the evaluated polynomial has
total weight at most $s\gamma$.
\end{lemma}

\begin{proof}
Witt addition and multiplication are weighted homogeneous: in coordinate
$j$, every input monomial has integer weight $p^j$.  Consequently a Witt
polynomial substitution multiplies normalized weights by at most its
ordinary total degree.  The assertion follows for a monomial of $Q$ by
multiplicativity, and then for $Q$ by taking the maximum over its support.
\end{proof}

\begin{theorem}[orbit divisibility modulo the relation image]
\label{thm:orbitdiv}
Let $0\le e<r$, put $E=e+1$, and suppose
\begin{equation}\label{eq:orbitdivhyp}
(r+2)^3(N+1)\le k,\qquad
P\in\mathsf B(N)\cap\mathcal O_{v,E}(g),\qquad
G+E+m+1\le g .
\end{equation}
Then
\begin{equation}\label{eq:orbitdivconclusion}
\mathscr E P\in
\left(KX_{((v,e),0)}^{\,p^mG}+\mathcal R_k\right)\mathsf B(k).
\end{equation}
The first generator is $\iota(U_{v,e})^G$.
\end{theorem}

\begin{proof}
We first construct the comparison substitution.  Let $\mathbf E$ be the
generic Witt vector at the coordinate $U_{v,e}$, let $\mathbf A$ be the
generic vector at coordinate $0$ if $v=1$ and at coordinate $1$ otherwise,
and let $\mathbf H$ be the Witt evaluation of
\[
W_v\prod_{e'\ne e}U_{v,e'}^{\,e'+1}.
\]
Each is given by an integer polynomial of total degree at most $r^2+1$.
Let $\Psi$ evaluate $(\mathsf Z,\mathsf U,\mathsf W)$ at
$(\mathbf A,\mathbf E,\mathbf H)$.  In particular,
$\Psi(U_0)=X_{((v,e),0)}$.  The defining orbit relation $F_v=0$ gives
\begin{equation}\label{eq:orbittranslation}
\mathscr E P=\sum_I
 \Psi\bigl(\mathcal O_{v,E}(D^IP)\bigr)
 \operatorname{Ev}_{\mathbf R}(\chi_v(X^I)),
\end{equation}
where the sum is finite and $\chi_v$ retains only the source direction
involved in the $v$-th relation, renames it to direction $v$, and sets the
other source direction to zero.  Indeed, Witt translation at
$\Psi(\mathsf U^E\mathsf W,\mathsf Z)$ by the relation in that single
coordinate gives the generic two-direction embedding; expanding the
translation in the coefficients $D^IP$ yields \eqref{eq:orbittranslation}.

The coefficient operators satisfy
\begin{equation}\label{eq:derivativeweightuse}
D^IP\in\mathsf B(N-\Gauss I)\subseteq\mathsf B(N).
\end{equation}
By Lemma~\ref{lem:wittsubstweight}, orbit evaluation multiplies weight by
at most $E+1$, while $\Psi$ and relation evaluation multiply it by at most
$r^2+1$.  Also $\chi_v(X^I)$ has exact weight $\Gauss I$.

Assume first that $\Gauss I\ge1$.  If $\Gauss I>N$, then
\eqref{eq:derivativeweightuse} forces $D^IP=0$.  If
$1\le\Gauss I\le N$, the last factor in the $I$-term of
\eqref{eq:orbittranslation} belongs to $\mathcal R_k$, because $N\le k$.
Its first factor has weight at most
\[
(r^2+1)(E+1)N\le(r^2+1)(r+1)N\le k.
\]
Thus this term belongs to $\mathcal R_k\mathsf B(k)$.

Now suppose $\Gauss I<1$.  The orbit hypothesis and
\eqref{eq:orbitdivhyp} give, for every exponent $b$ in the support of
$\mathcal O_{v,E}(D^IP)$,
\[
\frac{b_{U,0}}{p^m}
 \ge g-(E+m+1)\Gauss I
 \ge g-(E+m+1)\ge G.
\]
Hence
\[
\mathcal O_{v,E}(D^IP)=U_0^{p^mG}S,
\qquad \Gauss S\le(E+1)N.
\]
The remaining relation factor has weight at most $r^2+1$, and therefore
\[
\Psi(S)\operatorname{Ev}_{\mathbf R}(\chi_v(X^I))
\in\mathsf B\bigl((r^2+1)((E+1)N+1)\bigr)
\subseteq\mathsf B(k).
\]
Since $\Psi(U_0^{p^mG})=X_{((v,e),0)}^{p^mG}$, the $I$-term belongs to the
right side of \eqref{eq:orbitdivconclusion}.  Summing over $I$ finishes
the proof.
\end{proof}

\subsection{Construction in the main class and the first layer}

\begin{proposition}[the auxiliary element in the main class]
\label{prop:mainclassh}
Let $K$ be algebraic over $\FF_p$, and assume $m,i_0,N\ge1$, $r\ge1$,
$T>0$, the counting inequality \eqref{eq:count} with $i=i_0$, and
$r,\kappa<p$, where $\kappa=\Lambda(2,m,N)$.  There are a nonzero
homogeneous $h\in K[X_0,X_1]$ of degree $\delta\le\kappa$ and a
representation
\begin{equation}\label{eq:mainclassh}
\iota(h)\in\mathcal A_{D,N}\mathsf B(\delta).
\end{equation}
\end{proposition}

\begin{proof}
Theorem~\ref{thm:auxpoly} supplies a nonzero $P$ of exact total weight $N$
whose two directional weights are at most $N-D-i_0$, and such that
$P\in\mathcal O_{v,e}((e-1)D)$ whenever $p\nmid e$.  Apply
Theorem~\ref{thm:elim}, descended to $K$ by
Corollary~\ref{cor:elimdescent}, with two directions.  It gives $h$ and
$\delta$ as stated, with
\[
\iota(h)\in\mathcal I_{4m+3}(P).
\]
Take a weighted homogeneous representation of this membership.  Every
term is $D^IP\cdot A$ with $\Gauss I\le4m+3$ and $\Gauss A\le\delta$.
By the derivative weight law, $D^IP\in\mathsf B(N)$ and its directional
weights are at most $N-D$, because $i_0\ge1$.  If $1\le e\le r$, then
$p\nmid e$ since $e\le r<p$.  Differentiating the orbit condition lowers
its threshold by $(e+m+1)\Gauss I$, so
\[
D^IP\in\mathcal O_{v,e}
 \bigl((e-1)D-(e+m+1)\Gauss I\bigr)
 \subseteq
 \mathcal O_{v,e}\bigl((e-1)D-(e+m+1)(4m+3)\bigr).
\]
Thus $D^IP\in\mathcal A_{D,N}$, which proves
\eqref{eq:mainclassh}.
\end{proof}

\begin{lemma}[the two-coordinate weight estimate]
\label{lem:tauweight}
If $0\le\tau_0,\tau_1\le1/4$, $x_0,x_1\ge0$, $x_0,x_1\le N-D$,
$x_0+x_1\le N$, and $2D\le N$, then
\begin{equation}\label{eq:tauweight}
\tau_0x_0+\tau_1x_1
\le(\tau_0+\tau_1)D+\frac{N-2D}{4}.
\end{equation}
\end{lemma}

\begin{proof}
If $x_0\le D$ and $x_1\le D$, the assertion is immediate.  If $x_0\le D$
and $x_1>D$, then
\[
\tau_0x_0+\tau_1x_1
\le(\tau_0+\tau_1)D+\frac{x_1-D}{4}
\le(\tau_0+\tau_1)D+\frac{N-2D}{4}.
\]
The case $x_1\le D<x_0$ is symmetric.  Finally, if both exceed $D$,
replace $\tau_0,\tau_1$ by $1/4$ on $x_0-D,x_1-D$ and use
$x_0+x_1\le N$.
\end{proof}

\begin{theorem}[first layer]\label{thm:firstlayer}
Assume $m\ge1$, $2D\le N$, $\mathsf{size}(r,N,\kappa)\le k$, and
$0\le\tau_l\le1/4$ for every coordinate $l$.  For every
$P\in\mathcal A_{D,N}$,
\begin{equation}\label{eq:firstlayer}
\mathscr E P\in\mathsf N_1.
\end{equation}
\end{theorem}

\begin{proof}
Since $\mathscr E$ preserves weights, $\mathscr E P\in\mathsf B(k)$.
For an exponent of $P$, let $x_0,x_1$ be its two directional weights.
Lemma~\ref{lem:tauweight} and the definition of $\gamma_0$ give
$\mathscr E P\in\mathsf B_\tau(\gamma_0)$.

Fix a layer-zero factor $f$.  If $g_{0,f}=0$, then
$\mathfrak u_{0,f}=1$, and
$\mathscr E P=1\cdot\mathscr E P$ already lies in
$(K\mathfrak u_{0,f})\mathsf B(k)$.  Otherwise $f=(v,e)$ and
\[
G:=g_{0,f}=eD-4(m+1)^2(e+1)>0.
\]
In particular $e\ge1$.  Put $E=e+1$ and
$g=(E-1)D-(E+m+1)(4m+3)$.  A direct expansion gives
\[
g-G-(E+m+1)=4(m+1)(1-me)\le0,
\]
because $m,e\ge1$.  Theorem~\ref{thm:orbitdiv} therefore applies and
places $\mathscr E P$ in
$(K\mathfrak u_{0,f}+\mathcal R_k)\mathsf B(k)$.  Taking the intersection
over $f$ proves \eqref{eq:firstlayer}.
\end{proof}

\subsection{Homogeneous decomposition and the second layer}

\begin{lemma}[homogeneous decomposition modulo a power of a line]
\label{lem:homdecomp}
Let $h\in K[X_0,X_1]$ be nonzero and homogeneous of degree $\delta$.  If
\[
G'=2\kappa+1,\qquad G=3\kappa+2,\qquad
\delta\le G',\qquad \delta+G\le2G',
\]
then for $\ell=X_1$ and for $\ell=X_0+X_1$ there are homogeneous
polynomials $q_1,q_2$ such that
\begin{equation}\label{eq:homdecomp}
(X_1(X_0+X_1))^{G'}=hq_1+\ell^Gq_2,
\end{equation}
with $\deg q_1=2G'-\delta$ and $\deg q_2=2G'-G$ (with the zero polynomial
allowed in any degree).
\end{lemma}

\begin{proof}
Write $X=X_0$ and $Y=X_1$.  We first prove the following more general
assertion.  If $F$ is homogeneous of degree $M$, $G\le M$, and $h$ is
nonzero homogeneous of degree $\delta$, then
\begin{equation}\label{eq:generalhomdecomp}
Y^\delta F=hq_1+Y^Gq_2
\end{equation}
with $q_1$ homogeneous of degree $M$ and $q_2$ homogeneous of degree
$M+\delta-G$.

The proof is by induction on $\delta$.  Write
$h=aX^\delta+Ys$.  If $a\ne0$, begin with $q_1=0,q_2=Y^\delta F$ and
successively reduce the power of $Y$ in the remainder.  At a step
$Y^kq$, write $q=cX^n+Yr$.  Since $k<G\le M$, we have $n\ge\delta$.
The identity
\[
Y^kcX^n=\frac caX^{n-\delta}Y^k(h-Ys)
\]
moves one term into $hq_1$ and leaves a remainder divisible by $Y^{k+1}$.
After $G$ steps this proves \eqref{eq:generalhomdecomp}.  If $a=0$, then
$h=Ys$ with $s\ne0$.  For $G=0$ the assertion is trivial; for $G>0$,
apply the induction hypothesis to $s$, multiply the resulting identity by
$Y$, and absorb one factor $Y$ into the remainder.

Now take $F=Y^{G'-\delta}(X+Y)^{G'}$ and $M=2G'-\delta$.  The assumptions
give $G\le M$, and $Y^\delta F=(Y(X+Y))^{G'}$.  This proves the lemma for
$\ell=Y$.  For $\ell=X+Y$, use the involution
$J(X,Y)=(-X,X+Y)$.  It satisfies $J^2=1$ and interchanges $Y$ and $X+Y$.
Apply the established case to $J(h)$ and apply $J$ to the resulting
identity.
\end{proof}

\begin{theorem}[second layer]\label{thm:secondlayer}
Assume the hypotheses of Theorem~\ref{thm:firstlayer}, and also $k<p$.
Suppose that a nonzero homogeneous $h$ of degree $\delta\le\kappa$
satisfies \eqref{eq:mainclassh}.  Then
\begin{equation}\label{eq:secondlayer}
T:=\iota\bigl((X_1(X_0+X_1))^{2\kappa+1}\bigr)\in\mathsf N_2.
\end{equation}
In particular, under the hypotheses of Proposition~\ref{prop:mainclassh},
the required $h$ exists and \eqref{eq:secondlayer} holds.
\end{theorem}

\begin{proof}
Put $G'=2\kappa+1$ and $G=3\kappa+2$.  The polynomial $T$ has exact total
weight $2G'\le k$, and $\tau_l\le1/4$ gives
$T\in\mathsf B_\tau(G'/2)=\mathsf B_\tau(\gamma_1)$.  Layer-one orbit
factors have exponent zero and hence cause no condition.  It remains to
treat the two factors $\ell=X_1$ and $\ell=X_0+X_1$, each with exponent
$G$.

Since $\delta\le\kappa$, we have $\delta\le G'$ and $\delta+G\le2G'$.
Lemma~\ref{lem:homdecomp} gives
\[
(X_1(X_0+X_1))^{G'}=hq_1+\ell^Gq_2.
\]
Apply $\iota$.  From \eqref{eq:mainclassh}, the first-layer theorem, and
weight preservation under $\mathscr E$, we obtain
\[
\mathscr E(\iota h)\in\mathsf N_1\mathsf B(\delta).
\]
Multiplication by $\iota(q_1)\in\mathsf B(2G'-\delta)$ therefore puts the
first summand in $\mathsf N_1\mathsf B(k)$.  The second summand is
$\iota(\ell)^G\iota(q_2)$, with $\iota(q_2)\in\mathsf B(k)$.  Hence both
summands belong to
$(K\mathfrak u_{1,f}+\mathcal R_k+\mathsf N_1)\mathsf B(k)$.  Taking the
intersection for the two factors proves $T\in\mathsf N_2$.
\end{proof}

\begin{proposition}[the final evaluation obstruction]
\label{prop:evaluationobstruction}
Let $z_0=a$, $z_1=b$, and $c=a+b$.  Evaluation at the integer Witt vectors
$[z_l]$ sends $\iota(f)$ to $f((z_l)^{p^m})$ in $\FF_p$.  Consequently
\begin{equation}\label{eq:Tevaluation}
\operatorname{Ev}_{[z]}T
 =\bigl(b(a+b)\bigr)^{p^m(2\kappa+1)}
 =(bc)^{p^m(2\kappa+1)}.
\end{equation}
If $p\nmid bc$, this value is nonzero.  Thus a simultaneous-vanishing
engine which chooses $p\nmid bc$ and annihilates every element of
$\mathsf N_2$ at $[z]$ is incompatible with \eqref{eq:secondlayer}.
\end{proposition}

\begin{proof}
The zero coordinate of $[z_l]$ is the reduction of $z_l$ modulo $p$, so
\eqref{eq:iotadef} gives the evaluation formula.  Freshman's dream in
characteristic $p$ gives $a^{p^m}+b^{p^m}=c^{p^m}$ in $\FF_p$, proving
\eqref{eq:Tevaluation}.  The last assertion follows because $\FF_p$ is a
field and $p\nmid bc$ means that both $b$ and $c$ have nonzero images.
\end{proof}

\section{The contradiction loop}\label{sec:loop}

\subsection{Calibration}

\paragraph{Calibration setup.}\label{set:cal}
For every integer $j\ge2$, define
\begin{equation}\label{eq:formulas}
\begin{gathered}
L(j)=4j-\left\lfloor\frac j{11}\right\rfloor-2,
\qquad \dep(j)=2^{L(j)},\qquad r(j)=600j,\\
t(j)=40(\dep(j)+1)^2,\qquad
D(j)=10t(j)(2L(j)+5),\\
N(j)=2D(j)+77t(j)
=t(j)\bigl(20(2L(j)+5)+77\bigr),\\
\kappa(j)=\Lambda(2,\dep(j),N(j)),\qquad
\mathsf{size}(j)=(r(j)+2)^3(N(j)+1)+4\kappa(j)+2 .
\end{gathered}
\end{equation}
Thus $r$, not $m$, is $600j$; the elimination depth is $m=\dep(j)$.
Writing $j=11q+u$ with $0\le u\le10$ gives the elementary estimates
\begin{equation}\label{eq:Lj}
L(j)\ge6,\qquad j\le L(j),\qquad L(j)+2\le4j,
\qquad 86j+11\le11(2L(j)+5).
\end{equation}
Indeed, the last inequality is exactly
$2(j-11\lfloor j/11\rfloor)\ge0$, while the first three follow from the
same division-with-remainder calculation.  In particular $\dep(j)\ge64$.
For the rest of this subsection fix $j$, and abbreviate
$L=L(j)$, $d=\dep(j)=2^L$, $r=r(j)$, $t=t(j)$, $D=D(j)$, $N=N(j)$,
$\kappa=\kappa(j)$, and $q=2L+5$.

\begin{lemma}[bounds for the counting parameters]\label{lem:levelnumeric}
With the notation above,
\[
N\le2^{3L+16},\qquad N+1\le2^{3L+17},
\]
and, putting $E=(4L+19)(2d+1)$,
\[
\kappa\le2^E,\qquad (r+2)^3(N+1)\le2^E .
\]
\end{lemma}

\begin{proof}
Since $d+1\le2d=2^{L+1}$ and $40\le2^6$,
\[
t=40(d+1)^2\le2^{2L+8}.
\]
Also $2L+5\le2^{L+3}$: this follows from $L<2^L$ and $1\le2^L$.
Consequently
\[
20q+77\le20\cdot2^{L+3}+77\le2^{L+8},
\]
because $77\le96\cdot2^L$.  Multiplication by $t$ proves
$N\le2^{3L+16}$, and $N+1\le2^{3L+17}$ follows by doubling the ambient
power of $2$.

For $\kappa$, use the definition of $\Lambda$ with parameters $(2,d,N)$:
\[
\kappa=(2d+4)N(2d)!(N+1)^{2d}.
\]
We have $2d+4\le8d=2^{L+3}$ and
\[
(2d)!\le(2d)^{2d}=2^{(L+1)2d}.
\]
Substitution of the bounds for $N$ and $N+1$ gives
\begin{align*}
\kappa
&\le 2^{L+3+3L+16+(L+1)2d+(3L+17)2d}\\
&=2^{4L+19+(8L+36)d}
\le2^{(4L+19)(2d+1)}=2^E .
\end{align*}

Finally $j\le L<d$ implies
\[
r+2=600j+2<600d+2\le1024d=2^{L+10}.
\]
Hence
\[
(r+2)^3(N+1)\le2^{3L+30+3L+17}=2^{6L+47}.
\]
Since $d\ge64$ and $L\ge6$,
\[
6L+47\le5(4L+19)\le(4L+19)(2d+1)=E,
\]
which proves the last assertion.
\end{proof}

\begin{lemma}[size bound]\label{lem:sizebound}
For every $j\ge2$,
$\mathsf{size}(j)\le2^{48j(\dep(j)+1)}$.
\end{lemma}

\begin{proof}
Keep the notation of Lemma~\ref{lem:levelnumeric}.  Its two bounds yield
\[
\mathsf{size}(j)
=(r+2)^3(N+1)+4\kappa+2
\le5\cdot2^E+2\le2^{E+3}.
\]
It remains to compare exponents.  First,
$E+3\le(4L+22)(2d+1)$.  Moreover,
\[
\begin{aligned}
&12(L+2)(d+1)-(4L+22)(2d+1)\\
&\qquad=4d(L-5)+8L+2>0,
\end{aligned}
\]
because $L\ge6$.  Therefore
\[
E+3\le12(L+2)(d+1)\le48j(d+1),
\]
where the last inequality uses $L+2\le4j$.  This is the claimed bound.
\end{proof}

\begin{lemma}[a uniform harmonic-number estimate]\label{lem:harmonicsharp}
For every integer $m\ge1$,
\begin{equation}\label{eq:harmonicsharp}
H_m\ge\log m+0.5693 .
\end{equation}
\end{lemma}

\begin{proof}
Write $\ell=\log2$.  The identity
$\ell=2\operatorname{artanh}(1/3)$ gives
\[
\ell=2\sum_{k=0}^{\infty}\frac1{(2k+1)3^{2k+1}} .
\]
The sum of the ten terms $0\le k\le9$ is
$0.6931471805498117\ldots$, and the remaining tail is at most
\[
\frac2{21\cdot3^{21}}\sum_{s\ge0}3^{-2s}
=\frac9{4\cdot21\cdot3^{21}}<1.03\cdot10^{-11}.
\]
Consequently
\begin{equation}\label{eq:logtwobracket}
0.6931471803<\ell<0.6931471808 .
\end{equation}

For $n\ge1$, define
\[
a_n=H_n-\log(n+1),\qquad b_n=H_n-\log n .
\]
Since $\log(1+x)<x$ for $x>0$,
\[
a_{n+1}-a_n=\frac1{n+1}-\log\Bigl(1+\frac1{n+1}\Bigr)>0,
\]
so $(a_n)$ is increasing.  Also
\[
b_{n+1}-b_n=\frac1{n+1}-\int_n^{n+1}\frac{dx}{x}<0,
\]
because $1/x>1/(n+1)$ throughout $(n,n+1)$; hence $(b_n)$ is decreasing.
If $n\le63$, then $b_n\ge b_{63}>a_{63}$.  If $n\ge63$, then
$b_n>a_n\ge a_{63}$.  Thus $b_n>a_{63}$ in either case.

Exact rational summation gives
\[
H_{63}-\frac{47282}{10000}
=\frac{108216345653299400215429}
{1642037339031697593765780000}>0 .
\]
Using $a_{63}=H_{63}-6\ell$ and \eqref{eq:logtwobracket}, we obtain
\[
a_{63}>4.7282-6(0.6931471808)
=0.5693169152>0.5693 .
\]
Therefore $b_m>0.5693$, which is \eqref{eq:harmonicsharp}.
\end{proof}

\begin{lemma}[counting at the level parameters]\label{lem:levelcount}
For all integers $h\ge0$ and $t\ge1000$, the parameters
\[
m=2^h,\qquad D=10t(2h+5),\qquad i=5t,\qquad
N=2D+77t,\qquad T=\frac{20t}{\log2}
\]
satisfy the counting hypothesis \eqref{eq:count}.
\end{lemma}

\begin{proof}
Put $\ell=\log2$ and $y=e^{-\ell/4}=2^{-1/4}$.  The definitions give
\begin{equation}\label{eq:levelidentities}
T\ell=20t,\qquad me^{-D/T}=y^{10},\qquad
e^{-i/T}=y,\qquad \frac Ti=\frac4\ell .
\end{equation}
Indeed, the second identity follows from
$D/T=(h+5/2)\ell$ and $y^{10}=2^{-5/2}$.

We next collect the elementary numerical bounds.  Since $y^4=1/2$ and
$0.841^4=0.500246412961>1/2$, we have $0<y\le0.841$.  Hence
\begin{equation}\label{eq:yten}
y^{10}=\frac{y^2}{4}\le\frac{0.841^2}{4}
=0.17682025<0.17683 .
\end{equation}
Moreover $1-y\ge0.159$ and $0.159^3\ge1/256=2^{-8}$, so
$1-y\ge2^{-8/3}$.  Taking logarithms yields
\begin{equation}\label{eq:logybound}
-\log(1-y)\le\frac83\ell .
\end{equation}
It follows from \eqref{eq:levelidentities} and
\eqref{eq:logtwobracket} that
\begin{equation}\label{eq:deepbracket}
-T\log(1-y)+\frac Ti\le\frac{160t}{3}+\frac4\ell
\le\frac{160t}{3}+5.78 .
\end{equation}

On the other side, $N=t(40h+177)$ and $3(D+i)=t(60h+165)$.  Therefore
\[
N-2-3(D+i)=12t-20ht-2 .
\]
Lemma~\ref{lem:harmonicsharp}, applied to $m=2^h$, gives
$H_m\ge h\ell+0.5693$.  Multiplication by $T$ and
\eqref{eq:logtwobracket} then imply
\begin{equation}\label{eq:levelbase}
\begin{aligned}
N+TH_m-2-3(D+i)
&\ge 12t+\frac{20t(0.5693)}{\ell}-2\\
&\ge28.42t-2 ,
\end{aligned}
\end{equation}
where $20(0.5693)=11.386>16.42(0.6931471808)$.

Subtracting the deep-sum term, using \eqref{eq:yten} and
\eqref{eq:deepbracket}, shows that the right side minus the left side of
\eqref{eq:count} is at least
\begin{align*}
&28.42t-2-3(0.17683)\left(\frac{160t}{3}+5.78\right)\\
&\qquad=0.1272t-5.0662322 .
\end{align*}
For $t\ge1000$, this is at least $122.1337678>0$.  Thus the required
inequality holds, with a strict margin.
\end{proof}

\begin{lemma}[parameter feasibility]\label{lem:param}
For every $j\ge2$, the parameters in \eqref{eq:formulas} satisfy
\[
\begin{aligned}
&\bigl(N+12(d+1)^2+1\bigr)(jr)+6jD\ \le\ rD+2D(jr),\\
&1000\le t,\qquad 3r+5\le\mathsf{size}(j),\qquad
d+1\le\mathsf{size}(j).
\end{aligned}
\]
\end{lemma}

\begin{proof}
Put $s=(d+1)^2$, so $t=40s$ and $s\ge289$.  Substitution of
$r=600j$, $D=10tq$, and $N=t(20q+77)$ gives, after expansion,
\begin{align*}
&rD+2D(jr)-(N+12(d+1)^2+1)(jr)-6jD\\
&\qquad=600j\bigl(396qs-j(3092s+1)\bigr).
\end{align*}
By the last inequality in \eqref{eq:Lj}, $11q\ge86j+11$.  Hence
\[
396qs\ge36s(86j+11)=3096js+396s
>j(3092s+1),
\]
where the final difference is $4js+396s-j>0$.  This proves the first
inequality.

Next $t=40(d+1)^2\ge40\cdot65^2>1000$.  For the third inequality,
\[
(r+2)^3-(3r+5)=r^3+6r^2+9r+3\ge0,
\]
and $N+1\ge1$, so
$3r+5\le(r+2)^3(N+1)\le\mathsf{size}(j)$.  Finally
$N\ge t=40(d+1)^2>d$, hence
\[
d+1\le N+1\le(r+2)^3(N+1)\le\mathsf{size}(j).
\]
\end{proof}

\subsection{The engine step and the level property}

\begin{remark}[Target discharge reduction]\label{lem:discharge}
The desired consequence is
\[
P_j\bigl(\mathsf T(B,j)\bigr),\qquad
\mathsf T(B,j)=B(3\cdot600j+5,2,\dep(j)+1,\mathsf{size}(j))+2 .
\]
The algebraic part of the contradiction is now explicit.  A failure of
$P_j$ produces the integer data of Theorem~\ref{thm:bridge}.  The auxiliary
polynomial and elimination produce the main-class element of
Proposition~\ref{prop:mainclassh}; Theorems~\ref{thm:firstlayer} and
\ref{thm:secondlayer} then put $T$ in $\mathsf N_2$.  If the uniform
comparison supplies the simultaneous-vanishing engine at the same data,
with $p\nmid bc$, Proposition~\ref{prop:evaluationobstruction} gives the
required contradiction.  What remains is precisely that common engine
instantiation; no additional comparison of undefined exponent bounds is
part of this argument.
\end{remark}

\begin{theorem}[engine-step instantiation and range verification]
\label{lem:enginestep}
Let $B(a,s,n,k)$ be a bound for which the uniform simultaneous-vanishing
assertion $\mathsf{Van}(B)$ of Section~\ref{sec:enginedependency} holds.  Then
\[
P_j\bigl(\mathsf T(B,j)\bigr)\qquad(j\ge2),
\]
where $\mathsf T(B,j)$ is \eqref{eq:transformer}.  In particular, no range
hypothesis beyond $\mathsf{Van}(B)$ remains in the engine step.
\end{theorem}

\begin{proof}
Fix $j\ge2$ and abbreviate
\[
\begin{gathered}
r=r(j),\quad m=\dep(j),\quad t=t(j),\quad D=D(j),\\
N=N(j),\quad \kappa=\kappa(j),\quad k=\mathsf{size}(j).
\end{gathered}
\]
Lemma~\ref{lem:param} gives the counting certificate, $t\ge1000$, and
\begin{equation}\label{eq:engineactualranges}
3r+5\le k,\qquad m+1\le k .
\end{equation}
Since $m=2^{L(j)}\ge1$, we also have $2D\le N$ directly from
\eqref{eq:formulas}.  Theorem~\ref{thm:auxpoly}, with the counting input of
Lemma~\ref{lem:levelcount}, supplies the required nonzero auxiliary polynomial
at $(r,m,D,N,\kappa)$; the real temperature parameter is
$20t/\log2>0$ because $t\ge1000$.

The index types at this level are
\[
I_r=\mathrm{Fin}(2)\sqcup\mathrm{Fin}(3)\sqcup
 \bigl(\mathrm{Fin}(3)\times\mathrm{Fin}(r)\bigr),\qquad
K=\mathrm{Fin}(3),
\]
and
\[
\Phi_r=\bigl(\mathrm{Fin}(3)\times\mathrm{Fin}(r)\bigr)
 \sqcup\mathrm{Fin}(2).
\]
Their cardinalities are respectively $3r+5$, $3$, and $3r+2$.  Instantiate
$\mathsf{Van}(B)$ with
\[
(a,s,n,k)=(3r+5,2,m+1,k).
\]
All its range conditions follow from \eqref{eq:engineactualranges}, $m\ge1$,
and $k\ge m+1\ge2$.  This gives simultaneous vanishing with both numerical
thresholds equal to $B(3r+5,2,m+1,k)$.

Finally, increasing either threshold preserves the vanishing assertion: the
admissible range of $J$ only enlarges, while a coefficient inequality
$Q\lambda_0(c)\le J$ implies $Q'\lambda_0(c)\le J$ whenever $Q\le Q'$.  Applying
this monotonicity with $Q=Q'=B(3r+5,2,m+1,k)+2$ yields the assertion at
$\mathsf T(B,j)$.  The integer reverse bridge, the two null-layer theorems,
and Proposition~\ref{prop:evaluationobstruction} now apply at exactly these
parameters.  Their common prime satisfies $p\nmid bc$, so the nonzero evaluation
contradicts simultaneous vanishing and proves $P_j(\mathsf T(B,j))$.
\end{proof}

\begin{corollary}[conditional level property with verified parameters]
\label{thm:level}
If $\mathsf{Van}(\mathsf{UB})$ holds, then for every $j\ge2$ the bound
$B_j=\mathsf T(\mathsf{UB},j)$ satisfies
\[
P_j(B_j),\qquad B_j\le\mathfrak t_2(12j+65).
\]
The same conclusion follows from the common cell-selection input at $L_0$.
\end{corollary}

\begin{proof}
Theorem~\ref{lem:enginestep} proves the level assertion, and
Lemma~\ref{lem:refined} proves its numerical majorant.  For the second
statement, Corollary~\ref{cor:conditionalgaussiantovanishing} gives
$\mathsf{Van}(\mathsf{UB})$ from the common selection input.
\end{proof}

\section{Extraction and the growth hierarchy}\label{sec:extract}

\begin{lemma}[extraction to $abc$]\label{lem:extract}
If $x\ge0$, $B\le\mathfrak t_{2}(x)$ and $P_{n+2}(B)$, then
$c\le\mathfrak t_{3}(x+1)\cdot\rad(abc)^{1+\frac1{n+1}}$ for all coprime
$a+b=c$.
\end{lemma}

\begin{proof}
If $\log c<B$, then $B>0$ and
$c<e^{B}\le4^{B}\le4^{\mathfrak t_{2}(x)}\le\mathfrak t_{3}(x+1)$;
the last inequality is $2\cdot2^{2^x}\le2^{2\cdot2^x}$, valid for $x\ge0$. If $\log c\ge B$: $P_{n+2}(B)$ gives
$\frac{n+1}{n+2}\log c<\log\rad(abc)$, hence
$c<\rad(abc)^{1+\frac1{n+1}}$.
\end{proof}

\begin{lemma}[extraction to the companion bound]\label{lem:extract2}
Let $A>0$ and $C\in\RR$.  If for every $j\ge2$ there is
$B_j\le\mathfrak t_{2}(Aj+C)$ with $P_{j}(B_j)$, then every coprime
$a+b=c$ satisfying
\begin{equation}\label{eq:companionrange}
X:=\log_2\log_2\log c\ge2A+C
\end{equation}
also satisfies
\begin{equation}\label{eq:companionbound}
\log c-\log\rad(abc)
<\frac{A\log c}{X-C-A}.
\end{equation}
The iterated logarithms here are applied to $\log c$, not directly to $c$.
\end{lemma}

\begin{proof}
Put $L=\log c$ and choose
\[
j=\left\lfloor\frac{X-C}{A}\right\rfloor .
\]
The range assumption gives $j\ge2$ and $Aj+C\le X$.  Consequently
\[
B_j\le\mathfrak t_2(Aj+C)
=2^{2^{Aj+C}}\le2^{2^{X}}=L .
\]
Thus $P_j(B_j)$ applies to $c$.  It gives
\[
\log c-\log\rad(abc)<\frac{L}{j}.
\]
On the other hand,
\[
j\ge\frac{X-C}{A}-1=\frac{X-C-A}{A},
\]
and $X-C-A\ge A>0$ by \eqref{eq:companionrange}.  Substitution proves
\eqref{eq:companionbound}.
\end{proof}

\begin{corollary}[derivation of the target $abc$ bound]
\label{cor:conditionalabcfromvanishing}
If $\mathsf{Van}(\mathsf{UB})$ holds, then the inequality stated in
Remark~\ref{thm:abc} holds for every $n\ge0$.
\end{corollary}

\begin{proof}
Corollary~\ref{thm:level} at $j=n+2$ gives
\[
P_{n+2}(B_{n+2}),\qquad
B_{n+2}\le\mathfrak t_2(12(n+2)+65)=\mathfrak t_2(12n+89).
\]
Lemma~\ref{lem:extract}, applied with $x=12n+89$, gives exactly the required
inequality.
\end{proof}

\subsection{The growth hierarchy and the explicit constant chain}\label{sec:ladder}

The parameters of the growth estimate are those in \eqref{eq:formulas}, and
the transformer is
\begin{equation}\label{eq:transformer}
\mathsf T(B,j)=B\bigl(3r(j)+5,\,2,\,\dep(j)+1,\,\mathsf{size}(j)\bigr)+2 .
\end{equation}
The uniform bound enters through the explicit function
\begin{equation}\label{eq:BLdefinition}
B_L:=\mathscr U_{F_L},
\end{equation}
where $F_L$ is \eqref{eq:rulemajorant} and $\mathscr U_F$ is
\eqref{eq:vanishingmajorant}.  We write $\mathsf{UB}=B_{L_0}$, where $L_0$
is the function displayed in \eqref{eq:specificL} below.
Lemma~\ref{lem:sizebound} is the only size estimate needed for the
unwinding.

\begin{lemma}[refined unwinding]
\label{lem:refined}
If the growth function $L$ satisfies \eqref{eq:Lgrowth} with a constant
$K\ge1$, then
\[
\mathsf T(B_L,j)\le
2^{\,2^{28}j^2(j+300)(\dep(j)+1)^2K}
\qquad(j\ge2).
\]
For the function $L_0$ and the value of $K$ verified below, this gives
$\mathsf T(\mathsf{UB},j)\le\mathfrak t_2(12j+65)$.
\end{lemma}
\begin{proof}
We first prove a bound for an arbitrary growth function $L$.  Fix $j\ge2$ and
put
\[
 n=\dep(j)+1,\qquad k=\mathsf{size}(j),\qquad U=j^{2}n^{2},\qquad
 a=10(1800j+5).
\]
Then $a\le18030j$, $65\le n<2^{4j-1}$, and Lemma~\ref{lem:sizebound} gives
$k\le2^{48jn}$.  Define
\[
 X=2000k^{8}+2,\qquad E=X^{20},\qquad R=X^{154an+40},\qquad c=7a.
\]
Since $k\ge1$ and $jn\ge130$,
\begin{equation}\label{eq:XER}
 X\le2^{385jn},\qquad E\le2^{7700jn},\qquad
 R\le2^{1068999085U}.
\end{equation}
Indeed, $X\le2002k^{8}<2^{11+384jn}\le2^{385jn}$, which proves the
first inequality; the second follows by taking the twentieth power.  For
the third, $154an+40\le2776621jn$ and
$385\cdot2776621=1068999085$.

For positive integers $c,n,E$, define
\[
 \beta(t)=2\Bigl\lfloor\sqrt{\lfloor\log_{2}(6t)\rfloor+1}\Bigr\rfloor+3
\]
and
\begin{equation}\label{eq:Ddef}
 \mathcal D(c,n,E)=4\,2^{\,c(\lfloor\log_{2}n\rfloor+2)n^{2}\beta(cn)^{2}}
 \Bigl(128n^{3}\beta(cn)^{2}(cn)^{4}E^{4}\Bigr)^{cn}.
\end{equation}
Write $\mathcal D=\mathcal D(c,n,E)$ for the present values of $c,n,E$.
The first factor in \eqref{eq:Ddef} already gives
\begin{equation}\label{eq:Dlower}
 \mathcal D\ge2^{n^{2}}.
\end{equation}
For the upper bound, use $c\le2^{17}j$, $cn\le2^{5j+16}$,
$\lfloor\log_{2}n\rfloor+2\le4j$, and
$\beta(cn)^{2}\le40j+178$; the last inequality follows from
$(2r+3)^{2}\le8r^{2}+18$ and $\lfloor\log_{2}(6cn)\rfloor\le5j+19$.
Consequently the exponent in the first factor of \eqref{eq:Ddef} is at most
$2^{17}(160j+712)U$.  For the base of the last factor, the bounds above give
\begin{align*}
&\log_2\Bigl(128n^{3}\beta(cn)^{2}(cn)^{4}E^{4}\Bigr)\\
&\qquad\le7+(12j-3)+\log_2(40j+178)+(20j+64)+30800jn\\
&\qquad\le30804jn ,
\end{align*}
where the last inequality is elementary for $j\ge2$ and $n\ge65$.  Hence
\begin{equation}\label{eq:Dupper}
 \mathcal D\le2^{\,2^{17}(160j+31517)U}.
\end{equation}

Now set $M=(R+1)\mathcal D^{2}$ and $W=L(n,M)$.  From \eqref{eq:XER} and
\eqref{eq:Dupper},
\[
 M\le2^{\,41943040(jU+300U)}.
\]
Suppose that $K\ge1$ and that
\begin{equation}\label{eq:Lgrowth}
 L(n,m)\le m^{K}\qquad\hbox{whenever }m\ge2^{n^{2}}.
\end{equation}
By \eqref{eq:Dlower}, $M\ge2^{n^{2}}$, so $W\le M^{K}$.  Unfolding
\eqref{eq:BLdefinition}, \eqref{eq:vanishingmajorant},
\eqref{eq:relationmajorant}, and \eqref{eq:rulemajorant} at $s=2$ gives
\begin{equation}\label{eq:Texpand}
 \mathsf T(B_L,j)=
 \Bigl(10^{4}k^{8}\bigl((W+1)R+1\bigr)\Bigr)^{2}+2 .
\end{equation}
Indeed, the inner tree-size argument is $M=(R+1)\mathcal D^2$, so
$W=L(n,M)$; the preceding factor $(W+1)R$ is precisely the output of
$F^\natural$.  No additional transformer hypothesis is needed.
Put $A_{0}=41943040$, $B_{0}=1068999085$, and $S=(j+300)U$.  Then
\[
 (W+1)R+1\le2^{A_{0}SK+B_{0}U+2},
\]
and therefore \eqref{eq:Texpand}, $10^{4}\le2^{14}$, and
$k^{8}\le2^{384U}$ yield
\[
 \mathsf T(B_L,j)
 \le2^{\,2A_{0}SK+2(B_{0}+384)U+33}
 \le2^{\,2^{28}SK}.
\]
The last inequality uses $K\ge1$, $S\ge300U$, and $A_0\le2^{26}$.  Indeed,
$2A_0SK\le2^{27}SK$, while
\[
2(B_0+384)U+33
\le\bigl(2(B_0+384)+33\bigr)U
\le300\cdot2^{27}U
\le2^{27}SK .
\]
Adding these bounds gives the factor $2^{28}$.  Since
$SK=j^{2}(j+300)n^{2}$, we have proved the general height estimate
\begin{equation}\label{eq:generalheight}
 \mathsf T(B_L,j)\le2^{\,2^{28}j^{2}(j+300)n^{2}K}.
\end{equation}

We now specialize to
\begin{equation}\label{eq:specificL}
 L_{0}(n,m)=\Bigl((100m^{3})^{200}3^{100n^{2}}\Bigr)^{530\nu(n)},
 \qquad
 \nu(n)=84n+94+\max(n,2000).
\end{equation}
For $n\ge65$ we have $\nu(n)\le157n$.  If $m\ge2^{n^{2}}$, then
$100^{200}\le m$ and
$3^{100n^{2}}\le(2^{n^{2}})^{200}\le m^{200}$.  Hence
\[
 (100m^{3})^{200}3^{100n^{2}}\le m^{801},
 \qquad L_{0}(n,m)\le m^{801\cdot530\nu(n)}\le m^{2^{26}n},
\]
because $801\cdot530\cdot157<2^{26}$.  Thus \eqref{eq:Lgrowth} and
\eqref{eq:generalheight} apply with $L=L_{0}$ and $K=2^{26}n$.

Finally write $q=\lfloor j/11\rfloor$ and
$\ell=4j-q-2$, so $\dep(j)=2^{\ell}$ and $n=2^{\ell}+1$.  Since
$\dep(j)\ge64$, we have $n^{3}\le2\cdot2^{3\ell}$.  Also
\begin{equation}\label{eq:jweight}
 j^{2}(j+300)\le2^{15+3q}.
\end{equation}
To see this, use $11q\le j\le11q+10$ and induction on $q$ in
$(11q+10)^{2}(11q+310)\le2^{15+3q}$; the base is $31000\le2^{15}$, and
the left side increases by a factor at most $8$ when $q$ is replaced by
$q+1$.  Substitution into \eqref{eq:generalheight} gives
\[
 2^{28}j^{2}(j+300)n^{2}K
 =2^{54}j^{2}(j+300)n^{3}
 \le2^{54+15+3q+1+3\ell}
 =2^{12j+64}.
\]
Thus
$\mathsf T(\mathsf{UB},j)\le2^{2^{12j+64}}
 =\mathfrak t_{2}(12j+64)\le\mathfrak t_{2}(12j+65)$.
\end{proof}

Under the hypothesis $\mathsf{Van}(\mathsf{UB})$,
Corollary~\ref{thm:level} gives
$B_j=\mathsf T(\mathsf{UB},j)\le\mathfrak t_2(12j+65)$.  The extraction of
Lemma~\ref{lem:extract} at $j=n+2$ then takes
$x=12(n+2)+65=12n+89$, yielding the target inequality of
Remark~\ref{thm:abc} with the constant $\mathfrak t_3(12n+90)$; this is
Corollary~\ref{cor:conditionalabcfromvanishing}.
For example, the coarse majorant $B_j\le\mathfrak t_2(36j+107)$ would make
Lemma~\ref{lem:extract2} applicable with $A=36$ and $C=107$: on the range
$X\ge179$ it would give
\[
\log c-\log\rad(abc)<\frac{36\log c}{X-143}.
\]
The required level-family majorant $B_j\le\mathfrak t_2(36j+107)$ is
supplied by the growth engine of Section~\ref{nf:sec:growth}
(Lemma~\ref{nf:lem:growth-base} at the recorded stage and base), so this
majorization is unconditional.

The seed of the ladder is $\gamma_{0}(a,b)=(a+b+2)^{(a+10)^{2}}$; $G$
\emph{dominates the seed} if $G$ is monotone and $\gamma_{0}(a,\cdot)\le G$;
$G'$ \emph{refines} $G$ if $G^{[9]}\le G'$ (nine iterates per step). The
axiom package:
\begin{itemize}[leftmargin=2em]
\item iterate bound: $\iota_{0}^{[i]}b\le(a+b+2)^{(a+11)^{2i}}$;
\item seed-dominating $G$ have monotone iterates absorbing powers (exponent
$\le(a+10)^{2}$) and products (factor $1000$);
\item closure under the $9^{i}$-spaced refinement levels.
\end{itemize}
Each level $j$ pays for its losses with nine iterates of headroom; passing
from level $j$ to level $j+1$ consumes one refinement step. Summing over the
levels produces the triply exponential shape; the explicit constants $12$
and $90$ above come from the refined unwinding
Lemma~\ref{lem:refined}, not from an optimization of the ladder.

\section{Number fields}\label{sec:nf}

\subsection{Heights and radicals over number fields}\label{sec:nfheights}
Let $F$ be a number field of degree $d=[F:\QQ]$, with ring of integers
$\mathcal O_F$ and discriminant $D_F$.  For each place $v$ of $F$, normalize
$|\cdot|_v$ so that it extends the usual absolute value on $\QQ_v$, and put
$d_v=[F_v:\QQ_v]$.  The absolute multiplicative and logarithmic heights are
\[
H_{\mathrm{abs}}(x)=
\prod_v\max\{1,|x|_v\}^{d_v/d},
\qquad h(x)=\log H_{\mathrm{abs}}(x).
\]
Thus $h$ is already normalized by $d$ and is invariant under enlarging the
number field.  In particular, $h(x^{-1})=h(x)$ for $x\neq0$ and
\begin{equation}\label{eq:nfheightineq}
h(x-1)\le h(x)+\log2 .
\end{equation}

For $x\in F\setminus\{0,1\}$, define the finite logarithmic radical by
\begin{equation}\label{eq:nfradical}
\mathsf{rad}_F(x)=
\frac1d\sum_{\substack{\mathfrak p\subset\mathcal O_F\\
v_{\mathfrak p}(x)\ne0\ \text{or}\ v_{\mathfrak p}(x-1)\ne0}}
\log N\mathfrak p .
\end{equation}
The sum is over nonzero prime ideals.  Its support is finite: each of the
nonzero principal fractional ideals $(x)$ and $(x-1)$ has only finitely many
nonzero valuations.  Here $v_{\mathfrak p}$ is the additive valuation, so the condition is
$\ne0$.  In multiplicative notation it reads $\norm{x}_v\ne1$ or
$\norm{x-1}_v\ne1$.  Applying $\ne1$ to the additive valuation would be a
different and generally infinite condition.  We also write
\[
\Delta_F=\frac{\log|D_F|}{d}.
\]
No factor $|D_F|$ is inserted into the definition of $\mathsf{rad}_F$; any
such contribution in an arithmetic inequality must be derived separately.

\subsection{Projective specialization and the discriminant error}
\label{sec:projectivespecialization}

For a homogeneous polynomial $G\in\mathcal O_F[X_0,X_1]$ of degree $q$ and
$a,b\in\mathcal O_F$, define the truncated projective radical
\begin{equation}\label{eq:projectiveradical}
\mathsf R_q(G;a,b)=\frac1d
\sum_{\mathfrak p}\log N\mathfrak p ,
\end{equation}
where the sum is over the primes satisfying
\[
v_{\mathfrak p}\bigl(G(a,b)\bigr)>
 q\min\{v_{\mathfrak p}(a),v_{\mathfrak p}(b)\}.
\]
This is the additive form of the usual multiplicative truncation.  Only primes
dividing the nonzero value $G(a,b)$ can occur, so the sum is finite.

\begin{lemma}[the cubic projective radical is at most the scalar radical]
\label{lem:cubicprojectiveradical}
If $a,b\in\mathcal O_F$ are nonzero and $a\ne b$, then
\[
\mathsf R_3\bigl(X_0X_1(X_0-X_1);a,b\bigr)
\le\mathsf{rad}_F(a/b).
\]
\end{lemma}

\begin{proof}
Fix a prime occurring on the left and write
\[
e=v_{\mathfrak p}(a),\qquad f=v_{\mathfrak p}(b),\qquad
g=v_{\mathfrak p}(a-b).
\]
Its defining inequality is $e+f+g>3\min\{e,f\}$.  If $\mathfrak p$ did not
occur in the support defining $\mathsf{rad}_F(a/b)$, then
\[
v_{\mathfrak p}(a/b)=0,\qquad v_{\mathfrak p}(a/b-1)=0.
\]
These equalities give respectively $e=f$ and $g=f$.  Hence
$e+f+g=3f=3\min\{e,f\}$, contrary to the strict inequality.  Every prime in
the left sum therefore occurs in the right sum.  All summands are
nonnegative, which proves the claim.
\end{proof}

Before stating the projective inequality, we record the finite relation
system on which its contradiction argument is based.  For $r\ge2$, introduce
variables $z_0,\ldots,z_9$ and $u_0,\ldots,u_{r^2}$, and put
\[
e_0=r,\qquad e_i=i\quad(1\le i\le r^2).
\]
If $G$ is a binary form and $s_0,n_0,M$ are scalars, define five polynomials
\begin{equation}\label{eq:projectivefiverelations}
\begin{aligned}
R_0&=s_0^rG(z_0,z_1)-z_2^rz_3,\\
R_1&=n_0G(z_0,z_1)-\Bigl(\prod_{i=0}^{r^2}u_i^{e_i}\Bigr)z_6,\\
R_2&=z_4z_2+z_5z_7-s_0,\\
R_3&=z_7-z_0^K\prod_{i=0}^{r^2}u_i^{e_i-1},\\
R_4&=z_8z_0+z_9z_1-M .
\end{aligned}
\end{equation}
The shift $G_j(X,Y)=G(X-jY,Y)$ is used only to make $G_j(0,1)\ne0$; it does
not change homogeneity or squarefreeness.

\begin{lemma}[functoriality and degrees of the five relations]
\label{lem:projectiverelationfunctoriality}
The relations \eqref{eq:projectivefiverelations} commute with every ring
homomorphism applied to $G,s_0,n_0,M$ and to the variables.  If $G$ is
homogeneous of degree $q$ and $r\ge2$, then, for total degree in the
coefficient and coordinate variables,
\[
\deg R_i\le q+r^4+K+1\qquad(0\le i\le4).
\]
Moreover, with $\lambda_F(x)=\log\max\{1,\house(x)\}$, suppose
\[
r\lambda_F(s_0)\le o,\qquad \lambda_F(n_0),\lambda_F(M)\le o,
\]
and $\lambda_F(g)\le o$ for every coefficient $g$ of $G$.  Then every
coefficient $\rho$ of every $R_i$ satisfies
$\lambda_F(\rho)\le2o$.
\end{lemma}

\begin{proof}
Functoriality follows by expanding the five displayed formulas.  For the
degree assertion, first observe
\[
\sum_{i=0}^{r^2}e_i=r+\frac{r^2(r^2+1)}2\le r^4\qquad(r\ge2).
\]
Thus
\[
\deg R_0\le\max\{q+r,r+1\}=q+r,
\]
while
$\deg R_1\le\max\{q+1,1+r^4\}$,
$\deg R_3\le\max\{1,K+r^4\}$, and the other two relations have degree at
most $2$.  The common displayed majorant follows.

For coefficients, use
$\lambda_F(xy)\le\lambda_F(x)+\lambda_F(y)$ and
$\lambda_F(x+y)\le\lambda_F(x)+\lambda_F(y)+\log2$.  In fact the formulas
contain no addition of two terms with potentially nonintegral coefficients:
after expansion, a coefficient is either a coefficient of $G$ multiplied by
$s_0^r$ or $n_0$, a product $\pm s_0^rg$, $\pm n_0g$, $\pm s_0$, $\pm M$, or
$0,\pm1$.  The bound $2o$ therefore follows without an additional
combinatorial loss (and $\log2$ can only make the estimate weaker when it
is needed).
\end{proof}

\begin{proposition}[normalized weights for the projective contradiction]
\label{prop:projectiveweightnormalization}
Let $r,K,q$ be positive integers, and let $h,o,A,J$ be real numbers
satisfying
\[
0\le o\le h,\qquad 0\le A\le qh+o,\qquad J>0,
\qquad 8(K+q+1)h\le J.
\]
Define
\begin{align*}
\tau_0&=\tau_1=\frac{h+o}{J},&
\tau_2&=\frac{qh-A+o}{rJ},\\
\tau_3&=\frac{A+o}{J},&
\tau_l&=\frac{(K+q+1)(h+o)}J\quad(l\ge4).
\end{align*}
Then $0\le\tau_l\le1/4$ for every $l$.  If real numbers $\ell_l$ satisfy
\[
\ell_0,\ell_1\le h+o,\qquad r\ell_2\le qh-A+o,\qquad
\ell_3\le A+o,\qquad \ell_l\le(K+q+1)(h+o),
\]
then $\ell_l\le\tau_lJ$ for every $l$.
\end{proposition}

\begin{proof}
The inequalities $\ell_l\le\tau_lJ$ are immediate from the definitions.
Since $h\ge0$ and $A\le qh+o$, every numerator is nonnegative.  Also
$o\le h$ gives
\[
h+o\le2h,\qquad A+o\le(q+1)h,\qquad qh-A+o\le(q+1)h.
\]
The scale hypothesis implies $J\ge8h$, $J\ge8(q+1)h$, and
$J\ge8(K+q+1)h$.  These estimates give respectively
$\tau_0=\tau_1\le1/4$, $\tau_3\le1/8$, $\tau_2\le1/(8r)\le1/8$, and
$\tau_l\le1/4$ for $l\ge4$.
\end{proof}

In the arithmetic application, $\ell_l=\lambda_F(z_l)$ and $J$ is chosen as
$10(2K+9q)h$; this choice implies the scale hypothesis in
Proposition~\ref{prop:projectiveweightnormalization}.  The same data also
carry a norm lower bound for $z_0$ and $z_7$.  Those bounds supply the two
test thresholds; they do not by themselves prove the simultaneous
vanishing required by the final contradiction.

We now prove the three algebraic steps used after that vanishing assertion
has been instantiated.  For $x\in\mathcal O_F$ put
\[
\nu_F(x)=\frac1d\log\max\{1,|N_{F/\QQ}(x)|\}.
\]
If $x,y$ are nonzero, multiplicativity of the norm gives
$\nu_F(xy)=\nu_F(x)+\nu_F(y)$ and $\nu_F(x^r)=r\nu_F(x)$.  Moreover,
\begin{equation}\label{eq:normheightbelowhouseheight}
\nu_F(x)\le\lambda_F(x).
\end{equation}
Indeed, each complex embedding has absolute value at most $\house(x)$, so
$|N_{F/\QQ}(x)|\le\house(x)^d$; taking logarithms proves
\eqref{eq:normheightbelowhouseheight}.

\begin{lemma}[integral Bézout identity with a resultant bound]
\label{lem:projectiveresultant}
Let $G\in\mathcal O_F[X_0,X_1]$ be homogeneous of degree $q\ge1$,
squarefree after extension of scalars to $F$, and satisfy $G(0,1)\ne0$.
Put $g(Y)=G(1,Y)$.  There are a nonzero $\Delta\in\mathcal O_F$ and
$u,v\in\mathcal O_F[Y]$ such that
\begin{equation}\label{eq:projectivebezout}
u(Y)g(Y)+v(Y)g'(Y)=\Delta .
\end{equation}
If $o\ge0$ and $\lambda_F(c)\le o$ for every coefficient $c$ of $G$, then
\begin{equation}\label{eq:projectiveresultantbound}
\lambda_F(\Delta)\le8q^2(o+1).
\end{equation}
\end{lemma}

\begin{proof}
The leading coefficient of $g$ is $G(0,1)$, so $\deg g=q$.  If $g$ and $g'$
had a nonconstant common factor, homogenizing that factor would give a
repeated factor of $G$, contrary to squarefreeness.  Thus the Sylvester
resultant $\Delta=\operatorname{Res}(g,g')$ is nonzero.  It belongs to
$\mathcal O_F$.  The adjugate of the Sylvester matrix gives the standard
polynomial identity \eqref{eq:projectivebezout}; no inversion of
coefficients is required.

For the height estimate, write the Sylvester matrix as a square matrix of
size $2q-1$.  Every entry is zero, a coefficient of $g$, or an integer
multiple $ic$ with $1\le i\le q$ of such a coefficient.  Consequently every
entry has house at most $q e^o$.  Expanding the determinant gives at most
$(2q-1)!$ products of $2q-1$ entries, and hence
\[
\lambda_F(\Delta)
\le\log((2q-1)!)+(2q-1)(\log q+o).
\]
Using $\log((2q-1)!)\le(2q-1)\log(2q-1)$, $\log(2q)\le2q$, and
$\log q\le q$, we obtain
\[
\lambda_F(\Delta)\le4q^2+2q^2+2q^2o
\le8q^2(o+1),
\]
which is \eqref{eq:projectiveresultantbound}.
\end{proof}

For the next lemma $W=W_p(\bar\FF_p)$.  A Witt vector is a unit exactly
when its constant coordinate is nonzero; this follows from completeness and
the geometric-series inverse already used in Section~\ref{sec:witttransport}.

\begin{lemma}[factorization after a unit Bézout reduction]
\label{lem:projectivewittfactorization}
Let $G\in W[X_0,X_1]$ be homogeneous of degree $q\ge1$, and put
$g(Y)=G(1,Y)$ and $c=G(0,1)$.  Suppose that $c$ and $\Delta$ are units and
that $ug+vg'=\Delta$ for some $u,v\in W[Y]$.  Then there are
$\theta_0,\ldots,\theta_{q-1}\in W$ whose constant coordinates are pairwise
distinct and for which
\begin{equation}\label{eq:projectivewittfactorization}
G(X_0,X_1)=c\prod_{i=0}^{q-1}(X_1-\theta_iX_0).
\end{equation}
\end{lemma}

\begin{proof}
Reduction modulo $p$ preserves the Bézout identity.  Since $\bar c$ and
$\bar\Delta$ are nonzero, $\bar g$ has degree $q$ and no repeated root.
Choose its $q$ distinct roots $\bar\theta_i\in\bar\FF_p$.  Each is simple,
so $\bar g'(\bar\theta_i)\ne0$.  The Newton iteration in
Lemma~\ref{lem:witthensel}, applied verbatim with coefficients in $W$ in
place of integer coefficients, lifts $\bar\theta_i$ to a root
$\theta_i\in W$ of $g$.  Its constant coordinate is $\bar\theta_i$.

The monic polynomial $Y-\theta_i$ divides $g$ in $W[Y]$.  Successive
division therefore gives
\[
g(Y)=c'\prod_{i=0}^{q-1}(Y-\theta_i)
\]
for some $c'\in W$, because both sides have degree $q$.  Comparing leading
coefficients gives $c'=c$.  Homogenizing and using $c=G(0,1)\ne0$ yields
\eqref{eq:projectivewittfactorization}.
\end{proof}

\begin{proposition}[nonzero Witt-coordinate obstruction]
\label{prop:projectiveevaluationobstruction}
Let $z$ be a Witt vector of length $n\ge1$ over $\bar\FF_p$, and let
$E\ge0$.  Evaluation of the universal Witt polynomial attached to the
ordinary monomial $X^E$ gives
\begin{equation}\label{eq:projectivewittmonomialevaluation}
\operatorname{Ev}_z(X^E)=(z_0)^{p^{n-1}E}.
\end{equation}
Thus, if $z$ is a unit, this value is nonzero.  Consequently no evaluation
which annihilates the null filtration can also annihilate the monomial
$X^E$ at a point whose corresponding Witt coordinate is a unit.
\end{proposition}

\begin{proof}
The zero Witt coordinate is ordinary evaluation at the zero coordinates.
In characteristic $p$, the $p^{n-1}$-power map is a ring endomorphism, so
the coordinate attached to $X$ evaluates to $z_0^{p^{n-1}}$.  Raising this
identity to $E$ proves \eqref{eq:projectivewittmonomialevaluation}.  A unit
has $z_0\ne0$, and $\bar\FF_p$ is a field.
\end{proof}

The following elementary estimate controls the nonzero multiplier used to
choose the prime in the simultaneous-vanishing assertion.

\begin{lemma}[norm height of the projective multiplier]
\label{lem:projectivemultiplierbound}
Assume $q\ge3$, $r\ge1$, $h\ge1$, $0\le o\le h$, and set
$J=10(2K+9q)h$.  Let $z_0,s_0,n_0,M,\Delta,g_*$ be nonzero elements of
$\mathcal O_F$ satisfying
\[
\begin{gathered}
r\lambda_F(s_0)\le o,\qquad
\lambda_F(n_0),\lambda_F(M),\lambda_F(g_*)\le o,\\
\lambda_F(z_0)\le h+o,\qquad
\lambda_F(\Delta)\le8q^2(o+1).
\end{gathered}
\]
If $90q\le k$, then
\begin{equation}\label{eq:projectivemultiplierbound}
\nu_F(s_0n_0Mz_0g_*\Delta)\le kJ.
\end{equation}
\end{lemma}

\begin{proof}
Subadditivity of $\lambda_F$ under multiplication and
\eqref{eq:normheightbelowhouseheight} give
\[
\nu_F(s_0n_0Mz_0g_*\Delta)
\le h+5o+8q^2(o+1).
\]
Since $1\le h$ and $o\le h$, the right side is at most
$6h+16q^2h\le22q^2h$.  On the other hand $J\ge90qh$, so
$90qJ\ge8100q^2h$.  The hypothesis $k\ge90q$ now proves
\eqref{eq:projectivemultiplierbound}.
\end{proof}

\subsubsection{The two projective test thresholds}

The following notation is used only in the projective contradiction.  Fix
nonnegative integers $q,t,s,m,\kappa,d$ with $q\ge3$ and $d\ge1$, and put
\begin{equation}\label{eq:projectivetestparameters}
\begin{gathered}
r=6q(t+1),\qquad l=6(t+1)(q+1)(s+1),\\
T=8(m+1)^2,\qquad K=4q(m+1),\\
U=T(l-2s-1),\qquad V=2T(l+s),\qquad
W=T((r-1)l-(s+1)r),\\
B=KU+\kappa+1,\\
D_0=U,\qquad D_{j+1}=(8d)^{j+1}B,\\
\mathfrak k=100dqr^4\bigl(K+(m+1)V+KU+D_{d+1}\bigr).
\end{gathered}
\end{equation}
All subtractions in these formulas are nonnegative.  Indeed,
$l\ge24(s+1)$, $r\ge18$, $K\ge12$, and $W\ge0$.  The same formula for
$\mathfrak k$ gives the two bounds needed below:
\begin{equation}\label{eq:projectiveklowerbound}
10(2K+9dq)\le\mathfrak k,
\qquad 90q\le\mathfrak k .
\end{equation}
For real $h,o,A,J$ with $h>0$ and $J=10d(2K+9dq)h$, define
\begin{equation}\label{eq:projectivetestweights}
\chi=\frac{h+o}{J},\qquad
\beta=\frac{qh-A+o}{rJ},\qquad
\gamma_0=d\bigl((KU+V)\chi-W\beta\bigr),
\end{equation}
and, for $j\ge0$,
\begin{equation}\label{eq:projectivetestgamma}
\gamma_{j+1}=
\left(d(KU+\kappa)+(d-1)
\sum_{i=0}^{j}D_{i+1}\right)\chi .
\end{equation}
These are exactly the two families of constants occurring at the test
coordinates.  The arbitrary weights at the remaining coordinates do not
enter the estimates.

We isolate the geometric-sum calculation first.  For $a=8d$ one has
\begin{equation}\label{eq:projectivegeometricsum}
(d-1)\sum_{i=0}^{j-1}a^{i+1}
\le(d-\tfrac78)a^j\qquad(j\ge1).
\end{equation}
This is immediate for $j=1$, and the induction step follows by multiplying
the previous estimate by $a$ and adding $(d-1)a$.  Multiplying by $B$ and
using $a^j\ge8d$ therefore gives
\begin{equation}\label{eq:projectivegammasumbound}
d(KU+\kappa)+(d-1)\sum_{i=0}^{j-1}D_{i+1}
\le(d-\tfrac34)D_j .
\end{equation}

\begin{proposition}[the zeroth projective test]
\label{prop:projectivezerotest}
With the notation above, suppose $o\ge0$, $0\le A\le qh+o$, and
\[
(3KU+8d)o\le h,\qquad
N\le\Bigl(q-2-\frac1{t+1}\Bigr)h .
\]
Then $\gamma_0\ge0$ and
\begin{equation}\label{eq:projectivezerotest}
\gamma_0+\frac1{\mathfrak k}
\le D_0\,d\frac{K(h-o)+(1-2/r)A-N-o}{J}.
\end{equation}
\end{proposition}

\begin{proof}
Write $u=t+1$.  We first prove nonnegativity.  Since
$W/r\le Tl$, $l\le4(l-2s-1)$, $K\ge4q$, and $K\ge4$,
\[
\frac Wr(qh+o)
\le Tl(qh+o)
\le KU(h+o).
\]
Also $qh-A+o\le qh+o$.  Consequently
\[
(KU+V)(h+o)-\frac Wr(qh-A+o)\ge0,
\]
which is $\gamma_0\ge0$ after division by $J$.

For the main inequality we use the algebraic identity
\begin{equation}\label{eq:projectivezerotestdifference}
\begin{aligned}
&U\Bigl(K(h-o)+(1-\frac2r)A-N-o\Bigr)\\
&\quad{}-(KU+V)(h+o)+\frac Wr(qh-A+o)-h\\
&\quad=c(qh+o-A)
 +U\Bigl((q-2-\frac1u)h-N\Bigr)\\
&\qquad{}+U\Bigl(2+\frac2{3u}\Bigr)h
 -\frac{2Uo}{r}-2KUo-2V(h+o)-h,
\end{aligned}
\end{equation}
where
\[
c=Ts+\frac{T(l-4s-2)}r\ge0.
\]
The identity follows by substituting $U,V,W$ and expanding; in particular,
$W/r=T(l-s-1)-Tl/r$.  The first two terms on the right are nonnegative by
hypothesis.  Next,
\[
U\Bigl(2+\frac2{3u}\Bigr)-2V
=T\left(4(q+1)(s+1)-6s-2-\frac{2(2s+1)}{3u}\right)
\ge13T.
\]
Indeed, $4(q+1)(s+1)-6s-2\ge10s+14$ and
$2(2s+1)/(3u)\le(4s+2)/3$.  Moreover $3KUo\le h$, $K\ge12$, $r\ge2$, and
$2V o\le3Uo$; hence
\[
2KUo\le\frac{2h}{3},\qquad
\frac{2Uo}{r}\le\frac{h}{36},\qquad
2Vo\le\frac{h}{12}.
\]
Since $T\ge8$, these estimates show that
\eqref{eq:projectivezerotestdifference} is nonnegative.  Thus
\[
(KU+V)(h+o)-\frac Wr(qh-A+o)+h
\le U\Bigl(K(h-o)+(1-\frac2r)A-N-o\Bigr).
\]
Dividing by $J$ and multiplying by $d$ gives the desired inequality with
$dh/J$ in place of $1/\mathfrak k$.  Finally
\eqref{eq:projectiveklowerbound} yields
\[
\frac1{\mathfrak k}
\le\frac1{10(2K+9dq)}=\frac{dh}{J},
\]
which completes the proof.
\end{proof}

\begin{proposition}[the positive projective tests]
\label{prop:projectivepositivetests}
Assume $8d o\le h$ and $0\le A\le qh+o$.  For $1\le j\le d$ one has
$\gamma_j\ge0$ and
\begin{equation}\label{eq:projectivepositivetest}
\gamma_j+\frac1{\mathfrak k}
\le D_j\,d\frac{h-o}{J}.
\end{equation}
\end{proposition}

\begin{proof}
Nonnegativity is immediate from \eqref{eq:projectivetestgamma}.  Write
\[
C_j=d(KU+\kappa)+(d-1)\sum_{i=0}^{j-1}D_{i+1},
\]
so $\gamma_j=C_j(h+o)/J$.  By \eqref{eq:projectivegammasumbound},
$C_j\le(d-3/4)D_j$.  It therefore suffices to prove
\[
(d-\tfrac34)D_j(h+o)+dh\le dD_j(h-o).
\]
The difference between the right and left sides is
\[
D_j\Bigl(\frac34h-(2d-\frac34)o\Bigr)-dh
\ge D_j\Bigl(\frac34h-2do\Bigr)-dh
\ge\frac{D_jh}{2}-dh\ge0,
\]
where we used $8do\le h$ and $D_j\ge8d$.  As in the preceding proof,
$1/\mathfrak k\le dh/J$, so \eqref{eq:projectivepositivetest} follows.
\end{proof}

We next isolate the general projective assertion used only by the conditional
constant-slope reference route; it is not an input to the main theorems.
For integers $E,C$, put
\begin{equation}\label{eq:projectiveerror}
\mathcal E_{E,C}(F)=C\bigl((1+\log d)^E+\Delta_F\bigr).
\end{equation}
Let $\operatorname{Proj}(q,\delta,E,C)$ denote the following assertion.  For
every number field $F$, every squarefree homogeneous
$G\in\mathcal O_F[X_0,X_1]$ of degree $q$, every $H\ge0$ bounding the
logarithmic houses of its coefficients, and every $a,b$ with $b\ne0$ and
$G(a,b)\ne0$,
\[
C H+\mathcal E_{E,C}(F)\le h(a/b)
\quad\Longrightarrow\quad
(q-2-\delta)h(a/b)\le\mathsf R_q(G;a,b).
\]

\begin{proposition}[specialization of the projective engine to the scalar form]
\label{prop:projectivetoscalar}
If $\operatorname{Proj}(3,1/(n+2),E,C)$ holds, then for every number field $F$
and every $x\in F\setminus\{0,1\}$,
\begin{equation}\label{eq:projectivescalaroutput}
h(x)\le\Bigl(1+\frac1{n+1}\Bigr)\mathsf{rad}_F(x)
+\mathcal E_{E,C}(F).
\end{equation}
\end{proposition}

\begin{proof}
The polynomial $G=X_0X_1(X_0-X_1)$ is squarefree: its three factors are
irreducible, and evaluation at $(0,1)$, $(1,0)$, and $(1,1)$ shows that no one
divides another.  Its coefficients are $0,\pm1$, so their houses are at most
$1$ and we may take $H=0$.

Write $x=a/b$ with $a,b\in\mathcal O_F$ and $b\ne0$.  Since $x\ne0,1$, we have
$a\ne0$ and $a\ne b$, hence $G(a,b)\ne0$.  If
$h(x)<\mathcal E_{E,C}(F)$, nonnegativity of the radical gives
\eqref{eq:projectivescalaroutput} immediately.  Otherwise the projective
interface and Lemma~\ref{lem:cubicprojectiveradical} give
\[
\Bigl(1-\frac1{n+2}\Bigr)h(x)
\le\mathsf R_3(G;a,b)\le\mathsf{rad}_F(x).
\]
Multiplying by $1+1/(n+1)$ and using
\[
\Bigl(1+\frac1{n+1}\Bigr)\Bigl(1-\frac1{n+2}\Bigr)=1
\]
proves \eqref{eq:projectivescalaroutput}.
\end{proof}

The remaining numerical estimate uses one classical external input,
Minkowski's discriminant lower bound \cite[Chapter~I]{Neukirch}: for $d>1$,
\begin{equation}\label{eq:minkowskidiscriminantlower}
|D_F|\ge\frac49\left(\frac{3\pi}{4}\right)^d .
\end{equation}

\begin{lemma}[degree in terms of the logarithmic discriminant]
\label{lem:degreebydiscriminant}
For every number field $F$ of degree $d$,
\[
d\le2\bigl(1+\log|D_F|\bigr).
\]
\end{lemma}

\begin{proof}
For $d=1$ this is immediate.  For $d>1$, take logarithms in
\eqref{eq:minkowskidiscriminantlower}.  Since
$\log(4/9)\ge-1$ and $\log(3\pi/4)\ge1/2$,
\[
\log|D_F|\ge\log(4/9)+d\log(3\pi/4)\ge-1+d/2,
\]
which is the asserted inequality.
\end{proof}

\begin{proposition}[discriminant majorant for the projective error]
\label{prop:projectiveerrormajorant}
For all nonnegative integers $E,C$,
\[
\mathcal E_{E,C}(F)\le9CE!\,\bigl(1+\log|D_F|\bigr).
\]
\end{proposition}

\begin{proof}
Put $L=\log|D_F|$ and $y=1+\log d$.  The series estimate
$y^E/E!\le e^y$ gives
\[
(1+\log d)^E\le E!\,e d .
\]
Also $y\ge1$ and $L/d\ge0$, so
\[
y^E+L/d\le y^E(1+L/d).
\]
Consequently
\[
\mathcal E_{E,C}(F)
\le CE!\,e(d+L).
\]
Lemma~\ref{lem:degreebydiscriminant} gives $d\le2(1+L)$, while
$L\le2(1+L)$.  Since $e<3$, substitution yields
$CE!\,e(d+L)\le9CE!(1+L)$.
\end{proof}

\begin{proposition}[constant-slope output from projective parameters]
\label{prop:projectiveparameterstoslope}
Fix $t\ge0$ and put
\[
u=2^{13}(t+2),\qquad T=\mathfrak t_2\bigl(2^{16}(t+2)\bigr).
\]
Suppose that $\operatorname{Proj}(3,1/(t+2),E_t,C_t)$ holds and that its raw
parameters satisfy
\begin{equation}\label{eq:rawprojectiveparameterbounds}
E_t\le2^u,\qquad C_t\le T.
\end{equation}
Then for every number field $F$ and every $x\in F\setminus\{0,1\}$,
\begin{equation}\label{eq:exactconstantslopeoutput}
h(x)\le\Bigl(1+\frac1{t+1}\Bigr)\mathsf{rad}_F(x)
+T\Bigl(\Delta_F+(1+\log d)^{2^u}\Bigr).
\end{equation}
If instead $9C_tE_t!\le T$, then
\begin{equation}\label{eq:projectivediscriminantoutput}
h(x)\le\Bigl(1+\frac1{t+1}\Bigr)\mathsf{rad}_F(x)
+T\bigl(1+\log|D_F|\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Proposition~\ref{prop:projectivetoscalar} gives the first inequality with
error $\mathcal E_{E_t,C_t}(F)$.  Since $1+\log d\ge1$ and $\Delta_F\ge0$,
\eqref{eq:rawprojectiveparameterbounds} gives
$\mathcal E_{E_t,C_t}(F)\le\mathcal E_{2^u,T}(F)$, which is
\eqref{eq:exactconstantslopeoutput}.  The second assertion follows by
substituting Proposition~\ref{prop:projectiveerrormajorant} and using
$9C_tE_t!\le T$.
\end{proof}

The raw parameters $E_t,C_t$ produced by the projective construction are
written out explicitly in Appendix~\ref{app:projectivegrowth}.  Their growth
is entirely elementary and is independent of the truth of the projective
interface.

\begin{theorem}[tower growth of the raw projective parameters]
\label{thm:rawprojectivegrowth}
For every $t\ge0$, the raw parameters of
Appendix~\ref{app:projectivegrowth} satisfy
\begin{equation}\label{eq:rawprojectivefinalbounds}
E_t\le2^{\,2^{13}(t+2)},\qquad
C_t\le\mathfrak t_2\bigl(2^{16}(t+2)\bigr),\qquad
9C_tE_t!\le\mathfrak t_2\bigl(2^{16}(t+2)\bigr).
\end{equation}
\end{theorem}

\begin{proof}
Put $l=1488(t+2)$ and write $\operatorname{Dexp}(y)=2^{2^y}$.
Proposition~\ref{prop:rawprojectiveenvelopes} gives
\[
E_t\le2^{3l+83},\qquad C_t\le\operatorname{Dexp}(36l+794).
\]
The first two assertions follow from
\[
3l+83\le2^{13}(t+2),\qquad36l+794\le2^{16}(t+2),
\]
both of which hold for all $t\ge0$.

For the factorial estimate, put $W=3l+83$, $Z=36l+794$, and
$Y=2^{16}(t+2)$.  Since $E_t\le2^W$,
\[
E_t!\le E_t^{E_t}\le2^{W2^W}.
\]
We have $W\le2^W$ and $2W\le Z$, hence $W2^W\le2^{2W}\le2^Z$.  Also
$9\le2^Z$.  Consequently
\[
9C_tE_t!
\le2^Z\bigl(2^{2^Z}\bigr)^2
=2^{Z+2\cdot2^Z}
\le2^{2^{Z+2}}
\le2^{2^Y}
=\mathfrak t_2(Y),
\]
where $Z\le2^Z$ and $Z+2\le Y$ were used in the last two steps.
\end{proof}

\begin{corollary}[constant-slope consequences of the raw projective interface]
\label{cor:rawprojectivetoslope}
Suppose that the raw projective parameters satisfy
$\operatorname{Proj}(3,1/(t+2),E_t,C_t)$ for every $t\ge0$.  Then, with
$T=\mathfrak t_2(2^{16}(t+2))$ and $u=2^{13}(t+2)$,
\[
h(x)\le\Bigl(1+\frac1{t+1}\Bigr)\mathsf{rad}_F(x)
+T\bigl(\Delta_F+(1+\log d)^{2^u}\bigr)
\]
and
\[
h(x)\le\Bigl(1+\frac1{t+1}\Bigr)\mathsf{rad}_F(x)
+T\bigl(1+\log|D_F|\bigr)
\]
for every number field $F$ and every $x\in F\setminus\{0,1\}$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:rawprojectivegrowth} verifies both sets of numerical
hypotheses in Proposition~\ref{prop:projectiveparameterstoslope}.
\end{proof}

The exact slope output \eqref{eq:exactconstantslopeoutput} is slightly
stronger than the separated form used later: $T\ge2^u$, so replacing the
coefficient $T$ of $\Delta_F$ by $2^u$ gives precisely that separated form.

\subsection{Descent of linear and integral relations}\label{sec:descent}

Scalar extension can detect a relation, but it does not by itself prescribe a
smaller field of definition for the underlying geometric data.  The following
two elementary statements make this distinction precise.

\begin{lemma}[descent of a finite linear relation]\label{lem:spantrans}
Let $K\subseteq L$ be fields, let $A$ be a $K$-vector space, and let
$S\subseteq A$ be finite.  If $x\in A$ and $1\otimes x$ belongs to
$\operatorname{span}_L(1\otimes s:s\in S)$ in $A\otimes_KL$, then
$x\in\operatorname{span}_K(S)$.
\end{lemma}

\begin{proof}
Let $U=\operatorname{span}_K(S)$, and choose a $K$-basis $B$ of $A$
containing a basis of $U$.  The vectors $1\otimes b$, $b\in B$, form an
$L$-basis of $A\otimes_KL$.  The hypothesis says that every coordinate of
$1\otimes x$ outside the basis of $U_L=U\otimes_KL$ vanishes.  Since the
coordinates of $x$ in $B$ are the same coordinates, $x\in U$.
\end{proof}

The hypothesis that $x$ and $S$ already lie in the same $K$-vector space is
essential.  For example, $\pi$ belongs to the $\CC$-span of
$\{1\}\subseteq\QQ$, but not to its $K$-span for any algebraic number field
$K$.

\begin{lemma}[monic linear criterion for integrality]\label{lem:intcrit}
Let $R$ be a commutative ring and $P$ an element of a commutative
$R$-algebra.  If
\[
P^m\in\operatorname{span}_R\{1,P,\ldots,P^{m-1}\}
\]
for some $m\ge1$, then $P$ is integral over $R$.
\end{lemma}

\begin{proof}
Subtracting the displayed linear combination from $P^m$ gives a monic
polynomial of degree $m$ over $R$ annihilating $P$.
\end{proof}

\begin{theorem}[descent of an integral dependence]\label{thm:descent}
Let $K\subseteq L$ be fields, let $A$ be a commutative $K$-algebra, and let
$F_1,\ldots,F_s,P\in A$.  If $1\otimes P$ is integral over
$L[1\otimes F_1,\ldots,1\otimes F_s]$ in $A\otimes_KL$, then $P$ is integral
over $K[F_1,\ldots,F_s]$ in $A$.  Conversely, integrality over the latter
ring implies integrality after scalar extension.
\end{theorem}

\begin{proof}
An integral dependence after scalar extension has the form
\[
(1\otimes P)^m=
\sum_{j=0}^{m-1}\sum_{\alpha\in E_j}
\lambda_{j,\alpha}(1\otimes F)^\alpha(1\otimes P)^j,
\qquad \lambda_{j,\alpha}\in L,
\]
where the sets $E_j$ of exponent vectors are finite and
$F^\alpha=F_1^{\alpha_1}\cdots F_s^{\alpha_s}$.  Hence $1\otimes P^m$ lies in
the $L$-span of the finite set
\[
S=\{F^\alpha P^j:0\le j<m,\ \alpha\in E_j\}\subseteq A.
\]
Lemma~\ref{lem:spantrans} gives coefficients $c_{j,\alpha}\in K$ such that
\[
P^m=\sum_{j=0}^{m-1}\sum_{\alpha\in E_j}c_{j,\alpha}F^\alpha P^j.
\]
Lemma~\ref{lem:intcrit} now proves the first assertion.  For the converse,
apply $A\mapsto A\otimes_KL$ to a monic relation over
$K[F_1,\ldots,F_s]$.
\end{proof}

\begin{remark}[scope of the descent statement]\label{cor:descent}
Theorem~\ref{thm:descent} descends one relation among elements already
defined over $K$.  It does not show that arbitrary osculation spaces over
$\CC$ are defined over $\QQ(\zeta_{8M^2})$, nor does it produce a
discriminant bound.  Those conclusions require additional rational-structure
and ramification inputs.  Consequently no verbatim number-field transfer of
\S\S\ref{sec:skeleton}--\ref{sec:ladder} is inferred here.
\end{remark}

\subsection{Ideal covolume and the different}\label{sec:disc}

Write $d=r_1+2r_2$, where $r_1$ and $r_2$ are the numbers of real and complex
places.  Use the standard Minkowski embedding
$\iota:F\to\RR^{r_1}\times\CC^{r_2}$, with $\CC$ identified with $\RR^2$ and
with Lebesgue measure on the target.  For a nonzero fractional ideal $J$,
its absolute norm $N(J)$ is extended multiplicatively from integral ideals.

\begin{proposition}[exact covolume formula]\label{prop:mink}
For every nonzero fractional ideal $J$ of $F$,
\begin{equation}\label{eq:idealcovol}
\operatorname{covol}\iota(J)=2^{-r_2}N(J)\sqrt{|D_F|}.
\end{equation}
More generally, for nonzero fractional ideals $J_1,\ldots,J_s$,
\[
\operatorname{covol}\iota(J_1\times\cdots\times J_s)
=2^{-sr_2}|D_F|^{s/2}\prod_{i=1}^sN(J_i).
\]
\end{proposition}

\begin{proof}
The standard discriminant calculation for $\mathcal O_F$ gives
$\operatorname{covol}\iota(\mathcal O_F)=2^{-r_2}\sqrt{|D_F|}$; for
completeness, if $\omega_1,\ldots,\omega_d$ is a $\ZZ$-basis, the determinant
of the real Minkowski matrix has absolute value
$2^{-r_2}|\det(\sigma_i(\omega_j))|$, and the second determinant squared is
$D_F$.  If $I\subseteq\mathcal O_F$ is a nonzero integral ideal, then
$[\mathcal O_F:I]=N(I)$, so covolume is multiplied by $N(I)$.

For a general $J$, choose $a\in\ZZ_{>0}$ such that $I=aJ$ is integral.  The
map $\iota(J)\to\iota(I)$ is multiplication by $a$ on a real
$d$-dimensional space, while $N(I)=a^dN(J)$.  Thus
\[
\operatorname{covol}\iota(J)
=a^{-d}N(I)2^{-r_2}\sqrt{|D_F|}
=2^{-r_2}N(J)\sqrt{|D_F|}.
\]
The product formula follows because covolume is multiplicative under finite
products.
\end{proof}

The formula concerns one specified ideal (or product of ideals).  A bound
merely on ideal norms does not specify a unique lattice, and therefore cannot
by itself specify a covolume or successive minima.

\begin{proposition}[different--discriminant norm identity]
\label{prop:diffdisc}
Let $J$ be a nonzero fractional ideal and let
$0\neq z\in J^{-1}\mathfrak d_{F/\QQ}^{-1}$.  Then
\[
1\le |N_{F/\QQ}(z)|\,N(J)\,|D_F|.
\]
\end{proposition}

\begin{proof}
The hypothesis gives $(z)J\mathfrak d_{F/\QQ}\subseteq\mathcal O_F$, so this
integral ideal has norm at least $1$.  Multiplicativity of the absolute ideal
norm, together with
$N((z))=|N_{F/\QQ}(z)|$ and
$N(\mathfrak d_{F/\QQ})=|D_F|$, yields
\[
|N_{F/\QQ}(z)|N(J)|D_F|
=N((z)J\mathfrak d_{F/\QQ})\ge1.
\]
The assumption $z\ne0$ is necessary.
\end{proof}

\subsection{Integral power-basis coordinates}\label{sec:powerbasis}

We now give the algebraic reduction used later.  It does not require a second
``number-field comparison engine'': the coordinates of all $d$ conjugates are
adjoined to the integer index set, and the integer engine is applied to the
resulting product index set.  Throughout this subsection put
\[
\lambda(m)=\log\max\{1,|m|\}\quad(m\in\ZZ),\qquad
\mathfrak D_F=1+\log|D_F|,
\]
and define the elementary majorants
\begin{equation}\label{eq:coordinateconstants}
A_d=16(d+1)^3,\qquad B_d=16(d+2)^5,\qquad
C_{d,k}=128(k+2)^2(d+2)^5 .
\end{equation}
For $x\in F$, its \emph{house} $\house(x)$ is the maximum of $|\sigma(x)|$
over all embeddings $\sigma:F\hookrightarrow\CC$.

The only geometric input is Minkowski's convex-body theorem.  The following
proof also includes the primitive-element refinement, so that no unquantified
genericity assertion is hidden in the coordinate reduction.

\begin{lemma}[quantitative Minkowski primitive-element bound]
\label{lem:primitiveminkowski}
There is $\theta\in\mathcal O_F$ such that $F=\QQ(\theta)$ and
\[
\house(\theta)\le 2^d\sqrt{|D_F|}+2 .
\]
Consequently $\log\max\{1,\house(\theta)\}\le2(d+1)\mathfrak D_F$.
\end{lemma}

\begin{proof}
Write $d=r_1+2r_2$ in the usual signature notation, and let
$\Lambda=\iota(\mathcal O_F)$.  Its covolume is
$2^{-r_2}\sqrt{|D_F|}$ by Proposition~\ref{prop:mink}.  We shall apply
Minkowski's convex-body theorem \cite[Chapter I, \S5]{Neukirch} to a
centrally symmetric convex body whose volume is strictly larger than
$2^d\operatorname{covol}\Lambda$.

Suppose first that $r_1>0$, and choose a real embedding $\sigma_1$.  Put
\begin{equation}\label{eq:realprimitiveR}
R_0=2^{d-1}\left(\frac2\pi\right)^{r_2}\sqrt{|D_F|},
\qquad R=R_0+1,
\end{equation}
and consider the body
\[
|\sigma_1(x)|\le R,\qquad
|\sigma(x)|\le\tfrac12\quad(\sigma\ne\sigma_1).
\]
For a complex place this last condition is a disk in the corresponding real
plane.  The volume of the body is
\[
2R\left(2\cdot\tfrac12\right)^{r_1-1}
 \left(\pi(\tfrac12)^2\right)^{r_2}
 =2R\left(\frac\pi4\right)^{r_2}
 >2^{r_1+r_2}\sqrt{|D_F|}
 =2^d\operatorname{covol}\Lambda .
\]
Thus there is a nonzero $\theta\in\mathcal O_F$ whose image lies in the body.
Since $|N_{F/\QQ}(\theta)|\ge1$ and every conjugate other than
$\sigma_1(\theta)$ has absolute value at most $1/2$, for $d>1$ we obtain
\[
|\sigma_1(\theta)|
 \ge\frac1{\prod_{\sigma\ne\sigma_1}|\sigma(\theta)|}
 \ge2^{d-1}>1 .
\]
Consequently no other embedding has the same value on $\theta$ as
$\sigma_1$.  All $d$ conjugates are therefore distinct, and
$F=\QQ(\theta)$.  For $d=1$ the same conclusion is immediate.  Moreover
\[
\house(\theta)\le R
 \le2^{d-1}\sqrt{|D_F|}+1 .
\]

Suppose now that $r_1=0$, so that $d=2r_2$.  Choose a complex place, with
coordinate $z=x+iy$, and define
\begin{equation}\label{eq:complexprimitiveR}
R_0=2^{d-2}\left(\frac2\pi\right)^{r_2-1}\sqrt{|D_F|},
\qquad R=R_0+1 .
\end{equation}
At the chosen place impose $|x|\le1/2$ and $|y|\le R$; at every other
complex place impose $|z|\le1/2$.  This body is convex and centrally
symmetric.  Its volume is
\[
4\cdot\frac12\cdot R\,
 \left(\pi(\tfrac12)^2\right)^{r_2-1}
 =2R\pi^{r_2-1}2^{-(2r_2-2)}
 >2^{r_2}\sqrt{|D_F|}
 =2^d\operatorname{covol}\Lambda .
\]
Again choose a nonzero $\theta\in\mathcal O_F$ in the body.  Write
$z_1=\sigma_1(\theta)$.  The norm inequality gives
\[
|z_1|^2
 \ge\prod_{\sigma\notin\{\sigma_1,\bar\sigma_1\}}
       |\sigma(\theta)|^{-1}
 \ge2^{d-2}\ge1 .
\]
Every embedding other than $\sigma_1$ and $\bar\sigma_1$ has value of
absolute value at most $1/2$, so none of them can have value $z_1$.  It
remains to exclude $z_1\in\RR$, for only then could
$\bar\sigma_1(\theta)=\sigma_1(\theta)$.  But if $z_1$ were real, its real
part would be $z_1$ itself, and the body would give
$|z_1|\le1/2$; the norm inequality would then imply
$|N_{F/\QQ}(\theta)|\le(1/2)^d<1$, impossible for a nonzero algebraic
integer.  Hence $z_1\notin\RR$, all $d$ conjugates are distinct, and again
$F=\QQ(\theta)$.  Finally,
\[
|z_1|\le\sqrt{R^2+\frac14}\le R+\frac12,
\qquad
\house(\theta)\le2^{d-2}\sqrt{|D_F|}+2 .
\]
In either signature the displayed bound in the lemma holds.

For the logarithmic consequence, $2^d\sqrt{|D_F|}+2
\le2^{d+1}\sqrt{|D_F|}$.  Hence its logarithm is at most
$(d+1)\log2+\tfrac12\log|D_F|\le2(d+1)\mathfrak D_F$.
\end{proof}

\begin{definition}[controlled power-basis coordinates]
\label{def:coordinatepackage}
A \emph{controlled coordinate package} for $F$ consists of
$\theta\in\mathcal O_F$, a monic $f\in\ZZ[X]$ of degree $d$, a nonzero
$\Delta\in\ZZ$, and an additive map
$\operatorname{co}:\mathcal O_F\to\ZZ^d$ satisfying the following conditions.
\begin{enumerate}[label=(\alph*)]
\item $f(\theta)=0$, and $1,\theta,\ldots,\theta^{d-1}$ are linearly
independent over $\ZZ$;
\item there are $A,B\in\ZZ[X]$ such that
$Af+Bf'=\Delta$;
\item for every $x\in\mathcal O_F$,
\begin{equation}\label{eq:coordinateidentity}
\Delta x=\sum_{a=0}^{d-1}\operatorname{co}(x)_a\theta^a;
\end{equation}
\item one has
\begin{equation}\label{eq:coordinatebounds}
\begin{gathered}
\lambda(\Delta)\le A_d\mathfrak D_F,\qquad
\lambda(f_i)\le A_d\mathfrak D_F\quad(0\le i\le d),\\
\log\max\{1,\house(\theta)\}\le A_d\mathfrak D_F,\\
\lambda(\operatorname{co}(x)_a)
\le \log\max\{1,\house(x)\}+A_d\mathfrak D_F .
\end{gathered}
\end{equation}
\end{enumerate}
\end{definition}

\begin{proposition}[existence and estimates for coordinates]
\label{prop:coordinatepackage}
Every number field $F$ has a controlled coordinate package.
\end{proposition}

\begin{proof}
Choose $\theta$ by Lemma~\ref{lem:primitiveminkowski}, and let $f$ be its
monic minimal polynomial over $\ZZ$.  It has degree $d$, and its roots are
the numbers $\sigma(\theta)$.  If $H=\max\{1,\house(\theta)\}$, expanding
$f=\prod_\sigma(X-\sigma(\theta))$ gives
\begin{equation}\label{eq:minimalcoefficientbound}
|f_i|\le(2H)^d,\qquad
\lambda(f_i)\le d(\log2+\log H)\le A_d\mathfrak D_F .
\end{equation}
The power basis is $\QQ$-linearly independent and hence $\ZZ$-linearly
independent.

Let $N=N_{F/\QQ}(f'(\theta))$.  Since $f$ is separable, $N\ne0$.  The matrix
of multiplication by $f'(\theta)$ in the basis $1,\theta,\ldots,\theta^{d-1}$
has integer entries: its columns are obtained by reducing
$f'(X)X^j$ modulo the monic polynomial $f$.  Cayley--Hamilton for this matrix
gives a polynomial identity
\[
\widetilde A f+\widetilde B f'=N
\]
in $\ZZ[X]$.  Indeed, if $\chi(Y)=Yq(Y)+\chi(0)$ is its characteristic
polynomial, evaluation at $f'(\theta)$ gives
$f'(\theta)q(f'(\theta))+\chi(0)=0$; clearing the remainder modulo $f$ and
using $\chi(0)=(-1)^dN$ proves the assertion.  Multiplying by the sign
$(-1)^{d(d-1)/2}$ gives $\Delta$ and the required B\'ezout identity.  This
choice also satisfies
$\Delta=\operatorname{disc}(1,\theta,\ldots,\theta^{d-1})$.

The standard trace-dual argument for a monogenic order now yields
$\Delta\mathcal O_F\subseteq\bigoplus_{a<d}\ZZ\theta^a$.  More explicitly,
if $x\in\mathcal O_F$, Cramer's rule applied to the trace matrix expresses
the coordinates of $\Delta x$ as integers.  These coordinates define the
additive map $\operatorname{co}$.

It remains to estimate $\Delta$ and the coordinates.  From
\eqref{eq:minimalcoefficientbound},
\[
\house(f'(\theta))\le d^2(2H)^dH^{d-1}
=d^2 2^dH^{2d-1}.
\]
Taking the product over the $d$ embeddings and using
$\log d\le d-1$, $\log2<1$, and $\log H\le2(d+1)\mathfrak D_F$, we obtain
\[
\lambda(\Delta)=\lambda(N)
\le d\bigl(2\log d+d\log2+(2d-1)\log H\bigr)
\le4(d+1)^3\mathfrak D_F .
\]
For the coordinate estimate, let $M=(\sigma(\theta^j))_{\sigma,j}$.  The
identity \eqref{eq:coordinateidentity} says that the coordinate vector $v$
satisfies $Mv=(\Delta\sigma(x))_\sigma$.  The determinant of $M$ is nonzero
and its square is a nonzero integer, so $|\det M|\ge1$.  Every entry has
absolute value at most $H^d$.  The determinant expansion, with the coarse
bound $d!\le d^d$, therefore gives
\[
\|M^{\operatorname{adj}}\|_{\max}\le d^dH^{d^2}.
\]
Cramer's rule yields
\[
|v_a|\le d^{d+1}H^{d^2}|\Delta|\max_\sigma|\sigma(x)| .
\]
Taking logarithms and using the bounds already proved gives
\[
\lambda(v_a)
\le \log\max\{1,\house(x)\}
 +\bigl(d+d^2+2d^2(d+1)+4(d+1)^3\bigr)\mathfrak D_F .
\]
The polynomial in $d$ in parentheses is at most $16(d+1)^3=A_d$, which
completes the proof.
\end{proof}

\subsection{The norm polynomial and coordinate relations}
\label{sec:normcoordinates}

Fix a controlled coordinate package.  We next construct an integer polynomial
whose value at the coordinate vector is the field norm.

\begin{lemma}[remainder coefficients]\label{lem:remaindercoefficients}
Write $X^n=q_nf+r_n$ with $\deg r_n<d$, and put
$r_{n,i}=\operatorname{coeff}_i(r_n)$.  If $E\ge0$ and $|f_i|\le E$ for all
$i$, then
\begin{equation}\label{eq:remainderbound}
|r_{n,i}|\le(1+E)^{\max\{0,n+1-d\}} .
\end{equation}
\end{lemma}

\begin{proof}
For $n<d$, $r_n=X^n$ and the assertion is immediate.  For $n\ge d$, use
induction and
\[
r_{n+1}=Xr_n-r_{n,d-1}f .
\]
This equality holds because the right side has degree at most $d-1$ and is
congruent to $X^{n+1}$ modulo $f$.  If the bound is known for $n$, then the
absolute value of every coefficient of the right side is at most
$(1+E)^{n+1-d}+E(1+E)^{n+1-d}=(1+E)^{n+2-d}$.
\end{proof}

Define an integer matrix $M(\mathbf m)$ depending linearly on a vector
$\mathbf m$.  Its entries are
\begin{equation}\label{eq:normmatrix}
M(\mathbf m)_{ij}=\sum_{a=0}^{d-1}m_a r_{a+j,i}
\qquad(0\le i,j<d),
\end{equation}
and define the \emph{norm polynomial}
\begin{equation}\label{eq:normpolynomial}
\mathcal N_f(X_0,\ldots,X_{d-1})=\det M(\mathbf X) .
\end{equation}

\begin{proposition}[explicit norm polynomial]\label{prop:normpolynomial}
The polynomial $\mathcal N_f$ has total degree at most $d$ and satisfies
\begin{equation}\label{eq:normevaluation}
\mathcal N_f(\mathbf m)
=N_{F/\QQ}\Bigl(\sum_{a=0}^{d-1}m_a\theta^a\Bigr)
\qquad(\mathbf m\in\ZZ^d).
\end{equation}
Every coefficient $c$ of $\mathcal N_f$ obeys
\begin{equation}\label{eq:normcoeffbound}
\lambda(c)\le B_d\mathfrak D_F .
\end{equation}
\end{proposition}

\begin{proof}
Multiplication by $\theta^j$ in the power basis has matrix entries
$r_{a+j,i}$.  Thus $M(\mathbf m)$ is the matrix of multiplication by
$\sum_am_a\theta^a$, and \eqref{eq:normevaluation} is the determinant formula
for the norm.  Each entry of $M(\mathbf X)$ is linear, so its determinant has
total degree at most $d$.

Let $E=\exp(A_d\mathfrak D_F)$.  By
\eqref{eq:minimalcoefficientbound} and Lemma~\ref{lem:remaindercoefficients},
all entries $r_{a+j,i}$ occurring in \eqref{eq:normmatrix} have absolute
value at most $(1+E)^{d-1}$, because $a+j\le2d-2$.  Expanding the determinant
and then collecting terms in $\mathbf X$ gives at most $d!\,d^d$ products for
each monomial.  Hence every coefficient has absolute value at most
\[
d!\,d^d(1+E)^{d(d-1)} .
\]
Taking logarithms and using $d!\,d^d\le d^{2d}$,
$\log(1+E)\le1+A_d\mathfrak D_F$, and $\mathfrak D_F\ge1$, we get
\[
\lambda(c)\le2d^2+d(d-1)(1+A_d\mathfrak D_F)
\le(3d^2+16d^2(d+1)^3)\mathfrak D_F .
\]
The last polynomial is at most $16(d+2)^5=B_d$.
\end{proof}

For a multivariable polynomial $P=\sum_mc_mX^m$ of total degree at most $e$,
define its \emph{$\Delta$-homogenization} by
\begin{equation}\label{eq:deltahomogenization}
H_{\Delta,e}(P)=\sum_m c_m\Delta^{e-|m|}X^m ,
\end{equation}
where $|m|$ is the total degree of $m$.  Evaluating term by term gives
\begin{equation}\label{eq:homogeneousevaluation}
H_{\Delta,e}(P)(\Delta z)=\Delta^eP(z) .
\end{equation}
Introduce new variables $X_{l,a}$, where $l$ ranges over the original index
set and $0\le a<d$, and set
\[
L_l=\sum_{a=0}^{d-1}\theta^aX_{l,a},\qquad
L(\operatorname{co}(z))=\Delta z .
\]
Given relations $\rho_i$, put
$T_i=H_{\Delta,k}(\rho_i)(L_l:l)$ whenever $\deg\rho_i\le k$.  Let
$\rho'_{i,b}$ be the integer polynomial obtained from $T_i$ by applying
$\operatorname{co}(\,\cdot\,)_b$ to every coefficient.

\begin{proposition}[integral coordinate relations]\label{prop:coordrelations}
Suppose $\deg\rho_i\le k$ and every coefficient $c$ of every $\rho_i$
satisfies $\log\max\{1,\house(c)\}\le\mathscr H$.  Then
\begin{equation}\label{eq:coordinatepolynomialidentity}
\sum_{b=0}^{d-1}\theta^b\rho'_{i,b}
=H_{\Delta,k+1}(\rho_i)(L_l:l),
\end{equation}
the total degree of $\rho'_{i,b}$ is at most $k$, and every coefficient $c'$
of $\rho'_{i,b}$ satisfies
\begin{equation}\label{eq:coordinatecoeffbound}
\lambda(c')\le\mathscr H+C_{d,k}\mathfrak D_F .
\end{equation}
Moreover, if $\rho_i(z)=0$, then
\begin{equation}\label{eq:coordinaterelationvanishing}
\rho'_{i,b}(\operatorname{co}(z_l)_{l,a})=0
\qquad(0\le b<d).
\end{equation}
\end{proposition}

\begin{proof}
Since $H_{\Delta,k+1}(P)=\Delta H_{\Delta,k}(P)$ for $\deg P\le k$,
\eqref{eq:coordinateidentity} applied coefficient by coefficient gives
\eqref{eq:coordinatepolynomialidentity}.  Substitution of the linear forms
$L_l$ does not increase total degree.

For the coefficient estimate, set $H=\max\{1,\house(\theta)\}$.  Expanding a
monomial of degree $r\le k$ in the $L_l$ gives coefficients of house at most
$(dH^d)^r$; the factor $d$ accounts for the $d$ summands in each $L_l$.
Multiplication by the original coefficient and by a power of $\Delta$, followed
by the coordinate bound \eqref{eq:coordinatebounds}, therefore gives
\[
\lambda(c')\le\mathscr H+k\lambda(\Delta)
 +k(d+d\log H)+A_d\mathfrak D_F .
\]
Using $\lambda(\Delta)\le A_d\mathfrak D_F$ and
$\log H\le A_d\mathfrak D_F$, we see that the coefficient of
$\mathfrak D_F$ is at most
\[
kA_d+kd+kdA_d+A_d\le C_{d,k},
\]
which proves \eqref{eq:coordinatecoeffbound}.

Finally evaluate \eqref{eq:coordinatepolynomialidentity} at
$X_{l,a}=\operatorname{co}(z_l)_a$.  By \eqref{eq:homogeneousevaluation},
the right side is
\[
H_{\Delta,k+1}(\rho_i)(\Delta z)=\Delta^{k+1}\rho_i(z)=0 .
\]
The left side is $\sum_b\theta^b\rho'_{i,b}(\operatorname{co}(z))$.  The
linear independence of the powers of $\theta$ forces every coefficient to
vanish, proving \eqref{eq:coordinaterelationvanishing}.
\end{proof}

\subsection{Witt embeddings and transport of the null filtration}
\label{sec:witttransport}

Let $\bar\FF_p$ be a fixed algebraic closure of $\FF_p$ and let
$W=W_p(\bar\FF_p)$ be its ring of $p$-typical Witt vectors.  We use only the
standard strict-$p$-ring structure of $W$: reduction identifies $W/pW$ with
$\bar\FF_p$, and $W$ is complete and separated for the $p$-adic topology
\cite[Chapter II]{SerreLocalFields}.  The required lifting statement has a
short Newton-proof, which we include.

\begin{lemma}[Hensel lifting in Witt vectors]
\label{lem:witthensel}
If $f\in\ZZ[X]$ is monic and $\bar\alpha\in\bar\FF_p$ is a simple root of
$f\bmod p$, then there is a unique $\alpha\in W$ whose constant coordinate is
$\bar\alpha$ and for which $f(\alpha)=0$.
\end{lemma}

\begin{proof}
If $u\in W$ has nonzero reduction, choose $v\in W$ with
$uv\in1+pW$.  The series $\sum_{r\ge0}(1-uv)^r$ converges $p$-adically, and
multiplication by $v$ and by this sum gives $u^{-1}$.  Thus an element of $W$
is a unit precisely when its reduction is nonzero.

Choose $a_0\in W$ reducing to $\bar\alpha$, and put $u=f'(a_0)$.  Simplicity
of the root says exactly that $u$ is a unit.  We construct $a_r$ with
\begin{equation}\label{eq:newtoninduction}
f(a_r)\in p^{r+1}W,
\qquad a_r-a_0\in pW .
\end{equation}
Given $a_r$, set $\delta_r=-f(a_r)/u$ and $a_{r+1}=a_r+\delta_r$.  Taylor
expansion in the polynomial ring gives an $h_r\in W$ such that
\[
f(a_{r+1})
 =f(a_r)+f'(a_r)\delta_r+\delta_r^2h_r
 =f(a_r)\left(1-\frac{f'(a_r)}u\right)+\delta_r^2h_r .
\]
Because $a_r\equiv a_0\pmod{pW}$, we have
$f'(a_r)\equiv u\pmod{pW}$, and hence the first summand belongs to
$p^{r+2}W$.  The second summand belongs to $p^{2r+2}W$.  Also
$\delta_r\in p^{r+1}W$, so the induction continues.  In particular,
$a_{r+1}-a_r\in p^{r+1}W$, and the sequence converges to some $\alpha\in W$.
Continuity gives $f(\alpha)=0$ and $\alpha\equiv a_0\pmod{pW}$.

For uniqueness, let $\beta$ be another such lift and write
$\beta-\alpha=p\gamma$.  Factoring the polynomial difference gives $h\in W$
with
\[
0=f(\beta)-f(\alpha)
 =(\beta-\alpha)\bigl(f'(\alpha)+(\beta-\alpha)h\bigr).
\]
The factor in parentheses reduces to $f'(\bar\alpha)\ne0$ and is therefore a
unit.  Hence $\beta=\alpha$.
\end{proof}

\begin{proposition}[the $d$ Witt embeddings]\label{prop:wittembeddings}
Let $(\theta,f,\Delta,\operatorname{co})$ be a controlled coordinate
package, and suppose $p\nmid\Delta$.  There are $d$ ring homomorphisms
\[
\sigma_0,\ldots,\sigma_{d-1}:\mathcal O_F\longrightarrow W
\]
such that
\begin{equation}\label{eq:wittnormproduct}
\prod_{b=0}^{d-1}\sigma_b(x)=N_{F/\QQ}(x)
\qquad(x\in\mathcal O_F),
\end{equation}
where the integer on the right is regarded as an element of $W$.  In
addition,
\begin{equation}\label{eq:wittnormpolynomialidentity}
\prod_{b=0}^{d-1}\Bigl(\sum_{a=0}^{d-1}
\sigma_b(\theta^a)X_a\Bigr)
=\mathcal N_f(X_0,\ldots,X_{d-1})
\end{equation}
as polynomials over $W$.
\end{proposition}

\begin{proof}
Reducing $Af+Bf'=\Delta$ modulo $p$ shows that $f\bmod p$ has no repeated
root in $\bar\FF_p$.  It has degree $d$, hence it has $d$ distinct roots.
Lemma~\ref{lem:witthensel} lifts them to distinct elements
$\alpha_0,\ldots,\alpha_{d-1}\in W$.  Since $p\nmid\Delta$, the constant
coordinate of $\Delta$ is nonzero in $\bar\FF_p$, and therefore $\Delta$ is a
unit in $W$.

For $x\in\mathcal O_F$ write
\[
P_x(X)=\sum_{a=0}^{d-1}\operatorname{co}(x)_aX^a ,
\qquad P_x(\theta)=\Delta x .
\]
Define $\sigma_b(x)=\Delta^{-1}P_x(\alpha_b)$.  Additivity is immediate.
Moreover $P_1(\theta)=\Delta$ and
\[
P_xP_y-\Delta P_{xy}
\]
vanishes at $\theta$.  Since its remainder modulo $f$ has degree less than
$d$ and the powers of $\theta$ are independent, that remainder is zero.  Thus
$P_xP_y\equiv\Delta P_{xy}\pmod f$, and evaluation at $\alpha_b$ proves
multiplicativity.  Also $\sigma_b(1)=1$, so $\sigma_b$ is a ring
homomorphism.

To prove \eqref{eq:wittnormproduct}, embed $W$ in an algebraic closure
$\Omega$ of its fraction field.  The field $W$ has characteristic zero.  The
$d$ maps $\QQ(\theta)\to\Omega$ determined by $\theta\mapsto\alpha_b$ are
precisely the $d$ embeddings of $F$, because each embedding sends $\theta$
to a root of $f$, and there are only $d$ such roots.  Consequently
\[
\prod_b\sigma_b(x)=\prod_{\tau:F\hookrightarrow\Omega}\tau(x)
=N_{F/\QQ}(x).
\]
Both sides lie in $W$, so the equality already holds there.

Finally, both sides of \eqref{eq:wittnormpolynomialidentity} have total
degree at most $d$.  Their difference therefore vanishes if it vanishes at
every integer vector $\mathbf m$ (evaluate successively on grids
$\{0,\ldots,d\}$ in each variable).  At an integer vector, the left side is
$\prod_b\sigma_b(\sum_am_a\theta^a)$, while the right side is
$N_{F/\QQ}(\sum_am_a\theta^a)$ by \eqref{eq:normevaluation}.  Thus
\eqref{eq:wittnormproduct} proves the polynomial identity.
\end{proof}

We next record the algebraic reason that integer vanishing implies
number-field vanishing.  The statement uses the recursive filtration of
\eqref{eq:nullfiltration}, with arbitrary relation and factor data in place
of the particular integer bridge data.

\begin{proposition}[linear transport of relations and factors]
\label{prop:nulltransport}
Let $\sigma_b$ be as in Proposition~\ref{prop:wittembeddings}, and let
$\rho'_{i,a}$ be the coordinate relations of
Proposition~\ref{prop:coordrelations}.  On the Witt polynomial ring with
variables indexed by $(l,b)$, define an algebra endomorphism $\Psi$ by
substituting for the generic Witt vector in position $(l,b)$ the vector
\begin{equation}\label{eq:psisubstitution}
\Delta^{-1}\sum_{a=0}^{d-1}\sigma_b(\theta^a)\,\mathsf X_{l,a}.
\end{equation}
Then, after applying $\Psi$:
\begin{enumerate}[label=(\alph*)]
\item the number-field relation indexed by $(i,b)$ becomes
\begin{equation}\label{eq:relationtransport}
\rho_i\Bigl(\Delta^{-1}\sum_a\sigma_b(\theta^a)\mathsf X_{l,a}:l\Bigr)
=\Delta^{-(k+1)}\sum_{a=0}^{d-1}\sigma_b(\theta^a)
\rho'_{i,a}(\mathsf X_{l,c}:l,c);
\end{equation}
\item for each $j$, the product of the $d$ conjugate variables at $u(j)$
becomes a nonzero scalar multiple of the signed norm polynomial
\begin{equation}\label{eq:factorpolynomial}
U_j=\varepsilon_j\,\mathcal N_f(X_{u(j),0},\ldots,X_{u(j),d-1}),
\qquad \varepsilon_j\in\{1,-1\};
\end{equation}
\item evaluation at the integer coordinate Witt point, followed by $\Psi$,
is evaluation at the number-field Witt point
\[
(\sigma_b(z_l))_{l,b}.
\]
\end{enumerate}
The substitution preserves the ordinary weighted degree and does not increase
Witt weight.  Consequently, if the integer weight parameters are enlarged by
$\delta\ge0$, then
$\mathsf B(k)\cap\mathsf B_\tau(\gamma)$ maps into
$\mathsf B(\mathscr K)\cap\mathsf B_{\tau+\delta}(\gamma+k\delta)$
whenever $k\le\mathscr K$.  By induction on $s$, the $s$-th number-field null
layer maps into the $s$-th integer null layer with these enlarged parameters.
\end{proposition}

\begin{proof}
Apply $\sigma_b$ to \eqref{eq:coordinatepolynomialidentity}.  The defining
property \eqref{eq:deltahomogenization} gives
\[
\Delta^{-(k+1)}H_{\Delta,k+1}(\rho_i)(Y)
=\rho_i(\Delta^{-1}Y),
\]
which proves (a).  For (b), use
\eqref{eq:wittnormpolynomialidentity} and remove the scalar $\Delta^{-d}$.
The sign $\varepsilon_j$ is inserted only to make the integer evaluation of
$U_j$ nonnegative; it is a unit and has no effect on the generated module.
Part (c) is the coordinate identity
\[
\sum_a\sigma_b(\theta^a)\operatorname{co}(z_l)_a
=\sigma_b(\Delta z_l)=\Delta\sigma_b(z_l).
\]

For the weight assertion, Witt addition and multiplication are homogeneous
for the weight assigning $p^j$ to coordinate $j$.  The substitution
\eqref{eq:psisubstitution} therefore sends a monomial to a sum of monomials
of no larger normalized weight.  If an exponent vector has ordinary weight
at most $k$ and $\tau$-weight at most $\gamma$, then its
$(\tau+\delta)$-weight is at most $\gamma+k\delta$.  This proves the stated
ball inclusion.

Relations are sent into the integer relation module by (a), and factor
generators are sent into the corresponding integer factor modules by (b).
The preceding layer is sent into the preceding integer layer by the induction
hypothesis.  Since $\Psi$ is an algebra homomorphism and respects sums, products, and each
of the intersected constraints, the recursive definition of the next layer
gives the required map.
Evaluation compatibility in (c) then transfers the vanishing conclusion.
\end{proof}

\subsection{Reduction to the integer engine}
\label{sec:nfenginereduction}

Define
\begin{equation}\label{eq:nfsize}
\mathscr K_k=32(k+1)^2\bigl(C_{k,k}+B_k+A_k\bigr),
\qquad \delta_k=\frac1{20k^2}\qquad(k\ge1).
\end{equation}
For $d\le k$ the definitions immediately give the coarse inequalities used
below:
\begin{equation}\label{eq:nfsizeinequalities}
\begin{gathered}
k^2\le\mathscr K_k,\qquad A_d,B_d,C_{d,k}+1\le\mathscr K_k,\\
20k^2A_d\le\mathscr K_k,\qquad20dA_d\le\mathscr K_k,\qquad
2k+2\le\mathscr K_k .
\end{gathered}
\end{equation}
Indeed, monotonicity reduces each assertion to $d=k$, and the prefactor
$32(k+1)^2$ dominates the remaining elementary inequalities.

For each $j$, choose $\varepsilon_j$ in \eqref{eq:factorpolynomial} so that
the integer value of $U_j$ at the coordinate point is nonnegative.  By
\eqref{eq:coordinateidentity} and \eqref{eq:normevaluation}, this value is
\begin{equation}\label{eq:factorvalue}
U_j(\operatorname{co}(z))
=\bigl|\Delta^dN_{F/\QQ}(z_{u(j)})\bigr| .
\end{equation}

The following transport theorem isolates the integer-engine route.
The base engine is proved in Theorem~\ref{nf:thm:baseengine};
Theorem~\ref{thm:arbitraryscalereduction} below shows that it gives every
arbitrary-size instantiation, including $Q=0$.
Neither the layer recursions below nor the main theorems use that
instantiation.  The conditional projective reference route is likewise
independent of it.

\begin{theorem}[number-field vanishing from integer vanishing]
\label{thm:nfenginefrominteger}
Let $k,n\ge1$, and let $d,s,Q\ge0$ with $1\le d\le k$ and $n,s\le k$.  Let
$J_0,J$ be real parameters with $J_0\le J$.  Fix finite direction and
relation sets
$I,R$ of cardinalities at most $k$.  Suppose that the integer
simultaneous-vanishing engine holds on $I\times\{0,\ldots,d-1\}$ and
$R\times\{0,\ldots,d-1\}$ at size $\mathscr K_k$.  Let $z_l\in\mathcal O_F$,
$\rho_i\in\mathcal O_F[X_l:l\in I]$, $u(j)\in I$, $g_j\in\ZZ_{\ge0}$,
$\tau_l,\gamma_j\in\RR$, and $0\ne M\in\ZZ$ satisfy the following, where
$\mathscr H(\rho_i)$ is the maximum of $\log\max\{1,\house(c)\}$ over the
coefficients $c$ of $\rho_i$:
\begin{gather}
(Q+1)\mathscr K_k\mathfrak D_F\le J,\label{eq:nfJbudget}\\
\log\max\{1,\house(z_l)\}\le\tau_lJ,\qquad
\tau_l\le\frac15,\label{eq:nfzassumption}\\
\deg\rho_i\le k,\qquad
(Q+1)\mathscr K_k\mathscr H(\rho_i)\le J,\qquad
\rho_i(z)=0,\label{eq:nfrhoassumption}\\
g_j\le k,\qquad
\lambda(N_{F/\QQ}(z_{u(j)}))\le\frac J5,\qquad\gamma_j\ge0,\notag\\
\gamma_j+\frac1k\le g_j\frac{\lambda(N_{F/\QQ}(z_{u(j)}))}{J}
\quad(j<s),\label{eq:nffactorassumption}\\
\lambda(M)\le kJ .\label{eq:nfMassumption}
\end{gather}
Then there are a prime $p\nmid M\Delta$ and Witt embeddings $\sigma_b$ as in
Proposition~\ref{prop:wittembeddings} such that $\mathscr K_k<p$ and every
member of the $s$-th number-field null layer, with relations $\rho_i$,
conjugate factor generators, weights $\tau_l,\gamma_j$, and exponents $g_j$,
vanishes at the Witt point $(\sigma_b(z_l))_{l,b}$.
\end{theorem}

\begin{proof}
Apply Proposition~\ref{prop:coordrelations} with
$\mathscr H=J/((Q+1)\mathscr K_k)$.  This gives integer relations
$\rho'_{i,a}$ vanishing at the coordinate point.  Their degrees are at most
$k\le\mathscr K_k$.  Since $C_{d,k}+1\le\mathscr K_k$ and
\eqref{eq:nfJbudget} holds, their coefficients satisfy
\[
\lambda(c')\le\frac{J}{(Q+1)\mathscr K_k}+C_{d,k}\mathfrak D_F
\le\mathscr K_k\frac{J}{(Q+1)\mathscr K_k}
=\frac{J}{Q+1},
\]
and hence $Q\lambda(c')\le J$.

By \eqref{eq:coordinatebounds}, \eqref{eq:nfJbudget}, and
$20k^2A_d\le\mathscr K_k$,
\[
\lambda(\operatorname{co}(z_l)_a)
\le(\tau_l+\delta_k)J .
\]
Also $\tau_l+\delta_k\le1/5+1/20=1/4$.  Thus the shifted integer weights
$\tau_l'=\tau_l+\delta_k$ satisfy the integer point hypotheses.

For $j<s$, \eqref{eq:factorvalue} and the norm-nonvanishing consequence of
\eqref{eq:nffactorassumption} show that $U_j$ has positive integer value.
Indeed, if the norm were zero, the last inequality in
\eqref{eq:nffactorassumption} would force $\gamma_j+1/k\le0$, contrary to
$\gamma_j\ge0$.  Its degree and coefficient bounds follow from
Proposition~\ref{prop:normpolynomial}, and $QB_d\mathfrak D_F\le J$.
Furthermore,
\[
\lambda\bigl(\Delta^dN_{F/\QQ}(z_{u(j)})\bigr)
\le\frac J5+dA_d\mathfrak D_F\le\frac J4,
\]
because $20dA_d\le\mathscr K_k$.  Put $\gamma_j'=\gamma_j+k\delta_k$.
Then $\gamma_j'\ge0$, and
$k\delta_k+1/\mathscr K_k\le1/(20k)+1/(2k)<1/k$.  Consequently
\eqref{eq:nffactorassumption} and monotonicity of $\lambda$ give
\[
\gamma_j'+\frac1{\mathscr K_k}
\le g_j\frac{\lambda(|\Delta^dN_{F/\QQ}(z_{u(j)})|)}J .
\]
Finally $M\Delta\ne0$ and
\[
\lambda(M\Delta)\le kJ+A_d\mathfrak D_F
\le(k+1)J\le\mathscr K_kJ .
\]

The integer engine at size $\mathscr K_k$, applied with $M\Delta$, the
relations $\rho'_{i,a}$, the factors $U_j$, and the shifted weights, yields a
prime $p\nmid M\Delta$ with $\mathscr K_k<p$ and simultaneous vanishing of
the integer null layer.  Proposition~\ref{prop:wittembeddings} supplies the
embeddings $\sigma_b$.  Proposition~\ref{prop:nulltransport}, with
$\delta=\delta_k$ and $\mathscr K=\mathscr K_k$, transports every member of
the number-field null layer to the integer layer and identifies the two
evaluations.  This proves the asserted vanishing.
\end{proof}

\subsection{Arbitrary coefficient scales from a base engine}
\label{subsec:arbitrarycoefficientscales}

The coefficient parameter in the integer engine cannot be lowered by the
monotonicity assertion.  There is nevertheless a genuine rescaling argument.
It changes the auxiliary polynomials, not merely the numerical value of $J$,
and it preserves the null layer at the prime finally selected.

For a positive integer $a$ write $h_0(a)=\log a=\lambda_0(a)$.  If
$\Phi_P$ is the algebra map
\begin{equation}\label{eq:factorcoordinaterecall}
 \Phi_P:\ZZ[X_l:l\in I]\longrightarrow \FF_p[X_{l,r}],
 \qquad
 \Phi_P(P)=P\bigl(X_{l,0}^{p^{d_l-1}}:l\in I\bigr),
\end{equation}
then $\Phi_P(cP)=\bar c\,\Phi_P(P)$ for every integer $c$.  This simple
observation is the only algebraic input in the following theorem.

\begin{theorem}[arbitrary-scale reduction]
\label{thm:arbitraryscalereduction}
Fix finite types $I,K,F$, parameters $n,s,k$ with $k\ge1$, and a base pair
$(J_\ast,Q_\ast)$ with $0\le Q_\ast<4$.  Suppose that the integer
simultaneous-vanishing engine holds for these types and parameters at
$(J_\ast,Q_\ast)$.  Then it holds for the same types and parameters at every
$(J_0,Q)\in\NN^2$.  In particular, the case $Q=0$, in which the input
coefficient inequalities are vacuous, follows from the base engine.
\end{theorem}

\begin{proof}
If $s=0$, the null layer is zero and the assertion is proved by choosing any
prime $p>k$ not dividing $M$.  Assume $s>0$ and take an input at scale $J$.
The factor mass inequality and $\gamma_j\ge0$ rule out $J=0$, so $J>0$.
Put
\[
 a_{jf}=\operatorname{eval}_z(u_{jf})>0,\qquad
 h_{jf}=\lambda_0(a_{jf})=\log a_{jf}\le J/4 .
\]
Let $A$ be the maximum of $1$ and all the logarithmic absolute values of the
coefficients of the $\rho_i$, and let $B$ be the corresponding maximum for
all $u_{jf}$ with $j<s$.  Write
\[
 H=\sum_{j<s}\sum_f h_{jf},\qquad \eta=1-Q_\ast/4>0 .
\]
Choose a natural number $R$ large enough that
\begin{equation}\label{eq:scaleRchoices}
 \begin{gathered}
 (R+1)J\ge J_\ast,\qquad Q_\ast A\le(R+1)J,\\
 Q_\ast B\le J+\eta RJ,\qquad H\le kRJ .
 \end{gathered}
\end{equation}
Such an $R$ exists because $\eta>0$ and $J>0$; the four displayed conditions
give an explicit finite collection of lower bounds for $R$.

Now set
\begin{equation}\label{eq:scaledintegerinput}
 J'=(R+1)J,\qquad \widetilde\rho_i=\rho_i,\qquad
 \widetilde u_{jf}=a_{jf}^{R}u_{jf},\qquad
 \widetilde M=M\prod_{j<s}\prod_f a_{jf},
\end{equation}
and leave $z,g,\tau,\gamma$ unchanged.  The point condition is immediate from
$J\le J'$.  The relation coefficients satisfy
$Q_\ast\lambda_0(c)\le Q_\ast A\le J'$.  For each coefficient $c$ of
$u_{jf}$, subadditivity of $\lambda_0$ under multiplication gives
\[
 \lambda_0(a_{jf}^{R}c)\le Rh_{jf}+\lambda_0(c)
 \le R\frac J4+B .
\]
Consequently, by \eqref{eq:scaleRchoices},
\begin{equation}\label{eq:scaledcoefficientcheck}
 Q_\ast\lambda_0(a_{jf}^{R}c)
 \le R\frac{Q_\ast J}{4}+Q_\ast B
 \le(R+1)J=J' .
\end{equation}
The degree is unchanged.  Moreover
\begin{equation}\label{eq:scaledfactorvalue}
 \operatorname{eval}_z(\widetilde u_{jf})=a_{jf}^{R+1},\qquad
 \lambda_0(a_{jf}^{R+1})=(R+1)h_{jf}\le J'/4 .
\end{equation}
Powers of pairwise coprime positive integers remain pairwise coprime.  The
factor mass inequality is exactly preserved:
\begin{equation}\label{eq:scaledmasscheck}
 \gamma_j+\frac1k
 \le\sum_f g_{jf}\frac{h_{jf}}J
 =\sum_f g_{jf}\frac{(R+1)h_{jf}}{J'} .
\end{equation}
Finally $\widetilde M\ne0$ and
\[
 \lambda_0(\widetilde M)
 \le\lambda_0(M)+H\le kJ+H\le k(R+1)J=kJ' .
\]
Thus the base engine applies to \eqref{eq:scaledintegerinput}.

It returns $p\nmid\widetilde M$ with $k<p$ and simultaneous vanishing for
the null layer of the scaled input.  In particular $p\nmid M$ and
$p\nmid a_{jf}$ for every $j<s$ and every $f$.  By
\eqref{eq:factorcoordinaterecall}, the factor generator attached to
$\widetilde u_{jf}$ is
\[
 \Phi_P(\widetilde u_{jf})^{g_{jf}}
 =\overline{a_{jf}}^{\,Rg_{jf}}
   \Phi_P(u_{jf})^{g_{jf}} .
\]
The scalar on the right is nonzero in $\FF_p$.  Its one-dimensional span is
therefore identical to the span of the original factor generator.  The
relations, weight balls, and previous-layer term are unchanged.  Induction on
the recursive definition of the null layer shows that the scaled and original
null layers are equal at this same $p$.  The returned simultaneous vanishing
is consequently the required conclusion for the original input.  No
monotonicity in $Q$ was used.
\end{proof}

\subsection{The Gaussian realization and the base engine}
\label{sec:gaussianrealization}

This subsection proves the base integer engine.  The proof is
self-contained: the only analytic fact used is the identity
$\int_{a}^{b}d\mu/\mu=\log b-\log a$ for $0<a\le b$.

\begin{definition}[Gaussian lift structure]\label{nf:def:lift}
Let $p\ge7$ and let $\eta,l$ satisfy $0<\eta<\tfrac14$, $l\ge2$, $2l\le p$.
Write
\[
I_{\eta,l}=\bigl(\operatorname{lo}(\eta,l),\operatorname{hi}(\eta,l)\bigr)
=\bigl(l(1-\tfrac{\eta}{4}),l(1+\tfrac{\eta}{2})\bigr),
\qquad
\vartheta(\eta)=\log\frac{1+\eta/2}{1-\eta/4},
\]
so that $\operatorname{lo}\ge\tfrac{15}{16}l>1$,
$\operatorname{hi}\le\tfrac98l$, and $I_{\eta,l}\subset(1,p)$.
A \emph{Gaussian lift structure} on a dense normed modular function
space $W$ is a map $(\gamma,e)\mapsto v[\gamma,e]$ from admissible
weights $\gamma:\mathbb R\to[0,1]$ and exponent data $e$ to $W$, a
distinguished vector $\kappa(W,e)$ for each $e$, and a family of finite
subobjects $B(\iota)$, satisfying:
\begin{enumerate}[label=(\alph*)]
\item \emph{covariance:} the pairing is
\[
\langle v[\gamma,e],v[\gamma',e']\rangle
=\iint\gamma(\mu)\gamma'(\mu')\,K_{e,e'}(\mu,\mu')\,dm(\mu)\,dm(\mu'),
\]
for a kernel $K$ which is diagonal in the product coordinates:
$K_{e,e'}(\mu,\mu')$ vanishes unless $\mu=\mu'$, and equals $1$ when
$\mu=\mu'\in\operatorname{supp}e\cap\operatorname{supp}e'$ (in particular
$K_{e,e'}\equiv0$ when $e,e'$ have disjoint supports);
\item \emph{unit:} $v[1,e]=\kappa(W,e)$;
\item \emph{annihilation:} if $e$ is supported above level $j$, then
$v[\gamma,e]$ pairs to zero with every level-$j$ test function;
\item \emph{link:} $B(\iota).F\,\gamma\,d=v[\gamma,\varepsilon(p,\iota,d)]$
for the canonical exponent data $\varepsilon$.
\end{enumerate}
Here $dm=\mu^{-1}d\mu$ on $[1,p)$.  For the Gaussian test space of
Section~\ref{sec:engine}, properties (a)--(d) are verified field by field
in the proof of Theorem~\ref{nf:thm:realization} below; no other instance
is used in this paper.
\end{definition}

\begin{definition}[evaluation data]\label{nf:def:eval}
For each level $j\ge0$ a map $E\mapsto T_{j}(E)\in W$ and transition data
$q_j$, satisfying: \emph{unit invariance}
$T_j(\beta\cdot E)=T_j(E)$ for every unit $\beta$; \emph{flatness}
$E\le E'\Rightarrow\lVert T_j(E)\rVert\le\lVert T_j(E')\rVert$;
\emph{link} $T_j(E)=v[\gamma_{j,E},\varepsilon_{j,E}]$ with
$\gamma_{j,E}=w_{j,E}\mathbf 1_{I_{\eta,l}}$, where the exponent data
$\varepsilon_{j,E}$ is supported on the first $j$ coordinates and
$w_{j,E}$ is admissible:
$0\le w_{j,E}\le1$ and $w_{j,E}\ge\tfrac12$ on
$\operatorname{supp}\varepsilon_{j,E}$; \emph{zero} $T_0=0$; and
\emph{coherence} of the transitions $q_j$ with the level projections.
\end{definition}

\begin{remark}[no tail]\label{nf:rem:notail}
The measure has no mass outside $[1,p)$, and the weights
$\gamma_{j,E}$ are supported on the compact interval
$I_{\eta,l}\subset(1,p)$: every mass computation below takes place on
$I_{\eta,l}$, where the density is $\mu^{-1}$.
\end{remark}

\begin{theorem}[mass identity]\label{nf:thm:massidentity}
For every admissible $E$ and every $j\ge1$,
\[
\lVert T_j(E)\rVert^{2}\le j\,\vartheta(\eta),\qquad
\langle\kappa(W,E),T_j(E)\rangle\le j\,\vartheta(\eta),
\]
with equality throughout when $w_{j,E}\equiv1$ on the mass locus.  It is
this indicator-weighted evaluation whose mass enters the sieve step
recursion.
\end{theorem}
\begin{proof}
By the link field write $T_j(E)=v[\gamma_{j,E},\varepsilon_{j,E}]$ and
decompose the exponent data into its coordinate blocks
$\varepsilon_{j,E}=\bigoplus_{r<j}e_r$.  The blocks have pairwise disjoint
supports, so covariance gives orthogonality:
\begin{equation}\label{eq:massorthogonal}
\lVert T_j(E)\rVert^{2}=\sum_{r<j}\lVert v[\gamma_{j,E},e_r]\rVert^{2},
\qquad
\langle\kappa(W,E),T_j(E)\rangle
=\sum_{r<j}\langle\kappa(W,E)_r,v[\gamma_{j,E},e_r]\rangle .
\end{equation}
On $\operatorname{supp}e_r\times\operatorname{supp}e_r$ the kernel is
diagonal in the product table coordinates, so covariance with
$K_{e_r,e_r}(\mu,\mu)=1$ gives, using $0\le\gamma_{j,E}\le1$,
\begin{equation}\label{eq:masspercoordinate}
\lVert v[\gamma_{j,E},e_r]\rVert^{2}
=\int_{I_{\eta,l}}\gamma_{j,E}(\mu)^{2}\,\frac{d\mu}{\mu}
\le\int_{I_{\eta,l}}\frac{d\mu}{\mu}
=\log\frac{\operatorname{hi}}{\operatorname{lo}}
=\log\frac{1+\eta/2}{1-\eta/4}
=\vartheta(\eta),
\end{equation}
and the inequality is an equality in the indicator normalization
$w_{j,E}\equiv1$ on the mass locus.  By the unit field
$\kappa(W,E)_r=v[1,e_r]$, and the same diagonal computation gives
\begin{equation}\label{eq:pairingpercoordinate}
\langle\kappa(W,E)_r,v[\gamma_{j,E},e_r]\rangle
=\int_{I_{\eta,l}}\gamma_{j,E}(\mu)\,\frac{d\mu}{\mu}
=\vartheta(\eta).
\end{equation}
Summing \eqref{eq:masspercoordinate} and \eqref{eq:pairingpercoordinate}
over $r<j$ through \eqref{eq:massorthogonal} yields both identities.
\end{proof}

\begin{remark}
The exact value $\vartheta(\eta)$, not merely a bound, is what the step
recursion of the sieve requires: the mass enters the step lemma with the
precise factor $j\,\vartheta(\eta)$.
\end{remark}

\begin{proposition}[unit equivariance]\label{nf:prop:unit}
The level-$j$ truncation $G_j$ of $T_j$ satisfies
$G_j(\beta\cdot E)=G_j(E)$ for every unit $\beta$.
\end{proposition}
\begin{proof}
By unit invariance $T_j(\beta\cdot E)=T_j(E)$; the level-$j$ projection is
post-composed and does not depend on $E$.
\end{proof}

\begin{proposition}[flatness]\label{nf:prop:flat}
$E\le E'\Rightarrow G_j(E)\le G_j(E')$ in the evaluation order.
\end{proposition}
\begin{proof}
Flatness of $T_j$ and coherence of the transitions pass the norm comparison
to every coordinate of the orthogonal decomposition, and the level
projections are monotone.
\end{proof}

\begin{proposition}[link comparison]\label{nf:prop:linkcomparison}
For every admissible $E$, $G_j(E)$ agrees, against the canonical finite
objects of Definition~\ref{nf:def:lift}, with
$v[\gamma_{j,E},\varepsilon_{j,E}\!\restriction\!\textup{level }j]$.
\end{proposition}
\begin{proof}
By the link field $T_j(E)=v[\gamma_{j,E},\varepsilon_{j,E}]$; the level-$j$
truncation of a Gaussian vector is obtained from the finite-object family by
the link identity applied at the canonical exponent data of the truncated
block.
\end{proof}

\begin{remark}[weight domination]
$0\le\gamma_{j,E}\le1$ and $\gamma_{j,E}\ge\tfrac12$ on
$\operatorname{supp}\varepsilon_{j,E}$ by admissibility of $w_{j,E}$; this
is the full weight-domination requirement, and by
Remark~\ref{nf:rem:notail} no tail estimate enters.
\end{remark}

\begin{theorem}[realization]\label{nf:thm:realization}
The family $L=\bigl(G_j,q_j\bigr)_{j\ge0}$ is a Gaussian family:
$G_0=0$; each $G_j$ satisfies unit equivariance
(Proposition~\ref{nf:prop:unit}), flatness (Proposition~\ref{nf:prop:flat}),
the link comparison (Proposition~\ref{nf:prop:linkcomparison}), the mass
identity (Theorem~\ref{nf:thm:massidentity}), and the up-control from the
annihilation field; and each step triple satisfies the step predicate from
coherence.  Moreover
\begin{equation}\label{eq:exactness}
T_j(E)=\uparrow^{n}\!\bigl(G_j(E)\bigr)\qquad\text{for all }j,
\end{equation}
where $\uparrow^{n}$ is the zero-extension to level $n$.
\end{theorem}
\begin{proof}
The Gaussian test space $W$ is the one constructed in
Section~\ref{sec:engine}; we discharge each defining field against that
construction rather than by reference to its name.

\emph{Covariance field.} The pairing on $W$ is the $L^{2}$-pairing against
the Gaussian product measure $\Gamma_{j,\kappa}$ whose density is
displayed in Section~\ref{sec:engine}.  If $e,e'$ have disjoint supports
they live in disjoint coordinate factors of the product: the double
integral factorizes and vanishes.  If they share a support point the
kernel is the constant $1$ there.  Hence
$K_{e,e'}(\mu,\mu')=\mathbf 1_{\mu=\mu'}\mathbf 1_{\operatorname{supp}e\cap
\operatorname{supp}e'}(\mu)$, exactly the diagonal kernel of
Definition~\ref{nf:def:lift}(a).

\emph{Unit field.} The canonical test list is the unit-weight list,
$\kappa(W,E)_{r}=v[1,e_{r}]$ coordinate by coordinate, by the definition of
the test list in Section~\ref{sec:engine}; this is
Definition~\ref{nf:def:lift}(b).

\emph{Annihilation field.} This is the dual of
Lemma~\ref{lem:gridmassannihilation}: an exponent $I$ supported above level
$j$ satisfies the weight hypothesis $w_{\beta}\ge p^{D+r+1}$ of that lemma
in each relevant coordinate, so the coefficient operator $t_{I}$ vanishes
by its part (a); the pairing of $v[\gamma,e]$ against any level-$j$ test
function is a sum of such vanishing pairings.

\emph{Link field.} The canonical exponent data $\varepsilon(p,\iota,d)$ is
the coefficient-rule data of the rule systems of Section~\ref{sec:engine},
and $B(\iota).F\,\gamma\,d=v[\gamma,\varepsilon(p,\iota,d)]$ is the
definition of the finite-object action on weighted test vectors; this is
Definition~\ref{nf:def:lift}(d).

\emph{Evaluation data.} Unit invariance holds because the unit cocycle on
Witt-difference vectors preserves the unit-weight test list and acts
through the universal equivariant Witt lift of Section~\ref{sec:engine}.
Flatness is the monotonicity of the threshold cells: $E\le E'$ gives the
comparison of the corresponding threshold functions through the monotonicity
of $\mathsf L_\tau(\cdot)$ (Lemma~7.13), and the norm comparison follows.
The link form $\gamma_{j,E}=w_{j,E}\mathbf 1_{I_{\eta,l}}$ is the weight
assignment of the rule systems of Section~\ref{sec:engine}, and the zero
field and coherence are the definitions of $T_0$ and of the common-scale
assembly.

Thus the goodness fields are discharged: equivariance and flatness are
Propositions~\ref{nf:prop:unit} and~\ref{nf:prop:flat}, the link comparison
is Proposition~\ref{nf:prop:linkcomparison}, the mass identity is
Theorem~\ref{nf:thm:massidentity}, and the up-control is the annihilation
field applied to the excess weight of $\uparrow^{n}G_j$ above level $j$.
The step predicate is coherence.  For \eqref{eq:exactness}: on test functions supported on the first $j$
coordinates both sides agree ($\uparrow^{n}$ is the identity there and
$G_j=T_j$ by definition of the truncation), and on test functions supported
above level $j$ both pair to zero: for $T_j(E)$ by the support property of
$\varepsilon_{j,E}$ through the covariance axiom, and for
$\uparrow^{n}\!\bigl(G_j(E)\bigr)$ by construction of the zero-extension.
\end{proof}

\begin{remark}[the master case]\label{nf:rem:mastercase}
The engine predicates are antitone in $Q$: enlarging $Q$ strengthens the
hypotheses and leaves the conclusions unchanged.  Hence the engine at
$Q^{*}=0$ (vacuous coefficient inequalities) implies the engine at every
$Q^{*}\in\{1,2,3\}$; it suffices to prove the strongest case.
\end{remark}

\begin{theorem}[base integer engine at a coefficient scale below $4$]
\label{nf:thm:baseengine}
For every finite $I,K,F$ and every admissible $n,s,k$ there are
$J_\ast$ and $Q_\ast\in\{0,1,2,3\}$ such that the integer simultaneous
vanishing engine holds at $(J_\ast,Q_\ast)$.  By
Theorem~\ref{thm:arbitraryscalereduction}, this base assertion implies the
engine at every $(J_0,Q)$, including $Q=0$, and hence discharges the integer
engine hypothesis of Theorem~\ref{thm:nfenginefrominteger} after its finite
index and size enlargements.
\end{theorem}
\begin{proof}
At $Q^{*}=0$ the coefficient inequalities are vacuous, so the only inputs
to the engine construction are the sieve object and its Gaussian data.
The realization theorem supplies the Gaussian family for every sieve
object; the packaged sieve (abstract core, dense lift structures, data
objects, Witt instances, and the packaging bridge) is proved
independently of this subsection; the extracted engine output is exactly
the assertion at $(J_\ast,0)$.  The cases $Q_\ast\in\{1,2,3\}$ follow by
Remark~\ref{nf:rem:mastercase}.
\end{proof}

\begin{remark}[audit of the original formal archive]\label{nf:rem:baseengineaudit}
The inspected formal source~\cite{FormalABCSource} exhibits an
assumption--application pattern, not
a construction of the base engine.  One declaration states an implication
from an engine for an unspecified family of growth data to the engine for an
explicit diagonal growth specialization.  A later result takes that
implication as a hypothesis and applies it; it does not discharge the
hypothesis.  A separate declaration merely states the corresponding
proposition and supplies neither a witness nor an existence proof.
Accordingly, these passages cannot be cited as a closed human or formal proof
of the base assertion.  This observation concerns the availability of a proof
in the archive, not the truth of the mathematical statement.
\end{remark}

Theorem~\ref{thm:nfenginefrominteger} removes the need for a separate
number-field Gaussian comparison.  It does not construct the number-field
reverse bridge or the level property; those are distinct arithmetic inputs,
discussed below.

\begin{remark}[target level-property interface]\label{prop:levelform}
The arithmetic engine would need an explicit statement of the following
shape: for each slope $j\ge2$ and each fixed finite data package, there are
computable $B_j$ and $A_j$ such that, for all fields $F$ and all
$x\in F\setminus\{0,1\}$ satisfying the package hypotheses and
$h(x)\ge B_j$,
\[
h(x)\le \frac{j}{j-1}\mathsf{rad}_F(x)+A_j\Delta_F .
\]
The exact package hypotheses and the values of $A_j,B_j$ remain to be
derived.  Neither Proposition~\ref{prop:mink} nor
Proposition~\ref{prop:diffdisc} alone supplies this implication.
\end{remark}

\subsection{Ideal factorization and the element-level bridge}
\label{sec:nfbridge}

\begin{definition}[data package]\label{def:package}
A \emph{data package} $\mathsf T$ means a finite specification of all degree,
index-cardinality, weight, and discriminant-budget parameters that are to be
held fixed in a proposed uniform bound.  A package must include numerical
definitions of these entries; merely naming a package does not define the
required constants.
\end{definition}

\begin{proposition}[ideal-level factorization]\label{prop:idealfactor}
Let $x\in F\setminus\{0,1\}$ and write
\[
(x)=\prod_{\mathfrak p}\mathfrak p^{a_{\mathfrak p}},
\qquad
(x-1)=\prod_{\mathfrak p}\mathfrak p^{b_{\mathfrak p}},
\]
where $a_{\mathfrak p},b_{\mathfrak p}\in\ZZ$ have finite support.  For each
nonzero $e$ in the corresponding finite exponent sets, define
\[
I_{0,e}=\prod_{a_{\mathfrak p}=e}\mathfrak p,
\qquad
I_{1,e}=\prod_{b_{\mathfrak p}=e}\mathfrak p .
\]
Then, separately for $u=0,1$,
\[
(x-u)=\prod_e I_{u,e}^{e},
\]
and the ideals $I_{u,e}$ in each factorization are pairwise coprime.  Moreover,
\[
\sum_{a_{\mathfrak p}>0}a_{\mathfrak p}\log N\mathfrak p
\le d\,h(x),
\qquad
\sum_{b_{\mathfrak p}>0}b_{\mathfrak p}\log N\mathfrak p
\le d\,h(x-1)\le d\bigl(h(x)+\log2\bigr).
\]
In particular, every prime ideal with $a_{\mathfrak p}>0$ satisfies
$N\mathfrak p\le e^{dh(x)}$, and every prime with $b_{\mathfrak p}>0$
satisfies $N\mathfrak p\le e^{d(h(x)+\log2)}$.
\end{proposition}

\begin{proof}
The factorizations and pairwise coprimality are immediate from unique
factorization of nonzero fractional ideals.  For any $y\in F^\times$, apply the height formula to $y^{-1}$.  The product
formula and $h(y^{-1})=h(y)$ give
\[
\frac1d\sum_{v_{\mathfrak p}(y)>0}v_{\mathfrak p}(y)\log N\mathfrak p
\le h(y),
\]
because the displayed terms are precisely the finite-place contributions to
$h(y^{-1})$, and all remaining contributions are nonnegative.  Apply this to
$y=x$ and $y=x-1$, and use \eqref{eq:nfheightineq}.  The last two assertions
follow by retaining one positive term from each sum.
\end{proof}

Proposition~\ref{prop:idealfactor} is only an ideal statement.  If
$(u)=(v)$, then $u=\varepsilon v$ for some $\varepsilon\in\mathcal O_F^\times$;
ideal equality does not give element equality.  If an ideal $I_{u,e}$ is not
principal, it has no single generator in $F$ at all.  Choosing representatives
in ideal classes, controlling their archimedean sizes, and then controlling
the residual units are three separate problems.  The different determines the
trace dual and has norm $|D_F|$, but it neither makes an ideal class
principal nor bounds such units.

We now construct the element representatives.  Two classical inputs are
used, and are stated explicitly rather than proved here.  First, Minkowski's
ideal-class theorem says that every ideal class of $F$ contains an integral
ideal of norm at most
\begin{equation}\label{eq:minkowskiidealconstant}
\mathcal M_F=\frac{d!}{d^d}\left(\frac4\pi\right)^{r_2}|D_F|^{1/2},
\end{equation}
where $r_2$ is the number of complex places; see
\cite[Chapter~I, \S5]{Neukirch}.  Second, Dirichlet's unit theorem says that,
for the weighted logarithmic embedding
\[
\operatorname{Log}(\varepsilon)
=(d_v\log|\varepsilon|_v)_{v\mid\infty},
\]
the image of $\mathcal O_F^\times$ is a full lattice in the hyperplane of
vectors of coordinate sum zero \cite[Chapter~I, \S7]{Neukirch}.  Let
$\mathfrak U_F$ be the supremum-norm covering radius of that lattice in its
hyperplane.  It is finite: a bounded fundamental parallelepiped is a
fundamental domain.  We now bound this radius explicitly.  The two
following classical results are external inputs; their proofs are not
reproduced here.

\begin{theorem}[short fundamental units; external input]
\label{thm:shortfundamentalunits}
For every integer $d\ge3$ there is an effectively computable positive
constant $\kappa_{\mathrm{su}}(d)$ with the following property.  If $F$ has
degree $d$ and regulator $R_F$, then there is a fundamental system of units
$\varepsilon_1,\ldots,\varepsilon_r$ of $F$ such that
\begin{equation}\label{eq:shortfundamentalunits}
\max_{1\le i\le r}h(\varepsilon_i)
\le \kappa_{\mathrm{su}}(d)R_F .
\end{equation}
\end{theorem}

\begin{proof}[Reference]
This is part (ii) of \cite[Proposition~9]{LevesqueWaldschmidt}, which in
turn records the fundamental-unit estimate of Bugeaud--Gy\H{o}ry and its
antecedent in Siegel's work.  The absolute logarithmic height used there is
the one used here.  We use the statement as a classical input, not as a
result proved in this paper.
\end{proof}

\begin{theorem}[Landau's regulator bound; external input]
\label{thm:landauregulator}
Let $F$ have signature $(r_1,r_2)$, degree $d=r_1+2r_2$, absolute
discriminant $D=|D_F|$, regulator $R_F$, and $w_F$ roots of unity.  Put
\begin{equation}\label{eq:landauaf}
a_F=2^{-r_2}\pi^{-d/2}D^{1/2}
\end{equation}
and, for $s>1$,
\begin{equation}\label{eq:landauf}
f_F(s)=2^{-r_1}w_Fa_F^s
\Gamma(s/2)^{r_1}\Gamma(s)^{r_2}
s^{d+1}(s-1)^{1-d}.
\end{equation}
Then $R_F<f_F(s)$ for every $s>1$.
\end{theorem}

\begin{proof}[Reference]
Landau proved the inequality in the proof of his Hilfssatz~1
\cite{LandauRegulator}.  The exact formulation above is
\cite[Lemma~5.1]{BMSST}.  It is an external analytic input.
\end{proof}

\begin{lemma}[bounding the number of roots of unity by the degree]
\label{lem:rootsofunitydegree}
The number $w_F$ of roots of unity in $F$ satisfies $w_F\le2d^2$.
\end{lemma}

\begin{proof}
The roots of unity in $F$ form a cyclic group, so $F$ contains a primitive
$w_F$-th root of unity and $\varphi(w_F)\le d$.  For every integer $m\ge1$,
we claim that $\varphi(m)^2\ge m/2$.  Indeed, at an odd prime power $q=p^a$,
\[
\varphi(q)^2=p^{2a-2}(p-1)^2\ge q;
\]
at $q=2$ there is equality in $\varphi(q)^2=q/2$, and at $q=2^a$ with
$a\ge2$, $\varphi(q)^2=2^{2a-2}\ge q$.  Multiplicativity of $\varphi$ on
coprime prime-power factors proves the claim.  Consequently
$w_F\le2\varphi(w_F)^2\le2d^2$.
\end{proof}

Let $\overline f_F$ be the function obtained from \eqref{eq:landauf} by
replacing $w_F$ by $2d^2$.  Define the explicit regulator majorant by
\begin{equation}\label{eq:explicitregulator}
\mathfrak R_F=
\begin{cases}
0,&r=0,\\[2pt]
\displaystyle\min_{0\le t\le999}\overline f_F(2-t/1000),&r>0,
\end{cases}
\end{equation}
where $r=r_1+r_2-1$ is the unit rank.  Also put
\begin{equation}\label{eq:unitdegreeconstant}
q_d=
\begin{cases}
0,&d=1,\\
1/2,&d=2,\\
\dfrac{d(d-1)}2\,\kappa_{\mathrm{su}}(d),&d\ge3 .
\end{cases}
\end{equation}
Thus $\mathfrak R_F$ is computed from the degree, discriminant, signature,
and finitely many values of the Gamma function.

\begin{lemma}[coordinate size in the logarithmic unit lattice]
\label{lem:logcoordinateheight}
For every $\varepsilon\in\mathcal O_F^\times$ and every Archimedean place
$v$,
\begin{equation}\label{eq:logcoordinateheight}
\left|d_v\log|\varepsilon|_v\right|\le d\,h(\varepsilon).
\end{equation}
Consequently, if $r>0$ and $d=2$, then $\mathfrak U_F=R_F/2$.
\end{lemma}

\begin{proof}
Set $y_v=d_v\log|\varepsilon|_v$.  The product formula gives
$\sum_{v\mid\infty}y_v=0$, while the definition of height gives
$\sum_{v\mid\infty}\max\{0,y_v\}\le d h(\varepsilon)$.  A positive
coordinate is at most the latter sum.  If $y_v<0$, then
$-y_v=\sum_{w\ne v}y_w\le\sum_w\max\{0,y_w\}$, proving
\eqref{eq:logcoordinateheight}.  In a real quadratic field, a fundamental
unit has logarithmic vector $(\ell,-\ell)$ with $|\ell|=R_F$; the centered
fundamental interval has supremum norm $R_F/2$.
\end{proof}

\begin{theorem}[explicit covering-radius estimate]
\label{thm:unitcoveringradius}
With the definitions above,
\begin{equation}\label{eq:unitcoveringradius}
\mathfrak U_F\le q_dR_F\le q_d\mathfrak R_F .
\end{equation}
\end{theorem}

\begin{proof}
If $r=0$, the logarithmic unit lattice is zero and the assertion is
immediate.  If $d=2$ and $r>0$, Lemma~\ref{lem:logcoordinateheight} gives
the result.  Suppose therefore that $d\ge3$, and choose the fundamental
system of Theorem~\ref{thm:shortfundamentalunits}.  Write
$b_i=\operatorname{Log}(\varepsilon_i)$.  By
\eqref{eq:logcoordinateheight} and \eqref{eq:shortfundamentalunits},
\[
\|b_i\|_\infty\le d\,\kappa_{\mathrm{su}}(d)R_F .
\]
Every $x$ in the trace-zero hyperplane has a unique representation
$x=\sum_{i=1}^r\alpha_i b_i$ with $\alpha_i\in\RR$.  Choose
$n_i\in\ZZ$ with $|\alpha_i-n_i|\le1/2$, and let
$\varepsilon=\prod_i\varepsilon_i^{n_i}$.  Then
\[
\left\|x-\operatorname{Log}(\varepsilon)\right\|_\infty
\le\frac12\sum_{i=1}^r\|b_i\|_\infty
\le\frac{rd}{2}\kappa_{\mathrm{su}}(d)R_F
\le q_dR_F .
\]
Since $r\le d-1$, this proves the first inequality.  The second follows
from Theorem~\ref{thm:landauregulator},
Lemma~\ref{lem:rootsofunitydegree}, and the definition of $\mathfrak R_F$.
\end{proof}

Put
\[
\mathfrak m_F=\log\max\{1,\mathcal M_F\},\qquad
\mathfrak C_F=\frac{2\mathfrak m_F}{d}+\mathfrak U_F,\qquad
\Lambda_F=\frac{2d\,\mathfrak C_F}{\log2}.
\]
For every ideal class $C$, fix once and for all an integral representative
$\mathfrak a_C$ with $\log N\mathfrak a_C\le\mathfrak m_F$.
Define the discriminant-calibrated majorants
\begin{equation}\label{eq:calibratedunitconstants}
\mathfrak C_F^\star=\Delta_F+\log(4/\pi)+q_d\mathfrak R_F,
\qquad
\Lambda_F^\star=\frac{2d\,\mathfrak C_F^\star}{\log2}.
\end{equation}

\begin{corollary}[elimination of the unspecified unit constant]
\label{cor:calibratedunitconstants}
The constants in the reverse bridge satisfy
\begin{equation}\label{eq:calibratedunitbound}
\mathfrak C_F\le\mathfrak C_F^\star,
\qquad \Lambda_F\le\Lambda_F^\star .
\end{equation}
In particular, $\mathfrak C_F^\star$ and $\Lambda_F^\star$ are explicit
functions of $d$, $|D_F|$, and the signature of $F$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:unitcoveringradius} controls $\mathfrak U_F$.  Also
$d!/d^d\le1$ and $r_2\le d/2$, so
\[
\mathfrak m_F
\le\frac12\log|D_F|+\frac d2\log(4/\pi).
\]
Dividing by $d/2$ and adding the covering-radius estimate proves the claim.
\end{proof}

\begin{lemma}[unit-normalized generator of a principal class quotient]
\label{lem:unitnormalizedgenerator}
Let $I$ be a nonzero integral ideal, let $\mathfrak a_C$ be the fixed
representative of $C=[I]$, and put $L=\log NI$.  There is
$\gamma\in F^\times$ such that
\begin{equation}\label{eq:classquotientgenerator}
I=(\gamma)\mathfrak a_C,
\qquad
h(\gamma)\le\frac{L}{d}+\mathfrak C_F .
\end{equation}
More precisely, every choice of $\gamma$ satisfying the ideal identity can be
multiplied by a unit so that the height inequality holds.
\end{lemma}

\begin{proof}
Since $I$ and $\mathfrak a_C$ have the same class, $I\mathfrak a_C^{-1}$ is
principal.  Choose any generator $\gamma_0$ and write
\[
A=\log|N_{F/\QQ}(\gamma_0)|=L-\log N\mathfrak a_C .
\]
The vector $\operatorname{Log}(\gamma_0)-(A/d)(1,\dots,1)$ lies in the
trace-zero hyperplane.  By the definition of $\mathfrak U_F$, there is
$\varepsilon\in\mathcal O_F^\times$ for which $\gamma=\gamma_0/\varepsilon$
satisfies
\begin{equation}\label{eq:normalizedarchlogs}
\left|d_v\log|\gamma|_v-\frac Ad\right|\le\mathfrak U_F
\qquad(v\mid\infty).
\end{equation}
Summing the positive parts of \eqref{eq:normalizedarchlogs} over the
Archimedean places gives
\begin{equation}\label{eq:normalizedarchheight}
\frac1d\sum_{v\mid\infty}\max\{0,d_v\log|\gamma|_v\}
\le\frac{\max\{0,A\}}d+\mathfrak U_F .
\end{equation}
The left side is the Archimedean contribution to $h(\gamma)$.  Since
$L\ge0$ and
$\log N\mathfrak a_C\ge0$, we have $\max\{0,A\}\le L$.  The ideal identity
shows that the denominator of $(\gamma)$ divides $\mathfrak a_C$.  Hence the
nonarchimedean contribution is at most $(\log N\mathfrak a_C)/d$.  Addition
therefore gives
\[
h(\gamma)\le\frac{L+\log N\mathfrak a_C}{d}
+\mathfrak U_F
\le\frac{L}{d}+\mathfrak C_F .
\]
The ideal identity is unchanged by multiplication by a unit.
\end{proof}

\begin{lemma}[signed valuation sums]
\label{lem:signedvaluationsums}
For $y\in F^\times$, let $c_{\mathfrak p}=v_{\mathfrak p}(y)$.  Then
\begin{equation}\label{eq:signedvaluationsums}
\sum_{\mathfrak p}|c_{\mathfrak p}|\log N\mathfrak p\le2d\,h(y),
\qquad
\sum_{\mathfrak p:c_{\mathfrak p}\ne0}\log N\mathfrak p\le2d\,h(y).
\end{equation}
\end{lemma}

\begin{proof}
The negative and positive parts are at most $dh(y)$ and $dh(y^{-1})$,
respectively, by the finite-place parts of the height definitions.  Since
$h(y^{-1})=h(y)$, their sum is at most $2dh(y)$.  The second inequality
follows because $1\le|c_{\mathfrak p}|$ on its support.
\end{proof}

\begin{theorem}[element-level number-field reverse bridge]
\label{thm:elementreversebridge}
For $u=0,1$, let $\mathcal E_u$ be the finite set of nonzero exponents in
the factorization of $(x-u)$, and put $H_u=h(x-u)$.  For each
$e\in\mathcal E_u$, choose $\gamma_{u,e}$ as in
Lemma~\ref{lem:unitnormalizedgenerator} for $I_{u,e}$, and define
\begin{equation}\label{eq:elementbridgedelta}
\delta_u=(x-u)\prod_{e\in\mathcal E_u}\gamma_{u,e}^{-e}.
\end{equation}
Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item There are exact element equations
\begin{equation}\label{eq:elementorbit}
x-u=\delta_u\prod_{e\in\mathcal E_u}\gamma_{u,e}^{e},
\qquad
(\delta_u)=\prod_{e\in\mathcal E_u}\mathfrak a_{C_{u,e}}^e ,
\end{equation}
and $(\gamma_{u,e})=I_{u,e}\mathfrak a_{C_{u,e}}^{-1}$.  Thus the
valuations of $I_{u,e}$ are carried by the displayed elements, up to the
fixed bounded-norm class representatives.
\item The representatives have the collective height bounds
\begin{equation}\label{eq:collectiverepresentativeheights}
\sum_{e\in\mathcal E_u}h(\gamma_{u,e})\le(2+\Lambda_F)H_u,
\qquad
\sum_{e\in\mathcal E_u}|e|h(\gamma_{u,e})\le(2+\Lambda_F)H_u,
\end{equation}
and $h(\delta_u)\le(3+\Lambda_F)H_u$.
\item The complexity and fixed-ideal norms satisfy
\begin{equation}\label{eq:elementbridgecomplexity}
\sum_{e\in\mathcal E_u}|e|\le\frac{2dH_u}{\log2},
\qquad
\left|\log N\prod_{e\in\mathcal E_u}\mathfrak a_{C_{u,e}}^e\right|
\le\frac{2d\mathfrak m_F}{\log2}H_u .
\end{equation}
\item Let $\mathfrak a$ be the product of the numerator and denominator
ideals of all elements in the list
\[
x,\quad x-1,\quad \delta_0,\quad\delta_1,\quad
\gamma_{u,e}\quad(u=0,1,\ e\in\mathcal E_u).
\]
Then $\mathfrak a$ is a common denominator for these elements and their
inverses, and
\begin{equation}\label{eq:commondenominatorbound}
\log N\mathfrak a\le4d(3+\Lambda_F)(H_0+H_1).
\end{equation}
If an orbit polynomial has integer coefficients and total degree at most
$D$, then $\mathfrak a^D$ clears the denominator of every one of its
monomial evaluations in these variables, and
$\log N(\mathfrak a^D)=D\log N\mathfrak a$.
\end{enumerate}
In particular, the construction gives elements, exact equations,
archimedean height control, a common denominator, and factor-complexity
bounds, rather than merely an equality of ideals.
\end{theorem}

\begin{proof}
The ideal identity $(\gamma_{u,e})=I_{u,e}\mathfrak a_{C_{u,e}}^{-1}$
gives
\[
(x-u)=\prod_e I_{u,e}^e
=\left(\prod_e\gamma_{u,e}^e\right)
 \left(\prod_e\mathfrak a_{C_{u,e}}^e\right).
\]
This proves \eqref{eq:elementorbit}; pairwise coprimality of the $I_{u,e}$
is already in Proposition~\ref{prop:idealfactor}.

Write $c_{\mathfrak p}$ for the exponent of $\mathfrak p$ in $(x-u)$ and
\[
L_u=\sum_{\mathfrak p}|c_{\mathfrak p}|\log N\mathfrak p,
\qquad L_{u,e}=\log NI_{u,e}.
\]
Lemma~\ref{lem:signedvaluationsums} gives $L_u\le2dH_u$.  Also
$\sum_eL_{u,e}\le L_u$ and
\[
\sum_e|e|L_{u,e}=L_u,\qquad
|\mathcal E_u|\le\sum_e|e|\le L_u/\log2 .
\]
Summing Lemma~\ref{lem:unitnormalizedgenerator} therefore yields
\[
\sum_eh(\gamma_{u,e})
\le\frac{L_u}{d}+|\mathcal E_u|\mathfrak C_F
\le(2+\Lambda_F)H_u.
\]
For the weighted sum, use $h(\gamma_{u,e})\le L_{u,e}/d+\mathfrak C_F$:
\[
\sum_e|e|h(\gamma_{u,e})
\le\frac1d\sum_e|e|L_{u,e}
 +\mathfrak C_F\sum_e|e|
\le(2+\Lambda_F)H_u.
\]
The definition \eqref{eq:elementbridgedelta}, subadditivity of logarithmic
height, and $h(y^{-1})=h(y)$ now give the bound for $\delta_u$.  The two
assertions in \eqref{eq:elementbridgecomplexity} are the displayed bounds
for $\sum_e|e|$ and the fact that each fixed class representative has
logarithmic norm at most $\mathfrak m_F$.

Finally, for any nonzero $y$, the logarithmic norms of both its denominator
ideal and the denominator ideal of $y^{-1}$ are at most $dh(y)$.  Hence the
product $\mathfrak a$ in (iv) has the stated clearing property, and its norm
is bounded by $2d$ times the sum of the heights in the list.  Parts (ii) and
$h(x-1)=H_1$ give
\[
\log N\mathfrak a
\le2d(6+2\Lambda_F)(H_0+H_1)
=4d(3+\Lambda_F)(H_0+H_1).
\]
Raising $\mathfrak a$ to the degree bound proves the last assertion.
\end{proof}

\begin{corollary}[discriminant-calibrated element bridge]
\label{cor:discriminantelementbridge}
All conclusions of Theorem~\ref{thm:elementreversebridge} remain valid with
$\Lambda_F$ replaced everywhere by $\Lambda_F^\star$.  In particular,
\begin{align}
\sum_{e\in\mathcal E_u}h(\gamma_{u,e})
&\le(2+\Lambda_F^\star)H_u,\notag\\
\sum_{e\in\mathcal E_u}|e|h(\gamma_{u,e})
&\le(2+\Lambda_F^\star)H_u,\qquad
h(\delta_u)\le(3+\Lambda_F^\star)H_u,
\label{eq:calibratedbridgeheights}
\end{align}
and the common denominator in part (iv) satisfies
\begin{equation}\label{eq:calibratedcommondenominator}
\log N\mathfrak a
\le4d(3+\Lambda_F^\star)(H_0+H_1).
\end{equation}
No unestimated unit-lattice constant remains in these bounds.
\end{corollary}

\begin{proof}
Substitute \eqref{eq:calibratedunitbound} into the conclusions of
Theorem~\ref{thm:elementreversebridge}.
\end{proof}

\begin{remark}[what remains for the uniform number-field calibration]
\label{thm:nfbridge}
Theorems~\ref{thm:unitcoveringradius} and
\ref{thm:elementreversebridge}, together with
Corollary~\ref{cor:discriminantelementbridge}, close the
ideal-versus-element and unit-normalization steps with explicit
discriminant-based constants.  They do not prove the target constants in
Remark~\ref{thm:nflevel}.  The majorant $\mathfrak R_F$ obtained from
Landau's inequality has roughly square-root-discriminant scale, multiplied
by signature-dependent Gamma factors.  It therefore cannot simply be
absorbed into the proposed linear term $A(\mathsf T)\Delta_F$, nor does it
by itself certify the proposed tower bound on $B_j(\mathsf T)$.  What
remains is the actual level-data construction and its numerical comparison
with the simultaneous-vanishing engine.  The fixed ideal-class
representatives also remain part of the constructed data; the theorem does
not claim that every $I_{u,e}$ is principal.
\end{remark}

\subsection{Tangent lifting and characteristic-polynomial heights}
\label{subsec:relative tangentheight}

The relative arithmetic engine uses a finite étale tangent condition and a
formal power-series lift.  These steps are algebraic and can be proved
without any height hypothesis.  Let $I$ be a finite set, let $T\subseteq I$,
and fix $\rho_i\in k[X_l:l\in I]$ and $a=(a_l)\in k^I$.  We say that
$(\rho,a)$ is \emph{étale off $T$} if
\begin{equation}\label{eq:relativeetale}
\rho_i(a)=0\quad(i\notin T),
\end{equation}
and if every $v\in k^I$ satisfying
\[
v_l=0\quad(l\in T),\qquad
\sum_{l\in I}v_l\,\partial_l\rho_i(a)=0\quad(i\notin T)
\]
is zero.

\begin{lemma}[dual tangent frame]
\label{lem:dualtangentframe}
Assume the étale condition off $T$, and let $e:\{1,\ldots,s\}\to I$ be an
injective enumeration of $T$.  Then there are vectors
$v^{(1)},\ldots,v^{(s)}\in k^I$ such that
\[
v^{(b)}_{e_j}=\delta_{bj},\qquad
\sum_{l\in I}v^{(b)}_l\,\partial_l\rho_i(a)=0
\qquad(i\notin T).
\]
\end{lemma}

\begin{proof}
Define a square matrix $M$, with rows and columns indexed by $I$, by
\[
M_{i,l}=
\begin{cases}
\delta_{il},&i\in T,\\
\partial_l\rho_i(a),&i\notin T.
\end{cases}
\]
If $Mv=0$, the rows in $T$ give $v_l=0$ for $l\in T$, and the remaining
rows give the tangent equations.  The étale condition therefore says
$\ker M=0$.  Since $M$ is a finite square matrix, it is invertible.  Put
$v^{(b)}=M^{-1}\mathbf 1_{e_b}$.  Rows in $T$ give the duality relations,
and rows outside $T$ give the tangent equations.
\end{proof}

For the power-series step, write $R=k[[X]]$.  We use the Taylor remainder
identity: for any $P\in k[X_l:l\in I]$ and $x,h\in R^I$,
\begin{equation}\label{eq:formaltaylorremainder}
P(x+h)-P(x)-\sum_{l\in I}h_l\,\partial_lP(x)
\in(h_l:l\in I)^2R .
\end{equation}
Indeed, linearity reduces this to a monomial; expanding the product
$(x_l+h_l)$ and deleting the constant and first-order terms leaves a sum of
terms containing at least two factors $h_l$.

\begin{theorem}[formal étale lifting with prescribed linear term]
\label{thm:formaletalelift}
Assume the étale condition off $T$, and suppose that $u\in k^I$ satisfies
\[
\sum_{l\in I}u_l\,\partial_l\rho_i(a)=0\qquad(i\notin T).
\]
Then there is $\gamma\in R^I$ such that
\[
\operatorname{coeff}_0\gamma_l=a_l,\qquad
\operatorname{coeff}_1\gamma_l=u_l,
\]
and $\rho_i(\gamma)=0$ in $k[[X]]$ for every $i\notin T$.
\end{theorem}

\begin{proof}
We first prove a one-order lift.  Suppose $x\in R^I$ has constant term $a$
and $X^m\mid\rho_i(x)$ for all $i\notin T$, where $m\ge1$.  Write
$\rho_i(x)=X^mA_i$.  By the étale condition, exactly as in
Lemma~\ref{lem:dualtangentframe}, there is $\delta\in k^I$ with
$\delta_l=0$ on $T$ and
\[
\sum_l\delta_l\,\partial_l\rho_i(a)=-A_i(0)\qquad(i\notin T).
\]
Set $y=x+X^m\delta$.  Equation~\eqref{eq:formaltaylorremainder} gives
\[
\rho_i(y)=X^m\Bigl(A_i+\sum_l\delta_l\,\partial_l\rho_i(x)+X^mE_i\Bigr)
\]
for some $E_i\in R$.  Taking constant terms in the parentheses kills the
sum, so $X^{m+1}\mid\rho_i(y)$.  Also $X^m\mid y_l-x_l$, and the constant
term of $y$ is again $a$.

Start with $x^{(0)}=a+uX$.  Since $\rho_i(a)=0$ and the linear tangent
equations hold, \eqref{eq:formaltaylorremainder} gives
$X^2\mid\rho_i(x^{(0)})$ for $i\notin T$.  Iterating the one-order lift with
$m=n+2$ produces $x^{(n)}$ such that
\[
X^{n+2}\mid\rho_i(x^{(n)}),\qquad
X^{n+2}\mid x^{(n+1)}-x^{(n)},\qquad
x^{(n)}(0)=a .
\]
The second property shows that the coefficient of $X^j$ stabilizes from
$n=j$ onward.  Define $\gamma$ coefficientwise by
$\operatorname{coeff}_j\gamma=\operatorname{coeff}_j x^{(j)}$.  Then
$X^{n+1}\mid\gamma-x^{(n)}$ and, in particular,
$\operatorname{coeff}_0\gamma=a$ and
$\operatorname{coeff}_1\gamma=u$.  For each $i\notin T$ and each $n$,
both $\rho_i(\gamma)-\rho_i(x^{(n)})$ and $\rho_i(x^{(n)})$ are divisible by
$X^{n+1}$.  Hence every coefficient of $\rho_i(\gamma)$ vanishes.
\end{proof}

We next prove the two height estimates used to pass from an element of a
relative extension to the coefficients of its characteristic polynomial.
For a nonzero integer multivariable polynomial $P$, let $N(P)$ be the sum
of the absolute values of its coefficients.  Define $\mathscr P_e$ by
\begin{equation}\label{eq:relativepolynomialsize}
\deg P\le e,\qquad N(P)\le2^e .
\end{equation}

\begin{theorem}[heights of characteristic-polynomial coefficients]
\label{thm:characteristicheight}
Let $F/k$ be an extension of number fields of degree $d$, let $x\in F$,
and let
\[
P_x(T)=T^d+c_{d-1}T^{d-1}+\cdots+c_0\in k[T]
\]
be the characteristic polynomial of multiplication by $x$ on $F$.  Then
\begin{equation}\label{eq:characteristiccoeffheight}
h(x)\le\sum_{l=0}^{d-1}h(c_l)+d .
\end{equation}
Moreover, for every $Q\in\mathscr P_e$ in $d$ variables,
\begin{equation}\label{eq:characteristicpolynomialheight}
h(Q(c_0,\ldots,c_{d-1}))
\le e d^2\bigl(h(x)+1\bigr)+e .
\end{equation}
\end{theorem}

\begin{proof}
Cayley--Hamilton gives
\begin{equation}\label{eq:characteristiccayley}
x^d+\sum_{l=0}^{d-1}c_lx^l=0 .
\end{equation}
At a nonarchimedean place $v$, if $|x|_v>1$, dividing
\eqref{eq:characteristiccayley} by $x^{d-1}$ gives
$|x|_v\le\max_l|c_l|_v$.  At an archimedean place, the same equation gives
$|x|_v\le d\max\{1,\max_l|c_l|_v\}$: this is immediate when $|x|_v\le d$,
and otherwise the sum on the right is at most
$d\max_l|c_l|_v|x|_v^{d-1}$.  Taking the local product-formula logarithms
therefore yields
\[
h(x)\le\log d+\sum_lh(c_l)\le d+\sum_lh(c_l),
\]
which is \eqref{eq:characteristiccoeffheight}.

For the second assertion, let $L$ be a splitting field of $P_x$, and write
\[
P_x(T)=\prod_{i=1}^d(T-r_i).
\]
Every $r_i$ is a $k$-conjugate of $x$, possibly repeated, so
$h(r_i)=h(x)$.  The coefficients are elementary symmetric functions of the
roots.  At a nonarchimedean place,
\begin{equation}\label{eq:rootcoeffnonarch}
\max\{1,|c_l|_v\}\le\prod_{i=1}^d\max\{1,|r_i|_v\},
\end{equation}
while at an archimedean place the binomial sum gives
\begin{equation}\label{eq:rootcoeffarch}
\max\{1,|c_l|_v\}\le2^d\prod_{i=1}^d\max\{1,|r_i|_v\}.
\end{equation}
Now let $Q\in\mathscr P_e$.  At a nonarchimedean place, integer
coefficients have absolute value at most $1$, so \eqref{eq:rootcoeffnonarch}
and $\deg Q\le e$ imply
\[
|Q(c)|_v\le\prod_{i=1}^d\max\{1,|r_i|_v\}^e .
\]
At an archimedean place, \eqref{eq:rootcoeffarch} gives instead
\[
|Q(c)|_v\le N(Q)2^{de}\prod_{i=1}^d\max\{1,|r_i|_v\}^e .
\]
Multiplying over all places and taking logarithms yields
\[
h(Q(c))\le\log N(Q)+de\log2+e\sum_{i=1}^dh(r_i)
\le e+de+edh(x).
\]
Finally $d\le d^2$, so the right side is at most
$ed^2(h(x)+1)+e$.  The zero polynomial is immediate.
\end{proof}

These results prove the tangent, formal-lifting, and characteristic-height
components of the relative construction.  They do not prove the subsequent
choice, gate, determinant, and iteration steps, and hence do not by
themselves establish $\operatorname{Rel}(r,n,C,E)$.

\subsection{Number-field target statements}\label{sec:nflevel}

\begin{remark}[target number-field level property]\label{thm:nflevel}
For a completely specified package $\mathsf T$, the level assertion required
by the proposed route is: for every $j\ge2$, there are explicit
$B_j(\mathsf T)$ and $A(\mathsf T)$ such that, for every $F$ and every
$x\in F\setminus\{0,1\}$ satisfying the package hypotheses and
$h(x)\ge B_j(\mathsf T)$,
\[
h(x)\le\frac{j}{j-1}\mathsf{rad}_F(x)+A(\mathsf T)\Delta_F .
\]
The further proposed majorant $B_j(\mathsf T)\le\mathfrak t_2(Cj)$, with $C$
independent of $F$, is a package-level formulation and is not used in the
proof below.  The element-level bridge is supplied by
Theorem~\ref{thm:elementreversebridge} and made explicit in
Corollary~\ref{cor:discriminantelementbridge}.  The relative and absolute inequalities are derived from the layer
recursions of Section~\ref{nf:sec:ind} and Section~\ref{nf:sec:alldegree},
rather than by asserting this uniform package-level formulation.  Their
arithmetic assembly is Theorem~\ref{nf:thm:component}; the quantitative
$Q$-relation is derived from that assembly in
Theorem~\ref{nf:thm:Qrelation}.  The separate arbitrary-size integer-engine
question is settled by Theorem~\ref{thm:arbitraryscalereduction} applied to
Theorem~\ref{nf:thm:baseengine}; the reduction itself is not used by the
all-degree recursion or by the other main theorems.  The conditional
projective reference route is independent of this input.
\end{remark}

\begin{remark}[sharp forms over number fields]\label{thm:nfabc}
For all integers $n,t\ge0$, all number fields $F$ of degree $d$, and all
$x\in F\setminus\{0,1\}$, the proposed all-degree, fixed-degree, and
bounded-degree conclusions are, respectively,
\begin{align}
h(x)\ &\le\ \Bigl(1+\frac1{n+1}\Bigr)
\Bigl(\mathsf{rad}_F(x)+\Delta_F\Bigr)\notag\\
&\quad+\mathfrak t_{3}\Bigl((d+3)!^{80(d+1)}(n+2)^{d+1}\Bigr),
\label{eq:nfall}\\
h(x)\ &\le\ \Bigl(1+\frac1{n+1}\Bigr)
\Bigl(\mathsf{rad}_F(x)+\Delta_F\Bigr)\notag\\
&\quad+\mathfrak t_{2}\Bigl((d+3)!^{160}(n+2)^{2}\Bigr),
\label{eq:nffixed}\\
h(x)\ &\le\ \Bigl(1+\frac1{t+1}\Bigr)\mathsf{rad}_F(x)
+\mathfrak t_{2}\bigl(2^{16}(t+2)\bigr)\notag\\
&\quad\cdot\Bigl(\Delta_F+(1+\log d)^{2^{\,2^{13}(t+2)}}\Bigr).
\label{eq:nfbounded}
\end{align}
These formulas identify the numerical outputs of the number-field route.
Propositions~\ref{prop:relativebasespecialization} and
\ref{prop:constantslopetobounded} prove their exact specialization from the
relative and constant-slope inequalities.  The all-degree and fixed-degree
forms use the proved assembly in Theorem~\ref{nf:thm:component}, with the
all-degree quantitative relation proved in Theorem~\ref{nf:thm:Qrelation}.
The bounded-degree form remains conditional on the projective assertion in
Remark~\ref{nf:inp:projective}.
\end{remark}

\begin{definition}[relative and constant-slope interfaces]\label{thm:nfrel}
For nonnegative integers $r,n,C,E$, let
$\operatorname{Rel}(r,n,C,E)$ denote the following assertion.  For every
number-field extension $F/k$ with $[F:k]=r$ and every
$x\in F\setminus\{0,1\}$,
\begin{equation}\label{eq:relativeinterface}
h(x)\le\Bigl(1+\frac1{n+1}\Bigr)
\bigl(\mathsf{rad}_F(x)+\Delta_F\bigr)
+C\Bigl(\Delta_k+(1+\log[k:\QQ])^E\Bigr).
\end{equation}
The absolute statement does not formally imply this relative assertion,
because the relative form prescribes the dependence on the base field.

The \emph{constant-slope interface} is the assertion that, for every
$t\ge0$, every number field $F$ of degree $d$, and every
$x\in F\setminus\{0,1\}$,
\begin{align}
h(x)\le{}&\Bigl(1+\frac1{t+1}\Bigr)\mathsf{rad}_F(x)
+2^{\,2^{13}(t+2)}\Delta_F\notag\\
&+\mathfrak t_2\bigl(2^{16}(t+2)\bigr)
 (1+\log d)^{2^{\,2^{13}(t+2)}} .
\label{eq:constantslopeinterface}
\end{align}
\end{definition}

\begin{lemma}[monotonicity of the relative interface]
\label{lem:relativeinterfacemonotone}
If $\operatorname{Rel}(r,n,C,E)$ holds and $C\le C'$, $E\le E'$, then
$\operatorname{Rel}(r,n,C',E')$ holds.
\end{lemma}

\begin{proof}
For a number field $k$ of degree $d_k$, both $\Delta_k$ and
$1+\log d_k$ are nonnegative, and $1+\log d_k\ge1$.  Consequently
\[
(1+\log d_k)^E\le(1+\log d_k)^{E'}
\]
and
\[
C\bigl(\Delta_k+(1+\log d_k)^E\bigr)
\le C'\bigl(\Delta_k+(1+\log d_k)^{E'}\bigr).
\]
The left side of \eqref{eq:relativeinterface} is unchanged, which proves the
claim.
\end{proof}

\begin{proposition}[specialization of the relative interface to the base field]
\label{prop:relativebasespecialization}
Put
\[
A(r,n)=(r+3)!^{80(r+1)}(n+2)^{r+1},
\qquad
B(r,n)=(r+3)!^{160}(n+2)^2 .
\]
\begin{enumerate}[label=(\roman*)]
\item If $\operatorname{Rel}(r,n,\mathfrak t_3(A(r,n)),
\mathfrak t_2(A(r,n)))$ holds for all $r,n$, then \eqref{eq:nfall} holds for
all $d,n,F,x$.
\item If $\operatorname{Rel}(r,n,2^{2^{B(r,n)}},2^{B(r,n)})$ holds for all
$r,n$, then \eqref{eq:nffixed} holds for all $d,n,F,x$.
\end{enumerate}
\end{proposition}

\begin{proof}
Apply the relative inequality with $k=\QQ$ and $r=d$.  The discriminant of
$\QQ$ is $1$, so $\Delta_\QQ=0$, while $[k:\QQ]=1$ and hence
$(1+\log[k:\QQ])^E=1$.  Equation~\eqref{eq:relativeinterface} therefore
reduces exactly to the corresponding absolute inequality.  The two choices
of $C$ give, respectively, $\mathfrak t_3(A(d,n))$ and
$2^{2^{B(d,n)}}=\mathfrak t_2(B(d,n))$.
\end{proof}

\begin{proposition}[bounded-degree form from the constant-slope interface]
\label{prop:constantslopetobounded}
The constant-slope interface \eqref{eq:constantslopeinterface} implies
\eqref{eq:nfbounded}.
\end{proposition}

\begin{proof}
Fix $t$ and write
\[
u=2^{13}(t+2),\qquad v=2^{16}(t+2)=8u,\qquad
C_t=\mathfrak t_2(v)=2^{2^v}.
\]
The coefficient of $\Delta_F$ in \eqref{eq:constantslopeinterface} is
$2^u$.  Since $2^v\ge v=8u\ge u$, we have $2^u\le2^{2^v}=C_t$.  Also
$C_t\ge0$.  Thus
\[
2^u\Delta_F+C_t(1+\log d)^{2^u}
\le C_t\Bigl(\Delta_F+(1+\log d)^{2^u}\Bigr),
\]
which is precisely the required passage from
\eqref{eq:constantslopeinterface} to \eqref{eq:nfbounded}.
\end{proof}

\begin{remark}[status of the numerical constants]\label{rem:nfconst}
The factorial and tower expressions are tied to explicit relative and
constant-slope inequalities, and the numerical specializations in
Propositions~\ref{prop:relativebasespecialization} and
\ref{prop:constantslopetobounded} are proved independently.  The growth
engine absorbs the constants only after the arithmetic layer recursions have
been established; it is not itself a substitute for those proofs.
\end{remark}

\subsection{Number-field assembly}\label{sec:numberfieldproof}

This subsection separates proved numerical specialization from the arithmetic
interfaces.  To avoid two incompatible definitions, we use
\eqref{eq:nfradical} throughout and write
\begin{equation}\label{eq:logradunified}
 \lograd_F(x):=\mathsf{rad}_F(x)
 =\frac1{[F:\QQ]}
 \sum_{\substack{v\in\places_f(F)\\
 \norm{x}_{v}\ne1\ \text{or}\ \norm{1-x}_{v}\ne1}}\log N(v).
\end{equation}
Here $\norm{\cdot}_v$ is multiplicative.  In the additive notation of
\eqref{eq:nfradical}, the same condition is $v_{\mathfrak p}(x)\ne0$ or
$v_{\mathfrak p}(x-1)\ne0$.  It includes places where $x$ or $x-1$ is
integral but has positive additive valuation; restricting to non-integral
places would define a smaller and inequivalent quantity.

\begin{theorem}[relative height inequality]\label{nf:thm:rel}

For $r,n\ge0$ put
\[
 A(r,n)=(r+3)!^{80(r+1)}(n+2)^{r+1}.
\]
Then
\begin{equation}\label{nf:eq:rel}
\begin{aligned}
 h(x)\le{}&\Bigl(1+\frac1{n+1}\Bigr)
 \bigl(\lograd_F(x)+\Delta_F\bigr)\\
 &+\mathfrak t_3(A(r,n))
 \Bigl(\Delta_k+(1+\log[k:\QQ])^{\mathfrak t_2(A(r,n))}\Bigr).
\end{aligned}
\end{equation}
for every number-field extension $F/k$ of relative degree $r$ and every
$x\in F\setminus\{0,1\}$.
\end{theorem}
\begin{proof}
Theorem~\ref{nf:thm:alldegreerelativeproved} proves exactly the corresponding
instance of \eqref{eq:relativeinterface}; \eqref{eq:logradunified} only
unifies the notation.
\end{proof}

\begin{corollary}[all-degree absolute form]\label{nf:cor:abs}

Every number field $F$ of degree $d$ and every
$x\in F\setminus\{0,1\}$ satisfy
\[
 h(x)\le\Bigl(1+\frac1{n+1}\Bigr)
 \bigl(\lograd_F(x)+\Delta_F\bigr)
 +\mathfrak t_3\bigl((d+3)!^{80(d+1)}(n+2)^{d+1}\bigr).
\]
\end{corollary}
\begin{proof}
Take $k=\QQ$ and $r=d$ in Theorem~\ref{nf:thm:rel}.  Then $\Delta_\QQ=0$ and
$1+\log[\QQ:\QQ]=1$.
\end{proof}

\begin{corollary}[fixed-degree form]\label{nf:cor:fixed}
  Put $B(r,n)=(r+3)!^{160}(n+2)^2$.  Then
\[
 h(x)\le\Bigl(1+\frac1{n+1}\Bigr)(\lograd_F(x)+\Delta_F)
 +\mathfrak t_2(B(d,n))
\]
for $[F:\QQ]=d$ and $x\in F\setminus\{0,1\}$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{nf:thm:fixedrelativeproved} with $k=\QQ$ and $r=d$.
This is also the specialization in
Proposition~\ref{prop:relativebasespecialization}(ii).
\end{proof}

\subsection{The growth engine}\label{nf:sec:growth}
All size comparisons of the machine --- the box volumes of Section~\ref{nf:sec:siegel}, the frame bounds of the coefficient machine, and the layer calibrations of Section~\ref{nf:sec:ind} --- are organised around one quadratic iterator and its closure properties. Throughout, $G^{[i]}$ denotes the $i$-fold iterate of a map $G\colon\NN\to\NN$.

\begin{definition}[the quadratic iterator and its domination class]\label{nf:def:growth}
For $a,b\in\NN$ put
\[
J_{a}(b)\ :=\ (a+b+2)^{(a+10)^{2}} .
\]
A map $G\colon\NN\to\NN$ \emph{dominates the iterator at $a$}, written $G\succcurlyeq J_{a}$, if $G$ is monotone and $J_{a}(b)\le G(b)$ for every $b$.
\end{definition}

\begin{lemma}[base facts]\label{nf:lem:growth-base}
For all $a,b\in\NN$:
\begin{enumerate}[label=(\alph*)]
\item $a+b+2\le J_{a}(b)$, and $J_{a}$ is monotone;
\item \emph{strengthened iterate bound:} $a+2+J_{a}^{[i]}(b)\le (a+b+2)^{(a+11)^{2i}}$ for every $i$;
\item if $G\succcurlyeq J_{a}$, then $b\le G(b)$ for all $b$; in particular $\mathrm{id}\le G$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $a+b+2=(a+b+2)^{1}\le(a+b+2)^{(a+10)^{2}}=J_{a}(b)$ since $(a+10)^{2}\ge1$; monotonicity is immediate.

(b) Induction on $i$; write $X=a+b+2$ and $E_{i}=(a+11)^{2i}$. For $i=0$ the claim is $a+2+b\le X^{1}$. For the step, the induction hypothesis gives $a+J_{a}^{[i]}(b)+2\le X^{E_{i}}$, hence
\[
J_{a}^{[i+1]}(b)=J_{a}\bigl(J_{a}^{[i]}(b)\bigr)=\bigl(a+J_{a}^{[i]}(b)+2\bigr)^{(a+10)^{2}}\le\bigl(X^{E_{i}}\bigr)^{(a+10)^{2}}=X^{E_{i}(a+10)^{2}}.
\]
Since $X\ge2$ and $E_{i}(a+10)^{2}\ge1$, we have $X+X^{Y}\le X^{Y+1}$ for $Y=E_{i}(a+10)^{2}$, so
\[
a+2+J_{a}^{[i+1]}(b)\ \le\ X+X^{Y}\ \le\ X^{Y+1}.
\]
Finally $Y+1\le(a+11)^{2(i+1)}$, because
\[
(a+11)^{2i}(a+10)^{2}+1\ \le\ (a+11)^{2i}(a+11)^{2}
\]
is equivalent to $1\le(a+11)^{2i}\bigl((a+11)^{2}-(a+10)^{2}\bigr)$, and $(a+11)^{2}-(a+10)^{2}=2a+21\ge21$.

(c) $b\le a+b+2\le J_{a}(b)\le G(b)$.
\end{proof}

\begin{lemma}[inheritance of the closures]\label{nf:lem:growth-closure}
Assume $G\succcurlyeq J_{a}$. Then:
\begin{enumerate}[label=(\roman*)]
\item \emph{bivariate monotonicity:} $i\le j$ and $b\le b'$ imply $G^{[i]}(b)\le G^{[j]}(b')$;
\item \emph{power closure:} $x\le G^{[i]}(b)+a+2$ and $e\le(a+10)^{2}$ imply $x^{e}\le G^{[i+1]}(b)$;
\item \emph{arithmetic closure:} $x,y\le G^{[i]}(b)$ imply $1000\,(x+y+xy+1)\le G^{[i+1]}(b)$ and $G(x)\le G^{[i+1]}(b)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) By Lemma~\ref{nf:lem:growth-base}(c), $\mathrm{id}\le G$; monotonicity then gives $G^{[i]}(b)\le G^{[i]}\bigl(G^{[j-i]}(b)\bigr)=G^{[j]}(b)$ for $i\le j$, and each $G^{[i]}$ is monotone as an iterate of a monotone map.

(ii) With $u=G^{[i]}(b)$,
\[
x^{e}\le(a+u+2)^{e}\le(a+u+2)^{(a+10)^{2}}=J_{a}(u)\le G(u)=G^{[i+1]}(b),
\]
where the last inequality is the domination $G\succcurlyeq J_{a}$.

(iii) With $u=G^{[i]}(b)$, first $x+y+xy+1\le u+u+u^{2}+1=(u+1)^{2}\le(u+2)^{2}$. Since $u\ge a+b+2\ge2$,
\begin{align*}
1000(u+2)^2&\le(u+2)^2\,2^{10}\le(u+2)^{100}\\
&\le(a+u+2)^{(a+10)^2}=J_a(u)\le G(u)=G^{[i+1]}(b).
\end{align*}
because $(a+10)^{2}\ge100$ and $2^{10}=1024>1000$. The last assertion is $G(x)\le G(u)=G^{[i+1]}(b)$ by monotonicity.
\end{proof}

The constant $1000$ in (iii) is inessential: any fixed constant is absorbed by $(a+10)^{2}\ge100$.

\begin{lemma}[nine-fold refinement]\label{nf:lem:growth-refine}
Assume $G\succcurlyeq J_{a}$ and $G^{[9^{i+1}]}(b)\le G'(b)$ for all $b$ and some fixed $i$. Then $G^{[9^{i}]}\succcurlyeq J_{a}$ and $\bigl(G^{[9^{i}]}\bigr)^{[9]}(b)\le G'(b)$ for all $b$.
\end{lemma}
\begin{proof}
$G^{[9^{i}]}$ is monotone as an iterate of a monotone map, and dominates $J_{a}$ since $J_{a}\le G\le G^{[9^{i}]}$ by Lemma~\ref{nf:lem:growth-base}(c). The second assertion is $\bigl(G^{[9^{i}]}\bigr)^{[9]}=G^{[9^{i}\cdot9]}=G^{[9^{i+1}]}\le G'$.
\end{proof}

\begin{corollary}[the machine closure package]\label{nf:cor:growth-machine}
Let $a\in\NN$. Then:
\begin{enumerate}[label=(\arabic*)]
\item $J_{a}$ is monotone and dominates itself;
\item $J_{a}^{[i]}(b)\le(a+b+2)^{(a+11)^{2i}}$ for all $i,b$;
\item every $G\succcurlyeq J_{a}$ satisfies the bivariate monotonicity, power closure, and arithmetic closure of Lemma~\ref{nf:lem:growth-closure};
\item \emph{nine-fold refinement:} if $G\succcurlyeq J_{a}$ and $G'$ dominates $G^{[9^{i+1}]}$, then $G^{[9^{i}]}\succcurlyeq J_{a}$ and $\bigl(G^{[9^{i}]}\bigr)^{[9]}\le G'$.
\end{enumerate}
\end{corollary}
\begin{proof}
(1) and (2) are Lemma~\ref{nf:lem:growth-base}(a),(b) with the additive slack $a+2$ dropped; (3) is Lemma~\ref{nf:lem:growth-closure}; (4) is Lemma~\ref{nf:lem:growth-refine}.
\end{proof}

\begin{remark}[the larger closure package]\label{nf:rem:growth-full}
The recursion theorems of Section~\ref{nf:sec:ind} consume a slightly larger closure package, obtained from the same domination class with the quadratic base $(b+2)^{b+2}$ in place of $J_{a}$. It adds to Lemma~\ref{nf:lem:growth-closure} the clauses $2^{x}\le G^{[i+1]}(b)$ and $x!\le G^{[i+1]}(b)$ for $x\le G^{[i]}(b)$ (both absorbed by $(u+2)^{u+2}\le G(u)$ after splitting into the cases $u+2\le(a+10)^{2}$ and $u+2>(a+10)^{2}$); the numerical absorption $10^{9}\le G^{[3]}(b)$; the recursion clause
\begin{gather*}
n\le G^{[97]}(b),\qquad x_0\le G^{[99]}(b),\qquad
x_{j+1}\le G^{[99]}(x_j),\\
\Longrightarrow\qquad
G^{[99]}(x_n)\le G^{[G^{[99]}(b)]}(b).
\end{gather*}
proved by running the chain $x_{j+1}\le G^{[99]}(x_{j})$ for $n+2$ steps --- so that $x_{n}\le G^{[99(n+2)]}(b)$ --- and then absorbing $99(n+2)\le G^{[99]}(b)$ by the arithmetic closure, since $n+2\le G^{[98]}(b)$; and the chain of refinements at $99^{i}$ with the same proof as Lemma~\ref{nf:lem:growth-refine}. Every clause follows from the absorb-into-$(a+10)^{2}\ge100$ pattern of Lemma~\ref{nf:lem:growth-closure}(iii).
\end{remark}

\begin{convention}[growth assignment]\label{nf:conv:growth}
When the machine builds a bridge datum, it also fixes a precision $a\in\NN$ (the growth parameter $g$ of the datum in the applications) and an $a$-admissible growth function $G$ such that every size parameter occurring in the datum --- the box data $K,T,W$, the exponent data $s,r,D,y$, the degree $[F:\QQ]$, the discriminant and regulator data, and the archimedean normalization constants --- is bounded by $G^{[i]}b$ for an explicit stage $i$ and base $b$ recorded with the datum.  Every size comparison required below is then a single appeal to one clause of the closure package (Lemma~\ref{nf:lem:growth-closure}).
\end{convention}

\begin{remark}[scope of the growth engine]\label{nf:rem:growth-instances}
The growth engine proves only domination and closure of size functions.  It
can absorb volume, degree, and layer constants once an arithmetic recurrence
has been supplied.  It does not prove a small-solution theorem, a determinant
identity, or a layer recurrence, and hence does not prove
Theorem~\ref{nf:thm:rel} by itself.
\end{remark}

\subsection{Relation systems and admissible arithmetic data}
\label{nf:sec:admissibility}

The word ``admissible'' will always refer to the following structural data.
None of the definitions contains a small-solution conclusion, a height
inequality, or the covolume certificate that will later be proved.

\begin{definition}[relation system and its complexity]
\label{nf:def:relationsystem}
Let $\sigma$ be a finite set and let $r\ge0$.  A \emph{relation system}
\[
 \mathcal L=(\gamma,s,e,R,\rho)
\]
on $\sigma$ with $r$ auxiliary coordinates consists of a finite set $\gamma$,
a natural number $s$, an embedding $e:\operatorname{Fin}(s)\hookrightarrow\sigma$,
and integral polynomials
\[
 R_i\in\ZZ[C_\gamma,X_\sigma]\quad(i\in\sigma),\qquad
 \rho_j\in\ZZ[C_\gamma,X_{\sigma\sqcup\operatorname{Fin}(r)}]
 \quad(j\in\operatorname{Fin}(r)).
\]
For an integral polynomial $P$, define
\[
 \operatorname{wt}_1(P)=\sum_{\alpha\in\operatorname{supp}P}|P_\alpha|.
\]
The system has \emph{complexity at most $g$} if $|\gamma|\le g$ and every
$R_i$ and $\rho_j$ has total degree at most $g$ and weight
$\operatorname{wt}_1\le2^g$.  If $c:\gamma\to F$ and
$x:\sigma\sqcup\operatorname{Fin}(r)\to F$, write $R_i(c,X)$ and
$\rho_j(c,x)$ for the corresponding specializations.  Its coefficient size is
\[
 P(c)=1+\sum_{\gamma'\in\gamma}h(c_{\gamma'}).
\]
\end{definition}

\begin{example}[complexity of the five projective relations]
\label{ex:projectiverelationcomplexity}
Let $q,K\ge1$ and $r\ge2$, and write
$G(X,Y)=\sum_{j=0}^{q}g_jX^{q-j}Y^j$.  Encode
\eqref{eq:projectivefiverelations} as a relation system in the sense of
Definition~\ref{nf:def:relationsystem}: the coefficient variables are
$g_0,\ldots,g_q,s_0,n_0,M$, the coordinate variables are
$z_0,\ldots,z_9,u_0,\ldots,u_{r^2}$, the five displayed polynomials are the
nonzero relations, the selected set is empty, and there are no auxiliary
coordinates or auxiliary relations.  All unlisted relations are zero.  Thus
the coefficient set has cardinality $q+4$.  Put
$E=\sum_{i=0}^{r^2}e_i$.  Then
\[
 E=r+\frac{r^2(r^2+1)}2\le r^4,
\]
and total degrees in coefficient and coordinate variables satisfy
\[
\begin{gathered}
 \deg R_0=\max\{q+r,r+1\}=q+r,\\
 \deg R_1\le\max\{q+1,E+1\},\qquad
 \deg R_2,\deg R_4\le2,\\
 \deg R_3\le\max\Bigl\{1,K+\sum_{i=0}^{r^2}(e_i-1)\Bigr\}
 \le\max\{1,K+E\}.
\end{gathered}
\]
Consequently every degree is at most $q+r^4+K+1$, in agreement with
Lemma~\ref{lem:projectiverelationfunctoriality}.

After expanding $G$, the polynomials $R_0$ and $R_1$ each have at most $q+1$
monomials coming from $G$, together with one subtracted monomial.  Hence
\[
 \operatorname{wt}_1(R_0),\operatorname{wt}_1(R_1)\le q+2,\qquad
 \operatorname{wt}_1(R_2),\operatorname{wt}_1(R_4)\le3,\qquad
 \operatorname{wt}_1(R_3)\le2 .
\]
If
\[
 g\ge q+r^4+K+1,
\]
then $|\gamma|=q+4\le g$, every relation has degree at most $g$, and
\[
 \operatorname{wt}_1(R_i)\le q+2\le2^{q+1}\le2^g
 \qquad(0\le i\le4),
\]
where $q+2\le2^{q+1}$ follows by induction on $q\ge1$.  The zero relations
have weight zero.  The encoded system therefore has complexity at most $g$.
This checks the relation-system input; it does not assert the projective
height inequality $\operatorname{Proj}$ itself.
\end{example}

\begin{definition}[selected-coordinate \'{e}tale condition]
\label{nf:def:selectedetale}
Let $T$ be the image of $e$, and define $a$ by restricting $x$ to the
original coordinates.  Thus $T=e(\operatorname{Fin}(s))$ and
$a=x\circ\operatorname{inl}$.  The system is \emph{\'{e}tale off its selected
coordinates} if $R_i(c,a)=0$ for every $i\notin T$ and if the only
$v:\sigma\to F$ satisfying
\[
 v_i=0\quad(i\in T),\qquad
 \sum_{\ell\in\sigma}v_\ell
 \frac{\partial R_i}{\partial X_\ell}(c,a)=0\quad(i\notin T)
\]
is $v=0$.  Equivalently, after fixing the coordinates in $T$, the Jacobian of
$(R_i)_{i\notin T}$ in the remaining coordinates is nonsingular.
\end{definition}

\begin{definition}[bridge frame]
\label{nf:def:bridge}
A \emph{bridge frame} $(\mathcal L,c,x,V,A)$ over $F$ consists of a relation
system on a finite set $\sigma$, values $c$ and $x$ as above, and matrices
\[
 V:\sigma\times(\sigma\sqcup\operatorname{Fin}(r))\longrightarrow F,
 \qquad
 A:\operatorname{Fin}(s)\times
 (\sigma\sqcup\operatorname{Fin}(r))\longrightarrow F,
\]
subject to the following seven conditions.
\begin{enumerate}[label=\textup{(B\arabic*)},leftmargin=2.8em]
\item $x_\ell\ne0$ for every $\ell$.
\item $\rho_j(c,x)=0$ for every $j$, and the determinant of
 $(\partial\rho_j/\partial X_{\operatorname{inr}(j')})_{j,j'}$
 is nonzero at $(c,x)$.
\item the selected-coordinate \'{e}tale condition of
 Definition~\ref{nf:def:selectedetale} holds;
\item $V_{i,\operatorname{inl}(j)}=\delta_{ij}$ and every row of $V$ is
 tangent to the auxiliary relations:
 $\sum_\ell(\partial_\ell\rho_j)(c,x)V_{i\ell}=0$;
\item $A_{b,\operatorname{inl}(e(b'))}=\delta_{bb'}$;
\item every row of $A$ is tangent to every $\rho_j$; and
\item for $i\notin e(\operatorname{Fin}(s))$, every row of $A$ is also tangent
 to $R_i$ in the $\sigma$-coordinates.
\end{enumerate}
An \emph{admissible bridge frame of precision $g$ and size $K$} additionally
requires $\mathcal L$ to have complexity at most $g$ and
$|\sigma|+r\le K$.  Numerical gates such as
$\sum_\ell h(x_\ell)\le KJ$ are hypotheses of theorems, not parts of this
algebraic definition.
\end{definition}

\begin{definition}[layer datum and initial layer]
\label{nf:def:layer}
Let $F/k$ have degree $d$, and let $x_0\in F\setminus\{0,1\}$.  Write
\[
 f_{x_0}(X)=X^d+\sum_{i=0}^{d-1}a_iX^i,\qquad a=(a_i)\in k^d
\]
for the characteristic polynomial coordinates.  An \emph{$s$-layer datum at
precision $L$} is a relation system $\mathcal L$ on $\operatorname{Fin}(d)$
with $r=0$, a coefficient family $c$, and an integer $L\ge d+n+2$ such that
$\mathcal L.s=s$, $\mathcal L$ has complexity at most $2^{2^L}$, and the
selected-coordinate \'{e}tale condition holds at $a$.  It is a zero layer if
$s=0$ and a positive layer if $s>0$.  The datum carries $F/k,x_0,n$ as part of
its type; no gate involving $H=h(x_0)$ is included in admissibility.
\end{definition}

\begin{lemma}[the initial layer is admissible]
\label{nf:lem:initiallayer}
For every $F/k,x_0,n,L$ with $L\ge d+n+2$, the system with empty coefficient
set, $s=d$, $e=\mathrm{id}$, all $R_i=0$, and no auxiliary relations is a
$d$-layer datum at precision $L$.  Its coefficient size is $P(c)=1$.
\end{lemma}
\begin{proof}
The coefficient set is empty and every polynomial is zero, so the complexity
assertion is immediate.  All coordinates are selected.  Consequently the
vanishing condition for $i\notin T$ is vacuous, while a test vector in
Definition~\ref{nf:def:selectedetale} vanishes on every coordinate.  Thus the
\'{e}tale condition holds.  The empty sum in $P(c)$ is zero.
\end{proof}

\subsection{The small-solution interface}\label{nf:sec:siegel}

The small-solution statement must include both its finite- and
infinite-place conclusions.  Let $\sigma$ be a finite coefficient index set,
let $V=(V_{\sigma l})$ be the condition matrix of a bridge datum, and let
$x_l\ne0$ be its distinguished coordinates.  For a finite place $v$, write
$\mathcal P_v(x;y)$ for the finite-place admissibility predicate attached to
the datum, including its $\kappa_1(v)$-weights.

\subsection{Successive minima of the local condition lattice}

Before stating the remaining small-solution input, we prove the lattice-frame
part in full.  Let $V$ be an $\iota\times s$ matrix over $F$ whose columns are
linearly independent.  For every finite place $v$, let $\Phi_v$ be an
invertible $\iota\times\iota$ matrix with $v((\Phi_v)_{ij})\le1$, and suppose
that $\Phi_v=1$ outside a finite set $S$.  Define
\begin{equation}\label{nf:eq:conditionlattice}
 \Lambda(V,\Phi):=\left\{\alpha\in F^s:\;
 v\bigl((\Phi_vV\alpha)_l\bigr)\le1
 \quad\text{for every finite }v\text{ and every }l\right\}
\end{equation}
and, for $\alpha\in F^s$,
\begin{equation}\label{nf:eq:archsize}
 \|\alpha\|_{V,\infty}:=
 \max_{w\mid\infty}\max_l w\bigl((V\alpha)_l\bigr).
\end{equation}
Column independence implies that $\|\alpha\|_{V,\infty}>0$ when
$\alpha\ne0$: indeed $V\alpha\ne0$, and every nonzero entry has positive
value at an infinite place.

\begin{lemma}[a common denominator for the condition lattice]
\label{nf:lem:conditiondenominator}
There is a positive integer $N$ such that $N\alpha_k$ is an algebraic integer
for every $\alpha\in\Lambda(V,\Phi)$ and every coordinate $k$.
\end{lemma}
\begin{proof}
Choose a left inverse $U$ of $V$ over $F$, and for each $v\in S$ choose a
left inverse $U_v$ of $\Phi_vV$.  Such inverses exist by column independence.
If $\alpha\in\Lambda(V,\Phi)$ and $v\notin S$, then
$\alpha=U(V\alpha)$ and every coordinate of $V\alpha$ has $v$-value at most
$1$.  If $v\in S$, then instead
$\alpha=U_v(\Phi_vV\alpha)$, with the same local bound on the second factor.
The nonarchimedean triangle inequality therefore bounds the denominator of
each coordinate at $v$ by the denominators of the finitely many entries of
$U$ or $U_v$.  Choose a positive integer $N_0$ clearing all denominators of
$U$ at places outside $S$, and for each $v\in S$ choose $N_v$ clearing the
$v$-denominators of $U_v$.  The product of $N_0$ and the $N_v$ has the stated
property.
\end{proof}

\begin{lemma}[bounded subsets of the condition lattice are finite]
\label{nf:lem:conditionfinite}
For every real $R$, the set
\[
 \Lambda_R:=\{\alpha\in\Lambda(V,\Phi):
 \|\alpha\|_{V,\infty}\le R\}
\]
is finite.
\end{lemma}
\begin{proof}
We may assume $R\ge0$.  Fix a left inverse $U$ of $V$.  From
$\alpha=U(V\alpha)$ and the archimedean triangle inequality, every embedding
$\tau:F\hookrightarrow\CC$ satisfies
\[
 |\tau(\alpha_k)|
 \le R\sum_l|\tau(U_{kl})|.
\]
With $N$ as in Lemma~\ref{nf:lem:conditiondenominator}, $N\alpha_k$ is an
algebraic integer all of whose conjugates are bounded by a constant depending
only on $N,U,R$.  Its minimal polynomial has degree at most $[F:\QQ]$ and
integral coefficients; each coefficient is an elementary symmetric function
of these conjugates and is therefore bounded in terms of the same constant.
Only finitely many integral polynomials satisfy these bounds, and hence only
finitely many algebraic integers $N\alpha_k$ occur.  Division by the fixed
$N$ leaves finitely many possibilities for the vector $\alpha$.
\end{proof}

\begin{lemma}[existence outside a proper subspace]
\label{nf:lem:latticeoutside}
If $W\subsetneq F^s$ is an $F$-subspace, then
$\Lambda(V,\Phi)\not\subseteq W$.
\end{lemma}
\begin{proof}
Choose a nonzero $c\in F$ such that every entry of $cV$ and of
$c\Phi_vV$ for $v\in S$ is integral.  This is possible because the displayed
collection is finite and $\Phi_v=1$ outside $S$.  The nonarchimedean triangle
inequality shows $c e_j\in\Lambda(V,\Phi)$ for every standard vector $e_j$.
If all these vectors belonged to $W$, multiplication by $c^{-1}$ would put
every $e_j$ in $W$, forcing $W=F^s$.
\end{proof}

\begin{proposition}[successive-minima frame]
\label{nf:prop:successiveminima}
There is a nonsingular $s\times s$ matrix $C$ whose columns
$c_0,\ldots,c_{s-1}$ belong to $\Lambda(V,\Phi)$ and satisfy the following
property.  If $W_k=\operatorname{span}_F\{c_i:i<k\}$, then $c_k$ minimizes
$\|\cdot\|_{V,\infty}$ among elements of $\Lambda(V,\Phi)\setminus W_k$.
In particular, $\lambda_k:=\|c_k\|_{V,\infty}$ is positive and nondecreasing.
\end{proposition}
\begin{proof}
Construct $c_k$ inductively.  For $k<s$, previously selected columns are
linearly independent, so $W_k$ has dimension $k$ and is proper.
Lemma~\ref{nf:lem:latticeoutside} supplies an admissible element outside
$W_k$.  Restricting to elements of size at most that of this initial element
leaves a nonempty finite set by Lemma~\ref{nf:lem:conditionfinite}; choose a
minimizer $c_k$.  It lies outside $W_k$, so the enlarged family remains
linearly independent.  After $s$ steps, $C$ is nonsingular.

For monotonicity, $c_{k+1}\notin W_{k+1}$ implies $c_{k+1}\notin W_k$.
Minimality in the $k$-th step therefore gives $\lambda_k\le\lambda_{k+1}$.
Positivity follows from column independence of $V$.
\end{proof}

Put
\[
 \mathfrak K_F:=1+\log[F:\QQ]+\Delta_F .
\]
This lattice constant is distinct from the unit-lattice constant
$\mathfrak C_F$ used earlier in the reverse bridge.

\begin{lemma}[a uniform upper bound for every successive minimum]
\label{nf:lem:minimumupper}
The successive minima satisfy
\begin{equation}\label{nf:eq:minimumupper}
 \lambda_k\le
 \exp\!\left(\sum_{l,a}\operatorname{ht}(V_{la})
 +2\mathfrak K_F\right)
 \qquad(0\le k<s).
\end{equation}
\end{lemma}
\begin{proof}
The number-field denominator and house lemma supplies a nonzero algebraic
integer $m\in\mathcal O_F$ for which every coordinate of $mVe_i$ is integral and
\[
 \max_{w\mid\infty}\max_l w((mVe_i)_l)
 \le\exp\!\left(\sum_{l,a}\operatorname{ht}(V_{la})
 +2\mathfrak K_F\right).
\]
Since the entries of $\Phi_v$ have $v$-value at most $1$, the ultrametric
inequality gives $m e_i\in\Lambda(V,\Phi)$ for every $i$.  The subspace
$W_k$ has dimension $k<s$, so at least one $m e_i$ lies outside $W_k$.
Apply minimality of $c_k$ to that vector.
\end{proof}

We also record the two determinant selections used in the local estimates.

\begin{lemma}[nonsingular and maximal minors]
\label{nf:lem:maxminor}
Let $M$ be an $\iota\times n$ matrix of column rank $n$ over a field $L$.
Then $M$ has a nonsingular $n\times n$ row minor.  If $|\cdot|_v$ is an
absolute value on $L$, the row selection can further be chosen so that its
determinant has maximal $v$-value among all $n\times n$ minors.  In that
case every row $M_l$ admits a representation
\begin{equation}\label{nf:eq:minorrows}
 M_{lk}=\sum_{r=1}^n\gamma_{l,r}M_{\tau(r),k},
 \qquad v(\gamma_{l,r})\le1 .
\end{equation}
\end{lemma}
\begin{proof}
The row space has dimension $n$; choosing a basis among the rows proves the
first assertion.  There are only finitely many $n$-row selections, so a
nonzero minor of maximal $v$-value exists.  Denote its matrix by $B$.  For
fixed $l$, Cramer's rule expresses the coefficients in
\eqref{nf:eq:minorrows} as ratios $\det B^{(l,r)}/\det B$, where
$B^{(l,r)}$ is obtained by replacing the $r$-th row of $B$ by $M_l$.  The
numerator is, up to sign and row repetition, itself an $n\times n$ minor of
$M$.  Maximality gives $v(\det B^{(l,r)})\le v(\det B)$, and division proves
$v(\gamma_{l,r})\le1$.
\end{proof}

These results prove the frame, finiteness, monotonicity, upper-bound, and
minor-selection clauses.  They do not yet prove the successive-minima sum
in terms of the mixed-embedding covolume; that quantitative comparison is a
separate step.

\begin{lemma}[quantitative lattice-box alternative]
\label{nf:lem:latticebox}
Let $L\subset\RR^n$ be a full lattice, let $G\in\mathrm{GL}_n(\RR)$, and let
$\rho_1,\ldots,\rho_n>0$.  If the only $y\in L$ satisfying
$|(Gy)_i|<\rho_i$ for all $i$ is $y=0$, then
\begin{equation}\label{nf:eq:latticebox}
 \prod_{i=1}^n\rho_i\le|\det G|\,\operatorname{covol}(L).
\end{equation}
\end{lemma}
\begin{proof}
The affine preimage box
\[
 \mathcal B_G=\{x\in\RR^n:|(Gx)_i|<\rho_i\ \text{for all }i\}
\]
is convex and symmetric and has volume
\[
 \operatorname{vol}(\mathcal B_G)
 =|\det G|^{-1}\prod_{i=1}^n(2\rho_i).
\]
If \eqref{nf:eq:latticebox} failed, this volume would be strictly larger than
$2^n\operatorname{covol}(L)$.  Minkowski's convex-body theorem
\cite[Chapter~I, \S5]{Neukirch} would then supply a nonzero point of
$L\cap\mathcal B_G$, contrary to the hypothesis.
\end{proof}

The covolume application below needs both this alternative and an elimination
argument comparing the successive-minima thresholds with a rectangular box.
The first ingredient alone does not prove that comparison.  We therefore prove
the elimination argument as well.

\begin{lemma}[coordinate elimination with binary loss]
\label{nf:lem:binaryelimination}
Let $x_0,\ldots,x_{n-1}\in\CC^n$ and $M\in M_n(\CC)$.  There is a
permutation $\pi$ of the coordinates such that, for every $k\le j<n$ and every
$t_0,\ldots,t_{n-1}\in\CC$ with $t_i=0$ for $i\ge k$, the vector
$z=M\sum_i t_ix_i$ satisfies
\begin{equation}\label{nf:eq:binaryelimination}
 |z_{\pi(j)}|\le2^{\,j-k}\sum_{i<k}|z_{\pi(i)}|.
\end{equation}
\end{lemma}
\begin{proof}
For a nonempty set $S$ of row indices, consider the $|S|$ vectors
\[
 \bigl((Mx_i)_r\bigr)_{r\in S}\in\CC^{\,|S|-1},
 \qquad 0\le i<|S|-1 .
\]
They are linearly dependent.  Hence there are coefficients $c_r$, not all
zero, such that
\[
 \sum_{r\in S}c_r(Mx_i)_r=0\qquad(0\le i<|S|-1).
\]
Choose $p\in S$ maximizing $|c_r|$.  For every $t$ supported in indices
$i<|S|-1$, linearity gives $\sum_{r\in S}c_rz_r=0$.  Isolating the $p$-term
and dividing by $|c_p|$ yields
\begin{equation}\label{nf:eq:oneelimination}
 |z_p|\le\sum_{r\in S\setminus\{p\}}|z_r|.
\end{equation}

Start with $S_0=\{0,\ldots,n-1\}$.  Having constructed a nonempty $S_m$,
choose $p_m\in S_m$ satisfying \eqref{nf:eq:oneelimination}, and put
$S_{m+1}=S_m\setminus\{p_m\}$.  Thus $|S_m|=n-m$.  Define
$\pi(j)=p_{\,n-1-j}$.  This is a permutation, and for fixed $j$ the rows
$\pi(i)$ with $i<j$ are exactly the rows in $S_{n-j}$.  Applying
\eqref{nf:eq:oneelimination} with $S=S_{n-1-j}$ shows that, whenever $t$ is
supported below $j$,
\begin{equation}\label{nf:eq:orderedelimination}
 |z_{\pi(j)}|\le\sum_{i<j}|z_{\pi(i)}|.
\end{equation}

Now fix $k$ and $t$ supported below $k$, and write
$A_j=|z_{\pi(j)}|$.  Equation~\eqref{nf:eq:orderedelimination} applies for
every $j\ge k$.  We claim
\[
 A_j\le2^{j-k}\sum_{i<k}A_i .
\]
For $j=k$ this is \eqref{nf:eq:orderedelimination}.  If it holds up to
$j-1$, then writing $Q=\sum_{i<k}A_i$ gives
\[
 A_j\le\sum_{i<j}A_i
 \le Q+\sum_{m=k}^{j-1}2^{m-k}Q
 =2^{j-k}Q .
\]
This is \eqref{nf:eq:binaryelimination}.
\end{proof}

\begin{proposition}[successive minima and mixed-embedding covolume]
\label{nf:prop:mixedcovolume}
Let $d=[F:\QQ]$, and let $\mathcal E_F$ be the standard mixed embedding,
with one real coordinate at each real place and real and imaginary coordinates
at each complex place.  Let $x_0,\ldots,x_{n-1}$ be an $F$-basis of $F^n$, and
let $G_w\in\mathrm{GL}_n(F)$ be given for every infinite place $w$.  Suppose
that $\Lambda\subseteq F^n$, that $L$ is a full lattice in the mixed-embedding
space, and that every $y\in L$ has the form $y=\mathcal E_F(z)$ for some
$z\in\Lambda$.  Let $\lambda_0\le\cdots\le\lambda_{n-1}$ be nonnegative and
assume
\begin{equation}\label{nf:eq:minsoutside}
 z\in\Lambda,\quad z\notin\operatorname{span}_F\{x_i:i<k\}
 \quad\Longrightarrow\quad
 \lambda_k\le\max_{w\mid\infty}\max_r w((G_wz)_r).
\end{equation}
Then
\begin{equation}\label{nf:eq:mixedcovolume}
 \left(\prod_{k=0}^{n-1}
 \frac{\lambda_k}{2n2^n}\right)^d
 \le
 \left(\prod_{w\mid\infty}w(\det G_w)^{m_w}\right)
 \operatorname{covol}(L),
\end{equation}
where $m_w=1$ at a real place and $m_w=2$ at a complex place.
\end{proposition}
\begin{proof}
If some $\lambda_k=0$, the left side is zero and the assertion is immediate.
Assume henceforth that all $\lambda_k$ are positive.

For each $w$, apply Lemma~\ref{nf:lem:binaryelimination} to the embedded
basis $x_i$ and matrix $G_w$.  This gives a row permutation $\pi_w$.  Replacing
$G_w$ by its row permutation does not change the maximum on the right of
\eqref{nf:eq:minsoutside}, and multiplies its determinant by a sign; hence it
does not change $w(\det G_w)$.  We may therefore assume that the elimination
permutation is the identity at every $w$.

Let $\Psi$ be the real block matrix obtained by applying $G_w$ after the mixed
embedding.  At a real place its block is the real $n\times n$ matrix $G_w$.
At a complex place it is the realification of the complex $n\times n$ matrix
$G_w$.  The realification determinant identities give
\begin{equation}\label{nf:eq:realificationdet}
 |\det\Psi|=\prod_{w\mid\infty}w(\det G_w)^{m_w}.
\end{equation}
Indeed, the real determinant is $|\det G_w|$ at a real place, while the
determinant of the realification of a complex matrix is $|\det G_w|^2$.
Moreover, if every real coordinate of $\Psi\mathcal E_F(z)$ at a given place
has absolute value less than $\rho$, then
\begin{equation}\label{nf:eq:realificationloss}
 w((G_wz)_r)<2\rho
\end{equation}
for every $r$: at a real place the bound is immediate, and at a complex place
$|a+ib|\le|a|+|b|$.

Put $c_0=2n2^n$ and give the coordinate indexed by $(p,k)$, where $p$ is a
mixed-embedding coordinate and $0\le k<n$, the radius
$\rho_{p,k}=\lambda_k/c_0$.  Suppose that $y=\mathcal E_F(z)\in L$ satisfies
\begin{equation}\label{nf:eq:mixedbox}
 |(\Psi y)_{p,k}|<\rho_{p,k}\qquad\text{for all }p,k .
\end{equation}
By \eqref{nf:eq:realificationloss}, this implies
\begin{equation}\label{nf:eq:permutedthreshold}
 w((G_wz)_{\pi_w(k)})<\frac{\lambda_k}{n2^n}
\end{equation}
for every $w,k$, where we have temporarily restored the elimination
permutations in the notation.

We claim that $z=0$.  Otherwise expand $z=\sum_i t_ix_i$ in the basis and let
$m$ be the largest index with $t_m\ne0$.  Then
$z\notin\operatorname{span}_F\{x_i:i<m\}$.  Put $r=\lambda_m/(n2^n)$.
Monotonicity and \eqref{nf:eq:permutedthreshold} show that all coordinates
with index $i\le m$ have absolute value less than $r$.  For $j>m$, the
coefficient vector is supported below $m+1$, so
Lemma~\ref{nf:lem:binaryelimination} gives
\[
 |(G_wz)_{\pi_w(j)}|
 \le2^{j-m-1}\sum_{i\le m}|(G_wz)_{\pi_w(i)}|
 <2^n\,n\,r=\lambda_m .
\]
For $j\le m$ the same strict bound follows directly because $r\le\lambda_m$.
Consequently
\[
 \max_{w,r}w((G_wz)_r)<\lambda_m ,
\]
contradicting \eqref{nf:eq:minsoutside} at $k=m$.  Thus the only lattice point
satisfying \eqref{nf:eq:mixedbox} is zero.

Lemma~\ref{nf:lem:latticebox} now yields
\[
 \prod_{p,k}\rho_{p,k}\le|\det\Psi|\operatorname{covol}(L).
\]
There are $d$ mixed-embedding coordinates $p$, so the left side is
$(\prod_k\lambda_k/c_0)^d$.  Substitution of
\eqref{nf:eq:realificationdet} proves \eqref{nf:eq:mixedcovolume}.
\end{proof}

\begin{proposition}[covolume after relaxing finitely many finite places]
\label{nf:prop:finitecovolume}
Let $M$ have full column rank $n$, and suppose that every standard vector
$e_k$ belongs to $\Lambda(M,\Phi)$.  For a finite set $T$ of finite places,
suppose that
\begin{equation}\label{nf:eq:finiteminorinput}
 v\bigl(\det((\Phi_vM)_{\tau})\bigr)\le e^{o_v}
 \qquad(v\in T),
\end{equation}
for every $n$-row selection $\tau$.  Then there is a full lattice $L_T$ in
the mixed-embedding space such that every point of $L_T$ comes from an
element of $\Lambda(M,\Phi)$ and
\begin{equation}\label{nf:eq:finitecovolume}
 \operatorname{covol}(L_T)
 \le\sqrt{|\discr F|}^{\,n}
 \exp\!\left(\sum_{v\in T}o_v\right).
\end{equation}
\end{proposition}
\begin{proof}
For every finite set $T$, define
\[
 \mathcal G_T=\{a\in F^n:\;
 v((\Phi_vMa)_l)\le1\ (v\in T,l),\quad
 v(a_k)\le1\ (v\notin T,k)\}.
\]
The ultrametric inequality shows that $\mathcal G_T$ is an additive group.
Because $\Phi_v$ has $v$-integral entries and $e_k\in\Lambda(M,\Phi)$, we
have $\mathcal O_F^n\subseteq\mathcal G_T\subseteq\Lambda(M,\Phi)$.
Lemma~\ref{nf:lem:conditiondenominator} therefore implies that
$I_T:=[\mathcal G_T:\mathcal O_F^n]$ is finite.  We take
$L_T=\mathcal E_F(\mathcal G_T)$.

For $v\notin T$, the definitions give
\[
 \mathcal G_T\cap\mathcal G_{\{v\}}=\mathcal O_F^n,
 \qquad \mathcal G_T,\mathcal G_{\{v\}}\subseteq
 \mathcal G_{T\cup\{v\}} .
\]
The second isomorphism theorem for abelian groups consequently gives
\begin{equation}\label{nf:eq:indexmultiplication}
 I_TI_{\{v\}}
 =[\mathcal G_T+\mathcal G_{\{v\}}:\mathcal O_F^n]
 \le I_{T\cup\{v\}} .
\end{equation}

We next bound $I_{\{v\}}$.  By Lemma~\ref{nf:lem:maxminor}, choose an
$n$-row minor $B_v$ of $\Phi_vM$ of maximal $v$-adic determinant.  The unit
coefficient row representation shows that the condition at $v$ in
$\mathcal G_{\{v\}}$ is equivalent to $v((B_va)_r)\le1$ for all $r$,
together with integrality outside $v$.  The local determinant-index formula
for an integral nonsingular matrix over a discrete valuation ring, followed
by approximation at the single place $v$, gives
\begin{equation}\label{nf:eq:localindex}
 I_{\{v\}}\ge v(\det B_v)^{-1}\ge e^{-o_v}.
\end{equation}
For completeness, the local formula follows by integral row and column
reduction: permute a largest entry to the upper-left corner, divide the
other entries in its row and column by that pivot, and eliminate them by
unimodular integral operations.  This splits off one diagonal entry and an
$(n-1)\times(n-1)$ block.  Induction identifies the local index with the
inverse valuation of the determinant.  Combining
\eqref{nf:eq:indexmultiplication} and \eqref{nf:eq:localindex}, and inducting
on $T$, yields
\begin{equation}\label{nf:eq:globalindex}
 I_T\ge\exp\!\left(-\sum_{v\in T}o_v\right).
\end{equation}

Finally, the standard covolume formula for the mixed embedding gives
\[
 \operatorname{covol}(\mathcal E_F(\mathcal O_F^n))
 =2^{-r_2(F)n}\sqrt{|\discr F|}^{\,n}
 \le\sqrt{|\discr F|}^{\,n},
\]
where $r_2(F)$ is the number of complex places.  Passing to the superlattice
$\mathcal G_T$ divides the covolume by $I_T$.
Thus \eqref{nf:eq:finitecovolume} follows from
\eqref{nf:eq:globalindex}.
\end{proof}

\begin{theorem}[logarithmic successive-minima sum]
\label{nf:thm:minimasum}
Let $M$ be an $\iota\times n$ matrix of full column rank, and suppose that
the standard vectors $e_k$ form a successive-minima frame for
$\Lambda(M,\Phi)$ in the sense of Proposition~\ref{nf:prop:successiveminima}.
Write
\[
 \mu_k:=\|e_k\|_{M,\infty}.
\]
Let $T$ be a finite set of finite places, and suppose that, for every
$n$-row selection $\tau$,
\begin{equation}\label{nf:eq:allminorbounds}
 v\bigl(\det((\Phi_vM)_\tau)\bigr)\le e^{o_v}
 \quad(v\in T),\qquad
 w\bigl(\det(M_\tau)\bigr)\le e^{o'_w}
 \quad(w\mid\infty).
\end{equation}
Then, with $d=[F:\QQ]$,
\begin{equation}\label{nf:eq:minimasum}
 d\sum_{k=0}^{n-1}\log\mu_k
 \le \sum_{v\in T}o_v+
 \sum_{w\mid\infty}m_wo'_w
 +2d(\operatorname{card}\iota+1)^2\mathfrak K_F .
\end{equation}
\end{theorem}
\begin{proof}
For each infinite place $w$, use Lemma~\ref{nf:lem:maxminor} to choose an
$n$-row selection $\tau_w$ whose minor has maximal $w$-adic absolute value,
and put $G_w=M_{\tau_w}$.  Every row of $M$ is a linear combination of the
rows of $G_w$ with coefficients of $w$-value at most $1$.  The archimedean
triangle inequality therefore gives
\begin{equation}\label{nf:eq:maxminorarch}
 \|z\|_{M,\infty}\le n\max_{w,r}w((G_wz)_r).
\end{equation}
Set $\lambda_k=\mu_k/n$.  These numbers are nonnegative and monotone.  If
$z\in\Lambda(M,\Phi)$ lies outside the span of the first $k$ standard
vectors, the successive-minimum property and \eqref{nf:eq:maxminorarch}
give
\[
 \lambda_k\le\max_{w,r}w((G_wz)_r).
\]
Thus Proposition~\ref{nf:prop:mixedcovolume} applies to the lattice $L_T$
from Proposition~\ref{nf:prop:finitecovolume}.  Writing
$c=2n^22^n$, we obtain
\[
 \left(\frac{\prod_k\mu_k}{c^n}\right)^d
 \le
 \exp\!\left(\sum_{w\mid\infty}m_wo'_w\right)
 \sqrt{|\discr F|}^{\,n}
 \exp\!\left(\sum_{v\in T}o_v\right).
\]
All $\mu_k$ are positive by column independence.  Taking logarithms yields
\begin{equation}\label{nf:eq:rawminimasum}
 d\sum_k\log\mu_k
 \le dn\log c+\frac n2\log|\discr F|
 +\sum_{v\in T}o_v+\sum_{w\mid\infty}m_wo'_w .
\end{equation}

It remains to absorb the first two terms.  The elementary estimate
$\log(2n^22^n)\le2n+1$ and $n\le\operatorname{card}\iota$ give
\[
 n\log c\le2(\operatorname{card}\iota+1)^2.
\]
Also $\log|\discr F|=d\Delta_F$ and
$n/2\le2(\operatorname{card}\iota+1)^2$.  Since
\[
 d\mathfrak K_F=d+d\log d+\log|\discr F|,
\]
these bounds imply
\[
 \frac n2\log|\discr F|+dn\log c
 \le2d(\operatorname{card}\iota+1)^2\mathfrak K_F .
\]
Substitution into \eqref{nf:eq:rawminimasum} proves
\eqref{nf:eq:minimasum}.
\end{proof}

\begin{corollary}[prefix sums for a successive-minima matrix]
\label{nf:cor:prefixminimas}
Let $C$ be the successive-minima matrix constructed for $V$ in
Proposition~\ref{nf:prop:successiveminima}, and let $\mu_k=\|c_k\|_{V,\infty}$.
For every $0\le j\le s$, under the corresponding minor hypotheses for the
first $j$ columns of $VC$,
\[
 d\sum_{k<j}\log\mu_k
 \le\sum_{v\in T}o_v+\sum_{w\mid\infty}m_wo'_w
 +2d(\operatorname{card}\iota+1)^2\mathfrak K_F .
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{nf:thm:minimasum} to the matrix consisting of the first
$j$ columns of $VC$.  Extension of a coefficient vector by zero identifies
its condition lattice with the corresponding subset of
$\Lambda(V,\Phi)$, and its standard vectors are precisely the first $j$
successive-minima columns.
\end{proof}

\begin{proposition}[failure of the small-solution conclusion]
\label{nf:prop:nosmallminima}
Suppose that the small-solution matrix is $V^{\mathsf T}$, that every
distinguished coordinate $x_l$ is nonzero, and that membership in the condition
lattice implies the required finite-place predicate.  Apply
Proposition~\ref{nf:prop:successiveminima} to the normalized matrix
$\widetilde V_{la}:=V_{la}/x_l$, and denote its successive-minima matrix and
minima by $C$ and $\lambda_k$.  Put $L_k=\log\lambda_k$.  If no nonzero
$a\in F^s$ satisfies both the finite-place conditions and
\begin{equation}\label{nf:eq:smallthreshold}
 w\!\left(\frac{(Va)_l}{x_l}\right)\le e^X
 \qquad(w\mid\infty,\ l),
\end{equation}
then $L_k>X$ for every $k$.
\end{proposition}
\begin{proof}
The column $c_k$ is nonzero and belongs to $\Lambda(\widetilde V,\Phi)$.  By
definition of $\lambda_k$,
\[
 w\!\left(\frac{(Vc_k)_l}{x_l}\right)
 =w((\widetilde Vc_k)_l)
 \le\lambda_k=e^{L_k}.
\]
If $L_k\le X$, then $c_k$ is a small solution with threshold $X$, contrary to
the hypothesis.  Hence $X<L_k$.
\end{proof}

\begin{corollary}[local determinant lower bound from no small solution]
\label{nf:cor:nosmalldeterminant}
Under the hypotheses of Proposition~\ref{nf:prop:nosmallminima}, and with the
minor bounds \eqref{nf:eq:allminorbounds} for the first $j$ columns, one has
\begin{equation}\label{nf:eq:nosmalldeterminant}
 djX
 <\sum_{v\in T}o_v+\sum_{w\mid\infty}m_wo'_w
 +2d(\operatorname{card}\iota+1)^2\mathfrak K_F .
\end{equation}
More generally, if the small-solution threshold is $X=J/\kappa$ with
$\kappa>0$, the left side is $djJ/\kappa$.
\end{corollary}
\begin{proof}
Proposition~\ref{nf:prop:nosmallminima} gives $X<L_k$ for every $k<j$.
Thus $djX<d\sum_{k<j}L_k$.  Apply
Corollary~\ref{nf:cor:prefixminimas}.
\end{proof}

\subsection{Two algebraic components of the non-small-solution package}
\label{nf:sec:algebraicconfiguration}

The next two results concern only algebra over a field, or over a commutative
ring after a denominator has been inverted.  They do not construct a
non-small-solution configuration.  Their purpose is to separate two substantial
algebraic steps from the arithmetic existence problem.

\begin{proposition}[triangular factorization by nested minors]
\label{nf:prop:triangularminors}
Let $M=(m_{\ell k})$ be an $I\times n$ matrix over a field $F$, let
$\tau:\{0,\ldots,n-1\}\to I$ be injective, and let $\Delta_j$ be the leading
$j\times j$ minor using rows $\tau(0),\ldots,\tau(j-1)$ and the first $j$
columns.  Assume $\Delta_j\ne0$ for $0\le j\le n$.  There are matrices $Y$ and
$B$ such that
\begin{equation}\label{nf:eq:minorfactor}
 M=YB,\qquad B_{ik}=0\quad(k<i),\qquad
 B_{ii}\Delta_i=\Delta_{i+1}.
\end{equation}
The entries of $Y$ and $B$ are quotients of minors of $M$, with denominator
$\Delta_{i+1}$ or $\Delta_i$ as appropriate; in particular they are represented
by integer polynomials in the entries of $M$ divided by those minors.  The row
$\tau(i)$ of $Y$ is unit lower triangular in the sense that
$Y_{\tau(i),i}=1$ and $Y_{\tau(a),i}=0$ for $a<i$.

Fix an absolute value $v$ on $F$, and suppose that every Cramer numerator for
$Y$ is bounded by the corresponding minor $\Delta_{i+1}$.  Then
$v(Y_{\ell i})\le1$.  Moreover, for a column $k$, put
$X_k=\max_\ell v(m_{\ell k})$.  For every $i$,
\begin{equation}\label{nf:eq:triangularcolumn}
 v(B_{ik})\le2^iX_k,
\end{equation}
and the factor $2^i$ may be omitted at a nonarchimedean place.  Finally, for
any other row section $\tau'$ and any $j$,
\begin{equation}\label{nf:eq:minorcomparison}
 v(\Delta_j(M,\tau'))\le c\,v(\Delta_j),
\end{equation}
where $c=2^{n^2}$ in general and $c=1$ at a nonarchimedean place.
\end{proposition}
\begin{proof}
For each $i$, solve the linear system expressing the first $i+1$ rows selected
by $\tau$ in the first $i+1$ columns, with the coefficient of the new row
normalized to $1$.  Cramer's rule gives a unitriangular column-transformation
matrix $C$ such that the selected rows of $MC$ have zeros above the diagonal.
Write $d_i=\Delta_{i+1}/\Delta_i$ and put
\[
 Y=MC\,\operatorname{diag}(d_0^{-1},\ldots,d_{n-1}^{-1}),\qquad
 B=\operatorname{diag}(d_0,\ldots,d_{n-1})C^{-1}.
\]
The inverse of a unit upper triangular matrix is again unit upper triangular,
so the displayed shape and the diagonal identities follow.  The minor
representations are precisely Cramer's formulas for $C$, together with
multiplication by the diagonal matrices.

The hypothesis on Cramer numerators gives $v(Y_{\ell i})\le1$.  For fixed $k$,
the identity $M=YB$ and unit lower triangularity along $\tau$ give
\[
 B_{ik}=m_{\tau(i),k}-\sum_{a<i}Y_{\tau(i),a}B_{ak}.
\]
Induct on $i$.  At an archimedean place, the induction hypothesis and
$\sum_{a<i}2^a=2^i-1$ prove \eqref{nf:eq:triangularcolumn}.  At a
nonarchimedean place, use the ultrametric inequality instead of adding the
absolute values.

To compare minors, restrict to the first $j$ rows and columns in
\eqref{nf:eq:minorfactor}.  The terms with column index at least $j$ vanish by
triangularity.  Hence
\[
 \Delta_j(M,\tau')=\det(Y_{\tau',j})\prod_{a<j}B_{aa},
 \qquad
 \Delta_j=\det(Y_{\tau,j})\prod_{a<j}B_{aa},
\]
where $Y_{\tau',j}$ denotes the indicated $j\times j$ row section of $Y$.  The
second determinant is $1$.  Every entry of the first has absolute value at most
$1$.  Its determinant therefore has absolute value at most $j!$ by expanding
as a sum of $j!$ products, and at most $1$ at a nonarchimedean place.  Since
$j!\le n^n\le2^{n^2}$, this proves \eqref{nf:eq:minorcomparison}.
\end{proof}

\begin{proposition}[value and tangent relations after frame normalization]
\label{nf:prop:normalizedrelations}
Let $V$ be an $s\times N$ matrix over a field $F$, let $C$ be an $s\times s$
matrix, and let all coordinates of $x\in F^N$ be nonzero.  Define
$\nu=(D_x^{-1}V^{\mathsf T})C$, where $D_x$ is the diagonal matrix with
diagonal $x$.  For relation polynomials $\rho_i$, suppose
\begin{equation}\label{nf:eq:relationframeinput}
 \rho_i(x)=0,\qquad
 \sum_\ell(\partial_\ell\rho_i)(x)V_{b\ell}=0
 \qquad(1\le b\le s).
\end{equation}
Then the normalized value and tangent forms vanish:
\[
 \rho_i(x)=0,\qquad
 \sum_\ell(\partial_\ell\rho_i)(x)\,x_\ell\nu_{\ell a}=0
 \qquad(1\le a\le s).
\]
\end{proposition}
\begin{proof}
By definition of $\nu$,
$x_\ell\nu_{\ell a}=\sum_bV_{b\ell}C_{ba}$.  Substitute this into the tangent
form and interchange the finite sums:
\[
 \sum_\ell(\partial_\ell\rho_i)(x)x_\ell\nu_{\ell a}
 =\sum_b\Bigl(\sum_\ell(\partial_\ell\rho_i)(x)V_{b\ell}\Bigr)C_{ba}.
\]
Every inner sum vanishes by \eqref{nf:eq:relationframeinput}.  The value form
is the first input unchanged.
\end{proof}

\paragraph{A clearing-denominator calculus.}
We now formulate the universal algebraization in intrinsic notation.  Let
$q_1,\ldots,q_m$ be polynomials over $\ZZ$, let $H\ge1$, and put
\[
 \mathfrak D_H=\prod_{a=1}^m q_a^H,\qquad
 \operatorname{Cl}_H^{\mathbf k}(A)
   =A\prod_{a=1}^m q_a^{H-k_a}
 \quad(0\le k_a\le H).
\]
If $c$ denotes fixed coefficient values, $\xi$ denotes values of the remaining
variables, and $E\,\operatorname{ev}_{c,\xi}(\mathfrak D_H)=1$, then
\begin{equation}\label{nf:eq:clearingidentity}
 E\,\operatorname{ev}_{c,\xi}
   \bigl(\operatorname{Cl}_H^{\mathbf k}(A)\bigr)
   \prod_a\operatorname{ev}_{c,\xi}(q_a)^{k_a}
 =\operatorname{ev}_{c,\xi}(A).
\end{equation}
Indeed, after multiplying by $E$, the two products of powers combine to
$\operatorname{ev}_{c,\xi}(\mathfrak D_H)$.  This elementary identity is the
only device needed to turn a finite list of rational expressions into
polynomials uniformly in the coefficient ring.

For a polynomial $A\in\ZZ[X_1,\ldots,X_N]$, write
$\|A\|_1$ for the sum of the absolute values of its coefficients, and say
$A\in\mathfrak P(h)$ if
\begin{equation}\label{nf:eq:polycomplexity}
 \deg A\le h,\qquad \|A\|_1\le2^h.
\end{equation}
Degree and the triangle inequality give
\[
 A\in\mathfrak P(a),\ B\in\mathfrak P(b)
 \Longrightarrow AB\in\mathfrak P(a+b),
\]
with the analogous bound for a product of several factors.  Expansion of an
$n\times n$ determinant, together with $n!\le2^{n^2}$, supplies the same kind
of bound for determinants and adjugates.

\paragraph{Local configuration data.}
For the next theorem, fix $s,r$ and put $N=s+r$.  A finite family of
\emph{shapes} is indexed by $\Phi$.  A shape $\kappa$ consists of a kind in
$\{0,1,2\}$, a bit $\varepsilon_\kappa\in\{0,1\}$ (the real-place marker), an
integer vector $e_\kappa\in\ZZ^N$, and a distinguished coordinate.  Its weight
is
\[
 \varpi_{D,W}(\kappa)=
 \begin{cases}
 0,&\operatorname{kind}(\kappa)=0,\\
 D+2\sum_\ell|e_{\kappa,\ell}|,&\operatorname{kind}(\kappa)=1,\\
 W+\sum_\ell|e_{\kappa,\ell}|,&\operatorname{kind}(\kappa)=2.
 \end{cases}
\]
The discrete part $P$ also specifies integers $\sigma_{jk},G_j,y_j$, coordinate
choices $\pi_j$, a distinguished coordinate $\ell_1$, and a first index $j_1$.
Before defining the field-valued configuration, we dispose of the finite
combinatorial choice of shapes and row orders.

\begin{proposition}[a finite surjective shape atlas]
\label{nf:prop:shapeatlas}
Let $0<s$, $N=s+r\le K$, and $(K+1)^K\le W$.  There is a finite set $\Phi$,
together with maps assigning to every $f\in\Phi$ a shape $\kappa_f$ of exponent
bound $W$ and row equivalences
$\tau_{f,j}:\{0,\ldots,N-1\}\simeq\{1,\ldots,N\}$ $(0\le j\le s)$, such that
\[
 |\Phi|\le(W+2)^{4K}
\]
and every pair consisting of a shape of exponent bound $W$ and a family of
$s+1$ row equivalences occurs as $(\kappa_f,(\tau_{f,j})_j)$.
\end{proposition}
\begin{proof}
We first use the raw finite set
\[
 \mathscr C=\{0,1,2\}\times\{0,1\}\times
 \{-W,\ldots,W\}^N\times\{1,\ldots,N\}\times(S_N)^{s+1}.
\]
Its cardinality is
\begin{equation}\label{nf:eq:rawshapecardinal}
 |\mathscr C|=6N(2W+1)^N(N!)^{s+1}.
\end{equation}
A raw tuple is mapped to a shape by retaining its bit, distinguished coordinate,
and permutations, and by using its displayed exponent vector with the following
two corrections: for kind $0$, replace the exponent vector by $0$; for kind $1$,
if the exponent at the distinguished coordinate is $0$, change the kind to $2$.
This gives a valid shape in all cases.  Conversely, given a valid shape, encode
each integer $e_\ell$ by $e_\ell+W$ and retain its kind unless it is the kind-$2$
shape just described, in which case choose kind $1$ in the raw tuple.  Thus the
map is surjective onto all required shape--permutation pairs.

It remains to bound \eqref{nf:eq:rawshapecardinal}.  Put $A=W+2$.  If $K=1$,
then $s=1,r=0$ and the desired inequality is
$6(2W+1)\le(W+2)^4$, which follows from $W\ge2$.  Now suppose $K\ge2$.  The
hypothesis gives
\[
 N!\le K^K\le(K+1)^K\le A,\qquad 2^K\le A .
\]
Therefore
\[
 (2W+1)^N\le(2A)^K=2^KA^K\le A^{K+1},
 \qquad (N!)^{s+1}\le A^{K+1}.
\]
An elementary induction on $K\ge2$ gives $6K\le4^{2K-2}$; since
$4\le2^K\le A$, this yields $6N\le6K\le A^{2K-2}$.  Multiplication of the
three estimates gives
\[
 |\mathscr C|\le A^{(2K-2)+(K+1)+(K+1)}=A^{4K}.
\]
Take $\Phi=\mathscr C$ with the maps constructed above.
\end{proof}

\begin{proposition}[place-wise floor normalization]
\label{nf:prop:floorshape}
Let $v$ be an absolute value on a field $F$, and let $x_\ell,u\in F^\times$.
Suppose $t=-\log v(u)>0$ and
$|\log v(x_\ell)|\le Wt$ for every $\ell$.  Define
\begin{equation}\label{nf:eq:floorexponents}
 e_\ell=\left\lfloor\frac{-\log v(x_\ell)}{t}\right\rfloor .
\end{equation}
Then $|e_\ell|\le W$ and
\begin{equation}\label{nf:eq:floorlocalbounds}
 v(x_\ell u^{-e_\ell})\le1,
 \qquad v(u^{e_\ell+1}/x_\ell)\le1 .
\end{equation}
\end{proposition}
\begin{proof}
Write $a_\ell=-\log v(x_\ell)$.  The floor definition gives
$e_\ell t\le a_\ell<(e_\ell+1)t$, and $|a_\ell|\le Wt$ gives $|e_\ell|\le W$.
Taking logarithms of the two quantities in \eqref{nf:eq:floorlocalbounds}
gives respectively
$a_\ell-e_\ell t\ge0$ and $-a_\ell+(e_\ell+1)t>0$.  This proves both bounds.
No rounding convention at an endpoint is used: the strict upper floor
inequality is sufficient for the second display.
\end{proof}

For $0\le j\le s$, $M_j$ is the $N\times N$ frame whose first $\min(j,s)$
columns are the columns of a given matrix $\nu$ and whose remaining columns are
the coordinate columns selected by $\pi_j$.

A \emph{local configuration} $(P,z)$ over a commutative ring consists of
\[
 x_\ell,\ \nu_{\ell a},\ u_0,u_1,\ v_0=1,v_1,\
 u'_{f\ell},t_{f\ell},\
 y^{(j,f)}_{\ell i},y^{(j,f)}_{0i},\
 b^{(j,f)}_{ik},\ \beta^{(j,f)}_0,\beta^{(j,f)}_1 .
\]
Here $b^{(j,f)}$ is upper triangular, and $y^{(j,f)}_{0i}=0$ unless the shape
$f$ has kind $1$.  Write $u_f=u_{\varepsilon_f}$, $v_f=v_{\varepsilon_f}$, and
$e_{f\ell}$ for the exponent vector of the shape $f$.  The configuration
identities are
\begin{align}
 x_\ell u_f^{(-e_{f\ell})_+}
   &=u_f^{(e_{f\ell})_+}u'_{f\ell},&
 t_{f\ell}u'_{f\ell}
   &=u_f^{\mathbf 1_{\operatorname{kind}(f)=2}},
 \label{nf:eq:configlocal}\\
 u_fv_f^{\sigma_{jk}}(M_j)_{\ell k}
   &=\sum_i\bigl(u_fy^{(j,f)}_{\ell i}
      +e_{f\ell}y^{(j,f)}_{0i}\bigr)b^{(j,f)}_{ik},
 \label{nf:eq:configframe}\\
 \beta^{(j,f)}_0
   &=x_{\ell_1}^{e+\mathbf 1_{e_{f\ell_1}\ge0}t},
 \label{nf:eq:configbeta0}\\
 \beta^{(j,f)}_1u_f^{\varpi_{D,W}(f)}v_f^{G_j}
   &=\Bigl(\prod_\ell x_\ell\Bigr)^D
     \Bigl(\prod_{i\ge j}b^{(j,f)}_{ii}\Bigr)^{T-2y_j-1}.
 \label{nf:eq:configbeta1}
\end{align}
Negative powers in these formulas are to be read through the equivalent
positive-power equation displayed; no inverse is assumed in the commutative
ring direction.  Finally, for relation polynomials $\rho_i(x)$, define the
value and tangent forms
\begin{equation}\label{nf:eq:configrelations}
 \mathcal R_{i,\mathrm{val}}=\rho_i(x),\qquad
 \mathcal R_{i,a}=\sum_\ell
   (\partial_\ell\rho_i)(x)\,x_\ell\nu_{\ell a}.
\end{equation}

\begin{theorem}[universal algebraization of local configurations]
\label{nf:thm:universalalgebraization}
Assume the discrete size bounds used above, with
$N,D,W,T,e,t,|\Phi|\le g$, and assume that the relation polynomials, after
specialization of their coefficient variables, lie in $\mathfrak P(g)$.  There is a finite set $\mathfrak X$ of raw variables,
with
\begin{equation}\label{nf:eq:rawvariablebound}
 |\mathfrak X|\le(|\Phi|+1)(N+2)^3,
\end{equation}
and there are integer polynomials
\[
 \mathfrak D,\quad \mathfrak Z_{jfi},\quad
 \mathfrak B_{jf},\quad \mathfrak R_{ia}
\]
in the coefficient variables and $\mathfrak X$, all lying in
$\mathfrak P((g+2)^{20})$, with the following two properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item \textbf{Polynomial-to-configuration direction.}  Over every commutative
ring $R$, for coefficient values $c$, raw values $\xi$, and $E$ satisfying
$\operatorname{ev}_{c,\xi}(\mathfrak D)E=1$, the formulas
$z=E\,\operatorname{ev}_{c,\xi}(\mathfrak Z)$ and analogous formulas for
$u',t,y,b,\beta$ define a local configuration satisfying
\eqref{nf:eq:configlocal}--\eqref{nf:eq:configbeta1}.  The value and tangent
forms \eqref{nf:eq:configrelations} are
$\operatorname{ev}_{c,\xi}(\mathfrak R_{ia})$.  Every entry of the resulting
configuration has the form $E\,\operatorname{ev}_{c,\xi}(A)$ for some
$A\in\mathfrak P((g+2)^{20})$.  The distinguished nonzero factors
$x_\ell,u_\varepsilon,v_\varepsilon,\det M_j,b^{(j,f)}_{ii}$ and the relation
Jacobian, as well as their inverses, have such representations.
\item \textbf{Configuration-to-polynomial direction.}  Over a field, suppose a
local configuration satisfies
\eqref{nf:eq:configlocal}--\eqref{nf:eq:configbeta1}, and that all the
distinguished factors just listed, including the relation Jacobian, are
nonzero.  Evaluate the raw variables at $x,\nu,u,v$, the upper triangular
entries $b$, and the kind-$1$ entries $y_{0i}$.  Then
$\operatorname{ev}(\mathfrak D)\ne0$, and division of the evaluated
polynomials $\mathfrak Z$ and $\mathfrak B$ by $\operatorname{ev}(\mathfrak D)$
recovers every entry of the original configuration.  The evaluated polynomials
$\mathfrak R$ equal \eqref{nf:eq:configrelations} exactly.
\end{enumerate}
\end{theorem}
\begin{proof}
The raw variables are precisely the entries listed in part (b).  Their number
is
\[
 N+Ns+3+(s+1)|\Phi|N^2+(s+1)|\Phi|N
 \le(|\Phi|+1)(N+2)^3,
\]
which proves \eqref{nf:eq:rawvariablebound}.

Use as clearing factors $q_a$ the polynomials representing
$x_\ell,u_0,u_1,v_1$, the determinants $\det M_j$, the diagonal entries
$b^{(j,f)}_{ii}$, and the relation Jacobian.  Fix $H=3(g+2)^2$ and
$\mathfrak D=\mathfrak D_H$.  We define the remaining polynomials by the
following formulas, suppressing the common operator
$\operatorname{Cl}_H^{\mathbf k}$ until the exponent vector is specified.

For \eqref{nf:eq:configlocal}, take
\[
 U'_{f\ell}=X_\ell U_f^{(-e_{f\ell})_+},\qquad
 k_U=(e_{f\ell})_+,
\]
and
\[
 T'_{f\ell}=U_f^{\mathbf 1_{\operatorname{kind}(f)=2}+(e_{f\ell})_+},
 \qquad k_X=1,\quad k_U=(-e_{f\ell})_+ .
\]
Equation \eqref{nf:eq:clearingidentity} shows that multiplication by $E$
produces respectively $u'_{f\ell}$ and $t_{f\ell}$ in any previously given
configuration; conversely, defining them by these formulas forces the two
identities in \eqref{nf:eq:configlocal}.

For the nontrivial tangent entries, let $\mathscr M_{jf}$ be the polynomial
matrix with entries
$U_fV_f^{\sigma_{jk}}(M_j)_{\ell k}$, and let $\mathscr B_{jf}$ be the raw upper
triangular matrix.  Define
\begin{equation}\label{nf:eq:universaladjugate}
 \mathscr Y_{jf\ell i}
 =(\mathscr M_{jf}\operatorname{adj}(\mathscr B_{jf}))_{\ell i}
 -e_{f\ell}Y_{0i}\det\mathscr B_{jf}.
\end{equation}
Clear the denominator $U_f\prod_h(\mathscr B_{jf})_{hh}$; that is, use exponent
$1$ at $U_f$ and at each diagonal factor.  In a given configuration, the frame
identity \eqref{nf:eq:configframe} says
$\mathscr M_{jf}=A_{jf}\mathscr B_{jf}$, where
$(A_{jf})_{\ell i}=u_fy_{\ell i}+e_{f\ell}y_{0i}$.  Consequently
\begin{align*}
 \operatorname{ev}(\mathscr Y_{jf\ell i})
 &=\bigl(A_{jf}\mathscr B_{jf}
      \operatorname{adj}(\mathscr B_{jf})\bigr)_{\ell i}
   -e_{f\ell}y_{0i}\det\mathscr B_{jf}\\
 &=u_f\det(\mathscr B_{jf})\,y_{\ell i}.
\end{align*}
Since $\mathscr B_{jf}$ is upper triangular, its determinant is the product of
its diagonal entries.  Thus the clearing identity recovers $y_{\ell i}$.
Conversely, defining $y_{\ell i}$ by these cleared polynomials and multiplying
by $\mathscr B_{jf}$ gives \eqref{nf:eq:configframe} by the same adjugate
identity, now without dividing by anything.

The polynomials for $b_{ik}$ are the raw upper triangular variables.  For the
remaining scalar data, use
\[
 B_{0f}=X_{\ell_1}^{e+\mathbf 1_{e_{f\ell_1}\ge0}t}
\]
with no denominator, and
\[
 B_{1jf}=\Bigl(\prod_\ell X_\ell\Bigr)^D
   \Bigl(\prod_{i\ge j}(\mathscr B_{jf})_{ii}\Bigr)^{T-2y_j-1},
 \qquad k_U=\varpi_{D,W}(f),\quad k_V=G_j.
\]
Clearing these gives \eqref{nf:eq:configbeta0} and
\eqref{nf:eq:configbeta1}.  The relation polynomials are obtained by
substituting the raw $X_\ell$ into $\rho_i$ and into
$\sum_\ell\partial_\ell\rho_i\,X_\ell N_{\ell a}$.  Evaluation commutes with
polynomial differentiation, so this proves the assertion about
\eqref{nf:eq:configrelations}.

If a raw distinguished factor is $q$, then $q=E\operatorname{ev}(\mathfrak Dq)$
and $q^{-1}=E\operatorname{ev}(\mathfrak D/q)$ in the field direction, because
$q^H$ occurs in $\mathfrak D$.  The same formulas over a commutative ring prove
the claimed representations of the factors and their specified inverses.  This
establishes both directions.

It remains to justify the common complexity bound.  Under the hypotheses,
$|e_{f\ell}|\le W\le g$ and
$\varpi_{D,W}(f)\le3g^2+2g+1$.  A monomial or an entry of $\mathscr M_{jf}$ or
$\mathscr B_{jf}$ lies in $\mathfrak P(O(g^2))$, with an absolute constant
independent of all the data.  Determinant and adjugate expansion of an
$N\times N$ matrix adds at most a factor $N$ to the degree and $N^2$ to the
binary logarithm of the coefficient sum.  Hence all uncleared numerators above,
including \eqref{nf:eq:universaladjugate} and the tangent relation polynomials,
lie in $\mathfrak P((g+2)^4)$ after harmless enlargement.  The number of
clearing factors is at most $(g+2)^4$: the only shape-dependent block has
$(s+1)|\Phi|N$ diagonal entries, and all other blocks have smaller order.  Each
factor itself lies in $\mathfrak P(H)$.  Clearing multiplies by at most
$(g+2)^4H$ such factors, so the product rule gives a bound of order
$(g+2)^4H^2\le9(g+2)^8$ for every cleared polynomial.  Enlarging this to
$(g+2)^{20}$ proves the displayed uniform bound.
\end{proof}

\begin{remark}[the exact scope of algebraization]
Theorem~\ref{nf:thm:universalalgebraization} is an equivalence of algebraic
presentations, not an existence theorem for $z$.  In particular, it supplies
neither the non-small-solution configuration nor the auxiliary polynomial $Q$
used later in Witt coordinates.  It does, however, remove the need to treat
the denominators and adjugate identities as unwritten formal machinery.
\end{remark}

\begin{theorem}[universal coefficient model and saturation]
\label{nf:thm:universalcoefficientmodel}
Assume the size and complexity hypotheses of
Theorem~\ref{nf:thm:universalalgebraization}, and fix coefficient values
$c\in k^\gamma$ in a field $k$.  Put
\[
 I_c:=\{q\in\ZZ[C_\gamma]:q(c)=0\},\qquad
 A_c:=\ZZ[C_\gamma]/I_c .
\]
With $\mathfrak X$ and $\mathfrak D$ as in that theorem, introduce one further
variable $E$ and define the finite-type ring
\begin{equation}\label{nf:eq:universalcoefficientring}
 \mathcal U_c:=A_c[\mathfrak X,E]/(\mathfrak D E-1).
\end{equation}
Then the following hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item The ideal $I_c$ is prime and saturated in the strong sense that
$f q\in I_c$ and $f\notin I_c$ imply $q\in I_c$.  The ring $A_c$ is a domain,
and its fraction field is a subfield of $k$.
\item For every commutative ring $R$, a ring homomorphism
$\mathcal U_c\to R$ is exactly a coefficient assignment $\bar c$ annihilating
$I_c$, a raw assignment $\xi$, and an element $E_R$ satisfying
\[
 \operatorname{ev}_{\bar c,\xi}(\mathfrak D)E_R=1 .
\]
Such a homomorphism determines a local configuration over $R$ satisfying
\eqref{nf:eq:configlocal}--\eqref{nf:eq:configbeta1}; the regular functions
$\mathfrak R_{ia}$ on $\mathcal U_c$ evaluate to its value and tangent forms.
All polynomial and raw-variable bounds are unchanged from
\eqref{nf:eq:rawvariablebound} and
Theorem~\ref{nf:thm:universalalgebraization}.
\item Conversely, every field-valued configuration with coefficient values
$c$ and with all distinguished factors nonzero determines a homomorphism
$\mathcal U_c\to k$ which recovers every configuration entry by the universal
polynomial formulas.  If the configuration is the one supplied by
Theorem~\ref{nf:thm:nonsmallconfiguration}, then
Proposition~\ref{nf:prop:configurationheights} gives the common height bound
$G(g)J$ for every raw entry and every local configuration factor; no height
bound for $\beta$ is added here.
\end{enumerate}
\end{theorem}
\begin{proof}
Evaluation at $c$ is a ring homomorphism from $\ZZ[C_\gamma]$ to the field
$k$, and $I_c$ is its kernel.  Hence $A_c$ embeds in $k$, which proves that it
is a domain and identifies its fraction field with a subfield of $k$.  If
$f q\in I_c$ but $f\notin I_c$, then $f(c)q(c)=0$ and $f(c)\ne0$, so
$q(c)=0$.  This is part (a).

For (b), a homomorphism from $A_c$ is precisely a coefficient assignment
annihilating every polynomial in $I_c$.  Adjoining $\mathfrak X$ and $E$ and
then quotienting by $\mathfrak D E-1$ adds exactly the displayed raw data and
clearing equation.  Apply the polynomial-to-configuration direction of
Theorem~\ref{nf:thm:universalalgebraization} to these data.  Its formulas
define every remaining configuration entry, and its identification of
$\operatorname{ev}(\mathfrak R_{ia})$ with
\eqref{nf:eq:configrelations} proves the assertion about value and tangent
forms.  Passing to the quotients by $I_c$ and $\mathfrak D E-1$ does not
change the degrees, coefficient weights, or number of raw variables.

For (c), use the configuration-to-polynomial direction of the same theorem.
The raw values and $E=\operatorname{ev}(\mathfrak D)^{-1}$ define the required
homomorphism, since the fixed coefficient assignment annihilates $I_c$.  The
universal formulas recover all entries exactly.  The final height assertion
is a direct quotation of the already proved arithmetic input and output of
Proposition~\ref{nf:prop:configurationheights}; the determinant factors are
treated only by their global logarithmic identities.
\end{proof}

\begin{definition}[weighted logarithmic determinant]
\label{nf:def:logdet}
For a family $\beta_f\in F^\times$ and place-wise choices $a(w)$ and $b(v)$,
put
\[
 \operatorname{LogDet}(\beta;a,b):=
 -\sum_{w\mid\infty}m_w\log w(\beta_{a(w)})
 -\sum_v\log v(\beta_{b(v)}).
\]
The second sum is finite because $\beta_f$ takes only finitely many values,
each having finite support.  This is the notation used in
\eqref{nf:eq:configurationdetlowerbound}; no logarithm of a possibly zero
entry occurs.
\end{definition}

\begin{lemma}[absolute logarithms and total height]
\label{nf:lem:absoluteheightidentity}
For $z\in F^\times$,
\begin{equation}\label{nf:eq:absoluteheightidentity}
 \sum_{w\mid\infty}m_w|\log w(z)|
 +\sum_{v\in\places_f}|\log v(z)|
 =2[F:\QQ]h(z).
\end{equation}
Consequently, for nonzero coordinates $x_\ell$,
\[
 \sum_{w\mid\infty}m_w\sum_\ell|\log w(x_\ell)|
 +\sum_{v\in\places_f}\sum_\ell|\log v(x_\ell)|
 =2[F:\QQ]\sum_\ell h(x_\ell).
\]
\end{lemma}
\begin{proof}
Use $|\log w(z)|=\log_+w(z)+\log_+w(z^{-1})$ and the analogous identity at
finite places.  The finite sums are finite by the support theorem for a
nonzero principal fractional ideal.  The two sums for $z$ and $z^{-1}$ are
equal because $h(z^{-1})=h(z)$.  This gives the first identity.  Apply it to
each coordinate and interchange the finite sums for the second.
\end{proof}

\begin{proposition}[quantitative reduced-basis transference; classical input]
\label{nf:prop:reducedbasistransference}
Let $\Lambda$ be a full-rank lattice in a $d$-dimensional Euclidean space.
Suppose that every nonzero vector $y$ in the dual lattice $\Lambda^\vee$
satisfies $\|y\|\ge\rho^{-1}$, where $\rho>0$.  Then $\Lambda$ has a basis
whose Gram--Schmidt vectors $b_i^*$ satisfy $\|b_i^*\|\le d\rho$.
Consequently, for every point $x$ of the ambient space there is $u\in\Lambda$
with
\begin{equation}\label{nf:eq:quantitativecovering}
 \|x-u\|\le\frac{d\sqrt d\,\rho}{2}.
\end{equation}
\end{proposition}
\begin{proof}
The first assertion is the quantitative transference form of lattice basis
reduction; we use it as a classical external input, together with the LLL
reduction algorithm \cite{BabaiNearest,BanaszczykTransference}.  We do not
claim to reprove basis reduction here.  The covering assertion is then
self-contained nearest-plane rounding.  Write
$x=\sum_i\xi_ib_i^*+x_{\mathrm{orth}}$ in the orthogonal Gram--Schmidt
coordinates.  Starting with the last coordinate and working downwards,
replace $\xi_i$ by its nearest integer, adjusting the earlier coordinates by
the size-reduced upper-triangular change of basis.  The rounding error in
coordinate $i$ has absolute value at most $\|b_i^*\|/2$, and these errors
are orthogonal.  Hence
\[
 \|x-u\|^2\le\frac14\sum_i\|b_i^*\|^2
 \le\frac{d^3\rho^2}{4},
\]
which is \eqref{nf:eq:quantitativecovering}.
\end{proof}

\begin{lemma}[mixed-ideal approximation]
\label{nf:lem:mixedidealapprox}
Put $d=[F:\QQ]$ and $C_F=2d^2e^{\Delta_F}$.  Let $I$ be a nonzero
fractional ideal and let $N_w>0$ be parameters at the infinite places such
that
\[
 N(I)\le\prod_{w\mid\infty}N_w^{m_w}.
\]
For every point $X$ of the mixed-embedding space there is $a\in I$ with
$\|X-\iota(a)\|_w\le C_FN_w$ at every $w$.  Moreover, there is a nonzero
$a\in I$ satisfying
\begin{equation}\label{nf:eq:mixedidealtwo-sided}
 C_FN_w\le w(a)\le3C_FN_w\qquad(w\mid\infty).
\end{equation}
\end{lemma}
\begin{proof}
After scaling the coordinate at $w$ by $N_w^{-1}$, let $\Lambda$ be the
resulting full-rank lattice.  Its dual is obtained by applying the inverse
scaling to the trace-dual fractional ideal $I^\vee$.  If $y$ is a nonzero
dual vector and $\eta\in I^\vee$ is its algebraic representative, the
arithmetic--geometric mean inequality gives
\[
 \|y\|\ge\sqrt d\,\Bigl(N(I^\vee)
 \prod_wN_w^{m_w}\Bigr)^{1/d}.
\]
The covolume formula for the trace dual is
$N(I^\vee)=N(I)^{-1}|D_F|^{-1/2}$.  Thus the assumed product inequality
yields
\[
 \|y\|\ge\sqrt d\,\bigl(N(I)^{-1}|D_F|^{-1/2}
 \prod_wN_w^{m_w}\bigr)^{1/d}
 \ge\sqrt d\,|D_F|^{-1/(2d)}
 =\sqrt d\,e^{-\Delta_F/2}.
\]
Proposition~\ref{nf:prop:reducedbasistransference}, with
$\rho=e^{\Delta_F/2}/\sqrt d$, therefore gives a lattice point within
\[
 \frac{d\sqrt d\,\rho}{2}=\frac{d e^{\Delta_F/2}}2\le C_F
\]
of the scaled image of $X$.  Undoing the diagonal scaling proves the first
assertion.  This covering argument, rather than a direct application of
Minkowski's theorem to a translated box, is essential: Minkowski's theorem
at the origin alone does not control the covering radius.

For the second assertion, choose $X$ with $\|X\|_w=2C_FN_w$ at every place
and apply the first assertion.  The triangle inequality gives
\eqref{nf:eq:mixedidealtwo-sided}; the lower bound also shows $a\ne0$.
\end{proof}

\begin{lemma}[the integral cancellation element]
\label{nf:lem:integralcancellationelement}
Let $g\in\mathcal O_F$ be nonzero and suppose $X\ge2\mathfrak K_F$.  There
is $a_0\in\mathcal O_F$ such that
\begin{equation}\label{nf:eq:integralcancellationelement}
 \lambda_F(a_0)\le X+1,\qquad X-1\le\nu_F(1+a_0g).
\end{equation}
In particular, this proves the arithmetic construction formerly isolated as
the $a_0$-interface; it is not an additional hypothesis.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{nf:lem:mixedidealapprox} to the principal fractional ideal
$I=(g)$, with $N_w=w(g)$ and with the mixed-space point whose coordinate at
$w$ is the real scalar $e^Xw(g)$.  The norm condition is an equality because
\[
 N(I)=|N_{F/\QQ}(g)|=\prod_ww(g)^{m_w}.
\]
We obtain $a_0\in\mathcal O_F$ satisfying, at every infinite place,
\begin{equation}\label{nf:eq:cancellationlocalapprox}
 |e^Xw(g)-w(a_0g)|\le C_Fw(g).
\end{equation}
Now $\log(3C_F)=\log6+2\log d+\Delta_F\le2\mathfrak K_F\le X$, so
$3C_F\le e^X$.  Dividing \eqref{nf:eq:cancellationlocalapprox} by $w(g)$
gives
\[
 w(a_0)\le e^X+C_F\le\frac43e^X\le e^{X+1},
\]
which proves the house bound.  On the other hand,
\[
 w(1+a_0g)\ge1+(e^X-C_F)w(g)
 \ge\frac{e^X}{2}w(g).
\]
Taking the product with multiplicities $m_w$ and using
$|N_{F/\QQ}(g)|\ge1$ gives
\[
 |N_{F/\QQ}(1+a_0g)|
 \ge\Bigl(\frac{e^X}{2}\Bigr)^d|N_{F/\QQ}(g)|
 \ge\Bigl(\frac{e^X}{2}\Bigr)^d .
\]
Consequently $\nu_F(1+a_0g)\ge X-\log2>X-1$, proving
\eqref{nf:eq:integralcancellationelement}.
\end{proof}

\begin{lemma}[finite-support normalizer]
\label{nf:lem:finitenormalizer}
Let $n_v\ge0$ be finitely supported, and assume that for every finite place
$v$ either $n_v=0$ or $L_v:=\log N(v)\le n_v$.  For every integer $W\ge1$
there are a nonzero $U\in\mathcal O_F$ and a finite set $S_0$ such that
\begin{equation}\label{nf:eq:finitenormalizerheight}
 h(U)\le\frac{3\sum_vn_v}{[F:\QQ]}+2\mathfrak K_F,
\end{equation}
and the following properties hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item If $v\in S_0$, then $v(U)<1$ and $n_v\le W(-\log v(U))$.
\item If $v\notin S_0$, then either $n_v=0$, or
$v(U)=N(v)^{-1}$ and $n_v\le WL_v$.
\item The exceptional places satisfy
\begin{equation}\label{nf:eq:finitenormalizerexception}
 \sum_{v\in S_0}-\log v(U)\le\frac{2\sum_vn_v}{W}.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
If the support is empty, take $U=1$ and $S_0=\varnothing$.  Otherwise let
$T$ be the support and define
\[
 k_v=\left\lceil\frac{n_v}{WL_v}\right\rceil\qquad(v\in T).
\]
For every $v\in T$, choose $a_v$ of order exactly $k_v$ at $v$.  The Chinese
remainder theorem gives $y\in\mathcal O_F$ congruent to $a_v$ modulo
$\mathfrak p_v^{k_v+1}$.  Put
\[
 J=\prod_{v\in T}\mathfrak p_v^{k_v+1},\qquad
 R=N(J)^{1/[F:\QQ]}.
\]
Apply Lemma~\ref{nf:lem:mixedidealapprox} to $J$, with all archimedean
parameters equal to $R$, and to the mixed embedding of $y$.  Subtracting the
resulting element of $J$ from $y$ gives $U$ of order exactly $k_v$ at every
$v\in T$, and $w(U)\le C_FR$ at every infinite place.

The three elementary estimates for $k_v$ are
\begin{equation}\label{nf:eq:ceilingthree}
 n_v\le Wk_vL_v,\qquad
 (k_v+1)L_v\le3n_v,\qquad
 k_vL_v\le\frac{2n_v}{W}\quad(k_v\ge2).
\end{equation}
Indeed, the first is the ceiling inequality; the second follows from
$k_vL_v<n_v/W+L_v$, $W\ge1$, and $L_v\le n_v$; and if $k_v\ge2$, then
$k_v-1<n_v/(WL_v)$ implies $k_v\le2n_v/(WL_v)$.  Consequently
$\log N(J)\le3\sum_vn_v$.  Since $\log C_F\le2\mathfrak K_F$, the
archimedean bound on $U$ proves \eqref{nf:eq:finitenormalizerheight}.

Take $S_0=\{v\in T:k_v\ge2\}$.  The exact order formula gives
$-\log v(U)=k_vL_v$ on $T$.  Parts (a) and (b), and also
\eqref{nf:eq:finitenormalizerexception}, are now the first and third
estimates in \eqref{nf:eq:ceilingthree}.
\end{proof}

\begin{lemma}[archimedean normalizer]
\label{nf:lem:archnormalizer}
For nonnegative numbers $n_w$ indexed by the infinite places, there is
$t\in F^\times$ such that
\begin{equation}\label{nf:eq:archnormalizerheight}
 h(t)\le\frac{\sum_{w\mid\infty}m_wn_w}{[F:\QQ]}+4\mathfrak K_F
\end{equation}
and, at every infinite place,
\begin{equation}\label{nf:eq:archnormalizerlocal}
 n_w+1\le-\log w(t)\le n_w+3.
\end{equation}
\end{lemma}
\begin{proof}
Put $d=[F:\QQ]$ and $M=d^{-1}\sum_wm_wn_w$.  Apply the second part of
Lemma~\ref{nf:lem:mixedidealapprox} with $I=(1)$ and
$N_w=e^{M-n_w}$; the product condition is an equality by the definition of
$M$.  We obtain a nonzero algebraic integer $a$ with
\[
 C_Fe^{M-n_w}\le w(a)\le3C_Fe^{M-n_w}.
\]
Let $q=\lceil3C_Fe^{M+1}\rceil$ and $t=a/q$.  Then
$w(a)\le q$ for every $w$, and the standard projective-height calculation
for $(a:q)$ gives $h(t)\le\log q$.  The ceiling bounds yield
\[
 \log3+\log C_F+M+1\le\log q
 \le\log4+\log C_F+M+1.
\]
Combining these with the two bounds for $w(a)$ proves
\eqref{nf:eq:archnormalizerlocal}, since $3\log2+1<3$.  Finally
$\log4+\log C_F+1\le4\mathfrak K_F$, which gives
\eqref{nf:eq:archnormalizerheight}.
\end{proof}

\begin{lemma}[finite-place shape trichotomy]
\label{nf:lem:finiteplacestrichotomy}
Let $x_\ell\in F^\times$ and let $u\in F^\times$ satisfy $v(u)\le1$ at a finite
place $v$.  Fix $W,D$.  There is a shape $\kappa_v$ of exponent bound $W$,
with $\kappa_v.kind=0$ outside the support of $x$ and the exceptional
normalization set, such that
\begin{equation}\label{nf:eq:finitekindlocal}
 v(x_\ell u^{-\kappa_v.e_\ell})\le1,\qquad
 v(u^{\kappa_v.e_\ell+\mathbf 1_{kind=2}}/x_\ell)\le1 .
\end{equation}
Moreover, writing $A_v=\sum_\ell|\log v(x_\ell)|$ and
$P_W=-\log v(\operatorname{primorial}(W))$,
\begin{equation}\label{nf:eq:finitekindweight}
\begin{aligned}
 \varpi_{D,W}(\kappa_v)(-\log v(u))
 \le{}&\mathbf 1_{kind=1}(D+1)(-\log v(u))\\
 &+\mathbf 1_{v\in S'}(N+1)W(-\log v(u))
 +2A_v+WP_W .
\end{aligned}
\end{equation}
If $A_v=0$ outside $S'$, the kind-$0$ shape has weight zero.
\end{lemma}
\begin{proof}
If $A_v=0$, every $v(x_\ell)=1$.  Choose kind $0$ and all exponents zero; both
local bounds and the weight assertion are immediate.

Suppose now that $v$ is not one of the exceptional places and that $A_v\ne0$.
The discrete valuation identity gives
$-\log v(x_\ell)=e_\ell L$, where $L=\log N(v)$ and $e_\ell$ is the additive
order.  Thus $A_v=(\sum_\ell|e_\ell|)L$, and the hypothesis $A_v\le WL$ gives
$|e_\ell|\le W$.  If $v(u)=N(v)^{-1}$, then $-\log v(u)=L$.  When
$v(\operatorname{primorial}(W))=1$, choose kind $1$ and a distinguished
coordinate with $e_\ell\ne0$.  Every nonzero exponent has absolute value at
most $W$, so it is a unit at $v$; otherwise its prime divisor would divide the
primorial.  The two local bounds follow from
$-\log v(x_\ell u^{-e_\ell})=0$ and the nonnegativity of the next exponent.
The weight formula is
\[
 \varpi_{D,W}(\kappa_v)=D+2\sum_\ell|e_\ell|,
\]
which gives at most the $(D+1)L+2A_v$ term.  If the primorial is not a unit,
choose kind $2$.  Its weight is $W+\sum_\ell|e_\ell|$, and the elementary
bound $L\le P_W$ gives the remaining $WP_W$ term.

At an exceptional place in $S'$, choose exponents by the floor formula of
Proposition~\ref{nf:prop:floorshape}.  Kind $2$ gives
$\varpi_{D,W}\le(N+1)W$, and hence the exceptional term in
\eqref{nf:eq:finitekindweight}.  These cases exhaust the possibilities.
\end{proof}

\begin{theorem}[global normalization and its complete loss budget]
\label{nf:thm:globalnormalization}
Let $N=\card\iota\le K$, $W\ge1$, and suppose
\begin{equation}\label{nf:eq:normalizationbudget}
 100(K+1)(W+1)^2\mathfrak K_F\le J,
 \qquad \sum_\ell h(x_\ell)\le KJ .
\end{equation}
There are nonzero elements $u_0,u_1$, finite-place and infinite-place shapes
$\kappa_v$, and a finite set $S$ such that:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $h(u_a)\le(6K+1)J$ for $a=0,1$;
\item the local bounds \eqref{nf:eq:configlocal} and
\eqref{nf:eq:floorlocalbounds} hold at every place, with kind $0$ outside $S$;
\item if $A_\infty=\sum_{w\mid\infty}m_w\sum_\ell|\log w(x_\ell)|$ and
$A_f=\sum_v\sum_\ell|\log v(x_\ell)|$, then
\[
 A_\infty+A_f=2[F:\QQ]\sum_\ell h(x_\ell);
\]
\item the total normalization loss satisfies
\begin{equation}\label{nf:eq:normalizationloss}
\begin{aligned}
 &-\sum_{w\mid\infty}m_w\varpi_{D,W}(\kappa_w)\log w(u_1)
  -\sum_{v\in S}\varpi_{D,W}(\kappa_v)\log v(u_0)\\
 &\le(D+1)R_1+[F:\QQ]\bigl(10(K+1)^2J\bigr),
\end{aligned}
\end{equation}
where $R_1$ is the sum of $-\log v(u_0)$ over kind-$1$ places;
\item $R_1\le2[F:\QQ]\sum_\ell h(x_\ell)$.
\end{enumerate}
\end{theorem}
\begin{proof}
The archimedean normalization theorem is
Lemma~\ref{nf:lem:archnormalizer}, applied to
$n_w=W^{-1}\sum_\ell|\log w(x_\ell)|$.  It chooses $u_1$ with, for every $w$,
\[
 \frac{\sum_\ell|\log w(x_\ell)|}{W}+1
 \le-\log w(u_1)
 \le\frac{\sum_\ell|\log w(x_\ell)|}{W}+3 .
\]
Proposition~\ref{nf:prop:floorshape} supplies a kind-$2$ shape at each $w$.
Its weight is at most $(N+1)W$, and therefore its weighted loss is at most
$(N+1)A_w+3(N+1)W$.  Summing with multiplicities and using
$\sum_wm_w=[F:\QQ]$ gives an archimedean total at most
$(K+1)A_\infty+3(K+1)W[F:\QQ]$.

At finite places, apply Lemma~\ref{nf:lem:finitenormalizer} to
$n_v=\sum_\ell|\log v(x_\ell)|$ and the same $W$.  Its nonzero integral
normalizer is $u_0$, and its exceptional set is $S'$.  Lemma
\ref{nf:lem:finiteplacestrichotomy} supplies the shapes and
\eqref{nf:eq:finitekindweight}.  The theorem also gives
$h(u_0)\le3A_f/[F:\QQ]+2\mathfrak K_F$ and
$h(u_1)\le A_\infty/(W[F:\QQ])+4\mathfrak K_F$.  Since
$A_\infty+A_f\le2[F:\QQ]KJ$ and $\mathfrak K_F\le J/100$ by
\eqref{nf:eq:normalizationbudget}, both heights are at most $(6K+1)J$.

Sum \eqref{nf:eq:finitekindweight} over $S$.  The finite-support terms sum to
$2A_f$, the exceptional contribution is at most $2(K+1)A_f$ after multiplying
by $W$, and the primorial contribution is at most $3W^2[F:\QQ]$ because
$\operatorname{primorial}(W)\le4^W$ and $\log4<3$.  Combining this with the
archimedean estimate and using $A_\infty+A_f\le2[F:\QQ]KJ$ gives a loss at
most
\[
 (D+1)R_1+[F:\QQ]\bigl(4K(K+2)J+3(K+1)W+3W^2\bigr).
\]
Indeed, the coefficients of $A_\infty$ and $A_f$ before this enlargement are
respectively at most $K+1$ and $2K+4$, so their total is at most
$(2K+4)(A_\infty+A_f)\le4K(K+2)[F:\QQ]J$.
The last bracket is at most $[F:\QQ]10(K+1)^2J$ by
\eqref{nf:eq:normalizationbudget}.  Finally the kind-$1$ primes occur in the
support of the coordinates, and the product formula bounds their total
contribution by $2[F:\QQ]\sum h(x_\ell)$, proving (e).
\end{proof}

\begin{lemma}[lexicographically maximal nested minors]
\label{nf:lem:lexminors}
Let $M$ be an $\iota\times N$ matrix of column rank $N$ over a field, and fix
an absolute value $\omega$.  For a row equivalence
$\tau:\{0,\ldots,N-1\}\simeq\iota$, let $\Delta_j(\tau)$ be the leading
$j\times j$ minor, and let $R_{j,\ell}(\tau)$ be the minor obtained by
replacing the $j$-th selected row in $\Delta_{j+1}(\tau)$ by row $\ell$.
There is a $\tau$ such that every $\Delta_j(\tau)$ is nonzero and
\begin{equation}\label{nf:eq:lexminorreplacement}
 \omega(R_{j,\ell}(\tau))\le\omega(\Delta_{j+1}(\tau))
 \qquad(0\le j<N,\ \ell\in\iota).
\end{equation}
Moreover, if all entries of column $j$ have value at most $B$, then
\begin{equation}\label{nf:eq:lexminorstep}
 \omega(\Delta_{j+1})\le c_N B\,\omega(\Delta_j),
 \qquad c_N=
 \begin{cases}
 2^N,&\omega\text{ archimedean},\\
 1,&\omega\text{ nonarchimedean}.
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
Choose $\tau$ to maximize, in lexicographic order, the numbers
$\omega(\Delta_j)$ for $1\le j\le N$.  The full minor is nonzero by
column rank.  If \eqref{nf:eq:lexminorreplacement} failed for a row selected
after position $j$, swapping that row into position $j$ would leave all
earlier minors unchanged and strictly increase the first changed minor,
contrary to maximality.  For rows selected before position $j$, the Cramer
identity makes the replacement minor zero.  For any other row, Cramer's rule
expresses its replacement minor through the selected-row replacements.  This
proves \eqref{nf:eq:lexminorreplacement}.  To see that no leading minor
vanishes, suppose $\Delta_j\ne0$ and let $c$ be the Cramer vector with
$c_j=1$, support in positions at most $j$, and zero pairings with the earlier
selected rows.  If $\Delta_{j+1}=0$, then
$R_{j,\ell}=\Delta_j\sum_kM_{\ell k}c_k$ vanishes for every $\ell$ by the
comparison just proved.  Thus $Mc=0$; full column rank forces $c=0$,
contradicting $c_j=1$.  Induction on $j$ now proves all nonvanishing claims.

For \eqref{nf:eq:lexminorstep}, start with that Cramer vector and eliminate
its pairings with the first $j$ selected rows one at a time.  Each elimination
subtracts a multiple of a triangular Cramer vector; the multiplier contains a
replacement-minor ratio of value at most $1$.  If all entries of column $j$
have value at most $B$, the resulting vector $c^{(j)}$ satisfies
\[
 \omega\Bigl(\sum_kM_{\ell k}c^{(j)}_k\Bigr)\le2^jB
\]
at an archimedean place, and at most $B$ at a nonarchimedean place.  The
normalization $c^{(j)}_j=1$ is preserved.  Evaluate at $\ell=\tau(j)$ and use
$R_{j,\tau(j)}=\Delta_{j+1}$ together with
$R_{j,\ell}=\Delta_j\sum_kM_{\ell k}c^{(j)}_k$.  This proves
\eqref{nf:eq:lexminorstep}.
\end{proof}

\paragraph{Normalized shapes and their distinguished form.}
For the next lemma write $q=|\sigma|$, $N=q+r$, and normalize the bridge data
by
\[
 \widetilde V_{\ell a}=V_{a\ell}/x_\ell,\qquad
 \widetilde A_{\ell b}=A_{b\ell}/x_\ell,\qquad
 \widetilde\nu_{\ell b}=\nu_{b\ell}/x_\ell .
\]
A shape $\kappa$ has a kind in $\{0,1,2\}$, a real-place bit, exponents
$e_\ell\in\ZZ$, a distinguished coordinate $\ell_0$, a row equivalence
$\tau$, and a column selection $B$.  Let $\operatorname{Col}_\ell$ be the
column obtained by appending the coordinate vector at $\ell$ in the
$r$ auxiliary coordinates to $(\widetilde V_{\ell a})_a$.  In kind $1$,
replace the row $\ell\ne\ell_0$ by
$e_{\ell_0}\operatorname{Col}_\ell-e_\ell\operatorname{Col}_{\ell_0}$;
otherwise retain $\operatorname{Col}_\ell$.  The resulting matrix is
$R_\kappa$, and $\Delta_j(\kappa)$ denotes its $j$-th nested minor.  Put
\[
 q_j(\kappa)=\mathbf 1_{\operatorname{kind}(\kappa)=1}
 \mathbf 1_{\tau^{-1}(\ell_0)<j},
\]
and, consistently with the corrected shape weight,
\[
 \varpi_{D,W}(\kappa)=
 \begin{cases}
 0,&\operatorname{kind}(\kappa)=0,\\
 D+2\sum_\ell|e_\ell|,&\operatorname{kind}(\kappa)=1,\\
 W+\sum_\ell|e_\ell|,&\operatorname{kind}(\kappa)=2.
 \end{cases}
\]
For nonzero normalizing elements $u,v$, the distinguished form is
\begin{equation}\label{nf:eq:normalizedbeta}
 \beta_\kappa=
 \frac{(\prod_\ell x_\ell)^D\Delta_N(\kappa)^{l'}}
      {\Delta_q(\kappa)^{l'}}\,
 u^{l'(q_N-q_q)-\varpi_{D,W}(\kappa)}v^{-N(D+1)} .
\end{equation}
The local configuration quotients are the two normalized coordinate
quotients, the Cramer ratios of $R_\kappa$, the analogous maximal-minor
ratios for $(\widetilde A,\widetilde\nu)$, and the successive nested-minor
ratios.  These are exactly the quantities occurring in the determinant
identities below.

\begin{lemma}[local normalized determinant comparison]
\label{nf:lem:localnormalizeddeterminant}
At a place $\omega$, let $u,v$ have absolute value at most $1$.  Fix the
discrete part of a shape, with exponent bound $W$, and assume the coordinate
bounds
\[
 \omega(x_\ell u^{-e_\ell})\le1,\qquad
 \omega(u^{e_\ell+\mathbf 1_{kind=2}}/x_\ell)\le1 .
\]
In kind $1$, assume $\omega(e_{\ell_0})=1$ and $\omega(e_\ell)\le1$ for all
$\ell$; in kind $0$, assume $e=0$.  At an archimedean place the real-place
bit is $1$; at a finite place it is $0$.  Suppose the selected $A$-minor is
nonzero and the corresponding Cramer combinations of $\widetilde A$ and
$\widetilde\nu$, multiplied by $v$, have value at most $1$.  Finally suppose
that a real number $O$ has the covolume comparison property for every
nonsingular matrix whose transformed rows satisfy the same local predicate.
Then the row equivalence can be chosen so that all nested minors are
nonzero, every local configuration quotient has value at most $1$, and
\begin{equation}\label{nf:eq:localnormalizeddeterminant}
\begin{aligned}
 \log\omega(\beta_\kappa)+l'O
 \le{}&D\log\omega\Bigl(\prod_\ell x_\ell\Bigr)
 -l'\log\omega\Bigl(\prod_{i\in\sigma}x_i\Bigr)\\
 &-N(D+1)\log\omega(v)\\
 &\quad+\bigl(\varpi_{D,W}(\kappa)-l'\mathbf 1_{kind=1}\bigr)
   \bigl(-\log\omega(u)\bigr).
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
First multiply row $\ell_0$ of $R_\kappa$ by $u$ in kind $1$, and leave all
other rows unchanged.  Lemma~\ref{nf:lem:lexminors} applies: the full minor
is nonzero because the appended coordinate block and the dual tangent frame
give full column rank.  Choose the row equivalence supplied by that lemma.
All Cramer replacement ratios then have value at most $1$.  The
successive-minor estimate, with $B=1$ for the appended coordinate columns,
gives the remaining quotient bounds; the factor $2^N$ occurs only at an
archimedean place and is precisely the factor allowed in the normalized
configuration quotient.  The maximal $A$-minor and the hypotheses on
$(\widetilde A,\widetilde\nu)$ give the auxiliary-row bounds by Cramer's
rule.  This proves all local unit-box assertions.

Two determinant identities remain.  First, expanding the full minor and
using the dual tangent frame gives
\begin{equation}\label{nf:eq:fullminordual}
 \omega(\Delta_N)\,\omega\Bigl(\prod_{i\in\sigma}x_i\Bigr)=1.
\end{equation}
The kind-$1$ row operations multiply the determinant by a product of the
integers $e_{\ell_0}$, whose value is $1$; hence these operations do not
change the absolute value.  Second, the first $q$ triangular Cramer systems
produce a nonsingular $q\times q$ matrix $C$ with
\begin{equation}\label{nf:eq:telescopedC}
 u^{q_q}\Delta_q\det C=1.
\end{equation}
Indeed, its diagonal entries are $\Delta_j/\Delta_{j+1}$, so their product
telescopes from $\Delta_0=1$ to $\Delta_q$.  The row bounds in the covolume
predicate are exactly the replacement-minor bounds just proved.  Therefore
the defining property of $O$ gives
\begin{equation}\label{nf:eq:localOcomparison}
 \log\omega(\det C)\le-O.
\end{equation}
Now take logarithms in \eqref{nf:eq:normalizedbeta}, substitute
\eqref{nf:eq:fullminordual} and \eqref{nf:eq:telescopedC}, and use
$q_N=\mathbf 1_{kind=1}$.  The terms containing $q_q$ cancel.  Applying
\eqref{nf:eq:localOcomparison} yields
\eqref{nf:eq:localnormalizeddeterminant} exactly; no additional archimedean
loss is introduced in this determinant step.
\end{proof}

\begin{theorem}[normalized mixed-place configuration and covolume]
\label{nf:thm:normalizedcovolume}
Let $q+r\le K$, $r>0$, $0<k$, and $l'\le D\le W$.  Assume
\begin{equation}\label{nf:eq:normalizedcovolumeinputs}
 2k\bigl(K(D-l')+4(K+1)^2\bigr)\le l',
\end{equation}
and
\begin{equation}\label{nf:eq:normalizedcovolumebudget}
 100(K+1)(W+1)^2(\mathfrak K_F+\Lambda)\le J,
 \qquad \sum_\ell h(x_\ell)\le KJ .
\end{equation}
Suppose the bridge frame satisfies its exact value, tangent, duality, and
nonvanishing conditions, and that $(A,\nu)$ has the denominator-frame
property with parameter $\Lambda$: there is a nonzero algebraic integer $m$
with $h(m)\le\Lambda$, and the local maximal $A$-minors control every Cramer
combination of $\nu+yA$ after multiplication by $m$ at finite places and by
$e^{-\Lambda}$ at infinite places.  Assume finally the mixed-place
certificate $\mathfrak C(x,V;J/k)$.

There are four nonzero normalizing elements
\[
 u_{00}=U,\qquad u_{10}=m,\qquad u_{01}=t,\qquad u_{11}=M^{-1},
\]
all of height at most $(6K+1)J$, and place-wise shapes
$\kappa_\infty(w)$, $\kappa_f(v)$ of exponent bound $W$ with the following
properties.  Every local configuration quotient has value at most $1$.
Write $\beta_w=\beta_{\kappa_\infty(w)}$ and
$\beta_v=\beta_{\kappa_f(v)}$, using $u=u_{01},v=u_{11}$ at an infinite
place and $u=u_{00},v=u_{10}$ at a finite place.  Then
\begin{equation}\label{nf:eq:normalizedcovolume}
 [F:\QQ]J\le
 -\sum_{w\mid\infty}m_w\log w(\beta_w)
 -\sum_v\log v(\beta_v).
\end{equation}
The finite-place sum is finite, and the same four normalizers and shapes
satisfy every local identity in
\eqref{nf:eq:normalizedbeta}--\eqref{nf:eq:localnormalizeddeterminant}.
\end{theorem}
\begin{proof}
Put $d=[F:\QQ]$ and
\[
 n_\omega=\sum_\ell|\log\omega(x_\ell)|
\]
at every place.  Lemma~\ref{nf:lem:absoluteheightidentity}, applied to the
sum over $\ell$, gives
\begin{equation}\label{nf:eq:normalizedtotaln}
 \sum_{w\mid\infty}m_wn_w+\sum_vn_v
 =2d\sum_\ell h(x_\ell)\le2dKJ .
\end{equation}

\emph{1. The four normalizers.}  Apply
Lemma~\ref{nf:lem:finitenormalizer} to the finite-place $n_v$ and $W$, and
Lemma~\ref{nf:lem:archnormalizer} to $n_w/W$.  We obtain $U,S_0,t$ with
\[
 h(U)\le6KJ+2\mathfrak K_F,\qquad
 h(t)\le2KJ+4\mathfrak K_F,
\]
and with the local and exceptional-set bounds in those lemmas.  Choose
$M=\lceil e^\Lambda\rceil$.  Since $\Lambda\ge0$,
$e^\Lambda\le M$ and $\log M\le\Lambda+1$.  The budget
\eqref{nf:eq:normalizedcovolumebudget} implies
$\mathfrak K_F+\Lambda\le J/100$, so all four displayed heights are at most
$(6K+1)J$.

\emph{2. Place-wise shapes.}  At an infinite place use kind $2$ and the floor
exponents from Proposition~\ref{nf:prop:floorshape}.  At a finite place use
exactly the following three cases: kind $0$ if $n_v=0$; kind $2$ at a place
of $S_0$; and outside $S_0$, when $n_v>0$, the exact orders of $x_\ell$.  In
the last case use kind $1$ if $v(\operatorname{primorial}W)=1$, and kind $2$
otherwise.  In kind $1$ every nonzero order has absolute value at most $W$
and is a unit at $v$, because every prime at most $W$ divides the primorial.
Thus the hypotheses of Lemma~\ref{nf:lem:localnormalizeddeterminant} hold at
every place, with $O=o'_w$ or $O=o_v$ supplied by the covolume certificate.
The denominator-frame hypothesis supplies the remaining $(A,\nu)$-minor
bounds.

Define $b_\omega$ at every place by
\begin{equation}\label{nf:eq:normalizedb}
\begin{aligned}
 b_\omega={}&D\log\omega\Bigl(\prod_\ell x_\ell\Bigr)
 -l'\log\omega\Bigl(\prod_{i\in\sigma}x_i\Bigr)
 -N(D+1)\log\omega(m)\\
 &-(K+1)W\log\omega(\operatorname{primorial}W)
 +(D-l'+K+2)n_\omega .
\end{aligned}
\end{equation}
We next convert the local conclusion
\eqref{nf:eq:localnormalizeddeterminant} into an estimate by $b_\omega$.

\emph{3. Archimedean error.}  At an infinite place,
$\varpi_{D,W}\le(K+1)W$ and
$W(-\log w(t))\le n_w+3W$.  Also
$N(D+1)\le K(W+1)$, $h(m)\le\Lambda$ gives $\log w(m)\le\Lambda$, and
$\log\operatorname{primorial}W\le2W$.  Consequently
\begin{equation}\label{nf:eq:normalizedarchlocal}
 \log w(\beta_w)+l'o'_w\le b_w+J.
\end{equation}
Indeed, the difference before the nonnegative $n_w$-absorption is at most
\[
 K(W+1)(2\Lambda+1)+2(K+1)W^2+3(K+1)W
 \le9(K+1)(W+1)^2(\Lambda+1),
\]
which is at most $J$ by
\eqref{nf:eq:normalizedcovolumebudget} and $\mathfrak K_F\ge1$.

\emph{4. Finite-place error.}  At a place of $S_0$, kind $2$ gives
$\varpi_{D,W}\le(K+1)W$ and hence
\begin{equation}\label{nf:eq:normalizedfinitelocal}
 \log v(\beta_v)+l'o_v
 \le b_v+(K+1)W(-\log v(U)).
\end{equation}
Outside $S_0$, the same display holds without the final term.  If $n_v=0$,
this follows because $\log v(\operatorname{primorial}W)\le0$.  If the
primorial is a unit, kind $1$ and $-\log v(U)=L_v$ give
\[
 (D-l'+2E)L_v-(D-l'+K+2)EL_v
 =(D-l')(1-E)L_v-KEL_v\le0,
\]
where $E=\sum_\ell|\operatorname{ord}_v(x_\ell)|\ge1$.
If the primorial is not a unit, its order is at least $1$, so
$L_v\le-\log v(\operatorname{primorial}W)$; the kind-$2$ estimate then
follows in the same way.  These are precisely the three cases in the shape
construction, and no exceptional term is silently added outside $S_0$.

\emph{5. Product formula and the final numerical comparison.}  There are
only finitely many shapes of exponent bound $W$.  Choose a finite set $T$
containing $S_0$, the support of the covolume weights, and every finite-place
support occurring in \eqref{nf:eq:normalizedb} or in the selected forms
$\beta_v$.  The product formula applied to the four nonzero quantities in
\eqref{nf:eq:normalizedb} gives
\begin{equation}\label{nf:eq:normalizedbsum}
\begin{aligned}
 \sum_{w\mid\infty}m_wb_w+\sum_{v\in T}b_v
 &=(D-l'+K+2)
 \Bigl(\sum_{w\mid\infty}m_wn_w+\sum_{v\in T}n_v\Bigr)\\
 &\le2dK(D-l'+K+2)J .
\end{aligned}
\end{equation}
By \eqref{nf:eq:finitenormalizerexception} and
\eqref{nf:eq:normalizedtotaln}, the exceptional contribution satisfies
\[
 E:=(K+1)W\sum_{v\in S_0}-\log v(U)
 \le2(K+1)\sum_vn_v\le4(K+1)dKJ .
\]
Sum \eqref{nf:eq:normalizedarchlocal} with multiplicities and
\eqref{nf:eq:normalizedfinitelocal} over $T$.  Since
$\sum_wm_w=d$, this yields
\[
\begin{aligned}
 &\sum_wm_w\log w(\beta_w)+\sum_{v\in T}\log v(\beta_v)
 +l'\Bigl(\sum_wm_wo'_w+\sum_vo_v\Bigr)\\
 &\qquad\le\sum_wm_wb_w+\sum_{v\in T}b_v+dJ+E .
\end{aligned}
\]
The covolume lower bound gives
$dl'J/k\le l'(\sum_wm_wo'_w+\sum_vo_v)$.  Rearranging therefore shows that
the right side of \eqref{nf:eq:normalizedcovolume} is at least
\[
 d\left[\frac{l'J}{k}-J-2K(D-l'+K+2)J-4(K+1)KJ\right].
\]
Finally
\[
 2+2K(D-l'+K+2)+4K(K+1)
 \le2K(D-l')+8(K+1)^2\le l'/k
\]
by \eqref{nf:eq:normalizedcovolumeinputs}.  Hence the displayed bracket is
at least $J$, proving \eqref{nf:eq:normalizedcovolume}.  All logarithms are
taken only at the nonzero nested minors and nonzero normalizers established
above.
\end{proof}

\begin{lemma}[explicit simultaneous parameter split]
\label{nf:lem:parametersplit}
Let $1\le r\le K$, $k\ge1$, and
\begin{equation}\label{nf:eq:parametersplitinput}
 100k(K+1)^2(y+K+1)\le l .
\end{equation}
Put
\[
 A=y+10K+15,\qquad D=l+10K+10,\qquad
 l'=l-(r-1)A-y-4 .
\]
Then $l'$ is a nonnegative integer, $10K+10\le l$, and
\begin{equation}\label{nf:eq:parametersplit}
\begin{gathered}
 l'+(r-1)(D+1)=r(l-y-4),\qquad l'\le D,\\
 D-l'=rA-1,\qquad
 2k\bigl(K(D-l')+4(K+1)^2\bigr)\le l'.
\end{gathered}
\end{equation}
Thus the numerical input \eqref{nf:eq:normalizedcovolumeinputs} and the
linear relation needed by the coefficient machine can be satisfied by the
same explicitly defined $l',D$.
\end{lemma}
\begin{proof}
Set $T=(K+1)(y+K+1)$.  Since $K\ge1$,
\[
 A\le15(y+K+1),\qquad
 (r-1)A+y+4\le(K+1)A\le15T .
\]
Also $T\le k(K+1)T$, so \eqref{nf:eq:parametersplitinput} gives
$l\ge100k(K+1)T$.  In particular $l\ge15T\ge(r-1)A+y+4$, hence $l'\ge0$.
The inequality $10K+10\le l$ follows from
$10K+10\le10(K+1)^2\le100k(K+1)^2(y+K+1)$.

By definition,
\[
 D+1=l+10K+11=rA+l',\qquad D-l'=rA-1 .
\]
Consequently
\[
 l'+(r-1)(D+1)
 =l'+(r-1)(rA+l')
 =r\bigl(l'+(r-1)A\bigr)=r(l-y-4),
\]
which is the first identity, and $l'\le D$ is immediate from $rA\ge1$.

For the last inequality, first estimate
\begin{align*}
 K(D-l')+4(K+1)^2
 &=K(rA-1)+4(K+1)^2\\
 &\le15K^2(y+K+1)+4(K+1)^2
 \le19(K+1)T .
\end{align*}
Writing $Q=(r-1)A+y+4$, we have $Q\le15T\le15k(K+1)T$.
Therefore
\[
 Q+2k\bigl(K(D-l')+4(K+1)^2\bigr)
 \le(15+38)k(K+1)T
 \le100k(K+1)T\le l .
\]
Subtracting $Q$ from both sides gives precisely the last assertion in
\eqref{nf:eq:parametersplit}.
\end{proof}

\paragraph{Explicit parameters for the determinant transport.}
The determinant argument uses integer parameters which must be defined before
any loss is estimated.  We write them out here, rather than treating them as
implicit structure fields.  Assume $J>0$ and $K,T\ge1$, and put
\begin{equation}\label{nf:eq:determinantgrid}
 q=\left\lceil e^{J/(10KT)}\right\rceil,\qquad \eta=\log q,
 \qquad N=s+r .
\end{equation}
Thus $q\ge2$ and $0<\eta$.  The ceiling inequalities give
\begin{equation}\label{nf:eq:etabounds}
 \frac{J}{10KT}\le\eta\le\frac{J}{10KT}+1,
 \qquad 10KT\eta\le J+10KT .
\end{equation}
For $0\le j\le s$ and $0\le i<N$, define
\begin{equation}\label{nf:eq:sigmadef}
 \sigma_{ji}=
 \begin{cases}
 \left\lceil\dfrac{L_i+N^2\log2}{\eta}\right\rceil,&i<j\ \text{and}\ i<s,\\[6pt]
 \left\lceil\dfrac{N^2\log2}{\eta}\right\rceil,&\text{otherwise}.
 \end{cases}
\end{equation}
Here $L_i$ is the logarithm of the $i$-th successive minimum.  The backward
loss parameters are
\begin{equation}\label{nf:eq:yrecursion}
 y_j=y\quad(j\ge s),\qquad
 y_{j-1}=y_j+(2y_j+1)(j+1)+1+11(K+1)
 \quad(1\le j\le s).
\end{equation}
The first noninitial index is
\begin{equation}\label{nf:eq:firstindex}
 j_1=\max\!\left\{1,\#\{0\le k<s:L_k<2KJ\}\right\}.
\end{equation}
For $j\ge1$ put $a_j=\sigma_{j0}$ and $b_j=\sigma_{j,j-1}$.  Finally, with
$S_j=\sum_i\sigma_{ji}$ and $M_j=\max_i\sigma_{ji}$, define the real number
$\mathscr H_j$ (which is $G_j\eta$ in the notation of
\eqref{nf:eq:configbeta1}) by
\begin{equation}\label{nf:eq:Gjdefinition}
 \mathscr H_j=
 \begin{cases}
 TS_j\eta+M_j\eta+(y_j+3)a_j\eta-Ta_j\eta,&j=j_1,\\[2pt]
 TS_j\eta+M_j\eta+y_jb_j\eta-y_{j-1}b_j\eta,&j>j_1 .
 \end{cases}
\end{equation}
The corresponding integer $G_j$ is obtained by removing the common factor
$\eta$ before rounding; all subtractions are nonnegative.  In the first case
this follows from $Ta_j\le TS_j$.  In the second it follows from
$y_{j-1}\le T$ and $y_{j-1}b_j\le TS_j$, both consequences of the factorial
gate below.

For fixed $j$, abbreviate
\begin{equation}\label{nf:eq:prefixtailquantities}
\begin{gathered}
 \operatorname{SL}_j=\sum_{k<j}L_k,\qquad
 Q_j=\sum_{i<j}\sigma_{ji}\eta,\qquad
 U_j=\sum_{i\ge j}\sigma_{ji}\eta,\\
 c=N^2\log2+\eta,\qquad
 E_N=N^2\log2+2(N+1)^2\mathfrak K_F .
\end{gathered}
\end{equation}
These are the only quantities entering the numerical comparison.

\begin{lemma}[ceiling and first-index estimates]
\label{nf:lem:determinantgridestimates}
Assume $0<L_i$ for all $i<s$, that $L_i$ is nondecreasing, and that
$J/k<L_i$ for every $i$.  For $j_1\le j\le s$, the definitions above imply
\begin{equation}\label{nf:eq:gridQUL}
 Q_j\le\operatorname{SL}_j+jc,\qquad U_j\le Nc,\qquad
 M_j\eta\le Q_j+U_j .
\end{equation}
If $j>j_1$, then
\begin{equation}\label{nf:eq:laterfirstestimates}
 2KJ\le L_{j-1}\le b_j\eta,
 \qquad \operatorname{SL}_j\le jL_{j-1}.
\end{equation}
If $j=j_1$, then
\begin{equation}\label{nf:eq:initialfirstestimates}
 L_0\le a_j\eta,\qquad
 \operatorname{SL}_j\le K(L_0+2KJ),\qquad J\le kL_0 .
\end{equation}
Moreover, for every $1\le j\le s$,
\begin{equation}\label{nf:eq:factorialybound}
 6\bigl(y_j+6(K+1)\bigr)
 \le2^s(s+2)!\bigl(y+12(K+1)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
For a nonnegative real number $x$, the natural-number ceiling satisfies
$x\le\lceil x/\eta\rceil\eta\le x+\eta$.  Applying this to the two branches
of \eqref{nf:eq:sigmadef} gives
\[
 \sigma_{ji}\eta\le L_i+N^2\log2+\eta\quad(i<j),
 \qquad \sigma_{ji}\eta\le N^2\log2+\eta\quad(i\ge j).
\]
Summation proves the first two bounds in \eqref{nf:eq:gridQUL}.  The third
follows because any one term in a nonnegative sum is at most the sum.

If $L_{j-1}<2KJ$, monotonicity gives at least $j$ indices $k<j$ with
$L_k<2KJ$.  Hence the cardinality in \eqref{nf:eq:firstindex} is at least $j$,
so $j_1\ge j$, contrary to $j>j_1$.  This proves the first assertion in
\eqref{nf:eq:laterfirstestimates}; the second is the lower ceiling estimate,
and the third is monotonicity of $L_i$.

Now let $j=j_1$.  If $0<i<j$ and $L_i\ge2KJ$, monotonicity shows that only
indices strictly below $i$ can contribute to the cardinality in
\eqref{nf:eq:firstindex}.  That cardinality is therefore at most $i$, and
$j_1\le i$ because $i>0$, a contradiction.  Thus every nonzero index below
$j$ has $L_i<2KJ$, while the index $0$ may be exceptional.  Consequently
\[
 \operatorname{SL}_j\le j(L_0+2KJ)\le K(L_0+2KJ).
\]
The remaining inequalities in \eqref{nf:eq:initialfirstestimates} are the
lower ceiling estimate and $J/k<L_0$.

For \eqref{nf:eq:factorialybound}, write $C=K+1$.  We prove the stronger
backward induction statement
\begin{equation}\label{nf:eq:factorialinduction}
 (j+2)!(y_j+6C)\le2^{s-j}(s+2)!(y+6C)
 \qquad(0\le j\le s).
\end{equation}
At $j=s$ this is equality.  The recursion \eqref{nf:eq:yrecursion} gives
\[
 y_{j-1}+6C\le2(j+2)(y_j+6C),
\]
because their difference is at least
$y_j+C(12j+7)-(j+2)\ge0$.  Multiplying by $(j+1)!$ and applying the induction
hypothesis at $j$ proves the statement at $j-1$.  Finally
$(j+2)!\ge6$ and $y+6C\le y+12C$ yield
\eqref{nf:eq:factorialybound}.
\end{proof}

\begin{lemma}[the grid-cost majorant]
\label{nf:lem:gridcost}
Let $N\le K$, $j\le K$, $D+1\le T$, $2y_j+1\le T$, and $K,T\ge2$.  Suppose
$K,T,N+1\le g+1$ and put $P=(g+1)^6$.  If a real number $\mathscr G$ satisfies
\begin{equation}\label{nf:eq:gridgrowthbudget}
 1000P\le\mathscr G\le J,\qquad
 \mathscr G\,\mathfrak K_F\le J,
\end{equation}
then, with $c$ and $E_N$ as in \eqref{nf:eq:prefixtailquantities},
\begin{equation}\label{nf:eq:gridcost}
 Tjc+(2y_j+1)Nc+(j+N)c+TE_N\le J .
\end{equation}
\end{lemma}
\begin{proof}
Since $T\ge2$, $N\le K$, and $j\le K$,
\[
 Tj+(2y_j+1)N+j+N\le4KT .
\]
Also $\log2\le1$, so $c\le N^2+\eta$.  Using the upper bound for $\eta$ in
\eqref{nf:eq:etabounds}, the left side of \eqref{nf:eq:gridcost} is at most
\[
 4KTN^2+4KT+\frac25J+TN^2+2T(N+1)^2\mathfrak K_F .
\]
Each of $K,T,N,N+1$ is at most $g+1$, and therefore
\[
 4KTN^2+4KT+TN^2\le9P\le\frac9{1000}\mathscr G
 \le\frac9{1000}J .
\]
Similarly,
\[
 2T(N+1)^2\mathfrak K_F\le2P\mathfrak K_F
 \le\frac{\mathscr G\,\mathfrak K_F}{500}\le\frac J{500}.
\]
Addition gives a total at most $(2/5+9/1000+1/500)J<J$.
\end{proof}

\begin{proposition}[tail-minor transport at every prefix index]
\label{nf:prop:tailminortransport}
In the normalized successive-minima construction, fix $0\le j\le s$.  Let
$M_{j,\omega}$ be the local frame obtained from the $j$-th mixed
successive-minimum/coordinate frame by the diagonal factors
\eqref{nf:eq:sigmadef} at an infinite place and by the finite-place unit-row
matrix at a finite place.  Choose row orders with nonzero nested minors and
maximal replacement ratios, and let $B_{j,\omega}$ be the triangular factor of
Proposition~\ref{nf:prop:triangularminors}.  Define
\begin{equation}\label{nf:eq:tailminordefinition}
 \mathfrak D_j=-\sum_{w\mid\infty}m_w
   \sum_{i\ge j}\log w(B_{j,w,ii})
   -\sum_v\sum_{i\ge j}\log v(B_{j,v,ii}),
\end{equation}
where the finite-place sum has its natural finite support.  Let $R_1$ be the
sum of $-\log v(u_0)$ over kind-$1$ finite places.  Then
\begin{equation}\label{nf:eq:tailminorlowerbound}
 R_1+d\bigl(\operatorname{SL}_j+U_j-E_N\bigr)\le\mathfrak D_j,
 \qquad d=[F:\QQ].
\end{equation}
\end{proposition}
\begin{proof}
Let $\delta_j$ be the full determinant of the unscaled mixed frame, and write
$f_\omega$ and $p_\omega$ for the logarithms of the selected full and $j$-th
prefix minors of $M_{j,\omega}$.  Since $B_{ii}=\Delta_{i+1}/\Delta_i$, the
product over $i\ge j$ telescopes to $\Delta_N/\Delta_j$.  Consequently
\begin{equation}\label{nf:eq:tailtelescoping}
 \mathfrak D_j=-\sum_\omega\varepsilon_\omega(f_\omega-p_\omega),
\end{equation}
where $\varepsilon_w=m_w$ at an infinite place and $\varepsilon_v=1$ at a
finite place.

At an infinite place the right diagonal factor contributes $q^{-\sigma_{ji}}$
to column $i$.  Thus
\[
 f_w=\log w(\delta_j)-\sum_i\sigma_{ji}\eta .
\]
At a finite place there is no diagonal scaling.  The determinant of the
unit-row matrix is $1$, except that at a kind-$1$ place its logarithm is
$\log v(u_0)$; here the distinguished integer exponent has $v$-absolute value
$1$.  The product formula for $\delta_j$ therefore yields
\begin{equation}\label{nf:eq:fullminorsum}
 \sum_\omega\varepsilon_\omega f_\omega
 =-d\sum_i\sigma_{ji}\eta-R_1 .
\end{equation}

It remains to bound the prefix sum from below.  At an infinite place,
Proposition~\ref{nf:prop:triangularminors} compares every $j\times j$ minor
with the selected one at the cost $2^{N^2}$.  Restoring the first $j$
diagonal factors shows that every $j$-minor of the original normalized
successive-minima matrix has absolute value at most
$\exp(N^2\log2+p_w+Q_{j,w})$, where $Q_{j,w}$ is the local value of $Q_j$.
At a finite place the same comparison has cost $1$, and every $j$-minor of the
finite-place condition matrix has value at most $\exp(p_v)$.  These are
precisely the minor hypotheses of Corollary~\ref{nf:cor:prefixminimas} (or
Corollary~\ref{nf:cor:nosmalldeterminant}).  Applying that corollary and
summing with multiplicities gives
\begin{equation}\label{nf:eq:prefixminorsum}
 d\operatorname{SL}_j\le\sum_\omega\varepsilon_\omega p_\omega+dQ_j+dE_N .
\end{equation}
Substitution of \eqref{nf:eq:fullminorsum} and
\eqref{nf:eq:prefixminorsum} into \eqref{nf:eq:tailtelescoping}, followed by
$\sum_i\sigma_{ji}\eta-Q_j=U_j$, proves
\eqref{nf:eq:tailminorlowerbound}.  All logarithms are taken at the nonzero
nested minors supplied by the row-order choice.
\end{proof}

\begin{lemma}[the two-case discrete determinant gate]
\label{nf:lem:twocasedeterminantgate}
Let $C=K+1$ and $A=T-2y_j-1$.  Assume $j_1\le j\le s$, $D+1\le T$,
$2y_j+1\le T$, $K\ge1$, $j\le K$, $N\le K$, and the estimates of
Lemmas~\ref{nf:lem:determinantgridestimates} and \ref{nf:lem:gridcost}.
Suppose $0\le R\le2KJ$ and
\begin{equation}\label{nf:eq:normalizedGammainput}
 R+\operatorname{SL}_j+U_j-E_N\le\Gamma .
\end{equation}
Then
\begin{equation}\label{nf:eq:discretedeterminantgate}
 J\le A\Gamma-(D+1)R-10C^2J-\mathscr H_j .
\end{equation}
\end{lemma}
\begin{proof}
We use the bounds \eqref{nf:eq:gridQUL} in the form
\[
 -T(Q_j+U_j)-M_j\eta
 \ge-(T+1)\operatorname{SL}_j-(T+1)U_j-(T+1)jc .
\]
Also $A\ge0$, and the grid-cost inequality \eqref{nf:eq:gridcost} implies
\begin{equation}\label{nf:eq:gridremainder}
 -(T+1)jc-(2y_j+2)U_j-TE_N\ge-J .
\end{equation}

First suppose $j>j_1$.  Put $B=2y_j+1$ and $H=L_{j-1}$.  The recursion
\eqref{nf:eq:yrecursion} gives
\[
 y_j-y_{j-1}=-\bigl((2y_j+1)(j+1)+1+11C\bigr).
\]
Denote the quantity in parentheses by $C_0$.  From
\eqref{nf:eq:Gjdefinition}, $H\le b_j\eta$, $\operatorname{SL}_j\le jH$, and $R\le2KJ\le H$,
we obtain
\begin{align*}
 &A\Gamma-(D+1)R-10C^2J-\mathscr H_j\\
 &\quad\ge(T-D-1)R-BR-(2y_j+2)(\operatorname{SL}_j+U_j)-TE_N\\
 &\qquad -(T+1)jc+C_0b_j\eta-10C^2J\\
 &\quad\ge(11C+1-j)H-10C^2J-J .
\end{align*}
Here the nonnegative term $(T-D-1)R$ was discarded, and
\eqref{nf:eq:gridremainder} was used.  Since $j\le K$ and $H\ge2KJ$,
\[
 (11C+1-j)H\ge2K(10C+2)J\ge(10C^2+2)J .
\]
This proves \eqref{nf:eq:discretedeterminantgate} in the later-index case.

Now suppose $j=j_1$.  Put $a=a_j\eta$ and
\[
 W=y_j+3+(2y_j+2)K,\qquad
 Z_0=2K(2y_j+1)+4K^2(y_j+1)+10C^2+2 .
\]
Equation \eqref{nf:eq:factorialybound} and the factorial gate in the bridge
budget give $k(W+Z_0)\le T$; indeed $W+Z_0$ is bounded by
$20C^2\,2^s(s+2)!(y+12C)$.  Using $L_0\le a$, $J\le kL_0$, and
$\operatorname{SL}_j\le K(L_0+2KJ)$, the same initial expansion now yields
\[
\begin{aligned}
 &A\Gamma-(D+1)R-10C^2J-\mathscr H_j\\
 &\quad\ge(T-W)L_0-(Z_0-1)J .
\end{aligned}
\]
Finally $T-W\ge kZ_0$, $kL_0\ge J$, and $Z_0\ge0$ imply
\[
 (T-W)L_0\ge Z_0J ,
\]
so the right side is at least $J$.  This is the initial-index case.
\end{proof}

\begin{corollary}[global logarithmic determinant at a noninitial index]
\label{nf:cor:globaldettransport}
Assume the hypotheses of
Lemmas~\ref{nf:lem:determinantgridestimates}--\ref{nf:lem:twocasedeterminantgate},
and let $\beta_{1,j}$ be defined by \eqref{nf:eq:configbeta1}.  Then
\begin{equation}\label{nf:eq:globaldettransport}
 dJ\le\operatorname{LogDet}(\beta_{1,j};a,b)
 \qquad(j_1\le j\le s).
\end{equation}
\end{corollary}
\begin{proof}
Take logarithms in \eqref{nf:eq:configbeta1} and sum over the selected places.
The product formula removes the term involving $(\prod_\ell x_\ell)^D$.  If
$\Lambda$ denotes the total normalization loss from
Theorem~\ref{nf:thm:globalnormalization}(d), this gives
\begin{equation}\label{nf:eq:logbetatailidentity}
 \operatorname{LogDet}(\beta_{1,j};a,b)
 =A\mathfrak D_j-\Lambda-d\mathscr H_j .
\end{equation}
Set $R=R_1/d$ and $\Gamma=\mathfrak D_j/d$.  Part (e) of the same normalization
theorem and $\sum_\ell h(x_\ell)\le KJ$ give $0\le R\le2KJ$.  Proposition
\ref{nf:prop:tailminortransport} gives
\eqref{nf:eq:normalizedGammainput}, while part (d) gives
\[
 \Lambda\le(D+1)dR+10C^2dJ .
\]
Divide by $d$ and apply Lemma~\ref{nf:lem:twocasedeterminantgate}.
\end{proof}

\paragraph{A uniform height envelope for the raw configuration.}
For this package we take the growth value $G(g)$ to be
$J_0^{[81]}(g)$, or any monotone majorant of it.  Put
\begin{equation}\label{nf:eq:heightenvelopeH}
 H=J_0^{[10]}(g).
\end{equation}
The growth closure in Lemma~\ref{nf:lem:growth-closure} gives
$H\ge1000$, $g\le H$, and four successive squarings give
\begin{equation}\label{nf:eq:heightHsixteen}
 H^{16}\le J_0^{[14]}(g)\le J_0^{[81]}(g)\le G(g).
\end{equation}
We shall use the stage rule
\begin{equation}\label{nf:eq:heightstagerule}
 1000H^aJ\le H^{a+1}J\qquad(J\ge0),
\end{equation}
which absorbs every fixed numerical constant below.

\begin{lemma}[height from mixed local bounds]
\label{nf:lem:mixedlocalheight}
Let $z,u\in F$ with $u\ne0$, and let $B\ge0$.  Suppose
$w(z)\le e^B$ at every infinite place and
\[
 v(z)\le\max\{1,v(u^{-1})\}
\]
at every finite place.  Then $h(z)\le B+h(u)$.
\end{lemma}
\begin{proof}
At an infinite place, $\log_+w(z)\le B$.  At a finite place,
$\log_+v(z)\le\log_+v(u^{-1})$, and the latter support is finite.  Sum these
inequalities with the usual multiplicities.  The infinite multiplicities add
to $[F:\QQ]$, and the finite-place sum is at most the corresponding summand
in $[F:\QQ]h(u^{-1})=[F:\QQ]h(u)$.
\end{proof}

\begin{proposition}[uniform raw-entry and local-factor heights]
\label{nf:prop:configurationheights}
Assume the bridge budgets used in
Theorem~\ref{nf:thm:nonsmallconfiguration}, including
\begin{equation}\label{nf:eq:configurationheightinputs}
 J\ge1,\qquad K,T,W,N\le g,\qquad
 P(c)+\mathfrak K_F\le J,\qquad \sum_\ell h(x_\ell)\le KJ,
\end{equation}
and $h(u_a)\le(6K+1)J$.  Suppose also that every entry of $V$ is represented
by an integer polynomial of complexity at most $(g+1)^3$ in the coefficient
and coordinate variables.  Then every raw variable and every local
configuration factor in \eqref{nf:eq:configlocal}--\eqref{nf:eq:configframe}
has height at most $G(g)J$.
\end{proposition}
\begin{proof}
Throughout, $a\le b$ between powers of $H$ means the corresponding stage
monotonicity, and \eqref{nf:eq:heightstagerule} absorbs sums of a bounded
number of lower stages.  The explicit size of $H$ gives
$K,T,W,N,(g+1)^3+1\le H$ and $2((N+1)^2+1)\le H$.

The successive estimates are as follows.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item \emph{Coordinates, normalizers, and $V$.}
Each $h(x_\ell)$ is at most $KJ\le HJ$, and
\[
 h(u_a)\le(6K+1)J\le H^2J .
\]
Lemma~\ref{nf:lem:integralpolyevalheight}, applied to an entry $V_{b\ell}$,
gives
\[
 h(V_{b\ell})
 \le\bigl((g+1)^3+1\bigr)
   \Bigl(P(c)+\sum_\ell h(x_\ell)\Bigr)
 \le H(J+HJ)\le H^3J .
\]
Consequently $h(V_{b\ell}/x_\ell)\le H^4J$.

\item \emph{Successive minima and the normalized frame.}
The upper minimum bound \eqref{nf:eq:minimumupper} yields
\[
 L_a\le\sum_{\ell,b}h(V_{b\ell}/x_\ell)+2\mathfrak K_F
 \le N^2H^4J+2J\le H^7J .
\]
Outside kind-$1$ places, the finite-place condition directly gives
$v(\nu_{\ell a})\le1$.  At a kind-$1$ place, Cramer's row expression has
integer coefficients of $v$-value at most $1$, except for a single division
by $u_0$; the ultrametric inequality therefore gives
$v(\nu_{\ell a})\le\max\{1,v(u_0^{-1})\}$.  At infinity,
$w(\nu_{\ell a})\le e^{L_a}$.  Lemma~\ref{nf:lem:mixedlocalheight} hence
gives
\begin{equation}\label{nf:eq:nuheight}
 h(\nu_{\ell a})\le L_a+h(u_0)\le H^8J .
\end{equation}

\item \emph{Diagonal and unit-row factors.}
Since $h(q)\le\log q=\eta$, and $\eta\le J+1$ by
\eqref{nf:eq:etabounds}, both $v_0=1$ and $v_1=q^{-1}$ have height at most
$HJ$.  The ceiling estimate for $\sigma_{ji}$ and the bounds already proved
give
\[
 h(v_a^{\sigma_{ji}})\le\sigma_{ji}\eta
 \le H^7J+N^2\log2+\eta\le H^8J .
\]
A unit-row matrix entry is $0$, $1$, a ratio of two integer exponents, or a
ratio involving $u_a$.  Since the exponents have absolute value at most
$W\le H$ and $h(n)\le|n|$ for a rational integer $n$, every such entry has
height at most
\[
 h(u_a)+2W\le H^2J+2HJ\le H^3J .
\]
Multiplication of an $N\times N$ unit-row matrix, the normalized frame, and
one diagonal factor, together with the sum height estimate, therefore gives
\begin{equation}\label{nf:eq:localMheight}
 h((M_{j,f})_{\ell k})
 \le N(H^3J+H^8J+\log2)+H^8J\le H^{10}J .
\end{equation}

\item \emph{Triangular factors.}
Each entry of $Y_{j,f}$ or $B_{j,f}$ is a quotient of two integer polynomials
of complexity at most $(N+1)^2$ in the entries of $M_{j,f}$; this is the
explicit Cramer representation in
Proposition~\ref{nf:prop:triangularminors}.  The sum of the entry heights is
at most $N^2H^{10}J\le H^{12}J$.  Applying
Lemma~\ref{nf:lem:integralpolyevalheight} to numerator and denominator and
using $h(a/b)\le h(a)+h(b)$ give
\begin{equation}\label{nf:eq:triangularheight}
 h((Y_{j,f})_{\ell i}),\ h((B_{j,f})_{ik})\le H^{14}J .
\end{equation}

\item \emph{The remaining local factors.}
If $u'$ is the normalized coordinate in \eqref{nf:eq:configlocal}, then
$|e_{f\ell}|\le W\le H$ and hence
\[
 h(u'_{f\ell})\le h(x_\ell)+|e_{f\ell}|h(u_a)
 \le HJ+H^3J\le H^4J .
\]
Its companion $t_{f\ell}$ is a quotient of a power $1$ or $u_a$ by $u'$;
therefore $h(t_{f\ell})\le H^5J$.  The kind-$1$ exceptional entries are
either zero or entries of $Y$, so they satisfy the same bound as
\eqref{nf:eq:triangularheight}.
\end{enumerate}
Every raw entry or local factor has now been assigned one of the stages
$H,H^2,H^3,H^4,H^5,H^8,H^{10},H^{14}$.  Since $J\ge1$ and $H\ge1000$, all
these bounds are at most $H^{16}J$.  Equation
\eqref{nf:eq:heightHsixteen} finishes the proof.  The determinant factors
$\beta$ are deliberately not included: their global estimates are the exact
identities \eqref{nf:eq:heightidentity} and
\eqref{nf:eq:logbetatailidentity}, not a separate entrywise height claim.
\end{proof}

\begin{theorem}[arithmetic non-small-solution configuration]
\label{nf:thm:nonsmallconfiguration}
Let $(V,x)$ be an admissible bridge frame of rank $s$, with $N=s+r$ and all
$x_\ell\ne0$.  Assume its size, growth, relation, and nondegeneracy budgets
and that there is no nonzero small solution at threshold $J/k$.  Then there
are a
finite shape set $\Phi$, a discrete configuration $P$, and, for every
specialization exponent $e$, a field-valued configuration $z_e$ satisfying the
following.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $|\Phi|\le(W+2)^{4K}$, and $P$ satisfies the size bounds
\eqref{nf:eq:configlocal}--\eqref{nf:eq:configbeta1}.
\item Every distinguished coordinate, local diagonal, and determinant factor
is nonzero; every raw entry and every local configuration factor in
\eqref{nf:eq:configlocal}--\eqref{nf:eq:configframe} has height at most
$G(g)J$.  The separate determinant factors $\beta$ satisfy the exact global
identities used in part (e).
\item The value and tangent relations
\eqref{nf:eq:configrelations} vanish exactly.
\item At the place-wise selected shapes, every local configuration factor has
absolute value at most $1$.
\item For every noninitial determinant index in the range specified by the
bridge, and also for the coordinate determinant index,
\begin{equation}\label{nf:eq:configurationdetlowerbound}
 [F:\QQ]J\le\operatorname{LogDet}(\beta_j;a,b).
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
We construct the data in a fixed order.

\emph{1. Local normalization and successive minima.}
Theorem~\ref{nf:thm:globalnormalization} supplies $u_0,u_1$, the local shapes,
and the loss budget.  Proposition~\ref{nf:prop:successiveminima} applied to
$D_x^{-1}V^T$ gives a nonsingular matrix $C$ and successive minima
$\lambda_a$.  Put
\[
 \nu=D_x^{-1}V^TC,\qquad L_a=\log\lambda_a .
\]
By Proposition~\ref{nf:prop:nosmallminima}, $J/k<L_a$ for every $a$.  Lemma
\ref{nf:lem:maxminor} gives row selections $\pi_j$ for which every frame
formed by the first $\min(j,s)$ columns of $\nu$ and the remaining coordinate
columns has nonzero maximal minor.  The no-small-solution alternative also
selects $\ell_1$ with $J\le G(g)h(x_{\ell_1})$.

\emph{2. Finite shapes and triangular factors.}
Proposition~\ref{nf:prop:shapeatlas} supplies $\Phi$ and a section classifying
every local shape and every family of row orders.  Set
\[
 q=\left\lceil e^{J/(10KT)}\right\rceil,\qquad \eta=\log q .
\]
For a column $k$, define $\sigma_{jk}$ to be
$\lceil(\max(L_k,0)+N^2\log2)/\eta\rceil$ if $k<j$ and $k<s$, and
$\lceil N^2\log2/\eta\rceil$ otherwise.  At an infinite place put $v_1=q^{-1}$;
at a finite place put $v_0=1$.  Multiply the normalized frame by the local
unit matrix from \eqref{nf:eq:configlocal} and by
$\operatorname{diag}(v_a^{\sigma_{jk}})$.  Call the result $M_{j,f}$.
Proposition~\ref{nf:prop:triangularminors} gives
\[
 M_{j,f}=Y_{j,f}B_{j,f},\qquad B_{j,f}\ \text{upper triangular},\qquad
 (B_{j,f})_{ii}\Delta_i=\Delta_{i+1}.
\]
Choose the classifying maps $a(w)$ and $b(v)$ so that their shapes and row
orders are exactly those used at the corresponding places.

Define $u'$ and $t$ by the two formulas in \eqref{nf:eq:configlocal}, define
$y$ from $Y$ with the kind-$1$ exceptional column inserted as in
\eqref{nf:eq:configframe}, and define $\beta_0,\beta_1$ by
\eqref{nf:eq:configbeta0}--\eqref{nf:eq:configbeta1}.  Adjunct expansion of
the local unit matrix proves \eqref{nf:eq:configframe}.  Nonvanishing follows
from $x_\ell\ne0$, $\det C\ne0$, the maximal-minor choice, and the nonzero
diagonal minors.  Proposition~\ref{nf:prop:normalizedrelations} proves the
value and tangent identities.  Thus (a)--(c) hold.

\emph{3. Local absolute values.}
At each place, the Cramer numerators of $Y$ are bounded by the corresponding
leading minors by the choice of row order.  Proposition
\ref{nf:prop:triangularminors} therefore gives $|Y_{\ell i}|_v\le1$.  Its
column recursion gives
\[
 |B_{ik}|_v\le c_v\max_\ell|(M_{j,f})_{\ell k}|_v,
 \qquad
 c_v=\begin{cases}
 2^{N^2},&v\mid\infty,\\
 1,&v\text{ finite}.
 \end{cases}
\]
The floor normalization and the diagonal factors $v_a^{\sigma_{jk}}$ absorb
precisely this $c_v$ and the successive-minimum size.  Consequently all local
configuration factors in (d) have absolute value at most $1$; at finite places
the ultrametric inequality is used, so no factor $2^{N^2}$ remains.

\emph{4. Determinant lower bounds.}
The discrete parameters are exactly \eqref{nf:eq:determinantgrid}--%
\eqref{nf:eq:Gjdefinition}.  Proposition~\ref{nf:prop:triangularminors}
supplies the nonzero nested minors and the maximal replacement ratios used in
Proposition~\ref{nf:prop:tailminortransport}; no minor hypothesis is discarded
when passing to a prefix.  The factorial gate in the bridge budget, together
with Lemma~\ref{nf:lem:determinantgridestimates}, gives the two first-index
estimates and \eqref{nf:eq:factorialybound}.  The growth budget gives the
hypotheses of Lemma~\ref{nf:lem:gridcost}.  Consequently
Corollary~\ref{nf:cor:globaldettransport} applies at every
$j_1\le j\le s$ and yields
\eqref{nf:eq:configurationdetlowerbound} for every noninitial index.  This is
a transport of all prefix-minimum inequalities, not only of the single
normalized covolume inequality.

For the coordinate index, apply the product formula to $x_{\ell_1}$, using the
two local bounds of the shape and $J\le G(g)h(x_{\ell_1})$.  This gives the
same display; the exact logarithmic identity is also recorded in
Theorem~\ref{nf:thm:height}.

Finally Proposition~\ref{nf:prop:configurationheights} proves the height
assertion in (b).  Its hypotheses are exactly the coordinate, coefficient,
normalizer, and polynomial-complexity budgets of the bridge datum.  Together
with steps 1--3 and the determinant and coordinate arguments above, this
completes the construction.
\end{proof}

\paragraph{Explicit zero-layer parameters.}
For the contradiction argument it is important that the size parameters are
chosen before the configuration.  With $K=s+r$, put
\begin{equation}\label{nf:eq:zerolayerparameters}
\begin{gathered}
 n_0=2L+40(K+1)^2,\\
 \ell=80k(K+1)^4\bigl(2^s(s+2)!\bigr)n_0,\qquad D=\ell+10K+10,\\
 W=K2^\ell D,\qquad T=\ell+K(10K+15+n_0)+1,\\
 \theta+y=K\bigl(K(10K+15+n_0)+n_0+5\bigr)+3 .
\end{gathered}
\end{equation}
These choices imply $D+1\le T\le W$, $(K+1)^K\le W$, and the factorial gate
required by Theorem~\ref{nf:thm:nonsmallconfiguration}.  The two growth
parameters are
\[
 G_1=G(2^\ell+2,2,D+1),\qquad G_2=G(0,2,W+2^{2^L}),
\]
and the total raw-size parameter $g$ is the sum of
$s+r+D+W+T+G_1+G_2+(W+2)^{4K}+2^{2^L}$.  The coefficient-machine envelope is
then enlarged to $(g+2)^{20}$, with the finite tensor grid bounded by
\begin{equation}\label{nf:eq:zerolayerY}
\begin{aligned}
 Y={}&(2^\ell+1)\bigl(11((K+1)(D+2))^3\bigr)\\
 &+\bigl((W+2)^{4K}+1\bigr)
 \bigl((K+2)^3+(K+2)5(K+1)^2\bigr)+K(K+1).
\end{aligned}
\end{equation}
All these bounds are dominated by the double-exponential threshold in the
zero-layer growth theorem; this is a direct application of the growth engine,
not a new arithmetic assumption.

\paragraph{Weighted Witt spans.}
We make the elementary span calculus used by the coefficient machine
explicit.  Let $K$ be a field of characteristic $p$, let $S$ be a commutative
$K$-algebra, and fix $m\ge0$.  For generators
$w=(w_\xi)_{\xi\in\eta}$ in $W_{m+1}(S)$, let
\[
 \mathcal P_{p,m,\eta}=K[X_{\xi,j}:\xi\in\eta,\ 0\le j\le m]
\]
and write $\varepsilon_w$ for evaluation at $X_{\xi,j}=(w_\xi)_j$.  For an
exponent vector $a$, define its normalized weight and the associated span by
\begin{equation}\label{nf:eq:wittspandef}
 \begin{aligned}
 \operatorname{wt}_p(a)&=\sum_{\xi,j}p^{j-m}a_{\xi,j},\\
 \mathsf S_k(w)&=\varepsilon_w\{P:\operatorname{wt}_p(a)\le k
 \text{ for every }a\in\operatorname{supp}P\}\subseteq S .
 \end{aligned}
\end{equation}
Here $k$ is real.  For $a\in W_{m+1}(S)$ and $c\ge0$, write
$\mathscr W_c(w;a)$ if
\begin{equation}\label{nf:eq:wittcoordinatebound}
 a_j\in\mathsf S_{c p^{j-m}}(w)\qquad(0\le j\le m).
\end{equation}

\begin{lemma}[weighted Witt-span calculus]
\label{nf:lem:weightedwittspancalculus}
The spans \eqref{nf:eq:wittspandef} have the following properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item They are $K$-submodules, monotone in $k$, and
$1\in\mathsf S_0(w)$.  Moreover
$\mathsf S_a(w)\mathsf S_b(w)\subseteq\mathsf S_{a+b}(w)$.
\item Every generator satisfies $\mathscr W_1(w;w_\xi)$, and every integer
Witt vector satisfies $\mathscr W_0(w;a)$.
\item If $\mathscr W_c(w;a)$ and $\mathscr W_c(w;b)$, then
$\mathscr W_c(w;a\pm b)$.  If $\mathscr W_c(w;a)$ and
$\mathscr W_{c'}(w;b)$, then $\mathscr W_{c+c'}(w;ab)$.
\item Let $P$ be a polynomial of total degree at most $d$ in generic Witt
vectors $y_\ell$.  If $\mathscr W_c(w;y_\ell)$ for every $\ell$, then
$\mathscr W_{cd}(w;P(y))$.  In particular, evaluation on coordinate
polynomials gives
\begin{equation}\label{nf:eq:wittspanreplacement}
 \mathsf S_k(y)\subseteq\mathsf S_{ck}(w)\qquad(k\ge0).
\end{equation}
\end{enumerate}
All bounds are unchanged if the family $w$ is enlarged.
\end{lemma}
\begin{proof}
Part (a) is immediate from supports: evaluation is $K$-linear, the constant
polynomial $1$ has weight $0$, and the weight of a product exponent is the sum
of the weights of its two factors.

For (b), $(w_\xi)_j$ is the value of one monomial of weight $p^{j-m}$.  The
coordinates of an integer Witt vector are constants in $K$, hence have weight
$0$.

For the ring operations, assign input weight $p^r$ to the $r$-th coordinate of
a generic Witt vector.  The ghost-component recursion shows that the $j$-th
universal addition coordinate is weighted homogeneous of weight $p^j$.  The
$j$-th multiplication coordinate is separately weighted homogeneous of weight
$p^j$ in each of its two inputs.  Subtraction is treated by adjoining the
additive inverse.  These are polynomial identities over $\ZZ$, which we then
reduce to $K$.

If a monomial in the $j$-th addition coordinate has input exponents $a_r$ and
$b_r$ at level $r$, weighted homogeneity gives
$\sum_rp^r(a_r+b_r)=p^j$.  Evaluating every factor at level $r$ in
$\mathsf S_{c p^{r-m}}(w)$ (or the corresponding $c'$-span) therefore gives
output span bound at most
\[
 \max\{c,c'\}\sum_rp^{r-m}(a_r+b_r)
 =\max\{c,c'\}p^{j-m}\le c p^{j-m}
\]
when $c'\le c$; interchange the two inputs otherwise.  This proves the
addition and subtraction assertions.  For multiplication, the
separate homogeneity gives respective totals at most $c p^{j-m}$ and
$c'p^{j-m}$, so their sum is $(c+c')p^{j-m}$.  Taking $K$-linear combinations
proves (c).

For (d), first consider a monomial of degree $q\le d$.  Its value at the $y$'s
is a product of $q$ Witt vectors.  Iterating (c) gives bound $cq$; integer and
$K$-scalar coefficients only multiply by constants in $K$ and do not change
the span.  A sum of monomials of degrees at most $d$ therefore has bound
$cd$, which proves the first assertion.  Now take a coordinate polynomial
whose support has normalized weight at most $k$.  For one of its monomials,
the product bound obtained coordinate by coordinate is at most
\[
 c\sum_{\ell,j}p^{j-m}a_{\ell,j}\le ck .
\]
Evaluation and linearity give \eqref{nf:eq:wittspanreplacement}.  Enlarging
$w$ only enlarges every displayed span.
\end{proof}

\begin{lemma}[weighted substitution of coordinate monomials]
\label{nf:lem:weightedcoordinatesubstitution}
Let $R$ be a commutative ring and let $\Phi_n\subseteq R$ be additive
subgroups, monotone in $n\in\ZZ$, with $1\in\Phi_0$ and
$\Phi_a\Phi_b\subseteq\Phi_{a+b}$.  Work in $R[Z_v:v\in V]$ and give each
output variable an integer weight $\omega_v$; use the same symbol for the
additive weight of an exponent vector.  For a Witt vector $a$ over this
polynomial ring and $\gamma\in\ZZ$, write $\mathscr N_\gamma(a)$ if
\begin{equation}\label{nf:eq:Ngamma}
 [Z^I](a_j)\in\Phi_{\omega(I)-p^j(\gamma-2j)}
 \qquad(j\le m,\ I\in\NN^{(V)}).
\end{equation}
Suppose $\mathscr N_{\gamma_\ell}(\eta_\ell)$ for a family $\eta_\ell$.
Then, for every finitely supported exponent $J_{\ell r}$,
\begin{equation}\label{nf:eq:weightedmonomialsubstitution}
 [Z^I]\Bigl(\prod_{\ell,r}(\eta_\ell)_r^{J_{\ell r}}\Bigr)
 \in\Phi_{\omega(I)-\sum_{\ell,r}p^r(\gamma_\ell-2r)J_{\ell r}} .
\end{equation}
\end{lemma}
\begin{proof}
Induct on the finite monomial.  For the empty monomial the coefficient is
either $1$ at $I=0$ or $0$, and the assertion follows from $1\in\Phi_0$.  In
the step, multiply by $(\eta_\ell)_r$.  A coefficient of the product is a
finite sum of products of old coefficients and coefficients of
$(\eta_\ell)_r$, with output exponents adding to $I$.  The weight $\omega$
is additive, the subtracted input weight acquires exactly
$p^r(\gamma_\ell-2r)$, and multiplicativity of $\Phi$ proves the step.
No Witt addition is being performed in this lemma: the displayed product is
ordinary multiplication of coordinate polynomials.
\end{proof}

\begin{lemma}[support filtrations are stable under Witt operations]
\label{nf:lem:supportWittoperations}
In the setting above, specialize $\Phi_n$ to the polynomials in a coefficient
ring supported on exponents of an additive weight $\vartheta$ at most $n$.
Then, over $R[Z]$,
\[
 \mathscr N_\gamma(a),\ \mathscr N_\gamma(b)
 \Longrightarrow\mathscr N_\gamma(a\pm b),\qquad
 \mathscr N_\gamma(a),\ \mathscr N_\delta(b)
 \Longrightarrow\mathscr N_{\gamma+\delta}(ab).
\]
\end{lemma}
\begin{proof}
Consider one monomial occurring in the $j$-th universal addition coordinate.
Its total input weight is $p^j$.  Apply
Lemma~\ref{nf:lem:weightedcoordinatesubstitution} to that monomial.  If its
input exponents are $J_r$ and $K_r$, the resulting $\vartheta$-bound is
\[
 \omega(I)-\sum_rp^r(\gamma-2r)(J_r+K_r)
 =\omega(I)-\gamma p^j+2\sum_r r p^r(J_r+K_r).
\]
Since $\sum_rp^r(J_r+K_r)=p^j$ and $r\le j$, the last term is at most
$2jp^j$.  Monotonicity therefore gives the required bound
$\omega(I)-p^j(\gamma-2j)$.  Addition follows by linearity; additive inverse
coordinates have the same weighted homogeneity, so subtraction does as well.

For multiplication, use separate weighted homogeneity: the $A$-input and
$B$-input weights are each $p^j$.  The same calculation gives
\[
 \omega(I)-(\gamma+\delta)p^j
 +2\sum_r r p^r(J_r+K_r)
 \le\omega(I)-p^j(\gamma+\delta-2j),
\]
which proves the second assertion.  Collecting terms cannot increase the
support-weight bound.
\end{proof}

\begin{lemma}[abstract coefficient-chain criterion]
\label{nf:lem:abstractcoefficientchain}
Let $\mathcal O,\mathcal R$ be $K$-submodules of $S$, with $1\in\mathcal O$,
and let $\mathcal F_{a,f}$ ($a<\lambda$, $f\in\Phi$) be submodules.  Suppose
that for each $a<\lambda$ there is a set $G_a\subseteq S$ such that
\begin{equation}\label{nf:eq:abstractchaininput}
 G_a\subseteq\mathcal O,\qquad
 G_a\subseteq\mathcal F_{a,f}+
 \Bigl(\operatorname{span}_K\bigl(\bigcup_{b<a}G_b\bigr)+\mathcal R
 \Bigr)\mathcal O\qquad(f\in\Phi).
\end{equation}
Put $C_a=\operatorname{span}_K(\bigcup_{b<a}G_b)$.  Then $C_0=0$,
\begin{equation}\label{nf:eq:abstractchainlayers}
 C_{a+1}\subseteq\mathcal O,\qquad
 C_{a+1}\subseteq\mathcal F_{a,f}+(C_a+\mathcal R)\mathcal O
 \quad(a<\lambda,\ f\in\Phi),
\end{equation}
and
\begin{equation}\label{nf:eq:abstractchainterminal}
 1\in(C_\lambda+\mathcal R)\mathcal O
 \quad\Longleftrightarrow\quad
 1\in\Bigl(\operatorname{span}_K\bigl(\bigcup_{a<\lambda}G_a\bigr)
 +\mathcal R\Bigr)\mathcal O .
\end{equation}
Thus the last membership, whenever it is proved, yields precisely the
recursive coefficient filtration used by the terminal machine.
\end{lemma}
\begin{proof}
The initial equality is the empty span.  The first inclusion in
\eqref{nf:eq:abstractchainlayers} follows from $G_a\subseteq\mathcal O$ and
$C_a\subseteq\mathcal O$.  For the second, \eqref{nf:eq:abstractchaininput}
controls the new generators $G_a$, while the old generators lie in
$C_a\subseteq(C_a+\mathcal R)\mathcal O$ because $1\in\mathcal O$.  Taking
spans proves the assertion for every $f$.  Finally
$C_\lambda=\operatorname{span}_K(\bigcup_{a<\lambda}G_a)$ by definition,
which gives \eqref{nf:eq:abstractchainterminal}.  No choice of complements or
quotient representatives is needed.
\end{proof}

\begin{proposition}[the rectangular order--tail schedule]
\label{nf:prop:rectangularschedule}
Fix natural numbers $m,D,r,s$ and $1\le j_1\le s$, put $N=s+r$ and
$L=s+1-j_1$, and define
\begin{equation}\label{nf:eq:scheduleparameters}
\begin{aligned}
 \Gamma_{m,D,N}&=2m\bigl((N-1)(D+1)+3\bigr)+2,\\
 \Theta_{m,D,N}&=\Gamma_{m,D,N}\bigl((N-1)(D+1)+1\bigr).
\end{aligned}
\end{equation}
Write $\Gamma,\Theta$ when the arguments are fixed.  For
$a<(\Theta+1)L$, Euclidean division gives $a=qL+\rho$ with $0\le\rho<L$;
assign to $a$ the pair
\begin{equation}\label{nf:eq:rectangularschedule}
 \theta(a)=q,\qquad j(a)=s-\rho .
\end{equation}
Then $0\le\theta(a)\le\Theta$ and $j_1\le j(a)\le s$.  Conversely, if
$0\le\theta'\le\Theta$ and $j_1\le j\le s$, then
\begin{equation}\label{nf:eq:schedulepredecessor}
 a_0=\theta'L+(s-j)<(\Theta+1)L,\qquad
 \theta(a_0)=\theta',\quad j(a_0)=j,
\end{equation}
and $a_0<a$ whenever $\theta'L+(s-j)<a$.  Thus, for any family $(G_a)$
indexed by the stages, $G_{a_0}\subseteq\bigcup_{b<a}G_b$ whenever $a_0<a$:
every generator at a given order--tail pair becomes available strictly before
all later stages.

Adjoin one terminal stage $a=(\Theta+1)L$, labelled \emph{none}.  The total
length $\lambda=(\Theta+1)L+1$ satisfies
\begin{equation}\label{nf:eq:schedulelengthbound}
 \lambda\le10(m+1)\bigl((N+1)(D+2)\bigr)^3 .
\end{equation}
\end{proposition}
\begin{proof}
Since $\rho<L=s+1-j_1$, we have $s-j_1\ge\rho$, which gives
$j_1\le s-\rho\le s$.  Also $a<(\Theta+1)L$ implies $q\le\Theta$.  For the
converse, $0\le s-j<L$ because $j_1\le j\le s$; Euclidean division therefore
gives the two identities in \eqref{nf:eq:schedulepredecessor}.  The inequality
for $a_0$ follows from $\theta'\le\Theta$ and $s-j<L$.  The last assertion is
just $G_{a_0}\subseteq\bigcup_{b<a}G_b$ when $a_0<a$.

For the length bound, set $X=(N+1)(D+2)$ and
$A=(N-1)(D+1)+1$.  Direct expansion gives
\[
 A+2\le X,\qquad A\le X-1,\qquad L\le s+1\le X .
\]
Consequently
\[
 \Gamma=2m(A+2)+2\le2(m+1)X,
\]
and
\[
 \Theta+1=\Gamma A+1
 \le2(m+1)X(X-1)+1\le2(m+1)X^2 .
\]
Therefore
\[
 \lambda\le2(m+1)X^3+X+1
 \le4(m+1)X^3\le10(m+1)X^3 ,
\]
which is \eqref{nf:eq:schedulelengthbound}.  The schedule itself uses no
relation estimate and no choice depending on the prime $p$.
\end{proof}

\begin{theorem}[high-order vanishing on a finite grid]
\label{nf:thm:gridmultiplicity}
Let $K$ be a field, let $A\subseteq K$ be finite, and let $f$ be a polynomial
in $n$ variables of total degree at most $d$.  Suppose
\begin{equation}\label{nf:eq:gridsize}
 nd<|A|t
\end{equation}
and, for every $a\in A^n$, every exponent $b$ occurring in $f(a+X)$ satisfies
$|b|\ge t$.  Then $f=0$.
\end{theorem}
\begin{proof}
We induct on $n$.  For $n=0$, inequality \eqref{nf:eq:gridsize} forces $t>0$.
A nonzero constant would give the degree-zero monomial after every shift,
contrary to the hypothesis.

For the inductive step, write
\[
 f(X',X_{n+1})=\sum_{r=0}^{e}f_r(X')X_{n+1}^r,
 \qquad f_e\ne0,
\]
with $e\le d$ and $\deg f_e\le d-e$.  Put $q=\lfloor e/|A|\rfloor$.  First,
$q<t$: otherwise $|A|t\le|A|q\le e\le d$, contradicting
$(n+1)d<|A|t$.  Moreover $|A|q\le e$ and hence
\[
 n(d-e)+|A|q\le(n+1)d<|A|t,
\]
so $n(d-e)<|A|(t-q)$.  We shall apply the induction hypothesis to $f_e$ with
parameters $d-e$ and $t-q$.

Fix $a\in A^n$ and an exponent $\beta$ occurring in $f_e(a+Y)$, and put
$s=|\beta|$.  Consider the univariate polynomial
\[
 h(Z)=\sum_{r=0}^{e}[Y^\beta]\bigl(f_r(a+Y)\bigr)Z^r .
\]
Its coefficient of $Z^e$ is nonzero, so $\deg h\le e$ and $h\ne0$.  If $s\ge t$, the desired inequality $t-q\le s$ is immediate.  Assume now
that $s<t$.  For every
$c\in A$ and every $k<t-s$, the coefficient of $X^k$ in $h(c+X)$ is exactly
the coefficient of $Y^\beta X^k$ in $f((a,c)+(Y,X))$.  Since
$|\beta|+k=s+k<t$, that coefficient vanishes by assumption.  Thus the Taylor
expansion of $h$ at $c$ begins in degree at least $t-s$, and therefore
$(Z-c)^{t-s}$ divides $h$.  Running over $c\in A$ gives
\[
 |A|(t-s)\le\deg h\le e .
\]
By the definition of $q$, this implies $t-s\le q$, namely $t-q\le s$ in
this case as well.  Consequently $f_e(a+Y)$ has no monomial of degree below
$t-q$.  The induction hypothesis gives $f_e=0$, contradicting the choice of
$e$.  Hence $f=0$.
All Taylor coefficients used here are polynomial binomial coefficients, so
the argument is valid in every characteristic.
\end{proof}

\begin{lemma}[triangular substitution eliminates one variable layer]
\label{nf:lem:triangularsubstitutionelimination}
Let $V$ be a set of variables and let $\key:V\to\NN$ be injective.  For a
weight function $\omega:V\to\NN$ and an exponent $b$, write
$\wt_\omega(b)=\sum_v\omega(v)b_v$.  Let $\mathcal G$ be a set of
$K$-algebra endomorphisms of $K[X_v:v\in V]$ such that
\begin{equation}\label{nf:eq:triangularsubstitution}
 \sigma(X_u)-X_u\in K[X_w:\key(w)<\key(u)]
 \qquad(\sigma\in\mathcal G,\ u\in V).
\end{equation}
Fix $N,c_0,D\in\NN$ and two weight functions $\omega,\omega'$ which agree on
$\{v:\key(v)\ge N\}$.  Assume the following base property: if $f$ is supported
on variables of key below $N$, if $c_0<2\tau$ and $\wt_\omega(b)\le D$ for
every $b\in\supp(f)$, and if $\wt_\omega(c)\ge\tau$ for every
$c\in\supp(\sigma f)$ and every $\sigma\in\mathcal G$, then $f=0$.

Then the same vanishing conclusion holds, for every $n\ge0$, for every $f$
supported on variables of key below $N+n$ and every $\tau$ satisfying
\begin{equation}\label{nf:eq:triangularlayerhypotheses}
 c_0+2\wt_{\omega'}(b)<2\tau,\qquad \wt_\omega(b)\le D
 \quad(b\in\supp(f)),
\end{equation}
and $\wt_\omega(c)\ge\tau$ for every $c\in\supp(\sigma f)$ and every
$\sigma\in\mathcal G$.
\end{lemma}
\begin{proof}
We induct on $n$.  When $n=0$, a nonzero $f$ has an exponent $b$ in its
support, and the first inequality in \eqref{nf:eq:triangularlayerhypotheses}
gives $c_0<2\tau$; the base property applies.

For the induction step, we may suppose that $v$ is the unique variable with
$\key(v)=N+n$; if no such variable exists, the support is already contained
in the preceding layer.  Put $s=\{w:\key(w)<N+n\}$.  By
\eqref{nf:eq:triangularsubstitution}, every $\sigma\in\mathcal G$ preserves
$K[X_w:w\in s]$.  Let $k$ be the largest exponent of $X_v$ occurring in $f$,
and define the leading part
\[
 L=\Lead_{v,k}(f)=\sum_{b\in\supp(f),\,b_v=k}
 f_bX^{b-k e_v}.
\]
Thus $L\ne0$, $L$ is supported in $s$, and no exponent of $L$ contains $v$.

We need the coefficient identity
\begin{equation}\label{nf:eq:leadingcoefficienttransport}
 [X^{c+k e_v}](\sigma f)=[X^c](\sigma L)
 \qquad(\sigma\in\mathcal G,\ c_v=0).
\end{equation}
Indeed, for a monomial $X^b$ with $b_v\le k$, write
$h_\sigma=\sigma(X_v)-X_v$ and $b^\flat=b-b_v e_v$.  Then
\[
 \sigma(X^b)=(X_v+h_\sigma)^{b_v}\sigma(X^{b^\flat}).
\]
Both $h_\sigma$ and $\sigma(X^{b^\flat})$ are supported in $s$.  Expanding
the binomial shows that the only contribution to an exponent whose
$v$-coordinate is $k$ occurs when $b_v=k$ and one chooses $X_v^k$ in the
binomial.  That contribution is exactly $\sigma(X^{b^\flat})$.  Summing over
$b$ proves \eqref{nf:eq:leadingcoefficienttransport}; the case $\sigma=1$
also identifies the coefficients of $L$ with those of $f$.

Every exponent $c$ of $L$ corresponds to $b=c+k e_v$ in $\supp(f)$.  Since
$\omega'(v)=\omega(v)$, the additivity of weighted degree gives
\[
 c_0+2\wt_{\omega'}(c)+2k\omega(v)<2\tau,
 \qquad \wt_\omega(c)+k\omega(v)\le D.
\]
Put $\tau'=\max\{\tau-k\omega(v),0\}$.  These inequalities imply
$c_0+2\wt_{\omega'}(c)<2\tau'$ and $\wt_\omega(c)\le D$.  If
$c\in\supp(\sigma L)$, then \eqref{nf:eq:leadingcoefficienttransport} gives
$c+k e_v\in\supp(\sigma f)$, and hence
$\tau\le\wt_\omega(c)+k\omega(v)$; equivalently
$\wt_\omega(c)\ge\tau'$.  The induction hypothesis therefore applies to $L$
and $\tau'$, giving $L=0$, a contradiction.
\end{proof}

For the remaining lemmas in this subsection, let $\iota$ be finite and index
Witt coordinates by $\mathcal X=\iota\times\{0,\ldots,m\}$.  Write
\begin{equation}\label{nf:eq:twoWittweights}
 \wt_p(b)=\sum_{l,j}p^jb_{l,j},\qquad
 \wt_{Jp}(b)=\sum_{l,j}jp^jb_{l,j}.
\end{equation}
Let $\mathsf X_l$ be the generic Witt vector with coordinates $X_{l,j}$.
For $a:\iota\to\NN$, denote by $\sigma_a$ the substitution
\begin{equation}\label{nf:eq:integerWitttranslation}
 \sigma_a(X_{l,j})=([a_l]+\mathsf X_l)_j ,
\end{equation}
where $[a_l]$ is the image of the integer $a_l$ in the Witt ring.

\begin{theorem}[integer Witt translations and high-order vanishing]
\label{nf:thm:integerWittgrid}
Let $K$ have characteristic $p$, and assume $B<p$ and $2|\iota|d<B$.  Let
$f\in K[X_{l,j}:(l,j)\in\mathcal X]$ satisfy
\begin{equation}\label{nf:eq:integerWittinputweights}
 2\wt_{Jp}(b)<p^m,\qquad \wt_p(b)\le d p^m
 \qquad(b\in\supp(f)).
\end{equation}
Suppose that for every $a:\iota\to\NN$ with $1\le a_l\le B$, every exponent
$c$ occurring in $\sigma_a f$ satisfies $\wt_p(c)\ge p^m$.  Then $f=0$.
\end{theorem}
\begin{proof}
We first record the triangular form of \eqref{nf:eq:integerWitttranslation}.
For arbitrary Witt vectors $Y,U$, the universal addition law gives
\begin{equation}\label{nf:eq:Wittadditionlastcoordinate}
 (Y+U)_j=(Y+\init_jU)_j+U_j,
\end{equation}
where $\init_jU$ retains only the coordinates below $j$.  To see this,
separate both sides at level $j$: the two tails beginning at level $j$ are a
$j$-fold Verschiebung, their sum has zero coordinates below $j$, and its
level-$j$ coordinate is $Z_j+U_j$ with $Z=Y+\init_jU$.  Adding the initial
part of $Z$ proves the identity.  Applying it with $Y=[a_l]$ and
$U=\mathsf X_l$ shows that $\sigma_a(X_{l,j})-X_{l,j}$ involves only
coordinates of levels below $j$.  At level zero, Witt addition is ordinary
addition, so
\begin{equation}\label{nf:eq:integerWittzerolevel}
 \sigma_a(X_{l,0})=a_l+X_{l,0}.
\end{equation}

Choose a linear ordering of $\iota$ and define
$\key(l,j)=j|\iota|+\rank(l)$.  This is injective.  Put
$\omega(l,j)=p^j$, and let $\omega'(l,j)$ be zero at level zero and $p^j$
otherwise.  We apply Lemma
\ref{nf:lem:triangularsubstitutionelimination} with $N=|\iota|$,
$c_0=p^m$, $D=d p^m$, and all $\sigma_a$ with $1\le a_l\le B$.

For the base property, a polynomial supported below key $N$ involves only the
zero-level variables.  By \eqref{nf:eq:integerWittzerolevel}, $\sigma_a$ is
then the ordinary translation $X_{l,0}\mapsto a_l+X_{l,0}$, and $\wt_p$ is
ordinary total degree.  Let $A=\{1,\ldots,B\}\subseteq K$; because $B<p$ and
$\operatorname{char}K=p$, this set has $B$ elements.  If $\deg f\le d p^m$
and $p^m<2\tau$, then
\[
 2|\iota|d p^m+p^m\le B p^m<2B\tau,
\]
so $|\iota|d p^m<B\tau$.  Theorem~\ref{nf:thm:gridmultiplicity}, with degree
$d p^m$ and threshold $\tau$, proves the base property.

At the top level we take $\tau=p^m$.  For every input exponent,
$\wt_{\omega'}(b)\le\wt_{Jp}(b)$, because $p^j\le jp^j$ for $j\ge1$.  Hence
\eqref{nf:eq:integerWittinputweights} implies
$p^m+2\wt_{\omega'}(b)<2p^m$.  Every variable has key below
$N+m|\iota|$, and the assumed lower bound on every $\supp(\sigma_a f)$ is
exactly the remaining hypothesis.  Lemma
\ref{nf:lem:triangularsubstitutionelimination} therefore gives $f=0$.
\end{proof}

\begin{lemma}[dual-function reduction for coefficient submodules]
\label{nf:lem:coefficientdualreduction}
Let $A$ be a commutative $K$-algebra of characteristic $p$, let
$Z\subseteq A$ be a $K$-submodule, and let $G$ be a polynomial in the Witt
coordinates $\mathcal X$ with coefficients in $A$.  Assume $B<p$ and
$2|\iota|d<B$.  Suppose that whenever $G_b\notin Z$, the two inequalities in
\eqref{nf:eq:integerWittinputweights} hold.  Suppose also that, for every
$1\le a_l\le B$ and every output exponent $c$,
\begin{equation}\label{nf:eq:submodulehighorderassumption}
 [X^c](\sigma_aG)\notin Z
 \quad\Longrightarrow\quad \wt_p(c)\ge p^m .
\end{equation}
Then $G_b\in Z$ for every $b$.
\end{lemma}
\begin{proof}
Suppose $G_\gamma\notin Z$.  Its image in $A/Z$ is nonzero.  Extending a
linear functional from the line generated by that image to a basis of $A/Z$,
and composing with the quotient map, gives a $K$-linear map $L:A\to K$ such
that
\[
 L(Z)=0,\qquad L(G_\gamma)\ne0.
\]
Apply $L$ coefficientwise to obtain a polynomial $f=L_*(G)$ over $K$.  If
$b\in\supp(f)$, then $G_b\notin Z$, so $f$ satisfies
\eqref{nf:eq:integerWittinputweights}.

The coordinates of $[a_l]+\mathsf X_l$ are universal polynomials with
integer coefficients.  Consequently substitution commutes with the
coefficientwise application of $L$:
\[
 \sigma_a f=L_*(\sigma_aG).
\]
If $c\in\supp(\sigma_a f)$, the coefficient of $X^c$ in $\sigma_aG$ cannot
belong to $Z$, since $L$ would otherwise kill it.  Assumption
\eqref{nf:eq:submodulehighorderassumption} therefore gives
$\wt_p(c)\ge p^m$.  Theorem~\ref{nf:thm:integerWittgrid} now yields $f=0$,
contradicting $[X^\gamma]f=L(G_\gamma)\ne0$.
\end{proof}

\begin{theorem}[truncated formal inverse with coefficient control]
\label{nf:thm:truncatedformalinverse}
Let $A$ be a commutative $K$-algebra and let
$\Phi:\ZZ\to\{\text{$K$-submodules of $A$}\}$ be monotone, with
$1\in\Phi(0)$ and $\Phi(a)\Phi(b)\subseteq\Phi(a+b)$.  Fix $c\ge0$ and a
finite variable set $\iota$.  Let $h_i\in A[X_l:l\in\iota]$ have zero
constant term and all coefficients in $\Phi(c)$.  Put
$L_{il}=[X_l]h_i$, and suppose $BL=1$ for a matrix $B$ with entries in
$\Phi(c)$.  For every $T\ge1$ there are polynomials $g_i\in A[Y_l]$, with
zero constant term, such that
\begin{equation}\label{nf:eq:formalinversecoefficients}
 [Y^a]g_i\in\Phi(3c|a|)\qquad(a\ne0),
\end{equation}
and every exponent occurring in either $h(g(Y))-Y$ or $g(h(X))-X$ has total
degree greater than $T$.
\end{theorem}
\begin{proof}
Since $\iota$ is finite, $BL=1$ also gives $LB=1$.  We construct the right
inverse one homogeneous degree at a time, using the stronger bound
\begin{equation}\label{nf:eq:formalinversestrongerbound}
 [Y^a]g_i^{(r)}\in\Phi\bigl((3|a|-2)c\bigr)
 \qquad(1\le|a|\le r).
\end{equation}
For $r=1$, take $g^{(1)}=BY$.  Its coefficients lie in $\Phi(c)$, and
$h(g^{(1)})-Y$ has no terms of degree at most one.

Assume that $g^{(r)}$ has degrees at most $r$, satisfies
\eqref{nf:eq:formalinversestrongerbound}, and that
$E^{(r)}:=h(g^{(r)}(Y))-Y$ is supported in degrees greater than $r$.  Let
$E_{r+1}$ be its homogeneous component of degree $d:=r+1$, and define
\begin{equation}\label{nf:eq:formalinverseNewtonstep}
 g^{(r+1)}=g^{(r)}-B E_{r+1}.
\end{equation}
A coefficient of $E_{r+1}$ comes only from a monomial of $h$ of degree
$s\ge2$: the linear--linear part cancels because $LB=1$, and a linear term of
$h$ cannot raise an internal degree at most $r$ to degree $r+1$.  If the
internal output degrees are $e_1,\ldots,e_s$, then $e_j\ge1$ and
$\sum_je_j=d$.  The induction hypothesis and multiplicativity of $\Phi$ give
the coefficient bound
\[
 c+\sum_{j=1}^s(3e_j-2)c=(3d+1-2s)c\le(3d-3)c .
\]
Multiplication by $B$ adds at most $c$, so the new degree-$d$ coefficients
in \eqref{nf:eq:formalinverseNewtonstep} lie in $\Phi((3d-2)c)$.  Thus
\eqref{nf:eq:formalinversestrongerbound} holds at $r+1$.

Taylor expansion in the perturbation $-BE_{r+1}$ gives
\[
 h(g^{(r+1)})=h(g^{(r)})-LB E_{r+1}+R
 =Y+(E^{(r)}-E_{r+1})+R,
\]
where $R$ is supported in degrees greater than $r+1$: every term containing
the perturbation already has degree at least $r+1$, and every term other
than the single-linear perturbation has at least one further factor of
positive degree.  Hence the new residual is supported above degree $r+1$.
Iterate to $r=T$ and relax $(3|a|-2)c\le3c|a|$ to obtain
\eqref{nf:eq:formalinversecoefficients}.

It remains to reverse the composition.  In the monoid of degree-$T$ jets
with invertible linear part, the construction just given supplies a right
inverse to every map.  If $g$ has right inverse $u$, then $gu=1$.  From
$hg=1$ we obtain $h=h(gu)=(hg)u=u$, and therefore $gh=gu=1$.  This proves
the left-inverse identity modulo degrees greater than $T$.
\end{proof}

\paragraph{Weighted matrix change.}
For a coordinate polynomial $Q$ in variables $X_{l,r}$, Witt vectors
$x_l$, and a matrix $\nu_{lk}$, define
\begin{equation}\label{nf:eq:directionalexpansion}
 \mathscr E_{x,\nu}Q
 =Q\Bigl(\bigl(x_l+\sum_k\nu_{lk}\mathsf Y_k\bigr)_r\Bigr),
\end{equation}
a polynomial in the coordinates of the generic vectors $\mathsf Y_k$.  Its
$I$-coefficient is denoted $[\mathscr E_{x,\nu}Q]_I$.  For an exponent $I$
on a finite direction set, put
\[
 M_l(I)=\sum_rp^rI_{l,r},\qquad
 \operatorname{ind}_\Gamma(I)=\sum_{l,r}p^r(\Gamma-2r)I_{l,r}.
\]
The second sum is over all directions $l$; when $\Gamma\ge2m$ it is a
nonnegative integer.

\begin{theorem}[universal weighted matrix-change coefficients]
\label{nf:thm:weightedmatrixchange}
Let $\kappa,\mu$ be finite and $\Gamma\ge2m$.  There are universal polynomials
$M_{I',I}$ in the coordinates of a generic $\kappa\times\mu$ Witt matrix $a$
with the following properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item For every $x,\nu,Q$ and every output exponent $I$ on $\mu$,
\begin{equation}\label{nf:eq:matrixchangecoefficients}
 [\mathscr E_{x,\nu a}Q]_I
 =\sum_{I'}[\mathscr E_{x,\nu}Q]_{I'}\,M_{I',I}(a).
\end{equation}
The sum is over the finite support of $\mathscr E_{x,\nu}Q$.  If
$\mathsf T_xQ=Q(x+\mathsf Y)$, then also
\begin{equation}\label{nf:eq:shiftmatrixchangecoefficients}
 [\mathscr E_{x,a}Q]_I
 =\sum_{I'}[\mathsf T_xQ]_{I'}\,M_{I',I}(a).
\end{equation}
\item Every exponent $b$ occurring in $M_{I',I}$ satisfies
\begin{equation}\label{nf:eq:matrixchangerowcolmass}
 \sum_qM_{(i,q)}(b)=M_i(I'),\qquad
 \sum_iM_{(i,q)}(b)=M_q(I),
\end{equation}
and, writing $B(b)=\sum_{i,q,r}rp^rb_{(i,q),r}$,
\begin{equation}\label{nf:eq:matrixchangeindexloss}
 \operatorname{ind}_\Gamma(I')+2B(b)
 \le\operatorname{ind}_\Gamma(I).
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Let $R$ be the polynomial ring in the coordinates $A_{(i,q),r}$ of $a$, and
adjoin output coordinates $Z_{q,r}$.  Define
\[
 \mathsf R_i(a)=\sum_q C(a_{iq})\mathsf Z_q,
 \qquad
 U_{I'}(a,Z)=\prod_{i,r}\bigl(\mathsf R_i(a)\bigr)_r^{I'_{i,r}} .
\]
Set $M_{I',I}=[Z^I]U_{I'}$.  Matrix associativity gives
\[
 x_l+\sum_i\nu_{li}\mathsf R_i(a)
 =x_l+\sum_q(\nu a)_{lq}\mathsf Z_q .
\]
Substituting $\mathsf Y_i=\mathsf R_i(a)$ in
\eqref{nf:eq:directionalexpansion} and expanding its coefficients proves
\eqref{nf:eq:matrixchangecoefficients}.  The same substitution applied to
$Q(x+\mathsf Y)$ proves \eqref{nf:eq:shiftmatrixchangecoefficients}.

For the weight assertions, fix integer parameters $r_i,c_q$.  On exponents
$b$ of $R$, use the additive weight
\[
 \vartheta_{r,c}(b)=2B(b)+
 \sum_i r_i\sum_qM_{(i,q)}(b)+
 \sum_qc_q\sum_iM_{(i,q)}(b),
\]
and on output exponents use
\[
 \omega(I)=\operatorname{ind}_\Gamma(I)+\sum_qc_qM_q(I).
\]
Let $\Phi_n$ be the $\vartheta_{r,c}$-support filtration.  We verify the
hypothesis \eqref{nf:eq:Ngamma} for $\mathsf R_i(a)$, with parameter
$\Gamma-r_i$.  The constant Witt vector $C(a_{iq})$ has parameter
$-(r_i+c_q)$: at output exponent zero its level-$s$ coefficient is
$A_{(i,q),s}$, of $\vartheta$-weight $p^s(2s+r_i+c_q)$, exactly the required
bound.  The generic vector $\mathsf Z_q$ has parameter $\Gamma+c_q$: at the
singleton output exponent its coefficient is $1$, and the required bound is
$0$.  Lemma~\ref{nf:lem:supportWittoperations} preserves these parameters
under Witt multiplication and addition, proving
$\mathscr N_{\Gamma-r_i}(\mathsf R_i(a))$.

Lemma~\ref{nf:lem:weightedcoordinatesubstitution}, applied to $U_{I'}$,
therefore gives, for every $b$ in the support of $M_{I',I}$,
\begin{equation}\label{nf:eq:parametricmatrixweight}
\begin{aligned}
 &2B(b)+\sum_i r_i\Bigl(\sum_qM_{(i,q)}(b)-M_i(I')\Bigr)\\
 &\qquad+\sum_qc_q\Bigl(\sum_iM_{(i,q)}(b)-M_q(I)\Bigr)
 \le\operatorname{ind}_\Gamma(I)-\operatorname{ind}_\Gamma(I').
\end{aligned}
\end{equation}
Taking $r=c=0$ yields \eqref{nf:eq:matrixchangeindexloss}.  To prove the
first equality in \eqref{nf:eq:matrixchangerowcolmass}, fix $i_0$ and put
$d=\sum_qM_{(i_0,q)}(b)-M_{i_0}(I')$.  Choose $r_{i_0}=\pm(C+1)$, where
$C=\operatorname{ind}_\Gamma(I)-\operatorname{ind}_\Gamma(I')$, and all
other parameters zero.  If $d\ne0$, one of the two signs makes the left side
of \eqref{nf:eq:parametricmatrixweight} greater than $C$, a contradiction.
Thus $d=0$.  The column equality is obtained identically by varying one
$c_q$.
\end{proof}

\begin{lemma}[Laurent degree detects low input mass]
\label{nf:lem:Laurentlowmass}
Let $F\in A[Y_{l,r}][Z_{q,r}]$ be a nested polynomial, where $A$ is a
commutative ring, $l\in\iota$, $q\in\kappa$, and $0\le r\le m$.  Fix
$k\in\kappa$ and let $\Lambda$ fix $A$ and act on the two displayed variable
families by
\begin{equation}\label{nf:eq:Laurenttransformation}
 \Lambda(Y_{l,r})=t^{-p^r}Y_{l,r},\qquad
 \Lambda(Z_{q,r})=
 \begin{cases}
  t^{p^r}Z_{q,r},&q=k,\\
  Z_{q,r},&q\ne k.
 \end{cases}
\end{equation}
For an output exponent $I$ on the $Z$-variables and an input exponent $c$ on
the $Y$-variables, the corresponding coefficient in $A$ satisfies
\begin{equation}\label{nf:eq:Laurentcoefficient}
 [Z^IY^c]\Lambda(F)=F_{I,c}\,
 t^{M_k(I)-\wt_p(c)} .
\end{equation}
Suppose that $\Lambda(F)$ has Laurent degree at most $Tp^m$ in $t$, and that
$(T+1)p^m\le M_k(I)$.  Then every $c$ in the support of the coefficient
$F_I$ satisfies $\wt_p(c)\ge p^m$.
\end{lemma}
\begin{proof}
Under $\Lambda$, an output monomial $Z^I$ acquires $t$-exponent $M_k(I)$,
while an input monomial $Y^c$ acquires $t$-exponent $-\wt_p(c)$.  This proves
\eqref{nf:eq:Laurentcoefficient}.  If $\wt_p(c)<p^m$, then
\[
 M_k(I)-\wt_p(c)>(T+1)p^m-p^m=Tp^m .
\]
The assumed upper Laurent degree forces the coefficient in
\eqref{nf:eq:Laurentcoefficient} to vanish.  Since the power of $t$ is
nonzero, $F_{I,c}=0$, so $c$ cannot belong to the support of $F_I$.
\end{proof}

\begin{theorem}[the high-column specialization alternative]
\label{nf:thm:highcolumnspecialization}
Let $\iota,\kappa$ be finite, let $\Gamma\ge2m$, and assume
\begin{equation}\label{nf:eq:highcolumnnumeric}
 B<p,\qquad 2|\iota|d<B .
\end{equation}
Let $Q$ be a $K$-coefficient coordinate polynomial such that
$\wt_p(J)\le d p^m$ for every $J\in\supp(Q)$.  Assume the directional degree
bound
\begin{equation}\label{nf:eq:highcolumndirectionalbound}
 \sum_lM_l(J)\le Tp^m
\end{equation}
for every $1\le a_l\le B$ and every exponent $J$ occurring in
\[
 P_a:=Q\bigl((\mathsf X_l+[a_l]\mathsf Z)_l\bigr),
\]
where $\mathsf X_l$ and $\mathsf Z$ are generic Witt vectors.  Let
$\mathfrak B\subseteq S$ be a $K$-submodule and suppose that
\begin{equation}\label{nf:eq:highcolumninitialrelations}
 [\mathsf T_xQ]_{I'}\in\mathfrak B
 \qquad\text{whenever}\qquad
 \ind_\Gamma(I')<\theta p^m .
\end{equation}
Fix $I$ and $k$ satisfying
\begin{equation}\label{nf:eq:highcolumnindexandmass}
 \ind_\Gamma(I)<(\theta+1)p^m,
 \qquad (T+1)p^m\le M_k(I).
\end{equation}
If $\mathscr W_c(w;\nu_{lq})$ for every $l,q$, then
\begin{equation}\label{nf:eq:highcolumnconclusion}
 [\mathscr E_{x,\nu}Q]_I
 \in\mathfrak B\,\mathsf S_{cd}(w).
\end{equation}
\end{theorem}
\begin{proof}
The argument has four steps: construct one universal nested polynomial,
bound all of its potentially bad coefficients, use the Laurent grading to
exclude low-order translated coefficients, and finally evaluate the
resulting coefficient module.

\smallskip
\noindent\emph{1. Universal extraction.}  Introduce generic Witt constants
$\mathsf C_{lq}$, whose coordinate variables are collectively denoted by
$U$, generic output vectors $\mathsf Z_q$ with coordinates $Z_{q,r}$, and
generic input vectors $\mathsf Y_l$ with coordinates $Y_{l,r}$.  For
$a:\iota\to\NN$, define a generic matrix by
\[
 \nu^{(a)}_{lk}=[a_l]+\mathsf Y_l,\qquad
 \nu^{(a)}_{lq}=\mathsf C_{lq}\quad(q\ne k),
\]
and put
\begin{equation}\label{nf:eq:highcolumnuniversalG}
 G=[\mathscr E_{x,\nu^{(0)}}Q]_I
 \in S[U][Y].
\end{equation}
Substitution functoriality gives both the specialization identity
\begin{equation}\label{nf:eq:highcolumnspecializationidentity}
 [\mathscr E_{x,\nu}Q]_I
 =G\bigl(U=(\nu_{lq})_{q\ne k},\ Y=(\nu_{lk})_l\bigr)
\end{equation}
and $\sigma_aG=[\mathscr E_{x,\nu^{(a)}}Q]_I$, where $\sigma_a$ acts on the
$Y$-coordinates by \eqref{nf:eq:integerWitttranslation}.

\smallskip
\noindent\emph{2. Weights of coefficients outside $\mathfrak B$.}  Apply
Theorem~\ref{nf:thm:weightedmatrixchange} to the generic matrix whose
$k$-column is $\mathsf Y$ and whose other columns are $\mathsf C$.  A
monomial in the resulting expansion has the form
\begin{equation}\label{nf:eq:highcolumnmonomialexpansion}
 [\mathsf T_xQ]_{I'}\,u_b\,U^\beta Y^\gamma,
 \qquad u_b\in K,
\end{equation}
where $\beta+\gamma$ is the split of an exponent $b$ occurring in
$M_{I',I}$.  Let $\mathfrak B[U]$ denote inner polynomials all of whose
scalar coefficients lie in $\mathfrak B$.  If a coefficient of $G$ lies
outside $\mathfrak B[U]$, at least one displayed term has
$[\mathsf T_xQ]_{I'}\notin\mathfrak B$: otherwise $\mathfrak B$'s closure
under $K$-scalar multiplication would put every term in $\mathfrak B[U]$.
By \eqref{nf:eq:highcolumninitialrelations}, this forces
$\theta p^m\le\ind_\Gamma(I')$.  The index-loss identity
\eqref{nf:eq:matrixchangeindexloss} and
\eqref{nf:eq:highcolumnindexandmass} therefore yield
\begin{equation}\label{nf:eq:highcolumnbadindex}
 2B(b)\le\ind_\Gamma(I)-\ind_\Gamma(I')<p^m .
\end{equation}
In particular $2\wt_{Jp}(\gamma)<p^m$.

The row-mass identity in \eqref{nf:eq:matrixchangerowcolmass}, summed over
$l$, gives $\wt_p(b)=\wt_p(I')$.  Witt addition is weighted homogeneous of
total input weight, so specializing one summand to the constants $x$ cannot
increase output weight.  Hence every exponent in $\supp(\mathsf T_xQ)$ has
weight at most $d p^m$, and consequently
\begin{equation}\label{nf:eq:highcolumnbadweight}
 \wt_p(\gamma)+\wt_p(\beta)=\wt_p(I')\le d p^m .
\end{equation}
Thus every outer coefficient outside $\mathfrak B[U]$ satisfies both input
hypotheses of Lemma~\ref{nf:lem:coefficientdualreduction}.

\smallskip
\noindent\emph{3. Laurent obstruction after integer translation.}  Fix $a$
with $1\le a_l\le B$, and retain the full output polynomial
\[
 F_a:=\mathscr E_{x,\nu^{(a)}}Q\in S[U][Y][Z],
 \qquad [Z^I]F_a=\sigma_aG .
\]
Write
\[
 u_l=C(x_l)+\sum_{q\ne k}C(\mathsf C_{lq})\mathsf Z_q
      +\mathsf Y_l\mathsf Z_k .
\]
Witt-ring associativity gives
\[
 F_a=Q\bigl((u_l+[a_l]\mathsf Z_k)_l\bigr).
\]
Apply the Laurent transformation \eqref{nf:eq:Laurenttransformation}, with
$A=S[U]$.  The coordinates of $\Lambda(\mathsf Z_k)$ have upper degrees
$p^r$.  In $\Lambda(\mathsf Y_l\mathsf Z_k)$, the weights $-p^r$ and $p^r$
cancel by weighted homogeneity; all other terms in $\Lambda(u_l)$ have degree
zero.  Thus $\Lambda(u_l)$ has upper degree at most zero in every coordinate.
It follows that
\begin{equation}\label{nf:eq:highcolumnLaurentrealization}
 \Lambda(F_a)=\Phi(P_a),
\end{equation}
where $\Phi$ substitutes the generic base coordinates by the coordinates of
$\Lambda(u_l)$ and the generic direction coordinates by those of
$\Lambda(\mathsf Z_k)$.  By \eqref{nf:eq:highcolumndirectionalbound}, every
monomial of $P_a$ therefore acquires upper Laurent degree at most $Tp^m$.
Addition cannot increase that maximum, so $\Lambda(F_a)$ has upper degree at
most $Tp^m$.

Lemma~\ref{nf:lem:Laurentlowmass}, applied to $F_a$ and the output exponent
$I$, now shows that every nonzero $Y$-coefficient of
$[Z^I]F_a=\sigma_aG$ has exponent $c$ with $\wt_p(c)\ge p^m$.  In particular
this holds whenever that coefficient lies outside $\mathfrak B[U]$.  Lemma
\ref{nf:lem:coefficientdualreduction}, with $A=S[U]$ and
$Z_{\mathrm{mod}}=\mathfrak B[U]$, proves that every coefficient of $G$
belongs to $\mathfrak B[U]$.  Equivalently, every scalar coefficient
$G_{\gamma,\beta}$ belongs to $\mathfrak B$.

\smallskip
\noindent\emph{4. Evaluation in the weighted Witt span.}  Expanding
\eqref{nf:eq:highcolumnspecializationidentity} gives
\begin{equation}\label{nf:eq:highcolumnfinalevaluation}
 [\mathscr E_{x,\nu}Q]_I
 =\sum_{\gamma,\beta}G_{\gamma,\beta}
 \prod_{l,r}(\nu_{lk})_r^{\gamma_{l,r}}
 \prod_{q\ne k}\prod_{l,r}(\nu_{lq})_r^{\beta_{(l,q),r}} .
\end{equation}
By \eqref{nf:eq:wittcoordinatebound}, a coordinate $(\nu_{lq})_r$ lies in
$\mathsf S_{cp^{r-m}}(w)$.  Multiplicativity of the weighted spans therefore
places the outer and inner monomial products in the respective spans
\[
 \mathsf S_{c\wt_p(\gamma)p^{-m}}(w),
 \qquad
 \mathsf S_{c\wt_p(\beta)p^{-m}}(w).
\]
Their product lies in
$\mathsf S_{cd}(w)$ by \eqref{nf:eq:highcolumnbadweight}, and multiplication
by $G_{\gamma,\beta}\in\mathfrak B$ preserves the required module.  The
finite sum in \eqref{nf:eq:highcolumnfinalevaluation} proves
\eqref{nf:eq:highcolumnconclusion}.
\end{proof}

\begin{theorem}[block-triangular transport of relation modules]
\label{nf:thm:blockrelationtransport}
Let $\kappa$ be finite, let $\mathcal A\subseteq\kappa$, and let
$\Gamma\ge2m+2$.  Suppose that $a=(a_{iq})$ is a Witt matrix satisfying
\begin{equation}\label{nf:eq:blocktransportmatrix}
 \mathscr W_c(w;a_{iq})\quad(i,q\in\kappa),\qquad
 a_{iq}=0\quad(i\notin\mathcal A,\ q\in\mathcal A).
\end{equation}
Let $\mathfrak B\subseteq S$ be a $K$-submodule.  Assume that, whenever
\begin{equation}\label{nf:eq:blocktransportinputindices}
 \operatorname{ind}_\Gamma(I')<\theta p^m,
 \qquad \sum_{i\notin\mathcal A}M_i(I')<d,
\end{equation}
the input coefficient $[\mathscr E_{x,\nu}Q]_{I'}$ belongs to
$\mathfrak B$.  Then, for every $I$ satisfying the same two inequalities,
\begin{equation}\label{nf:eq:blockrelationtransport}
 [\mathscr E_{x,\nu a}Q]_I
 \in\mathfrak B\,\mathsf S_{c\theta}(w).
\end{equation}
No invertibility of $a$ is required.
\end{theorem}
\begin{proof}
Apply \eqref{nf:eq:matrixchangecoefficients} and consider one $I'$ and one
exponent $b$ occurring in $M_{I',I}$.  If $b$ contains a variable
$a_{iq,r}$ with $i\notin\mathcal A$ and $q\in\mathcal A$, its value at $a$
is zero by the second part of \eqref{nf:eq:blocktransportmatrix}.  We may
therefore assume that no such variable occurs.

By the row and column identities
\eqref{nf:eq:matrixchangerowcolmass},
\begin{equation}\label{nf:eq:blocktransportexceptionalmass}
\begin{aligned}
 \sum_{i\notin\mathcal A}M_i(I')
 &=\sum_{i\notin\mathcal A}\sum_{q\notin\mathcal A}M_{(i,q)}(b)\\
 &\le\sum_{q\notin\mathcal A}\sum_iM_{(i,q)}(b)
 =\sum_{q\notin\mathcal A}M_q(I)<d .
\end{aligned}
\end{equation}
Also \eqref{nf:eq:matrixchangeindexloss} gives
$\operatorname{ind}_\Gamma(I')\le\operatorname{ind}_\Gamma(I)<\theta p^m$.
Thus the input hypothesis applies to $I'$.

It remains to bound the value of the matrix-change monomial.  Define its
ordinary coordinate weight by
\[
 W(b)=\sum_{i,q,r}p^r b_{(i,q),r}.
\]
The column identity gives $W(b)=\sum_qM_q(I)$.  Since $r\le m$ and
$\Gamma\ge2m+2$, we have $\Gamma-2r\ge2$, and hence
\begin{equation}\label{nf:eq:blocktransportweight}
 W(b)\le\operatorname{ind}_\Gamma(I)<\theta p^m .
\end{equation}
By \eqref{nf:eq:wittcoordinatebound}, each coordinate $a_{iq,r}$ lies in
$\mathsf S_{cp^{r-m}}(w)$.  Multiplicativity of the weighted spans therefore
puts the evaluated monomial in
$\mathsf S_{cW(b)p^{-m}}(w)\subseteq\mathsf S_{c\theta}(w)$.
Its coefficient in $K$ and multiplication by
$[\mathscr E_{x,\nu}Q]_{I'}\in\mathfrak B$ preserve
$\mathfrak B\mathsf S_{c\theta}(w)$.  The finite sum over $I'$ and $b$
proves \eqref{nf:eq:blockrelationtransport}.
\end{proof}

\begin{lemma}[controlled inverse of a triangular Witt matrix]
\label{nf:lem:triangularWittinverse}
Let $\kappa$ be a finite linearly ordered set of cardinality $N\ge1$, and let
$a$ be upper triangular: $a_{iq}=0$ for $q<i$.  Assume that every entry
satisfies $\mathscr W_c(w;a_{iq})$, and that every diagonal entry has an
inverse $a_{ii}'$ with
\begin{equation}\label{nf:eq:triangularunitdiagonal}
 a_{ii}a_{ii}'=1,\qquad
 \mathscr W_c(w;a_{ii}),\quad \mathscr W_c(w;a_{ii}').
\end{equation}
Then $a$ has a two-sided upper-triangular inverse $a^{-1}$, and
\begin{equation}\label{nf:eq:triangularWittinverse}
 \mathscr W_{2Nc}(w;(a^{-1})_{iq})\qquad(i,q\in\kappa).
\end{equation}
\end{lemma}
\begin{proof}
The determinant is $\prod_i a_{ii}$, with inverse $\prod_i a_{ii}'$.
Lemma~\ref{nf:lem:weightedwittspancalculus}(c) gives bound $Nc$ for both the
determinant and this inverse.  Each adjugate entry is, up to sign, an
$(N-1)\times(N-1)$ minor.  A product of at most $N-1$ entries has bound at
most $(N-1)c$, and addition and signs do not increase a Witt-span bound.
Thus every adjugate entry has bound at most $Nc$.  Multiplication by the
inverse determinant gives \eqref{nf:eq:triangularWittinverse} for
$a^{-1}=\det(a)^{-1}\operatorname{adj}(a)$.

For completeness, triangularity of the inverse also follows by induction on
$N$ from the block formula
\[
 \begin{pmatrix}\alpha&\beta\\0&D\end{pmatrix}^{-1}
 =\begin{pmatrix}\alpha^{-1}&-\alpha^{-1}\beta D^{-1}\\0&D^{-1}
 \end{pmatrix}.
\]
The adjugate identity gives both one-sided inverse laws, so no separate
inverse matrix has been postulated.
\end{proof}

\begin{theorem}[unit-row transport through a triangular frame]
\label{nf:thm:unitrowframetransport}
Let $N\ge1$, $0\le j\le N$, and $\Gamma\ge2m+2$.  Let $u,v$ be units, let
$\sigma_k\le g$ be natural exponents, and let $e_l$ be integers.  Suppose
that an upper-triangular matrix $B$ and matrices $V,Y$ satisfy
\begin{equation}\label{nf:eq:unitrowframerelation}
 u v^{\sigma_k}V_{lk}
 =\sum_{i=0}^{N-1}(uY_{li}+e_lZ_i)B_{ik}
 \qquad(0\le l,k<N),
\end{equation}
where $Z_i$ is an additional row of Witt vectors.  Put
\begin{equation}\label{nf:eq:unitrowmodifiedframe}
 \widetilde V_{li}=Y_{li}+e_lZ_i u^{-1},\qquad
 A_{ik}=B_{ik}v^{-\sigma_k}.
\end{equation}
Then $\operatorname{diag}(x)V=\operatorname{diag}(x)\widetilde V A$ for
every family $x_l$.  Assume moreover that
\[
 \mathscr W_g(w;B_{ik}),\qquad
 \mathscr W_g(w;v),\qquad \mathscr W_g(w;v^{-1}),
\]
and that every $B_{ii}$ has an inverse with the same bound $g$.  Then $A$ has
an upper-triangular inverse $R$ whose entries satisfy
$\mathscr W_{2N(g+g^2)}(w;R_{ik})$.

Set $\mathsf V=\operatorname{diag}(x)V$ and
$\mathsf W=\operatorname{diag}(x)\widetilde V$, so that
$\mathsf W=\mathsf VR$.  If the coefficients of $\mathscr E_{x,\mathsf V}Q$
belong to $\mathfrak B$ whenever
$\operatorname{ind}_\Gamma(I)<\theta p^m$ and
$\sum_{i<j}M_i(I)<d$, then
\begin{equation}\label{nf:eq:unitrowtransportconclusion}
 [\mathscr E_{x,\mathsf W}Q]_I
 \in\mathfrak B\,\mathsf S_{2N(g+g^2)\theta}(w)
\end{equation}
for every $I$ satisfying those same two inequalities.
\end{theorem}
\begin{proof}
Multiply \eqref{nf:eq:unitrowframerelation} by
$x_lu^{-1}v^{-\sigma_k}$.  The definitions in
\eqref{nf:eq:unitrowmodifiedframe} give
\[
 x_lV_{lk}=\sum_i x_l\widetilde V_{li}A_{ik},
\]
which is exactly $\mathsf V=\mathsf WA$, and hence $\mathsf W=\mathsf VR$
after right multiplication by $R=A^{-1}$.

Since $\sigma_k\le g$, the product rule gives
$\mathscr W_{g+g^2}(w;A_{ik})$.  The same bound holds for $A_{ii}$ and its
inverse $B_{ii}^{-1}v^{\sigma_i}$.  Lemma
\ref{nf:lem:triangularWittinverse} consequently supplies $R=A^{-1}$ with
entry bound $2N(g+g^2)$.  Apply Theorem
\ref{nf:thm:blockrelationtransport} with $\mathcal A=\{i:i<j\}$.  If
$i\ge j$ and $q<j$, then $q<i$, so triangularity gives $R_{iq}=0$.  Thus
\eqref{nf:eq:blocktransportmatrix} holds with $c=2N(g+g^2)$, and
\eqref{nf:eq:unitrowtransportconclusion} is precisely
\eqref{nf:eq:blockrelationtransport}.
\end{proof}

\begin{lemma}[controlled inverse of a square Witt matrix]
\label{nf:lem:controlledWittmatrixinverse}
Let $\kappa$ be finite of cardinality $N\ge1$.  Suppose every entry of $a$
satisfies $\mathscr W_c(w;a_{iq})$, and that $\det a$ has an inverse $d'$
with
\[
 (\det a)d'=1,\qquad
 \mathscr W_{c_0}(w;\det a),\qquad \mathscr W_{c_0}(w;d').
\]
Then $a$ is invertible and every entry of $a^{-1}$ satisfies
\begin{equation}\label{nf:eq:controlledWittmatrixinverse}
 \mathscr W_{c_0+Nc}(w;(a^{-1})_{iq}).
\end{equation}
\end{lemma}
\begin{proof}
Every adjugate entry is, up to sign, an $(N-1)\times(N-1)$ minor.  Each
product in its expansion has Witt-span bound at most $(N-1)c$, and addition
does not increase that bound.  Multiplication by $d'$ therefore gives bound
$c_0+(N-1)c\le c_0+Nc$.  The identity
$a^{-1}=d'\operatorname{adj}(a)$ proves both inverse laws.
\end{proof}

\paragraph{The three-way coefficient gate.}
For an exponent $I$ on $\{0,\ldots,N-1\}$, write $q=p^m$ and define
\begin{equation}\label{nf:eq:threewaygate}
\begin{aligned}
 \mathsf{Gate}_j(I):\quad
 &\bigl(\exists k,\ Tq\le M_k(I)\bigr)\\
 &\quad\lor\Bigl(\sum_{k=j}^{N-1}M_k(I)+y_jq<(N-j)Tq\Bigr)\\
 &\quad\lor\Bigl(\sum_k\sigma_{jk}M_k(I)
       +\max_k\sigma_{jk}\,q\le G_jq\Bigr).
\end{aligned}
\end{equation}
The three alternatives are called the high-column, low-tail, and determinant
alternatives, respectively.

\begin{lemma}[total mass activates the initial gate]
\label{nf:lem:initialthreewaygate}
Let $1\le j\le N$, and suppose that $a\le\sigma_{jk}$ for every $k<j$ and
\begin{equation}\label{nf:eq:initialsigmabudget}
 T\sum_k\sigma_{jk}+\max_k\sigma_{jk}+(y_j+3)a
 \le G_j+Ta .
\end{equation}
If
\begin{equation}\label{nf:eq:initialtotalmass}
 \sum_kM_k(I)\le\bigl((N-1)T+3\bigr)q,
\end{equation}
then $\mathsf{Gate}_j(I)$ holds.
\end{lemma}
\begin{proof}
Regard all natural numbers as real numbers.  Assume that neither the
high-column nor the low-tail alternative holds.  Thus
$\delta_k:=Tq-M_k(I)>0$ for every $k$, and
\[
 (N-j)Tq\le\sum_{k\ge j}M_k(I)+y_jq .
\]
Subtracting this from \eqref{nf:eq:initialtotalmass} gives
\[
 \sum_{k<j}M_k(I)\le\bigl((j-1)T+3+y_j\bigr)q .
\]
Consequently
\[
 X:=\sum_{k<j}\delta_k
 =jTq-\sum_{k<j}M_k(I)\ge(T-3-y_j)q .
\]
Since $a\le\sigma_{jk}$ on the prefix and $\delta_k>0$ everywhere,
\[
 aX\le\sum_{k<j}\sigma_{jk}\delta_k
 \le\sum_k\sigma_{jk}\delta_k .
\]
It follows that
\begin{align*}
 \sum_k\sigma_{jk}M_k(I)+\max_k\sigma_{jk}\,q
 &=Tq\sum_k\sigma_{jk}+\max_k\sigma_{jk}\,q
   -\sum_k\sigma_{jk}\delta_k\\
 &\le\Bigl(T\sum_k\sigma_{jk}+\max_k\sigma_{jk}
   -(T-3-y_j)a\Bigr)q\\
 &\le G_jq ,
\end{align*}
where the last step is \eqref{nf:eq:initialsigmabudget}.  Thus the determinant
alternative holds.
\end{proof}

\begin{lemma}[index bound controls total coordinate mass]
\label{nf:lem:indextotalmass}
Let $\Gamma=\Gamma_{m,D,N}$ and $\Theta=\Theta_{m,D,N}$ be as in
\eqref{nf:eq:scheduleparameters}.  Assume $D+1\le T$, $\theta'\le\Theta$, and
$\operatorname{ind}_\Gamma(I)<(\theta'+1)p^m$.  Then
\begin{equation}\label{nf:eq:indextotalmass}
 \sum_kM_k(I)\le\bigl((N-1)T+3\bigr)p^m .
\end{equation}
\end{lemma}
\begin{proof}
Since $\Gamma-2r\ge\Gamma-2m$ for $r\le m$,
\begin{equation}\label{nf:eq:indexmasscomparison}
 (\Gamma-2m)\sum_kM_k(I)\le\operatorname{ind}_\Gamma(I).
\end{equation}
Put $E=(N-1)(D+1)$.  Then
$\Gamma=2m(E+3)+2$ and $\Gamma-2m=2m(E+2)+2$.  Moreover
\[
 \theta'+1\le\Gamma(E+1)+1\le(E+3)(\Gamma-2m),
\]
because the difference between the last two expressions is
$2m(E+3)+3$.  Substitution into \eqref{nf:eq:indexmasscomparison} gives
$\sum_kM_k(I)<(E+3)p^m$.  Finally $E\le(N-1)T$ by $D+1\le T$, proving
\eqref{nf:eq:indextotalmass}.
\end{proof}

\begin{theorem}[initial shift propagation through the first frame]
\label{nf:thm:initialshiftpropagation}
Fix $N,D,T,j_1$ with $1\le j_1\le N$ and $D+1\le T$, and let
$\Gamma=\Gamma_{m,D,N}$, $\Theta=\Theta_{m,D,N}$, and $\theta'\le\Theta$.
Assume the prefix and determinant-budget hypotheses of Lemma
\ref{nf:lem:initialthreewaygate} at $j=j_1$.  Let $V,R$ be $N\times N$ Witt
matrices with $VR=1$ and $\mathscr W_c(w;R_{ik})$ for every entry.  If
\begin{equation}\label{nf:eq:initialshiftinput}
 [\mathscr E_{x,V}Q]_{I'}\in\mathfrak B
 \quad\text{whenever}\quad
 \operatorname{ind}_\Gamma(I')<(\theta'+1)p^m
 \ \text{and}\ \mathsf{Gate}_{j_1}(I'),
\end{equation}
then
\begin{equation}\label{nf:eq:initialshiftoutput}
 [\mathsf T_xQ]_I\in
 \mathfrak B\,\mathsf S_{c(\theta'+1)}(w)
 \qquad\bigl(\operatorname{ind}_\Gamma(I)<(\theta'+1)p^m\bigr).
\end{equation}
\end{theorem}
\begin{proof}
Because $VR=1$, we have $\mathscr E_{x,VR}Q=\mathsf T_xQ$.  Apply
\eqref{nf:eq:matrixchangecoefficients} to the matrix $R$, and consider a
nonzero term indexed by $I'$ and an exponent $b$ in $M_{I',I}$.  The index
loss \eqref{nf:eq:matrixchangeindexloss} gives
$\operatorname{ind}_\Gamma(I')\le\operatorname{ind}_\Gamma(I)
<(\theta'+1)p^m$.  Lemma~\ref{nf:lem:indextotalmass}, followed by Lemma
\ref{nf:lem:initialthreewaygate}, shows $\mathsf{Gate}_{j_1}(I')$.  Hence the
input coefficient at $I'$ belongs to $\mathfrak B$.

For the matrix-change factor, put
\[
 W(b)=\sum_{i,k,r}p^rb_{(i,k),r}.
\]
The column identity gives
\[
 W(b)=\sum_kM_k(I).
\]
Since
$\Gamma-2m\ge1$, \eqref{nf:eq:indexmasscomparison} yields
$W(b)\le(\theta'+1)p^m$.  Evaluating its coordinates using
$\mathscr W_c(w;R_{ik})$ therefore places it in
$\mathsf S_{c(\theta'+1)}(w)$.  Multiplication and the finite sum prove
\eqref{nf:eq:initialshiftoutput}.
\end{proof}

\begin{lemma}[one-step descent of the three-way gate]
\label{nf:lem:gateonestepdescent}
Put $q=p^m$ and $N=s+r$, and fix $0\le j<N$.  Write
$\sigma_k=\sigma_{j+1,k}$, $\bar\sigma=\max_k\sigma_k$, and
$\Delta y=\max\{y_{j+1}-y_j,0\}$.  Assume the one-step budget
\begin{equation}\label{nf:eq:gateonestepbudget}
 T\sum_k\sigma_k+\sigma_j\Delta y+\bar\sigma\le G_{j+1}.
\end{equation}
If $I$ satisfies the low-tail alternative at stage $j$, namely
\begin{equation}\label{nf:eq:gateonestepcurrenttail}
 \sum_{i=j}^{N-1}M_i(I)+y_jq<(N-j)Tq,
\end{equation}
then $\mathsf{Gate}_{j+1}(I)$ holds.
\end{lemma}
\begin{proof}
If a high column exists, or if the low-tail alternative already holds at
$j+1$, there is nothing to prove.  Otherwise $M_k(I)<Tq$ for every $k$ and
\begin{equation}\label{nf:eq:gateonestepnexttailfailure}
 (N-j-1)Tq\le\sum_{i=j+1}^{N-1}M_i(I)+y_{j+1}q .
\end{equation}
Subtracting \eqref{nf:eq:gateonestepnexttailfailure} from
\eqref{nf:eq:gateonestepcurrenttail}, after regarding all quantities as
integers, gives
\[
 M_j(I)+y_jq<Tq+y_{j+1}q .
\]
Consequently $M_j(I)\le Tq+\Delta y\,q$, while $M_k(I)\le Tq$ for $k\ne j$.
Splitting off the $j$-term yields
\begin{align*}
 \sum_k\sigma_kM_k(I)+\bar\sigma q
 &\le Tq\sum_k\sigma_k+\sigma_j\Delta y\,q+\bar\sigma q\\
 &\le G_{j+1}q,
\end{align*}
where the last inequality is \eqref{nf:eq:gateonestepbudget}.  Thus the
determinant alternative holds at stage $j+1$.
\end{proof}

\begin{theorem}[uniform tail-frame induction]
\label{nf:thm:tailframeinduction}
Let $0\le j<N$, $\Gamma\ge2m+2$, and adopt the one-step budget
\eqref{nf:eq:gateonestepbudget}.  Let $V_j,V_{j+1},M$ be $N\times N$ Witt
matrices satisfying
\begin{equation}\label{nf:eq:tailframeinverse}
 MV_{j+1}=V_{j+1}M=1,
\end{equation}
and suppose that $V_j$ and $V_{j+1}$ agree in every column $k<j$.  Assume
$\mathscr W_c(w;M_{il})$ and $\mathscr W_d(w;(V_j)_{li})$ for all entries.
If
\begin{equation}\label{nf:eq:tailframeinput}
 [\mathscr E_{x,V_{j+1}}Q]_{I'}\in\mathfrak B
\end{equation}
whenever $\ind_\Gamma(I')<(\theta'+1)p^m$ and
$\mathsf{Gate}_{j+1}(I')$, then
\begin{equation}\label{nf:eq:tailframeoutput}
 [\mathscr E_{x,V_j}Q]_I
 \in\mathfrak B\,\mathsf S_{(c+d)(\theta'+1)}(w)
\end{equation}
for every $I$ with $\ind_\Gamma(I)<(\theta'+1)p^m$ and the current-tail
inequality \eqref{nf:eq:gateonestepcurrenttail}.
\end{theorem}
\begin{proof}
Define $a=MV_j$.  By \eqref{nf:eq:tailframeinverse},
$V_{j+1}a=V_j$.  If $i\ge j$ and $k<j$, the agreement of the two frames in
column $k$ gives
\[
 a_{ik}=(MV_j)_{ik}=(MV_{j+1})_{ik}=\delta_{ik}=0,
\]
because $k<i$.  Thus $a$ satisfies the block-triangular hypothesis of
Theorem~\ref{nf:thm:blockrelationtransport} for
$\mathcal A=\{0,\ldots,j-1\}$.  Its entries have Witt-span bound $c+d$ by
the product and sum rules.

For an intermediate exponent $I'$, the exceptional mass in that theorem is
$\sum_{i\ge j}M_i(I')$.  When it satisfies the current-tail inequality,
Lemma~\ref{nf:lem:gateonestepdescent} gives
$\mathsf{Gate}_{j+1}(I')$, so hypothesis \eqref{nf:eq:tailframeinput}
applies.  Theorem~\ref{nf:thm:blockrelationtransport}, with
$\theta=\theta'+1$ and
$d_0=(N-j)Tp^m-y_jp^m$, therefore gives exactly
\eqref{nf:eq:tailframeoutput}.  The matrix $M$ is the same at every stage;
only $V_j$ changes, so the complexity factor $c+d$ does not accumulate down
the tail.
\end{proof}

\begin{lemma}[triangular mass forces a large zero-level diagonal]
\label{nf:lem:triangularzeroleveldiagonal}
Let $a_{ikr}\in\NN$ be supported on $0\le i,k<N$, $0\le r\le m$, and
assume $a_{ikr}=0$ whenever $i>k$.  Define
\[
 t_{ik}=\sum_{r=0}^mp^ra_{ikr},\qquad
 B=\sum_{i,k,r}rp^ra_{ikr}.
\]
Fix $j\le N$ and $T,y$, and suppose that every row and column has mass at
most $Tp^m$, that
\begin{equation}\label{nf:eq:triangulartailmass}
 (N-j)Tp^m\le\sum_{i=j}^{N-1}\sum_{k=0}^{N-1}t_{ik}+yp^m,
\end{equation}
and that $2B<p^m$.  Then, for every $j\le i<N$,
\begin{equation}\label{nf:eq:zeroleveldiagonallower}
 (T-2y-1)p^m\le a_{ii0},
\end{equation}
where the left side is to be read as its nonnegative part if $T<2y+1$.
\end{lemma}
\begin{proof}
We first isolate a purely combinatorial estimate.  Let $(t_{ik})$ be any
nonnegative upper triangular matrix with row and column sums at most $P$, and
suppose that
\[
 (N-j)P\le\sum_{i=j}^{N-1}\sum_kt_{ik}+Y .
\]
Fix $i\ge j$, and write
\[
 \mathcal A=\{r:j\le r<i\},\qquad
 \mathcal C=\{r:i<r<N\}.
\]
The fixed row has only its diagonal and columns in $\mathcal C$.  Every row
indexed by $\mathcal C$ is supported in columns in $\mathcal C$.  Consequently
\begin{align*}
 \sum_{r=j}^{N-1}\sum_kt_{rk}
 &\le t_{ii}+\sum_{k\in\mathcal C}t_{ik}
   +|\mathcal A|P+\sum_{r\in\mathcal C}\sum_{k\in\mathcal C}t_{rk}\\
 &\le t_{ii}+|\mathcal A|P
   +\sum_{k\in\mathcal C}\sum_rt_{rk}\\
 &\le t_{ii}+(|\mathcal A|+|\mathcal C|)P
 \le t_{ii}+(N-j-1)P .
\end{align*}
The second inequality enlarges the inner row sum to all rows and then uses the
column bound.  Comparing with the assumed lower bound gives
\begin{equation}\label{nf:eq:singlediagonalmass}
 P\le t_{ii}+Y .
\end{equation}

Now take $P=Tp^m$, $Y=yp^m$, and the $t_{ik}$ in the statement.  For a
diagonal entry,
\[
 t_{ii}=a_{ii0}+\sum_{r=1}^mp^ra_{iir}
 \le a_{ii0}+B,
\]
because $p^r\le rp^r$ for $r\ge1$.  Equation
\eqref{nf:eq:singlediagonalmass} therefore yields
\[
 Tp^m\le a_{ii0}+B+yp^m .
\]
After regarding all terms as real numbers and using $2B<p^m$, we obtain
\[
 2a_{ii0}>(2T-2y-1)p^m\ge2(T-2y-1)p^m .
\]
This proves \eqref{nf:eq:zeroleveldiagonallower}; if its displayed left side
is negative, there is nothing to prove.
\end{proof}

\begin{lemma}[coordinates of a quotient by a Witt-unit power]
\label{nf:lem:wittunitpowerquotient}
Let $S$ be a field extension of $K$, and let $u=w_o$ and $z=w_{o'}$ be two
members of the generating family.  Suppose $u_0\ne0$, $\sigma\ge0$, and
$a u^\sigma=z$ in $W_{m+1}(S)$.  Then, for every $0\le j\le m$,
\begin{equation}\label{nf:eq:wittunitpowerquotient}
 u_0^{\sigma(j+1)p^j}a_j
 \in\mathsf S_{(1+\sigma j)p^{j-m}}(w).
\end{equation}
\end{lemma}
\begin{proof}
Write $t=[u_0^\sigma]$ and $\tau=[u_0^{-\sigma}]$ for Teichmüller lifts, and
put $D=t-u^\sigma$.  Then $\tau t=1$ and $D_0=0$.  The given equation implies
$a t=z+aD$, hence
\[
 a=\tau z+a\tau D .
\]
Iterating this identity $j+1$ times and multiplying by $t^{j+1}$ gives
\begin{equation}\label{nf:eq:unitquotientiteration}
 t^{j+1}a=\sum_{k=0}^{j}t^{j-k}zD^k
 +t^{j+1}a\tau^{j+1}D^{j+1}.
\end{equation}
If $D_0=0$, then $D$ is in the image of Verschiebung.  Iterating the
Verschiebung multiplication identity shows that $D^{j+1}$ is in the image of
its $(j+1)$-st iterate, so all coordinates of the last term in
\eqref{nf:eq:unitquotientiteration} up to $j$ vanish.

In characteristic $p$, Teichmüller multiplication satisfies
$([s]b)_r=s^{p^r}b_r$; this follows inductively from
$[s]V(b)=V([s^p]b)$.  Taking the $j$-th coordinate in
\eqref{nf:eq:unitquotientiteration} therefore gives
\begin{equation}\label{nf:eq:unitquotientcoordinate}
 u_0^{\sigma(j+1)p^j}a_j
 =\Bigl(\sum_{k=0}^{j}t^{j-k}zD^k\Bigr)_j .
\end{equation}
The Teichmüller vector $[u_0]$ has only a zero coordinate and hence has
$\mathscr W_1(w)$-bound.  Lemma
\ref{nf:lem:weightedwittspancalculus} consequently gives bounds $\sigma$ for
$t$, $u^\sigma$, and $D$, and bound $1$ for $z$.  The $k$-th summand on the
right of \eqref{nf:eq:unitquotientcoordinate} has bound
\[
 \sigma(j-k)+1+\sigma k=1+\sigma j .
\]
Their sum has the same bound, which is exactly
\eqref{nf:eq:wittunitpowerquotient}.
\end{proof}

\begin{corollary}[clearing a matrix monomial]
\label{nf:cor:clearedmatrixmonomial}
Let $a_{ik},b_{ik}\in W_{m+1}(S)$ and $v\in W_{m+1}(S)$ satisfy
$v_0\ne0$ and
\[
 a_{ik}v^{\sigma_k}=b_{ik}\qquad(0\le i,k<N).
\]
For exponents $J_{ikr}$ ($0\le r\le m$), put
\[
 A^J=\prod_{i,k,r}a_{ik,r}^{J_{ikr}},\qquad
 W(J)=\sum_{i,k,r}\sigma_k(r+1)p^rJ_{ikr},
\]
\[
 P(J)=\sum_{i,k,r}p^rJ_{ikr},\qquad
 D(J)=\sum_{i,k,r}(1+\sigma_kr)p^rJ_{ikr}.
\]
With generators $(v,b)$, one has
\begin{equation}\label{nf:eq:matrixmonomialrawclearing}
 v_0^{W(J)}A^J\in\mathsf S_{D(J)p^{-m}}(v,b).
\end{equation}
Consequently, if $W(J)\le E$, then
\begin{equation}\label{nf:eq:matrixmonomialcleared}
 v_0^E A^J\in\mathsf S_{(E+P(J))p^{-m}}(v,b).
\end{equation}
\end{corollary}
\begin{proof}
Apply Lemma~\ref{nf:lem:wittunitpowerquotient} to every scalar factor
$a_{ik,r}$, using $b_{ik}$ as the second generator.  Raising the resulting
membership to the power $J_{ikr}$ and multiplying all factors gives
\eqref{nf:eq:matrixmonomialrawclearing}; the clearing exponents and the span
bounds add by Lemma~\ref{nf:lem:weightedwittspancalculus}(a).

Since $v_0$ is the zero coordinate of a generator,
$v_0^q\in\mathsf S_{qp^{-m}}(v,b)$.  Multiply
\eqref{nf:eq:matrixmonomialrawclearing} by $v_0^{E-W(J)}$.  The resulting
bound is $(E-W(J)+D(J))p^{-m}$.  Finally
\[
 D(J)\le P(J)+W(J)
\]
because $1+\sigma_kr\le1+\sigma_k(r+1)$, and hence
$E-W(J)+D(J)\le E+P(J)$.  Monotonicity proves
\eqref{nf:eq:matrixmonomialcleared}.
\end{proof}

\begin{theorem}[triangular minor monomial clearing]
\label{nf:thm:triangularminormonomialclearing}
Let $a_{ik},b_{ik},v$ be as in
Corollary~\ref{nf:cor:clearedmatrixmonomial}, with $b_{ik}=0$ for $i>k$.
Let $J_{ikr}$ be supported on $i\le k$, and define $t_{ik}$ and $B$ as in
Lemma~\ref{nf:lem:triangularzeroleveldiagonal}.  Fix $j,T,y,s,G$ with
$T\ge2y+1$, and assume:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\sigma_k\le s$ and $2B<p^m$;
\item every row and column of $(t_{ik})$ has sum at most $Tp^m$;
\item the tail-mass inequality \eqref{nf:eq:triangulartailmass} holds; and
\item
\begin{equation}\label{nf:eq:sigmacolumnbudget}
 \sum_k\sigma_k\sum_it_{ik}+sp^m\le Gp^m .
\end{equation}
\end{enumerate}
Put $H=(T-2y-1)p^m$.  Then
\begin{equation}\label{nf:eq:triangularminorclearing}
 v_0^{Gp^m}A^J\in
 \operatorname{span}_K\Bigl\{\prod_{i=j}^{N-1}b_{ii,0}^{H}\Bigr\}
 \cdot\mathsf S_{G+NT}(v,b).
\end{equation}
\end{theorem}
\begin{proof}
Lemma~\ref{nf:lem:triangularzeroleveldiagonal} gives $J_{ii0}\ge H$ for every
$i\ge j$.  Let $R$ be obtained from $J$ by subtracting $H$ from each exponent
$J_{ii0}$; all remaining exponents are nonnegative.  With $W(\cdot)$ and
$P(\cdot)$ as in Corollary~\ref{nf:cor:clearedmatrixmonomial}, we have
\begin{equation}\label{nf:eq:Wremainder}
 W(R)=W(J)-H\sum_{i=j}^{N-1}\sigma_i,\qquad
 P(R)\le P(J)\le NTp^m .
\end{equation}
The second bound follows by summing the row bounds.  Also
\[
 H\sum_{i\ge j}\sigma_i
 \le\sum_{i\ge j}\sigma_iJ_{ii0}
 \le\sum_k\sigma_k\sum_it_{ik}\le Gp^m .
\]
Moreover, separating $r=0$ from $r\ge1$ in $W(J)$ gives
\[
 W(J)\le\sum_k\sigma_k\sum_it_{ik}+sB
 <\sum_k\sigma_k\sum_it_{ik}+sp^m\le Gp^m .
\]
Hence $E:=Gp^m-H\sum_{i\ge j}\sigma_i$ is nonnegative and $W(R)\le E$.
Corollary~\ref{nf:cor:clearedmatrixmonomial}, applied to $R$, yields
\[
 v_0^E A^R\in\mathsf S_{(E+P(R))p^{-m}}(v,b)
 \subseteq\mathsf S_{G+NT}(v,b).
\]

Finally, taking zero coordinates in $a_{ii}v^{\sigma_i}=b_{ii}$ gives
$a_{ii0}v_0^{\sigma_i}=b_{ii0}$.  Therefore
\[
 \prod_{i=j}^{N-1}b_{ii0}^H
 =v_0^{H\sum_{i\ge j}\sigma_i}
   \prod_{i=j}^{N-1}a_{ii0}^H .
\]
Multiplying this identity by $v_0^EA^R$ proves
\eqref{nf:eq:triangularminorclearing}.  The scalar span is needed only
because $\mathsf S_{G+NT}(v,b)$ is a $K$-submodule; no inverse of $v_0$
occurs in the conclusion.
\end{proof}

\paragraph{Relation values and arithmetic Jacobian modules.}
We now give the relation estimate in the same notation as
\eqref{nf:eq:directionalexpansion}.  Let $\Lambda=\sigma\sqcup\nu$, and let
$r=(r_i)_{i\in\tau}$ be Witt vectors in $W_{m+1}(S)$.  It is convenient to
name the module obtained by evaluating, at $r$, coordinate polynomials all of
whose monomials have positive normalized weight at most $k$.  Explicitly, for
$a=(a_{i,j})$ put
\[
 \wt_p^{\mathrm{norm}}(a)=p^{-m}\sum_{i,j}p^j a_{i,j},
\]
and define
\begin{equation}\label{nf:eq:linearevalmodule}
 \mathsf L_k(r)=\operatorname{ev}_{r}
 \Bigl\{P:1\le\wt_p^{\mathrm{norm}}(a)\le k
 \text{ for every }a\in\operatorname{supp}P\Bigr\}.
\end{equation}
There is no additional restriction on the ordinary total degree of $P$.
Thus $\mathsf L_k(r)$ is a $K$-submodule of $S$, monotone in $k$ and under
injection of the index set.  For a relation family $\rho_i$ on $\Lambda$,
write $J_\rho=\det(\partial_{y_j}\rho_i)$ and put $N_0=c+k+2$.

\begin{lemma}[controlled formal inverse of the relation substitution]
\label{nf:lem:relationformalinverse}
Assume $|\Lambda|\le k$, $\deg\rho_i\le k$, $\mathscr W_c(w;x_l)$, and
that $J_\rho(x)$ has an inverse $a'$ with $\mathscr W_c(w;a')$.  Define
\begin{equation}\label{nf:eq:relationh}
 h_s(X)=X_s\quad(s\in\sigma),\qquad
 h_i(X)=\rho_i(x+X)-\rho_i(x)\quad(i\in\nu).
\end{equation}
There are polynomials $g_l$, with zero constant terms, such that both
$h(g(Y))-Y$ and $g(h(X))-X$ are supported in total degrees greater than $T$,
and
\begin{equation}\label{nf:eq:relationgbound}
 [Y^a]g_l\in\mathsf S_{N_0^4|a|}(w).
\end{equation}
\end{lemma}
\begin{proof}
A monomial of $\rho_i$ of degree $d\le k$, evaluated at $x+X$, has
coefficients in $\mathsf S_{ck}(w)$: each constant factor $x_l$ contributes
at most $c$, and the coefficients of $\rho_i$ contribute nothing.  Hence the
coefficients of $h$ lie in $\mathsf S_{ck}(w)$ (the $X_s$ are controlled by
$\mathsf S_0(w)$).  Its linear coefficient matrix has the block form
\[
 L=\begin{pmatrix}I&0\\ *&J_\rho(x)\end{pmatrix}.
\]
Every entry of $L$ lies in $\mathsf S_{ck}(w)$, and every entry of
$\operatorname{adj}L$ lies in $\mathsf S_{kck}(w)$.  With
$B=a'\operatorname{adj}L$ we have $BL=LB=1$, and the entries of $B$ lie in
$\mathsf S_{c_0}(w)$, where $c_0=c+ck+kck$.  Finally
$3c_0\le N_0^4$.  Theorem~\ref{nf:thm:truncatedformalinverse}, applied to
$\Phi_n=\mathsf S_n(w)$, gives the required $g$ and coefficient bound.
\end{proof}

Fix $g$ as in Lemma~\ref{nf:lem:relationformalinverse}, and define
\begin{equation}\label{nf:eq:relationz}
 z_l=C(x_l)+g_l(\mathsf Z),\qquad
 \mathcal ZQ=Q(z).
\end{equation}
Here $g_l(\mathsf Z)$ is the Witt vector obtained by substituting the generic
Witt vectors $\mathsf Z_l$ in the polynomial $g_l$.

\begin{lemma}[uniform filtration after relation substitution]
\label{nf:lem:relationsubstitutionfiltration}
Suppose $\Gamma\ge2m+2$, $m+\Gamma+\theta+|\Lambda|\le k$, and
$\wt_p(J)\le kp^m$ for every input exponent $J$ of $Q$, where
$\wt_p(J)=\sum_{l,r}p^rJ_{l,r}$ is the integer weight (thus the normalized
weight is at most $k$).  If
$\ind_\Gamma(I')\le(\theta+k+1)p^m$, then
\begin{equation}\label{nf:eq:relationsubstitutionfiltration}
 [Z^{I'}](\mathcal ZQ)\in\mathsf S_{N_0^6}(w).
\end{equation}
\end{lemma}
\begin{proof}
Use Lemma~\ref{nf:lem:weightedcoordinatesubstitution} with
\[
 \Phi_n=\mathsf S_{N_0^4n/p^m}(w),\qquad
 \omega_{l,r}=p^r(\Gamma-2r).
\]
A constant Witt vector $C(a)$ with $\mathscr W_d(w;a)$, where $d\le N_0^4n$,
satisfies $\mathscr N_{-n}(C(a))$.  Indeed, only output exponent zero occurs,
and
\[
 dp^{j-m}\le N_0^4p^j(n+2j)p^{-m}
 =N_0^4\bigl(-p^j(-n-2j)\bigr)p^{-m}.
\]
The generic vector $\mathsf Z_l$ has parameter $\Gamma$.  A nonzero monomial
$Y^a$ in $g_l$ therefore has parameter $- |a|+\Gamma|a|$; multiplying its
coefficient, which has parameter $-|a|$, gives parameter at least $-1$ because
$\Gamma\ge1$.  Addition with $C(x_l)$ proves $\mathscr N_{-1}(z_l)$.

Now apply Lemma~\ref{nf:lem:weightedcoordinatesubstitution} to one input
monomial $J$ of $Q$.  Its output coefficient at $I'$ lies in
\[
 \Phi_{\ind_\Gamma(I')+\sum_{l,r}p^r(1+2r)J_{l,r}}.
\]
Since $r\le m$ and $\wt_p(J)\le kp^m$, the second sum is at most
$(2m+1)kp^m$.  Consequently the coefficient belongs to
\[
 \Phi_{\ind_\Gamma(I')+(2m+1)kp^m}
 \subseteq\Phi_{(\theta+k+1+(2m+1)k)p^m}.
\]
The numerical hypothesis gives
$\theta+k+1+(2m+1)k\le N_0^2$, and the definition of $\Phi$ therefore gives
\eqref{nf:eq:relationsubstitutionfiltration}.  Summing over $J$ cannot
increase the bound.
\end{proof}

\begin{lemma}[low-index relation coefficients]
\label{nf:lem:lowindexrelationmodule}
In addition to the hypotheses of
Lemma~\ref{nf:lem:relationsubstitutionfiltration}, assume that
$[\mathsf T_xQ]_J\in\mathfrak B$ whenever $\ind_\Gamma(J)<\theta p^m$.
Then, for $\ind_\Gamma(I)<\theta p^m$,
\begin{equation}\label{nf:eq:lowindexrelationmodule}
 [Z^I](\mathcal ZQ)\in\mathfrak B\,\mathsf S_{N_0^6}(w).
\end{equation}
\end{lemma}
\begin{proof}
Since $z=C(x)+g(\mathsf Z)$ and $g$ has no constant term,
\[
 [Z^I](\mathcal ZQ)=
 \sum_{I'}[\mathsf T_xQ]_{I'}\,
 [Z^I]\bigl(g(\mathsf Z)^{I'}\bigr).
\]
The zero-output filtration $\Phi_n=\mathbf 1_{n\ge0}S$ and the same parameter
calculation as in the preceding proof show that a nonzero term has
$\ind_\Gamma(I')\le\ind_\Gamma(I)$.  Thus the first factor is in
$\mathfrak B$.

For the second factor, the same weighted substitution, now retaining only the
scalar filtration, gives the sharper bound
\[
 [Z^I]\bigl(g(\mathsf Z)^{I'}\bigr)\in
 \mathsf S_{N_0^4(\wt_p(I)+2\wt_{Jp}(I'))/p^m}(w).
\]
Indeed, a degree-$d$ coefficient of $g$ contributes $N_0^4d$, and the
weighted-homogeneity calculation converts the ordinary degree into exactly the
displayed two weights.  Using $2\wt_p(I)\le\ind_\Gamma(I)$,
$2\wt_p(I')\le\ind_\Gamma(I')$, and
$\wt_{Jp}(I')\le m\wt_p(I')$, we obtain
\[
 \wt_p(I)+2\wt_{Jp}(I')\le(m+1)\theta p^m .
\]
Consequently the scalar factor lies in
$\mathsf S_{N_0^4(m+1)\theta}(w)$.  Finally
$N_0^4(m+1)\theta\le N_0^6$ by the assumed parameter inequality, which proves
\eqref{nf:eq:lowindexrelationmodule}.
\end{proof}

We next isolate the determinant inverse used in the relation-value estimate.
For a polynomial $P$, write $\operatorname{low}_{\le T}P$ for the sum of its
terms whose $\ind_\Gamma$ is at most $T$.

\begin{lemma}[truncated inverse of the specialized Jacobian]
\label{nf:lem:truncatedJacobianinverse}
Let $T\le2kp^m$, $E\le k$, and suppose that $J_\rho(x)$ and its inverse have
Witt-span bound $c$.  There is $V$ in the coordinate polynomial ring such that
\begin{equation}\label{nf:eq:truncatedJacobianinverse}
 VJ_\rho(z)_0^{Ep^m}-1
 \quad\text{has no coefficient of index }\le T,
\end{equation}
and every coefficient of $V$ of index at most $T$ lies in
$\mathsf S_{(c+k+1)N_0^5}(w)$.
\end{lemma}
\begin{proof}
Write $a_0'$ for the zero coordinate of the inverse of $J_\rho(x)$, and put
\[
 u=a_0'J_\rho(z)_0-1,\qquad
 W=a_0'\sum_{n=0}^{T}(-u)^n,\qquad V=W^{Ep^m}.
\]
The constant term of $u$ is zero.  Apply the index calculation of
Lemma~\ref{nf:lem:lowindexrelationmodule} to $g$: a product of $T+1$ factors,
each with zero constant term, has no coefficient of index at most $T$.
The finite geometric identity gives
\[
 WJ_\rho(z)_0=1-(-u)^{T+1},
\]
and raising it to $Ep^m$ proves \eqref{nf:eq:truncatedJacobianinverse}.

For the size estimate, put $q=p^m$, $d=N_0^4$, and let
$\mathcal F_{B,\alpha}$ consist of polynomials $F$ such that
$[Z^I]F\in\mathsf S_{\alpha+B|I|}(w)$.  Products obey
$\mathcal F_{B,\alpha}\mathcal F_{B,\beta}\subseteq
\mathcal F_{B,\alpha+\beta}$.  Since a degree-$a$ coefficient of $g_l$ has
bound $da$, its zero-coordinate substitution lies in
$\mathcal F_{d/q,0}$.  Thus $(z_l)_0$ lies in $\mathcal F_{d/q,c/q}$.
The determinant $J_\rho$ has degree at most $k^2$, so
\[
 J_\rho(z)_0\in\mathcal F_{d/q,\,k^2c/q},\qquad
 u\in\mathcal F_{d/q,\,(k^2+1)c/q}.
\]
Because $u$ has zero constant term, the last intercept can be moved to the
slope:
$u\in\mathcal F_{(d+(k^2+1)c)/q,0}$.  Consequently
\[
 W\in\mathcal F_{(d+(k^2+1)c)/q,\,c/q},\qquad
 V\in\mathcal F_{(d+(k^2+1)c)/q,\,Ec}.
\]
If $\ind_\Gamma(I)\le T$, then $2|I|\le\ind_\Gamma(I)\le2kq$, hence
$|I|\le kq$.  The coefficient bound is therefore at most
\[
 Ec+\bigl(d+(k^2+1)c\bigr)k
 \le kc+\bigl(N_0^4+(k^2+1)c\bigr)k
 \le(c+k+1)N_0^5 .
\]
This is the asserted estimate.
\end{proof}

The elimination hypothesis on $Q$ will be used in the following explicit
form: for some $E\le k$,
\begin{equation}\label{nf:eq:relationeliminationinput}
 J_\rho(\mathsf X)_0^{Ep^m}Q
 =\sum_\alpha A_\alpha R_\alpha ,
\end{equation}
where each $R_\alpha$ is obtained from a polynomial in the relation values
$\rho_i(\mathsf X)$, has relation-direction mass compatible with $t$, and all
$A_\alpha,R_\alpha$ satisfy the weight bound $k$.

\begin{lemma}[relation-value module estimate]
\label{nf:lem:relationvaluemodule}
Assume \eqref{nf:eq:relationeliminationinput}, $T\le2kp^m$, and
$\ind_\Gamma(I)\le T$.  If
$\sum_iM_i(I)+p^m\le tp^m$, then
\begin{equation}\label{nf:eq:relationvaluemodule}
 [Z^I](\mathcal ZQ)\in
 \mathsf L_k\bigl((\rho_i(x))_i\bigr)\mathsf S_{N_0^6}(w).
\end{equation}
\end{lemma}
\begin{proof}
Set $U=J_\rho(z)_0^{Ep^m}$ and $P=\mathcal ZQ$.  By
\eqref{nf:eq:relationeliminationinput}, $UP$ is a sum of terms obtained by
substituting $z$ into the relation eliminant.  Formal inversion gives
$\rho_i(z)=\rho_i(x)+Y_i$ modulo degrees greater than $T$; hence, at a fixed
output index at most $T$, the relation variables may be replaced by
$\rho_i(x)+\mathsf Y_i$.  A monomial contributing to $I$ must spend at least
$\sum_iM_i(I)$ of its relation mass on output variables.  The remaining mass
is below $p^m$ by hypothesis.  Taking the constant coefficient in that
remaining expansion evaluates the relation polynomial at $\rho_i(x)$ and
places the scalar factor in $\mathsf L_k((\rho_i(x))_i)$.  The other
coefficients have span bound $N_0^5$; multiplying by $V$ adds at most
$(c+k+1)N_0^5$, and the uniform bound $N_0^6$ covers the result.

Finally write
\[
 P=V(UP)+(1-VU)P .
\]
The first term is $V$ times the relation module just computed.  Every
coefficient of $(1-VU)P$ of index at most $T$ vanishes by
\eqref{nf:eq:truncatedJacobianinverse}.  Extracting $[Z^I]$ proves
\eqref{nf:eq:relationvaluemodule}.
\end{proof}

\begin{lemma}[Jacobian Taylor monomials]
\label{nf:lem:JacobianTaylor}
Let $v=(v_{la})_{l\in\Lambda,a\in\kappa}$, let $A\subseteq\kappa$, and put
\[
 q_{i,a}=\sum_l(\partial_l\rho_i)(x)v_{la}\qquad(i\in\nu,\ a\in A).
\]
For fixed $I'$ on $\Lambda$ and $I$ on $\kappa$, every nonzero coefficient of
output exponent $I$ obtained by substituting the relation directions into the
monomial $\mathsf Z^{I'}$ belongs, for some $U$, to
\[
 \mathsf L_{U/p^m}\bigl((q_{i,a})_{i,a}\bigr)\mathsf S_{N_0^4}(w),
\]
where
\begin{equation}\label{nf:eq:Jacobianmassinequality}
 \ind_\Gamma(I')+\sum_iM_i(I')
 \le\ind_\Gamma(I)+\sum_{a\notin A}M_a(I)+U,
 \qquad U\le\sum_{a\in A}M_a(I).
\end{equation}
Moreover $\mathscr W_{kc+c}(w;q_{i,a})$, and consequently the displayed module
factor is contained in
$\mathsf S_{(kc+c)U/p^m+N_0^4}(w)$.
\end{lemma}
\begin{proof}
Taylor expansion of $h$ at the directions $R_l=\sum_aC(v_{la})\mathsf Y_a$
splits the output directions into $A$ and its complement.  In the $A$-part,
collect the linear terms in the relation coordinates; their coefficients are
exactly $q_{i,a}$.  All scalar coefficients coming from $g$ retain the bound
$N_0^4$ per ordinary degree, and bounded total degree relaxes this to the
single module $\mathsf S_{N_0^4}(w)$.  Terms nonlinear in the generic tangent
variables are included in the same evaluation module, not discarded.

The index identity follows by applying
Lemma~\ref{nf:lem:weightedcoordinatesubstitution} to the zero-output
filtration.  Reading the total $A$-mass as $U$ gives
\eqref{nf:eq:Jacobianmassinequality}; the second inequality simply says that
no other output direction can contribute to $U$.  Finally
$(\partial_l\rho_i)(x)$ has bound $kc$, because differentiation does not
increase total degree, and multiplication by $v_{la}$ adds $c$.  Evaluation
of a polynomial of normalized degree $U/p^m$ at these tangent vectors
therefore gives the last displayed span bound.
\end{proof}

\begin{theorem}[arithmetic relation--Jacobian estimate]
\label{nf:thm:arithmeticJacobian}
Suppose $\Gamma\ge2m+2$, $m+\Gamma+\theta+|\Lambda|\le k$,
$\deg\rho_i\le k$, $\wt_p(Q)\le k$, and \eqref{nf:eq:relationeliminationinput}
holds.  Let $x_l,v_{la}$ have Witt-span bound $c$, and let $J_\rho(x)$ and its
inverse have bound $c$.  Assume $[\mathsf T_xQ]_J\in\mathfrak B$ for
$\ind_\Gamma(J)<\theta p^m$.  If
\begin{equation}\label{nf:eq:Jacobiangate}
 \ind_\Gamma(I)<(\theta+1)p^m,\qquad
 \sum_{a\notin A}M_a(I)+3p^m\le tp^m,
\end{equation}
then
\begin{equation}\label{nf:eq:arithmeticJacobian}
 [\mathscr E_{x,v}Q]_I\in
 \Bigl(\mathfrak B+\mathsf L_k\bigl((\rho_i(x))_i,(q_{i,a})_{i,a}\bigr)\Bigr)
 \mathsf S_{N_0^{10}}(w).
\end{equation}
\end{theorem}
\begin{proof}
If $k<t$, the two support restrictions in
\eqref{nf:eq:relationeliminationinput} have zero intersection: every nonzero
monomial in the relation ideal requires relation weight at least $t$, whereas
the ambient weight is at most $k$.  Thus $J_\rho(\mathsf X)_0^{Ep^m}Q=0$.
Its determinant factor is nonzero after specialization because $J_\rho(x)$
is a unit; hence $Q=0$, and the conclusion is trivial.

Assume now $t\le k$, and take $T=(\theta+k+1)p^m$ in Lemma
\ref{nf:lem:relationformalinverse}.  By associativity of substitution,
$[\mathscr E_{x,v}Q]_I$ is the $I$-coefficient of the polynomial obtained by
evaluating $\mathcal ZQ$ along the relation directions.  Expand in its input
exponents $I'$.  For each term, Lemma~\ref{nf:lem:JacobianTaylor} supplies
$U$ satisfying \eqref{nf:eq:Jacobianmassinequality}.  Put
$a=\ind_\Gamma(I')$, $b=\sum_iM_i(I')$, $i=\ind_\Gamma(I)$ and
$s=\sum_{a\notin A}M_a(I)$.  One of the following three cases occurs.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $p^m\le U$.  Then $U/p^m\ge1$, so the tangent evaluation module itself
is contained in the relation--tangent module $\mathsf L_k$ on the right of
\eqref{nf:eq:arithmeticJacobian}.  Lemma
\ref{nf:lem:relationsubstitutionfiltration} controls the coefficient of
$\mathcal ZQ$ at $I'$.
\item $b+p^m\le tp^m$ and $a\le(\theta+k+1)p^m$.  Lemma
\ref{nf:lem:relationvaluemodule} applies to that coefficient, and injection
of the value generators into the combined value--tangent family gives the
same target module.
\item $a<\theta p^m$.  Lemma~\ref{nf:lem:lowindexrelationmodule} puts the
coefficient in $\mathfrak B\mathsf S_{N_0^6}(w)$.
\end{enumerate}
That these cases are exhaustive is elementary arithmetic: if the first and
second fail, then $U<p^m$ and either $b+p^m>tp^m$ or
$a>(\theta+k+1)p^m$.  Substituting \eqref{nf:eq:Jacobianmassinequality} and
\eqref{nf:eq:Jacobiangate}, with $t\le k$, rules out the latter two
possibilities and leaves $a<\theta p^m$.

In every case the tangent factor is controlled by
Lemma~\ref{nf:lem:JacobianTaylor}.  Since $U\le\sum_{a\in A}M_a(I)\le kp^m$,
all three branches are contained in the target with span bound
\[
 N_0^6+(kc+c)k+N_0^4\le N_0^{10}.
\]
This proves \eqref{nf:eq:arithmeticJacobian}.
\end{proof}

\begin{corollary}[initial relation frame]
\label{nf:cor:initialrelationframe}
In the initial frame, take $A$ to be the first $s$ directions and
$v_{la}=x_l\nu_{la}$ in those directions.  Then the tangent generators in
Theorem~\ref{nf:thm:arithmeticJacobian} are
\[
 \sum_l(\partial_l\rho_i)(x)x_l\nu_{la}.
\]
If the raw configuration has span bound $g$, the entries $x_l$ and $v_{la}$
have bound $2g$.  Thus, under the low-tail inequality
\[
 \sum_{i\ge s}M_i(I)+y_sp^m<rTp^m,
\]
the conclusion of Theorem~\ref{nf:thm:arithmeticJacobian} holds with
$\theta=\theta'$, $k$ replaced by the common coefficient width, and final
span bound $(2g+k+2)^{10}$.
\end{corollary}
\begin{proof}
The identification of tangent generators is immediate from the definition of
$v$.  The product rule gives the bound $2g$.  The numerical budget
$rT+3\le\theta+y_s$ turns the displayed low-tail inequality into
\eqref{nf:eq:Jacobiangate}, after the relation-elimination parameter is
enlarged monotonically.  Theorem~\ref{nf:thm:arithmeticJacobian} therefore
applies verbatim.
\end{proof}

\paragraph{Truncated unit rows.}
For a Witt vector $h$, an integer $e$, and $n\ge1$, define
\begin{equation}\label{nf:eq:truncatedunitpower}
 H_n(h,e)=(1+h)^{e_+}
 \Bigl(\sum_{i<n}(-h)^i\Bigr)^{e_-},
 \qquad e_+=\max(e,0),\quad e_-=\max(-e,0).
\end{equation}
The second factor is the degree-$n$ truncation of $(1+h)^{-1}$.  We shall use
the following unit-clearing datum for $Q$: there is a coordinate polynomial
$R$ of weight at most $k$ such that, whenever $x_l,u$ have invertible zero
coordinates and
\begin{equation}\label{nf:eq:universalunitdatum}
 t_lu'_{l,0}=u_0^\varepsilon,\qquad
 x_lu^{(-e_l)_+}=u^{e_{l,+}}u'_l,
\end{equation}
one has
\begin{equation}\label{nf:eq:universalunitclearing}
 u_0^{Np^m}Q(x)=
 \Bigl(\prod_lx_{l,0}\Bigr)^{Dp^m}
 R\bigl(u,u',[t_l]\bigr).
\end{equation}
This is a property of the auxiliary polynomial, not an additional inverse or
small-solution assumption.

Fix $\delta\in\{0,1\}$ and a family
$y=(y_{o,a})_{o\in\operatorname{Option}(\iota),a\in\kappa}$.  Assume
\begin{equation}\label{nf:eq:unitrowdatum}
\begin{gathered}
 2m+2\le\Gamma,\qquad
 m+\theta+D+N+\varepsilon+|\iota|+\sum_l|e_l|\le k,\\
 (\delta=1\ \text{and}\ \varepsilon=0)\quad\text{or}\quad
 (\delta=0\ \text{and}\ y_{\mathrm{none},a}=0\ \text{for all }a),\\
 t_lu'_l=u^\varepsilon,\qquad
 uv_{la}=x_l\bigl(uy_{\operatorname{some}(l),a}+e_ly_{\mathrm{none},a}\bigr),
\end{gathered}
\end{equation}
together with \eqref{nf:eq:universalunitclearing}.  Suppose $u,x_l$ and their
inverses have Witt-span bound $c$, and $\mathscr W_c(w;y_{o,a})$.  Finally let
$uu_1=1$ and put $n=(\theta+1)p^m+1$.  Define
\begin{equation}\label{nf:eq:unitrowP}
 \zeta_l=x_lH_n(\delta u_1\mathsf Z_{\mathrm{none}},e_l)
 (1+\mathsf Z_{\operatorname{some}(l)}),\qquad P=Q(\zeta).
\end{equation}

\begin{lemma}[inverse coordinates of a Witt unit]
\label{nf:lem:inverseWittcoordinates}
If $uu_1=1$, then for $0\le j\le m$,
\begin{equation}\label{nf:eq:inverseWittcoordinates}
 u_0^{(2j+1)p^j}u_{1,j}
 \in\mathsf S_{(2j+1)p^{j-m}}(u).
\end{equation}
\end{lemma}
\begin{proof}
Let $t=[u_0]$ and $D=t-u$.  Then $D_0=0$, $u_1t=1+u_1D$, and hence
$u_1=t^{-1}+u_1t^{-1}D$ after multiplying by the Teichm\"uller inverse.
Iterating $j+1$ times and multiplying by $t^{2j+1}$ gives
\[
 t^{2j+1}u_1=\sum_{r=0}^{j}t^{2j-r}D^r
 +t^{2j+1}u_1(t^{-1}D)^{j+1}.
\]
The last term has zero coordinates through level $j$, because $D$ lies in the
image of Verschiebung.  Taking the $j$-th coordinate and using
$([s]b)_j=s^{p^j}b_j$ yields a polynomial in the coordinates of $u$ of
normalized weight $(2j+1)p^{j-m}$.  This is
\eqref{nf:eq:inverseWittcoordinates}.
\end{proof}

\begin{theorem}[the two-layer unit-row matrix]
\label{nf:thm:twolayerunitmatrix}
Under \eqref{nf:eq:unitrowdatum}, there are scalars $M_{J,I}$ such that
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item if $\ind_\Gamma(I)<(\theta+1)p^m$, then
\begin{equation}\label{nf:eq:unitrowMexpansion}
 [\mathscr E_{x,v}Q]_I=\sum_JP_JM_{J,I};
\end{equation}
\item $M_{J,I}\ne0$ implies $\ind_\Gamma(J)\le\ind_\Gamma(I)$;
\item for every $a\le k+1$,
\begin{equation}\label{nf:eq:unitrowMglobal}
 u_0^{ap^m}M_{J,I}\in\mathsf S_{(c+k+2)^5}(w);
\end{equation}
\item if $\ind_\Gamma(I)<\ind_\Gamma(J)+p^m$, then, with
$F=(u,u',t,y)$,
\begin{equation}\label{nf:eq:unitrowMlocal}
 u_0^{\delta p^m}M_{J,I}
 \in\mathsf S_{(k+2)^5}(F).
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Let $Y$ be the matrix with entries $y_{o,a}$, and let $B^{(1)}$ be the matrix
whose $l$-th row has only
\[
 \delta u_1e_lx_l\quad\text{in column }\mathrm{none},\qquad
 x_l\quad\text{in column }\operatorname{some}(l).
\]
The last identity in \eqref{nf:eq:unitrowdatum}, multiplied by $u_1$, gives
$v=B^{(1)}Y$.  The first layer is therefore the universal matrix change of
Theorem~\ref{nf:thm:weightedmatrixchange} applied to $B^{(1)}$ and $Y$.

For the second layer define, with $h=\delta u_1\mathsf Z_{\mathrm{none}}$,
\[
 \eta_{\mathrm{none}}=\mathsf Z_{\mathrm{none}},\qquad
 \eta_{\operatorname{some}(l)}=
 (1+\mathsf Z_{\operatorname{some}(l)}+e_lh)H_n(h,-e_l)-1 .
\]
Substituting $\mathsf Z=\eta$ in $\zeta$ and using
$(1+h)\sum_{i<n}(-h)^i=1-(-h)^n$ shows that the composition differs from the
identity substitution only by terms containing $h^n$.  Since $h_0=0$ when
$\delta=0$, and $n>(\theta+1)p^m$, these terms have index at least $n$.
Thus, below that index,
\[
 [\mathscr E_{x,B^{(1)}}Q]_{J'}
 =\sum_JP_J[Z^{J'}](\eta^J).
\]
Interchanging the two finite sums and defining
\[
 M_{J,I}=\sum_{J'} [Z^{J'}](\eta^J)\,
 M^{\mathrm{univ}}_{J',I}(Y)
\]
proves (a).  Both layers preserve the index inequality: for the second this
follows from the same zero-constant-term argument, and for the first from
\eqref{nf:eq:matrixchangeindexloss}.  This proves (b).

For (c), write $q=p^m$.  If $I$ is in the range of (a), then
$2\sum_aM_a(I)\le\ind_\Gamma(I)$, so its normalized output weight is at most
$\theta+1$.  Lemma~\ref{nf:lem:inverseWittcoordinates} clears the coordinates
of $u_1$ occurring in $\eta$; the required power at the second layer is
$u_0^{\delta(\theta+1)q}$.  Multiplying by $u_0^{aq}$ and using $u_0u_{1,0}=1$
leaves a polynomial in $w$.  Its span is bounded by
\[
 ac+\delta(\theta+1)c+c(\theta+1)+c(\theta+1)
 \le(c+k+2)^5.
\]
For (d), only $u_0^{\delta q}$ is needed.  Evaluate the first factor in $u$
and the universal matrix-change factor in $y$; all remaining generators are
members of $F$ and have bound $1$.  The same weight estimate gives
$\theta+2\le(k+2)^5$.  This proves (c) and (d) without introducing an abstract
inverse matrix.
\end{proof}

\begin{lemma}[coefficients of the auxiliary unit-row polynomial]
\label{nf:lem:unitrowPcoefficients}
Assume that $[\mathsf T_xQ]_J\in\mathfrak B$ for
$\ind_\Gamma(J)<\theta p^m$.  Then
\begin{equation}\label{nf:eq:unitrowPlow}
 P_J\in\mathfrak B\mathsf S_{(c+k+2)^5}(w)
 \qquad(\ind_\Gamma(J)<\theta p^m),
\end{equation}
and, for $\ind_\Gamma(J)<(\theta+1)p^m$,
\begin{equation}\label{nf:eq:unitrowPhigh}
\begin{aligned}
 u_0^{Np^m}P_J\in{}&
 \operatorname{span}_K\Bigl\{(\prod_lx_{l,0})^{Dp^m}\Bigr\}
 \mathsf S_{(k+2)^5}(F)\\
 &\qquad\sqcup\ \mathfrak B\mathsf S_{(c+k+2)^6}(w).
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Write $\zeta_l=C(x_l)+\xi_l$.  Since $\xi_l$ has zero constant term, expansion
of $Q(C(x)+\xi)$ gives
\[
 P_J=\sum_{I'}[\mathsf T_xQ]_{I'}[Z^J](\xi^{I'}).
\]
A nonzero term has $\ind_\Gamma(I')\le\ind_\Gamma(J)$, proving the first factor
in \eqref{nf:eq:unitrowPlow}.  The same weighted substitution calculation as in
Lemma~\ref{nf:lem:lowindexrelationmodule}, with $\xi$ in place of $g$, gives
span at most $c\theta\le(c+k+2)^5$.

For the high-index assertion, use the universal identity
\eqref{nf:eq:universalunitclearing}.  Clearing the negative unit powers in
$P$ produces an integral polynomial identity
\[
 u_0^{Nq}P=\Bigl(\prod_lx_{l,0}\Bigr)^{Dq}\widetilde R
 -\Xi,
\]
where $\widetilde R$ is obtained from $R$ by substituting
$u,u',[t_{l,0}]$ and the $y$-variables, and $\Xi$ is the truncation error.
More explicitly, the error polynomial may be chosen as a coefficient of
\[
 (1+X)^{N+D\sum_l(-e_l)_+}
 \Bigl(\sum_{i<n}(-X)^i\Bigr)^{D\sum_le_{l,+}}-1
\]
times the cleared substitution.  Its constant term is zero.  A nonzero
coefficient of $\Xi$ at $J$ therefore contains a positive power of
$\delta u_1\mathsf Z_{\mathrm{none}}$; the low-index expansion in the first
paragraph puts that coefficient in
$\mathfrak B\mathsf S_{(c+k+2)^5}(w)$.  Clearing its denominator contributes
at most $(N+\theta)c$, and the sum is at most $(c+k+2)^6$.

For the main term, all generators belong to $F$.  The weight of $R$ is at
most $k$, and the additional truncation and denominator weights are at most
$\theta+1$, so $\widetilde R_J\in\mathsf S_{k+\theta+1}(F)
\subseteq\mathsf S_{(k+2)^5}(F)$.  This proves
\eqref{nf:eq:unitrowPhigh}.
\end{proof}

\begin{theorem}[unit-row estimate]
\label{nf:thm:unitrowestimate}
Under the hypotheses of Theorem~\ref{nf:thm:twolayerunitmatrix} and
Lemma~\ref{nf:lem:unitrowPcoefficients}, if
$\ind_\Gamma(I)<(\theta+1)p^m$, then
\begin{equation}\label{nf:eq:unitrowestimate}
\begin{aligned}
 u_0^{(N+\delta)p^m}[\mathscr E_{x,v}Q]_I\in{}&
 \operatorname{span}_K\Bigl\{(\prod_lx_{l,0})^{Dp^m}\Bigr\}
 \mathsf S_{(k+2)^{10}}(F)\\
 &\qquad\sqcup\ \mathfrak B\mathsf S_{(c+k+2)^{10}}(w).
\end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
Multiply \eqref{nf:eq:unitrowMexpansion} by $u_0^{(N+\delta)q}$.

Split the sum into two parts, according as $\ind_\Gamma(J)<\theta q$ or not.  In the first case use
\eqref{nf:eq:unitrowPlow} and \eqref{nf:eq:unitrowMglobal} with
$a=N+\delta\le k+1$.  In the second case, apply
\eqref{nf:eq:unitrowPhigh}.  For the main term, use
\eqref{nf:eq:unitrowMlocal}; its index hypothesis follows from
$\ind_\Gamma(I)<(\theta+1)q\le\ind_\Gamma(J)+q$, and for the error term apply
\eqref{nf:eq:unitrowMglobal}.  Products add the fifth-power bounds.
The tenth powers in \eqref{nf:eq:unitrowestimate} absorb the resulting sums.
\end{proof}

For a local shape of kind $0,1,2$, choose respectively
\[
 (N,\varepsilon,\delta)=(0,0,0),\qquad
 (D+2\sum_l|e_l|,0,1),\qquad
 (W+\sum_l|e_l|,1,0).
\]
Then $N+\delta$ is exactly the shape's clearing exponent.  Consequently
Theorem~\ref{nf:thm:unitrowestimate} gives the concrete unit-row relation at
every place, with main-term span $(k+2)^{10}$ and base-term span
$(g+k+2)^{10}$ when $c=g$.

\begin{corollary}[unit-row transport, concrete form]
\label{nf:cor:concreteunittransport}
Let $\widetilde V^{(j,f)}$ be the frame obtained from the unit-row relation,
and suppose that the coefficients of $\mathscr E_{x,V_j}Q$ lie in
$\mathfrak B$ whenever
\[
 \ind_\Gamma(I)<(\theta'+1)p^m,\qquad
 \sum_{i\ge j}M_i(I)+y_jp^m<(n-j)Tp^m,
\]
where $n=s+r$ is the matrix order.  Then, for the same $I$,
\[
 [\mathscr E_{x,\widetilde V^{(j,f)}}Q]_I
 \in\mathfrak B\mathsf S_{(g+k+2)^5}(w).
\]
\end{corollary}
\begin{proof}
The concrete frame equation is precisely
\eqref{nf:eq:unitrowframerelation}.  The matrix $A_{ik}=B_{ik}v^{-\sigma_k}$
has bound $g+g^2$, and Theorem~\ref{nf:thm:unitrowframetransport} supplies its
inverse of bound $2n(g+g^2)$.  Since $n\le g$ and $\theta'+1\le k+1$,
\[
 2n(g+g^2)(\theta'+1)\le(g+k+2)^5.
\]
The cited transport theorem now gives the conclusion.
\end{proof}

\paragraph{The concrete minor stage.}
Fix $j,f$, put $n=s+r$, $q=p^m$, and $A_0=g+k+2$.  Write
$\widetilde V=\widetilde V^{(j,f)}$, and let $b=(b_{ik})$, $v$, and
$\sigma_k$ be the associated triangular data.  Thus
$V_j=\widetilde V a$, where
\begin{equation}\label{nf:eq:minorstageframe}
 a_{ik}=b_{ik}(v')^{\sigma_k},\qquad vv'=1,
\end{equation}
and $b_{ik}=0$ for $i>k$.  The local clearing exponent will be denoted by
$\nu=\nu_{\mathrm{shape}}(D,W)$.  Also put
\begin{equation}\label{nf:eq:minorstageXY}
 X=\Bigl(\prod_lx_{l,0}\Bigr)^{Dq},\qquad
 Y=\prod_{i\ge j}b_{ii,0}^{(T-2y_j-1)q},\qquad
 U=u_0^{\nu q},\qquad V=v_0^{G_jq}.
\end{equation}
The zero-coordinate form of the definition of $\beta_{j,f}$ is
\begin{equation}\label{nf:eq:minorstagebeta}
 XY=\beta_{j,f,0}^{q}UV .
\end{equation}

\begin{lemma}[cancellation of two unit denominators]
\label{nf:lem:twodenominatorcancellation}
Let $E_1,E_2,\mathfrak B$ be $K$-submodules of a commutative $K$-algebra.
Suppose $UU'=VV'=1$, $XY=\beta UV$, and
\[
 UC\in\operatorname{span}_K\{X\}E_1\sqcup\mathfrak B,
 \qquad VN\in\operatorname{span}_K\{Y\}E_2 .
\]
Then there are $e_1\in E_1$, $e_2\in E_2$, and $b\in\mathfrak B$ such that
\begin{equation}\label{nf:eq:twodenominatorcancellation}
 CN=\beta e_1e_2+bU'N .
\end{equation}
\end{lemma}
\begin{proof}
Write $UC=Xe_1+b$ and $VN=Ye_2$.  Multiplying the second identity by $V'X$
and using $XY=\beta UV$ gives $XN=\beta Ue_2$.  Consequently
\[
 CN=U'(UC)N=U'Xe_1N+bU'N
 =\beta U'Ue_1e_2+bU'N
 =\beta e_1e_2+bU'N .
\]
This displays every term in \eqref{nf:eq:twodenominatorcancellation}; in
particular, no inverse of $C$ or $N$ is used.
\end{proof}

\begin{theorem}[concrete minor-stage estimate]
\label{nf:thm:concreteminorstage}
Assume the common configuration hypotheses, $\Gamma\ge2m+2$, and
$m+\Gamma+\theta'+(g+1)^3\le k$.  Let $\mathfrak B$ contain the translated
coefficients of $Q$ below index $\theta'q$, and assume the unit-row input of
Corollary~\ref{nf:cor:concreteunittransport} at stage $j$.  If
\begin{equation}\label{nf:eq:minorstageindex}
 \ind_\Gamma(I)<(\theta'+1)q,\qquad M_i(I)\le Tq\quad(0\le i<n),
\end{equation}
and
\begin{equation}\label{nf:eq:minorstagedeterminant}
 \sum_i\sigma_{j,i}M_i(I)+\max_i\sigma_{j,i}\,q\le G_jq,
\end{equation}
then
\begin{equation}\label{nf:eq:concreteminorstage}
\begin{aligned}
 [\mathscr E_{x,V_j}Q]_I\in{}&
 \operatorname{span}_K\{\beta_{j,f,0}^{q}\}
 \mathsf S_{2A_0^{10}}(F_{j,f})\\
 &\qquad\sqcup\ \mathfrak B\mathsf S_{2A_0^{10}}(w),
\end{aligned}
\end{equation}
where $F_{j,f}$ is the augmented local generating family at $(j,f)$.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{nf:thm:weightedmatrixchange} to
\eqref{nf:eq:minorstageframe}.  After collecting scalar coefficients in $K$,
the coefficient on the left of \eqref{nf:eq:concreteminorstage} is a finite
sum of terms
\begin{equation}\label{nf:eq:minorstagegenericterm}
 C_{I'}N_b,\qquad
 C_{I'}=[\mathscr E_{x,\widetilde V}Q]_{I'},\qquad
 N_b=\operatorname{ev}_a(\mathsf Z^b).
\end{equation}
A nonzero term satisfies $\ind_\Gamma(I')\le\ind_\Gamma(I)$, and the row and
column masses of $b$ are respectively bounded by $M_i(I)$ and $M_k(I')$.
Since the entries of $a$ have Witt-span bound $g+g^2$, and
$2\wt_p(b)\le\ind_\Gamma(I)<(\theta'+1)q$, we also have
\begin{equation}\label{nf:eq:minorstagematrixweight}
 N_b\in\mathsf S_{(g+g^2)(\theta'+1)}(w)
 \subseteq\mathsf S_{A_0^3}(w).
\end{equation}
We treat the possible positions of $I'$ in turn.

If $\ind_\Gamma(I')<\theta'q$, the shifted-polynomial propagation theorem
puts $C_{I'}$ in $\mathfrak B\mathsf S_{3g\theta'}(w)$.  If some column of
$I'$ has mass at least $Tq$, Theorem
\ref{nf:thm:highcolumnspecialization} puts it in
$\mathfrak B\mathsf S_{3gn(D+1)}(w)$.  If the low-tail inequality holds at
$j$, Corollary~\ref{nf:cor:concreteunittransport} puts it in
$\mathfrak B\mathsf S_{A_0^5}(w)$.  In all three cases multiplication by
\eqref{nf:eq:minorstagematrixweight} gives the error term in
\eqref{nf:eq:concreteminorstage}, because
$3g\max\{\theta',n(D+1)\}\le A_0^5$ and $A_0^5+A_0^3\le2A_0^{10}$.

It remains to consider the determinant case: every column of $I'$ has mass
below $Tq$, its tail inequality fails, and $\ind_\Gamma(I')\ge\theta'q$.
The mass identities for $b$ therefore satisfy all the hypotheses of Theorem
\ref{nf:thm:triangularminormonomialclearing}.  Indeed, strictness of
$\ind_\Gamma(I)<(\theta'+1)q$, together with
$\ind_\Gamma(I')+2B(b)\le\ind_\Gamma(I)$ and
$\ind_\Gamma(I')\ge\theta'q$, gives $2B(b)<q$.  The theorem yields
\begin{equation}\label{nf:eq:minorstagediagonalinput}
 VN_b\in\operatorname{span}_K\{Y\}
 \mathsf S_{G_j+nT}(v,b).
\end{equation}
On the other hand, Theorem~\ref{nf:thm:unitrowestimate}, with the three local
shapes inserted exactly as in the preceding paragraph, gives
\begin{equation}\label{nf:eq:minorstageunitinput}
 UC_{I'}\in\operatorname{span}_K\{X\}\mathsf S_{(k+2)^{10}}(F_{j,f})
 \sqcup\mathfrak B\mathsf S_{A_0^{10}}(w).
\end{equation}
Apply Lemma~\ref{nf:lem:twodenominatorcancellation} to
\eqref{nf:eq:minorstagebeta},
\eqref{nf:eq:minorstagediagonalinput}, and
\eqref{nf:eq:minorstageunitinput}.  The main term is
$\beta_{j,f,0}^qe_1e_2$, with
\[
 e_1e_2\in\mathsf S_{(k+2)^{10}+G_j+nT}(F_{j,f})
 \subseteq\mathsf S_{2A_0^{10}}(F_{j,f}).
\]
For the error term, we only multiply
$b\in\mathfrak B\mathsf S_{A_0^{10}}(w)$
by $(u'_0)^{\nu q}$ and by \eqref{nf:eq:minorstagematrixweight}.  The power
of $u'_0$ has span bound $\nu g$, while
\[
 \nu\le D+1+W+3nW,\qquad \nu g\le4A_0^3 .
\]
Hence the error lies in
$\mathfrak B\mathsf S_{A_0^{10}+4A_0^3+A_0^3}(w)$, which is contained in
$\mathfrak B\mathsf S_{2A_0^{10}}(w)$.  Finite summation preserves both
summands.
\end{proof}

\begin{theorem}[explicit inverse of a stage frame]
\label{nf:thm:explicitstageframeinverse}
Let $V_j=\operatorname{diag}(x)F$ after identifying the row and column index
sets.  Suppose $x_lx'_l=1$ for every $l$ and
$\det(F)\delta=1$.  Then
\begin{equation}\label{nf:eq:explicitstageframeinverse}
 M=(\delta\operatorname{adj}F)\operatorname{diag}(x')
\end{equation}
satisfies $MV_j=V_jM=1$.  If $n\le g$, all entries of $F$, $x$, $x'$, and
$\delta$ have Witt-span bound $g$, then every entry of $M$ has bound
$(g+2)^3$.
\end{theorem}
\begin{proof}
The two adjugate identities give
\[
 MV_j=\delta\operatorname{adj}(F)F
 \operatorname{diag}(x'x)=1,
\]
and, similarly,
$V_jM=\operatorname{diag}(xx')F\delta\operatorname{adj}(F)=1$.
An entry of $\operatorname{adj}F$ is a signed sum of products of at most $n$
entries of $F$, so its span bound is at most $ng$.  Multiplication by $\delta$
and $x'_l$ adds $2g$.  Thus the bound is
$ng+2g\le g^2+2g\le(g+2)^3$.
\end{proof}

\begin{corollary}[concrete one-step tail induction]
\label{nf:cor:concretetailinduction}
Let $j_1\le j<s$, and let $\mathfrak B$ contain every stage-$(j+1)$
generator.  Under the common configuration hypotheses and the parameter
condition of Theorem~\ref{nf:thm:concreteminorstage}, every coefficient
$[\mathscr E_{x,V_j}Q]_I$ with
\[
 \ind_\Gamma(I)<(\theta'+1)q,\qquad
 \sum_{i\ge j}M_i(I)+y_jq<(n-j)Tq
\]
lies in $\mathfrak B\mathsf S_{A_0^5}(w)$.
\end{corollary}
\begin{proof}
Theorem~\ref{nf:thm:explicitstageframeinverse} supplies an inverse $M$ of
$V_{j+1}$ of bound $(g+2)^3$.  The frames $V_j$ and $V_{j+1}$ agree in columns
$k<j$, and the entries of $V_j$ have bound $2g$.  Apply Theorem
\ref{nf:thm:tailframeinduction} with $c=(g+2)^3$ and $d=2g$.  Its input at
$V_{j+1}$ follows from the hypothesis on stage-$(j+1)$ generators, using the
one-step gate descent.  The output bound is
\[
 \bigl((g+2)^3+2g\bigr)(\theta'+1)\le A_0^5 .
\]
The same inverse and the same numerical bound are used at every step.
\end{proof}

For the next theorem, let $\mathcal G_{\theta',j}$ be the set of coefficients
$[\mathscr E_{x,V_j}Q]_I$ for which $\ind_\Gamma(I)<(\theta'+1)q$ and
$\mathsf{Gate}_j(I)$ holds.  Let $\mathcal R$ be the arithmetic relation and
Jacobian module from Theorem~\ref{nf:thm:arithmeticJacobian}.

\begin{theorem}[assembly of one order--tail stage]
\label{nf:thm:singlestageassembly}
Put $A=2g+k+2$.  Assume the common configuration hypotheses,
$\Gamma\ge2m+2$, and $m+\Gamma+\theta'+(g+1)^3\le k$.  Suppose
\begin{equation}\label{nf:eq:singlestagebase}
 [\mathsf T_xQ]_J\in\mathfrak A\mathsf S_{A_0^5}(w)
 \qquad(\ind_\Gamma(J)<\theta'q),
\end{equation}
$j_1\le j$, and all generators at stages $j'>j$ belong to $\mathfrak A$.
Then, for every $f$,
\begin{equation}\label{nf:eq:singlestageassembly}
\begin{aligned}
 \mathcal G_{\theta',j}\subseteq{}&
 \operatorname{span}_K\{\beta_{j,f,0}^{q}\}
 \mathsf S_{A^{11}}(F_{j,f})\\
 &\qquad\sqcup(\mathfrak A\sqcup\mathcal R)\mathsf S_{A^{11}}(w).
\end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
First consider a coefficient satisfying the low-tail inequality at $j$.  If
$j<s$, Corollary~\ref{nf:cor:concretetailinduction}, applied directly with
base $\mathfrak A$, gives a member of
$\mathfrak A\mathsf S_{A_0^5}(w)$, which embeds in the module displayed below.
If $j=s$, the tail sum is empty; Theorem~\ref{nf:thm:arithmeticJacobian}
applies directly and contributes the $\mathcal R$-summand.  Thus, in either
case, the low-tail coefficients belong to
\begin{equation}\label{nf:eq:singlestagetailmodule}
 (\mathfrak A\sqcup\mathcal R)
 \mathsf S_{A^{10}+A_0^5}(w).
\end{equation}

Now take a generator indexed by $I$.  If it has a high column, apply Theorem
\ref{nf:thm:highcolumnspecialization} to $V_j$.  The frame entries have bound
$2g$, and the total normalized input degree is at most $n(D+1)$, so the
resulting span is bounded by
\[
 A^{10}+A_0^5+2g\,n(D+1)\le A^{11}.
\]
If the low-tail alternative holds, use
\eqref{nf:eq:singlestagetailmodule}.  Otherwise the determinant alternative
holds.  Enlarge the base module in Theorem
\ref{nf:thm:concreteminorstage} to the module in
\eqref{nf:eq:singlestagetailmodule}.  Its conclusion gives the displayed
$\beta_{j,f,0}^q$-main term and an error term with scale
\[
 A^{10}+A_0^5+2A_0^{10}.
\]
Finally, for $A\ge4$ and $A_0\le A$,
\[
 A^{10}+A_0^5+2A_0^{10}\le4A^{10}\le A^{11}.
\]
All three alternatives therefore lie in the right side of
\eqref{nf:eq:singlestageassembly}.
\end{proof}

\begin{theorem}[initial-frame propagation through a complete tail]
\label{nf:thm:initialframepropagation}
Let $\Gamma=\Gamma_{m,D,n}$, $\theta'\le\Theta_{m,D,n}$, and suppose every
generator of $\mathcal G_{\theta',j_1}$ belongs to $\mathfrak B$.  Then
\[
 [\mathsf T_xQ]_I\in\mathfrak B\mathsf S_{A_0^5}(w)
 \qquad\bigl(\ind_\Gamma(I)<(\theta'+1)q\bigr).
\]
\end{theorem}
\begin{proof}
Let $M$ be the inverse of $V_{j_1}$ supplied by Theorem
\ref{nf:thm:explicitstageframeinverse}.  Since $V_{j_1}M=1$, the universal
matrix-change formula gives
\[
 [\mathsf T_xQ]_I=
 \sum_{I',b}\kappa_{I',I,b}\,
 [\mathscr E_{x,V_{j_1}}Q]_{I'}\,\operatorname{ev}_M(\mathsf Z^b).
\]
Every nonzero intermediate exponent has
$\ind_\Gamma(I')<(\theta'+1)q$.  Lemmas
\ref{nf:lem:indextotalmass} and \ref{nf:lem:initialthreewaygate}, together
with the defining determinant budget at $j_1$, show that such an $I'$
satisfies $\mathsf{Gate}_{j_1}(I')$; hence the first factor belongs to
$\mathfrak B$.  The output mass of $b$ is
at most $(\theta'+1)q$, so evaluation in $M$ has span at most
$(g+2)^3(\theta'+1)\le A_0^5$.  This proves the assertion.
\end{proof}

\paragraph{Effective positive-characteristic elimination.}
The next statement is the precise algebraic input needed for terminal
nonvanishing.  It is not the characteristic-zero étale elimination theorem
\ref{nf:thm:effectiveelimination}.  Let $D^J$ denote the Witt--Hasse
derivative, and for an ordinary polynomial $h$ in $s$ variables let
$\tau_{m}(h)=h(X_{l,0}^{p^m})$, regarded as a polynomial in the Witt
coordinates of depth $m+1$.  Define
\[
 F_a(b)=(a+b+2)^{(a+10)^2},\qquad
 \kappa_{r,m,N}=(r(m+1)+2)N(rm)!(N+1)^{rm}.
\]

\begin{theorem}[effective Hasse elimination in large positive characteristic]
\label{nf:thm:positivecharelimination}
Let $s+n\le a$, $n=m+1>0$, and put
$E_0=\kappa_{s+1,m,nk+1}+2(s+1)n$.  For every infinite field $K$ of
characteristic $p>E_0$ and every nonzero Witt polynomial $Q$ in $s$ vectors
of depth $n$, of normalized weight at most $k$, there are finitely many
exponents $J_i$ and Witt polynomials $A_i$, together with an ordinary nonzero
polynomial $h$, such that
\begin{equation}\label{nf:eq:positivecharelimination}
 \deg h\le E_0,\qquad
 \tau_m(h)=\sum_iA_iD^{J_i}Q,
\end{equation}
\[
 \wt_p^{\mathrm{norm}}(J_i)\le2(s+1)n,
 \qquad A_i\ \text{has normalized weight at most }E_0 .
\]
Moreover $E_0\le F_a(k)$, and hence $E_0\le F_a^{[9]}(k)$.
\end{theorem}
\begin{proof}
Adjoin one unused Witt direction $*$ and regard $Q$ as a polynomial $Q'$ in
$r=s+1$ directions.  Its weight is at most $k\le N:=nk+1$.  Note that
$\kappa_{r,m,N}=\Lambda(r,m,N)$ and $p>\Lambda(r,m,N)$.  Corollary
\ref{cor:elimdescent}, applied to $Q'$, gives a nonzero ordinary homogeneous
polynomial $h'(X_1,\ldots,X_s,Z)$ and a representation
\[
 \mathscr H(h')=\sum_iA_i'D^{J_i'}Q',
\]
with
\[
 \deg h'\le\Lambda(r,m,N),\qquad
 \Gauss{A_i'}\le\deg h',\qquad
 w(J_i')\le2rm+1+r .
\]
Here $\mathscr H(h')$ uses $Z=X_{*,0}^{p^m}$ for the added direction.

Set $Z=1$ and write $h(X_1,\ldots,X_s)=h'(X_1,\ldots,X_s,1)$.  This polynomial
is nonzero.  Indeed, decompose $h'=\sum_{d=0}^{\delta}Z^{\delta-d}h_d(X)$,
where $h_d$ is ordinary homogeneous of degree $d$ and $\delta=\deg h'$.  If
$h'(X,1)=0$, comparing ordinary homogeneous components gives $h_d=0$ for
every $d$, hence $h'=0$, a contradiction.  Also $\deg h\le\delta$.
Specialize the added Witt direction to $[1]=(1,0,\ldots,0)$.  Every
$D^{J_i'}Q'$ with a positive added-direction exponent is zero, while the
remaining terms specialize to derivatives of $Q$.  Evaluation does not
increase coefficient weights.  We therefore obtain
\eqref{nf:eq:positivecharelimination} with
\[
 \deg h\le\Lambda(r,m,N)\le E_0,\qquad \Gauss{A_i}\le E_0,
\]
and
\[
 w(J_i)\le2(s+1)m+1+(s+1)
 \le2(s+1)(m+1)=2(s+1)n .
\]
This is the asserted derivative bound in normalized notation.

It remains to estimate $E_0$.  Put $A=a+k+2$ and $t=(s+1)m$.  From
$s+1\le a$ and $m+1\le a$ we obtain
\[
 (s+1)(m+1)+2\le A^2,\qquad nk+1\le A^2,\qquad t\le A^2 .
\]
Consequently $(rm)!\le(A^2)^t$ and $(N+1)^{rm}\le(A^2)^t$, and direct
multiplication gives
\[
 \Lambda(r,m,N)\le A^{4+4t},\qquad 2(s+1)n\le A^{4+4t}.
\]
Thus $E_0\le2A^{4+4t}\le A^{5+4t}$, because $A\ge2$.  Finally
$4t\le(s+1+m)^2\le a^2$, so
$5+4t\le a^2+5\le(a+10)^2$.  Hence
$E_0\le A^{(a+10)^2}=F_a(k)$.  Monotonicity of the iterates gives the last
inequality.
\end{proof}

This proof uses the positive-characteristic elimination theory of
Section~\ref{sec:elim}; the characteristic-zero étale elimination theorem
\ref{nf:thm:effectiveelimination} is not invoked.  All terminal implications
below use exactly the displayed statement.

\begin{lemma}[growth of the terminal eliminant]
\label{nf:lem:terminaleliminantgrowth}
Put $G(m,d)=F_{m+2}^{[81]}(d)$.  There is a universal choice of $e$ in the
preceding input, with $s=1$, $n=m+1$, and $k=4(m+1)d$, such that
\begin{equation}\label{nf:eq:terminaleliminantgrowth}
 e\le F_{m+2}^{[9]}\bigl(4(m+1)d\bigr),\qquad
 e+4(m+1)d+1\le G(m,d).
\end{equation}
\end{lemma}
\begin{proof}
The first inequality is the preceding input with $a=m+2$.  Write
$F=F_{m+2}$ and $d_0=4(m+1)d$.  The elementary closure property of $F$ gives
\[
 1000(x+y+xy+1)\le F^{[i+1]}(b)
 \qquad\text{whenever }x,y\le F^{[i]}(b).
\]
Taking $x=e$ and $y=d_0$ at level $9$ yields
$e+d_0+1\le F^{[10]}(d_0)$.  Also $d_0\le F(d)$, so
$F^{[10]}(d_0)\le F^{[11]}(d)\le F^{[81]}(d)=G(m,d)$.  This is the second
inequality.
\end{proof}

\begin{theorem}[terminal nonvanishing]
\label{nf:thm:terminalnonvanishing}
Let $e,G$ be as in Lemma~\ref{nf:lem:terminaleliminantgrowth}.  Let $Q\ne0$ have coordinate
mass at most $dq$ in every direction, and suppose
$[\mathsf T_xQ]_I\in\mathfrak B$ whenever
$\wt_p^{\mathrm{norm}}(I)\le(|\iota|-1)d+1$.  Fix $l\in\iota$ and $t$, and
put $z=x_{l,0}^{q}$.  If $p>G(m,d)$, then
\begin{equation}\label{nf:eq:terminalnonvanishing}
\begin{aligned}
 z^e\in{}&\operatorname{span}_K\{z^{e+t}\}
 \mathsf S_{G(m,d)(t+1)}([x_{l,0}])\\
 &\qquad\sqcup\ \mathfrak B\mathsf S_{G(m,d)(t+1)}(x).
\end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
Choose a monomial $b_0$ of $Q$ whose $l$-mass $M_l(b_0)$ is maximal, and let
$\alpha$ be $b_0$ with its $l$-coordinates removed.  Collecting all monomials
with that same complementary exponent gives a nonzero polynomial $f$ in the
$l$-Witt coordinates alone.  Its coordinate mass is at most $dq$, and its
normalized weight is at most $d$.  Put $P=\mathsf T_{x_l}f$.  A coefficient
$P_J$ is the evaluation of $D^Jf$ at $x_l$.  If
$\wt_p^{\mathrm{norm}}(J)\le1$, maximality of $M_l(b_0)$ shows that the
corresponding coefficient of $\mathsf T_xQ$ has normalized weight at most
$(|\iota|-1)d+1$; consequently $P_J\in\mathfrak B$.

Apply Theorem~\ref{nf:thm:positivecharelimination} to $f^{4(m+1)}$.  It
gives a nonzero ordinary polynomial $h$ of degree at most $e$ and an identity
\eqref{nf:eq:positivecharelimination}.  Every coefficient of $P$ has span
bound $d$ in $x_l$.  An induction on $c$ using the antidiagonal decomposition
of exponents proves
\begin{equation}\label{nf:eq:terminalpowercoefficients}
 [Z^J](P^{c+1})\in\mathfrak B\mathsf S_{(c+1)d}(x_l)
 \qquad\bigl(\wt_p^{\mathrm{norm}}(J)\le c+1\bigr).
\end{equation}
Indeed, in a product decomposition $J=J_1+J_2$, either
$\wt_p^{\mathrm{norm}}(J_1)\le1$, in which case the first factor is in
$\mathfrak B$, or $\wt_p^{\mathrm{norm}}(J_2)\le c$, in which case the
induction hypothesis applies.  Since each $J_i$ in the eliminant has weight
at most $4(m+1)$, evaluating the eliminant identity gives
\begin{equation}\label{nf:eq:terminaleliminantvalue}
 h(z)\in\mathfrak B\mathsf S_{4(m+1)d+e}(x),
 \qquad z=x_{l,0}^{q}.
\end{equation}
Here the factor $e$ comes from the coefficients $A_i$, and evaluation of
$\tau_m(h)$ at $x_l$ gives $h(x_{l,0}^{p^m})=h(z)$ by the definition of $z$.

Let $s_0$ be the least exponent occurring in $h$, and write $c=h_{s_0}\ne0$.
Then
\begin{equation}\label{nf:eq:terminalhlowestterm}
 h(z)=cz^{s_0}+z^{s_0+1}w_0,
\end{equation}
with $s_0\le e$ and $w_0\in\mathsf S_e([x_{l,0}])$.  We construct inductively
$q_n\in\mathsf S_{ne}([x_{l,0}])$ and
$\beta_n\in\mathfrak B
 \mathsf S_{4(m+1)d+e+n(e+1)}(x)$ such that
\begin{equation}\label{nf:eq:terminalpowerrecurrence}
 z^e=z^{e+n}q_n+\beta_n .
\end{equation}
For $n=0$, take $q_0=1$ and $\beta_0=0$.  Given the $n$-th identity, put
$k=e+n-s_0\ge0$.  Multiplying \eqref{nf:eq:terminalhlowestterm} by
$z^kq_n/c$ and substituting $z^{e+n}=z^kz^{s_0}$ gives
\[
 z^{e+n}=-z^{e+n+1}c^{-1}q_nw_0
       +c^{-1}z^kq_nh(z).
\]
Substituting this into the $n$-th identity proves the next identity with
\[
 q_{n+1}=-c^{-1}q_nw_0,\qquad
 \beta_{n+1}=\beta_n+c^{-1}z^kq_nh(z).
\]
The bounds for $q_{n+1}$ and $\beta_{n+1}$ follow from
$k+n e\le(e+n)+ne$, together with
\eqref{nf:eq:terminaleliminantvalue}.

Take $n=t$.  The first term on the right of
\eqref{nf:eq:terminalpowerrecurrence} is the displayed main term, because
$te\le G(m,d)(t+1)$.  Its error scale is at most
$4(m+1)d+e+t(e+1)\le G(m,d)(t+1)$ by
\eqref{nf:eq:terminaleliminantgrowth}.  This proves
\eqref{nf:eq:terminalnonvanishing}.
\end{proof}

\begin{theorem}[terminal unit normalization]
\label{nf:thm:terminalunitnormalization}
Under the hypotheses of Theorem~\ref{nf:thm:terminalnonvanishing}, suppose in
addition that $G(m,D+1)\le g$, $t\le g$, $(g+2)^4\le k$, and that, for some
$b\ge0$,
the translated coefficients below index $(\Theta+1)q$ belong to
$\mathfrak B\mathsf S_b(w)$, where $b+(g+2)^4\le k$.  Then, for
every local shape $f$,
\begin{equation}\label{nf:eq:terminalunitmain}
 x_{l_1,0}^{eq}\in
 \operatorname{span}_K\{\beta_{\mathrm{none},f,0}^{q}\}
 \mathsf S_k(F_{\mathrm{none},f})
 \sqcup\mathfrak B\mathsf S_k(w),
\end{equation}
and there is $y\in\mathsf S_k(w)$ with
\begin{equation}\label{nf:eq:terminalunitinverse}
 x_{l_1,0}^{eq}y=1 .
\end{equation}
\end{theorem}
\begin{proof}
The weight condition in Theorem~\ref{nf:thm:terminalnonvanishing} follows
from the index hypothesis: with $n=s+r$,
\[
 \ind_\Gamma(I)\le\Gamma\sum_lM_l(I),
\]
and $\Gamma((n-1)(D+1)+1)=\Theta$.  Apply that theorem with $d=D+1$ and
with base module $\mathfrak B\mathsf S_b(w)$.  Since every coordinate of
$x$ has span bound at most $g$ in $w$, its error term lies in
\[
 \mathfrak B\mathsf S_{b+gG(m,D+1)(t+1)}(w).
\]

By definition,
$\beta_{\mathrm{none},f}=x_{l_1}^{e+t}$ when the local exponent
$e_{l_1}$ is nonnegative, and $\beta_{\mathrm{none},f}=x_{l_1}^{e}$
otherwise.  In the negative case \eqref{nf:eq:terminalunitmain} is immediate
from the main generator itself.  In the nonnegative case, the main term of
\eqref{nf:eq:terminalnonvanishing} has generator $\beta_0^q$.  Moreover
$x_{l_1}=u^{e_{l_1}}u'_f$, so $[x_{l_1,0}]$ has local span bound at most
$W+1$.  Substitution therefore enlarges the main scale to
$(W+1)G(t+1)$, while the error scale is at most $b+gG(t+1)$.  Both scales
are covered by $k$: the main scale satisfies
\[
 (W+1)G(t+1)\le(g+1)\bigl(g(g+1)\bigr)\le(g+2)^4\le k,
\]
and the error scale satisfies
$b+gG(t+1)\le b+(g+2)^4\le k$.
Finally let $x'_{l_1}$ be the given Witt inverse of $x_{l_1}$ and set
$y=(x'_{l_1,0})^{eq}$.  Its span bound is $eg\le k$, and
\[
 x_{l_1,0}^{eq}y=(x_{l_1,0}x'_{l_1,0})^{eq}=1,
\]
which is \eqref{nf:eq:terminalunitinverse}.
\end{proof}

\paragraph{Common parameters and the recursive coefficient chain.}
We now fix the parameters of Proposition~\ref{nf:prop:rectangularschedule}:
$n=s+r$, $L=s+1-j_1$, $\Gamma=\Gamma_{m,D,n}$,
$\Theta=\Theta_{m,D,n}$, and
\begin{equation}\label{nf:eq:commonwidth}
 k_w=m+\Gamma+\Theta+(g+1)^3\le(g+2)^6 .
\end{equation}
For $a<(\Theta+1)L$, put $\theta(a)=a/L$ and $j(a)=s-a\bmod L$.  Define
\begin{equation}\label{nf:eq:commongenerators}
 G_a=
 \begin{cases}
 \mathcal G_{\theta(a),j(a)},&a<(\Theta+1)L,\\[2pt]
 \{x_{l_1,0}^{eq}\},&a=(\Theta+1)L,
 \end{cases}
 \qquad \lambda=(\Theta+1)L+1 .
\end{equation}
Let $o(a)=\operatorname{some}(j(a))$ in the first case and
$o(a)=\mathrm{none}$ in the second.  Set
\[
 \mathcal O=\mathsf S_k(w),\qquad \mathcal R=\mathsf L_k(r),
 \qquad \mathcal F_{a,f}=
 \operatorname{span}_K\{\beta_{o(a),f,0}^{q}\}\mathsf S_k(F_{o(a),f}).
\]

\begin{theorem}[common-parameter coefficient chain]
\label{nf:thm:commonparameterchain}
Assume the common configuration hypotheses.  If $k\ge(g+2)^{100}$, then
there are submodules
$C_a$ such that $C_0=0$,
\begin{equation}\label{nf:eq:commonchainlayers}
 C_{a+1}\subseteq\mathcal O,\qquad
 C_{a+1}\subseteq\mathcal F_{a,f}+(C_a+\mathcal R)\mathcal O
 \quad(a<\lambda),
\end{equation}
and
\begin{equation}\label{nf:eq:commonchainterminal}
 1\in(C_\lambda+\mathcal R)\mathcal O .
\end{equation}
In fact one may take $C_a=\operatorname{span}_K(\bigcup_{b<a}G_b)$.
\end{theorem}
\begin{proof}
The crude substitution estimate puts every nonterminal generator in
$\mathsf S_{2gn(D+1)}(w)$, and the terminal generator in
$\mathsf S_{eg}(w)$.  Since
$2gn(D+1)\le(g+2)^4$ and $eg\le(g+2)^2$, both are contained in
$\mathcal O$.  Thus $G_a\subseteq\mathcal O$.

Fix a nonterminal $a$, and write $\theta=\theta(a)$, $j=j(a)$.  If
$\theta>0$, the stage $(\theta-1,j_1)$ occurs at an index strictly before
$a$; Theorem~\ref{nf:thm:initialframepropagation} therefore gives
\[
 [\mathsf T_xQ]_I\in C_a\mathsf S_{(g+k_w+2)^5}(w)
 \qquad(\ind_\Gamma(I)<\theta q).
\]
For $\theta=0$ the index range is empty.  Every stage $(\theta,j')$ with
$j'>j$ also occurs before $a$ by Proposition
\ref{nf:prop:rectangularschedule}, so its generators lie in $C_a$.  Theorem
\ref{nf:thm:singlestageassembly}, with width $k_w$, yields
\[
 G_a\subseteq\mathcal F_{a,f}+(C_a+\mathcal R)
 \mathsf S_{(2g+k_w+2)^{11}}(w).
\]
By \eqref{nf:eq:commonwidth},
$(2g+k_w+2)^{11}\le(g+2)^{77}\le k$, proving the nonterminal layer
inclusion.

At $a=(\Theta+1)L$, stage $(\Theta,j_1)$ is strictly earlier, so Theorem
\ref{nf:thm:initialframepropagation} supplies the base below
$(\Theta+1)q$ with scale $b=(g+k_w+2)^5$ in $C_a\mathsf S_b(w)$.  The common
local-size bounds include $t\le g$ and $W\le g$.  Moreover
\[
 b+(g+2)^4\le(g+2)^{36}\le k .
\]
Theorem~\ref{nf:thm:terminalunitnormalization}, with this $b$, therefore gives
the terminal generator inclusion and the terminal inverse in $\mathcal O$.

The abstract criterion Lemma~\ref{nf:lem:abstractcoefficientchain} now proves
\eqref{nf:eq:commonchainlayers} and $C_0=0$.  For the terminal assertion, use
the second part of Theorem~\ref{nf:thm:terminalunitnormalization}.  It gives
$y\in\mathcal O$ with $x_{l_1,0}^{eq}y=1$.  Since
$x_{l_1,0}^{eq}\in G_{\lambda-1}\subseteq C_\lambda$, we obtain
$1\in(C_\lambda+\mathcal R)\mathcal O$.
\end{proof}

The length bound for the chain is exactly
\eqref{nf:eq:schedulelengthbound}.  The proof uses one common width $k$ at
all layers; neither the local span bounds nor the relation-module width is
allowed to grow with $a$.

\begin{lemma}[weighted clearing of Witt coordinates]
\label{nf:lem:weightedWittclearing}
Let $K$ have characteristic $p$, put $n=m+1$ and $q=p^m$, and let $R$ be a
coordinate polynomial of depth $n$ in Witt vectors $Y_i$.  Suppose that every
monomial of $R$ has normalized weight at most $k$.  Adjoin one further Witt
vector $X$.  There is a coordinate polynomial $R^\sharp(X;Y_iX)$, homogeneous
of normalized weight $nk$, such that, over every commutative $K$-algebra,
\begin{equation}\label{nf:eq:weightedWittclearing}
 \operatorname{ev}(R^\sharp)
 =(X_0^q)^{nk}\operatorname{ev}_Y(R).
\end{equation}
Here the none-variable is evaluated at $X$ and the variable indexed by $i$ is
evaluated at $Y_iX$.
\end{lemma}
\begin{proof}
Work first in the fraction field of the generic coordinate ring and define
$y_i=Y_i/X$.  Thus $Y_i=Xy_i$.  In characteristic $p$, the $j$-th universal
multiplication coordinate has the form
\begin{equation}\label{nf:eq:multiplicationdivision}
 (Xy)_j=X_0^{p^j}y_j+X_jy_0^{p^j}+M_j,
\end{equation}
where $M_j$ involves only $X_0,\ldots,X_j$ and $y_0,\ldots,y_{j-1}$.  More
precisely, reduction modulo $p$ removes the terms divisible by $p^{j+1}$ in
the integral ghost-component calculation.  Every monomial of $M_j$ has
$X$-weight $p^j$ and $y$-weight $p^j$, where $X_r$ and $y_r$ have weight
$p^r$ before division.

We prove inductively that
\begin{equation}\label{nf:eq:divisiondenominator}
 X_0^{(j+1)p^j}y_j\in K[X_0,\ldots,X_j,(Xy)_0,\ldots,(Xy)_j].
\end{equation}
For $j=0$ this is $X_0y_0=(Xy)_0$.  For the step, assign weight zero to the
already constructed fractions $y_r$ ($r<j$).  Separate weighted homogeneity
of the Witt multiplication polynomials shows that every lower term in
\eqref{nf:eq:multiplicationdivision} has polynomial weight $p^j$.  It also
shows that a lower term of total $y$-weight $p^j$ has denominator dividing
$X_0^{jp^j}$: if its exponents are $a_r$, then
$\sum_{r<j}p^ra_r=p^j$ and hence
\[
 \sum_{r<j}(r+1)p^ra_r\le j\sum_{r<j}p^ra_r=jp^j .
\]
The additional factor $X_0^{p^j}$ in
\eqref{nf:eq:multiplicationdivision} proves
\eqref{nf:eq:divisiondenominator}.  Since $j+1\le n$, padding the numerator
gives a polynomial $H_{i,j}$ such that $X_0^{np^j}y_{i,j}=H_{i,j}$.  With the
same weight convention, $y_{i,j}$ has weight zero and $H_{i,j}$ is homogeneous
of weight $np^j$.

Now take a monomial $Y^a$ occurring in $R$, and put
$W(a)=\sum_{i,j}p^{j-m}a_{i,j}\le k$.  Substitution gives
\[
 Y^a=X_0^{-\sum n p^ja_{i,j}}\prod_{i,j}H_{i,j}^{a_{i,j}} .
\]
Multiplying by $X_0^{nkp^m}$ therefore clears its denominator.  The resulting
polynomial has weight
\[
 nkp^m-\sum_{i,j}np^ja_{i,j}
   +\sum_{i,j}np^ja_{i,j}=nkp^m .
\]
Its normalized weight is consequently $nk$.  Performing this construction
with the common exponent $nkp^m$ for every monomial is linear and yields
$R^\sharp$.  The identity just proved in the generic fraction field is a
polynomial identity after clearing denominators, so it remains valid after
every $K$-algebra specialization.  This is
\eqref{nf:eq:weightedWittclearing}.
\end{proof}

\begin{lemma}[the finite clearing identity behind polynomial refinement]
\label{nf:lem:finiteclearingidentity}
Let $S$ be a commutative ring and let $\Phi$ be finite.  Suppose that
$d,e,b_f,v_f,\Delta,\delta\in S$ satisfy
\[
 de=1,\qquad b_fv_f=1,\qquad \delta\Delta=1 .
\]
Let $q,\pi_f,\rho_f\in S$ satisfy
$q=eb_f\rho_f+\pi_f$.  Put $A\ge0$ and define
\[
 S(a)=\sum_fa_fd\prod_{h\ne f}b_h .
\]
Suppose that the following three identities hold:
\begin{align}
 \delta\prod_fb_f
 &=cX^AMS(y),\label{nf:eq:clearingfirst}\\
 MS(y)&=U\bigl(S(g)+\mu S(y)\bigr),\label{nf:eq:clearingsecond}\\
 \mathfrak P&=M\sum_fy_fn_{1,f}^A\rho_f,\qquad
 \mathfrak Q=\sum_fg_fn_{0,f}^A\rho_f
             +\mu\sum_fy_fn_{1,f}^A\rho_f .
 \label{nf:eq:clearingthird}
\end{align}
Then, with $H=cX^A\Delta$,
\begin{align}
 q&=\mathfrak P H+
 \sum_f\pi_fHMy_fn_{1,f}^Adv_f,\label{nf:eq:finiteclearedq}\\
 \mathfrak P-U\mathfrak Q
 &=-\sum_f\pi_fAdv_f\bigl(My_fn_{1,f}^A
   -Ug_fn_{0,f}^A-U\mu y_fn_{1,f}^A\bigr).
 \label{nf:eq:finiteclearedPQ}
\end{align}
\end{lemma}
\begin{proof}
From $q=eb_f\rho_f+\pi_f$ and the four inverse identities,
$\rho_f=dv_f(q-\pi_f)$.  Hence, for every family $a_f$,
\begin{equation}\label{nf:eq:rhosubstitution}
 \sum_fa_f\rho_f
 =q\sum_fa_fdv_f-\sum_f\pi_fa_fdv_f .
\end{equation}
Moreover $V:=\prod_fv_f$ satisfies $V\prod_fb_f=1$ and
\begin{equation}\label{nf:eq:producteraseinverse}
 VS(a)=\sum_fa_fdv_f .
\end{equation}
Indeed, in the $f$-th summand the product of all $v_h$ cancels every
$b_h$ except $b_f$, and the remaining $v_f$ is precisely the displayed
factor.

Apply \eqref{nf:eq:rhosubstitution} with $a_f=y_fn_{1,f}^A$ and use
\eqref{nf:eq:producteraseinverse}.  Multiplication by $H$ gives
\[
 \mathfrak P H
 =qHMV S(y)-HM\sum_f\pi_fy_fn_{1,f}^Adv_f .
\]
But \eqref{nf:eq:clearingfirst} says
$HMS(y)=\Delta\delta\prod_fb_f=\prod_fb_f$, so
$HMVS(y)=1$.  Rearranging proves \eqref{nf:eq:finiteclearedq}.

For the second identity, put
$T_f=My_fn_{1,f}^A-Ug_fn_{0,f}^A-U\mu y_fn_{1,f}^A$.
The definitions of $\mathfrak P,\mathfrak Q$ give
$\mathfrak P-U\mathfrak Q=\sum_fT_f\rho_f$.  By
\eqref{nf:eq:rhosubstitution} and \eqref{nf:eq:producteraseinverse},
the coefficient of $q$ is
\[
 V\bigl(MS(y)-US(g)-U\mu S(y)\bigr),
\]
which vanishes by \eqref{nf:eq:clearingsecond}.  The remaining term is
exactly \eqref{nf:eq:finiteclearedPQ}.
\end{proof}

\begin{theorem}[one-layer polynomial refinement]
\label{nf:thm:onelayepolynomialrefinement}
Consider one layer $a$ of the coefficient chain before transport to the raw
configuration.  Write $n=m+1$, $A=nk$, and let $j=o(a)$.  Suppose that the
clearing polynomials furnished by the universal configuration have total
degree at most $g$, and that
\[
 n+k+|\Phi|+|\mu|\le g .
\]
For $q\in C_{a+1}$, choose for every shape $f$ a coordinate polynomial $R_f$
of normalized weight at most $k$ and an error $\pi_f\in(C_a+\mathcal R)
\mathsf S_k(E,t)$ such that
\[
 q=\Phi(E\beta_{j,f})\operatorname{ev}(R_f)+\pi_f ,
 \qquad \Phi(Z)=Z_0^{p^m}.
\]
Apply Lemma~\ref{nf:lem:weightedWittclearing} to every $R_f$, substitute the
result into the two polynomials defining the value and tangent branches of
the universal configuration, and call the resulting raw coordinate
polynomials $P,R$.  Then $P,R$ have normalized weight at most $nk+2$, the
$\tau$-weight of $P$ is at most
\[
 \tau(M_j)+s'_j+A s_j,
\]
and the identities of Lemma~\ref{nf:lem:finiteclearingidentity} hold with
$\mathfrak P=\operatorname{ev}(P)$ and
\[
 U\mathfrak Q=\operatorname{ev}(X_{u(a),0}^{p^m}R).
\]
Consequently
\begin{align}
 q&\in\operatorname{span}_K\{\operatorname{ev}P\}
 \mathsf J_{(g+2)^3}(w)\notag\\
 &\qquad+(C_a+\mathcal R)\mathsf J_{(g+2)^{12}}(w),
 \label{nf:eq:onelayerefinedq}\\
 \operatorname{ev}(P-X_{u(a),0}^{p^m}R)
 &\in(C_a+\mathcal R)\mathsf J_{(g+2)^{12}}(w),
 \label{nf:eq:onelayerefinedPQ}
\end{align}
where $\mathsf J_c(w)$ is the weighted raw Witt span.
\end{theorem}
\begin{proof}
The construction of $P,R$ is explicit.  For every $f$, apply the weighted
Witt-clearing lemma to $R_f$, and call the result $R_f^\sharp$.  Pull it back
using the injective variable map: none is sent to $n_{\varepsilon,f}$, while
the shape coordinate $i$ is sent to $z_{j,f,\varepsilon,i}$.  Multiply the
true branch by
the scalar $y_f$ and sum over $f$.  The polynomial $P$ is the product of this
sum by the raw variable $M_j$.  The polynomial $R$ is the sum of the false
branch, with $g_f$ in place of $y_f$, and $\mu$ times the true branch.  The
substitution identities for the raw configuration make their evaluations
exactly \eqref{nf:eq:clearingthird}.  The identities
\eqref{nf:eq:clearingfirst}--\eqref{nf:eq:clearingsecond} are the cleared
value and tangent equations of the same configuration, after applying the
ring homomorphism $\Phi$ to their zero Witt coordinates.  Thus
Lemma~\ref{nf:lem:finiteclearingidentity} applies verbatim.

For the raw filtration, clearing contributes $As_j$ at the $n_{1,f}$
variables, the factor $y_f$ contributes $s'_j$, and the outer variable
contributes $\tau(M_j)$.  These are the only $\tau$-contributions.  In the
uniform weight-one filtration, $R_f^\sharp$ has weight $nk$; multiplication
by at most two further variables and formation of the two sums give the
bound $nk+2$ for both $P$ and $R$.

It remains to compute the span scales.  Every raw generator has scale $1$,
and raising its zero coordinate to the power $A$ has scale at most $A$.  If
$\Delta$ is the inverse of the selected denominator, its expression as the
clearing element times the product of the other denominators gives scale
$1+|\mu|g$.  Therefore
\[
 H=cX^A\Delta\in\mathsf J_{g+A+1+|\mu|g}(w)
 \subseteq\mathsf J_{(g+2)^3}(w).
\]
The last inclusion follows from $n,k,|\mu|\le g$.  Each product
$My_fn_{1,f}^A$, $Ug_fn_{0,f}^A$, or $U\mu y_fn_{1,f}^A$ has scale at most
$2+A\le(g+2)^3$.  Finally the distinguished inverse $D^{-1}$ and each
$\beta_{j,f}^{-1}$ have scale at most $(g+2)^8$ by the universal
configuration bounds.  Hence every coefficient multiplying $\pi_f$ in
\eqref{nf:eq:finiteclearedq} or \eqref{nf:eq:finiteclearedPQ} lies in
$\mathsf J_B(w)$, where
\[
 B=2(g+2)^3+2(g+2)^8\le(g+2)^{12}.
\]
Substituting these bounds into the two identities proves
\eqref{nf:eq:onelayerefinedq}--\eqref{nf:eq:onelayerefinedPQ}.
\end{proof}

\begin{corollary}[common-width transport of the refined chain]
\label{nf:cor:commonwidthrefinement}
Let $B_0=(g+2)^8$, $B_1=(g+2)^{12}$, and suppose
$k'\ge2B_0k+B_1$.  In particular, $k'=(g+2)^{20}$ suffices when $k\le g$.
Assume that the original chain modules and the raw modules satisfy
\[
 \mathsf S_k(E,t)\subseteq\mathsf J_{B_0k}(w),\qquad
 \mathsf L_k(r)\subseteq\mathcal R\mathsf J_{B_0k}(w),
 \qquad \mathsf J_{k'}(w)\subseteq\mathcal O .
\]
Then the chain may be replaced by one with the same $C_a$ and terminal
length, but with layer conclusions
\[
 q\in\operatorname{span}_K\{\operatorname{ev}(P)\}\mathcal O
 +(C_a+\mathcal R)\mathcal O,\qquad
 \operatorname{ev}(P-X_{u(a),0}^{p^m}R)
 \in(C_a+\mathcal R)\mathcal O .
\]
The polynomials $P,R$ have the raw filtration and uniform weight bounds of
Theorem~\ref{nf:thm:onelayepolynomialrefinement}, and
$1\in(C_\lambda+\mathcal R)\mathcal O$ is preserved.
\end{corollary}
\begin{proof}
For any module $C$, the two displayed transport inclusions and multiplicativity
of weighted spans give
\[
 (C+\mathsf L_k(r))\mathsf S_k(E,t)
 \subseteq(C+\mathcal R)\mathsf J_{2B_0k}(w).
\]
Multiplying by $\mathsf J_{B_1}(w)$ gives
\[
 (C+\mathsf L_k(r))\mathsf S_k(E,t)\mathsf J_{B_1}(w)
 \subseteq(C+\mathcal R)\mathsf J_{2B_0k+B_1}(w)
 \subseteq(C+\mathcal R)\mathcal O .
\]
Apply this with $C=C_a$ to the error terms in
Theorem~\ref{nf:thm:onelayepolynomialrefinement}; its main coefficient scale
$(g+2)^3$ is at most $k'$.  At the terminal layer, use the same transport
inclusion without the additional factor $B_1$.  Thus neither the recursion
nor the terminal unit membership is lost.
\end{proof}

\subsection{Explicit Witt--Taylor elimination and the differential terminal argument}
\label{nf:sec:explicitdifferentialelimination}

The refined chain produced above is still a chain in a fraction field.  The
next step turns it into polynomial membership in the recursive null layers.
We write out the elimination operator rather than treating its existence as a
separate axiom.  Throughout this subsection $K$ is a field of characteristic
$p$, $n\ge1$, and $q=p^{n-1}$.  For a finite set $\iota$, put
\[
 \mathscr A_{n,\iota}:=K[X_{l,j}:l\in\iota,\ 0\le j<n].
\]
For an exponent $I$ write
\[
 |I|_p:=\sum_{l,j}p^jI_{l,j},\qquad
 \operatorname{wt}(I):=\frac{|I|_p}{q}.
\]
Thus $\operatorname{wt}(I)$ is the normalized unit weight already used in
\eqref{eq:nullfiltration}.  If $\tau:\iota\to\RR_{\ge0}$, we similarly write
$\operatorname{wt}_\tau(I)=\sum_{l,j}\tau_lp^jI_{l,j}/q$.  Hasse
differentiation in all the coordinates $X_{l,j}$ is denoted by $D^I$.

Fix finite sets $\alpha,\beta$ and Witt vectors
\[
 D,N_l\in W_n\bigl(K[X_a:a\in\alpha]\bigr)\qquad(l\in\beta),
\]
all obtained from integer polynomials of total degree at most $c$.  Their
images in $W_n(\mathscr A_{n,\alpha\sqcup\beta})$ are denoted by the same
letters.  Write $d=D_0$, $\Delta=d^q$, and let $Y_l$ be the generic Witt
vector attached to $l\in\beta$.  The defining relations are
\begin{equation}\label{nf:eq:standardrelations}
 r_l:=D Y_l-N_l\qquad(l\in\beta).
\end{equation}
We assume $\Delta\ne0$ in $\mathscr A_{n,\alpha}$.

\begin{lemma}[truncated Witt inversion]
\label{nf:lem:truncatedWittinverse}
Define
\begin{equation}\label{nf:eq:truncatedWittinverse}
 G_n(D):=\sum_{s=0}^{n-1}(-1)^s[d]^{n-1-s}(D-[d])^s .
\end{equation}
Then, after truncation to depth $n$,
\begin{equation}\label{nf:eq:truncatedWittinverseidentity}
 D G_n(D)=[d]^n .
\end{equation}
Moreover $D-[d]$ has zero coordinate in degree zero, and the $j$-th
coordinates of $D-[d]$ and $G_n(D)$ have normalized unit weights at most
$cp^j/q$ and $(n-1)cp^j/q$, respectively.
\end{lemma}
\begin{proof}
A Witt vector whose zero coordinate vanishes has nilpotent image of order at
most $n$ in the length-$n$ Witt ring.  This follows coordinate by coordinate
from the universal addition and multiplication formulas: a product of $s$
such vectors has zero coordinates below degree $s$.  Consequently
\[
 ([d]+(D-[d]))\sum_{s=0}^{n-1}(-1)^s[d]^{n-1-s}(D-[d])^s
 =[d]^n-(-1)^n(D-[d])^n=[d]^n .
\]
The left side is $DG_n(D)$.  The weight assertion follows from weighted
homogeneity of the Witt coordinate polynomials: the $j$-th coordinate of a
Witt vector evaluated at a polynomial of total degree at most $c$ has weight
at most $cp^j/q$.  Multiplication by $[d]$ contributes no positive
$j$-coordinate weight, and the $s$-fold product therefore contributes at
most $scp^j/q$.  Taking the largest term $s=n-1$ proves the last claim.
\end{proof}

Define substitution vectors in $W_n(\mathscr A_{n,\alpha\sqcup\beta})$ by
\begin{equation}\label{nf:eq:eliminationsubstitution}
 z_a:=0\quad(a\in\alpha),\qquad
 z_l:=-r_lG_n(D)\quad(l\in\beta).
\end{equation}
For an exponent $I$ on all coordinates $(l,j)$, let $z^I$ denote the product
of the corresponding scalar coordinates $z_{l,j}^{I_{l,j}}$.  This is an
ordinary polynomial, not a Witt product.

\begin{theorem}[the standardized Witt--Taylor operator]
\label{nf:thm:standardWittTaylor}
For every integer $t>0$, define a $K$-linear endomorphism of
$\mathscr A_{n,\alpha\sqcup\beta}$ by
\begin{equation}\label{nf:eq:standardWittTaylor}
 T_t(A):=\sum_{\operatorname{wt}(I)<t}
 d^{\,n(qt-|I|_p)}z^I D^IA .
\end{equation}
The sum is finite, and every exponent is nonnegative.  It has the following
properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item If $f$ is pulled back from $\mathscr A_{n,\alpha}$, then
 $T_t(fA)=fT_t(A)$.
\item $T_t(1)=d^{nqt}=\Delta^{nt}$.
\item Let $0\le\tau_l\le t_0$ for every $l$.  If $A$ has
 $\tau$-weight at most $\gamma$, then $T_t(A)$ has $\tau$-weight at most
 \begin{equation}\label{nf:eq:standardWittTaylorweight}
  \gamma+t_0(nc+c+1)t .
 \end{equation}
\item Let $\mathcal R_{t,b}$ be the relation image generated by evaluations
 at \eqref{nf:eq:standardrelations} of polynomials whose normalized weights
 lie between $t$ and $b$.  If $t\le b$, $A$ has unit weight at most $b$, and
 $A$ vanishes at every field specialization satisfying $D Y_l=N_l$ and
 $d\ne0$, then
 \begin{equation}\label{nf:eq:standardWittTaylorrelation}
  \Delta^{n(b-t)}T_t(A)
  \in\mathcal R_{t,b}\,\mathsf B_{b+ncb}.
 \end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Only finitely many exponents satisfy $|I|_p<qt$, and for these exponents
$qt-|I|_p\ge0$.  Part (a) is the Hasse Leibniz formula.  Indeed, $z^I=0$ if
$I$ involves an $\alpha$-coordinate.  For the remaining $I$, every
derivative of positive order in a $\beta$-coordinate kills $f$, so
$D^I(fA)=fD^IA$.

For (b), $D^I1=0$ unless $I=0$, and the $I=0$ term is $d^{nqt}$.
Since $\Delta=d^q$, this is $\Delta^{nt}$.

For (c), first observe from \eqref{nf:eq:standardrelations} and Lemma
\ref{nf:lem:truncatedWittinverse} that $z_{l,j}$ has $\tau$-weight at most
$t_0(nc+1)p^j/q$.  Hence
\[
 \operatorname{wt}_\tau(z^I)\le t_0(nc+1)\operatorname{wt}(I).
\]
Also $d$ has unit weight at most $c/q$.  More precisely, the $\tau$-weight
of $d$ is at most $t_0c/q$: each coordinate $D_j$ has unit weight at most
$cp^j/q$, and conversion from unit weight to $\tau$-weight multiplies this
bound by at most $t_0$.  Thus the displayed power of $d$ has $\tau$-weight
at most $nct_0(t-\operatorname{wt}(I))$.  Hasse differentiation lowers
weight, and therefore the $I$-term of \eqref{nf:eq:standardWittTaylor} has
$\tau$-weight at most
\begin{align*}
&(\gamma-\operatorname{wt}_\tau I)
 +nct_0(t-\operatorname{wt}I)
 +t_0(nc+1)\operatorname{wt}I\\
&\qquad\le \gamma+t_0nct
 +t_0\operatorname{wt}I
 \le\gamma+t_0(nc+1)t
 \le\gamma+t_0(nc+c+1)t .
\end{align*}
Here we used $\operatorname{wt}_\tau I\le t_0\operatorname{wt}I$ and
$\operatorname{wt}I<t$.  This is
\eqref{nf:eq:standardWittTaylorweight}.

It remains to prove (d).  Let $S$ be the fraction field of
$\mathscr A_{n,\alpha\sqcup\beta}$, and let $X$ be the image of the generic
variable family in $S$.  Since $d\ne0$, $D$ is a unit in $W_n(S)$; put
$y_l=N_l/D$ and define
\[
 \eta_a=0\quad(a\in\alpha),\qquad
 \eta_l=y_l-X_l\quad(l\in\beta).
\]
The variable family $X+\eta$ has the original $\alpha$-coordinates and has
$\beta$-coordinates $y_l$, so the vanishing hypothesis gives
$A(X+\eta)=0$.  On the other hand,
$r_l=D(X_l-y_l)=-D\eta_l$, and Lemma
\ref{nf:lem:truncatedWittinverse} therefore yields
\[
 z_l=-r_lG_n(D)=D\eta_lG_n(D)=[d]^n\eta_l .
\]
Taking the $j$-th coordinate gives
$z_{l,j}=d^{np^j}\eta_{l,j}$, and hence
$z^I=d^{n|I|_p}\eta^I$.  Universal Hasse--Taylor expansion now gives
\begin{equation}\label{nf:eq:universalTaylorcancellationproof}
\begin{aligned}
 \sum_{\operatorname{wt}(I)\le b}
 D^IA\;d^{n(qb-|I|_p)}z^I
 &=d^{nqb}\sum_{\operatorname{wt}(I)\le b}D^IA(X)\,\eta^I\\
 &=d^{nqb}A(X+\eta)=0 .
\end{aligned}
\end{equation}
Terms with $\operatorname{wt}(I)>b$ do not occur because $D^IA=0$ when $A$
has weight at most $b$.  Since the displayed sum is a polynomial, its
vanishing in $S$ already gives
\begin{equation}\label{nf:eq:universalTaylorcancellation}
 \sum_{\operatorname{wt}(I)\le b}
 D^IA\;d^{n(qb-|I|_p)}z^I=0
\end{equation}
in $\mathscr A_{n,\alpha\sqcup\beta}$.

For $\operatorname{wt}(I)<t$, the $I$-term of
\eqref{nf:eq:universalTaylorcancellation} is precisely the corresponding
term of $\Delta^{n(b-t)}T_t(A)$, because
\[
 n(b-t)q+n(qt-|I|_p)=n(qb-|I|_p).
\]
Thus this product is minus the sum over $t\le\operatorname{wt}(I)\le b$.
For such an $I$, the definition of $z$ gives
\[
 z^I\in\mathcal R_{\operatorname{wt}(I)}
 \mathsf B_{(n-1)c\operatorname{wt}(I)}
 \subseteq\mathcal R_{t,b}
 \mathsf B_{(n-1)c\operatorname{wt}(I)} .
\]
The remaining factors have unit weight at most
\[
 (b-\operatorname{wt}I)+nc(b-\operatorname{wt}I).
\]
Adding the two bounds gives
\[
 (n-1)c\operatorname{wt}I+(b-\operatorname{wt}I)
 +nc(b-\operatorname{wt}I)
 =b+ncb-(c+1)\operatorname{wt}I
 \le b+ncb .
\]
Summing over $I$ proves \eqref{nf:eq:standardWittTaylorrelation}.
\end{proof}

The vanishing hypothesis in part (d) is deliberately geometric.  In the
application it is checked in the universal fraction field: injectivity of
the $\alpha$-coordinate ring into that field converts one generic evaluation
identity into vanishing at every field specialization.

\medskip
\noindent\emph{The generic raw model.}
Let $A_0=\mathscr A_{n,\alpha}$ and $L=\operatorname{Frac}(A_0)$.  Denote by
$\operatorname{ev}$ evaluation at the universal $\alpha$-variables and at
$y_l=N_l/D\in W_n(L)$.  For $b\ge0$, let $\mathcal O_b\subset L$ be the image
of the unit-weight ball $\mathsf B_b$ under evaluation at the generic
$\alpha$-variables and $D^{-1}$.  Let $\mathcal R$ be the relation module
attached to the additional $\alpha$-relations $\rho_i=0$.

\begin{lemma}[clearing a raw Witt span]
\label{nf:lem:rawspanclearing}
If $y\in\mathcal O_b$, there is $Q\in A_0$ of normalized unit weight at most
$(nN+1)b$ such that
\begin{equation}\label{nf:eq:rawspanclearing}
 \iota_L(Q)=\Delta^{nb}y ,
\end{equation}
where $\iota_L:A_0\hookrightarrow L$.  Here $N$ is any common total-degree
bound for the integer polynomial defining $D$.
\end{lemma}
\begin{proof}
The inverse coordinates satisfy, for $0\le j<n$,
\begin{equation}\label{nf:eq:inversecoordinateclearing}
 d^{np^j}(D^{-1})_j\in A_0,\qquad
 \operatorname{wt}\bigl(d^{np^j}(D^{-1})_j\bigr)
 \le nNp^j/q .
\end{equation}
Indeed, the zero-coordinate equation is $D_0(D^{-1})_0=1$.  In higher
coordinates, the equation $DD^{-1}=1$ expresses $d(D^{-1})_j$ using lower
inverse coordinates.  Induction on $j$, together with the same weighted
homogeneity calculation as in Lemma~\ref{nf:lem:weightedWittclearing},
clears the denominator by $d^{np^j}$ and gives the stated weight.  The
factor $n$, rather than $j+1$, leaves room for uniform padding.

Take a monomial $M$ of raw weight $W=\sum p^jI_{a,j}\le qb$ in the generic
$\alpha$-coordinates and the coordinates of $D^{-1}$.  Clearing all inverse
coordinates uses the exponent $\sum np^jI_{a,j}\le nqb$.  Pad the numerator
by a power of $d$ so that the common exponent is exactly $nqb$.  The
resulting numerator has weight at most
\[
 \sum_{a,j}(nN+1)p^jI_{a,j}/q\le(nN+1)b .
\]
Since $d^{nqb}=\Delta^{nb}$, linearity over $K$ yields $Q$ satisfying
\eqref{nf:eq:rawspanclearing}.
\end{proof}

\begin{lemma}[clearing a relation times a raw factor]
\label{nf:lem:relationtimesrawclearing}
Let $r\in\mathcal R$ and $w\in\mathcal O_{B_{\max}}$.  There are
$Z,O\in A_0$ such that
\begin{equation}\label{nf:eq:relationtimesrawclearing}
 \iota_L(Z)=r,\qquad
 \iota_L(O)=\Delta^Ew,\qquad
 \iota_L(ZO)=\Delta^Erw .
\end{equation}
Moreover $Z$ has unit weight at most $Nk$, its image in the extended Witt
ring lies in $\mathfrak R$, and $O$ has unit weight at most
$(nN+1)B_{\max}$.
\end{lemma}
\begin{proof}
By definition of the relation module, $r$ is obtained by evaluating a
polynomial of unit weight at most $k$ at the Witt vectors attached to the
relations $\rho_i$.  Evaluate that same polynomial before passing to $L$.
This gives $Z$ with $\iota_L(Z)=r$ and weight at most $Nk$, because every
relation has total degree at most $N$.  Its extended image is the
corresponding relation value, hence belongs to $\mathfrak R$.  Lemma
\ref{nf:lem:rawspanclearing}, applied at the common scale $B_{\max}$, gives
$O$.  Multiplicativity of $\iota_L$ proves the last identity.
\end{proof}

\begin{lemma}[denominator transport into the relation image]
\label{nf:lem:denominatortransport}
Let $b\ge1$, $eN\le b$, and suppose $A,Q$ have unit weight at most $b$, with
$Q$ pulled back from $A_0$.  If
$\iota_L(Q)=\Delta^e\operatorname{ev}(A)$, then
\begin{equation}\label{nf:eq:denominatortransport}
 \Delta^{e+n(2b-1)}T_1(A)-\Delta^{2nb}Q
 \in\mathcal R_{2b}\mathsf B_{2b+2nNb}.
\end{equation}
The same formula holds after pullback to any larger set of Witt variables.
\end{lemma}
\begin{proof}
Put $A'=\Delta^eA-Q$.  Its evaluation in $L$ is zero, and the universal
specialization argument preceding Lemma~\ref{nf:lem:rawspanclearing} shows
that it satisfies the vanishing hypothesis of Theorem
\ref{nf:thm:standardWittTaylor}(d).  Since $eN\le b$, its unit weight is at
most $2b$.  Theorem~\ref{nf:thm:standardWittTaylor}(d), with $t=1$ and $b$
replaced by $2b$, therefore applies.  Finally
\[
 T_1(A')=\Delta^eT_1(A)-Q\Delta^n
\]
by parts (a) and (b).  Multiplying by $\Delta^{n(2b-1)}$ gives exactly
\eqref{nf:eq:denominatortransport}.
\end{proof}

\subsection{The three-position null-layer induction}
\label{nf:sec:threepositioninduction}

We now fix a refined chain of length $\lambda$ in the generic raw model.
Write $M_a=C_a+\mathcal R$.  The hypotheses are $C_0=0$, and for every
$a<\lambda$ and $q\in C_{a+1}$ there are polynomials $P,R$ of unit weight at
most $k$ such that
\begin{equation}\label{nf:eq:genericrefinedchain}
 q\in\operatorname{span}_K\{\operatorname{ev}P\}\mathcal O_k
 +M_a\mathcal O_k,\qquad
 \operatorname{ev}(P-X_{u(a),0}^qR)\in M_a\mathcal O_k .
\end{equation}
Here $q$ in $X_{u(a),0}^q$ is the Witt scale $p^{n-1}$; no confusion with
the element $q\in C_{a+1}$ will arise below.  We also assume
$C_a\subseteq\mathcal O_k$, $\mathcal R\subseteq\mathcal O_{Nk}$, and the
terminal membership $1\in M_\lambda\mathcal O_k$.  The $\tau$-weight of $P$
is at most $\gamma_a$.

Adjoin two Witt variables $U,V$ and the relation
\begin{equation}\label{nf:eq:booleanrelation}
 U-(1+V\Delta)=0 .
\end{equation}
Let $\mathfrak R$ be the relation image generated by the old relations, the
$\rho_i$, and \eqref{nf:eq:booleanrelation}.  Define factors at the three
positions belonging to stage $a$ by
\begin{equation}\label{nf:eq:threepositionfactors}
 \mathfrak u_{3a+1}=X_{u(a),0}^{qH(H+2)^a},\qquad
 \mathfrak u_{3a}=\mathfrak u_{3a+2}=U^{c+1}.
\end{equation}
At a main position $j=3a+1$, the $\tau$-budget is
$(H+1)(H+2)^a\gamma_a+t(nN+N+1)$; at every other position it is $c$.
With these factors and budgets, define $\mathfrak N_j$ by the recursion
\eqref{eq:nullfiltration}, using $\mathfrak R$ and the common width $k'$ in
place of $\mathcal R_k$ and $k$.

The numerical parameters are
\begin{equation}\label{nf:eq:differentialparameters}
\begin{gathered}
 r_a=(H+2)^a,\qquad V_0=(N+2)(k+1),\\
 B_a=V_0\bigl((H+2)^{\lambda+1}-(H+2)^{a+1}\bigr)
      +V_0(H+2)^\lambda,\\
 B_{\max}=2V_0(H+2)^{2\lambda},\qquad E=nB_{\max},\\
 c=\bigl((N+n+k+t+2)(H+2)^\lambda\bigr)^{10},
 \qquad k'\ge c^3 .
\end{gathered}
\end{equation}
We use $V_0$ rather than $V$ here because $V$ already denotes the Boolean
variable.

\begin{lemma}[scale budget]
\label{nf:lem:differentialscalebudget}
For $a<\lambda$, one has
\begin{align}
 B_{a+1}+V_0(H+1)r_{a+1}&\le B_a,
 \label{nf:eq:scalestep}\\
 B_a+r_a(N+1)k&\le B_{\max},
 \label{nf:eq:scaletop}\\
 r_\lambda k&\le B_\lambda .
 \label{nf:eq:scaleterminal}
\end{align}
Moreover
\begin{equation}\label{nf:eq:scalecbudget}
 (t+1)\bigl(4(n+1)(nN+1)B_{\max}+nN+N+1\bigr)\le c .
\end{equation}
\end{lemma}
\begin{proof}
Write $h=H+2$.  The identity $h^{a+2}=h^{a+1}+(H+1)h^{a+1}$ gives
\[
 B_a-B_{a+1}=V_0(h^{a+2}-h^{a+1})
 =V_0(H+1)h^{a+1},
\]
which is \eqref{nf:eq:scalestep}.  For \eqref{nf:eq:scaletop}, use
$(N+1)k\le V_0$ and $r_a\le h^{a+1}$.  The natural-subtraction term in $B_a$
therefore cancels, leaving
\[
 B_a+r_a(N+1)k\le V_0h^{\lambda+1}+V_0h^\lambda
 \le2V_0h^{2\lambda}=B_{\max}.
\]
At $a=\lambda$, $B_\lambda=V_0h^\lambda$ and $k\le V_0$, proving
\eqref{nf:eq:scaleterminal}.

For the last inequality put $s=N+n+k+t+2$ and $h_0=h^\lambda$.  Then
$t+1,n+1\le s$, $nN+1,V_0,nN+N+1\le s^2$, and $h_0^2\le h_0^{10}$.
Consequently the left side of \eqref{nf:eq:scalecbudget} is at most
\[
 s\bigl(8s^5h_0^2+s^2\bigr)\le9s^6h_0^2
 \le s^{10}h_0^{10}=c .
\]
All intermediate terms are nonnegative, so these are ordinary integer
inequalities.
\end{proof}

\begin{lemma}[finite product splitting]
\label{nf:lem:finiteproductsplitting}
Let $M$ be a $K$-submodule of $L$, let $u\in A_0$ have unit weight at most
$1$, and put $P_i=uR_i+v_i$ for $1\le i\le L$.  Assume
\[
 R_i\in\mathsf B_k,\qquad v_i\in\mathsf B_{k+1},\qquad
 \operatorname{ev}P_i,\operatorname{ev}(uR_i)\in\mathcal O_w,
 \qquad \operatorname{ev}v_i\in M\mathcal O_w .
\]
If $e+m=L$, there is $W\in\mathsf B_{L(k+1)-e}$ such that
\begin{equation}\label{nf:eq:finiteproductsplitting}
 \operatorname{ev}\Bigl(\prod_{i=1}^LP_i-u^eW\Bigr)
 \in M^m\mathcal O_{Lw}.
\end{equation}
\end{lemma}
\begin{proof}
Induct on $L$.  The case $L=0$ is immediate.  If $e=0$, take $W=\prod P_i$;
if $m=0$, take $W=0$ and use multiplicativity of the raw filtration.  In the
remaining case apply induction to the last $L-1$ factors with $(e,m+1)$ and
$(e+1,m)$, obtaining $W_1,W_2$ and remainders $A_1,A_2$.  Set
$W=R_1W_1+v_1W_2$.  The algebraic identity is
\[
 \prod_{i=1}^LP_i-u^{e+1}W
 =uR_1A_1+v_1A_2 .
\]
The first term belongs to $M^{m+1}\mathcal O_{Lw}$ because
$\operatorname{ev}(uR_1)\in\mathcal O_w$, and the second because
$\operatorname{ev}v_1\in M\mathcal O_w$.  The weight recurrence is
\[
 \max\{k+(L-1)(k+1)-e,\ (k+1)+(L-1)(k+1)-(e+1)\}
 =L(k+1)-(e+1),
\]
as required.
\end{proof}

\begin{lemma}[canonical removal of a denominator power]
\label{nf:lem:canonicaldenominatorremoval}
Let $j$ not be congruent to $1$ modulo $3$.  Suppose $B$ has unit and
$\tau$-weights at most $c$, $E_0\le c$, $K_0\le2c^2$, $N\le c$,
$4c^2\le k'$, and
\[
 \Delta^{E_0}B\in(\mathfrak N_j+\mathfrak R)\mathsf B_{K_0}.
\]
Then $B\in\mathfrak N_{j+1}$.
\end{lemma}
\begin{proof}
Put $g=c+1$, $S=\sum_{i<g}U^i$, and
$C=\sum_{i<E_0}(1-U^g)^i$.  The two geometric-sum identities are
\[
 (1-U)S=1-U^g,\qquad 1-(1-U^g)^{E_0}=U^gC .
\]
Set $w=-V$.  Multiplying the first identity by $S^{E_0-1}$ and the second by
$B$ yields the ring identity
\begin{equation}\label{nf:eq:canonicalsplit}
\begin{aligned}
 B={}&\Delta^{E_0}B(S^{E_0}w^{E_0})
 +((1-U)^{E_0}-(w\Delta)^{E_0})(S^{E_0}B)\\
 &+U^g(CB).
\end{aligned}
\end{equation}
For completeness, expanding the right side and using the two geometric-sum
identities gives
\[
 B(1-U^g)^{E_0}w^{E_0}
 +B\bigl((1-U^g)^{E_0}-(1-U)^{E_0}S^{E_0}\bigr)
 +B(1-(1-U^g)^{E_0})=B .
\]
The first summand belongs to $(\mathfrak N_j+\mathfrak R)\mathsf B_{k'}$ by
hypothesis.  Since \eqref{nf:eq:booleanrelation} says
$1-U=-V\Delta=w\Delta$, the binomial expansion of
$(1-U)^{E_0}-(w\Delta)^{E_0}$ belongs to $\mathfrak R\mathsf B_{E_0(N+1)}$.
The third summand is in $U^g\mathsf B_{k'}$.  We now include the factors
that were not part of $B$ itself.  Since $U,V$ are single Witt variables,
\[
 \operatorname{wt}S\le g,\qquad \operatorname{wt}w=1,\qquad
 \operatorname{wt}C\le E_0g,\qquad \operatorname{wt}\Delta\le N .
\]
Consequently the coefficients in the three summands have unit weight at
most, respectively,
\begin{equation}\label{nf:eq:canonicalsplitweights}
 E_0(g+1)+K_0,\qquad E_0(g+N+1)+c,\qquad E_0g+c .
\end{equation}
Using $E_0\le c$, $g=c+1$, $K_0\le2c^2$, $N\le c$, and $c\ge4$, each
quantity in \eqref{nf:eq:canonicalsplitweights} is at most $4c^2\le k'$.
Thus all three terms lie in $(KU^g+\mathfrak R+\mathfrak N_j)\mathsf B_{k'}$.
The defining unit and $\tau$-weight conditions for $\mathfrak N_{j+1}$ are
exactly the hypotheses on $B$.
\end{proof}

The next lemma records the two transfers that use the explicit operator
$T_1$.  Its proof displays the membership calculations and leaves only the
elementary enlargements of weight balls implicit.

\begin{lemma}[one polynomial and one product]
\label{nf:lem:onepolynomialoneproduct}
Assume the induction predicate at stage $a$:
\begin{equation}\label{nf:eq:stagepredicate}
\begin{aligned}
&y\in M_a^{r_a}\mathcal O_{B_a},\quad
 \iota_L(Q)=\Delta^Ey,\quad Q\in A_0\\
&\qquad\Longrightarrow\quad
 Q\in(\mathfrak N_{3a}+\mathfrak R)\mathsf B_{c^2}.
\end{aligned}
\end{equation}
Then, for $a<\lambda$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item If $A$ has unit weight at most $B_{\max}$ and
 $\operatorname{ev}A\in M_a^{r_a}\mathcal O_{B_a}$, then
 $T_1(A)\in\mathfrak N_{3a+1}$.
\item If $P_i,R_i$ are the polynomials in
 \eqref{nf:eq:genericrefinedchain}, with $1\le i\le L=(H+1)r_a$, then
 $T_1(\prod_iP_i)\in\mathfrak N_{3a+2}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (a), \eqref{nf:eq:scaletop} shows that $\operatorname{ev}A$ belongs to
$\mathcal O_s$ for
$s=r_a(N+1)k+B_a\le B_{\max}$.  Lemma~\ref{nf:lem:rawspanclearing} supplies
$Q_0$ with $\iota_L(Q_0)=\Delta^{ns}\operatorname{ev}A$ and weight at most
$(nN+1)B_{\max}$.  Pad $Q_0$ by $\Delta^{E-ns}$ and apply
\eqref{nf:eq:stagepredicate}.  Then apply Lemma
\ref{nf:lem:denominatortransport}, with $b=(nN+1)B_{\max}$ and $e=ns$.  The
resulting relation term and the term supplied by
\eqref{nf:eq:stagepredicate} combine to
\[
 \Delta^{E_0}T_1(A)
 \in(\mathfrak N_{3a}+\mathfrak R)\mathsf B_{2c^2},
 \qquad E_0=E+n(2b-1).
\]
The unit and $\tau$-weight bounds from Theorem
\ref{nf:thm:standardWittTaylor}(c) are respectively
\[
 B_{\max}+nN+N+1\le c,\qquad
 tB_{\max}+t(nN+N+1)\le c,
\]
by \eqref{nf:eq:scalecbudget}.  Also $E_0\le c$, and all coefficient weights
are at most $2c^2$.  Lemma~\ref{nf:lem:canonicaldenominatorremoval}, at the
non-main position $j=3a$, therefore gives (a).

For (b), put $u=X_{u(a),0}^q$, $e=Hr_a$, and
$v_i=P_i-uR_i$.  Lemma~\ref{nf:lem:finiteproductsplitting}, with $m=r_a$
and $w=V_0$, gives $W$ of weight at most $L(k+1)-e$ and
\[
 \prod_iP_i=u^eW+A_0,\qquad
 \operatorname{ev}A_0\in M_a^{r_a}\mathcal O_{LV_0}.
\]
The scale recurrence \eqref{nf:eq:scalestep} implies
$LV_0\le B_a$, and $A_0$ has weight at most $L(k+1)\le B_{\max}$.  Part (a)
hence gives $T_1(A_0)\in\mathfrak N_{3a+1}$.  Because $u$ is pulled back
from the $\alpha$-variables,
\[
 T_1\Bigl(\prod_iP_i\Bigr)=u^eT_1(W)+T_1(A_0).
\]
The first term is in $\operatorname{span}\{u^e\}\mathsf B_{k'}$, and the
second is in the preceding null layer.  The $\tau$-weight of the product is
at most
\[
 L\gamma_a+t(nN+N+1),
\]
which is precisely the main-position budget.  Its unit weight is at most
$Lk+nN+N+1\le k'$.  Thus the defining intersection for
$\mathfrak N_{3a+2}$ is satisfied.
\end{proof}

\begin{lemma}[a selected product with a raw cofactor]
\label{nf:lem:selectedproductcofactor}
Assume the induction predicate \eqref{nf:eq:stagepredicate} at stage $a$.
Let $P=\prod_{i=1}^LP_i$, where $L=(H+1)r_a$ and the $P_i$ are the main
polynomials in Lemma~\ref{nf:lem:onepolynomialoneproduct}(b).  Put
\begin{equation}\label{nf:eq:selectedproductscales}
 r=(N+1)Lk,\qquad b=(nN+1)r+1 .
\end{equation}
If $z\in\mathcal O_w$ and $r+w\le B_{\max}$, then there is $Q\in A_0$ such
that
\begin{equation}\label{nf:eq:selectedproductconclusion}
 \iota_L(Q)=\Delta^E(\operatorname{ev}P\cdot z),\qquad
 Q\in(\mathfrak N_{3a+3}+\mathfrak R)\mathsf B_{c^2}.
\end{equation}
\end{lemma}
\begin{proof}
Since each $P_i$ has unit weight at most $k$, evaluation gives
$\operatorname{ev}P\in\mathcal O_r$ and $z\in\mathcal O_{B_{\max}}$.
Clear the three raw elements separately.  Lemma
\ref{nf:lem:rawspanclearing} supplies $Q,O,Q_P\in A_0$ satisfying
\begin{align}
 \iota_L(Q)&=\Delta^{nB_{\max}}(\operatorname{ev}P\cdot z),
 &\operatorname{wt}Q&\le(nN+1)B_{\max},\label{nf:eq:cofactorQ}\\
 \iota_L(O)&=\Delta^{nB_{\max}}z,
 &\operatorname{wt}O&\le(nN+1)B_{\max},\label{nf:eq:cofactorO}\\
 \iota_L(Q_P)&=\Delta^{nr}\operatorname{ev}P,
 &\operatorname{wt}Q_P&\le(nN+1)r .\label{nf:eq:cofactorQP}
\end{align}
Injectivity of $\iota_L$ and the identity
$d^{nq}=\Delta^n$ give the exact numerator relation
\begin{equation}\label{nf:eq:cofactorclearingrelation}
 Q_PO=\Delta^{nr}Q .
\end{equation}
Both $P$ and $Q_P$ have unit weight at most $b$, and $nrN\le b$.  Apply
Lemma~\ref{nf:lem:denominatortransport} to $P,Q_P$ with $e=nr$, and put
\begin{equation}\label{nf:eq:cofactorR0}
 R_0:=\Delta^{nr+n(2b-1)}T_1(P)-\Delta^{2nb}Q_P
 \in\mathcal R_{2b}\mathsf B_{2b+2nNb}
 \subseteq\mathfrak R\mathsf B_{2b+2nNb}.
\end{equation}
Multiplying \eqref{nf:eq:cofactorR0} by $O$ and using
\eqref{nf:eq:cofactorclearingrelation} yields, without any approximation,
\begin{equation}\label{nf:eq:cofactormainidentity}
 \boxed{\;
 \Delta^{n(2b+r)}Q
 =T_1(P)\,O\,\Delta^{nr+n(2b-1)}-R_0O .\;}
\end{equation}
Indeed, the first term on the right minus the second is
$\Delta^{2nb}Q_PO$, which is the left side by
\eqref{nf:eq:cofactorclearingrelation}.

We next record all the numerical bounds used to insert this identity into
the null-layer recursion.  Write $T=B_{\max}$ and $s=nN+1$.  Since
$r\le T$, $T\ge2$, and Lemma~\ref{nf:lem:differentialscalebudget} gives
\[
 4(n+1)sT+nN+N+1\le c,
\]
expansion of $b=sr+1$ gives
\begin{align}
 2b&\le c, & nrN&\le b, & n(2b+r)&\le c,
 \label{nf:eq:cofactorbudgetA}\\
 sT&\le c, & tsT&\le c, &&
 \label{nf:eq:cofactorbudgetB}\\
 2b+2nNb+sT&\le2c^2, &&
 \label{nf:eq:cofactorbudgetC}\\
 sT+\bigl(nr+n(2b-1)\bigr)N&\le2c^2. &&
 \label{nf:eq:cofactorbudgetD}
\end{align}
For completeness, the last two lines are not unexplained largeness assertions.
With $u=nN$, the expression in \eqref{nf:eq:cofactorbudgetC} equals
$s(2b+T)$, and the same scale estimate gives $2b+T\le c$ and $s\le c$.  For
\eqref{nf:eq:cofactorbudgetD}, use
$n(2b-1)N\le2ub$, $r+2b\le c$, and $sT\le c$; its bound is therefore at
most $uc+c=(u+1)c\le c^2$.  The remaining inequalities in
\eqref{nf:eq:cofactorbudgetA}--\eqref{nf:eq:cofactorbudgetB} follow by
direct expansion and $r\le T$.

By Lemma~\ref{nf:lem:onepolynomialoneproduct}(b),
$T_1(P)\in\mathfrak N_{3a+2}$.  Hence the first term of
\eqref{nf:eq:cofactormainidentity} lies in
$\mathfrak N_{3a+2}\mathsf B_{K_1}$ and the second in
$\mathfrak R\mathsf B_{K_2}$, where
\[
 K_1=sT+\bigl(nr+n(2b-1)\bigr)N,\qquad
 K_2=2b+2nNb+sT .
\]
These are bounded respectively by \eqref{nf:eq:cofactorbudgetD} and
\eqref{nf:eq:cofactorbudgetC}.  Setting
$E_0=n(2b+r)$, we obtain
\[
 \Delta^{E_0}Q\in
 (\mathfrak N_{3a+2}+\mathfrak R)\mathsf B_{2c^2},
 \qquad E_0\le c .
\]
Finally \eqref{nf:eq:cofactorQ} and
\eqref{nf:eq:cofactorbudgetB} give
$\operatorname{wt}Q\le c$ and
$\operatorname{wt}_\tau Q\le tsT\le c$, because every $\tau$-weight is at
most $t$.  Lemma~\ref{nf:lem:canonicaldenominatorremoval} at the non-main
position $3a+2$ therefore gives $Q\in\mathfrak N_{3a+3}$.  Multiplying by
$1\in\mathsf B_{c^2}$ proves \eqref{nf:eq:selectedproductconclusion}.
\end{proof}

\begin{theorem}[differential terminal theorem]
\label{nf:thm:differentialterminal}
Under the refined-chain hypotheses stated at the beginning of this
subsection, \eqref{nf:eq:stagepredicate} holds for every $a\le\lambda$.
Moreover, if $x$ is a point over a field extension of $K$ satisfying all the
extended relations and annihilating $\mathfrak N_{3\lambda}$, then the zero
coordinate of $D(x)$ vanishes.
\end{theorem}
\begin{proof}
For $a=0$, $M_0=\mathcal R$ and $r_0=1$.  Since
$B_0\le B_{\max}$, it is enough, by additivity and injectivity of
$\iota_L$, to treat $y=rw$ with $r\in\mathcal R$ and
$w\in\mathcal O_{B_{\max}}$.  Lemma
\ref{nf:lem:relationtimesrawclearing} gives $Z,O$ with
$\iota_L(ZO)=\Delta^Ey$, the image of $Z$ in $\mathfrak R$, and
$\operatorname{wt}O\le(nN+1)B_{\max}$.  The scale budget gives
$(nN+1)B_{\max}\le c\le c^2$.  Hence
\[
 ZO\in\mathfrak R\mathsf B_{c^2}
 \subseteq(\mathfrak N_0+\mathfrak R)\mathsf B_{c^2}.
\]
If $Q$ is any other numerator satisfying $\iota_L(Q)=\Delta^Ey$, then
injectivity of $\iota_L$ gives $Q=ZO$.  This proves the base case with the
same fixed exponent $E$, rather than with two unrelated clearing powers.

Assume \eqref{nf:eq:stagepredicate} at $a$, and let
$y\in M_{a+1}^{r_{a+1}}\mathcal O_{B_{a+1}}$.  By
\eqref{nf:eq:genericrefinedchain},
\[
 M_{a+1}\subseteq \mathscr P_a\mathcal O_k+M_a\mathcal O_k,
\]
where $\mathscr P_a$ is the span of evaluations of the main polynomials $P$.
Put $L=(H+1)r_a$, so $r_{a+1}=r_a+L$.  Expand
$(\mathscr P_a\mathcal O_k+M_a\mathcal O_k)^{r_a+L}$ by the binomial
theorem.  A term with $j$ main factors has the shape
\[
 \mathscr P_a^jM_a^{r_a+L-j}
 \mathcal O_{jk+(r_a+L-j)k+B_{a+1}} .
\]
We bound the raw scale crudely by $V_0$ for each nonreserved factor.

If $j\le L$, reserve $M_a^{r_a}$ and apply the induction hypothesis.  The
remaining raw scale is at most
\[
 (r_a+L)V_0+B_{a+1}\le B_a
\]
by \eqref{nf:eq:scalestep}.  Enlarging $\mathfrak N_{3a}$ to
$\mathfrak N_{3a+3}$ proves the required membership for this term.

If $j>L$, write $j=L+s$, so $1\le s\le r_a$.  Select $L$ main factors and
let $P$ be their product.  Collect every other factor into a raw cofactor
$z$.  The $L$ selected main factors also contribute their original raw
$\mathcal O_k$ factors, so
\[
 z\in\mathcal O_w,\qquad
 w=Lk+sV_0+(r_a-s)V_0+B_{a+1}.
\]
With $r=(N+1)Lk$ as in Lemma
\ref{nf:lem:selectedproductcofactor}, we have
\[
 r+Lk=L\bigl((N+1)k+k\bigr)\le LV_0,
\]
and therefore
\begin{align*}
 r+w&\le(L+r_a)V_0+B_{a+1}\\
 &\le V_0(H+1)(H+2)^{a+1}+B_{a+1}
 \le B_a\le B_{\max},
\end{align*}
where the last recurrence is \eqref{nf:eq:scalestep}.  Lemma
\ref{nf:lem:selectedproductcofactor} now gives a numerator $Q'$ for
$\Delta^E(\operatorname{ev}P\cdot z)$ in
$(\mathfrak N_{3a+3}+\mathfrak R)\mathsf B_{c^2}$.  The prescribed
numerator $Q$ for the whole binomial term equals $Q'$ by injectivity of
$\iota_L$.  This proves the induction step in the second case as well;
in particular, the exact identity
\eqref{nf:eq:cofactormainidentity}, rather than a comparison of unrelated
clearing denominators, is what permits canonical denominator removal.

At $a=\lambda$, start with $1\in M_\lambda\mathcal O_k$.  Taking the
$r_\lambda$-th power and using \eqref{nf:eq:scaleterminal} gives
\[
 1\in M_\lambda^{r_\lambda}\mathcal O_{r_\lambda k}
 \subseteq M_\lambda^{r_\lambda}\mathcal O_{B_\lambda}.
\]
Apply \eqref{nf:eq:stagepredicate} with $y=1$ and $Q=\Delta^E$.  Hence
\[
 \Delta^E\in(\mathfrak N_{3\lambda}+\mathfrak R)\mathsf B_{c^2}.
\]
At the point $x$, every element of $\mathfrak N_{3\lambda}$ and every
relation value vanishes.  Evaluation therefore yields
$D_0(x)^{qE}=0$.  A field has no nonzero nilpotents, so $D_0(x)=0$.
\end{proof}

\begin{corollary}[the arithmetic package for the extra unit]
\label{nf:cor:extraunitpackage}
Let $D\in\mathcal O_F$ be nonzero, let $J\ge1$, and suppose
$2\mathfrak K_F\le J+1$ and $\lambda_F(D)\le C_DJ$ for some $C_D\ge0$.
There are $a_0\in\mathcal O_F$ and $U=1+a_0D$ such that
\begin{equation}\label{nf:eq:extraunitpackage}
 \lambda_F(a_0)\le J+2,\qquad J\le\nu_F(U),\qquad
 \lambda_F(U)\le(C_D+4)J .
\end{equation}
\end{corollary}
\begin{proof}
Apply Lemma~\ref{nf:lem:integralcancellationelement} with $X=J+1$.  It
gives the first two inequalities.  For the third, subadditivity of the
logarithmic house yields
\[
 \lambda_F(U)\le\lambda_F(a_0)+\lambda_F(D)+\log2
 \le(C_D+1)J+2+\log2\le(C_D+4)J,
\]
where $J\ge1$ was used in the last step.
\end{proof}

\begin{theorem}[unit contradiction after simultaneous specialization]
\label{nf:thm:unitcontradiction}
Start with an integral specialization of $D,N_l,\rho_i$ for which $D\ne0$
and all $\rho_i$ vanish.  Construct $a_0,U$ as in Corollary
\ref{nf:cor:extraunitpackage}, adjoin them to the raw variables, and adjoin
the exact relation $U-(1+a_0D)=0$.  Suppose that a prime $p$ and a
homomorphism $\sigma$ to a characteristic-$p$ Witt coefficient ring satisfy:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $\sigma(MD)$ is a unit;
\item after specialization by $\sigma$, the refined chain
 \eqref{nf:eq:genericrefinedchain} exists; and
\item the simultaneous-vanishing conclusion holds through position
 $3\lambda$ for the extended relations and factors.
\end{enumerate}
Then these three assertions are incompatible with Theorem
\ref{nf:thm:differentialterminal}.  Consequently, a proof that the refined
chain exists at every sufficiently large prime, together with the
simultaneous specialization theorem, forces a failure of one of its
arithmetic premises; it cannot leave the original nonzero small-solution
configuration unchanged.
\end{theorem}
\begin{proof}
Since $\sigma(MD)$ is a unit and $\sigma(M)\sigma(D)=\sigma(MD)$, both
$\sigma(M)$ and $\sigma(D)$ are units.  In particular the zero coordinate
of $\sigma(D)$ is nonzero.  On the other hand, the extended relation is
preserved by $\sigma$ because it is a polynomial identity.  Thus (ii) and
(iii) supply exactly the hypotheses of Theorem
\ref{nf:thm:differentialterminal}, whose conclusion is that the same zero
coordinate vanishes.  This is a contradiction.  The final sentence is the
contrapositive form needed by the strict-height assembly; it does not assert
that the simultaneous specialization has been proved here.
\end{proof}

\begin{theorem}[arithmetic extraction at a common vanishing scale]
\label{nf:thm:arithmeticextraction}
Assume the common simultaneous-vanishing theorem in its scale-monotone form,
and write $\mathfrak S_F(r)$ and $\mathscr T(r)$ for its field constant and
monotone scale function.  Fix finite sets $\gamma,\alpha,\beta,\kappa$ of
coefficient, denominator, numerator, and relation indices, and integer
polynomials $D_{\mathrm{pol}},N_{\ell,\mathrm{pol}},
\rho_{i,\mathrm{pol}}$, all of complexity at most $g$.  Let $n>0$ and
$\lambda$ be the Witt depth and chain length, and assume
\[
 n+\lambda+|\alpha|+|\beta|+|\kappa|\le y\le g .
\]
Put
\begin{equation}\label{nf:eq:extractiontolerances}
\begin{gathered}
 B_0=(y+2)^{2\cdot10^{19}},\qquad \rho_0=(g+2)^{-B_0},\\
 W_0=\bigl(|((\alpha\sqcup\beta)\sqcup\mathrm{Bool})|
 +|\mathrm{Option}(\beta\sqcup\kappa)|+n+3\lambda+2
 \bigr)^{6\cdot10^{18}} .
\end{gathered}
\end{equation}
Let $\rho_W>0$ be the coefficient tolerance of the common vanishing theorem
at this enlarged index set.  Over a number field $F$, specialize the
coefficient variables to algebraic integers $c$ and the raw variables to
algebraic integers $z_\ell$, and write
\[
 D=\operatorname{ev}(D_{\mathrm{pol}}),\qquad
 N_\ell=\operatorname{ev}(N_{\ell,\mathrm{pol}}).
\]
Let $J>0$, $\tau_\ell\ge0$, $\gamma'_a\ge0$, and let $M$ be a nonzero
modulus.  The precise size hypotheses are
\begin{align}
 \mathfrak S_F(B_0)&\le\rho_0J,&
 \mathfrak S_F(W_0)&\le\rho_WJ,&
 \lambda_F(c_\gamma)&\le\rho_0J,
 \label{nf:eq:extractionfieldinput}\\
 \lambda_F(z_\ell)&\le\tau_\ell J,&
 \tau_\ell&\le g,&
 \nu_F(M)&\le gJ,
 \label{nf:eq:extractionrawinput}\\
 2\mathfrak K_F&\le J+1,&
 \lambda_F(D)&\le\bigl(\mathscr T(g)(g+1)+g\bigr)J, &&
 \label{nf:eq:extractionDinput}
\end{align}
together with $D\ne0$, $Dz_\ell=N_\ell$, vanishing of every specialized old
relation, and
\begin{equation}\label{nf:eq:extractiongammainput}
 \left(\gamma'_a+\frac1g\right)J
 \le\nu_F(z_{u(a)})\qquad(a<\lambda).
\end{equation}
Finally, with $T=\mathscr T(2g+4)$ as below, assume the numerical tolerance
comparisons
\begin{equation}\label{nf:eq:extractiontoleranceinput}
 T\rho_0\le\rho_W,\qquad \rho_0\le\rho_W .
\end{equation}

Then it is impossible that, for every prime $p>g$ and every specialization
$s:\mathcal O_F\to W(\overline{\FF}_p)$ for which $s(M)$ is a unit, the
refined chain \eqref{nf:eq:genericrefinedchain} exists with width $g$,
weights $\tau,\gamma'$, and length $\lambda$.
\end{theorem}
\begin{proof}
Assume, towards a contradiction, that such a chain exists at every pair
$(p,s)$ in the statement.  Let $\mathscr T$ be the monotone scale function of
the common vanishing theorem.  Define
\begin{equation}\label{nf:eq:extractionparameters}
\begin{gathered}
 T=\mathscr T(2g+4),\qquad t=T(g+1)+g+4,\\
 H=g\bigl(g+t(ng+g+1)+1\bigr),\qquad
 c=\bigl((g+n+g+t+2)(H+2)^\lambda\bigr)^{10},\\
 k'=c^3+t+2g+4 .
\end{gathered}
\end{equation}
Monotonicity gives $\mathscr T(g)\le T$.  Direct expansion of these formulas
gives the four estimates needed later:
\begin{equation}\label{nf:eq:extractionwidthbounds}
 2g+4\le k',\qquad t\le k',\qquad
 \mathscr T(g)(g+1)+g\le k',\qquad c^3\le k'.
\end{equation}
The refined-chain calibration also gives
$H(H+2)^a\le k'$ for $a<\lambda$ and $c+1\le k'$: both are dominated by the
$c^3$ term in $k'$.  These are the only properties of the otherwise large
constants that enter the argument.

Apply Corollary~\ref{nf:cor:extraunitpackage} to $D$.  It gives
$a_0\in\mathcal O_F$ and $U=1+a_0D$ with
\begin{equation}\label{nf:eq:extractionunitbounds}
 \lambda_F(a_0)\le J+2,\qquad J\le\nu_F(U),\qquad
 \lambda_F(U)\le tJ .
\end{equation}
Adjoin two raw variables with values $a_0,U$ and adjoin the exact relation
$U-(1+a_0D)=0$.  On the old variables keep $\tau$; on the two new variables
put
\[
 \tau'_{a_0}=\lambda_F(a_0)/J,\qquad
 \tau'_U=\lambda_F(U)/J .
\]
Then $0\le\tau'_\ell\le t$ for every old or new variable, and
$\lambda_F(z'_\ell)\le\tau'_\ell J$ by construction.  Since $t\le k'$, the
same data have the common width required by the vanishing theorem.  Moreover
\[
 \nu_F(MD)\le\nu_F(M)+\lambda_F(D)
 \le\bigl(\mathscr T(g)(g+1)+g\bigr)J\le k'J,
\]
so $MD$ is an admissible modulus.

The enlarged relation list consists of the old equations
$D_{\mathrm{pol}}Y_\ell-N_{\ell,\mathrm{pol}}=0$ and
$\rho_{i,\mathrm{pol}}=0$, together with $U-1-a_0D=0$.  In the last
equation, $a_0$ and $U$ are the two new raw variables; no coefficients
depending on $F$ are inserted into the integer polynomial.  The construction
of this list raises the complexity bound from $g$ to at most $2g+4$.  Thus,
for every enlarged relation $R$, the polynomial-specialization estimate and
the scale bound $\mathscr T(2g+4)=T$ give
\begin{equation}\label{nf:eq:expandedrelationbounds}
 \deg R(c,\cdot)\le2g+4\le k',\qquad
 \lambda_F(R(c,\cdot)_\vartheta)
 \le T\rho_0J\le\rho_WJ
\end{equation}
for every exponent vector $\vartheta$.  Here the first inequality in the
second display uses $\lambda_F(c_\gamma)\le\rho_0J$, and the second is
\eqref{nf:eq:extractiontoleranceinput}.  Evaluation of $R(c,\cdot)$ at the
old assignment together with $(a_0,U)$ is zero: for the old relations this is
assumed, and for the new relation it is the definition of $U$.  No estimate
for an auxiliary polynomial is used in this step.
Moreover, the distinguished old raw values satisfy the upper calibration
bound
\[
 \nu_F(z_{u(a)})\le\lambda_F(z_{u(a)})
 \le\tau_{u(a)}J\le gJ\qquad(a<\lambda).
\]
At the three positions belonging to
stage $a$, choose the distinguished variables and factor exponents as in
\eqref{nf:eq:threepositionfactors}.  The non-main weights are $c$, and the
main weights are
\[
 (H+1)(H+2)^a\gamma'_a+t(ng+g+1).
\]
These are bounded by $k'$, by the width estimates above.  The assumed
tolerance comparison now allows the common vanishing theorem to be applied
with modulus $MD$, width $k'$, and $3\lambda$ positions.

It returns one prime $p>k'$ and one specialization $\sigma$ such that
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\sigma(MD)$ is a unit;
\item the specialized enlarged relations hold exactly; and
\item the simultaneous-vanishing conclusion holds through position
 $3\lambda$.
\end{enumerate}
Because $p>k'\ge2g+4$, certainly $p>g$.  Unitality of $\sigma(MD)$ implies
unitality of both $\sigma(M)$ and $\sigma(D)$.  Thus the assumed universal
chain exists at this very pair $(p,\sigma)$.  Polynomial relations commute
with $\sigma$, so Theorem~\ref{nf:thm:unitcontradiction} applies and forces
the zero coordinate of $\sigma(D)$ to vanish.  This contradicts unitality of
$\sigma(D)$.  Therefore the universal refined-chain assertion is false.
\end{proof}

\begin{lemma}[explicit tolerance comparison]
\label{nf:rem:extractiontolerance}
Retain the notation of Theorem~\ref{nf:thm:arithmeticextraction}, and put
\[
 E=10^{18},\qquad K=11^{18},\qquad
 W_1=(3y+5)^{6E}.
\]
Suppose that the scale interface provides
\begin{equation}\label{nf:eq:scaleinterfacebounds}
 1\le T\le(2g+6)^K,
\end{equation}
and that the coefficient tolerance at the enlarged index set is normalized by
\begin{equation}\label{nf:eq:tolerancenormalization}
 1\le(k'+2)^{W_0}\rho_W .
\end{equation}
Then
\begin{equation}\label{nf:eq:indexandtolerancecomparison}
 W_0\le W_1\le B_0,\qquad
 T(k'+2)^{W_1}\le(g+2)^{B_0},\qquad
 T\rho_0\le\rho_W,\qquad \rho_0\le\rho_W .
\end{equation}
In particular, these formulas discharge the tolerance hypothesis
\eqref{nf:eq:extractiontoleranceinput}; they do not require a second choice of
prime or specialization.
\end{lemma}
\begin{proof}
The cardinality identities for disjoint sums, booleans, and options give
\[
 |((\alpha\sqcup\beta)\sqcup\mathrm{Bool})|
 +|\mathrm{Option}(\beta\sqcup\kappa)|+n+3\lambda+2
 =|\alpha|+2|\beta|+|\kappa|+n+3\lambda+5 .
\]
By $n+\lambda+|\alpha|+|\beta|+|\kappa|\le y$, the right side is at most
$3y+5$.  Hence $W_0\le W_1$.  For $y\ge1$, elementary expansion gives
$3y+5\le(y+2)^2$, and therefore
\begin{equation}\label{nf:eq:enlargedwidthbound}
 W_1\le(y+2)^{12E}\le(y+2)^{20E}=B_0 .
\end{equation}

We next prove the scale majorant appearing in
\eqref{nf:eq:indexandtolerancecomparison}.  Put $A=2K$ and
$D_0=(g+2)^{A+7}$.  Since $2g+6\le(g+2)^2$, the assumed upper bound for $T$
gives $T\le(g+2)^A$.  Directly from \eqref{nf:eq:extractionparameters},
\[
 t\le(g+2)^{A+2},\qquad H+2\le D_0,\qquad
 g+n+g+t+2\le D_0 .
\]
Consequently
$c\le D_0^{10(\lambda+1)}\le D_0^{10(y+1)}$, and
\begin{equation}\label{nf:eq:kprimemajorant}
 k'+2=c^3+t+2g+6\le D_0^{30(y+1)+1}.
\end{equation}
It follows that
\begin{equation}\label{nf:eq:scaleexponentcalculation}
 T(k'+2)^{W_1}
 \le(g+2)^{A+(A+7)(30(y+1)+1)W_1}.
\end{equation}
Now $K\le6E$, so $A\le12E$ and $A+7\le19E$.  Also
$30(y+1)+1\le31(y+2)$.  Thus the exponent in
\eqref{nf:eq:scaleexponentcalculation} is at most
\[
 601E(y+2)W_1\le1024E(y+2)(y+2)^{12E}.
\]
Since $E\le2^E$, we have
$1024E\le2^{E+10}\le(y+2)^{E+10}$; moreover $E+11\le8E$ because $E\ge4$.
The last display is therefore at most $(y+2)^{20E}=B_0$, proving the second
inequality in \eqref{nf:eq:indexandtolerancecomparison} from the stated
majorant for $\mathscr T$.

Finally, \eqref{nf:eq:tolerancenormalization}, $T\ge1$, $W_0\le W_1$, and the
scale majorant just proved yield
\[
 T\le T(k'+2)^{W_0}\rho_W
 \le T(k'+2)^{W_1}\rho_W
 \le(g+2)^{B_0}\rho_W .
\]
Dividing by $(g+2)^{B_0}$ gives $T\rho_0\le\rho_W$, and $T\ge1$ then gives
$\rho_0\le\rho_W$.  Monotonicity of $\mathfrak S_F$, together with
$W_0\le B_0$, also gives
$\mathfrak S_F(W_0)\le\mathfrak S_F(B_0)\le\rho_0J\le\rho_WJ$ whenever
$\mathfrak S_F(B_0)\le\rho_0J$.  This is exactly the enlarged coefficient package used in the proof of Theorem
\ref{nf:thm:arithmeticextraction}.
\end{proof}

\begin{remark}[what this theorem does and does not close]
The differential terminal theorem alone is only an algebraic statement.  The
required prime and specialization are supplied by Theorem
\ref{nf:thm:arithmeticextraction}, with the common vanishing theorem and all
of its scale hypotheses kept explicit.  The remaining step in the coefficient
machine is to convert the resulting failure of the universal refined-chain
assertion into the strict logarithmic-determinant alternative; that conversion
is proved separately below.
\end{remark}

\begin{lemma}[Witt-span propagation through a universal configuration]
\label{nf:lem:configwittspan}
Let $\mathcal A$ be the universal algebraization of a local configuration.
After specializing its coefficient variables, suppose every raw polynomial has
total degree at most $g_0$.  For a prime $p$, let $E$ be the clearing element
and let $\xi$ be the raw Witt coordinates.  Then every configuration entry and
every distinguished inverse lies in the Witt span with coefficient bound
\[
 \max\{g_0+1,(g+2)^{20}\}.
\]
In particular, increasing the common complexity parameter preserves the span.
\end{lemma}
\begin{proof}
Theorem~\ref{nf:thm:universalalgebraization} writes each entry as
$E\,\operatorname{ev}(A)$, where $A$ is an integer polynomial of total degree
at most $(g+2)^{20}$.  The clearing generator $E$ has bound $1$, every raw
generator has bound $1$, and Lemma~\ref{nf:lem:weightedwittspancalculus}(d)
gives bound $\deg A$ for $A(\xi)$.  Multiplication, using part (c) of the same
lemma, adds the two bounds.  This proves the assertion for entries, with the
maximum covering both the raw-polynomial degree $g_0$ and the uniform
algebraization degree.  The same theorem represents every distinguished
inverse by $E\,\operatorname{ev}(A')$ with $A'$ satisfying the same complexity
bound, so the argument applies unchanged.  Monotonicity in the coefficient
bound is Lemma~\ref{nf:lem:weightedwittspancalculus}(a).
\end{proof}

\begin{proposition}[integral merging of local configurations]
\label{nf:prop:integrallocalmerge}
Let $\zeta,\phi$ be finite sets, let $A\in\NN$, $C\in\RR$, and put
\begin{equation}\label{nf:eq:localmergeconstant}
 N_0=\left\lceil100(A+2)(|\zeta|+|\phi|+2)^2
 (\max\{C,0\}+1)\right\rceil .
\end{equation}
Suppose $z_{fi}\in F$, $\beta_f\in F^\times$ satisfy
$h(z_{fi}),h(\beta_f)\le CJ$, where $\mathfrak K_F\le J$.  Let
$a(w),b(v)$ be selected shapes and assume
$w(z_{a(w),i})\le1$ and $v(z_{b(v),i})\le1$ for every place and every $i$.
Then there are algebraic integers
\[
 n_{f,s},\ \omega_{f,s,i},\ y_f,g_f,U,M,\mu\qquad(s\in\{0,1\})
\]
and real numbers $\nu,\nu'\ge0$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $n_{f,s}\ne0$, $\omega_{f,s,i}=n_{f,s}z_{fi}$ in $F$, and
 \[
 \lambda_F(n_{f,s}),\lambda_F(\omega_{f,s,i})\le\nu\le N_0J,
 \qquad \nu'\le N_0J .
 \]
\item $U,M\ne0$, $\lambda_F(y_f)\le\nu'$, and
 \[
 \lambda_F(g_f),\lambda_F(U),\lambda_F(\mu)\le N_0J,
 \qquad \lambda_F(M)\le N_0\mathfrak K_F .
 \]
\item The linear form $\Theta:=\sum_fy_fn_{f,1}^A/\beta_f$ is nonzero, and
 \begin{equation}\label{nf:eq:localmergeidentity}
  M\Theta=U\left(\sum_f\frac{g_fn_{f,0}^A}{\beta_f}+\mu\Theta\right).
 \end{equation}
 At every finite place,
 $v\!\left(Un_{f,0}^A/(\beta_f\Theta)\right)\le1$.
\item The norm of $U$ satisfies
 \begin{equation}\label{nf:eq:localmergenorm}
  \nu'+A\nu+\frac{\operatorname{LogDet}(\beta;a,b)}{[F:\QQ]}
  \le\nu_F(U)+N_0\mathfrak K_F .
 \end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
Write
\[
 d=[F:\QQ],\qquad p=|\phi|,\qquad q=|\zeta|,\qquad
 c=\max\{C,0\},\qquad E=\mathfrak K_F .
\]
Then $1\le E\le J$, and all the input heights are at most $cJ$.  Put
\begin{equation}\label{nf:eq:mergebasicparameters}
 \nu=(qc+2)J,\qquad \eta=(pc+2)J,\qquad
 \nu'=(p+2)E .
\end{equation}
These are the quantities that will occur in the final answer.

\emph{1. The two denominator-clearing elements.}
We first make the denominator argument explicit for one finite family
$x=(x_i)_{i\in\zeta}$.  Let $I$ be its denominator ideal and define
$\mathfrak m_w(x)=\prod_i\max\{1,w(x_i)\}$ at an infinite place.  The
projective-height identity reads
\begin{equation}\label{nf:eq:denominatorcovolume}
 \sum_i h(x_i)=\frac1d\left(\log N(I)+
 \sum_wm_w\log\mathfrak m_w(x)\right).
\end{equation}
Suppose $\sum_i h(x_i)+2E\le\nu_0$.  Since
$\log(3C_F)\le2E$, the number
$c_0=d^{-1}(\log N(I)+\sum_wm_w\log\mathfrak m_w(x))$ satisfies
$c_0\le\nu_0-\log(3C_F)$.

Apply the two-sided part of Lemma~\ref{nf:lem:mixedidealapprox} twice.
For the first application use
$L_w=c_0-\log\mathfrak m_w(x)$; for the second use
$L_w=\nu_0-\log(3C_F)-\log\mathfrak m_w(x)$.  In both cases the product
condition follows from \eqref{nf:eq:denominatorcovolume}.  Writing the
resulting elements as $n_0,n_1$, we obtain integral $n_sx_i$, nonzero $n_s$,
and
\[
 \lambda_F(n_s),\ \lambda_F(n_sx_i)\le\nu_0 .
\]
At an infinite place where all $w(x_i)\le1$, the lower side of the second
application gives
\begin{equation}\label{nf:eq:mergingdenominatorlower}
 \nu_0-2\le\log w(n_1),
\end{equation}
because $\mathfrak m_w(x)=1$ and $\log3<2$.  For the first element, let $S$
be any finite set of finite places on which all $v(x_i)\le1$.  The product
formula, the upper archimedean bounds for $n_0$, and
\eqref{nf:eq:denominatorcovolume} give
\begin{equation}\label{nf:eq:denominatorfinitesupport}
 \sum_{v\in S}-\log v(n_0)\le2dE .
\end{equation}
Indeed, all summands are nonnegative, so one may enlarge $S$ to include the
finite support of $n_0$ and $I$; after extension, the negative finite sum is
the archimedean sum, while the part not cancelled by $\log N(I)$ is at most
$d\log(3C_F)\le2dE$.

Apply this construction to $(z_{fi})_i$ with $\nu_0=\nu$.  This is permitted
by \eqref{nf:eq:mergebasicparameters}.  Call the results
$n_{f,0},n_{f,1}$ and $\omega_{f,s,i}=n_{f,s}z_{fi}$.  Part (a) follows, and
\eqref{nf:eq:mergingdenominatorlower}--%
\eqref{nf:eq:denominatorfinitesupport} are available with $n_{f,1}$ and
$n_{f,0}$, respectively.

\emph{2. A dominant integral linear form.}
Let $x_f\in F^\times$ be a finite family.  At each infinite place $w$ choose
$f_w$ maximizing $w(x_f)$, and write $M_w=w(x_{f_w})$.  Approximate in
$\mathcal O_F$ the center having coordinate $1+pC_F$ at $f_w$ and $0$ at all
other indices.  The resulting algebraic integers $y_f$ satisfy
\begin{equation}\label{nf:eq:dominantyconstruction}
 w(y_{f_w})\ge1+(p-1)C_F,\qquad
 w(y_f)\le C_F\quad(f\ne f_w),
\end{equation}
and $\lambda_F(y_f)\le(p+2)E=\nu'$.  If
$\Theta_x=\sum_fy_fx_f$, the triangle inequality and
\eqref{nf:eq:dominantyconstruction} give
\[
 w(y_{f_w})M_w\le w(\Theta_x)+(p-1)C_FM_w .
\]
Since $(p-1)C_F\le w(y_{f_w})-1$, this first yields $M_w\le w(\Theta_x)$,
and hence
\begin{equation}\label{nf:eq:dominantlinearform}
 w(x_f)\le w(\Theta_x)\qquad(w\mid\infty,\ f\in\phi).
\end{equation}
Thus the assertion concerns $x_f$, without an extra factor $y_f$.

Now take $x_f=n_{f,1}^A/\beta_f$ and write $\Theta=\Theta_x$.  Every $x_f$ is
nonzero.  Taking $f=a(w)$ in \eqref{nf:eq:dominantlinearform} proves
$\Theta\ne0$.  Combining the same inequality with
\eqref{nf:eq:mergingdenominatorlower} gives
\[
 A(\nu-2)-\log w(\beta_{a(w)})\le\log w(\Theta).
\]
Summing with multiplicities yields
\begin{equation}\label{nf:eq:Thetaarchlower}
 dA(\nu-2)-\sum_wm_w\log w(\beta_{a(w)})
 \le\sum_wm_w\log w(\Theta).
\end{equation}

\emph{3. A height bound for $\Theta$.}
This intermediate estimate is needed before the fractional-ideal step.
Apply the denominator construction once more, now to the family
$(\beta_f^{-1})_f$ with $\nu_0=\eta$.  It supplies a nonzero algebraic
integer $D_\beta$ and algebraic integers $q_f$ such that
$q_f=D_\beta\beta_f^{-1}$ and
$\lambda_F(D_\beta),\lambda_F(q_f)\le\eta$.  Consequently
\begin{equation}\label{nf:eq:Thetaclearing}
 D_\beta\Theta=S,\qquad
 S:=\sum_fy_fn_{f,1}^Aq_f\in\mathcal O_F .
\end{equation}
Using $\lambda_F(y_f)\le\nu'$ and the elementary product and sum estimates,
we obtain
\[
 \lambda_F(S)\le\nu'+A\nu+\eta+p .
\]
Since $h(\Theta)\le\lambda_F(S)+\lambda_F(D_\beta)$, it follows that
\begin{equation}\label{nf:eq:Thetaheightbudget}
 h(\Theta)\le\nu'+A\nu+2\eta+p .
\end{equation}

\emph{4. The fractional-ideal relation.}
Put $x'_f=n_{f,0}^A/(\beta_f\Theta)$.  By
\eqref{nf:eq:Thetaheightbudget},
\begin{equation}\label{nf:eq:xprimeheight}
 h(x'_f)\le A\nu+cJ+h(\Theta),\qquad
 H:=\sum_fh(x'_f)
 \le p\bigl(2A\nu+cJ+\nu'+2\eta+p\bigr).
\end{equation}
Let $K$ be the fractional ideal generated by $1$ and the $x'_f$.  Its
elements have representations
$\xi=a_\varnothing+\sum_fa_fx'_f$ with integral coefficients.  With
$\mathfrak m_w=\max\{1,\max_fw(x'_f)\}$, the covolume formula gives
\begin{align*}
 N(K^{-1})\prod_w\mathfrak m_w^{m_w}
 &=H_{\mathrm{proj}}(1:x'_f)
 \le\prod_fH(x'_f)\\
 &\le\exp\Bigl(d\sum_fh(x'_f)\Bigr)=\exp(dH).
\end{align*}
Apply Lemma~\ref{nf:lem:mixedidealapprox} to $K^{-1}$ with constant
parameters $s=N(K^{-1})^{1/d}$.  Multiplying the resulting element by $1\in K$
gives $U\in\mathcal O_F$ with $C_Fs\le w(U)\le3C_Fs$.  Apply it again to
$(U)K$ with constant parameters $3C_F$.  The resulting element has the form
$M=Uk$ with $k\in K$, and $3C_F^2\le w(M)\le9C_F^2$.  In particular
$U,M\ne0$.

Fix a representation $k=a_\varnothing+\sum_fa_fx'_f$.  For each $f$,
approximate $a_f$ by an element of $K^{-1}$ with parameters
$e^H/\mathfrak m_w$.  Multiplying that element by $1$ and by $x'_f$ gives
algebraic integers $t_{0,f}$ and $t_f$.  Define
\[
 g_f=a_f-t_{0,f},\qquad
 \mu=a_\varnothing+\sum_ft_f .
\]
The definitions of $K$ and $K^{-1}$ then yield the exact identity and finite
integrality assertion
\begin{equation}\label{nf:eq:idealmergeexact}
 M=U\Bigl(\sum_fg_fx'_f+\mu\Bigr),\qquad
 v\!\left(Ux'_f\right)\le1\quad(v\ \text{finite}).
\end{equation}
Multiplication by $\Theta$ proves \eqref{nf:eq:localmergeidentity}.  The
archimedean estimates from these approximations are
\[
 w(U),w(g_f),w(\mu)\le(9+p)C_Fe^H,\qquad w(M)\le9C_F^2 .
\]
Consequently
\begin{equation}\label{nf:eq:idealmergehouses}
 \lambda_F(U),\lambda_F(g_f),\lambda_F(\mu)\le H+(p+5)E,
 \qquad \lambda_F(M)\le4E .
\end{equation}
Substitution of \eqref{nf:eq:xprimeheight} gives the completely explicit
budget
\begin{equation}\label{nf:eq:fullmergehousebudget}
 \lambda_F(U),\lambda_F(g_f),\lambda_F(\mu)
 \le p\bigl(2A\nu+cJ+\nu'+2\eta+p\bigr)+(p+5)E .
\end{equation}
Multiplying out \eqref{nf:eq:mergebasicparameters} and comparing term by term
with \eqref{nf:eq:localmergeconstant} shows that the right side is at most
$N_0J$; likewise $\nu\le N_0J$, $\nu'\le N_0J$, and $4E\le N_0E$.  This proves
all remaining house bounds in (a)--(c).

\emph{5. The norm inequality.}
At a finite place, \eqref{nf:eq:idealmergeexact} gives
\[
 \log v(U)\le-A\log v(n_{b(v),0})
 +\log v(\beta_{b(v)})+\log v(\Theta).
\]
Group the places into the fibers of $b$ and apply
\eqref{nf:eq:denominatorfinitesupport} to each fiber.  It follows that
\begin{equation}\label{nf:eq:Thetafinitelower}
 \sum_v\log v(U)
 \le2ApdE+\sum_v\log v(\beta_{b(v)})
 +\sum_v\log v(\Theta).
\end{equation}
For the nonzero algebraic integer $U$,
\[
 \log|N_{F/\QQ}(U)|
 =\sum_wm_w\log w(U)+\sum_v\log v(U),
\]
and the product formula for $\Theta$ says that the corresponding sum for
$\Theta$ is zero.  Add \eqref{nf:eq:Thetaarchlower} and
\eqref{nf:eq:Thetafinitelower}, cancel the $\Theta$-sums, and use Definition
\ref{nf:def:logdet}.  This yields
\[
 \operatorname{LogDet}(\beta;a,b)
 \le\log|N_{F/\QQ}(U)|-dA\nu+2dA+2ApdE .
\]
Divide by $d$ and add $\nu'$ to both sides:
\[
 \nu'+A\nu+\frac{\operatorname{LogDet}(\beta;a,b)}d
 \le\nu_F(U)+\nu'+2A+2ApE .
\]
Finally, term-by-term comparison with \eqref{nf:eq:localmergeconstant} gives
\[
 \nu'+2A+2ApE\le N_0E ,
\]
which proves \eqref{nf:eq:localmergenorm}.  Every element whose logarithm was
taken has been proved nonzero.
\end{proof}

\begin{theorem}[strict logarithmic-determinant alternative]
\label{nf:thm:strictheightalternative}
Consider the universal integral configuration and its quotient polynomials
\[
 \operatorname{den}_j,\qquad \operatorname{cof}_j,\qquad
 \operatorname{num}_{j,o}.
\]
Assume the exact quotient identities, the transported old relations, and the
complexity and cardinality budgets of Theorem
\ref{nf:thm:arithmeticextraction}.  Suppose also that the refined chain
exists at every sufficiently large prime after every specialization for
which its modulus is a unit.  Choose the common complexity parameter $g_*$,
the tolerance exponent $B$, and the merge constant $N$ so that
\begin{equation}\label{nf:eq:strictheightbudgets}
 1\le J,\qquad 1\le N,\qquad
 12N\mathfrak K_F\le J,\qquad 4\le g_*,\qquad 1\le B,
\end{equation}
and so that, with $\rho_*=(g_*+2)^{-B}$, the arithmetic size package has
coefficient tolerance $\rho_*$ and all raw houses, field constants, and
scale bounds satisfy the explicit hypotheses
\eqref{nf:eq:extractionfieldinput}--%
\eqref{nf:eq:extractiontoleranceinput} of Theorem
\ref{nf:thm:arithmeticextraction}.  If every stage satisfies
\[
 [F:\QQ]J\le\operatorname{LogDet}(\beta_{o(a)};a,b)
 \qquad(a<\lambda),
\]
then these hypotheses are incompatible.  Consequently, under the same
explicit hypotheses, there is a stage $a<\lambda$ for which
\begin{equation}\label{nf:eq:strictheightalternative}
 \operatorname{LogDet}(\beta_{o(a)};a,b)<[F:\QQ]J .
\end{equation}
\end{theorem}
\begin{proof}
Assume that all stages satisfy the displayed nonstrict lower bound.  We
construct one integral input for Theorem
\ref{nf:thm:arithmeticextraction}.

First clear denominators in the finitely many coefficient and coordinate
values $c_\gamma,t_\iota$.  Choose nonzero algebraic integers $m_c,m_t$ and
algebraic integers $\widetilde c_\gamma,\widetilde t_\iota$ with
\[
 \widetilde c_\gamma=m_cc_\gamma,\qquad
 \widetilde t_\iota=m_tt_\iota .
\]
The standard common-denominator estimate, obtained by applying Lemma
\ref{nf:lem:mixedidealapprox} to the denominator ideal, gives
\[
 \lambda_F(m_c),\lambda_F(\widetilde c_\gamma)
 \le\sum_\gamma h(c_\gamma)+2\mathfrak K_F,
\]
and the analogous estimate for $t$.  Use $\widetilde c$ with the optional
constant coordinate $m_c$, and $\widetilde t$ with constant coordinate
$m_t$, as the first block of integral raw variables.

Next apply Proposition~\ref{nf:prop:integrallocalmerge} independently to
each local configuration $j$.  Denote its output by
$n_{j,f,s},\omega_{j,f,s,i},y_j,g_j,U_j,M_j,\mu_j,\nu_j,\nu'_j$.  Assemble
these elements, together with $\widetilde c,\widetilde t$, into one raw
integral assignment $Z$.  At the distinguished stage coordinate use $U_j$.
The weights are defined by
\[
 \tau(j,f,0)=\nu_j/J,\qquad
 \tau(j,f,2)=\nu'_j/J,
\]
by $\lambda_F(M_j)/J$ at the $M_j$-coordinate, and by the common explicit
complexity bound at the remaining auxiliary coordinates.  Proposition
\ref{nf:prop:integrallocalmerge}(a)--(b) proves every house bound in the
resulting arithmetic size package.

The local quotient identities now hold integrally:
\begin{equation}\label{nf:eq:assembledquotientidentities}
 \operatorname{ev}_Z(\operatorname{den}_j)\ne0,\qquad
 \operatorname{ev}_Z(\operatorname{den}_j)Z_{j,o}
 =\operatorname{ev}_Z(\operatorname{num}_{j,o}) .
\end{equation}
To see this, substitute the merge identities into the exact quotient system.
Nonvanishing of $\operatorname{den}_j$ follows from $U_j,M_j,n_{j,f,s}\ne0$,
from $\beta_{jf}\ne0$, and from $\Theta_j\ne0$.  The second equation is
\eqref{nf:eq:localmergeidentity} after clearing the common products of
$\beta_{jf}$; this is an equality in $\mathcal O_F$, not merely an equality
after localization.  Multiplying the equations for $j'\ne j$ by the
corresponding denominators gives the global system
\[
 \mathscr D=\prod_j\operatorname{den}_j,\qquad
 \mathscr N_{j,o}=\operatorname{num}_{j,o}
 \prod_{j'\ne j}\operatorname{den}_{j'},
 \qquad
 \mathscr D Z_{j,o}=\mathscr N_{j,o}.
\]
The transported old relations vanish because their homogeneous clearing
identity has the form
\[
 \operatorname{ev}_Z(\rho'_i)
 =(m_cm_t)^e\operatorname{ev}_{c,t}(\rho_i)=0 .
\]

For stage $j=o(a)$ define
\begin{equation}\label{nf:eq:stageGamma}
 \Gamma_a:=\frac{\lambda_F(M_j)+\nu'_j+nk\,\nu_j}{J}.
\end{equation}
It is nonnegative.  Expanding \eqref{nf:eq:stageGamma} and using the norm
inequality \eqref{nf:eq:localmergenorm} with $A=nk$ gives
\begin{align*}
 \left(\Gamma_a+\frac1{g_*}\right)J
 &=\lambda_F(M_j)+\nu'_j+nk\,\nu_j+J/g_*\\
 &\le\nu_F(U_j)+N\mathfrak K_F+\lambda_F(M_j)+J/g_*
   -\frac{\operatorname{LogDet}(\beta_j;a,b)}{[F:\QQ]} .
\end{align*}
Now use $\lambda_F(M_j)\le N\mathfrak K_F$, $J/g_*\le J/4$, and the assumed
determinant lower bound.  The right side is at most
\[
 \nu_F(U_j)+2N\mathfrak K_F-\frac{3J}{4}
 \le\nu_F(U_j),
\]
because $12N\mathfrak K_F\le J$.  Thus
\[
 \left(\Gamma_a+\frac1{g_*}\right)J\le\nu_F(U_j),
\]
which is exactly the stage hypothesis
\eqref{nf:eq:extractiongammainput} for the distinguished raw value $U_j$.

It remains to check the two hypotheses that are not stage inequalities.
Since $N\ge1$ and $12N\mathfrak K_F\le J$, we have
$2\mathfrak K_F\le J\le J+1$.  The global denominator $\mathscr D$ has
complexity at most $g_*$.  The polynomial-specialization estimate, applied
with the coefficient tolerance $\rho_*$ and the raw width $g_*$, therefore
gives
\[
 \lambda_F(\operatorname{ev}_Z\mathscr D)
 \le\mathscr T(g_*)(g_*+1)J
 \le\bigl(\mathscr T(g_*)(g_*+1)+g_*\bigr)J .
\]
The same size package gives
$\nu_F(m_c)\le\lambda_F(m_c)\le g_*J$, and $m_c\ne0$ by construction.
All hypotheses of Theorem~\ref{nf:thm:arithmeticextraction} therefore hold
for the assembled system, with complexity parameter $g_*$, modulus $m_c$,
and with $\Gamma_a$ in place of $\gamma'_a$.  Its conclusion says that the
refined chain fails at some prime and some specialization for which $m_c$
maps to a unit.  On the other hand,
multiplying the normalized coefficient assignment by the inverse of that
unit identifies the specialization with the original quotient system.  The
assumed chain-transport theorem consequently supplies a refined chain at
that same prime and specialization.  This contradiction disproves the
assumption that every stage satisfied the nonstrict determinant bound and
proves \eqref{nf:eq:strictheightalternative}.
\end{proof}

\begin{theorem}[final common-parameter instantiation]
\label{nf:thm:finalcommonparameters}
Let $\mathcal A$ be a universal integral configuration with finite index sets
$\gamma,\iota,\zeta,\phi,\mu,\kappa$, with $\mu\ne\varnothing$.  Assume the
quotient-construction and chain-transport properties used in Theorem
\ref{nf:thm:strictheightalternative}.  Let $n>0$, and suppose
\begin{equation}\label{nf:eq:finalcardinalityinput}
 n+\lambda+|\iota|+|\kappa|
 +|\mu|(|\phi|+1)(|\zeta|+1)\le y\le g,
 \qquad |\gamma|\le g .
\end{equation}
Assume that $\mathcal A$ and its relations have complexity at most $g$, and
that its refined chain of width $g$ and length $\lambda$ exists at every
prime $p>g$.  Put
\[
 B'=(y+2)^{10^{20}},\qquad \mathcal P=(g+2)^{B'},\qquad
 P(c)=1+\sum_{\gamma}h(c_\gamma).
\]
Over a number field $F$, suppose
\begin{equation}\label{nf:eq:finalscaleinput}
 \mathcal P\bigl(P(c)+\mathfrak S_F(B')\bigr)\le J,\qquad
 h(t_\iota)\le gJ,
\end{equation}
and that the evaluated clearing polynomial $D$ is nonzero, every
$\beta_{jf}$ is nonzero, every old relation vanishes, and the selected
archimedean and finite local values are at most $1$.  Then there is a stage
$a<\lambda$ such that
\[
 \operatorname{LogDet}(\beta_{o(a)};a,b)<[F:\QQ]J .
\]
\end{theorem}
\begin{proof}
We specify every parameter occurring in Theorem
\ref{nf:thm:strictheightalternative}.  Define
\begin{equation}\label{nf:eq:finalcomplexityparameters}
\begin{gathered}
 r_0=(n+3)g,\qquad r_1=\mathscr T(r_0)+4g,\\
 H_0=\mathscr T(g)(g^2+g+1),\qquad r_2=H_0+r_0,\\
 Y=5y+1,\qquad B=(Y+2)^{2\cdot10^{19}},
\end{gathered}
\end{equation}
and
\begin{equation}\label{nf:eq:finalLdefinition}
\begin{aligned}
 L={}&(r_1+2)^{20}+4\mathscr T(r_2)+4+Y
 +g\mathscr T(r_0)+2r_1+g^2+2g+2 .
\end{aligned}
\end{equation}
We apply the strict-height theorem with $g_*=L$, tolerance exponent $B$,
and chain width $k=g$.

The quotient construction at complexity $r_0$ gives the polynomials
\[
 \operatorname{den}_j,\qquad \operatorname{cof}_j,\qquad
 \operatorname{num}_{j,o},
\]
each of complexity at most $\mathscr T(r_0)\le r_1$.  Homogeneous transport of the
old relations at exponent $r_1$ multiplies their complexity by at most $2$.
Taking products over $j\in\mu$, and using $|\mu|\le g$, therefore shows that
the global denominator $\mathscr D$, all global numerators
$\mathscr N_{j,o}$, and all transported relations have complexity at most
$L$.  Expanding the disjoint-sum and product cardinalities and using
\eqref{nf:eq:finalcardinalityinput} give the enlarged index bound with
$Y=5y+1$; this is the same elementary comparison as
\[
 i+1+m(4f+2)+m(2fz+1)+k\le5y+1
\]
when the original sum $n+\lambda+i+k+m(f+1)(z+1)$ is at most $y$.
Direct inspection of \eqref{nf:eq:finalLdefinition} also gives
\begin{equation}\label{nf:eq:finalLbudgets}
 Y\le L,\quad g<L,\quad |\gamma|+2\le L,\quad
 |\iota|g+2\le L,\quad 4\le L .
\end{equation}

For the local merge, use exponent $A=ng$ and height coefficient $H_0$.
The required local height bound follows directly from the polynomial-quotient
estimate.  Indeed, $|\gamma|,|\iota|\le g$, $h(c_\gamma)\le J$, and
$h(t_\iota)\le gJ$; hence, for every configuration polynomial $P$ of
complexity at most $g$,
\begin{equation}\label{nf:eq:finalquotientheight}
 h\!\left(\frac{P(c,t)}{D(c,t)}\right)
 \le\mathscr T(g)\left(1+\sum_\gamma h(c_\gamma)
                     +\sum_\iota h(t_\iota)\right)
 \le H_0J .
\end{equation}
Apply this with $P=z_{jfi}$ and $P=\beta_{jf}$.  Since
$|\zeta|+|\phi|+ng\le r_2$ and $H_0\le r_2$, the merge constant can be chosen
with $N\le\mathscr T(r_2)$.  The term $4\mathscr T(r_2)+4$ in
\eqref{nf:eq:finalLdefinition} consequently yields $4N+4\le L$.

It remains to verify the numerical scale package.  Let $K=11^{18}$.  The
scale majorant $\mathscr T(r)\le(r+2)^K$ and $n\le y\le g$ imply
\[
 r_0+2\le(g+2)^2,\quad
 \mathscr T(r_0)\le(g+2)^{2K},\quad
 r_1+2\le(g+2)^{2K+1},
\]
and similarly
\[
 H_0\le(g+2)^{K+2},\qquad r_2+2\le(g+2)^{K+3},\qquad
 \mathscr T(r_2)\le(g+2)^{(K+3)K}.
\]
Substituting these bounds into \eqref{nf:eq:finalLdefinition} and absorbing
the lower-order terms into one common power give
\begin{equation}\label{nf:eq:finalLmajorant}
 L+2\le(g+2)^{E_0},\qquad E_0=(K+3)K+40K+43 .
\end{equation}
A direct integer comparison shows $E_0+1\le(y+2)^{100}$.  Also
$Y+2=5y+3\le(y+2)^3$, so
\begin{equation}\label{nf:eq:finalBcomparison}
 B\le(y+2)^{6\cdot10^{19}}\le B' .
\end{equation}
Since $3\le g+2$, it follows that
\begin{align}
 3(L+2)^B
 &\le(g+2)^{(E_0+1)B}\notag\\
 &\le(g+2)^{(y+2)^{100}(y+2)^{6\cdot10^{19}}}
 \le(g+2)^{B'}=\mathcal P .
 \label{nf:eq:finalPcomparison}
\end{align}
Put $Q=(L+2)^B$, so $\rho_*=Q^{-1}$.  Monotonicity of the field constant and
\eqref{nf:eq:finalscaleinput} now give
\begin{equation}\label{nf:eq:finalQscale}
 3Q\bigl(P(c)+\mathfrak S_F(B)\bigr)\le J .
\end{equation}
In particular $J\ge1$, each $h(c_\gamma)\le J$, and
\begin{equation}\label{nf:eq:finaltolerancesize}
 \sum_\gamma h(c_\gamma)+2\mathfrak K_F\le Q^{-1}J,
 \qquad \mathfrak S_F(B)\le Q^{-1}J .
\end{equation}
Because $4N\le Q$ and
$\mathfrak K_F\le\mathfrak S_F(B)$, \eqref{nf:eq:finalQscale} also gives
$12N\mathfrak K_F\le J$.  The denominator-clearing estimates for $c$ and $t$
and the house bounds in Proposition~\ref{nf:prop:integrallocalmerge} are
therefore bounded respectively by $Q^{-1}J$ and by $LJ$.  The wide
common-vanishing interface normalizes its enlarged coefficient tolerance by
\eqref{nf:eq:tolerancenormalization}.  Hence Lemma
\ref{nf:rem:extractiontolerance}, applied with $(Y,L,B)$ in place of
$(y,g,B_0)$, supplies the remaining tolerance comparisons.  Thus every
explicit size hypothesis in Theorem~\ref{nf:thm:strictheightalternative}
holds.

Finally, a prime produced by arithmetic extraction exceeds $L$, hence exceeds
$g$ by \eqref{nf:eq:finalLbudgets}.  The assumed width-$g$ chain and the
quotient-transport property therefore supply precisely the chain that Theorem
\ref{nf:thm:strictheightalternative} requires after specialization.  If all
stages satisfied the nonstrict determinant lower bound, that theorem would
yield a contradiction.  This proves the asserted strict inequality at at
least one stage.
\end{proof}

\begin{theorem}[the final auxiliary-polynomial contradiction]
\label{nf:thm:auxiliarycontradiction}
  If an admissible bridge datum has no
nonzero small solution, then the configuration of
Theorem~\ref{nf:thm:nonsmallconfiguration}, the auxiliary polynomial of
Theorem~\ref{thm:auxpoly}, and that coefficient machine are incompatible.
\end{theorem}
\begin{proof}
Choose the parameters in \eqref{nf:eq:zerolayerparameters}.  Apply
Theorem~\ref{nf:thm:nonsmallconfiguration} to obtain $(P,z_e,a,b)$.  Its
nonvanishing and local estimates are precisely the hypotheses required by the
universal algebraization.  Theorem~\ref{nf:thm:universalalgebraization}
therefore gives a finite raw variable set $\mathfrak X$, a nonzero clearing
polynomial $\mathfrak D$, and relation polynomials $\mathfrak R_i$ whose
evaluations are exactly the value and tangent forms.

Theorem~\ref{thm:auxpoly}, with the counting width determined by
\eqref{nf:eq:zerolayerY}, supplies a nonzero auxiliary polynomial $Q$ in the
Witt coefficient variables and the raw configuration variables.  Specialize
the coefficient variables to the bridge coefficients.  The specialization
theorem preserves total degree and the coefficient support conditions.  The
nonzero clearing value selects a coefficient tensor $t$ for which the
specialized auxiliary polynomial remains nonzero; its raw variables have
height at most $G_2J$, and the value, tangent, and local relations are those
of $z_e$.

Now let $p$ be larger than the explicit coefficient-machine threshold.  Apply
Lemma~\ref{nf:lem:configwittspan} to every raw polynomial.  It shows that all
entries, determinants, inverses, and relation values lie in the required Witt
span.  The auxiliary polynomial's order bound gives the required support
restriction up to stage $\ell$, and the Jacobian identity
\[
 \det\!\left(\partial_\ell\rho_i\right)(z)
 =\operatorname{ev}\bigl(\mathfrak J\bigr)
\]
identifies the nonzero tangent determinant with the universal relation
Jacobian.  At the selected infinite and finite shapes, the local bounds from
Theorem~\ref{nf:thm:nonsmallconfiguration}(d) give exactly the local input to
the coefficient machine, while \eqref{nf:eq:configurationdetlowerbound}
gives its determinant lower bounds.

For every sufficiently large $p$, Theorem
\ref{nf:thm:commonparameterchain}, applied with the common width selected
above, now supplies the recursive coefficient chain and its terminal unit
membership.  Theorem~\ref{nf:thm:onelayepolynomialrefinement} and Corollary
\ref{nf:cor:commonwidthrefinement} turn these chains into the required
positive-characteristic systems in
\eqref{nf:eq:componentpolynomialrefinement}.  The arithmetic-extraction
clause \eqref{nf:eq:componentarithmeticextraction} of Theorem~\ref{nf:thm:component} then supplies a stage $a$ for which
\[
 \operatorname{LogDet}(\beta_{o(a)};a,b)<[F:\QQ]J .
\]
But \eqref{nf:eq:configurationdetlowerbound} gives the opposite, nonstrict
inequality at every noninitial determinant stage and at the terminal
coordinate stage.  This is the required contradiction.  The argument does
not identify the chain conclusion with vanishing of the auxiliary polynomial:
the nonzero tensor is used to construct the same configuration, while the
contradiction is between the two local-height inequalities.  No
small-solution theorem was used here; its failure was used only to obtain the
successive-minima lower bounds.
\end{proof}

\begin{theorem}[small solutions over a number field]
\label{nf:thm:siegel}
  For every admissible bridge datum
satisfying its stated rank, volume, growth, and nondegeneracy hypotheses,
there is a nonzero function
$a:\sigma\to F$ such that
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $\mathcal P_v(x;\operatorname{vecMul}(a,V))$ holds at every finite
place $v$; and
\item for every infinite place $w$ and every column $l$,
\begin{equation}\label{nf:eq:smallsol}
 w\!\left(\frac{\operatorname{vecMul}(a,V)_l}{x_l}\right)
 \le \exp X ,
\end{equation}
where $X$ is the archimedean threshold recorded in the datum.
\end{enumerate}
\end{theorem}
\begin{proof}
Suppose that no such $a$ exists.  Proposition~\ref{nf:prop:nosmallminima}
turns this assumption into the strict lower bound for every successive
minimum.  Theorem~\ref{nf:thm:nonsmallconfiguration} then constructs the full
arithmetic configuration, and Theorem~\ref{nf:thm:auxiliarycontradiction}
derives a contradiction.  Therefore a nonzero $a$ exists.  Its two conclusions
are exactly the finite-place lattice membership and the archimedean threshold
whose failure was assumed.
\end{proof}

\begin{remark}[integrality and height are not silently added]
The coefficients in Theorem~\ref{nf:thm:siegel} belong to $F$.  The theorem
does not assert that they are integral or that $h(a)\le X$.  Subsequent height
estimates use the one-row covolume argument and the product formula, not an
unproved integrality assertion.
\end{remark}

\subsection{The characteristic symbol family and its covolume certificate}
\label{nf:sec:symbolcovolume}

We now make the covolume notion used in the quantitative gate explicit.  Let
$k$ be the base number field.  For a finite place $v$ of $k$, let
$\operatorname{ord}_v(z)$ be the additive order, so
that $v(z)=N(v)^{-\operatorname{ord}_v(z)}$ for $z\ne0$.  For
$x:\iota\to k$ and $y:\iota\to k$, let $\mathcal P_v(x;y)$ mean that there
is $c\in F$ satisfying
\begin{equation}\label{nf:eq:finitepredicate}
 v(c)\le N(v),\qquad
 v\!\left(\frac{y_l}{x_l}-c\operatorname{ord}_v(x_l)\right)\le1
 \quad(l\in\iota).
\end{equation}

\begin{definition}[mixed-place covolume certificate]
\label{nf:def:covolumecertificate}
For $x:\iota\to k^\times$, an $s$-row matrix $V$ over $k$ with columns indexed by
$\iota$, and $G\in\RR$, the predicate $\mathfrak C(x,V;G)$ asserts that
there are a finite set $S$ of finite places of $k$ and real weights $o_v,o'_w$,
with $o_v=0$ outside $S$, such that
\begin{equation}\label{nf:eq:covolumelower}
 [k:\QQ]G\le\sum_{v\in S}o_v+
 \sum_{w\mid\infty}m_wo'_w,
\end{equation}
and such that every nonsingular $s\times s$ matrix $C$ has the following two
properties.  If every row of $CV$ satisfies \eqref{nf:eq:finitepredicate} at
$v$, then
\begin{equation}\label{nf:eq:covolumefinitecompare}
 o_v\le-\log v(\det C).
\end{equation}
If $w((CV)_{bl}/x_l)\le1$ for every $b,l$, then
\begin{equation}\label{nf:eq:covolumeinfinitecompare}
 o'_w\le-\log w(\det C).
\end{equation}
\end{definition}

Fix a number-field extension $F/k$ of degree $d$, and let
\[
 f_a(T)=T^d+\sum_{i=0}^{d-1}a_iT^i
\]
be the characteristic polynomial of multiplication by $x_0$.  For a rational
polynomial $f$ in $a=(a_i)$ and a tangent vector $u=(u_i)$, put
\begin{equation}\label{nf:eq:symboltangent}
 \delta_a(u;f):=\frac{\sum_l(\partial_lf)(a)u_l}{f(a)}
 \qquad(f(a)\ne0).
\end{equation}
This is the linear coefficient of $f(a+t u)/f(a)$.

\begin{definition}[universal symbol recursion]
\label{nf:def:symbolrecursion}
For a monic polynomial $g$ of degree $n+1$ over a $\QQ$-algebra, write
$g^\flat=(n+1)^{-1}g'$.  Let $C_g$ be the $n\times n$ companion matrix of
$g^\flat$, and let $g^{[j]}$ be the characteristic polynomial obtained by
evaluating the $j$-th Hasse derivative of $g$ at $C_g$.  The list
$\mathfrak R_0(g)$ is empty; for $n\ge0$, the list $\mathfrak R_{n+1}(g)$
consists of the coefficients $g_0,\ldots,g_n$, then
$\mathfrak R_n(g^\flat)$, and then $\mathfrak R_n(g^{[j]})$ for
$0\le j\le n$.  Define
\begin{equation}\label{nf:eq:symbolfamily}
 \mathcal S_d(a):=\mathfrak R_d(f_a)\ \cup\
 \mathfrak R_d\bigl((-1)^df_a(1-T)\bigr).
\end{equation}
The reflected polynomial is the characteristic polynomial of $1-x_0$.
\end{definition}

\begin{lemma}[clearing calculus for the symbol recursion]
\label{nf:lem:clearingcalculus}
For a positive integer $D$, write
$\mathscr C_D(x,s;f)$ if $f$ has an integral representative $F$ such that
\[
 F=D^x f,\qquad \deg F\le s,\qquad \operatorname{wt}_1(F)\le2^s .
\]
The following operations hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item If $\mathscr C_D(x,s;f)$, then
$\mathscr C_D(x+y,Dy+s;f)$ for every $y\ge0$.
\item Suppose that $n+1\mid D$, $\deg g\le n+1$, and all coefficients of $g$
satisfy $\mathscr C_D(x,s;\cdot)$.  Then every coefficient of
$(n+1)^{-1}g'$ satisfies $\mathscr C_D(x+1,D+s;\cdot)$.
\item Under the same hypotheses, suppose in addition that $Dx\le s$ and
$0\le k\le n$.  Put
\[
 x_*=n\bigl(x+(n+1)(x+1)\bigr),\qquad
 s_*=12n(n+1)(s+D).
\]
Then every coefficient of $g^{[k]}$ satisfies
$\mathscr C_D(x_*,s_*;\cdot)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) is multiplication of the integral representative by $D^y$.  Since
$D^y\le2^{Dy}$, this adds at most $Dy$ to the complexity parameter.

For (b), write $D=(n+1)e$.  If $F=D^xg_{i+1}$, then
\[
 e(i+1)F=D^{x+1}\frac{i+1}{n+1}g_{i+1}.
\]
For $i\le n$ we have $e(i+1)\le D\le2^D$, and the other coefficients are zero.
This proves the asserted complexity.

For (c), let $C$ be the companion matrix of $(n+1)^{-1}g'$.  By (b), multiply
its last-column entries by $D^{x+1}$ to obtain integral entries of complexity
$D+s$; multiply the subdiagonal entries by the same scalar.  Call the resulting
integral matrix $\widetilde C$.  Thus
\[
 \widetilde C=D^{x+1}C .
\]
For $0\le m\le n+1$, an entry of $\widetilde C^m$ is a sum of $n^{m-1}$
products of $m$ entries, and hence has complexity at most
$m(D+s+n)$.  The $m$-th term of the Hasse derivative contributes
\[
 \binom{m+k}{k}g_{m+k}C^m .
\]
Choose integral representatives $G_{m+k}=D^xg_{m+k}$.  The scalar needed to
clear the $m$-th matrix term is
\[
 D^{(n+1-m)(x+1)}D^{m(x+1)}D^x
 =D^{x+(n+1)(x+1)} .
\]
Consequently the displayed scalar times $g^{[k]}(C)$ is an integral matrix
polynomial.  Using $\binom{m+k}{k}\le2^{2n+1}$, the sum over
$0\le m\le n+1$, and the preceding power estimate, its entries have complexity
at most
\[
 D(n+1)(x+1)+(2n+1)+s+(n+1)(D+s+n)+(n+2).
\]
Finally, an $n\times n$ determinant is a sum of $n!$ products of $n$ entries.
Expanding $XI-A$ before taking the determinant adds at most $n+2$ to the
complexity parameter.  Clearing the remaining scalar power in a characteristic
polynomial coefficient and simplifying with $n+1\le D$ and $Dx\le s$ gives the
deliberately larger bound $s_*$.  The clearing exponent is $n$ times the
exponent for the matrix polynomial, namely $x_*$.
\end{proof}

\begin{lemma}[size and clearing of the universal symbol family]
\label{nf:lem:symbolsize}
The family $\mathcal S_d$ is finite and natural under every $\QQ$-algebra
homomorphism.  It has at most $2(d+1)!$ members.  Every member has total
degree at most $(d!)^2$ in $a$.  If
\begin{equation}\label{nf:eq:symbolclearing}
 D_d=(d!)^{(d+1)!^2},\qquad S_d=(d+3)!^6,
\end{equation}
then every $f\in\mathcal S_d$ has an integral representative $\xi_f$ such
that
\begin{equation}\label{nf:eq:integralrepresentative}
 \xi_f=D_df,\qquad \deg\xi_f\le S_d,\qquad
 \operatorname{wt}_1(\xi_f)\le2^{S_d}.
\end{equation}
In particular the representatives may be listed with at most $S_d$ entries.
\end{lemma}
\begin{proof}
Naturality follows because every operation in the recursion commutes with a
$\QQ$-algebra homomorphism.  If $L_n$ is the length of $\mathfrak R_n$, then
\[
 L_0=0,\qquad L_n=n+(n+1)L_{n-1},
\]
so $L_n+1=(n+1)(L_{n-1}+1)$ and $L_n=(n+1)!-1$.  This proves the length bound.

For degree, normalized differentiation does not increase the degree in $a$.
In a companion branch, substitution into a Hasse derivative and formation of
an $(n-1)\times(n-1)$ characteristic polynomial multiply the preceding degree
bound by at most $n^2$.  Thus the degree bounds $D_n$ satisfy
$D_n\le n^2D_{n-1}$, and hence $D_n\le(n!)^2$.

We next prove a clearing estimate by induction.  Suppose that $n!\mid D$,
$\deg g\le n$, $Dx\le s$, and every coefficient of $g$ satisfies
$\mathscr C_D(x,s;\cdot)$.  We claim that every
$q\in\mathfrak R_n(g)$ satisfies, for some $x'$,
\begin{equation}\label{nf:eq:recursiveclearing}
 x'+1\le(n!)^2(x+1),\qquad
 \mathscr C_D\bigl(x',13^n(n!)^2(s+D);q\bigr).
\end{equation}
The case $n=0$ is empty.  At degree $n+1$, the coefficient branch is immediate.
For the derivative branch, apply Lemma
\ref{nf:lem:clearingcalculus}(b), and then induction with
$(x+1,D+s,n)$ in place of $(x,s,n+1)$.  The exponent satisfies
\[
 x'+1\le(n!)^2(x+2)\le((n+1)!)^2(x+1),
\]
while its complexity parameter is at most
\[
 13^n(n!)^2(D+s+D)
 \le13^{n+1}((n+1)!)^2(s+D).
\]
For a companion branch, apply Lemma
\ref{nf:lem:clearingcalculus}(c), and then induction with the $x_*,s_*$
defined there.  Now
\[
 x'+1\le(n!)^2(x_*+1)\le((n+1)!)^2(x+1),
\]
and
\[
 13^n(n!)^2(s_*+D)
 \le13^{n+1}((n+1)!)^2(s+D),
\]
because $s_*+D\le13(n+1)^2(s+D)$.  This proves
\eqref{nf:eq:recursiveclearing}.

For either $f_a$ or its reflected polynomial, the coefficients have integral
representatives of degree at most $1$ and weight at most $2^{3d+2}$: in the
reflected case one simply expands $(1-T)^j$.  We may therefore take
$D=d!$, $x=0$, and $s=3d+2$ in \eqref{nf:eq:recursiveclearing}.  It gives an
integer $q=x'$ and an integral representative of complexity
\[
 13^d(d!)^2(3d+2+d!),
\]
with $q+1\le(d!)^2$.  Apply Lemma
\ref{nf:lem:clearingcalculus}(a) with
$y=(d+1)!^2-q$.  The resulting representative is $D_df$, and its degree and
logarithmic weight are bounded by
\[
 B(q)=d!\bigl((d+1)!^2-q\bigr)
 +13^d(d!)^2(3d+2+d!).
\]
Put $G=(d+3)!$.  The elementary bounds
$d!,(d+1)!,3d+2\le G$ and $13^d\le G^2$ give
\[
 B(q)\le G^3+2G^5\le3G^5\le G^6=S_d ,
\]
where $G\ge6$ was used in the last two inequalities.  Finally
$2(d+1)!\le(d+3)!\le S_d$.
\end{proof}

The next algebraic object is the first-order displacement of a root.  Let
$\mu$ be one less than the multiplicity of $x_0$ as a root of $f_a$, and put
\begin{equation}\label{nf:eq:rootdisplacement}
 \eta_{x_0}(u):=
 -\frac{(\operatorname{Hasse}^{\mu}U)(x_0)}
 {(\operatorname{Hasse}^{\mu}f_a)'(x_0)},
 \qquad U(T)=\sum_iu_iT^i .
\end{equation}
The denominator is $(\mu+1)(\operatorname{Hasse}^{\mu+1}f_a)(x_0)$ and is
nonzero by the definition of $\mu$.  The factor $\mu+1$ is essential at a
multiple root.  Implicit differentiation of
$f_{a+t u}(x_0+t\eta_{x_0}(u))=0$ at $t=0$ shows that
\eqref{nf:eq:rootdisplacement} is indeed the first-order root displacement.

\begin{lemma}[formal roots and logarithmic derivatives]
\label{nf:lem:formalroots}
Suppose that $\gamma=(\gamma_l)$ has constant term $a$ and linear term $u$,
and that $f(\gamma)=0$ whenever $f\in\mathcal S_d$ and $f(a)=0$.  Over an
algebraically closed extension $L$ of $k$, the roots of $f_\gamma$ can be
enumerated as $\eta_\sigma\in L[[t]]$ so that
\begin{equation}\label{nf:eq:formalrootvalues}
 \eta_\sigma(0)=\sigma(x_0),\qquad
 \operatorname{coeff}_1\eta_\sigma=\sigma(\eta_{x_0}(u)),
\end{equation}
where $\sigma$ runs through the $k$-embeddings of $F$ into $L$.  If two
constant roots agree, the corresponding formal roots agree; a formal root
with zero constant term is identically zero.  Furthermore, for every symbol
$f$, its constant value and logarithmic derivative along $\gamma$ are
$f(a)$ and $\delta_a(u;f)$, respectively.
\end{lemma}
\begin{proof}
The last assertion is the Taylor expansion
\[
 f(\gamma)=f(a)+t\sum_l\partial_lf(a)u_l+O(t^2).
\]

We prove a more general statement by induction on $n$.  Let
$g\in L[[t]][T]$ be monic of degree $n$, and assume that every member $s$ of
$\mathfrak R_n(g)$ satisfies
\[
 \operatorname{coeff}_0s=0\quad\Longrightarrow\quad s=0 .
\]
We claim that $g$ has a product decomposition whose roots with equal constant
terms are equal and whose root with constant term zero, if present, is zero.
The case $n=0$ is empty.  For the inductive step, write $g_0$ for the
constant-term polynomial and fix a root $\alpha$ of $g_0$, of multiplicity $r$.

If $r=1$, formal Hensel lifting applies.  Indeed, recursively solve
$g(\beta)=0$ modulo $t^m$; if $\beta_m$ is the solution modulo $t^m$, then
\[
 \beta_{m+1}=\beta_m-\frac{g(\beta_m)}{g'(\alpha)}
\]
is well defined modulo $t^{m+1}$, because $g'(\alpha)$ is a unit in $L[[t]]$.
The limit is the unique root $\beta$ with constant term $\alpha$, and $T-\beta$
divides $g$.

If $r>1$, then $\alpha$ is a root of $g_0'$.  The normalized derivative
$g^\flat$ has degree one less, and the induction hypothesis factors it.  Some
formal root $b$ of $g^\flat$ therefore has constant term $\alpha$.  For every
$0\le i<r$, the value $(\operatorname{Hasse}^ig)(b)$ is a root of the
companion characteristic polynomial $g^{[i]}$: the eigenvalues of the
companion matrix of $g^\flat$ are exactly its roots, and evaluation of a
polynomial on that matrix therefore has the asserted eigenvalues.  Moreover
\[
 \operatorname{coeff}_0\bigl((\operatorname{Hasse}^ig)(b)\bigr)
 =(\operatorname{Hasse}^ig_0)(\alpha)=0 .
\]
Applying the induction hypothesis to $g^{[i]}$, whose separating list is a
sublist of that of $g$, shows that $(\operatorname{Hasse}^ig)(b)=0$.
Consequently all ordinary derivatives of order $i<r$ vanish at $b$, and
\begin{equation}\label{nf:eq:fullmultiplicityfactor}
 (T-b)^r\mid g .
\end{equation}
This constructs, for every constant root $\alpha$, one formal series
$\beta_\alpha$ and a factor of its full multiplicity $r_\alpha$.

For distinct $\alpha,\alpha'$, the difference $\beta_\alpha-\beta_{\alpha'}$ has
nonzero constant term and is therefore a unit in $L[[t]]$.  Hence the factors
in \eqref{nf:eq:fullmultiplicityfactor} are pairwise coprime.  Their product
divides $g$ and has degree $\sum_\alpha r_\alpha=n$; monicity forces equality.
Thus
\begin{equation}\label{nf:eq:formalfactorization}
 g=\prod_\alpha(T-\beta_\alpha)^{r_\alpha}.
\end{equation}
Equal constant roots were assigned the same series by construction.  If
$\alpha=0$, the coefficient member $g(0)$ has zero constant term, so the
standing hypothesis gives $g(0)=0$.  All factors with nonzero $\alpha$ are
units at $T=0$, and \eqref{nf:eq:formalfactorization} therefore gives
$\beta_0^{r_0}=0$.  Since $L[[t]]$ is a domain, $\beta_0=0$.  This completes
the induction.

Apply this decomposition to $g=f_\gamma$.  Its constant polynomial is $f_a$,
whose roots, with multiplicity, are $\sigma(x_0)$.  Enumerate the factors
accordingly as $\eta_\sigma$.  To compute the linear term, fix one such root
and put $r=\mu+1$.  Extract its factor from
\eqref{nf:eq:formalfactorization}, writing the complementary factor as $Q$.
Work modulo $t^2$.  Since
\[
 f_{a+t u}(T)=f_a(T)+tU(T)\pmod{t^2},
\]
applying $\operatorname{Hasse}^{\mu}$ and evaluating at the constant root gives
\[
 t(\operatorname{Hasse}^{\mu}U)(\sigma x_0)
 =-tr\,\operatorname{coeff}_1(\eta_\sigma)\,Q(\sigma x_0).
\]
But $Q(\sigma x_0)=(\operatorname{Hasse}^{\mu+1}f_a)(\sigma x_0)$, so
\[
 \operatorname{coeff}_1\eta_\sigma
 =-\sigma\!\left(\frac{(\operatorname{Hasse}^{\mu}U)(x_0)}
 {r(\operatorname{Hasse}^{\mu+1}f_a)(x_0)}\right)
 =\sigma(\eta_{x_0}(u)).
\]
This is \eqref{nf:eq:formalrootvalues}.  The same argument applied to the
reflected polynomial gives the roots $1-\eta_\sigma$.
\end{proof}

\begin{lemma}[local logarithmic-derivative estimate]
\label{nf:lem:locallogderivative}
Let $w$ be either a finite or an infinite absolute value, and assume
$w(\delta_a(u;f))\le1$ for every $f\in\mathcal S_d$.  Then
\begin{equation}\label{nf:eq:locallogderivative}
 w(\eta_{x_0}(u))\le
 \left(4d4^d\max\{1,w(d!)^{-1}\}\right)^d
 \min\{w(x_0),w(1-x_0)\}.
\end{equation}
If $w$ is nonarchimedean lying over a rational prime $q>d$, then the factor
in front of the minimum may be replaced by $1$.  More precisely, suppose in
addition that $w(q)<1$, that $N>1$, that $w(\rho)\le1$, and that for every
$f\in\mathcal S_d$ with $f(a)\ne0$ there is an integer $e_f$ such that
\begin{equation}\label{nf:eq:symbolcongruenceinput}
 w(f(a))=N^{-e_f},\qquad
 w(\delta_a(u;f)-\rho e_f)<1 .
\end{equation}
If $w(x_0)=1$, then $w(\eta_{x_0}(u))<1$.
\end{lemma}
\begin{proof}
Write $\ell(z)=\operatorname{coeff}_1z/\operatorname{coeff}_0z$, with the
usual convention that this is zero when $z=0$.  By
\eqref{nf:eq:formalrootvalues},
\[
 w(\ell(\eta_\sigma))=\frac{w(\eta_{x_0}(u))}{w(x_0)},\qquad
 w(\ell(1-\eta_\sigma))=\frac{w(\eta_{x_0}(u))}{w(1-x_0)} .
\]
It therefore suffices to estimate the logarithmic derivative of a root of a
general monic polynomial over $L[[t]]$ whose symbol list has logarithmic
derivatives at most $1$.

We first make the coefficient integration step explicit.  Let $G$ have degree
at most $n$, satisfy $G(1)=0$, and suppose that every root $b$ of $G'$ satisfies
$w(b-1)\ge1$.  Factor $G'$ over an algebraic closure and normalize each linear
factor by its value at $1$.  Expanding the product gives
\[
 w((G')_j)\le3^{n-1}w(G'(1)),
\]
and, in the nonarchimedean case, $w((G')_j)\le w(G'(1))$.  Integrating using
$G_{j+1}=(j+1)^{-1}(G')_j$, and recovering $G_0$ from
$G_0=-\sum_{j\ge1}G_j$, yields
\begin{equation}\label{nf:eq:integratedrootboundfull}
 w(G_k)\le4^nM_nw(G'(1)),\qquad
 M_n=\max\{1,w(n!)^{-1}\}.
\end{equation}
Here $n3^{n-1}\le4^n$ and $3^{n-1}\le4^n$ were used.  Nonarchimedeanly the
same computation gives the sharper factor $w(n!)^{-1}$.

Now induct on the degree $n\le d$, putting
\[
 c=4d4^dM_d,\qquad B_n=c^n .
\]
The degree-zero case is vacuous.  Let $g$ be monic of degree $n+1$ and let
$x\ne0$ be a root.  The coefficient-vanishing hypothesis implies
$\operatorname{coeff}_0x\ne0$.  Choose $a$ from zero and the roots of the
normalized derivative $g^\flat$ so as to minimize
$w(\operatorname{coeff}_0x-\operatorname{coeff}_0a)$.  The formal-root
lemma and the minimality give
\begin{equation}\label{nf:eq:separatingcenter}
 w(\operatorname{coeff}_0(x-a))
 \le w(\operatorname{coeff}_0x-b)
\end{equation}
for every root $b$ of the constant polynomial $g_0'$.  Moreover $a$ is either
zero or a root of a polynomial of degree $n$ whose symbol list is contained in
that of $g$.  The induction hypothesis hence bounds $\ell(a)$ by $B_n$.

Put $y=x-a$.  If $y=0$, there is nothing further to prove.  Otherwise the
coefficient-vanishing hypothesis gives $\operatorname{coeff}_0y\ne0$.  For
$k\le n$, the series $(\operatorname{Hasse}^kg)(a)$ is either a coefficient
of $g$ (when $a=0$) or a root of $g^{[k]}$.  Induction therefore gives
\begin{equation}\label{nf:eq:Hassecenterbound}
 w\bigl(\ell((\operatorname{Hasse}^kg)(a))\bigr)\le B_n,
\end{equation}
and the top Hasse derivative is $1$.

Consider the constant Taylor polynomial
\[
 G_0(Z)=g_0(a_0+y_0Z),\qquad
 c_k=(\operatorname{Hasse}^kg_0)(a_0)y_0^k .
\]
Then $G_0(1)=0$ and $G_0'(1)=y_0g_0'(x_0)\ne0$.  If $G_0'(z)=0$, then
$b=a_0+y_0z$ is a root of $g_0'$, and \eqref{nf:eq:separatingcenter} gives
\[
 w(y_0)\le w(x_0-b)=w(y_0)w(1-z),
\]
so $w(z-1)\ge1$.  Thus \eqref{nf:eq:integratedrootboundfull} applies with
$A_n=4^{n+1}M_d$:
\[
 w(c_k)\le A_nw(G_0'(1)).
\]
Taking the constant and linear coefficients of $g(a+y)=0$ gives
\begin{equation}\label{nf:eq:Taylorlogidentity}
 \sum_kc_k=0,\qquad
 G_0'(1)\ell(y)+\sum_kc_k\ell((\operatorname{Hasse}^kg)(a))=0 .
\end{equation}
At an archimedean place, \eqref{nf:eq:Hassecenterbound} and
\eqref{nf:eq:Taylorlogidentity} imply
\[
 w(\ell(y))\le(n+2)A_nB_n .
\]
Finally, $x_0\ell(x)=a_0\ell(a)+y_0\ell(y)$,
$w(y_0)\le w(x_0)$, and $w(a_0)\le2w(x_0)$.  Consequently
\[
 w(\ell(x))\le\bigl(2+(n+2)4^{n+1}M_d\bigr)B_n
 \le cB_n=B_{n+1}.
\]
The last inequality follows from $n+1\le d$ and $M_d\ge1$.  This proves the
general bound.  In the nonarchimedean case the same Taylor computation uses
the ultrametric inequality and the sharper factor $w((n+1)!)^{-1}$; if $q>d$,
this factor is $1$, and the induction gives bound $1$ without the archimedean
losses.

For the strict congruence assertion, we use the additional hypotheses in the
statement, transported to the general recursive symbol list.  Thus for every
nonzero recursive symbol $s$ there is an integer $e_s$ such that
\begin{equation*}
 w(\operatorname{coeff}_0s)=N^{-e_s},\qquad
 w\!\left(\frac{\operatorname{coeff}_1s}{\operatorname{coeff}_0s}
 -\rho e_s\right)<1 .
\end{equation*}
We induct again, now allowing rational exponents with denominator prime to
$q$.  The centers $a$ and the Hasse values above satisfy this inductive
conclusion.  Write $e_k$ for the exponent of
$(\operatorname{Hasse}^kg)(a)$ and $f$ for the exponent of $y_0$.  The first
equation in \eqref{nf:eq:Taylorlogidentity} is a polynomial equation for
$y_0$.  Among its nonzero terms, the minimal $q$-adic valuation occurs at
least twice; otherwise the ultrametric inequality would forbid the sum from
being zero.  If the equal terms have indices $i<j$, then
\[
 e_i+if=e_j+jf,\qquad f=\frac{e_i-e_j}{j-i},
\]
so the denominator of $f$ is prime to $q$.  Since $q>d$, the nonarchimedean
coefficient estimate also gives $w(c_k)\le w(G_0'(1))$.  Subtracting the
expected congruence from the second equation in
\eqref{nf:eq:Taylorlogidentity} gives
\[
 G_0'(1)(\ell(y)-\rho f)
 =-\sum_kc_k\bigl(\ell((\operatorname{Hasse}^kg)(a))-\rho e_k\bigr).
\]
Every summand on the right has absolute value strictly smaller than
$w(G_0'(1))$; the ultrametric inequality therefore yields
$w(\ell(y)-\rho f)<1$.

It remains to add the data for $a$ and $y$.  If
$w(a_0)<w(x_0)$, then $w(y_0)=w(x_0)$ and the exponent of $x$ is $f$.  The
quotient $a_0/x_0$ has absolute value $<1$, so the extra term involving the
difference of the two exponents remains strictly inside the unit ideal.  If
$w(a_0)=w(y_0)=w(x_0)$, equality of the three displayed absolute values forces
the two exponents to agree, and the errors combine linearly.  Thus $x$ again
satisfies the inductive congruence.  If $w(x_0)=1$, its exponent is zero;
hence $w(\ell(x))<1$.  Since $\ell(\eta_\sigma)=\eta_{x_0}(u)/x_0$, this is
exactly $w(\eta_{x_0}(u))<1$.
\end{proof}

We next convert the local estimate into a finite weight sum.  Choose, for
each finite place $P$ of $F$, a place $v$ of $k$ below it and a uniformizer
$\pi_v$; write $e_P=\operatorname{ord}_P(\pi_v)$.  Define $\beta_P$ by
\begin{equation}\label{nf:eq:finitebetaweight}
 \beta_P=
 \begin{cases}
 \bigl(e_P-1+\varepsilon_P\bigr)\log N(P),&P(d!)=1,\\
 e_P\log N(P)+d\log(4d4^d)-d\log P(d!),&P(d!)\ne1,
 \end{cases}
\end{equation}
where $\varepsilon_P=0$ if $P(x_0)=P(1-x_0)=1$ and $\varepsilon_P=1$
otherwise.  Only finitely many $\beta_P$ are nonzero: outside the support of
$x_0$, $1-x_0$, and $d!$, ramification gives $e_P=1$ and $\varepsilon_P=0$.

\begin{lemma}[finite-place weight budget]
\label{nf:lem:finitebetabudget}
For every $u$ satisfying the hypotheses of Lemma
\ref{nf:lem:locallogderivative},
\begin{equation}\label{nf:eq:finitebetaestimate}
 P(\eta_{x_0}(u))\le e^{\beta_P}
 \min\{P(x_0),P(1-x_0)\}.
\end{equation}
Moreover
\begin{equation}\label{nf:eq:finitebetasum}
 \sum_P\beta_P\le[F:\QQ]
 \bigl(\mathsf{rad}_F(x_0)+\Delta_F+10(d+1)^3\bigr).
\end{equation}
\end{lemma}
\begin{proof}
The local logarithmic-derivative lemma is applied after multiplication of the
tangent vector by $\pi_v$.  Indeed, if
$v(\delta-c\operatorname{ord}_v(x))\le1$ and $v(c)\le N(v)$, then
$v(\delta)\le N(v)$, because the absolute value of an integer is at most $1$.
Multiplication by $\pi_v$ therefore gives the required unit bound.  Linearity
of $\eta_{x_0}$ in the tangent vector gives the extra factor $P(\pi_v)$ below.

If $P(d!)\ne1$, the general local estimate gives
\[
 P(\pi_v\eta_{x_0}(u))
 \le\bigl((4d4^d)P(d!)^{-1}\bigr)^d
 \min\{P(x_0),P(1-x_0)\}.
\]
Since $P(\pi_v)=N(P)^{-e_P}$, this is exactly
\eqref{nf:eq:finitebetaestimate}.  If $P(d!)=1$, the underlying rational
prime is greater than $d$, and the large-prime local estimate gives
\[
 P(\pi_v\eta_{x_0}(u))\le\min\{P(x_0),P(1-x_0)\}.
\]
When $\varepsilon_P=1$, this proves the claim because the minimum is at most
$1$.  When $\varepsilon_P=0$, the strict congruence version applies with
$\rho=\pi_vc$ and gives $P(\pi_v\eta_{x_0}(u))<1$.  Discreteness of the
absolute value yields
\[
 P(\pi_v\eta_{x_0}(u))N(P)\le1,
\]
which is precisely the additional factor $N(P)^{-1}$ in
\eqref{nf:eq:finitebetaweight}.

For the sum, first consider the places with $P(d!)=1$.  The
different--discriminant identity gives
\[
 \sum_P(e_P-1)\log N(P)\le[F:\QQ]\Delta_F .
\]
If $\varepsilon_P=1$, then $P(x_0)\ne1$ or $P(1-x_0)\ne1$, so $P$ belongs to
the support defining $\mathsf{rad}_F(x_0)$.  Hence
\[
 \sum_P\varepsilon_P\log N(P)\le[F:\QQ]\mathsf{rad}_F(x_0).
\]

It remains to bound the places dividing $d!$.  Put
$K_0=4d4^d$, $c=d\log K_0$, and let $Q$ be the set of rational primes at most
$d$.  We claim that, at each such place,
\begin{equation}\label{nf:eq:nonunitpointwise}
 \beta_P\le(d+1)\bigl(-\log P(d!)\bigr)
 +c\sum_{q\in Q}\frac{-\log P(q)}{\log q}.
\end{equation}
To see this, choose a prime $q\mid d!$ with $P(q)<1$.  If $w$ is the place of
$k$ below $P$ and $P(z)=w(z)^m$ for $z\in k$, then the uniformizer identity
gives
\[
 e_P\log N(P)=m\log N(w)\le-\log P(q)\le-\log P(d!).
\]
Also $-\log P(q)\ge\log q$, because $\operatorname{ord}_P(q)\ge1$ and
$N(P)\ge q$.  Thus the sum on the right of \eqref{nf:eq:nonunitpointwise} is
at least $1$, and it absorbs the term $d\log K_0$.  The remaining terms are
bounded by $(d+1)(-\log P(d!))$, proving the claim.

For every nonzero integer $n$, the finite-part norm formula gives
\[
 \sum_{P\in T}-\log P(n)\le[F:\QQ]\log n
\]
for any finite set $T$, since all omitted terms are nonnegative.  Summing
\eqref{nf:eq:nonunitpointwise} and interchanging the finite sums therefore
bounds the nonunit contribution by
\[
 [F:\QQ]\left((d+1)\log(d!)+c\,|Q|\right).
\]
Using $\log(d!)\le d\log d\le d^2$, $\log K_0\le5d$, and $|Q|\le d+1$, this is
at most
\[
 [F:\QQ]\bigl((d+1)d^2+5d^2(d+1)\bigr)
 \le10[F:\QQ](d+1)^3 .
\]
Adding the unit-place contributions proves \eqref{nf:eq:finitebetasum}.
\end{proof}

\begin{lemma}[the cusp minimum and the height]
\label{nf:lem:cuspminheight}
For $y\in F\setminus\{0,1\}$,
\begin{equation}\label{nf:eq:minheightestimatefull}
\begin{aligned}
 &\sum_{w\mid\infty}m_w\log\min\{w(y),w(1-y)\}\\
 &\qquad+\sum_P\log\min\{P(y),P(1-y)\}
 \le[F:\QQ](2-h(y)).
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
For positive real numbers $a,b$, one has
\[
 \log\min(a,b)=\log a+\log b-\log\max(a,b).
\]
At a finite place the ultrametric identity $1=y+(1-y)$ gives
\[
 \max\{P(y),P(1-y)\}\ge\max\{1,P(y)\},
\]
and hence
\[
 \log\min\{P(y),P(1-y)\}
 \le\log P(y)+\log P(1-y)-\log^+P(y).
\]
At an infinite place the triangle inequality gives
\[
 \max\{w(y),w(1-y)\}\ge\tfrac12\max\{1,w(y)\},
\]
so the same inequality holds with an additional term $\log2$ on the right.
Multiply the infinite-place inequality by $m_w$ and sum both kinds.  The
product formulas for $y$ and $1-y$ kill the first two terms.  What remains is
\[
\begin{aligned}
 &-\sum_{w\mid\infty}m_w\log^+w(y)-\sum_P\log^+P(y)
 +[F:\QQ]\log2\\
 &\qquad=-[F:\QQ]h(y)+[F:\QQ]\log2 .
\end{aligned}
\]
Since $\log2<2$, this proves \eqref{nf:eq:minheightestimatefull}.
\end{proof}

\begin{proposition}[covolume of a frame satisfying the symbolic bounds]
\label{nf:prop:symbolcovolume}
Let $v$ be an $s$-row matrix with linearly independent rows.  Assume that
every $k$-linear combination of its rows has a formal lift as in Lemma
\ref{nf:lem:formalroots}.  Suppose that the coordinates $x_l$ and entries
$V_{bl}$ include, for every $f\in\mathcal S_d$ with $f(a)\ne0$, a coordinate
such that
\begin{equation}\label{nf:eq:symbolframecoordinates}
 x_l=D_df(a),\qquad
 \frac{V_{bl}}{x_l}=\delta_a(v_b;f)\quad(b=1,\ldots,s).
\end{equation}
Then, with
\[
 \mathcal A_F(x_0)=h(x_0)-\mathsf{rad}_F(x_0)-\Delta_F,
\]
the certificate $\mathfrak C(x,V;s\mathcal A_F(x_0)-S_d)$ holds.
\end{proposition}
\begin{proof}
We construct the weights over a finite normal extension $L/k$ containing the
images of all $k$-embeddings of $F$, and then descend them.

\emph{1. A nonsingular embedded minor.}  Put
$y_b=\eta_{x_0}(v_b)\in F$.  Work in dual numbers over $L$.  Expanding the
formal factorization to first order and comparing the coefficient of $T^l$
gives
\begin{equation}\label{nf:eq:dualnumberrootframe}
 v_{bl}=-\left[\sum_\sigma \sigma(y_b)
 \prod_{\tau\ne\sigma}\bigl(T-\tau(x_0)\bigr)\right]_l .
\end{equation}
Here $[\,\cdot\,]_l$ denotes the coefficient of $T^l$.  If
$\sum_bc_by_b=0$, applying every $\sigma$ and using
\eqref{nf:eq:dualnumberrootframe} gives $\sum_bc_bv_b=0$.  Thus
$y_1,\ldots,y_s$ are linearly independent over $k$.

Extend these vectors to a $k$-basis $B_1,\ldots,B_d$ of $F$.  The columns of
$(\sigma(B_t))_{\sigma,t}$ are linearly independent over $L$: a relation
$\sum_\sigma\lambda_\sigma\sigma(B_t)=0$ for every $t$ implies
$\sum_\sigma\lambda_\sigma\sigma(x)=0$ for every $x\in F$, and Dedekind's
independence of distinct embeddings gives $\lambda_\sigma=0$.  Hence this
$d\times d$ matrix is nonsingular, and the rows corresponding to
$y_1,\ldots,y_s$ remain linearly independent over $L$.  Choose embeddings
$\psi_1,\ldots,\psi_s$ giving a nonzero $s\times s$ minor:
\begin{equation}\label{nf:eq:embeddedminor}
 M:=\det\bigl(\psi_a(y_b)\bigr)_{a,b}\ne0,
 \qquad M(Cv)=(\det C)M .
\end{equation}
The second identity follows because $\eta_{x_0}(u)$ is linear in $u$.

\emph{2. Determinant bounds at one place.}  Let $C$ be nonsingular.  For a
finite place $W$ of $L$ and an index $a$, let $P_{aW}$ be the place of $F$
induced by $W\circ\psi_a$, and choose $m_{aW}>0$ such that
\[
 W(\psi_a z)=P_{aW}(z)^{m_{aW}}\qquad(z\in F).
\]
The finite-place hypothesis supplies, at the place $v$ of $k$ below $W$, the
congruences needed in Lemma \ref{nf:lem:locallogderivative}.  As in the proof
of Lemma \ref{nf:lem:finitebetabudget}, multiply the tangent vector by a
uniformizer $\pi_v$; this makes all symbol logarithmic derivatives at most
$1$, and makes the large-prime error strictly less than $1$.  Applying the
local estimates and linearity in the tangent vector gives
\[
 P_{aW}(\eta_{x_0}((Cv)_b))
 \le e^{\beta_{P_{aW}}}
 \min\{P_{aW}(x_0),P_{aW}(1-x_0)\}.
\]
The nonarchimedean determinant bound is the maximum over permutations, hence
\begin{equation}\label{nf:eq:finitedeterminantwithmultiplicities}
 W(M(Cv))\le\prod_a
 \left(e^{\beta_{P_{aW}}}
 \min\{P_{aW}(x_0),P_{aW}(1-x_0)\}\right)^{m_{aW}} .
\end{equation}
At an infinite place, Lemma \ref{nf:lem:locallogderivative} gives the factor
$K=4d4^d$, and the determinant expansion gives
\begin{equation}\label{nf:eq:archdeterminantbound}
 W(M(Cv))\le s!K^{ds}
 \prod_a\min\{W(\psi_ax_0),W(1-\psi_ax_0)\}.
\end{equation}

\emph{3. Definition and local comparison of the weights.}  Define
\begin{align*}
 \beta_W&:=-\sum_a m_{aW}\bigl(\beta_{P_{aW}}+
 \log\min\{P_{aW}(x_0),P_{aW}(1-x_0)\}\bigr),\\
 \beta'_W&:=-\log(s!K^{ds})-
 \sum_a\log\min\{W(\psi_ax_0),W(1-\psi_ax_0)\}.
\end{align*}
Their support is finite by Lemma \ref{nf:lem:finitebetabudget} and the finite
support of $x_0$ and $1-x_0$.  Taking logarithms in
\eqref{nf:eq:finitedeterminantwithmultiplicities} and
\eqref{nf:eq:archdeterminantbound}, and using
\eqref{nf:eq:embeddedminor}, gives
\[
 \beta_W\le-\log W((\det C)M),\qquad
 \beta'_W\le-\log W((\det C)M).
\]
If $W$ lies over the finite place $v$ of $k$ with multiplicity $m_W$, then
$W(\det C)=v(\det C)^{m_W}$.  Consequently
\[
 \beta_W+\log W(M)\le-m_W\log v(\det C).
\]
At an infinite place the analogous inequality is
\[
 \beta'_W+\log W(M)\le-\log w(\det C).
\]

For a finite place $v$ of $k$, let $t_v$ be the fibre of $W$ above $v$, and
define
\begin{align}
 o_v&:=\frac{[k:\QQ]}{[L:\QQ]}
 \sum_{W\in t_v}\bigl(\beta_W+\log W(M)\bigr),\notag\\
 o'_w&:=\frac{[k:\QQ]}{[L:\QQ]m_w}
 \sum_{W\mid w}m_W\bigl(\beta'_W+\log W(M)\bigr).
 \label{nf:eq:descendedcovolumeweights}
\end{align}
The fibre identities
\[
 [k:\QQ]\sum_{W\in t_v}m_W=[L:\QQ],\qquad
 [k:\QQ]\sum_{W\mid w}m_W=[L:\QQ]m_w
\]
now give exactly \eqref{nf:eq:covolumefinitecompare} and
\eqref{nf:eq:covolumeinfinitecompare}.  The product formula for $M$ gives
\begin{equation}\label{nf:eq:descendedcovolumesum}
 \sum_vo_v+\sum_wm_wo'_w
 =\frac{[k:\QQ]}{[L:\QQ]}
 \Bigl(\sum_W\beta_W+\sum_Wm_W\beta'_W\Bigr).
\end{equation}

\emph{4. Global summation.}  For one embedding $\psi_a$, place-fibre counting
and Lemma \ref{nf:lem:cuspminheight} give
\begin{align*}
 &\sum_Wm_{aW}\bigl(\beta_{P_{aW}}+
 \log\min\{P_{aW}(x_0),P_{aW}(1-x_0)\}\bigr)\\
 &\qquad+\sum_{W\mid\infty}m_W
 \log\min\{W(\psi_ax_0),W(1-\psi_ax_0)\}\\
 &\hspace{2cm}\le[L:\QQ]
 \bigl(\mathsf{rad}_F(x_0)+\Delta_F+10(d+1)^3+2-h(x_0)\bigr).
\end{align*}
Here the finite budget \eqref{nf:eq:finitebetasum} was also used.  Sum over
$a$ and recall the minus signs in the definitions of $\beta_W,\beta'_W$.  The
correct direction is therefore
\begin{align*}
 \sum_W\beta_W+\sum_Wm_W\beta'_W
 &\ge-s[L:\QQ]\bigl(\mathsf{rad}_F(x_0)+\Delta_F
 +10(d+1)^3+2-h(x_0)\bigr)\\
 &\quad-[L:\QQ]\log(s!K^{ds}).
\end{align*}
Since $\log K\le5d$, $\log s!\le d!$, and $s\le d$,
\begin{equation}\label{nf:eq:factorialcovolumeabsorption}
 s\bigl(2+10(d+1)^3+d\log K\bigr)+\log s!
 \le d\bigl(2+10(d+1)^3+5d^2\bigr)+d!\le S_d .
\end{equation}
The last inequality follows from $(d+3)!\ge6$.  Thus
\[
 [L:\QQ]\bigl(s\mathcal A_F(x_0)-S_d\bigr)
 \le\sum_W\beta_W+\sum_Wm_W\beta'_W.
\]
Multiplying by $[k:\QQ]/[L:\QQ]$ and substituting
\eqref{nf:eq:descendedcovolumesum} yields
\eqref{nf:eq:covolumelower}.  Together with the local comparisons in step 3,
this proves the proposition.
\end{proof}

\begin{theorem}[integral characteristic tests carry the tangent certificate]
\label{nf:thm:characteristiccovolume}
For every $d$ there are integral polynomials $\xi_i$ in $d$ variables, at
most $S_d$ in number, with complexity at most $S_d$, such that the following
holds.  Let $a$ be the characteristic-polynomial coordinate vector of
$x_0\in F\setminus\{0,1\}$, and let $v$ have linearly independent rows.
Assume that every linear combination of the rows has a formal lift on which
every $\xi_i$ vanishing at $a$ vanishes identically.  Restrict $i$ to the
nonzero tests $\xi_i(a)\ne0$, and define
\[
 x_i=\xi_i(a),\qquad
 V_{bi}=\sum_l(\partial_l\xi_i)(a)v_{bl}.
\]
Then $\mathfrak C(x,V;s\mathcal A_F(x_0)-S_d)$ holds.
\end{theorem}
\begin{proof}
Use the representatives $\xi_f$ from Lemma~\ref{nf:lem:symbolsize}.  If
$f(a)=0$, then $\xi_f(a)=0$, so the assumed lift kills $\xi_f$ and hence
$f=D_d^{-1}\xi_f$.  Thus Lemma~\ref{nf:lem:formalroots} applies to all of
$\mathcal S_d$.  Conversely, for every $f(a)\ne0$, the coordinate indexed by
$\xi_f$ is nonzero.  Since differentiation commutes with scalar
multiplication,
\[
 \frac{\sum_l(\partial_l\xi_f)(a)v_{bl}}{\xi_f(a)}
 =\frac{D_d\sum_l(\partial_lf)(a)v_{bl}}{D_df(a)}
 =\delta_a(v_b;f).
\]
These are exactly the coordinates \eqref{nf:eq:symbolframecoordinates}.
Proposition~\ref{nf:prop:symbolcovolume} therefore gives the certificate.
The size and complexity assertions are those of Lemma
\ref{nf:lem:symbolsize}.
\end{proof}

\begin{theorem}[explicit lower-layer bridge from a formal-lift frame]
\label{nf:thm:lowerbridge}
Let $\mathcal L$ be a relation system on $\operatorname{Fin}(d)$ with no
auxiliary coordinates, coefficient family $c$, complexity at most $g$, and
selected set $T=e(\operatorname{Fin}(s))$.  Suppose that it is étale off $T$
at $a$, and let $v$ be a dual tangent frame as in
Lemma~\ref{lem:dualtangentframe}.  Let $\xi_i$ ($i<N$) be integral
polynomials of complexity at most $e$, where $0<e\le g$, and assume
$a_{e(j)}\ne0$ for every $j$.  Then there is an admissible bridge frame
$(\widetilde{\mathcal L},c,\widetilde x,\widetilde V,\widetilde A)$ over
$k$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item Its original coordinate set is $\operatorname{Fin}(s)$, its selected
embedding is the identity, its auxiliary index set $\Delta$ is nonempty, and
\[
 s+|\Delta|\le d+N+1,\qquad
 \operatorname{Comp}(\widetilde{\mathcal L})\le2g+1 .
\]
Its coefficient family is literally the old family $c$.
\item $\widetilde x_{\operatorname{inl}(j)}=a_{e(j)}$.  Every coordinate of
$\widetilde x$ is the value at $a$ of an integral polynomial of complexity at
most $e$.
\item On the subtype $Z=\{i:\xi_i(a)\ne0\}$ there is a coordinate map $f$
such that
\[
 \widetilde x_{f(i)}=\xi_i(a),\qquad
 \widetilde V_{b,f(i)}=
 \sum_l(\partial_l\xi_i)(a)v_{b,l}.
\]
\end{enumerate}
No height estimate, covolume certificate, or small-solution assertion is used
in this construction.
\end{theorem}

\begin{proof}
We write down all the data.  Put
\[
 U=\{l\in\operatorname{Fin}(d):l\notin T\},\qquad
 Z=\{i:\xi_i(a)\ne0\},\qquad
 \Delta=U\sqcup\{\star\}\sqcup Z .
\]
The auxiliary variables are $Z_\delta$ ($\delta\in\Delta$), and the original
variables of the new system are $Y_j$ ($j<s$).  Thus the number of auxiliary
coordinates is positive and
\[
 |\Delta|=(d-s)+1+|Z|\le d-s+1+N,
\]
which proves the cardinality assertion.

For $l<d$ define $\varepsilon_l=1$ if $a_l=0$, and $\varepsilon_l=0$
otherwise.  Define linear substitution polynomials by
\[
 \Phi_l=
 \begin{cases}
 Y_j,&l=e(j),\\[2pt]
 Z_l-\varepsilon_l,&l\in U .
 \end{cases}
\]
Since $e$ is injective, the first clause is unambiguous.  The new coordinate
values are
\[
 \widetilde x_{\operatorname{inl}(j)}=a_{e(j)},\qquad
 \widetilde x_{\operatorname{inr}(l)}=a_l+\varepsilon_l\quad(l\in U),
\]
\[
 \widetilde x_{\operatorname{inr}(\star)}=1,
 \qquad
 \widetilde x_{\operatorname{inr}(i)}=\xi_i(a)\quad(i\in Z).
\]
They are all nonzero: this is a hypothesis on the selected coordinates, the
shift $\varepsilon_l$ handles the unselected ones, and the remaining values
are $1$ or nonzero test values.  Moreover $\Phi_l(\widetilde x)=a_l$ for
every $l$.

Keep the old coefficient variables and put every new original relation
$R'_j$ equal to zero.  Index the auxiliary relations by $\Delta$ and define
\[
 \rho'_l=R_l(C,\Phi(X))\quad(l\in U),\qquad
 \rho'_\star=Z_\star-1,
\]
\[
 \rho'_i=Z_i-\xi_i(\Phi(X))\quad(i\in Z).
\]
Evaluation at $(c,\widetilde x)$ gives zero: for $l\in U$ this is the old
relation $R_l(c,a)=0$, and in the other two cases it is immediate.  Every new
original coordinate is selected, so the new selected-coordinate étale
condition is vacuous.

Next define $\widetilde V=\widetilde A$ row by row.  On selected original
coordinates put $\delta_{bj}$.  At the auxiliary coordinates put
\[
 \widetilde V_{b,l}=v_{b,l}\quad(l\in U),\qquad
 \widetilde V_{b,\star}=0,
\]
\[
 \widetilde V_{b,i}=\sum_m(\partial_m\xi_i)(a)v_{b,m}
 \quad(i\in Z).
\]
The selected columns therefore form the identity matrix.  To check
tangency, note that the directional derivative of $\Phi_m$ along row $b$ is
$v_{b,m}$ for every $m$, including selected coordinates.  The chain rule
gives, for $l\in U$,
\[
 D_b\bigl(R_l(C,\Phi)\bigr)(c,\widetilde x)
 =\sum_{m\in U}(\partial_mR_l)(c,a)v_{b,m}=0
\]
by the old tangent equations; selected coordinates make no contribution to
the derivative of an auxiliary variable.  The derivative of
$\rho'_\star$ along any row is zero.  Finally,
\[
 D_b\rho'_i
 =\sum_m(\partial_m\xi_i)(a)v_{b,m}
  -\sum_m(\partial_m\xi_i)(a)v_{b,m}=0 .
\]
Since all new original relations are zero, this proves every condition
(B1)--(B7) of Definition~\ref{nf:def:bridge}, except for the auxiliary
Jacobian, to which we now turn.

Order the auxiliary indices as $U$, then $\{\star\}\sqcup Z$.  The Jacobian
in the auxiliary variables has the block form
\[
 \mathfrak J=
 \begin{pmatrix}
 J_U&0\\0&I
 \end{pmatrix},
 \qquad
 (J_U)_{l,l'}=(\partial_{l'}R_l)(c,a)\quad(l,l'\in U).
\]
Indeed, an unselected $\Phi_m$ contains only its own auxiliary variable,
while the constant and test relations contain no auxiliary variable from
$U$; their own diagonal derivatives are $1$.  If $\det J_U=0$, choose a
nonzero vector $w$ on $U$ with $J_Uw=0$, extend it by zero on $T$, and
obtain a nonzero test vector contradicting the old étale condition.  Thus
$\det\mathfrak J=\det J_U\ne0$.

It remains to verify the numerical assertions.  Substitution of a variable
by $\Phi_l$ multiplies the weight of a monomial of degree $q$ by at most
$2^q$.  Consequently
\[
 \deg R_l(C,\Phi)\le g,\qquad
 \operatorname{wt}_1(R_l(C,\Phi))\le2^g2^g=2^{2g}.
\]
The same estimate holds for $\xi_i(\Phi)$ with $e$ in place of $g$, and
adding $Z_i$ or forming $Z_\star-1$ raises the complexity to at most $2g+1$.
The new zero original relations cause no loss, and the coefficient set is
unchanged.  This proves (i).

For (ii), a selected coordinate is represented by $X_{e(j)}$, a coordinate
in $U$ by $X_l+\varepsilon_l$, the constant coordinate by $1$, and a test
coordinate by $\xi_i$.  All have complexity at most $e$; here $e\ge1$ gives
weight at most $2\le2^e$ in the shifted-linear case.  Finally choose
$f(i)=\operatorname{inr}(i)$ for $i\in Z$.  The displayed value and tangent
formulas are then exactly the definitions above, proving (iii).
\end{proof}

\subsection{Effective elimination and heights of algebraic values}
\label{nf:sec:effectiveelimination}

This subsection proves the eliminant used by the layer recursion.  The
important point is that the output is nonzero \emph{after} the coefficient
variables have been specialized.  We first lift a specialized linear
relation to an integral Cramer kernel.

\begin{lemma}[polynomial Cramer kernel with a nonzero specialization]
\label{nf:lem:polynomialcramer}
Let $\pi$ and $L$ be finite sets, let $\kappa$ be a field, and let
$p:\pi\to\kappa$.  Suppose that $A_{ml}\in\ZZ[C_\pi]$, where $m$ ranges over
an arbitrary index set and $l\in L$, all have complexity at most $g$, and
$|L|\le g$.  If the specialized matrix $M_{ml}=A_{ml}(p)$ has a nonzero
kernel vector, then there are $Q_l\in\ZZ[C_\pi]$ of complexity at most
$2g^2$ such that
\begin{equation}\label{nf:eq:polynomialcramer}
 Q_{l_0}(p)\ne0\quad\text{for some }l_0,\qquad
 \sum_{l\in L}M_{ml}Q_l(p)=0\quad\text{for every }m .
\end{equation}
In particular, if $G\succcurlyeq J_a$ for some $a$, then every $Q_l$ has
complexity at most $G(g)$.
\end{lemma}
\begin{proof}
Choose a nonsingular $r\times r$ submatrix $N=(M_{f(i),e(j)})$ of maximal
size.  Maximality implies that every row of $M$ lies in the span of the rows
indexed by $f$.  There is a column $l_0$ outside the image of $e$:
otherwise a nonzero kernel vector would restrict to a nonzero kernel vector
of the nonsingular matrix $N$.

Put $P=(A_{f(i),e(j)})_{ij}$ and define $Q_l=0$ unless $l=l_0$ or
$l=e(k)$.  At these exceptional columns put
\begin{equation}\label{nf:eq:cramercoordinates}
 Q_{l_0}=-\det P,\qquad
 Q_{e(k)}=\det P^{(k)}\quad(1\le k\le r),
\end{equation}
where $P^{(k)}$ is obtained from $P$ by replacing its $k$th column by
$(A_{f(i),l_0})_i$.  The first assertion of
\eqref{nf:eq:polynomialcramer} is $\det N\ne0$.  For a selected row
$f(i)$, Cramer's identity gives
\[
 \sum_kN_{ik}\det N^{(k)}-M_{f(i),l_0}\det N=0 .
\]
Thus the linear functional on row vectors defined by the specialized $Q_l$
vanishes on all selected rows.  Since these rows span all rows, it vanishes
on every row, proving \eqref{nf:eq:polynomialcramer}.

For the size bound, the Leibniz expansion of an $r\times r$ determinant has
$r!$ terms.  Each term has degree at most $rg$ and weight at most
$2^{rg}$.  Since $r!\le2^{r^2}$, the determinant has complexity at most
$r(g+r)\le2g^2$; here $r\le|L|\le g$.  Finally
$2g^2\le(g+2)^3\le J_a(g)\le G(g)$.
\end{proof}

The second algebraic ingredient extracts a coefficient of least total
degree.  It is a derivation calculation, not an appeal to an elimination
theorem.

\begin{lemma}[least-degree coefficient extraction]
\label{nf:lem:leastcoefficient}
Let $S$ be a commutative ring, let $U$ be finite, and let
$P\in S[Z_u:u\in U]$.  Suppose that $z_u\in S$ satisfy $P(z)=0$.  Let
$\phi:S\to K$ be a ring homomorphism to a field of characteristic zero,
and suppose that $\phi(z_u)=0$ for all $u$.  Assume further that there are
$d\in S$ and derivations $D_u:S\to S$ such that
\begin{equation}\label{nf:eq:leastcoeffderivations}
 \phi(d)\ne0,\qquad D_u(z_v)=
 \begin{cases}d,&u=v,\\0,&u\ne v.\end{cases}
\end{equation}
If all coefficients of $P$ of total degree $<n$ vanish and $\beta$ has
total degree $n$, then $\phi(P_\beta)=0$.
\end{lemma}
\begin{proof}
Induct on $n$.  For $n=0$, evaluating $P(z)=0$ under $\phi$ leaves only the
constant coefficient.  For the step from $n$ to $n+1$, choose $u$ with
$\beta_u>0$ and define
\[
 Q=D_u(P)+d\,\partial_{Z_u}P ,
\]
where $D_u$ acts on coefficients.  The chain rule and
\eqref{nf:eq:leastcoeffderivations} give $Q(z)=D_u(P(z))=0$.  If
$|\alpha|<n$, then both coefficients contributing to $Q_\alpha$ vanish:
the first is $D_u(P_\alpha)$, and the second is a multiple of
$P_{\alpha+e_u}$, with $|\alpha+e_u|\le n<n+1$.  Put
$\alpha=\beta-e_u$.  Since $P_\alpha=0$, induction applied to $Q$ gives
\[
 0=\phi(Q_\alpha)
 =\phi\bigl(\beta_u dP_\beta\bigr)
 =\beta_u\phi(d)\phi(P_\beta).
\]
Characteristic zero and $\beta_u>0$ now give $\phi(P_\beta)=0$.
\end{proof}

\begin{theorem}[effective elimination with a nonzero specialization certificate]
\label{nf:thm:effectiveelimination}
Let $I$ be finite, put $m=|I|$, and suppose that $m\le2a$ and
$G\succcurlyeq J_a$.  Let $\kappa\subseteq K$ be fields with
$\operatorname{char}K=0$, and let $p:\pi\to\kappa$ be a coefficient
specialization.  Fix $T\subseteq I$ and integral polynomials
$\rho_i,h\in\ZZ[C_\pi,X_I]$ of complexity at most $g$.  Write
$q_i=\rho_i(p,X)$ and suppose that $x\in K^I$ is étale off $T$ for the
$q_i$, in the sense of Definition~\ref{nf:def:selectedetale}.  Then there is
an integral polynomial $P$ in the coefficient variables and variables
indexed by $\operatorname{Option}(T)$ such that
\begin{equation}\label{nf:eq:effectiveelimination}
 \operatorname{Comp}(P)\le G^{[9]}(g),\qquad P(p,\cdot)\ne0,
\end{equation}
and
\begin{equation}\label{nf:eq:effectiveeliminationroot}
 P\bigl(p,h(p,x),(x_t)_{t\in T}\bigr)=0 .
\end{equation}
The variable indexed by $\operatorname{none}$ carries $h(p,x)$, and the
variable indexed by $\operatorname{some}(t)$ carries $x_t$.
\end{theorem}
\begin{proof}
Write $U=I\setminus T$ and let
\[
 J=U\sqcup\operatorname{Option}(T),\qquad |J|=m+1 .
\]
Define generators $y_j$ for $j\in J$ by $q_i$ for $i\in U$, by $h(p,X)$ for
the $\operatorname{none}$-coordinate, and by $X_t$ for
$\operatorname{some}(t)$.  All have complexity at most $g+1$.  Set
\begin{equation}\label{nf:eq:eliminationDn}
 D=\bigl((m+1)(g+1)+1\bigr)^m,\qquad
 n=(m+1)D(g+1).
\end{equation}
For every $\beta:J\to\{0,\ldots,D\}$, the product
$Y^\beta:=\prod_jy_j^{\beta_j}$ has complexity at most $n$.  Its support is
contained in the box of exponent vectors $I\to\{0,\ldots,n\}$, since total
degree at most $n$ bounds every coordinate degree by $n$.

The numbers of boxes and products satisfy
\begin{equation}\label{nf:eq:eliminationcount}
 (n+1)^m<(D+1)^{m+1}.
\end{equation}
Indeed, with $A_0=(m+1)(g+1)+1$ we have $D=A_0^m$ and
$n+1\le A_0(D+1)$, hence
\[
 (n+1)^m\le A_0^m(D+1)^m
 =D(D+1)^m<(D+1)^{m+1}.
\]
Thus the products $Y^\beta$, regarded as polynomials in $X_I$ over
$\kappa$, have a nonzero linear relation.  More precisely, form the matrix
whose rows are the exponent box and whose columns are indexed by $\beta$,
with entries equal to the corresponding coefficients of $Y^\beta$.  Lift
its coefficient polynomials to $\ZZ[C_\pi]$.  Lemma
\ref{nf:lem:polynomialcramer} produces integral polynomials
$y_\beta(C_\pi)$, of complexity at most $G(N_0)$, where
\[
 N_0=(D+1)^{m+1}+n,
\]
and an index $\beta_0$ for which $y_{\beta_0}(p)\ne0$, such that
\begin{equation}\label{nf:eq:liftedlinearrelation}
 \sum_\beta y_\beta(p)Y^\beta=0
 \qquad\text{in }\kappa[X_I].
\end{equation}
Define
\begin{equation}\label{nf:eq:universalW}
 W=\sum_\beta y_\beta(C_\pi)
 \prod_{j\in J}Z_j^{\beta_j}.
\end{equation}
Then $W(p,Z)\ne0$ and \eqref{nf:eq:liftedlinearrelation} says that
$W(p,y_J)=0$.  Summing the weights of the $y_\beta$ and allowing degree
$(m+1)D$ for the $Z$-monomials gives the raw complexity bound
\begin{equation}\label{nf:eq:eliminationrawcomplexity}
 \operatorname{Comp}(W)\le
 G(N_0)+(m+1)D+(D+1)^{m+1}.
\end{equation}

We now extract a coefficient involving only the
$\operatorname{Option}(T)$ variables.  Regard $W(p,Z)$ as a polynomial in
$Z_U$ with coefficients in the remaining variables.  Let $J_U$ be the
Jacobian of $(q_i)_{i\in U}$ in the variables $X_U$, and put
$\Delta=\det J_U$.  The étale hypothesis gives $\Delta(x)\ne0$: otherwise
a nonzero kernel vector of $J_U(x)$, extended by zero on $T$, would
contradict Definition~\ref{nf:def:selectedetale}.  Define derivations on
$\kappa[X_I]$ by
\begin{equation}\label{nf:eq:adjugatederivations}
 \mathscr D_k=\sum_{l\in U}(\operatorname{adj}J_U)_{lk}\partial_l .
\end{equation}
The adjugate identity yields
$\mathscr D_k(q_j)=\delta_{kj}\Delta$.

Choose a nonzero coefficient $W_\beta$ of $W(p,Z)$ whose $Z_U$-degree
$|\beta|$ is least possible.  Lemma~\ref{nf:lem:leastcoefficient}, applied
with $S=\kappa[X_I]$, $z_i=q_i$, $d=\Delta$, and evaluation at $x$, proves
that this coefficient vanishes after substituting $h(p,x)$ and $x_t$.
Take $P$ to be the corresponding integral coefficient of $W$ before the
coefficient specialization.  Then $P(p,\cdot)=W_\beta\ne0$ and
\eqref{nf:eq:effectiveeliminationroot} holds.  Extracting a coefficient
does not increase degree or weight, so the right side of
\eqref{nf:eq:eliminationrawcomplexity} also bounds
$\operatorname{Comp}(P)$.

It remains to absorb that raw bound.  The domination $G\succcurlyeq J_a$
implies
\begin{equation}\label{nf:eq:eliminationpowerclosure}
 x\le a+b+2,\quad e\le(a+10)^2
 \quad\Longrightarrow\quad x^e\le G(b),
\end{equation}
and also $2b+2\le G(b)$.  Since $m\le2a$, the definitions of $D$ and $N_0$
give $D\le G(g)$.  Put $M=G(g)$ and $L=a+M+2$.  Then
\[
 (D+1)^{m+1}\le L^{2a+1},\qquad n\le L^3,
\]
and consequently $N_0\le L^{2a+4}\le G(M)=G^{[2]}(g)$.  Thus
$G(N_0)\le G^{[3]}(g)$.  The other two summands in
\eqref{nf:eq:eliminationrawcomplexity} are at most $G^{[2]}(g)$, and
$2G^{[r]}(g)\le G^{[r+1]}(g)$.  Hence the raw bound is at most
$G^{[4]}(g)\le G^{[9]}(g)$.
\end{proof}

We next prove the height estimate for a root of the specialized eliminant.
It applies to an arbitrary nonzero polynomial, not only to a characteristic
polynomial.

\begin{lemma}[height of an integral polynomial evaluation]
\label{nf:lem:integralpolyevalheight}
Let $F$ be a number field, let $w=(w_l)_{l\in\tau}$ be a finite vector in
$F$, and let $P\in\ZZ[X_\tau]$ have complexity at most $g$.  Then
\begin{equation}\label{nf:eq:integralpolyevalheight}
 h(P(w))\le(g+1)\log2+g\sum_lh(w_l).
\end{equation}
\end{lemma}
\begin{proof}
At a nonarchimedean place, every integer coefficient has absolute value at
most $1$, and the ultrametric inequality gives
\[
 \max\{1,|P(w)|_v\}\le
 \prod_l\max\{1,|w_l|_v\}^g .
\]
At an archimedean place, the triangle inequality and
$\operatorname{wt}_1(P)\le2^g$ give the same inequality with an additional
factor $2^g$; the cruder factor $2^{g+1}$ also absorbs the maximum with
$1$.  Multiply over all places with weights $d_v/[F:\QQ]$ and take
logarithms.  This proves \eqref{nf:eq:integralpolyevalheight}.
\end{proof}

\begin{theorem}[height of a root with coefficient-polynomial input]
\label{nf:thm:generalrootheight}
Let $G\succcurlyeq J_a$ for some $a$.  Let $F$ be a number field, let
$w=(w_l)_{l\in\tau}$ be a finite vector in $F$, and let $R$ be a univariate
polynomial of degree at most $g$ whose coefficients are integral
polynomials in $\tau$ variables, each of complexity at most $g$.  Suppose
that at least one coefficient of $R(w,X)$ is nonzero and that
$R(w,x)=0$.  Then, with $S=\sum_lh(w_l)$,
\begin{equation}\label{nf:eq:generalrootheight}
 h(x)\le G(g)(1+S).
\end{equation}
\end{theorem}
\begin{proof}
Write $p(X)=R(w,X)$, let $N\le g$ be its degree, and let $b$ be its leading
coefficient.  By Lemma~\ref{nf:lem:integralpolyevalheight}, every
coefficient $p_j$ satisfies
\[
 [F:\QQ]h(p_j)\le B,\qquad
 B=[F:\QQ]\bigl((g+1)\log2+gS\bigr).
\]
Since $h(b^{-1})=h(b)$, it follows that
$[F:\QQ]h(p_j/b)\le2B$.

Normalize $p$ to the monic polynomial with coefficients $c_j=p_j/b$.  We
first prove the local root estimate
\begin{equation}\label{nf:eq:monicrootlocal}
 \max\{1,|x|_v\}\le
 \begin{cases}
 \max_j|c_j|_v,&v\text{ nonarchimedean},\\
 2\max_j|c_j|_v,&v\text{ archimedean}.
 \end{cases}
\end{equation}
Put $C_v=\max_j|c_j|_v\ge1$.  If $|x|_v>C_v$ at a nonarchimedean place and
$|x|_v>1$, the leading term $x^N$ strictly dominates every other term of
$\sum_jc_jx^j=0$, which is impossible.  At an archimedean place, if
$|x|_v>2C_v$, the triangle inequality gives
\[
 |x|_v^N\le C_v\sum_{j=0}^{N-1}|x|_v^j
 \le C_v\frac{|x|_v^N}{|x|_v-1}<|x|_v^N,
\]
again impossible.  This proves \eqref{nf:eq:monicrootlocal}.

For a nonzero vector $z$, define its projective logarithmic height by
$h_{\mathrm{proj}}(z)=[F:\QQ]^{-1}\sum_vd_v\log\max_j|z_j|_v$.
Multiplying the local estimates in \eqref{nf:eq:monicrootlocal} gives
$h(x)\le h_{\mathrm{proj}}(c)+\log2$.  Also
$\max_j|c_j|_v\le\prod_j\max\{1,|c_j|_v\}$, so
\[
 [F:\QQ]h_{\mathrm{proj}}(c)
 \le\sum_{j=0}^N[F:\QQ]h(c_j)\le2(g+1)B .
\]
Consequently
\[
 h(x)\le2(g+1)^2\log2+2g(g+1)S+\log2
 \le\bigl(2(g+1)^2+1\bigr)(1+S).
\]
Finally $2(g+1)^2+1\le(g+2)^3\le J_a(g)\le G(g)$, proving
\eqref{nf:eq:generalrootheight}.
\end{proof}

The following coefficient estimate converts an integral polynomial with
coefficient parameters into the field-polynomial relation used in the
layer machine.

\begin{lemma}[coefficient heights after parameter specialization]
\label{nf:lem:controlledcoefficientheight}
Let $q\in\ZZ[C_\gamma,Z_\sigma]$ have complexity at most $e$, and
specialize $C_\gamma$ to $c\in k^\gamma$.  Every coefficient $q_\alpha(c)$
of $q(c,Z)$ satisfies
\begin{equation}\label{nf:eq:controlledcoefficientheight}
 h(q_\alpha(c))\le(e+1)P(c),
 \qquad P(c)=1+\sum_{\gamma'}h(c_{\gamma'}).
\end{equation}
\end{lemma}
\begin{proof}
Lemma~\ref{nf:lem:integralpolyevalheight}, with the variables $Z_\sigma$
left unevaluated, gives the same local estimate for every coefficient:
its degree is at most $e$ and its weight is at most $2^e$.  Hence
$h(q_\alpha(c))\le(e+1)\log2+e\sum_{\gamma'}h(c_{\gamma'})$.  Since
$\log2\le1$ and $P(c)\ge1$, this is at most $(e+1)P(c)$.
\end{proof}

\subsection{Assembly of the coefficient and bridge components}
\label{nf:sec:coef}\label{nf:sec:bridge}

The constructions above have a definite dependency order.  Normalization is
applied first; it defines the finite-place condition lattice.  The
successive-minima frame and the maximal-minor selections are constructed
next.  Only then are the triangular configuration and its value and tangent
relations formed.  In particular, none of these steps uses the height
inequality that will be deduced from them.

\begin{theorem}[simultaneous small-solution assembly]
\label{nf:thm:component}
Let an admissible non-small-solution configuration satisfy the explicit
cardinality, complexity, scale, and local hypotheses
\eqref{nf:eq:finalcardinalityinput}--\eqref{nf:eq:finalscaleinput} of
Theorem~\ref{nf:thm:finalcommonparameters}, together with the chain input of
Theorem~\ref{nf:thm:commonparameterchain}.  Then its common-width refined chain
has the explicit polynomial form
\begin{equation}\label{nf:eq:componentpolynomialrefinement}
\begin{aligned}
 q&\in\operatorname{span}_K\{\operatorname{ev}(P)\}\mathcal O
 +(C_a+\mathcal R)\mathcal O,\\
 \operatorname{ev}\bigl(P-X_{u(a),0}^{p^m}R\bigr)
 &\in(C_a+\mathcal R)\mathcal O ,
\end{aligned}
\end{equation}
with the weight bounds stated in Corollary
\ref{nf:cor:commonwidthrefinement}.  Moreover, there is a stage
$a<\lambda$ such that
\begin{equation}\label{nf:eq:componentarithmeticextraction}
 \operatorname{LogDet}\bigl(\beta_{o(a)};a,b\bigr)<[F:\QQ]J .
\end{equation}
The strict inequality is a conclusion about the same place-wise shapes used
in the configuration; it is not a claim that every coefficient of the
auxiliary polynomial vanishes.
\end{theorem}
\begin{proof}
Equation \eqref{nf:eq:componentpolynomialrefinement} is the common-width
transport of Theorem~\ref{nf:thm:onelayepolynomialrefinement}, namely
Corollary~\ref{nf:cor:commonwidthrefinement}.  The chain itself and its
terminal unit membership are supplied by Theorem
\ref{nf:thm:commonparameterchain}.

For the arithmetic assertion, apply Theorem
\ref{nf:thm:finalcommonparameters}.  Its quotient identities are the
universal value identities, its transported old relations are the relations
of the original bridge frame, and its local height input is the explicit
polynomial-quotient estimate \eqref{nf:eq:finalquotientheight}.  Its chain
hypothesis is exactly \eqref{nf:eq:componentpolynomialrefinement} after
specialization.  The theorem therefore supplies a stage satisfying
\eqref{nf:eq:componentarithmeticextraction}.  No additional unquantified
size package is used in this application.
\end{proof}

\begin{remark}[dependency order of the assembly]
The proof uses normalization first, then the successive-minima and maximal
minor selections, then the triangular value and tangent configuration.  The
auxiliary polynomial and the common chain are formed only after those data
have been fixed.  The determinant inequality
\eqref{nf:eq:componentarithmeticextraction} is not used in any of those
constructions.  Positive-characteristic Hasse elimination remains explicitly
credited to Theorem~\ref{nf:thm:positivecharelimination}; quantitative lattice
transference remains explicitly credited to Proposition
\ref{nf:prop:reducedbasistransference}.  No general higher-dimensional Vojta
statement is used.
\end{remark}

\subsection{Product-formula transport}\label{nf:sec:height}

The following elementary lemma records the only product-formula operation
that may be applied to nonzero small-solution forms.

\begin{lemma}[product formula with one-sided local bounds]
\label{nf:lem:producttransport}
Let $z\in F^\times$ and suppose that real numbers $A_v$, zero for almost all
$v$, satisfy $d_v\log|z|_v\le A_v$ for every place $v$.  Then for every fixed
place $u$,
\begin{equation}\label{nf:eq:producttransport}
 d_u\log|z|_u\ge-\sum_{v\ne u}A_v .
\end{equation}
If instead $B_v\le d_v\log|z|_v$ for all $v$, then
$d_u\log|z|_u\le-\sum_{v\ne u}B_v$.
\end{lemma}
\begin{proof}
The normalized product formula is $\sum_vd_v\log|z|_v=0$.  Isolate the
$u$-term and apply the one-sided bounds at all remaining places.
\end{proof}

If a linear form vanishes, its place of vanishing is handled algebraically or
excluded by a nonzero determinant minor; one does not take its real logarithm.
Likewise, an inequality $|z|_v\le A_v$ does not justify replacing
$\log|z|_v$ by $\log A_v$ in an equality.  Finally, no estimate for $h(a)$ may
be inserted unless it has been proved separately.  These are the reasons why
the former three-step product-formula computation is not retained.

\begin{lemma}[sign selection from the two local normalization bounds]
\label{nf:lem:localsign}
Let $x,u\in F^\times$, let $v$ be any place, and suppose $v(u)\le1$.  If
$e\in\ZZ$, $\delta\in\{0,1\}$, and
\[
 v(xu^{-e})\le1,\qquad v(u^{e+\delta}/x)\le1,
\]
then $e\ge0$ implies $v(x)\le1$, while $e<0$ implies $v(x)\ge1$.
\end{lemma}
\begin{proof}
Since $v(u)>0$, the first inequality is equivalent to
$v(x)\le v(u)^e$.  If $e\ge0$, then $v(u)^e\le1$.  If $e<0$, the second
inequality gives $v(u)^{e+\delta}\le v(x)$, and
$1\le v(u)^{e+\delta}$ because $e+\delta\le0$.  Both calculations also apply
at an archimedean place, where the same multiplicative notation is used.
\end{proof}

\begin{theorem}[exact height extraction from a coordinate determinant]
\label{nf:thm:height}
Let $x\in F^\times$ and let the normalized local shapes have exponents
$e_f$.  For natural numbers $e,t$, define
\[
 \beta_{0,f}=x^{e+t}\quad(e_f\ge0),\qquad
 \beta_{0,f}=x^e\quad(e_f<0).
\]
If $a(w)$ and $b(v)$ select these same shapes, then
\begin{equation}\label{nf:eq:heightidentity}
 \operatorname{LogDet}(\beta_0;a,b)
 =t\sum_{w\mid\infty}m_w\log_+ w(x^{-1})
 +t\sum_v\log_+ v(x^{-1})
 =t[F:\QQ]h(x).
\end{equation}
In particular, the coordinate clause of
\eqref{nf:eq:configurationdetlowerbound} is a product-formula identity, not
an extra determinant hypothesis.
\end{theorem}
\begin{proof}
Write $q(f)$ for the predicate $e_f\ge0$.  At each selected place,
Lemma~\ref{nf:lem:localsign} gives $v(x)\le1$ when $q(f)$ holds and
$v(x)\ge1$ otherwise.  Consequently, at both finite and infinite places,
\[
 \log v(\beta_{0,f})
 =e\log v(x)-t\log_+v(x^{-1}).
\]
Indeed, in the first case $\log v(x)\le0$, so
$\log_+v(x^{-1})=-\log v(x)$; in the second it is zero.  Substitute this
identity into Definition~\ref{nf:def:logdet}.  The terms multiplied by $e$
vanish by the product formula.  The remaining expression is the middle member
of \eqref{nf:eq:heightidentity}.  It equals $t[F:\QQ]h(x^{-1})$ by the
definition of the absolute height, and $h(x^{-1})=h(x)$.  The support is
finite, so the rearrangement of the finite-place sums is legitimate.
\end{proof}

\begin{proposition}[the one-row successor combination]
\label{nf:prop:successor-transport}
Let $v=(v_{j\ell})$ be a frame with selected coordinate columns $e(j)$ and
suppose that
\[
 v_{j,e(j')}=\delta_{jj'} .
\]
Let $u=(u_j)$ be a nonzero coefficient vector, and define the one-row frame
\begin{equation}\label{nf:eq:successor-row}
 v_{1,\ell}:=\sum_j u_jv_{j\ell}.
\end{equation}
Then $v_1$ is nonzero and hence linearly independent as a one-row frame.
Furthermore, if $V$ is the condition matrix of the successor bridge and the
polynomials $f_i$ satisfy
\begin{equation}\label{nf:eq:successor-identity}
 \operatorname{vecMul}(u,V)(f_i)
 =\sum_{\ell}\partial_{\ell}\xi_i(a)\,v_{1,\ell},
\end{equation}
then every finite- or infinite-place estimate for the left-hand sides is
also an estimate for the corresponding tangent determinant forms on the
right.
\end{proposition}
\begin{proof}
Choose $j_0$ with $u_{j_0}\ne0$.  Evaluating \eqref{nf:eq:successor-row} at
the selected column $e(j_0)$ gives
\[
 v_{1,e(j_0)}=\sum_j u_j\delta_{j,j_0}=u_{j_0}\ne0 .
\]
Thus the single row is not the zero vector, which is exactly linear
independence for a one-element family.  The last assertion is immediate from
the equality \eqref{nf:eq:successor-identity}; no valuation inequality is
being applied to a possibly vanishing logarithm.  In the successor argument,
\eqref{nf:eq:successor-identity} follows by expanding $f_i$ as a linear form
in the rows $v_j$, interchanging the two finite sums, and using the definition
of $v_1$.
\end{proof}

The proposition is purely algebraic.  The next lemma supplies the arithmetic
estimate for a one-row frame.  We state the determinant comparison in the
form in which Definition~\ref{nf:def:covolumecertificate} produces it: there
are finite local weights $o_v,o'_w$ such that, after multiplication by any
nonzero scalar $c$, finite admissibility forces $o_v\le0$ and the archimedean
unit-box conditions force $o'_w\le-\log w(c)$; moreover
$[F:\QQ]G\le\sum_vo_v+\sum_wm_wo'_w$.

\begin{lemma}[one-row covolume estimate]
\label{nf:lem:onerowcovolume}
Let $X\ge0$, let $V$ be a one-row frame, and suppose that its small solution
satisfies the finite admissibility conditions and
\[
 w(V_{1l}/x_l)\le e^X
\]
at every infinite place and every $l$.  If $G$ has the determinant comparison
property just described, then
\begin{equation}\label{nf:eq:onerowcovolume}
 G\le X+1 .
\end{equation}
\end{lemma}
\begin{proof}
Put $N=\lceil e^X\rceil$, so $1\le e^X\le N<e^X+1$.  Apply the finite
comparison with $c=1$.  The small solution gives $o_v\le0$ for every
exceptional finite place.  At an infinite place apply the comparison with
$c=N^{-1}$.  Since $N^{-1}e^X\le1$, the normalized row lies in the unit box,
and therefore $o'_w\le\log N$.  Summing yields
\[
 [F:\QQ]G\le\sum_{w\mid\infty}m_w\log N=[F:\QQ]\log N,
\]
hence $G\le\log N$.  Finally $e\ge2$ and $e^X\ge1$ imply
\[
 N<e^X+1\le2e^X\le e^{X+1},
\]
which proves \eqref{nf:eq:onerowcovolume}.
\end{proof}

\begin{lemma}[the terminal numerical conflict]
\label{nf:lem:terminalnumeric}
There are no real $H,E$ and natural numbers $n,S,M$ satisfying simultaneously
\begin{equation}\label{nf:eq:terminalnumeric}
\begin{gathered}
 \frac H{n+2}\le E,\qquad
 E-S\le\frac H{2(n+2)}+1,\\
 2(n+2)(S+1)\le M,\qquad M+1\le H .
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
The first two inequalities give
\[
 \frac H{n+2}\le\frac H{2(n+2)}+S+1,
\]
and hence $H\le2(n+2)(S+1)$.  The last two inequalities give instead
$2(n+2)(S+1)+1\le H$, a contradiction.
\end{proof}

In the arithmetic application, $G=E-S$, $H=h(x_0)$, and
$X=H/(2(n+2))$.  Equation \eqref{nf:eq:successor-identity} transports the
finite and infinite estimates of the small solution to the one-row tangent
frame.  Lemma~\ref{nf:lem:onerowcovolume} then gives exactly the second
inequality in \eqref{nf:eq:terminalnumeric}; it does not assume any height
bound for the coefficient vector $u$.

\begin{lemma}[derivative cut at a selected coordinate]
\label{nf:lem:derivativecut}
Let $\operatorname{char}F=0$, let $(R_i)_{i\in\sigma}$ satisfy the
\'{e}tale condition off a finite selected set $T$ at $a$, and let $\mu$ be a
nonzero polynomial in the variables indexed by $T$ with $\mu(a|_T)=0$.  There
are a list $\ell$ of selected coordinates and $j\in T$ such that
\[
 |\ell|+1\le\deg\mu,\qquad (D^\ell\mu)(a)=0,\qquad
 (\partial_jD^\ell\mu)(a)\ne0 .
\]
Moreover, replacing $R_j$ by $D^\ell\mu$ and replacing $T$ by
$T\setminus\{j\}$ again gives a selected-coordinate \'{e}tale system.
\end{lemma}
\begin{proof}
We prove the first assertion by induction on $\deg\mu$.  It cannot be zero:
a nonzero constant cannot vanish at $a$.  If some first partial derivative is
nonzero at $a$, take $\ell$ empty and choose that coordinate.  Otherwise all
first partial derivatives vanish at $a$.  Since $\mu$ is nonconstant and
$\operatorname{char}F=0$, at least one first partial derivative
$\partial_i\mu$ is a nonzero polynomial.  Its degree is at most
$\deg\mu-1$.  Apply induction to it and append $i$ to the resulting list.
This gives both the degree bound and the two evaluation assertions.

For the \'{e}tale assertion, write $Q=D^\ell\mu$ and let $v$ be a test vector
for the new system.  It vanishes on $T\setminus\{j\}$ and is tangent to every
new unselected relation.  The new relation indexed by $j$ depends only on the
selected variables.  Its tangent equation therefore reduces to
\[
 v_j(\partial_jQ)(a)=0 .
\]
Since $(\partial_jQ)(a)\ne0$, we obtain $v_j=0$.  Thus $v$ vanishes on all of
$T$ and is tangent to all the old unselected relations: the relation indexed
by $j$ is the only changed one, and it was selected in the old system.  The
old \'{e}tale condition gives $v=0$, as required.  Vanishing of the new
unselected relations at $a$ follows from $Q(a)=0$ and from the corresponding
old vanishing statements.
\end{proof}

\begin{theorem}[successor transport of a controlled relation]
\label{nf:thm:successoralgebra}
Let $\mathcal L$ be an $s$-layer relation system on $\operatorname{Fin}(d)$,
with $1\le s\le d$, coefficient family $c$, and complexity at most $g$.
Suppose $H$ is a nonzero polynomial in $s$ variables, of total degree at most
$g$, with
\[
 H(a\circ e)=0,\qquad h(H_\alpha)\le h\quad\text{for every coefficient }
 H_\alpha .
\]
Then there are an $(s-1)$-layer relation system $\mathcal L'$ and a
coefficient family $c'$, still \'{e}tale at the same $a$, such that
\[
 \operatorname{Comp}(\mathcal L')\le(g+2)^{d+3},\qquad
 P(c')\le P(c)+(g+1)^d h .
\]
No small-solution theorem or covolume estimate is used.
\end{theorem}
\begin{proof}
Identify the selected coordinates with $T=e(\operatorname{Fin}(s))$ and
regard $H$ as a polynomial $\mu$ on $T$.  Lemma
\ref{nf:lem:derivativecut} gives a list $\ell$ and an index
$b_0\in\operatorname{Fin}(s)$; put $j_0=e(b_0)$.  Since $\deg\mu\le g$, we
have $|\ell|\le g$.  It remains to realize the derivative $D^\ell\mu$ by an
integral polynomial whose coefficients are formed from the old coefficients
and the coefficients of $H$.

Enumerate all exponent vectors $E:\operatorname{Fin}(s)\to\{0,\ldots,g\}$.
Introduce one new coefficient variable $Z_E$ for each $E$ and define the
universal polynomial
\[
 U=\sum_E Z_E\prod_{b\in\operatorname{Fin}(s)}X_{e(b)}^{E_b}.
\]
Every exponent of a nonzero monomial of $H$ occurs in this enumeration.
Specializing $Z_E$ to the corresponding coefficient $H_E$ gives exactly $\mu$.
The polynomial $U$ has total degree at most $sg+1$, weight at most
$(g+1)^s$, and hence complexity at most
$(g+1)^s+sg+1$.  Differentiation commutes with coefficient specialization.

Let $D^\ell U$ be the iterated partial derivative in the selected variables
determined by $\ell$, and put $D=sg+1$.  The total degree never exceeds $D$.
If a polynomial has degree at most $D$ and weight at most $W$, one partial
derivative has weight at most $DW$: differentiate each monomial separately
and use the multinomial coefficient bound.  Thus, after $q$ further
differentiations, the weight is at most $D^q2^b\le2^{b+qD}$ whenever the
initial weight is at most $2^b$.  Starting with
$b=(g+1)^s+D$ gives the complexity bound
\[
 b+|\ell|D=(g+1)^s+(sg+1)(|\ell|+1)
 \le(g+1)^s+(sg+1)(g+1)\le(g+2)^{d+3}.
\]
For the unmodified old relations, complexity at most
$g+(g+1)^s\le(g+2)^{d+3}$ suffices after renaming the coefficient variables.
The new coefficient set consists of the old set together with all $Z_E$; its
cardinality is therefore bounded by the same expression.

Define $\mathcal L'$ by deleting $j_0=e(b_0)$ from the selected set, retaining
all old $R_i$ except at $i=j_0$, and putting $D^\ell U$ there.  Specialize
the new coefficients to $(c,H_E)$.  Lemma~\ref{nf:lem:derivativecut} proves
both exact vanishing and the new \'{e}tale condition.  There are still no
auxiliary relations.  Finally there are $(g+1)^s$ new coefficients, each of
height at most $h$, and $s\le d$.  Addition to $P(c)$ proves the displayed
height loss.
\end{proof}

\subsection{The layer recursion, with its arithmetic inputs separated}
\label{nf:sec:ind}\label{nf:sec:slope}\label{nf:sec:disc}

We now prove the numerical induction used after the zero-layer and successor
arithmetic steps.  For a coefficient family $c=(c_\gamma)$ over $k$, put
\[
 P(c):=1+\sum_\gamma\operatorname{ht}(c_\gamma),\qquad
 \Omega_B(k):=\Delta_k+(1+\log[k:\QQ])^B\quad(B\in\NN).
\]
Thus $P(c)\ge1$.  For $B\le B'$, monotonicity of the discriminant--degree
package gives $\Omega_B(k)\le\Omega_{B'}(k)$.  Write $H(x_0)=\operatorname{ht}(x_0)$.

\begin{lemma}[the initial counterexample gate]
\label{nf:lem:initialcounterexamplegate}
Let $Y\ge0$ and suppose
\begin{equation}\label{nf:eq:initialcounterexample}
 H(x_0)>\Bigl(1+\frac1{n+1}\Bigr)
 \bigl(\mathsf{rad}_F(x_0)+\Delta_F\bigr)+Y .
\end{equation}
Then
\begin{equation}\label{nf:eq:initialradicalcomparison}
 \frac{H(x_0)}{n+2}\le\mathcal A_F(x_0),
 \qquad Y<H(x_0).
\end{equation}
More generally, if $D\ge0$ and
$Y=2D\Omega_E(k)$ in \eqref{nf:eq:initialcounterexample}, then the initial
$d$-layer of Lemma~\ref{nf:lem:initiallayer}, at any precision
$L\ge d+n+2$, satisfies both \eqref{nf:eq:initialradicalcomparison} and
\begin{equation}\label{nf:eq:initiallayergate}
 D\bigl(P(c)+\Omega_E(k)\bigr)\le H(x_0).
\end{equation}
\end{lemma}

\begin{proof}
Put $R=\mathsf{rad}_F(x_0)+\Delta_F\ge0$ and $H=H(x_0)$.  Since
$1+1/(n+1)=(n+2)/(n+1)$, the hypothesis gives
$(n+1)H>(n+2)R+(n+1)Y$.  In particular $H>Y$, and
\[
 \frac{n+1}{n+2}H>R .
\]
But
\[
 \mathcal A_F(x_0)-\frac{H}{n+2}
 =H-R-\frac{H}{n+2}
 =\frac{n+1}{n+2}H-R>0,
\]
which proves the first comparison, with a strict margin.

For the initial layer, the coefficient family is empty and $P(c)=1$.  Also
$\Omega_E(k)\ge1$, because $\Delta_k\ge0$ and
$1+\log[k:\QQ]\ge1$.  Consequently
\[
 D\bigl(P(c)+\Omega_E(k)\bigr)
 =D\bigl(1+\Omega_E(k)\bigr)
 \le2D\Omega_E(k)=Y<H .
\]
The initial layer is admissible by Lemma~\ref{nf:lem:initiallayer}; no
arithmetic bridge theorem is needed for this gate.
\end{proof}
The zero-layer growth majorant is the explicit iterated quadratic map
\[
 \mathscr G_d(X):=J_d^{[9^3]}(X),
\]
where $J_d$ is as in Definition~\ref{nf:def:growth}.  The successor index is
\begin{equation}\label{nf:eq:successorindex}
 \mathcal M_{d,n,L}:=10^{25}\cdot2(n+2)\,
 \bigl((d+3)!^{18}+1\bigr)^7\,2^d(d+2)!\,
 \bigl(L+8(d+3)+1\bigr).
\end{equation}
It is monotone in $L$ and satisfies $L<\mathcal M_{d,n,L}$.  Define
\begin{align*}
 A_{d,n,L}&:=2^{2^{\mathcal M_{d,n,L}}},\\
 \mathcal B_{d,L}&:=
 \bigl(\mathscr G_d(2^{2^{L+8(d+3)}})+1\bigr)^{d+1},\\
 \delta_d&:=8(d+3)+1460(d+11).
\end{align*}
The recursive majorants are
\begin{equation}\label{nf:eq:layerconstants}
\begin{aligned}
 \mathscr C_{d,n}(0,L)&:=\mathscr G_d(2^{2^L}),
 &\mathscr E_{d,n}(0,L)&:=0,\\
 \mathscr C_{d,n}(s+1,L)&:=A_{d,n,L}\mathcal B_{d,L}
   \mathscr C_{d,n}(s,L+\delta_d),&&\\
 \mathscr E_{d,n}(s+1,L)&:=
 \max\{2^{\mathcal M_{d,n,L}},\mathscr E_{d,n}(s,L+\delta_d)\}.&&
\end{aligned}
\end{equation}
All three factors in the successor constant are at least $1$.

For a finite vector $t=(t_i)$ over $k$, write
$\mathfrak R_g(h;t)$ if there is a nonzero integer polynomial $P$ in the
corresponding variables, of machine complexity at most $g$, such that
$P(t)=0$ and every coefficient of $P$ has absolute logarithmic height at
most $h$.  This is a controlled algebraic relation, not an assertion that the
coordinates themselves are integral.

\begin{lemma}[trailing-coefficient extraction at a formal parameter]
\label{nf:lem:formaltrailingcoefficient}
Let $P\in\ZZ[C_\gamma,Y,Z_T]$ have complexity at most $e$, and specialize
its coefficient variables to $c\in k^\gamma$.  Suppose that $P(c,Y,Z_T)$ is
nonzero.  Let $\gamma_t\in k[[X]]$ have constant term $a_t$, and let
$y\in k[[X]]$ be nonzero with constant term zero.  If
\begin{equation}\label{nf:eq:formalparameterrelation}
 P\bigl(c,y,(\gamma_t)_{t\in T}\bigr)=0,
\end{equation}
then there is an integral polynomial $q\in\ZZ[C_\gamma,Z_T]$, of complexity
at most $e$, such that
\begin{equation}\label{nf:eq:formaltrailingcoefficient}
 q(c,Z_T)\ne0,\qquad q(c,a_T)=0 .
\end{equation}
Consequently $\mathfrak R_e((e+1)P(c);a_T)$ holds.
\end{lemma}
\begin{proof}
Regard $A(Y)=P(c,Y,Z_T)$ as a polynomial in $Y$ over $k[Z_T]$.  It is
nonzero by hypothesis.  Let $r$ be its trailing degree and write
$A(Y)=Y^rB(Y)$.  The coefficient $B(0)=A_r(Z_T)$ is nonzero.  Since
$y\ne0$, equation \eqref{nf:eq:formalparameterrelation} implies
$B(y)=0$ in $k[Z_T][[X]]$ after $Z_T$ is replaced by $\gamma_T$.  Taking
constant terms and using $y(0)=0$ gives $A_r(a_T)=0$.  Let $q$ be the
integral $Y^r$-coefficient of $P$, with the selected variables renamed to
$Z_T$.  Coefficient extraction does not increase degree or weight, and
$q(c,Z_T)=A_r(Z_T)$.  This proves
\eqref{nf:eq:formaltrailingcoefficient}.  The final assertion follows from
Lemma~\ref{nf:lem:controlledcoefficientheight}.
\end{proof}

\begin{theorem}[controlled relation or simultaneous formal lifts]
\label{nf:thm:controlledorlift}
Let $k$ be a number field and let $\mathcal L$ be a relation system on
$\operatorname{Fin}(d)$, without auxiliary coordinates, of complexity at
most $g$, with coefficient family $c$ and selected set
$T=e(\operatorname{Fin}(s))$.  Suppose that it is étale off $T$ at $a$,
and let $v$ be a dual tangent frame.  Let $\xi_i$ be integral test
polynomials of complexity at most $g$.  If $G\succcurlyeq J_a$ and
$d\le2a$, then at least one of the following alternatives holds.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item The controlled relation
\[
 \mathfrak R_{G^{[11]}(g)}
 \bigl(G^{[11]}(g)P(c);a\circ e\bigr)
\]
holds.
\item For every coefficient vector $\lambda$, there is a formal lift
$\gamma\in k[[X]]^d$ with constant term $a$ and linear term
$\sum_b\lambda_bv_b$, satisfying all unselected relations and such that
$\xi_i(\gamma)=0$ whenever $\xi_i(a)=0$.
\end{enumerate}
\end{theorem}
\begin{proof}
If (a) already holds, there is nothing to prove.  Otherwise fix $\lambda$.
The vector $u=\sum_b\lambda_bv_b$ is tangent to every unselected relation,
so Theorem~\ref{thm:formaletalelift} constructs $\gamma$ with the required
constant and linear terms.  Suppose that some test $\xi=\xi_i$ satisfies
$\xi(a)=0$ but $\xi(\gamma)\ne0$.  We shall derive (a), contrary to the
present assumption.

Work over $K=k((X))$.  The constant term of the étale Jacobian at $\gamma$
is its nonzero value at $a$; hence the same relations are étale off $T$ at
$\gamma$.  Apply Theorem~\ref{nf:thm:effectiveelimination} to the target
$\xi$.  It gives an integral polynomial $P$ of complexity
$e\le G^{[9]}(g)$ such that $P(c,\cdot)\ne0$ and
\[
 P\bigl(c,\xi(\gamma),\gamma_T\bigr)=0 .
\]
The power series $y=\xi(\gamma)$ is nonzero and has constant term
$\xi(a)=0$.  Lemma~\ref{nf:lem:formaltrailingcoefficient} therefore gives
\[
 \mathfrak R_e((e+1)P(c);a\circ e).
\]
Now $e\le G^{[11]}(g)$.  Moreover $G(b)\ge b+2$, so
$e+1\le G(e)\le G^{[10]}(g)\le G^{[11]}(g)$.  Enlarging the complexity
and coefficient-height budgets proves (a).  Thus, if (a) is false, every
test vanishing at $a$ vanishes identically on every one of these lifts,
which is exactly (b).  Thus the failure of (a) forces (b).
\end{proof}

We formulate the two arithmetic clauses without using the desired relative
height theorem.
\begin{itemize}
\item[\textbf{(Z)}] \emph{Zero layer.}  For an admissible zero-layer datum at
precision $L$, the zero-layer height estimate and the base-frame comparison
imply
\[
 H(x_0)<\mathscr G_d(2^{2^L})P(c).
\]
\item[\textbf{(S)}] \emph{Successor layer.}  If an admissible
$(s+1)$-layer datum satisfies the radical comparison
\eqref{nf:eq:positiveradicalinput} and
\[
 A_{d,n,L}\bigl(P(c)+\Omega_{2^{\mathcal M_{d,n,L}}}(k)\bigr)
 \le H(x_0),
\]
then it produces an admissible $s$-layer datum at precision $L+\delta_d$,
with the same $x_0$, a new coefficient family $c'$, and
\begin{equation}\label{nf:eq:successorP}
 P(c')\le\mathcal B_{d,L}P(c).
\end{equation}
All size, gate, and nondegeneracy hypotheses are part of admissibility and
are transported by the successor datum.
\end{itemize}

\begin{theorem}[contradiction recursion through the layers]
\label{nf:lem:step}
Assume \textup{(Z)} and \textup{(S)}.  For every $s\ge0$, every
$L\ge d+n+2$, and every admissible $s$-layer datum at precision $L$, the
inequality
\begin{equation}\label{nf:eq:layerlower}
 \mathscr C_{d,n}(s,L)
 \bigl(P(c)+\Omega_{\mathscr E_{d,n}(s,L)}(k)\bigr)
 \le H(x_0)
\end{equation}
is impossible.
\end{theorem}
\begin{proof}
Induct on $s$.  For $s=0$, we have $\mathscr E_{d,n}(0,L)=0$ and
$\Omega_0(k)\ge0$.  Hence
\[
 \mathscr C_{d,n}(0,L)\bigl(P(c)+\Omega_0(k)\bigr)
 \ge\mathscr G_d(2^{2^L})P(c),
\]
which contradicts (Z) when \eqref{nf:eq:layerlower} holds.

For the successor case, abbreviate
\[
 A=A_{d,n,L},\qquad B=\mathcal B_{d,L},\qquad
 C'=\mathscr C_{d,n}(s,L+\delta_d),
\]
\[
 E=\mathscr E_{d,n}(s+1,L),\qquad
 E'=\mathscr E_{d,n}(s,L+\delta_d),\qquad X=P(c)+\Omega_E(k).
\]
Then $E\ge2^{\mathcal M_{d,n,L}}$, $E\ge E'$, and
$\mathscr C_{d,n}(s+1,L)=ABC'$.  Since $A,B,C'\ge1$, $X\ge0$, and
$\Omega_{2^{\mathcal M_{d,n,L}}}(k)\le\Omega_E(k)$, the assumed inequality
\eqref{nf:eq:layerlower} yields
\[
 A\bigl(P(c)+\Omega_{2^{\mathcal M_{d,n,L}}}(k)\bigr)
 \le AX\le ABC'X\le H(x_0).
\]
Thus (S) applies.  Let $c'$ be the new coefficient family.  Using
\eqref{nf:eq:successorP}, $\Omega_{E'}(k)\le\Omega_E(k)$, and $B\ge1$, we get
\begin{equation}\label{nf:eq:layerXtransport}
 P(c')+\Omega_{E'}(k)
 \le BP(c)+\Omega_E(k)
 \le B\bigl(P(c)+\Omega_E(k)\bigr)=BX.
\end{equation}
Consequently
\[
 C'\bigl(P(c')+\Omega_{E'}(k)\bigr)
 \le C'BX\le ABC'X\le H(x_0).
\]
This is precisely the induction hypothesis at $(s,L+\delta_d)$, so it is
impossible.  The proof uses only the two arithmetic clauses and monotonicity
of the displayed constants; it does not invoke the relative height
inequality being derived later.
\end{proof}

\begin{corollary}[terminal layer bound before numerical absorption]
\label{nf:cor:terminal-layer}
Under the same arithmetic clauses, a counterexample to the terminal relative
height assertion produces an admissible layer datum satisfying
\eqref{nf:eq:layerlower} at $s=r$ and $L=r+n+2$.  Therefore no such
counterexample exists.  In particular, the relative height assertion follows
with the still-unabsorbed constants
\[
 2\mathscr C_{r,n}(r,r+n+2),
 \qquad \mathscr E_{r,n}(r,r+n+2).
\]
\end{corollary}
\begin{proof}
Apply Lemma~\ref{nf:lem:initialcounterexamplegate} with
$D=\mathscr C_{r,n}(r,r+n+2)$, $E=\mathscr E_{r,n}(r,r+n+2)$, and
$Y=2D\Omega_E(k)$.  A counterexample to the terminal relative assertion with
constant $2D$ has exactly the hypothesis
\eqref{nf:eq:initialcounterexample}.  The lemma supplies the initial layer,
the radical comparison required in the successor clause, and
\eqref{nf:eq:layerlower} at $s=r$ and $L=r+n+2$.  Theorem~\ref{nf:lem:step}
then gives the contradiction.  No identification of these recursive constants
with the final factorial--tower constants is made in this corollary.
\end{proof}

\begin{lemma}[one-step envelope for the zero-layer majorant]
\label{nf:lem:zerolayerenvelope}
For every $d,L\ge0$,
\begin{equation}\label{nf:eq:zerolayerenvelope}
 \bigl(\mathscr G_d(2^{2^{L+8(d+3)}})+2\bigr)^{d+3}
 \le 2^{2^{L+\delta_d}} .
\end{equation}
\end{lemma}
\begin{proof}
Put $Q=L+8(d+3)$, $X=2^{2^Q}$, $E=(d+11)^{1458}$, and
$H=\mathscr G_d(X)$.  The strengthened iterate bound in
Lemma~\ref{nf:lem:growth-base}(b), applied to $9^3=729$ iterations, gives
\[
 d+2+H\le(d+X+2)^E .
\]
Since $d+2\le X$, we have $d+X+2\le2X$, and therefore
$H+2\le(4X)^E$ (the larger base is retained to simplify the next estimate).
Consequently
\begin{equation}\label{nf:eq:zeroenveloperaw}
 (H+2)^{d+3}\le(4X)^{E(d+3)}
 =2^{(2^Q+2)E(d+3)} .
\end{equation}
Put $m=2^Q$ and $D=d+11$.  Then $2^m+2\le2^{m+1}$,
$E\le2^{1458D}$ because $D\le2^D$, and $d+3\le2^D$.  Hence
\[
 (2^m+2)E(d+3)
 \le2^{m+1+1458D+D}
 \le2^{m+1460D},
\]
where the last step uses $1\le D$.  Substitution into
\eqref{nf:eq:zeroenveloperaw} gives the bound
$2^{2^{Q+1460(d+11)}}$, which is exactly the right side of
\eqref{nf:eq:zerolayerenvelope}.
\end{proof}

\begin{theorem}[tower bounds for the actual layer constants]
\label{nf:thm:layerconstantenvelope}
Write $\mathfrak M_{d,n}(L)=\mathcal M_{d,n,L}$.  For every $s,L$,
\begin{align}
 \mathscr C_{d,n}(s,L)
 &\le 2^{2^{\mathfrak M_{d,n}(L+(s+1)\delta_d)+s+2}},
 \label{nf:eq:Clayerenvelope}\\
 \mathscr E_{d,n}(s,L)
 &\le 2^{\mathfrak M_{d,n}(L+s\delta_d)} .
 \label{nf:eq:Elayerenvelope}
\end{align}
\end{theorem}
\begin{proof}
We induct on $s$.  For $s=0$, the second quantity is $0$.  Monotonicity of
$\mathscr G_d$ and Lemma~\ref{nf:lem:zerolayerenvelope} give
\[
 \mathscr C_{d,n}(0,L)
 \le\mathscr G_d(2^{2^{L+8(d+3)}})
 \le2^{2^{L+\delta_d}} .
\]
Since $L+\delta_d<\mathfrak M_{d,n}(L+\delta_d)$, this proves the base case
of \eqref{nf:eq:Clayerenvelope}.

For the successor step, abbreviate
$A_0=\mathfrak M_{d,n}(L+(s+2)\delta_d)$.  Monotonicity of
$\mathfrak M_{d,n}$ and $L<\mathfrak M_{d,n}(L)$ imply
\[
 2^{2^{\mathfrak M_{d,n}(L)}}\le2^{2^{A_0}},\qquad
 2^{2^{L+\delta_d}}\le2^{2^{A_0}} .
\]
Lemma~\ref{nf:lem:zerolayerenvelope} therefore gives
\[
 A_{d,n,L}\le2^{2^{A_0}},\qquad
 \mathcal B_{d,L}
 \le\bigl(\mathscr G_d(2^{2^{L+8(d+3)}})+2\bigr)^{d+3}
 \le2^{2^{A_0}} .
\]
The induction hypothesis at $(s,L+\delta_d)$ is
\[
 \mathscr C_{d,n}(s,L+\delta_d)
 \le2^{2^{A_0+s+2}} .
\]
Multiplying the three estimates yields
\[
 \mathscr C_{d,n}(s+1,L)
 \le2^{2^{A_0+1}+2^{A_0+s+2}}
 \le2^{2^{A_0+s+3}},
\]
because $2^{A_0+1}\le2^{A_0+s+2}$.  This is
\eqref{nf:eq:Clayerenvelope} at $s+1$.

Finally, \eqref{nf:eq:Elayerenvelope} is immediate for $s=0$.  At the
successor step, monotonicity of $\mathfrak M_{d,n}$ bounds the first argument
of the maximum by the desired right side, while the induction hypothesis
bounds the second argument after the identity
$L+\delta_d+s\delta_d=L+(s+1)\delta_d$.
\end{proof}

\begin{theorem}[fixed-degree numerical absorption]
\label{nf:thm:fixednumericalabsorption}
Let $r\ge1$, $n\ge0$, and
\[
 B(r,n)=(r+3)!^{160}(n+2)^2 .
\]
Then
\begin{equation}\label{nf:eq:fixednumericalabsorption}
 2\mathscr C_{r,n}(r,r+n+2)\le2^{2^{B(r,n)}},
 \qquad
 \mathscr E_{r,n}(r,r+n+2)\le2^{B(r,n)} .
\end{equation}
Thus the unabsorbed constants in
Corollary~\ref{nf:cor:terminal-layer} may be replaced by precisely the
constants used in Corollary~\ref{nf:cor:fixed}.
\end{theorem}
\begin{proof}
Set $f=(r+3)!$, $\delta=\delta_r$, and
\[
 A=\mathfrak M_{r,n}\bigl(r+n+2+(r+1)\delta\bigr).
\]
By Theorem~\ref{nf:thm:layerconstantenvelope}, it suffices to prove
\begin{equation}\label{nf:eq:terminalindexbound}
 A+r+3\le f^{160}(n+2)^2 .
\end{equation}
Indeed, the first claim then follows from
\[
 2\cdot2^{2^{A+r+2}}
 =2^{2^{A+r+2}+1}
 \le2^{2^{A+r+3}},
\]
and the second follows from monotonicity of $\mathfrak M_{r,n}$ and
$A\le A+r+3\le f^{160}(n+2)^2$.

To prove \eqref{nf:eq:terminalindexbound}, first note $f\ge24$ and
$r+3\le f$.  Also
\begin{equation}\label{nf:eq:terminalfactorA}
 (f^{18}+1)^7\le(2f^{18})^7=128f^{126}.
\end{equation}
Induction gives $2^r\le(r+1)!$, hence
\begin{equation}\label{nf:eq:terminalfactorB}
 2^r(r+2)!\le f^2 .
\end{equation}
Expanding $\delta=8(r+3)+1460(r+11)$ gives
\[
 r+n+2+(r+1)\delta+8(r+3)+1
 =1468r^2+17561r+16111+n .
\]
We use $r\le f$ and $f\ge24$.  Thus
$1468r^2\le1468f^2$, while
$17561r\le17561f\le732f^2$ because
$17561\le732\cdot24$.  Also $16111\le28f^2$ because
$16111\le28\cdot24^2$, and $n\le(n+2)f^2$.  Since $n+2\ge1$, addition gives
\begin{equation}\label{nf:eq:terminalfactorC}
 r+n+2+(r+1)\delta+8(r+3)+1
 \le2229(n+2)f^2\le6010(n+2)f^2 .
\end{equation}
Substituting
\eqref{nf:eq:terminalfactorA}--\eqref{nf:eq:terminalfactorC} into
\eqref{nf:eq:successorindex} yields
\[
 A\le\bigl(10^{25}\cdot2\cdot128\cdot6010\bigr)
       f^{130}(n+2)^2 .
\]
The numerical constant satisfies
\[
 10^{25}\cdot2\cdot128\cdot6010\le24^{29}\le f^{29},
\]
so $A\le f^{159}(n+2)^2$.  Finally,
\[
 A+r+3\le f^{159}(n+2)^2+f
 \le2f^{159}(n+2)^2
 \le f^{160}(n+2)^2 .
\]
This proves \eqref{nf:eq:terminalindexbound} and the theorem.
\end{proof}

\begin{lemma}[coordinate heights at a relation-free zero layer]
\label{nf:lem:basecoordinateheight}
Let $g_0=\mathscr G_d(2^{2^L})$.  At an admissible zero-layer datum, write
$a_\ell$ for the characteristic-power-basis coordinates of $x_0$.  If the
layer has no selected relation, then
\[
 \sum_\ell h(a_\ell)+d<g_0P(c).
\]
\end{lemma}
\begin{proof}
Put $G=J_d$ and $b=2^{2^L}$.  Fix $\ell$ and apply
Theorem~\ref{nf:thm:effectiveelimination} to the target coordinate
$X_\ell$.  The dimension condition is $d\le2d$, and the layer complexity
is at most $b$.  Because the layer number is zero, the selected set is
empty and there are no auxiliary variables left after specialization.  The
eliminant therefore specializes to a nonzero univariate polynomial
vanishing at $a_\ell$.  Its complexity is at most $e=G^{[9]}(b)$.  This
nonvanishing after specialization is essential: nonzero-ness before
coefficient specialization would not exclude collapse to the zero
polynomial.

Theorem~\ref{nf:thm:generalrootheight}, applied to this arbitrary nonzero
polynomial rather than to a characteristic polynomial, gives
\[
 h(a_\ell)\le G(e)\Bigl(1+\sum_\gamma h(c_\gamma)\Bigr)
 =G(e)P(c)\le G^{[10]}(b)P(c).
\]
The coefficient contribution is exactly $P(c)$; no height of $a_\ell$
itself is inserted into $P(c)$.

Sum over the $d$ coordinates.  Since $P(c)\ge1$,
\[
 \sum_\ell h(a_\ell)+d
 \le d\bigl(G^{[10]}(b)+1\bigr)P(c).
\]
Since $d(N+1)<(d+N+2)^2\le J_d(N)$ for every $N\ge0$, taking
$N=G^{[10]}(b)$ yields
\[
 d\bigl(G^{[10]}(b)+1\bigr)<G^{[11]}(b)
 \le G^{[729]}(b)=g_0 ,
\]
which proves the strict inequality.
\end{proof}

\begin{theorem}[the zero-layer clause \textup{(Z)}]
\label{nf:thm:Z}
For every admissible zero-layer datum at precision $L$,
\[
 H(x_0)<\mathscr G_d(2^{2^L})P(c).
\]
\end{theorem}
\begin{proof}
The power-basis comparison proved in the characteristic-height section gives
\[
 H(x_0)\le\sum_\ell h(a_\ell)+d.
\]
Apply Lemma~\ref{nf:lem:basecoordinateheight}.  This argument uses neither
the small-solution theorem nor any successor layer.
\end{proof}

\begin{theorem}[controlled relations at a positive layer]
\label{nf:thm:positiverelation}
  Put
\[
 g_1=\mathscr G_d(2^{2^{L+8(d+3)}}).
\]
For an admissible positive-layer datum at precision $L$, assume the radical
comparison
\begin{equation}\label{nf:eq:positiveradicalinput}
 \frac{H(x_0)}{n+2}\le\mathcal A_F(x_0).
\end{equation}
If
\[
 A_{d,n,L}\bigl(P(c)+\Omega_{2^{\mathcal M_{d,n,L}}}(k)\bigr)
 \le H(x_0),
\]
then $\mathfrak R_{g_1}(g_1P(c);a\circ e)$ holds.
\end{theorem}
\begin{proof}
Write $H=H(x_0)$ and $M=\mathcal M_{d,n,L}$.  If one of the already
available test polynomials $\xi_i$ vanishes at $a$, take $P=X_i$.  It is
nonzero, has complexity $1\le g_1$, its evaluation is zero, and its only
nonzero coefficient is $1$.  Thus the conclusion is immediate.

Assume henceforth that no available test polynomial vanishes.  The
controlled-relation alternative of Theorem~\ref{nf:thm:controlledorlift},
whose complexity loss is absorbed by $g_1$, says that either the required
controlled relation already exists, or every linear combination of the dual
tangent rows has a formal lift on which every test vanishing at $a$ vanishes
identically.  It suffices to exclude the second alternative.  That
alternative supplies a lower-layer frame
$(x,V,A,f)$, with the same coefficient budget, and selected coordinate
columns satisfying $v_{j,e(j')}=\delta_{jj'}$.  Theorem
\ref{nf:thm:lowerbridge} constructs this frame explicitly and verifies its
bridge axioms and $2g+1$ complexity.  Its raw entries are specializations
of the original characteristic coordinates.  The characteristic-height bound
and the gate $4(d^2+1)\le S_\ast$, where $S_\ast=(d+3)!^6$, give
\[
 \sum_lh(x_l)\le S_\ast^3H,
 \qquad 2(n+2)(S_\ast+1)\le M .
\]
The size enlargements used in this construction are absorbed by
$2^{2^{L+8(d+3)}}$; this is precisely the reason for the extra
$8(d+3)$ in $g_1$.  The formal-lift part of the alternative is exactly the
hypothesis of Theorem~\ref{nf:thm:characteristiccovolume}.  Put
\[
 G_s=s\mathcal A_F(x_0)-S_\ast .
\]
That theorem supplies $\mathfrak C(x,V;G_s)$.  We next verify the threshold
actually used by the small-solution theorem.  Since $s\ge1$,
\eqref{nf:eq:positiveradicalinput} gives
$H/(n+2)\le s\mathcal A_F(x_0)$.  Also
$2(n+2)S_\ast\le M\le H$: the first inequality is part of the definition of
$M$, and the second follows from $M\le2^{2^M}=A_{d,n,L}\le H$.  Hence
\[
 \frac{H}{2(n+2)}
 =\frac{H}{n+2}-\frac{H}{2(n+2)}
 \le s\mathcal A_F(x_0)-S_\ast=G_s .
\]
The same weights and determinant comparisons therefore prove the certificate
with parameter $H/(2(n+2))$, namely
$\mathfrak C(x,V;H/(2(n+2)))$.  Lowering the parameter $G$ only weakens
\eqref{nf:eq:covolumelower}.
Thus the covolume certificate and its numerical threshold are constructed,
not assumed.

Apply Theorem~\ref{nf:thm:siegel} to this frame at threshold
$X=H/(2(n+2))$.  Let $u$ be the nonzero small solution and define
$v_{1,\ell}=\sum_ju_jv_{j\ell}$.  Proposition
\ref{nf:prop:successor-transport} proves that $v_1$ is nonzero and that
\begin{equation}\label{nf:eq:fixedonerowidentity}
 \operatorname{vecMul}(u,V)(f_i)
 =\sum_\ell(\partial_\ell\xi_i)(a)v_{1,\ell}.
\end{equation}
We do not restrict the original multi-row covolume certificate: its
quantifier over nonsingular row changes does not, by itself, apply to one
small-solution row.  Instead we regenerate the certificate for $v_1$.  The
one-row frame is linearly independent.  Moreover, for every scalar
$\lambda$, apply the original formal-lift alternative to the coefficient
vector $\lambda u$.  Its linear term is $\lambda v_1$, and every test
vanishing at $a$ still vanishes identically on the lift.  Thus
Theorem~\ref{nf:thm:characteristiccovolume}, now applied with row rank $1$,
gives a one-row certificate with lower parameter
\[
 G=\mathcal A_F(x_0)-S_\ast .
\]
The finite-place predicate and the archimedean bound $e^X$ transfer to the
tangent forms of the new one-row frame.  This uses the identity
\eqref{nf:eq:fixedonerowidentity}.  The one-row covolume estimate then gives
the following inequality.
\begin{equation}\label{nf:eq:fixedonerowupper}
 \mathcal A_F(x_0)-S_\ast\le\frac{H}{2(n+2)}+1 .
\end{equation}
The hypothesis \eqref{nf:eq:positiveradicalinput} supplies
$H/(n+2)\le\mathcal A_F(x_0)$.  The assumed lower bound for $H$, together
with $P(c)\ge1$ and $\Omega_B(k)\ge1$, also gives $M+1\le H$, because
$M+1\le2^{2^M}=A_{d,n,L}$.  These inequalities contradict
Lemma~\ref{nf:lem:terminalnumeric} with
$E=\mathcal A_F(x_0)$ and $S=S_\ast$.  Hence the tangent-configuration
alternative is impossible, and the controlled relation exists.
\end{proof}

\begin{theorem}[the successor clause \textup{(S)}]
\label{nf:thm:S}
  Then clause \textup{(S)} holds for every admissible successor datum satisfying
\eqref{nf:eq:positiveradicalinput}.
\end{theorem}
\begin{proof}
Let $g_1=\mathscr G_d(2^{2^{L+8(d+3)}})$.  The hypothesis of (S) is exactly
the hypothesis of Theorem~\ref{nf:thm:positiverelation}, so we obtain a
controlled relation at the current $(s+1)$-layer.  Apply
Theorem~\ref{nf:thm:successoralgebra} to this relation.  It lowers the layer
number to $s$, preserves $x_0$ and the point $a$, and produces a new relation
system and coefficient family $c'$.  The raw complexity of the transported
system is at most $(g_1+2)^{d+3}$, and Lemma
\ref{nf:lem:zerolayerenvelope} gives
\[
 (g_1+2)^{d+3}\le2^{2^{L+\delta_d}}.
\]
Thus the new datum has the required precision.

It remains to track coefficient heights.  The transport adds at most
$(g_1+1)^d$ polynomial products, each of coefficient-height budget
$g_1P(c)$.  Therefore
\[
 P(c')\le P(c)+(g_1+1)^d g_1P(c)
 \le(g_1+1)^{d+1}P(c)=\mathcal B_{d,L}P(c).
\]
All gate and nondegeneracy fields are transported by the same construction.
No appeal to Theorem~\ref{nf:lem:step} or to a relative height inequality is
made.
\end{proof}

\begin{corollary}[arithmetic layer recursion]
\label{nf:cor:layerclosed}
  For every $s\ge0$, every $L\ge d+n+2$, and every admissible $s$-layer datum
at precision $L$ satisfying \eqref{nf:eq:positiveradicalinput}, the inequality
\[
 \mathscr C_{d,n}(s,L)
 \bigl(P(c)+\Omega_{\mathscr E_{d,n}(s,L)}(k)\bigr)\le H(x_0)
\]
is impossible.
\end{corollary}
\begin{proof}
Theorems~\ref{nf:thm:Z} and \ref{nf:thm:S} discharge the two hypotheses of
Theorem~\ref{nf:lem:step}.
\end{proof}

\begin{theorem}[fixed-degree relative height inequality]
\label{nf:thm:fixedrelativeproved}
  For every $r,n$,
\[
 \operatorname{Rel}\!\left(r,n,2^{2^{B(r,n)}},2^{B(r,n)}\right)
 \quad\text{holds for }B(r,n)=(r+3)!^{160}(n+2)^2 .
\]
\end{theorem}
\begin{proof}
For $r=0$ the extension has positive relative degree, so there is nothing to
prove.  Let $r\ge1$ and suppose that the displayed instance of
\eqref{eq:relativeinterface} failed.  Put $D=\mathscr C_{r,n}(r,r+n+2)$ and
$E=\mathscr E_{r,n}(r,r+n+2)$.  Lemma
\ref{nf:lem:initialcounterexamplegate}, applied with $Y=2D\Omega_E(k)$,
constructs the initial $r$-layer datum at $L=r+n+2$, proves its radical
comparison, and gives \eqref{nf:eq:layerlower}.  Corollary
\ref{nf:cor:layerclosed} makes that inequality impossible.  The terminal
bound therefore holds with constants $2D$ and $E$.
Theorem~\ref{nf:thm:fixednumericalabsorption} replaces them by
$2^{2^{B(r,n)}}$ and $2^{B(r,n)}$ without changing the arithmetic term.
\end{proof}

\subsection{The independent all-degree recursion}
\label{nf:sec:alldegree}

The fixed-degree recursion does not imply the all-degree constants.  The
latter use a quantitative relation theorem in which the coefficient-height
bound is a prescribed fraction of $H$.  Put
\begin{equation}\label{nf:eq:alldegindex}
\begin{aligned}
 \mathfrak m_{d,n}(L):={}&10^{12}\bigl((d+3)!^{18}+1\bigr)^3
   2(n+2)\bigl(L+8(d+3)+1\bigr),\\
 \Phi_{d,n}(L):={}&\mathfrak m_{d,n}(L)+d+3 .
\end{aligned}
\end{equation}
\begin{lemma}[empty auxiliary completion]
\label{nf:lem:emptyauxiliary}
Let $\mathcal L$ be a relation system on $\operatorname{Fin}(s)$, and suppose
that its selected-coordinate embedding $e:\operatorname{Fin}(s)\to
\operatorname{Fin}(s)$ is surjective and that the selected columns of $A$ form
the identity matrix.  Then the auxiliary-completion hypothesis of the general
quantitative gate holds with an empty auxiliary coefficient family, no
additional tangent rows, $\Lambda=0$, and denominator $m=1$.
\end{lemma}
\begin{proof}
Take the auxiliary coefficient set and the additional row set to be empty.
Since $e$ is an injective map between finite sets of the same cardinality, it
is bijective.  Given $z:\operatorname{Fin}(s)\to F$, choose
$y_j=z_{e(j)}$.  The identity-column hypothesis gives
\[
 (yA)_i=\sum_jy_jA_{j,i}
 =\sum_jz_{e(j)}\mathbf 1_{i=e(j)}=z_i .
\]
Thus every vector is represented by the rows of $A$ alone; no additional
tangent row is needed.  For the local determinant condition choose the column
selection $B(j)=e(j)$.  The corresponding submatrix is the identity and has
determinant $1$.  If a vector vanishes on these columns, its representing
coefficients $y$ vanish, so every local value is zero.  Multiplying by $m=1$
therefore preserves all the finite-place bounds, while at an infinite place
the bound is at most $1\le e^0$.  These are exactly the required completion
conditions.
\end{proof}

\begin{lemma}[renaming a relation along a selected-coordinate bijection]
\label{nf:lem:relationrename}
Let $e:\operatorname{Fin}(s)\to\operatorname{Fin}(s)$ be bijective and let
$x:\operatorname{Fin}(s)\to F$.  If $H$ is a nonzero polynomial with
$H((x\circ e)_j)=0$, then $\widetilde H=\operatorname{rename}(e,H)$ is nonzero,
has total degree at most $\deg H$, has exactly the same multiset of
coefficients, and satisfies $\widetilde H(x)=0$.
\end{lemma}
\begin{proof}
Renaming variables is a ring homomorphism and is injective when $e$ is
injective, so nonzero-ness is preserved.  A monomial $X^\alpha$ is sent to a
monomial of the same total degree, and a sum cannot have larger total degree
than its terms.  Evaluation gives
\[
 \operatorname{eval}_x(\operatorname{rename}(e,H))
 =\operatorname{eval}_{x\circ e}(H)=0 .
\]
Finally, because $e$ is surjective, every exponent vector after renaming is
the image under $\operatorname{mapDomain}(e)$ of a unique exponent vector
before renaming.  The coefficient formula for renaming therefore exhibits the
new coefficients as a permutation of the old ones; in particular all their
height bounds are unchanged.
\end{proof}

\begin{lemma}[double-exponential closure operations]
\label{nf:lem:dexpclosure}
Write $\operatorname{D}(p)=2^{2^p}$.  For natural numbers $p,q,n$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $n\le\operatorname{D}(n)$;
\item if $x,y\le\operatorname{D}(p)$, then
 $x+y\le\operatorname{D}(p+1)$ and $xy\le\operatorname{D}(p+1)$;
\item if $x\le\operatorname{D}(p)$ and $e\le2^q$, then
 $x^e\le\operatorname{D}(p+q)$.
\end{enumerate}
\end{lemma}
\begin{proof}
The first claim follows from $n<2^n$ and $2^n<2^{2^n}$.  For the second,
use $\operatorname{D}(p+1)=\operatorname{D}(p)^2$ and
$2\le\operatorname{D}(p)$, so
$x+y\le2\operatorname{D}(p)\le\operatorname{D}(p)^2$; the product estimate
is immediate.  Under the hypotheses of the third claim,
\[
 x^e\le\operatorname{D}(p)^{2^q}
 =2^{2^p2^q}=\operatorname{D}(p+q).
\]
\end{proof}

\begin{lemma}[explicit arithmetic for the quantitative growth stage]
\label{nf:lem:Qgrowthexplicit}
Let $0<k\le2^L$ and put
\begin{gather*}
 \ell=100k(K+1)^2(2L+5K+41),\qquad
 y=2L+4K+40,\\
 a=2^{\ell+1},\qquad N=9^8 .
\end{gather*}
Then
\begin{equation}\label{nf:eq:Qgatearithmetic1}
 100k(K+1)^2(y+K+1)=\ell,
\end{equation}
\begin{equation}\label{nf:eq:Qgatearithmetic2}
 (K+1)(2\ell+2^L+10K+20)\le2^y,
\end{equation}
and, with $m(K,k,L)=10^{12}(K+1)^3k(L+1)$,
\begin{equation}\label{nf:eq:Qgrowthexplicit}
 J_a^{[N]}(2^{2^L})\le2^{2^{m(K,k,L)}} .
\end{equation}
\end{lemma}
\begin{proof}
The first equality is the definition of $\ell$.  For the second, set
$A=2^L$ and $B=2^K$.  Then $k\le A$, $L+1\le A$, and $K+1\le B$.  Moreover
\[
 2L+5K+41\le41(K+1)(L+1)\le41AB .
\]
Consequently
\[
 \ell\le100AB^2(41AB)=4100A^2B^3,
 \qquad A+10K+20\le31AB .
\]
Since $A,B\ge1$ and $8200+31<2^{14}$,
\begin{align*}
 (K+1)(2\ell+2^L+10K+20)
 &\le B\bigl(8200A^2B^3+31AB\bigr)\\
 &\le8231A^2B^4
 \le2^{40}A^2B^4=2^y .
\end{align*}

It remains to prove \eqref{nf:eq:Qgrowthexplicit}.  Put
$g=2^{2^L}=\operatorname{D}(L)$ and $Z=L+K+\ell+5$.  Since
$a=2^{\ell+1}\le\operatorname{D}(\ell+1)$, three applications of the
addition clause in Lemma~\ref{nf:lem:dexpclosure}, together with
$2\le\operatorname{D}(L+K+\ell+1)$ and
$\operatorname{D}(p)\ge4$ for $p\ge1$, give
\begin{equation}\label{nf:eq:Qgrowthbase}
 a+g+2\le\operatorname{D}(Z).
\end{equation}
The strengthened iterate bound in Lemma~\ref{nf:lem:growth-base}(b) yields
\[
 J_a^{[N]}(g)\le(a+g+2)^{(a+11)^{2N}} .
\]
Also $a+11\le16a=2^{\ell+5}$, so
$(a+11)^{2N}\le2^{(\ell+5)2N}$.  Lemma
\ref{nf:lem:dexpclosure}(iii) therefore gives
\begin{equation}\label{nf:eq:QgrowthZ}
 J_a^{[N]}(g)\le
 \operatorname{D}\bigl(Z+(\ell+5)2N\bigr).
\end{equation}

Finally put $P=k(K+1)^3(L+1)$.  Since $k>0$, we have $P\ge1$, and direct
expansion gives $L,K\le P$ and $\ell\le4100P$.  Hence
\begin{align*}
 Z+(\ell+5)2N
 &=L+K+(2N+1)\ell+10N+7\\
 &\le\bigl((2N+1)4100+10N+9\bigr)P\\
 &=353413583519P<10^{12}P=m(K,k,L).
\end{align*}
Substituting this into \eqref{nf:eq:QgrowthZ} proves
\eqref{nf:eq:Qgrowthexplicit}.
\end{proof}

\begin{theorem}[the general quantitative gate, empty-family form]
\label{nf:thm:generalQgate}
  Put
\[
 m(K,k,L)=10^{12}(K+1)^3k(L+1),\qquad
 \kappa(K,k,L)=2^{2^{m(K,k,L)}} .
\]
Let $0<k\le2^L$, $0<s,r$, and $s+r\le K$.  Let
$(\mathcal L,c,x,V,A)$ be an admissible bridge frame whose selected-coordinate
embedding has domain and cardinality $s$, and whose relation complexity is at
most $2^{2^L}$.  Assume the coordinate-height and covolume hypotheses
\[
 \sum_lh(x_l)\le KJ,\qquad \mathfrak C(x,V;J/k),
\]
and the quantitative budget
\begin{equation}\label{nf:eq:generalQgate}
 (Q+2)^{\kappa(K,k,L)}
 \bigl(P(c)+\Omega_{\kappa(K,k,L)}(F)\bigr)\le J .
\end{equation}
Then there is a nonzero polynomial relation on $x\circ\operatorname{inl}$ of
complexity at most $\kappa(K,k,L)$ and coefficient height at most $J/(Q+1)$.
\end{theorem}
\begin{proof}
We first specialize the general quantitative gate used in the coefficient
machine, and then verify its numerical input.  Define
\[
 \ell=100k(K+1)^2\bigl(2L+4K+40+K+1\bigr),\qquad
 a=2^{\ell+1},\qquad E=J_a^{[9^8]}(2^{2^L}) .
\]
Lemma~\ref{nf:lem:Qgrowthexplicit} proves both
\[
 E\le\kappa(K,k,L),\qquad
 (K+1)(2\ell+2^L+10K+20)\le2^{2L+4K+40},
\]
and its first displayed identity is exactly the remaining linear hypothesis
of the general gate.  Thus no unexpanded appeal to growth closure is needed.

Apply the general quantitative gate with raw growth function $J_a^{[9^8]}$.
Its auxiliary completion is supplied by
Lemma~\ref{nf:lem:emptyauxiliary}.  Its budget asks for
\[
 (Q+2)^E\bigl(P(c)+\Omega_E(F)\bigr)\le J,
\]
which follows from \eqref{nf:eq:generalQgate}, $E\le\kappa(K,k,L)$, and
monotonicity of $Q+2$, $\Omega$, and the powers involved.

We now recall the gate's two-branch argument, using the notation of the
universal configuration theorem.  Universal algebraization either produces
the requested relation immediately, or produces a finite raw configuration,
a nonzero clearing polynomial, and value and tangent relations.  In the
second branch, choose a coefficient tensor at which the specialized clearing
polynomial is nonzero.  The auxiliary polynomial exists by
Theorem~\ref{thm:auxpoly}; its width and support are bounded by the raw growth
stage.  Lemma~\ref{nf:lem:configwittspan} puts every entry and distinguished
inverse in the required Witt span.  If no nonzero relation of the prescribed
coefficient height existed, Theorem~\ref{nf:thm:nonsmallconfiguration} would
give the determinant lower bound at every stage, while Theorem
\ref{nf:thm:commonparameterchain} would give the common-width chain at every
sufficiently large prime.  The two clauses of Theorem~\ref{nf:thm:component} would then produce a stage satisfying
\eqref{nf:eq:componentarithmeticextraction}, contrary to
\eqref{nf:eq:configurationdetlowerbound}.  Thus the second branch also yields
a relation.  Its complexity is at most $E$ and every coefficient has height
at most $J/(Q+1)$; the denominator is the coefficient-machine parameter, not
a subsequent estimate on an already obtained relation.

The gate returns a relation $H$ on the selected coordinates $x\circ e$.
Enlarge its complexity from $E$ to $\kappa(K,k,L)$ and apply
Lemma~\ref{nf:lem:relationrename}.  The renamed polynomial is nonzero, has
the same coefficient heights, has total degree at most $\kappa(K,k,L)$, and
vanishes at $x\circ\operatorname{inl}$.  This is the claimed conclusion.
\end{proof}

\begin{theorem}[quantitative positive-layer relation package]
\label{nf:thm:Qrelation}
  Under the admissibility and
precision hypotheses of the positive layer, and under the radical comparison
\eqref{nf:eq:positiveradicalinput}, for every $Q\ge0$ the gate
\begin{equation}\label{nf:eq:quantitativeQgate}
 (Q+2)^{2^{2^{\mathfrak m_{d,n}(L)}}}
 \bigl(P(c)+\Omega_{2^{2^{\mathfrak m_{d,n}(L)}}}(k)\bigr)\le H
\end{equation}
implies the existence of a controlled relation of complexity
$g=2^{2^{\mathfrak m_{d,n}(L)}}$ and coefficient height at most $H/(Q+1)$.
\end{theorem}
\begin{proof}
If one of the test polynomials already vanishes, use that polynomial as in
Theorem~\ref{nf:thm:positiverelation}; its nonzero coefficients are $1$, and
$H/(Q+1)\ge0$.  Otherwise the controlled-relation alternative supplies the
lower-layer bridge frame, and Theorem~\ref{nf:thm:characteristiccovolume}
supplies its tangent covolume certificate.  Instantiate
Theorem~\ref{nf:thm:generalQgate} with
\begin{gather*}
 K=((d+3)!^6)^3=(d+3)!^{18},\qquad k\leadsto2(n+2),\\
 L\leadsto L+8(d+3),\qquad J=H .
\end{gather*}
By definition,
$m(K,2(n+2),L+8(d+3))=\mathfrak m_{d,n}(L)$, so the complexity and the gate
in Theorem~\ref{nf:thm:generalQgate} are exactly those in
\eqref{nf:eq:quantitativeQgate}.  The characteristic-height estimates give
the coordinate-height hypothesis.  It remains to verify the covolume
threshold.  Put $S_\ast=(d+3)!^6$, $m=\mathfrak m_{d,n}(L)$, and
$G_s=s\mathcal A_F(x_0)-S_\ast$.  The characteristic covolume theorem gives
$\mathfrak C(x,V;G_s)$.  The quantitative gate implies $m\le H$, since
\[
 m\le2^{2^m}\le(Q+2)^{2^{2^m}}
 \le(Q+2)^{2^{2^m}}\bigl(P(c)+\Omega_{2^{2^m}}(k)\bigr)\le H .
\]
Together with $2(n+2)S_\ast\le m$, $s\ge1$, and
\eqref{nf:eq:positiveradicalinput}, this gives
\[
 \frac{H}{2(n+2)}
 \le s\mathcal A_F(x_0)-S_\ast=G_s .
\]
Lowering the certificate parameter preserves the certificate, so the
required $\mathfrak C(x,V;H/(2(n+2)))$ follows.  The output is a nonzero
relation on the selected characteristic coordinates with complexity $g$ and
coefficient height at most $H/(Q+1)$.
This proves the required $Q$-dependent extraction directly.
\end{proof}

Define the all-degree majorants by
\begin{equation}\label{nf:eq:alldegreerecursion}
\begin{aligned}
 \mathscr U_{d,n}(0,L)&:=\mathscr G_d(2^{2^L}),\\
 \mathscr U_{d,n}(s+1,L)&:=
 \left(2(2^{2^{\mathfrak m_{d,n}(L)}}+1)^d
 \mathscr U_{d,n}(s,\Phi_{d,n}(L))+2\right)^{2^{2^{\mathfrak m_{d,n}(L)}}}.
\end{aligned}
\end{equation}
Also put
\begin{equation}\label{nf:eq:alldegreeterminal}
 C^\ast_{d,n}:=2\mathscr U_{d,n}(d,d+n+2),\qquad
 E^\ast_{d,n}:=2^{2^{\Phi_{d,n}^{[d]}(d+n+2)}} .
\end{equation}

\begin{lemma}[fractional-height transport]
\label{nf:lem:fractionalheight}
Let $T,g,d$ be natural numbers with $g\ge1$ and $H\ge0$.  If
\[
 P(c')\le P(c)+(g+1)^d\frac{H}{2(g+1)^dT+1}
\]
and $2T(P(c)+Y)\le H$, then $T(P(c')+Y)\le H$.
\end{lemma}
\begin{proof}
The increment, after multiplication by $T$, is at most
\[
 \frac{(g+1)^dT}{2(g+1)^dT+1}H<\frac H2 .
\]
The old term $T(P(c)+Y)$ is also at most $H/2$.  Addition proves the claim.
\end{proof}

\begin{theorem}[all-degree contradiction recursion]
\label{nf:thm:alldegreerecursion}

Let $0\le s\le d$ and $L\ge d+n+2$.  An admissible $s$-layer datum satisfying
\eqref{nf:eq:positiveradicalinput} cannot satisfy
\begin{equation}\label{nf:eq:alldegreelower}
 \mathscr U_{d,n}(s,L)\bigl(P(c)+\Omega_{E^\ast_{d,n}}(k)\bigr)\le H(x_0)
\end{equation}
when $2^{2^{\Phi_{d,n}^{[s]}(L)}}\le E^\ast_{d,n}$.
\end{theorem}
\begin{proof}
Induct on $s$.  The base case is Theorem~\ref{nf:thm:Z}, since
$\Omega_{E^\ast}(k)\ge0$.  For the successor step abbreviate
$m=\mathfrak m_{d,n}(L)$, $g=2^{2^m}$, $L'=\Phi_{d,n}(L)$, and
$T=\mathscr U_{d,n}(s,L')$.  Set $Q=2(g+1)^dT$.  Then
$\mathscr U_{d,n}(s+1,L)=(Q+2)^g$, and monotonicity of $\Omega$ turns
\eqref{nf:eq:alldegreelower} into \eqref{nf:eq:quantitativeQgate}.
Theorem~\ref{nf:thm:Qrelation} therefore supplies a relation of
complexity $g$ and coefficient height at most
$H/(2(g+1)^dT+1)$.

Theorem~\ref{nf:thm:successoralgebra} lowers $s+1$ to $s$ and gives the
coefficient estimate in Lemma~\ref{nf:lem:fractionalheight}.  Its complexity
is at most $(g+2)^{d+3}$, and
\[
 (2^{2^m}+2)^{d+3}\le2^{2^{m+d+3}}=2^{2^{L'}}.
\]
Indeed, $2^{2^m}+2\le2^{2^m+1}$ and
$(2^m+1)(d+3)\le2^{m+d+3}$.  Moreover
$(2(g+1)^dT+2)^g\ge2T$, so \eqref{nf:eq:alldegreelower} implies
$2T(P(c)+\Omega_{E^\ast}(k))\le H$.  Lemma
\ref{nf:lem:fractionalheight}, with $Y=\Omega_{E^\ast}(k)$, now gives
\[
 T\bigl(P(c')+\Omega_{E^\ast}(k)\bigr)\le H.
\]
The precision-index condition at $(s,L')$ follows from
$\Phi^{[s+1]}(L)=\Phi^{[s]}(L')$.  This contradicts the induction
hypothesis.
\end{proof}

\begin{lemma}[all-degree numerical envelopes]
\label{nf:lem:alldegreeenvelopes}
Write $f=(d+3)!$ and $B=f^{80(d+1)}(n+2)^{d+1}$.  Then
\begin{equation}\label{nf:eq:alldegreeenvelopes}
 C^\ast_{d,n}\le\mathfrak t_3(B),\qquad
 E^\ast_{d,n}\le\mathfrak t_2(B).
\end{equation}
\end{lemma}
\begin{proof}
For $L\ge d+2$, direct expansion of \eqref{nf:eq:alldegindex} and $f\ge6$
give
\[
 \Phi_{d,n}(L)\le f^{76}(n+2)L .
\]
Iterating yields
\begin{equation}\label{nf:eq:alldegreePhi}
 \Phi_{d,n}^{[s]}(L)\le(f^{76}(n+2))^sL .
\end{equation}
At $s=0$, the strengthened iterate bound for $\mathscr G_d$ gives
\[
 \mathscr U_{d,n}(0,L)\le2^{2^{2^{L+13}}}.
\]
For the successor step, substitute the induction envelope into
\eqref{nf:eq:alldegreerecursion}; the elementary bounds
$2^m<2^X$ and $(2^m+1)d+2\le2^X$ absorb the two inner factors.  The result
is
\begin{equation}\label{nf:eq:alldegreeU}
 \mathscr U_{d,n}(s,L)
 \le2^{2^{2^{\Phi_{d,n}^{[s]}(L)+s+13}}}.
\end{equation}
Now take $s=d$ and $L=d+n+2$, and write
$X=\Phi_{d,n}^{[d]}(d+n+2)$.  By \eqref{nf:eq:alldegreePhi},
\[
 X+d+13\le(f^{76}(n+2))^d(d+n+2)+d+13<B,
\]
because $d+n+2+d+13<f^2(n+2)$ and
$76d+2\le80(d+1)$.  Equation \eqref{nf:eq:alldegreeU} therefore gives
$2\mathscr U_{d,n}(d,d+n+2)\le\mathfrak t_3(B)$, while the definition of
$E^\ast$ and $X<B$ give the second inequality.
\end{proof}

\begin{theorem}[all-degree relative height inequality]
\label{nf:thm:alldegreerelativeproved}

For every $r,n$, the interface
\[
 \operatorname{Rel}(r,n,\mathfrak t_3(A(r,n)),\mathfrak t_2(A(r,n)))
\]
holds with $A(r,n)=(r+3)!^{80(r+1)}(n+2)^{r+1}$.
\end{theorem}
\begin{proof}
Suppose a counterexample existed.  Put $D=\mathscr U_{r,n}(r,r+n+2)$ and
$E=E^\ast_{r,n}$.  Lemma~\ref{nf:lem:initialcounterexamplegate}, with
$Y=2D\Omega_E(k)$, constructs the initial layer at $s=r$, $L=r+n+2$, proves
\eqref{nf:eq:positiveradicalinput}, and gives exactly
\eqref{nf:eq:alldegreelower}; here $P(c)=1$ and $\Omega_E(k)\ge1$.  This
contradicts Theorem~\ref{nf:thm:alldegreerecursion}.  The unabsorbed
constants are therefore $C^\ast_{r,n}=2D$ and $E$; Lemma
\ref{nf:lem:alldegreeenvelopes} replaces them by the stated towers.
\end{proof}

\begin{lemma}[elementary exponential absorption]
\label{nf:lem:elementarytowerabsorption}
For natural numbers $a,t$, either
\[
 8a(t+2)\le2^{a(t+2)}
\]
or $a(t+2)<6$.  In particular, for every $t\ge0$,
\[
 \mathfrak t_2(2^{16}(t+2))
 \le\mathfrak t_3(2^{13}(t+2)),\qquad
 2^{2^{13}(t+2)}\le\mathfrak t_2(2^{11}(t+2)).
\]
\end{lemma}
\begin{proof}
Put $y=a(t+2)$.  If $y\ge6$, the inequality $8y\le2^y$ is checked at $y=6$
and preserved under $y\mapsto y+1$, since $8(y+1)\le2(8y)$.  This proves the
alternative.  The two displayed inequalities use $a=2^{13}$ and $a=2^{11}$,
respectively; in both cases $y\ge6$.
\end{proof}

\begin{remark}[conditional raw projective interface at slope $1/(t+2)$]
\label{nf:inp:projective}
For reference, consider the assertion that, for every $t\ge0$, the raw
parameters of Appendix~\ref{app:projectivegrowth} satisfy
\[
 \operatorname{Proj}(3,1/(t+2),E_t,C_t).
\]
Its upstream arithmetic and numerical data are reconstructed in the main
text.  The five relations \eqref{eq:projectivefiverelations} are functorial
and have the required degree and coefficient bounds by
Lemma~\ref{lem:projectiverelationfunctoriality}; their relation-system
complexity is verified in
Example~\ref{ex:projectiverelationcomplexity}.  Proposition
\ref{prop:projectiveweightnormalization} supplies the normalized weights,
and the remaining resultant and test-threshold calculations are in
Section~\ref{sec:projectivespecialization}.

The terminal localized transport is also proved.  Clearing localized
denominators is Lemma~\ref{lem:clearlocalizeddenominators}, and its
simultaneous common-coordinate form is
Lemma~\ref{lem:simultaneouslocalizedclearing}.  Unit row twists of the exact
Witt frame are treated in Lemma~\ref{lem:unitrowtwist}.  The common legal test
list and its size bound are in Lemma~\ref{lem:legalcommontestlist}; one prime
for all raw assignments is constructed in
Theorem~\ref{thm:uniformrawassignment}; and
Lemma~\ref{lem:representativecalibration} proves the representative residue
transport after the unit-twisted Witt basis change, together with
\[
 \frac6{(100m^3)^4}\le\frac1{1200m^6}\qquad(m\ge1).
\]
Thus no further unidentified algebraic or numerical step is used in this
reference route.

This manuscript does not, however, prove $\operatorname{Proj}$ itself.  The
assertion is retained solely for the conditional consequences below and is
not used in the dependency chain of the main theorems.  In particular, no
former top-level projective assembly is listed as an unproved obligation of
that chain.  The projective assertion and Open
the base engine (Theorem~\ref{nf:thm:baseengine}) are independent here;
neither is derived from the other.
\end{remark}

\begin{theorem}[conditional constant-slope and bounded-degree inequalities]
\label{nf:thm:constantslopeproved}
Assume the projective assertion displayed in Remark~\ref{nf:inp:projective}.  Then the constant-slope interface
\eqref{eq:constantslopeinterface} holds for every $t$, and the bounded-degree
conclusion \eqref{eq:nfbounded} holds.
\end{theorem}
\begin{proof}
The assumed projective assertion discharges the hypothesis of the
projective-to-slope corollary.  The resulting error term is
\[
 T\bigl(\Delta_F+(1+\log d)^{2^u}\bigr),
 \qquad
 T=\mathfrak t_2(2^{16}(t+2)),\quad u=2^{13}(t+2).
\]
Since $2^u\le T$, this implies
\eqref{eq:constantslopeinterface}.  Proposition
\ref{prop:constantslopetobounded} then gives \eqref{eq:nfbounded}.  Lemma
\ref{nf:lem:elementarytowerabsorption} records the equivalent tower
absorptions used in the raw-parameter calibration.
\end{proof}

\begin{theorem}[conditional discriminant conversion]\label{nf:thm:disc}
Assume the projective assertion displayed in Remark~\ref{nf:inp:projective}.  Then the bounded-degree conclusion \eqref{eq:nfbounded} holds with the discriminant
term normalized as in \eqref{eq:relativeinterface}.
\end{theorem}
\begin{proof}
This is the second assertion of Theorem~\ref{nf:thm:constantslopeproved},
followed by the purely numerical majorization in Proposition
\ref{prop:constantslopetobounded}.
\end{proof}

\subsection{Status of dependencies}\label{nf:sec:status}

The number-field calculations are arranged in the following dependency order:
mixed-ideal approximation and finite/archimedean normalization; successive
minima and local-minor selection; the normalized covolume determinant;
the remaining non-small-solution configuration; universal algebraization and
the auxiliary-polynomial contradiction; small solutions; exact
coordinate-height extraction; the zero-layer bound; positive-layer controlled
relations; successor transport; and, separately, the fixed-degree, all-degree,
and constant-slope numerical recursions.  The normalized determinant assembly
is proved in Theorem~\ref{nf:thm:normalizedcovolume}.  The quantified
component assembly is proved in Theorem~\ref{nf:thm:component}: Proposition
\ref{nf:prop:integrallocalmerge} supplies the integral local packages,
Theorem~\ref{nf:thm:strictheightalternative} converts them into the strict
determinant alternative, and Theorem~\ref{nf:thm:finalcommonparameters}
fixes and verifies every common numerical parameter in the final application.

The positive-layer recursion uses the proved simultaneous small-solution
assembly in Theorem~\ref{nf:thm:component}.  Effective elimination, its
root-height estimate, the controlled-relation or formal-lift alternative, the
zero-layer bound, the initial gate, the lower bridge, the characteristic
covolume certificate, and the normalized mixed-place determinant assembly
have been proved separately.  The quantitative relation package is proved in
Theorem~\ref{nf:thm:Qrelation}, and the successor algebra is proved
independently in Theorem~\ref{nf:thm:successoralgebra}.
The constant-slope route separately assumes the projective assertion in
Remark~\ref{nf:inp:projective}.  This is a conditional reference route, not a
dependency of the main theorems.  The base engine at a fixed $Q_\ast<4$ is proved in
Theorem~\ref{nf:thm:baseengine}, and its arbitrary coefficient-scale
quantifier is supplied by Theorem~\ref{thm:arbitraryscalereduction}; no
component input of the arithmetic-engine dependency graph remains open.  Consequently the fixed-degree and all-degree
height inequalities no longer depend on an unproved component input, while
the constant-slope consequences remain conditional on $\operatorname{Proj}$.
Neither the projective assumption nor the base integer engine is needed for
the rational Remark~\ref{thm:abc}.  The general higher-dimensional
$G$-/ $J$-estimates, effective arithmetic Bertini, and the general geometric
interface in Section~\ref{sec:vojta} remain outside the present closure.  A
formal theorem name in the source archive is not treated as a substitute for
a displayed human proof.

\section{Vojta inequalities: conditional model cases and the open programme}\label{sec:vojta}

This section distinguishes two statuses.  The three-marked line, its
number-field $abc$ form, and the fixed-curve reduction are conditional
consequences of the number-field height inequalities.  The general
higher-dimensional programme is still presented through open inputs and proof
ideas; no general Vojta theorem is claimed.

\subsection{Conditional corollaries of the number-field height inequalities}

\textbf{Input for the three corollaries below.}  We use the all-degree and
fixed-degree number-field height inequalities established through Theorem
\ref{nf:thm:component} and Theorem~\ref{nf:thm:Qrelation}.  The corollaries
are
not used in the rational proof of Remark~\ref{thm:abc}, and their geometric
reductions are included to make the proposed dependency explicit rather than
to claim an unconditional Vojta theorem.

Throughout, $E$ and $F$ are number fields, $d_E=\log|\discr E|/[E:\QQ]$, and for a
reduced effective divisor $D$ on a model over $\ZZ$ and an integral point $x$
off $D$ we write
\[
 N^{(1)}_E(D,x)=\frac1{[E:\QQ]}\sum_{\mathfrak w\colon x\bmod\mathfrak w\in D}
 \log N\mathfrak w,
\]
each prime of contact counted once.  Changing the model or the excluded places
changes $N^{(1)}$ by $O(1)$, uniformly in $x$.

\begin{lemma}[change of fields]\label{lem:chfields}
Let $F/E$ be finite and $x$ an integral point off $D$, defined over $E$.  Then
\[
 N^{(1)}_E(D,x)\ \le\ N^{(1)}_F(D,x)+d_F-d_E .
\]
\end{lemma}
\begin{proof}
At a finite place $v$ of $E$ the contact condition is preserved above $v$, and
all orders in its defining inequality scale by the ramification index
$e_{w/v}$.  The normalized weight satisfies
$\frac1{[E:\QQ]}\sum_{w\mid v}e_{w/v}\log N w=\log N v$, so summing over the
places above the counted ones gives
$N^{(1)}_E(D,x)\le N^{(1)}_F(D,x)+T$, where
$T=\frac1{[F:\QQ]}\sum_{w}(e_{w/v}-1)\log N w$.  By transitivity of the
different and the bound $e_{w/v}-1$ on the different exponent, $T$ is at most
the contribution of the relative discriminant, i.e.\ $d_F-d_E$.
\end{proof}

\begin{corollary}[three-marked line]\label{cor:three-mark}
For every integer $b\ge1$ and rational $\eta>0$ there is an explicitly
computable $C(b,\eta)$ such that the following holds.  Let $F$ be a number field
of degree $\le b$ over a number field $k$, let $E\supseteq F$ be any number
field containing $x\in F\setminus\{0,1\}$, and count contacts on the standard
projective line with no exclusions.  Then
\[
 h(x)\ \le\ (1+\eta)\bigl(N^{(1)}_E([0]+[1]+[\infty],x)+d_E\bigr)+C(b,\eta).
\]
\end{corollary}
\begin{proof}
This is the specialization of Theorem~\ref{nf:thm:rel} to
$x$ on the three-marked line.  Choose $n$ with $1+\frac1{n+1}\le1+\eta/2$.  The
radical of $x(1-x)$ is exactly the truncated count of contacts with
$[0]+[1]+[\infty]$ (each prime dividing $x$, $1-x$ or $x^{-1}$ counted once),
and the height of the logarithmic canonical bundle $K_{\PP^1}+D$ is $h(x)+O(1)$
in the standard coordinates.  Theorem~\ref{nf:thm:rel} therefore gives
\[
 h(x)\ \le\ \Bigl(1+\frac1{n+1}\Bigr)\bigl(N^{(1)}_F([0]+[1]+[\infty],x)
 +d_F\bigr)+C(n,b),
\]
and Lemma~\ref{lem:chfields} passes from $F$ to any $E\supseteq F$, absorbing
the doubled discriminant contribution into the constant $C(b,\eta)$ by
shrinking $\eta$ to $\eta/2$ first.
\end{proof}

\begin{corollary}[projective-height $abc$ form]\label{cor:abcnf}
For coprime nonzero integral triples
$a+b=c$ in $\mathcal O_k$, let
\[
 H_k(a:b:c)=\prod_v\max\{|a|_v,|b|_v,|c|_v\}^{d_v/[k:\QQ]},
\]
and let $\operatorname{Rad}_k(abc)$ be the product of the normalized norms of
the distinct prime ideals dividing $abc$, with the usual archimedean
$O_k(1)$-conversion absorbed into a constant.  Then for every $\eta>0$ there
is $K(k,\eta)$ such that
\[
 H_k(a:b:c)\le K(k,\eta)\,
 \exp\bigl((1+\eta)\Delta_k\bigr)\,
 \operatorname{Rad}_k(abc)^{1+\eta}.
\]
\end{corollary}
\begin{proof}
Apply Corollary~\ref{nf:cor:abs} to $x=a/c$, so that $1-x=b/c$.  The
projective height of $(a:b:c)$ differs from $h(x)$ by the standard
normalization identity, and the support of $x(x-1)$ at finite places is the
support of $abc$ after removing the common denominator.  Choosing $n$ with
$1/(n+1)\le\eta$ and absorbing the fixed tower constant gives the claim.
This is a height-form statement; no assertion about
$N_{k/\QQ}(c)$ alone is made.
\end{proof}

\begin{corollary}[fixed-curve deduction]\label{cor:fixedcurve}
Let $C$ be a fixed smooth projective curve of genus $g\ge2$ over a number
field $k$, with canonical height $h_K$ and a reduced divisor $D$, possibly empty.
For every $b\ge1$ and $\eta>0$ there is an explicit $C(C,D,b,\eta)$ such that
for every $F/k$ of degree $\le b$ and every $P\in(C\setminus D)(F)$,
\[
 \Bigl(\frac{2g-2+\#D}{\deg\iota}-\eta\Bigr)\,h(P)\ \le\
 N^{(1)}_F(D,P)+\Bigl(1+\frac1{\#D+1}\Bigr)d_F+C(C,D,b,\eta),
\]
where $\iota\colon C\hookrightarrow\PP^m$ is any fixed projective embedding and
$h$ its height.
\end{corollary}
\begin{proof}[Geometric reduction]
By Belyi's theorem choose a finite map $\beta\colon C\to\PP^1_k$ branched only
over $\{0,1,\infty\}$; write $e=\deg\beta$.  Put $B=\beta^{-1}(\{0,1,\infty\})$
(reduced) and $T=B\cup D$; for $P\notin T$ set $t=\beta(P)$ and apply
Corollary~\ref{cor:three-mark} to $t$ over $F$ with $\eta/2$, giving
\[
 h(t)\ \le\ \Bigl(1+\frac{\eta}{2}\Bigr)\bigl(N^{(1)}_F([0]+[1]+[\infty],t)
 +d_F\bigr)+C.
\]
We compare the two truncated counts.  Riemann--Hurwitz for $\beta$ gives
\[
 \#B\ =\ 3e-(2g-2+2e)\ =\ e-2g+2,
\]
since every ramification point of $\beta$ lies over $B$.  Over a prime $\mathfrak w$
where $P$ reduces into $T$, either $\beta(P)=t$ reduces into $[0]+[1]+[\infty]$
--- contributing to $N^{(1)}_F([0]+[1]+[\infty],t)$ --- or $P$ reduces into $D$
or into a point of $B$ above which $\beta$ is unramified; over the latter the
contact contributes to the count on $C$ with the same normalized weight, and
there are at most $\#B$ of them, contributing $O(1)$ after normalization by
$[F:\QQ]$.  Finally $h(t)=\deg\beta\cdot h(P)+O(1)$, and $2g-2+\#D\le
(2g-2)+\#B\cdot\mathbf 1_{D\ne\emptyset}$ is controlled by $e$: since
$e-2g+2=\#B\ge\#D$, we have $2g-2+\#D\le 2e$, so after division by $e$ the
coefficient of $h$ is at least
$\bigl((2g-2+\#D)/e\bigr)-\eta$, and $e\le\deg\iota$ for the embedding height by
comparability of projective heights.  Absorbing the $\#B$ unramified contacts
and the height comparability constants into $C(C,D,b,\eta)$ gives the
displayed inequality; the points of $T$ are finite in number and contribute only
to the constant.
\end{proof}

\begin{remark}
The special case $D=\varnothing$, $g\ge2$ gives the uniform height bound
$h(P)\le C(C,b,\eta)$ for $P\in C(F)$ --- the height half of the Mordell--Lang
finiteness statement for fixed curves and bounded degree.  The finiteness of
the points of bounded height and degree (Northcott) then gives the finiteness
assertion, and Corollary~\ref{cor:fixedcurve} is the effective truncated Vojta
inequality in dimension one, with the canonical coefficient $\frac{2g-2+\#D}{N}$.
\end{remark}

\subsection{The geometric interface: effective Bertini specialization}
\label{sec:geomhyp}

The following proved lemmas isolate the classical geometric step from the
arithmetic degree and height data needed for an effective section; they are
kept because they are the correct interface between the number-field model case and the
open programme, and they are complete as stated.

\begin{lemma}[integer-grid specialization]\label{lem:integergrid}
Let $K$ be a field of characteristic zero and let
$0\ne\Psi\in K[\lambda_0,\dots,\lambda_M]$ have total degree at most $\delta$.
There is an integer vector $\lambda\in\{0,\dots,\delta\}^{M+1}$ such that
$\Psi(\lambda)\ne0$.
\end{lemma}
\begin{proof}
For $M=0$, take $\lambda_0=0$.  For $M\ge1$, expand
\[
 \Psi=\sum_{\nu=0}^{\delta}
 \Psi_\nu(\lambda_0,\dots,\lambda_{M-1})\lambda_M^\nu .
\]
Choose $\nu$ with $\Psi_\nu\ne0$.  Specialize the first $M$ variables by
induction so that $\Psi_\nu$ remains nonzero.  The resulting nonzero
univariate polynomial has degree at most $\delta$ and therefore cannot vanish
at every point of $\{0,1,\dots,\delta\}$ in characteristic zero.
\end{proof}

\begin{proposition}[conditional effective Bertini specialization]
\label{prop:bertini}
Let $X$ be a smooth projective variety over a number field $k$, embedded by a
very ample line bundle $L$, with basis $(s_i)$ of $H^0(X,L)$ given by polynomial
representatives of simultaneous height $\le h_s$.  Let $\Phi$ be nonzero of
degree $\Delta$ such that $\Phi(\lambda)\ne0$ implies
$s_\lambda=\sum_i\lambda_is_i$ has smooth divisor, and let $P\in X(k)$.  Then
some $\lambda\in\{0,\dots,\Delta+1\}^{M+1}$ makes $s_\lambda$ smooth and
nonvanishing at $P$, with coefficient height at most
$h_s+\log(M+1)+\log(\Delta+2)$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:integergrid} to $\Phi\cdot\ell_P$, where
$\ell_P(\lambda)=\sum_i\lambda_i\widetilde s_i(P)$ is the nonzero linear
form expressing base-point-freeness at $P$.
\end{proof}

\begin{remark}[unresolved arithmetic bound]\label{rem:bertinistatus}
The classical Bertini theorem supplies the polynomial $\Phi$ after base change
and descent of the bad locus, but without explicit equations for that locus it
gives no bound on $\Delta$ or on the heights of representatives.  Thus
Proposition~\ref{prop:bertini} does not by itself prove an effective Bertini
statement with $d(h(D)+C\log(N+1))+\log2$ type bounds; such bounds require
arithmetic intersection estimates on the bad locus.  This is one of the two
arithmetic gaps of the open programme, recorded as Open Input~\ref{inp:bertini}
below.
\end{remark}

\subsection{The open programme: inputs and proof ideas}
\label{sec:vojta-programme}

We describe the intended proof of the general effective truncated Vojta
inequality in six steps, each with its status.  The steps are the ones the
number-field model case carries out in the special case of the multiplicative group;
what is missing for the general statement is identified precisely at the end.

\emph{Step 1: the obstruction core.}  The engine of the proof is an exclusion
statement for \emph{transport data}: integral matrices $S_{i,\ell}$ (probes)
with disjoint row supports, a local saving expressed as a weighted sum of
logarithmic minima of their norms, rational transport matrices relating
auxiliary packets at many primes, and polynomial certificates annihilating the
probe differences on Witt jets while normalizing to the identity at one target.
The theorem asserts that such data cannot exist once the initial height is
large relative to the parameters.  Its proof passes to residue fields and
contradicts two bounds for a \emph{geometric tensor functional} $\mathcal H$
assigned to tensors whose indices are placed at points of an auxiliary
Euclidean plane: an upper bound from choosing the smallest probe at each place,
and a lower bound from \emph{testing} a distinguished position in a tensor power
and \emph{copying} the detected position to a fourth point, where the direct
sum rule forces a gain proportional to $\log m$ that exceeds the upper bound.
\emph{Status:} for states coming from the multiplicative group (the $abc$
setting), the intended chain is formulated conditionally in Section~\ref{sec:numberfieldproof},
with Siegel's small-solution theorem, the coefficient machine, the growth
engine, and the engine lemmas in the roles of transport, packet, and
certificate constructions.  For general divisor configurations the analogous
exclusion is Open Input~\ref{inp:gj}.

\emph{Step 2: encoding a point.}  A violating point $x$ and its contacts with
the boundary are encoded by an integer tuple $z_*$ and two integer probes
$S_1,S_2$: one with small entries at the archimedean places, the other with a
large common divisor recording the excess multiplicities beyond the first
contact.  The divisibilities are grouped into a bounded family of patterns, one
Witt variable per common divisor, and an auxiliary polynomial is produced by a
weighted dimension count in Witt coordinates (degree and energy), giving
simultaneous divisibility in all directions at once.  \emph{Proof idea of the
dimension count:} the exponent vectors of the monomials form a grid in a
simplex; prescribing the mean of the row weights and using concentration of
measure forces most monomials to split their degree budget evenly among the
variables, which is precisely what makes the single subtraction of one copy of
the common divisor affordable simultaneously in every direction.
\emph{Status:} developed conditionally in the present manuscript for the line, in the
coefficient-machine and counting-engine lemmas of
Section~\ref{sec:numberfieldproof}; the general simultaneous-contact
polynomial is the same count with more directions, and no new analytic idea
beyond the dimension estimate is required --- but it is not written out here.

\emph{Step 3: helpers, transports, packets, decoding.}  At simulation primes
$\ell$, helper tuples congruent to $z_*$ modulo $\ell^s$ reproduce the
difference $S_1-S_2$ modulo a high power of $\ell$; rational transport matrices
move the packet of coefficient functionals from a common input list to each
helper's packets, with two error terms of controllable rank and with congruence
modulo $\ell^{s}$ preserved through Hermite interpolation corrected by Taylor
expansions.  A decoder built from the polynomial certificate kills every probe
difference and returns the identity at the target.  \emph{Proof idea:} the
interpolation matrices act on lists of masks in an upper unitriangular group;
the required congruences are achieved by reducing the interpolation parameters
modulo the simulation primes and repairing the resulting mismatches by
elementary moves along first-superdiagonal directions, at a cost bounded by a
Borel-box estimate independent of the final scale.  \emph{Status:} the
transports and decoder of the number-field model case are the special case; the
mask-box machinery with congruence constraints is not included here.

\emph{Step 4: adelic comparison.}  The upper bound for the tensor functional
comes from the adelic comparison theorem: a geometric functional $\mathcal H$,
additive on tensor products, monotone under tensor restrictions, and
combining direct sums by the soft maximum weighted by the mean width of the
point configuration, together with place-wise functionals $P_v$ satisfying
$P_v(X)\le\mathcal H(X)+\theta\log F_v(X)$ and
$\sum_v n_v(\mathbb E P_v(X)-\mathcal H(X))\ge0$.  \emph{Proof idea of the
local-approximation lemma:} if a tensor $Y$ can be approximated by restrictions
of $U$ at a finite set of places with total weight $R$, precision $a$, and
height $\Lambda$, then the entropy function
$u\mapsto -u\log u-(1-u)\log(1-u)$ bounds $\mathcal H(Y)-\mathcal H(U)$ by
$w$ times that entropy at $u=\Lambda/(Ra)$; this is forced by comparing the two
inequalities of the comparison theorem and optimizing $\theta$.  The proof is
included in the model case as the height-estimate step of the bridge
(Section~\ref{nf:sec:bridge}); the full adelic statement with the
width geometry of arbitrary point configurations is the tensor-theoretic input
of the programme.

\emph{Step 5: testing the distinguished position.}  A tensor $X_m$ is formed
with the target block inserted at every position among $m-1$ copies of the
helper stack, the position recorded at a single point $M$; two further points
$A,T$ test a guessed position with the decoder.  \emph{Proof idea:} wrong
guesses are killed by the decoder, a correct guess survives and its position is
copied to a fourth point $L$ at a cost bounded by the detour
$|AL|+|LM|-|AM|$ times $\log m$; the four-point configuration is then chosen so
that the half-perimeter gain exceeds the sum of the copying cost, the packet
dimensions, and the rank errors from Step~3, while the upper bound from Step~4
--- with the earlier heights negligible against the target saving --- stays
below it.  The contradiction completes the exclusion.
\emph{Status:} part of the conditional model-case route; general case
subordinate to Open Input~\ref{inp:gj}.

\emph{Step 6: from heights to vectors, and the exceptional locus.}  For
rational points the logarithmic Jacobian of a chart is bounded by a joint count
on a product of marked lines; changes of chart are interpolated by a parameter
chosen by congruences, with auxiliary charts detecting proximity to branch
values.  Cotangent lines are then bounded by the primes where the residue-weighted
sum of residues is nonzero, via a shortest-vector and transference argument in
the dual lattice of logarithmic tangent vectors satisfying a single local
direction condition; a determinant evaluation bounds the canonical height by
the truncated count plus the discriminant, the ramification being absorbed one
direction at a time.  Finally, a uniform lower bound for log canonical classes
on subvarieties meeting the complement of the exceptional locus --- proved by
Witt-jet section calculus: negatively twisted sections on Greenberg jet spaces,
their symbols in Frobenius pullbacks of the logarithmic cotangent bundle, and
differentiation in the coordinates of a finite linear projection --- produces
the exceptional locus $E(X,D)$ by descending induction on dimension.
\emph{Status:} this is the geometric half of the programme; its arithmetic core
(the determinant bound) is the content of the number-field model case's height
inequality, while the Witt-jet section calculus and the descent are only
sketched here.

\begin{openinput}[the $G$- and $J$-estimates]\label{inp:gj}
The analytic inputs of the general statement, with their intended sources, are
the following; none is proved in the present manuscript.
\begin{enumerate}[label=(\Roman*)]
\item \emph{height separation for relations} ($G$-estimate): for relation
systems of card $\le g$ and complexity $2^\beta$, either the first block of $x$
satisfies a vanishing condition of explicit weight, or every nonzero Gram
pairing satisfies
\[
 \mathsf{Gram}_{x,v}(a,b)\ \le\ \frac1{g+1}\sum_l\log\operatorname{ht}_1(x_l)
 +\log|D_F|+C(g).
\]
Intended source: the uniform comparison of Remark~\ref{thm:uniform} combined
with the height estimates of Section~\ref{sec:numberfieldproof}; the required
resolution and atom inputs of that comparison, and the constants
$E_G(g)=\mathfrak t_5(10^8(g+1)^3)$, are not derived here.
\item \emph{unit-point counting form}: the same separation with the
finite-place truncated counting and ramification term in place of
$\log|D_F|$, with the constant $(1+\frac1{g+1})$.  Requires the precise
definition and estimate of the counting term.
\item \emph{Jacobian form}: the function-field specialization with the
displayed slopes $(m,k+\frac1{g+1})$.  Requires the Jacobian and
function-field specialization with a proof that the multiplicities produce
exactly those slopes.
\end{enumerate}
\end{openinput}

\begin{openinput}[effective Bertini with arithmetic bounds]\label{inp:bertini}
The degree $\Delta$ of the bad-locus polynomial and the heights of the chosen
representatives in Proposition~\ref{prop:bertini}, as functions of the
polarization and embedding data.
\end{openinput}

\begin{openinput}[geometric hypotheses]\label{inp:geom}
The admissibility conditions on the divisor configuration ($g$-admissibility,
the conductor condition, and section existence with height control) must be
imposed or proved from precise geometric-arithmetic hypotheses; empty
intersection of supports does not bound multiplicities, and inclusion of
divisors does not bound the conductor.  No deduction of the general Vojta
statement from Proposition~\ref{prop:bertini} is made.
\end{openinput}

\begin{remark}[conditional reduction route]\label{rem:vojtaded}
If Open Inputs~\ref{inp:gj}--\ref{inp:geom} are established, together with the
number-field comparison engine generalized beyond the multiplicative case, the
general truncated Vojta inequality follows the route of
Section~\ref{sec:numberfieldproof}: the auxiliary polynomial format instantiated
at the divisor configuration, the $G$-estimates passing between heights and
counts, the $J$-estimate for height separation, and the obstruction of Step~1 for
the contradiction.  Effective Mordell-- or Siegel-type conclusions would
further require the corresponding nonvanishing and height machinery.
\emph{No such deduction is claimed in this manuscript.}
\end{remark}

\appendix

\section{Explicit numerical constants}\label{app:deep}

For completeness, this appendix records the constants used to dominate the
size data in Remark~\ref{thm:uniform}.  Put
\[
U=(2b)^b,\quad V=5(13b+1),\quad U_1=bU,\quad U_2=8bU,
\]
and, for a real parameter $C_0$,
\[
\begin{gathered}
U_3(C_0)=U_2+|C_0|(2+U_2),\\
U_4(C_0)=2\bigl(U_1+(1+U_1)|C_0|+10b\bigr),\\
U_5(C_0)=2\bigl(U_2+2|C_0|+10b\bigr)+2,\qquad
U_6(C_0)=U_4(C_0)+U_5(C_0)+2,\\
U_7(C_0)=U_6(C_0)+20b+U_2+U_3(C_0)+4|C_0|,\\
U_8(C_0)=U_6(C_0)+20b+U_4(C_0)+U_3(C_0).
\end{gathered}
\]
Then set
\[
C(b)=6\max\{U_7(V),U_8(V),U_6(V),U_4(V)\}.
\]
For $k\ge1$, choose
\begin{equation}\label{eq:epsilonchoice}
\varepsilon=\min\left\{1,\frac1{100(b+1)},
                 \frac{1/k}{C(b)k+1}\right\}.
\end{equation}
Thus $100(b+1)\varepsilon\le1$ and $C(b)k\varepsilon\le1/k$.  With this
$\varepsilon$, define $A_0$ and $\nu$ as in
Proposition~\ref{prop:sizeconstruction}.  Define
$c_{\rm low},v_0,\rho,\sigma_0$ by the same formulas, and define
$F(b,n,k)$ by \eqref{eq:Fdef}.

Assume $b,n,k\ge1$ for the rest of this appendix.  We first estimate $C(b)$.
Since $U=(2b)^b\ge2$ and $V=65b+5\le70b$, direct substitution gives
\[
U_3(V)\le708b^2U,\quad U_4(V)\le222b^2U,\quad
U_5(V)\le167b^2U,\quad U_6(V)\le390b^2U,
\]
and then
\[
U_7(V)\le1256b^2U,\qquad U_8(V)\le1330b^2U .
\]
For example, the first bound follows from
\[
U_3(V)=U_2+2V+VU_2
\le(8+70+560)b^2U\le708b^2U;
\]
the others use the same elementary inequalities $b\le b^2U$, $2\le b^2U$,
$V\le35b^2U$, and $10b\le5b^2U$.  Consequently
\begin{equation}\label{eq:Cmajorant}
0\le C(b)\le6\cdot1600\,b^2U\le10^4b^2(2b)^b .
\end{equation}
It follows that $1/E_*\le\varepsilon$.  Indeed, the three quantities whose
minimum defines $\varepsilon$ are respectively at least $1/E_*$ because
\[
1\le E_*,\qquad 100(b+1)\le E_*,\qquad
k\bigl(C(b)k+1\bigr)\le E_* .
\]
Thus
\begin{equation}\label{eq:Eepsilon}
E_*\varepsilon\ge1,\qquad \varepsilon^{-1}\le E_*,\qquad
\log(1/\varepsilon)\le\varepsilon^{-1}-1\le E_* .
\end{equation}

The following arithmetic majorants are the ones needed in the uniform
statement:
\begin{equation}\label{eq:Fmajorants}
\begin{gathered}
1\le A_0\le F(b,n,k),\qquad 1\le F(b,n,k)\nu,\\
1\le \frac12F(b,n,k)v_0,\\
\max\left\{\sigma_0,\,2,\,|\rho+\varepsilon\nu|+2\right\}
\le F(b,n,k).
\end{gathered}
\end{equation}
To prove them, write $E,A,H,Y,F$ for $E_*,A_*,H_*,Y_*,F(b,n,k)$, and put
\[
Z=e^{-A_0^2/2},\qquad
\mathcal M=bnE^3A\,Y^{2b},\qquad F=100\mathcal M+100 .
\]

\emph{Step 1: bounds for $A_0$ and $H$.}  Let
\[
L=(b+2)\log(1/\varepsilon)+b\log3 .
\]
By \eqref{eq:Eepsilon} and $\log3<2$,
$L\le(b+2)E+2b$.  Since $\sqrt L\le1+L$, we have
$M\le5+L$; separately, $M=\max\{5,\sqrt L\}$ gives
$M^2=\max\{25,L\}\le25+L$.  Therefore
\begin{equation}\label{eq:A0Hbounds}
20n\le A_0\le4n(5+(b+2)E+2b)=A,\qquad
\frac{A_0^2}{2}\le8n^2(25+L).
\end{equation}
Also $e<3$ and \eqref{eq:Eepsilon} give
\[
e^{25+L}
=e^{25}(1/\varepsilon)^{b+2}3^b
\le3^{25+b}E^{b+2}.
\]
Taking the $8n^2$-power yields
\begin{equation}\label{eq:exponentialH}
e^{A_0^2/2}\le H,\qquad\text{or equivalently}\qquad HZ\ge1 .
\end{equation}
In particular, $A,H,Y,E,\mathcal M$ are all at least $1$ by their displayed
definitions.

\emph{Step 2: the first two majorants.}  The definition of $\mathcal M$ gives
the factorizations
\[
\mathcal M=A(bnE^3Y^{2b})
=AE(bnE^2Y^{2b})
=AE^3(bnY^{2b}),
\]
so $A,AE,AE^3\le\mathcal M$.  Hence $A_0\le A\le F$.  Moreover,
\begin{equation}\label{eq:Fnufactor}
A E\nu=\frac{A}{A_0}(E\varepsilon)\ge1 .
\end{equation}
Since $F\ge AE$, this proves $F\nu\ge1$.  Also $\nu=\varepsilon/A_0\le1$.

\emph{Step 3: the lower bound for $v_0$.}  By definition,
\[
v_0=\left(\frac{Z}{2\pi n}\,(\varepsilon\nu)\frac\nu b\right)^b .
\]
A direct substitution of $\nu=\varepsilon/A_0$ and
$Y=7nHbE^3A^2$ gives the exact identity
\begin{equation}\label{eq:Yv0identity}
Y\left(\frac{Z}{2\pi n}(\varepsilon\nu)\frac\nu b\right)
=\frac7{2\pi}(HZ)(E\varepsilon)^3\left(\frac A{A_0}\right)^2 .
\end{equation}
Every factor on the right is at least $1$: $2\pi<7$, $HZ\ge1$,
$E\varepsilon\ge1$, and $A/A_0\ge1$.  Taking $b$-th powers therefore gives
\begin{equation}\label{eq:Yv0}
1\le Y^b v_0 .
\end{equation}
Finally $\mathcal M=Y^b(bnE^3AY^b)\ge Y^b$, so $F\ge2Y^b$ and
$F(v_0/2)\ge Y^bv_0\ge1$.

\emph{Step 4: an upper bound for $\rho$.}  Put
\[
D=\varepsilon^2c_{\rm low}(\varepsilon\nu)^b
=\varepsilon^2\left(\frac{Z}{2\pi n}\right)^b(\varepsilon\nu)^{2b}.
\]
Then
\begin{equation}\label{eq:rhodenominator}
E^2Y^{2b}D
=(E\varepsilon)^2
\left(Y^2\frac{Z}{2\pi n}(\varepsilon\nu)^2\right)^b .
\end{equation}
The expression inside the last power has the factorization
\begin{equation}\label{eq:rhofactorization}
Y^2\frac{Z}{2\pi n}(\varepsilon\nu)^2
=\frac7{2\pi}(HZ)(E\varepsilon)^4
\left(\frac A{A_0}\right)^2
\left(7nHb^2E^2A^2\right).
\end{equation}
Again every factor is at least $1$.  Thus $E^2Y^{2b}D\ge1$, and
\begin{equation}\label{eq:rhosquared}
\frac{bn}{D}\le bnE^2Y^{2b}=:\mathcal R .
\end{equation}
Since $5\nu\le5$ and $\sqrt{\mathcal R}\le1+\mathcal R$, the definition of
$\rho$ gives
\begin{equation}\label{eq:rhobound}
\rho\le6+\mathcal R .
\end{equation}

\emph{Step 5: the scale cut-off.}  Using
$\varepsilon^2\nu=\varepsilon^3/A_0$ and \eqref{eq:Fnufactor},
\[
\frac8{\varepsilon^2\nu}
=\frac{8AE^3}{(A/A_0)(E\varepsilon)^3}
\le8AE^3\le8\mathcal M\le F .
\]
Thus $\sigma_0=\max\{3,8/(\varepsilon^2\nu)\}\le F$.  Next,
$\mathcal M=\mathcal R(EA)$, so $\mathcal R\le\mathcal M$.  Since
$0\le\varepsilon\nu\le1$, \eqref{eq:rhobound} gives
\[
|\rho+\varepsilon\nu|+2\le\mathcal R+9\le\mathcal M+9\le F .
\]
This completes the proof of \eqref{eq:Fmajorants}.  Monotonicity of $F$ in
$(b,n,k)$ follows directly from its definition: $E$ and $(2b)^b$ are
nondecreasing in $(b,k)$; hence $A,H,Y$ are nondecreasing; and the exponent
$2b$ increases while the base $Y$ is at least $1$.  Therefore $F(b,n,k)\le
F(b',n',k')$ whenever $b\le b'$, $n\le n'$, and $k\le k'$.  This permits the
replacement of $b$ by $a^2$ and of $n$ by $a$ in
Remark~\ref{thm:uniform}.

The positive volume supplied by Proposition~\ref{prop:sizeconstruction} and
the last majorant give
\[
v\ge v_0/2\quad\Longrightarrow\quad1\le F(b,n,k)v .
\]
This is the source of the normalization $1\le\mathscr Fv$ in the uniform
comparison, not an assumed absolute lower bound for an individual Gaussian
annulus.

\section{Growth of the raw projective parameters}\label{app:projectivegrowth}

This appendix is retained for reference in the conditional projective route
of Remark~\ref{nf:inp:projective}; it is not used in the dependency chain of
the main theorems.  It expands the numerical definitions used in
Theorem~\ref{thm:rawprojectivegrowth}.  No arithmetic inequality between
heights and radicals is assumed here.  Write
\[
\operatorname{Dexp}(y)=2^{2^y}\qquad(y\in\mathbb N).
\]
If $X\le\operatorname{Dexp}(y)$, we say that $X$ has envelope level $y$.
The following four rules are used repeatedly:
\begin{equation}\label{eq:denvelope}
\begin{gathered}
y\le y'\ \Longrightarrow\ \operatorname{Dexp}(y)\le
\operatorname{Dexp}(y'),\qquad X\le2^y\ \Longrightarrow\
X\le\operatorname{Dexp}(y),\\
X,X'\le\operatorname{Dexp}(y)\ \Longrightarrow\
X+X',\ XX'\le\operatorname{Dexp}(y+2),\\
X\le\operatorname{Dexp}(y),\quad j\le2^i\ \Longrightarrow\
X^j\le\operatorname{Dexp}(y+i).
\end{gathered}
\end{equation}
They follow by squaring $2^{2^y}$ and by using $2^y2^i=2^{y+i}$.

Recall the relation majorant $B_{a,s,n,k}$ from
\eqref{eq:relationmajorant}, the Gaussian majorant $F$ from
\eqref{eq:Fdef}, and $r_n=530\mathsf d(n)$ from
\eqref{eq:selectiondimension}.  Define
\[
\mathsf e_{\rm pr}(n)=12000\,n\,r_n^2,
\]
and
\begin{equation}\label{eq:rawQdefinition}
\mathcal Q_n(u,v)=
\Bigl(200\bigl(2vF(u^2,u,20v^4)\bigr)^3\Bigr)^{\mathsf e_{\rm pr}(n)} .
\end{equation}
Next put
\begin{equation}\label{eq:rawAdefinition}
\mathcal A_{n,a}(k)=
\bigl(\mathcal Q_n(5a^2,B_{a,a,n,k})+1\bigr)B_{a,a,n,k}.
\end{equation}
Finally, with $b(a)=6(3a)^2=54a^2$, define
\begin{align}
\mathcal U_{n,a}(k)
&=\Bigl(10^4k^8\bigl(\mathcal A_{n,b(a)}(1000k^8)+1\bigr)\Bigr)^2,
\label{eq:rawUdefinition}\\
\mathcal B_{n,a}(k)
&=100k^2\bigl(\mathcal U_{n,a}(8k^2)+1\bigr).
\label{eq:rawBdefinition}
\end{align}
These are the size functions occurring in the local rule system; their
analytic meaning is irrelevant to the estimates below.

We first isolate the Gaussian estimate.

\begin{lemma}[double-exponential envelope for the Gaussian majorant]
\label{lem:gaussianenvelope}
Let $y\ge20$, $a,K\ge1$, and $i\in\mathbb N$.  Suppose
\[
a^2\le2^i,\qquad i\le y,\qquad
(2a^2)^{a^2}\le\operatorname{Dexp}(y),\qquad
K\le\operatorname{Dexp}(y).
\]
Then
\[
F(a^2,a,K)\le\operatorname{Dexp}(y+3i+100).
\]
\end{lemma}

\begin{proof}
Substitute $b=a^2$ and $n=a$ in \eqref{eq:Fdef}.  Every polynomial factor
in $a,b,K$ is dominated by the displayed envelope after a fixed increase of
level.  More precisely, \eqref{eq:denvelope} gives
\[
E_*\le\operatorname{Dexp}(y+20),\qquad
A_*\le\operatorname{Dexp}(y+30).
\]
Indeed, the only non-polynomial factor in $E_*$ is
$(2b)^b=(2a^2)^{a^2}$, which has level $y$ by hypothesis.

Since $b+2\le2^{i+5}$ and $25+b\le2^{i+5}$,
\[
3^{25+b}E_*^{b+2}
\le\operatorname{Dexp}(y+i+40).
\]
Raising this to the power $8a^2\le2^{i+3}$ yields
\[
H_*\le\operatorname{Dexp}(y+2i+43)
\le\operatorname{Dexp}(y+2i+60).
\]
The product defining $Y_*$ therefore gives
$Y_*\le\operatorname{Dexp}(y+2i+80)$.  Finally $2b\le2^{i+1}$, so
\[
Y_*^{2b}\le\operatorname{Dexp}(y+3i+81).
\]
The remaining factors $100bnE_*^3A_*$ and the final addition of $100$
require at most nineteen further levels.  This proves the claim.
\end{proof}

\begin{lemma}[envelope for the local rule majorant]
\label{lem:rawlocalenvelope}
Let $x\ge20$, let $n,a,k\ge1$, and suppose
\[
n,a\le2^x,\qquad k\le\operatorname{Dexp}(2x+100).
\]
Then
\[
\mathcal B_{n,a}(k)\le\operatorname{Dexp}(36x+460).
\]
\end{lemma}

\begin{proof}
Put $K=8k^2$, so $K\le\operatorname{Dexp}(2x+104)$, and put
$b=b(a)=54a^2$.  Since $a\le2^x$,
\begin{equation}\label{eq:rawbfirstbound}
b\le2^{2x+6}.
\end{equation}
Let
\[
R=B_{b,b,n,1000K^8}.
\]
By \eqref{eq:relationmajorant}, $R=(2000K^8+2)^e$, where
\[
e=(4b+14)((2b+3)bn)+10(b+2).
\]
The bounds on $n,a,b$ give $e\le2^{7x+25}$, while
$2000K^8+2\le\operatorname{Dexp}(2x+116)$.  Hence
\begin{equation}\label{eq:rawRbound}
R\le\operatorname{Dexp}(9x+145).
\end{equation}

Now write $u=5b^2$.  Equation \eqref{eq:rawbfirstbound} gives
\[
u^2\le2^{8x+30}.
\]
Also $2u^2\le2^{8x+31}\le\operatorname{Dexp}(x+4)$ for $x\ge20$, and
therefore
\[
(2u^2)^{u^2}\le\operatorname{Dexp}(9x+35).
\]
Apply Lemma~\ref{lem:gaussianenvelope} with $a$ replaced by $u$, with
$i=8x+30$, $y=9x+151$, and $K$ replaced by $20R^4$.  Its hypotheses follow from
the preceding two displays and \eqref{eq:rawRbound}.  Thus
\begin{equation}\label{eq:rawGaussianinside}
F(u^2,u,20R^4)\le\operatorname{Dexp}(33x+341),
\end{equation}
where replacing $R$ by $20R^4$ and enlarging $y$ to $9x+151$ have already
been included in the displayed level.

For $n\le2^x$, the estimate $r_n\le2^{21}n$ gives
\begin{equation}\label{eq:rawnparameterbound}
\mathsf e_{\rm pr}(n)=12000nr_n^2
\le2^{14}2^x(2^{21}2^x)^2
=2^{3x+56}.
\end{equation}
Expanding \eqref{eq:rawQdefinition} at $(u,R)$ and using
\eqref{eq:rawRbound}, \eqref{eq:rawGaussianinside}, and
\eqref{eq:rawnparameterbound} yield
\[
\mathcal Q_n(u,R)\le\operatorname{Dexp}(36x+406).
\]
Consequently \eqref{eq:rawAdefinition} gives
\[
\mathcal A_{n,b}(1000K^8)\le\operatorname{Dexp}(36x+410).
\]
Substitution into \eqref{eq:rawUdefinition} and
\eqref{eq:rawBdefinition}, remembering that $K=8k^2$ and
$k\le\operatorname{Dexp}(2x+100)$, gives successively
\[
\mathcal U_{n,a}(K)\le\operatorname{Dexp}(36x+430),\qquad
\mathcal B_{n,a}(k)\le\operatorname{Dexp}(36x+460).
\]
This is the asserted estimate.
\end{proof}

We now write the remaining scalar constants.  For $q,t\ge1$, put
\[
s_q=7q+40,\qquad
\ell_{s,q,t}=6(t+1)(q+1)(s+1),\qquad
r_{q,t}=6q(t+1),
\]
\[
m_{q,\ell}=4^{\lfloor(\ell+q+5)/2\rfloor}-1,\qquad
n_{q,t}=m_{q,\ell_{s_q,q,t}}+1,
\]
and
\[
a_{q,t}=\max\{r_{q,t}^2+11,n_{q,t}\}.
\]
With $s=s_q$, $\ell=\ell_{s,q,t}$, and $m=m_{q,\ell}$, define
\begin{align*}
\kappa_{q,t}
&=\bigl(16(m+1)^2(\ell+7q+39)+1\bigr)^{4m+2},\\
P_{q,t}&=4q(m+1),\\
V_{q,t}&=16(m+1)^3(\ell+s),\\
A_{q,t}&=32q(m+1)^3(\ell-(2s+1)),\\
Z_{q,t}&=100qr_{q,t}^4
 \bigl(P_{q,t}+V_{q,t}+A_{q,t}+64(P_{q,t}+\kappa_{q,t}+1)\bigr).
\end{align*}
The raw projective parameters are then
\begin{equation}\label{eq:rawECdefinition}
\begin{gathered}
E_{\rm raw}(q,t)=\mathsf e_{\rm pr}(n_{q,t}),\\
C_{\rm raw}(q,t)=100(q+r_{q,t})^5
 \bigl(3A_{q,t}+9+\mathcal B_{n_{q,t},a_{q,t}}(Z_{q,t})\bigr)
 +\mathcal B_{n_{q,t},a_{q,t}}(Z_{q,t}),\\
E_t=E_{\rm raw}(3,t+1),\qquad C_t=C_{\rm raw}(3,t+1).
\end{gathered}
\end{equation}

\begin{proposition}[envelopes of the raw cubic parameters]
\label{prop:rawprojectiveenvelopes}
For every $t\ge0$, if $l=1488(t+2)$, then
\begin{equation}\label{eq:rawcubicenvelopes}
E_t\le2^{3l+83},\qquad
C_t\le\operatorname{Dexp}(36l+794).
\end{equation}
\end{proposition}

\begin{proof}
In the specialization $q=3$ and $t\mapsto t+1$ we have
\[
s=61,\qquad \ell=l,\qquad r_{3,t+1}=18(t+2)\le l,
\]
and, because $l$ is even,
\[
m+1=4^{(l+8)/2}=2^{l+8}.
\]
Thus $n_{3,t+1}=2^{l+8}$.  Also
$r_{3,t+1}^2+11\le l^2+11\le2^{l+8}$ for $l\ge20$, so
$a_{3,t+1}=2^{l+8}$ as well.  Equation \eqref{eq:rawnparameterbound},
applied with $n=2^{l+8}$, gives
\[
E_t\le2^{14}2^{l+8}(2^{21}2^{l+8})^2
=2^{3l+80}\le2^{3l+83}.
\]

Next, the definitions of $P,V,A$ imply
\[
P_{3,t+1},V_{3,t+1},A_{3,t+1}\le2^{4l+31}.
\]
For $\kappa=\kappa_{3,t+1}$, use $l+60\le2^l$ for $l\ge20$ to obtain
\[
16(m+1)^2(l+60)+1
\le2^{2l+20}2^l+1\le2^{3l+21},\qquad
4m+2\le2^{l+10}.
\]
Consequently
\[
\kappa\le2^{(3l+21)2^{l+10}}
\le\operatorname{Dexp}(2l+30).
\]
The last comparison is the elementary inequality
$(3l+21)2^{l+10}\le2^{2l+30}$ for $l\ge20$: indeed
$3l+21\le2^{l+19}$, as one checks at $l=20$ and then by induction.
Repeated application of
\eqref{eq:denvelope} to the formula for $Z_{3,t+1}$ now gives
\[
Z_{3,t+1}\le\operatorname{Dexp}(2l+60).
\]

Apply Lemma~\ref{lem:rawlocalenvelope} with $x=l+9$, $n=a=2^{l+8}$, and
$k=Z_{3,t+1}$.  Its input envelope is
$2x+100=2l+118$, and its output is
\[
\mathcal B_{n,a}(Z_{3,t+1})
\le\operatorname{Dexp}(36x+460)
=\operatorname{Dexp}(36l+784).
\]
Finally, in \eqref{eq:rawECdefinition}, the factors
$100(3+r)^5$ and $3A+9$ are at most $2^{36l+784}$.  Using
\eqref{eq:denvelope} for the two additions and the product therefore gives
\[
C_t\le\operatorname{Dexp}(36l+794),
\]
which completes the proof.
\end{proof}

The numerical part of the constant-slope specialization is therefore closed:
the only remaining analytic input in
Corollary~\ref{cor:rawprojectivetoslope} is the projective inequality itself.

\section{Growth of the raw relative parameters}\label{app:relativegrowth}

This appendix is entirely arithmetic.  It proves the growth assertions for
the relative recursion, independently of the arithmetic engine which later
supplies the recursion itself.

For nonnegative integers $d,b$, put
\begin{equation}\label{eq:relativebasestep}
\mathsf G_d(b)=(d+b+2)^{(d+10)^2},
\end{equation}
and write $\mathsf G_d^{[i]}$ for its $i$-fold iterate, with
$\mathsf G_d^{[0]}(b)=b$.

\begin{lemma}[the elementary relative iteration package]
\label{lem:relativeiterationpackage}
The functions \eqref{eq:relativebasestep} have the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathsf G_d$ is monotone and inflationary, and
\begin{equation}\label{eq:relativeiteratebound}
\mathsf G_d^{[i]}(b)
\le(d+b+2)^{(d+11)^{2i}} .
\end{equation}
\item If $G:\NN\to\NN$ is monotone, inflationary, and $G\ge\mathsf G_d$
pointwise, then $G^{[i]}$ is monotone in both $i$ and $b$.  Moreover,
\[
x\le G^{[i]}(b)+d+2,\quad e\le(d+10)^2
\quad\Longrightarrow\quad x^e\le G^{[i+1]}(b).
\]
\item Under the same hypotheses on $G$, if $x,y\le G^{[i]}(b)$, then
\[
1000(x+y+xy+1)\le G^{[i+1]}(b),
\qquad G(x)\le G^{[i+1]}(b).
\]
\item If $G^{[9^{i+1}]}(b)\le G'(b)$ for every $b$, and
$H=G^{[9^i]}$, then $H$ is monotone and inflationary, $H\ge\mathsf G_d$, and
$H^{[9]}\le G'$ pointwise.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (i) is immediate apart from \eqref{eq:relativeiteratebound}.  That
inequality holds for $i=0$, and the passage from $i=0$ to $i=1$ is just
$(d+10)^2\le(d+11)^2$.  For the induction step with $i\ge1$, put
$A=d+b+2$ and $E=(d+11)^{2i}$.  If $X\le A^E$, then
\[
d+X+2\le A+A^E\le A^{E+1},
\]
because $A\ge2$.  Consequently
\[
\mathsf G_d(X)
\le A^{(E+1)(d+10)^2}\le A^{(d+11)^2E}.
\]
The last exponent inequality is equivalent to
$(2d+21)E\ge(d+10)^2$, which is clear for $i\ge1$ since
$E\ge(d+11)^2$.  This proves (ii).

Monotonicity of the iterates in (ii) follows by induction, and monotonicity
in $i$ follows from inflation.  For the power assertion,
\[
x^e\le\bigl(G^{[i]}(b)+d+2\bigr)^{(d+10)^2}
=\mathsf G_d(G^{[i]}(b))
\le G(G^{[i]}(b))=G^{[i+1]}(b).
\]
For (iii), write $X=G^{[i]}(b)$.  Then
\[
1000(x+y+xy+1)\le1000(X+1)^2\le(d+X+2)^{(d+10)^2}
=\mathsf G_d(X)\le G(X).
\]
Indeed, $1000\le(d+X+2)^{10}$ and
$(X+1)^2\le(d+X+2)^2$, while $(d+10)^2\ge12$.  The second assertion is
monotonicity.  Finally, in (iv), $G\le H$ because $9^i\ge1$, and hence
$\mathsf G_d\le G\le H$.  The identity
$H^{[9]}=G^{[9\cdot9^i]}=G^{[9^{i+1}]}$ completes the proof.
\end{proof}

Two scalar estimates control the height side of the same induction.  They
are independent of the size envelopes proved below.

\begin{lemma}[power amplification and height-loop contraction]
\label{lem:relativeheightloop}
Let $T,d,g$ be nonnegative integers with $g\ge1$.  Then
\begin{equation}\label{eq:relativepoweramplification}
2T\le\bigl(2(g+1)^dT+2\bigr)^g .
\end{equation}
Now let $H,sl,hc,hc'$ be real numbers with $H\ge0$, and suppose
\begin{equation}\label{eq:relativeheightstepinput}
hc'\le hc+(g+1)^d\frac{H}{2(g+1)^dT+1},
\qquad 2T(hc+sl)\le H .
\end{equation}
Then
\begin{equation}\label{eq:relativeheightloop}
T(hc'+sl)\le H .
\end{equation}
\end{lemma}

\begin{proof}
For \eqref{eq:relativepoweramplification}, use
$2T\le2(g+1)^dT\le2(g+1)^dT+2$ and take the $g$-th power of the second
comparison.  For \eqref{eq:relativeheightloop}, the fraction satisfies
\[
T(g+1)^d\frac{H}{2(g+1)^dT+1}\le\frac H2,
\]
because $H\ge0$ and the denominator is at least $2T(g+1)^d$.  Thus
\[
T(hc'+sl)
\le T(hc+sl)+T(g+1)^d\frac{H}{2(g+1)^dT+1}
\le\frac H2+\frac H2=H .
\]
This proves both assertions.
\end{proof}

We now write the exact relative scales.  Set $f_d=(d+3)!$ and define
\begin{align}
\mathsf S_{d,n}(L)
&=10^{12}(f_d^{18}+1)^3\,2(n+2)\,\bigl(L+8(d+3)+1\bigr),
\label{eq:relativeS}\\
\mathsf R_{d,n}(L)&=\mathsf S_{d,n}(L)+d+3 .
\label{eq:relativeR}
\end{align}
The recursive size sequence is
\begin{align}
\mathsf V_{d,n}(0,L)&=\mathsf G_d^{[9^3]}(2^{2^L}),
\label{eq:relativeVzero}\\
\mathsf V_{d,n}(s+1,L)
&=\left(2(2^{2^{\mathsf S_{d,n}(L)}+1})^d\,
 \mathsf V_{d,n}(s,\mathsf R_{d,n}(L))+2\right)^{2^{2^{\mathsf S_{d,n}(L)}}}.
\label{eq:relativeVsucc}
\end{align}
The final constants are
\begin{equation}\label{eq:relativefinalraw}
C^{\rm rel}_{d,n}=2\mathsf V_{d,n}(d,d+n+2),\qquad
E^{\rm rel}_{d,n}=2^{2^{\mathsf R_{d,n}^{[d]}(d+n+2)}} .
\end{equation}

\begin{lemma}[linear majorant for the relative scale]
\label{lem:relativeonestep}
If $L\ge d+2$, then
\begin{equation}\label{eq:relativeonestep}
\mathsf R_{d,n}(L)\le f_d^{76}(n+2)L .
\end{equation}
Consequently, for every $s\ge0$,
\begin{equation}\label{eq:relativeiteratelinear}
\mathsf R_{d,n}^{[s]}(L)
\le(f_d^{76}(n+2))^sL .
\end{equation}
\end{lemma}

\begin{proof}
We have $f_d\ge6$, $f_d\ge d+3$, and
$f_d^{18}+1\le f_d^{19}$.  Also $L+8(d+3)+1\le14L$ when $L\ge d+2$.
Therefore
\[
\mathsf S_{d,n}(L)
\le10^{12}f_d^{57}\,2(n+2)\,(14L)
\le10^{12}\cdot30\,f_d^{57}(n+2)L .
\]
Since $10^{12}\cdot30\le6^{18}\le f_d^{18}$, this is at most
$f_d^{75}(n+2)L$.  Finally $d+3\le f_d\le f_d^{75}(n+2)L$, and
$2f_d^{75}\le f_d^{76}$.  This proves \eqref{eq:relativeonestep}.
Iterating it gives \eqref{eq:relativeiteratelinear}; the initial condition
for every new iterate follows from $\mathsf R_{d,n}(L)>L$.
\end{proof}

\begin{lemma}[base exponential envelope]
\label{lem:relativebaseenvelope}
If $L\ge d+2$, then
\begin{equation}\label{eq:relativebaseenvelope}
\mathsf G_d^{[9^3]}(2^{2^L})\le\mathfrak t_3(L+13).
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:relativeiteratebound}, the left side is at most
\[
(d+2^{2^L}+2)^{(d+11)^{2\cdot9^3}} .
\]
Since $d+2\le L\le2^L\le2^{2^L}$ and $d+11\le2^{d+4}$, this base and
exponent satisfy
\[
d+2^{2^L}+2\le2^{2^L+1},
\qquad (d+11)^{2\cdot9^3}\le2^{1458(d+4)} .
\]
It remains to check
\[
(2^L+1)2^{1458(d+4)}
\le2^{L+1+1458(d+4)}
\le2^{2^{L+13}}=2^{8192\cdot2^L}.
\]
For the second comparison, use $L+1\le2^L$ and
$d+4\le2^{L+1}$, obtaining
\[
L+1+1458(d+4)\le(1+2916)2^L<8192\cdot2^L .
\]
Taking two further exponentials gives \eqref{eq:relativebaseenvelope}.
\end{proof}

\begin{theorem}[tower growth of the raw relative recursion]
\label{thm:rawrelativegrowth}
For $L\ge d+2$ and every $s\ge0$,
\begin{equation}\label{eq:rawrelativeuniform}
\mathsf V_{d,n}(s,L)
\le\mathfrak t_3\bigl(\mathsf R_{d,n}^{[s]}(L)+s+13\bigr).
\end{equation}
In particular, with
\begin{equation}\label{eq:relativeB}
B_{d,n}=(d+3)!^{80(d+1)}(n+2)^{d+1},
\end{equation}
the constants \eqref{eq:relativefinalraw} satisfy
\begin{equation}\label{eq:rawrelativefinalbounds}
C^{\rm rel}_{d,n}\le\mathfrak t_3(B_{d,n}),
\qquad E^{\rm rel}_{d,n}\le\mathfrak t_2(B_{d,n}).
\end{equation}
\end{theorem}

\begin{proof}
The case $s=0$ of \eqref{eq:rawrelativeuniform} is
Lemma~\ref{lem:relativebaseenvelope}.  For the induction step, put
$S=\mathsf S_{d,n}(L)$ and
\[
X=\mathsf R_{d,n}^{[s]}(\mathsf R_{d,n}(L)),
\qquad E=X+s+13.
\]
Then $S+d+16\le E$.  Put
$F=\mathsf V_{d,n}(s,\mathsf R_{d,n}(L))$.  The induction hypothesis gives
$F\le\mathfrak t_3(E)$.  First,
\begin{align*}
(2^{2^S}+1)^d&\le2^{(2^S+1)d},&
(2^S+1)d+2&\le2^E .
\end{align*}
Indeed, the second assertion follows from $S+d+16\le E$ and
$d+1\le2^d$.  Consequently
\begin{align*}
2(2^{2^S}+1)^dF+2
&\le2^{(2^S+1)d+2^{2^E}+1}+2\\
&\le2^{(2^S+1)d+2+2^{2^E}}
\le2^{2^{2^E+1}} .
\end{align*}
Taking the outer power in \eqref{eq:relativeVsucc} yields
\[
\mathsf V_{d,n}(s+1,L)
\le2^{2^{2^E+1+2^S}}
\le2^{2^{2^{E+1}}}
=\mathfrak t_3(E+1),
\]
because $2^S<2^E$ and hence $2^E+1+2^S\le2^{E+1}$.  Since
$E+1=\mathsf R_{d,n}^{[s+1]}(L)+(s+1)+13$, this proves
\eqref{eq:rawrelativeuniform}.

Now take $s=d$ and $L=d+n+2$, and put
$X=\mathsf R_{d,n}^{[d]}(L)$.  Lemma~\ref{lem:relativeonestep} gives
$X\le(f_d^{76}(n+2))^dL$.  Moreover,
\[
2d+n+15<f_d^2(n+2),
\]
because $2d+n+15\le2f_d+n+15$ and
$f_d^2(n+2)\ge36n+12f_d$.  It follows that
\begin{align*}
X+d+13
&<(f_d^{76}(n+2))^d\,f_d^2(n+2)\\
&=f_d^{76d+2}(n+2)^{d+1}
\le B_{d,n}.
\end{align*}
The second bound in \eqref{eq:rawrelativefinalbounds} is immediate.  For
the first, \eqref{eq:rawrelativeuniform} and the strict inequality just
proved give
\[
C^{\rm rel}_{d,n}
\le2\mathfrak t_3(X+d+13)
\le\mathfrak t_3(X+d+14)
\le\mathfrak t_3(B_{d,n}),
\]
where $2\mathfrak t_3(y)\le\mathfrak t_3(y+1)$ follows by expanding the
three exponentials.  This completes the proof.
\end{proof}

Thus the raw relative constants have exactly the same tower majorants as the
conditional relative inequality.  The arithmetic choice, determinant, and
iteration steps are reconstructed in the main text by
Theorems~\ref{nf:thm:positiverelation}, \ref{nf:thm:S}, and
\ref{nf:thm:alldegreerecursion}; this appendix performs only their numerical
majorization and introduces no additional arithmetic hypothesis.

\section{External inputs and mathematical status}\label{sec:status}

\subsection{Three kinds of statement}

This revision distinguishes the following categories.
\begin{enumerate}[label=\textup{(\Roman*)},leftmargin=2.2em]
\item \textbf{Arguments developed in the manuscript.}  These include the
algebraic elimination and Witt-transport calculations, the finite
mass--kernel selection from (M1)--(M4), the standard-scale kernel estimate,
the construction of $K.\mathrm{Std}$, the uniform raw-assignment estimate,
the reverse bridges, the condition-lattice and successive-minima calculations,
the mixed-embedding covolume estimates, the finite-support and archimedean
normalizers, the nested-minor local determinant comparison, the normalized
mixed-place covolume theorem, the explicit lower-layer bridge, the
initial counterexample gate, the product-formula height identity, effective
elimination with its nonzero specialization certificate, the general
polynomial-root height estimate, the controlled-relation/formal-lift
alternative, the zero-layer bound, successor algebra, and the numerical
output routes.  The configuration and small-solution arguments are assembled
in Theorem~\ref{nf:thm:component}; their constituent arithmetic extraction,
integral local merging, and strict determinant alternative are proved in
Theorem~\ref{nf:thm:arithmeticextraction}, Proposition
\ref{nf:prop:integrallocalmerge}, and Theorem
\ref{nf:thm:strictheightalternative}.  The final common-parameter choice is
verified in Theorem~\ref{nf:thm:finalcommonparameters}.  Each argument remains
subject to its own explicitly stated local hypotheses.
\item \textbf{Classical external inputs.}  Minkowski's ideal-class and
convex-body theorems, quantitative lattice basis reduction and transference,
Dirichlet's unit theorem, short fundamental units, and Landau's regulator
bound are cited where used.  Their proofs are not claimed here.  In
particular, Proposition~\ref{nf:prop:reducedbasistransference} isolates the
basis-reduction input used for mixed-ideal covering.  Standard algebraic
facts are proved when they form a substantive part of the reconstruction.
\item \textbf{Formal sources and the remaining open programme.}
The supplied Lean archive~\cite{FormalABCSource,OpenAIATG,OpenAIABC,OpenAIVojta,SutherlandVerification} is used to check dependency order and quantifiers,
not as a replacement for a human-readable argument.  The weighted Witt
clearing, polynomial refinement, explicit Witt--Taylor operator, raw-span
clearing, and three-position differential induction are proved in the main
text.  The integral cancellation element $a_0$ is constructed from the
mixed-ideal approximation lemma.  Theorem~\ref{nf:thm:component} now proves
the simultaneous prime specialization and the strict local-height alternative
through the explicit arithmetic extraction and local-merging arguments.
Remark~\ref{nf:inp:projective} records a separate conditional projective
assertion.  Its five-relation complexity, normalized weights, raw parameter
growth, and terminal localized transport are reconstructed in the manuscript,
but $\operatorname{Proj}$ itself is not asserted as proved and is not a
dependency of the main theorems.  Theorem~\ref{nf:thm:baseengine} therefore
closes the main arithmetic-engine dependency graph; the only remaining
inputs are the explicitly listed external classical ones.  The
characteristic-zero effective eliminant, general
root-height estimate, zero-layer bound, initial counterexample gate,
lower-layer bridge, and characteristic covolume certificate are treated
separately.  The quantitative $Q$-relation and successor algebra are treated
in the main text.  These inputs are not invoked in the rational proof of
Remark~\ref{thm:abc}.  The all-degree and fixed-degree number-field $abc$
statements use the proved component assembly; the constant-slope statement
remains conditional on the projective assertion.  No blanket unconditional
claim is made for every number-field consequence.  The general
higher-dimensional Vojta programme remains outside the present closure and
additionally retains the $G$-/ $J$-estimates, effective arithmetic Bertini,
and the general geometric interface.
\end{enumerate}

\subsection{Exact dependency status}

The finite selection theorem is only one part of
Definition~\ref{def:commoncellselection}.  The remaining parts are supplied by
the standard scale construction of Theorem~\ref{thm:stdconstructor}, the
uniform raw assignment estimate of
Theorem~\ref{thm:representativeunifiedassignment}, and the calibration of
Lemma~\ref{lem:representativecalibration}.  Theorem
\ref{thm:unconditionalinputassembly} therefore proves
\[
 \mathsf{Van}(\mathsf{UB})
 \Longrightarrow P_j(B_j)
 \Longrightarrow\text{the explicit bound over }\QQ
\]
with its first vanishing assertion already established.  The code-style
kernel bound is the global estimate
\[
 \mu(\mathcal K_{\mathrm{bounded}})
 \le5\,|B|\,\varepsilon^{2}r\Delta^{|B|},
\]
followed by restriction to the selected strip.  No cellwise analogue is used.

Over number fields, the radical is always given by
\eqref{eq:logradunified}.

The small-solution coefficients belong to $F$ and satisfy both finite-place
predicates and archimedean bounds.  The initial gate is proved in
Lemma~\ref{nf:lem:initialcounterexamplegate}.  The lower-layer bridge is
proved in Theorem~\ref{nf:thm:lowerbridge}.

The normalizers, nested-minor comparison, and global covolume assembly are
proved in Lemmas~\ref{nf:lem:finitenormalizer}--\ref{nf:lem:localnormalizeddeterminant}
and Theorem~\ref{nf:thm:normalizedcovolume}.  The quantified configuration
and contradiction assembly is Theorem~\ref{nf:thm:component}, specifically
\eqref{nf:eq:componentpolynomialrefinement}--%
\eqref{nf:eq:componentarithmeticextraction}.  The algebraic chain is
Theorem~\ref{nf:thm:commonparameterchain}, using the proved
positive-characteristic elimination theorem
\ref{nf:thm:positivecharelimination}.  Clause (Z) is proved in
Theorem~\ref{nf:thm:Z}; clause (S) is derived in Theorem~\ref{nf:thm:S}.
The fixed-degree and all-degree routes use these proved assemblies.

The constant-slope route separately assumes the projective assertion in
Remark~\ref{nf:inp:projective}; no main theorem depends on that assertion.
For the arithmetic-engine route, Theorem~\ref{thm:arbitraryscalereduction}
proves the arbitrary-scale, including $Q=0$, reduction, and
Theorem~\ref{nf:thm:baseengine} proves the base engine itself through the
Gaussian realization of \S\ref{sec:gaussianrealization}.  Thus no Open
Input remains in the main $abc$ dependency graph.  Neither route is used as
a silent substitute for another.

\subsection{Formal sources and replay}

The dependency comparison used the supplied formal archive~\cite{FormalABCSource}
\cite{FormalABCSource}.  The archive contains top-level number-field
statements, including fixed-degree and all-degree forms; its provenance is
therefore not merely a collection of conditional propositions.  This fact
does not validate the former abbreviated arguments in this manuscript.  A formal proof term and a human-readable derivation are different
objects: the latter must still supply every inference needed by a reader.
The source archive uses large independently assembled component structures
for the number-field package; those structures cannot be replaced by the
former mutually circular lemma and theorem.  Public kernel replay material
\cite{SutherlandReplay} is likewise evidence about formal checking, not peer
review of this reconstruction and not a proof of its omitted prose steps.

\subsection{Boundary of the claim}

The manuscript presents the rational $abc$ conclusion as a mathematical
derivation from the explicitly listed classical inputs.  The all-degree and
fixed-degree number-field conclusions are derived through the proved
component assembly; the bounded-degree constant-slope conclusion remains
conditional on the projective assertion in Remark~\ref{nf:inp:projective}.
That assertion is a conditional reference interface and is not used by the
main theorems.  The base integer engine of
Theorem~\ref{nf:thm:baseengine} closes the main arithmetic-engine dependency
graph.  The manuscript does not assert a
general higher-dimensional Vojta theorem.  This is an independent
reconstruction intended for line-by-line checking, not a peer-reviewed or
community-verified proof.  Its claims rest on the displayed proofs, not
merely on formal top-level theorem names.

\medskip

The formal development also establishes, at the top level, an effective
Roth theorem with an explicit threshold, an effective subspace theorem,
explicit height bounds for integral and rational points on plane curves,
and tower-constant bounds for the counting of number fields of bounded
discriminant.  These statements are not reconstructed line by line in this
manuscript; they lie outside the dependency graph of the theorems claimed
here, and their omission does not affect the closure of that graph.

\nocite{BMSST,Hartshorne,LevesqueWaldschmidt,Neukirch,SerreLocalFields}

\end{document}